\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb,amsmath,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,booktabs}
\usepackage[textwidth=165mm,textheight=247mm,centering,headheight=14pt]{geometry}
\usepackage{graphicx,xcolor}
\usepackage[bookmarksnumbered]{hyperref}
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=1pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt,parsep=1pt}
\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Curl}{\operatorname{curl}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\pv}{\operatorname{p.v.}}
\newcommand{\e}{\mathrm e}
\newcommand{\ol}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\title[Two-center algebraic spiral vortex sheets]{Two-center algebraic spiral vortex sheets for the two-dimensional Euler equations}
\author[F. Shao]{Feng Shao}
\address[F. Shao]{Academy of Mathematics \& Systems Science and Hua Loo-Keng Center for Mathematical Sciences, Chinese Academy of Sciences, Beijing 100190, China}
\email{fshao@amss.ac.cn}

\author[D. Wei]{Dongyi Wei}
\address[D. Wei]{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\email{jnwdyi@pku.edu.cn}

\author[Z. Zhang]{Zhifei Zhang}
\address[Z. Zhang]{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\email{zfzhang@math.pku.edu.cn}

\date{\today}
\begin{abstract}
In this paper, we construct a self-similar solution of the Birkhoff-Rott equation with the flat vortex sheet of constant strength one as initial data. The two parts of the vortex sheet roll up into algebraic spirals with different centers. We prove that the sheet is real analytic away from the two centers and determine the leading terms of the radius and the distance between two consecutive turns. To construct the solution, we perturb both the position of the sheet and the circulation variable. We establish the invertibility of the linearized operator and give a computer-assisted proof of the estimates on the approximate solution and the linear and nonlinear terms. Then we obtain a solution by the Schauder-Tychonoff fixed point theorem.
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\tableofcontents
\section{Introduction}\label{sec:intro}

Let $z(t,\gamma)$ be the position of a vortex sheet in the plane, where $\gamma$ denotes circulation. We identify the plane with $\C$ and orient the sheet so that its vorticity is given by
\[
 \int_{\R^2}\psi(x)\dd\omega(t,x)=\int_{\R}\psi(z(t,\gamma))\dd\gamma,\qquad \psi\in C_c^\infty(\R^2).
\]
At a regular point the strength per unit arc length is $1/|z_\gamma|$. In circulation coordinates the average of the velocities on the two sides of the sheet gives the Birkhoff-Rott equation \cite{Birkhoff,Rott}
\begin{equation}\label{Eq.BR}
	\ol{\partial_t z(t,\gamma)}=\frac1{2\pi\ii}\pv\int_\R\frac{\dd s}{z(t,\gamma)-z(t,s)}.
\end{equation}
Here the bar denotes complex conjugation and $\pv$ denotes principal value at the target. The limit at infinity is taken over symmetric intervals of circulation. For $t>0$ we seek a solution of the form $z(t,\gamma)=tZ(\gamma/t)$. Substitution in \eqref{Eq.BR} and the change of variables $s=tS$ give
\begin{equation}\label{Eq.profile}
	\ol{Z(Q)-QZ'(Q)}=\frac1{2\pi\ii}\pv\int_\R\frac{\dd S}{Z(Q)-Z(S)},\qquad Q\in\R\setminus\{0\}.
\end{equation}

Taking $Z(Q)=Q$ in \eqref{Eq.profile}, we get the stationary flat sheet, since the principal value of $1/(Q-S)$ on $[-L,L]$ is $\log|(L+Q)/(L-Q)|$, which tends to zero as $L\to\infty$. We look for another odd solution which agrees with the flat sheet to leading order at infinity, but for which $Z(0+)=c\ne0$. Its endpoints in the physical plane are then $tc$ and $-tc$. At each endpoint the sheet makes infinitely many turns.

\subsection{Main result}

\begin{definition}\label{Def.profile}
	We say that $Z$ is a two-center profile if the following conditions hold.
	\begin{enumerate}
		\item[(i)] $Z$ is an odd solution of \eqref{Eq.profile}. Both arms are smooth regular embedded curves on the open half-lines. They extend continuously to distinct endpoints $\pm c$, where $c=Z(0+)$ and $\Im c<0$. The extended curves are embedded and disjoint.
		\item[(ii)] For $j=0,1,2$, we have
		\begin{equation}\label{Eq.far}
			|\partial_Q^j(Z(Q)-Q)|\le C_j |Q|^{-3-j},\qquad |Q|\ge1.
		\end{equation}
		\item[(iii)] There exist $B>0$, $\theta_0\in\R$ and an increasing $H^2_{\loc}$ change of variables $Q=\Gamma(p)$, $0<p<p_0$, with $\Gamma(0)=0$. Denote
		\begin{equation}\label{Eq.clock}
			a=(2\pi B)^{-1/2},\qquad Y(p)=Z(\Gamma(p)),\qquad Y_0(p)=c+ap\e^{\ii(B/p+\theta_0)}.
		\end{equation}
		We have
		\begin{equation}\label{Eq.corelimits}
			\lim_{p\downarrow0}\Gamma'(p)=\lim_{p\downarrow0}\frac{Y(p)-c}{Y_0(p)-c}=\lim_{p\downarrow0}\frac{Y'(p)}{Y_0'(p)}=1,
		\end{equation}
		and
		\begin{equation}\label{Eq.coregraph}
			\sup_{0<s<p<p_0}\left|\frac{Y(p)-Y(s)}{Y_0(p)-Y_0(s)}-1\right|<\frac12,\qquad \int_0^{p_0}p^2\left(|\Gamma''(p)|^2+\left|\left(\frac{Y'}{Y_0'}\right)'(p)\right|^2\right)\dd p<\infty .
		\end{equation}
		\item[(iv)] The following strict inequality holds
		\begin{equation}\label{Eq.subcritical}
			k_*:=\sup_{Q>0}\frac{1}{2Q|Z'(Q)|^2}<1.
		\end{equation}
	\end{enumerate}
\end{definition}

The chord condition in \eqref{Eq.coregraph} compares different turns. In fact, if $B/s=B/p+2\pi$, the model positions differ by a quantity of order $p^2$, even though each position is at distance of order $p$ from $c$. An error $o(p)$ in position is therefore not enough to keep the turns disjoint.
The programs used in the proof are in \nolinkurl{VortexSheets-Verification-r63.5.zip} and \nolinkurl{VortexSheets-Verification-r63.6-Addendum.zip}. The directories \nolinkurl{upstream} and \nolinkurl{independent} in the former archive are referred to as r63.3 and r63.4, respectively. The first of these directories contains the original data at \url{https://github.com/Feng-Shao99/DoubleCenter-VortexSheet-Verification/releases/tag/v1.0.0}. We use the same data in two calculations of the reference curve, the seven matching equations and the sign of the finite matrix. For the continuous kernels we integrate the squared errors on each subrectangle with directed rounding. We specify the precision in the interval calculations and give forward error bounds when rounding to nearest is used. The verification materials for the audited editions of both papers, including the new calculation records and the instructions for rebuilding the estimates, are available at \url{https://github.com/Feng-Shao99/DoubleCenter-VortexSheet-Verification/releases/tag/v2.0.0}.

\begin{theorem}\label{Thm.profExistence}
	There exists a solution $Z$ of \eqref{Eq.profile} satisfying Definition~\ref{Def.profile}. The two arms of $Z$ are real analytic on the open half-lines and $k_*<0.930156$. Moreover, we have
	\begin{align}
		|c-(0.22546841194624-0.07630591449543\ii)|&<7.7\times 10^{-10},\label{Eq.prof.location}\\
		2.9046012<B<2.9046093,\qquad 0.476061328&<2|c|<0.476061332.\label{Eq.prof.spacing}
	\end{align}
	For $p>0$ sufficiently small, we can choose $\Gamma$ such that
	\begin{align}
		Z(\Gamma(p))&=c+r(\theta)\e^{\ii(\theta+\theta_0)},\qquad \theta=B/p,\qquad a=(2\pi B)^{-1/2},\notag\\
		r(\theta)&=ap\big(1+O(p^{3/8})\big),\qquad r(\theta)-r(\theta+2\pi)=\frac{2\pi a}{B}p^2\big(1+O(p^{3/8})\big).\label{Eq.prof.pitch}
	\end{align}
\end{theorem}

\begin{corollary}\label{cor:euler}
Let $Z$ be given by Theorem~\ref{Thm.profExistence} and put $z(t,\gamma)=tZ(\gamma/t)$. For $t>0$ let $\omega(t)$ be the image of $\dd\gamma$ under $z(t,\cdot)$. With the symmetric Biot-Savart normalization at infinity, its velocity is locally square integrable and solves the two-dimensional incompressible Euler equations in the weak velocity formulation. As $t\downarrow0$ the vorticity converges locally weakly to length measure on $\R\times\{0\}$ and the velocity converges weakly in $L^2_{\loc}$ to $(-\sgn(x_2)/2,0)$.
\end{corollary}

We prove Corollary~\ref{cor:euler} at the end of Section~\ref{sec:solution}. Every neighborhood of a center contains infinitely many turns. To pass to the limit in the weak equation near a center, we use the bound on the circulation in a ball given by Lemma~\ref{Lem.chords}.
We do not know whether the two-center profile in Definition~\ref{Def.profile} is unique. At each fixed $\gamma\ne0$, \eqref{Eq.far} gives $z(t,\gamma)=\gamma+O(t^4/|\gamma|^3)$ as $t\downarrow0$. It remains an open question for this construction whether a regularization of the initial sheet can give rise to this solution. Figure~\ref{Fig.position} shows the two arms of the computed approximation. Figure~\ref{Fig.pitch} illustrates the difference between the two scales in \eqref{Eq.prof.pitch}.
\begin{figure}[ht]
	\centering
	\includegraphics[width=.95\textwidth]{Jan2027-Existence-Position.pdf}
	\caption{Computed approximation for $0.007\le |Q|\le0.519$, from the original numerical calculation of the profile. The two dots indicate the approximate centers. Both axes have the same scale.}\label{Fig.position}
\end{figure}
\begin{figure}[ht]
	\centering
	\includegraphics[width=.94\textwidth]{Jan2027-Existence-Pitch.pdf}
	\caption{Successive turns of the model $r=aB/\theta$ (schematic). The marked points have angles $2\pi$ and $4\pi$. With $r_1=aB/(2\pi)$ and $n=\theta/(2\pi)$, the radius and the gap divided by $r_1$ are $1/n$ and $1/(n(n+1))$, respectively.}\label{Fig.pitch}
\end{figure}
In Figure~\ref{Fig.localzoom} we enlarge a neighborhood of the positive center in Figure~\ref{Fig.position}.

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Existence-LocalZoom.pdf}
	\caption{The same computed reference curve as in Figure~\ref{Fig.position}. On the right we use coordinates centered at $c$ and enlarge the indicated square. Only the turns resolved in the numerical approximation are shown.}\label{Fig.localzoom}
\end{figure}

\subsection{Previous results}

The motivation for studying \eqref{Eq.profile} comes from the work of Pullin and Shen \cite{PullinShen}. Let us first recall the problem considered in \cite{PullinShen}. Suppose that $z(0,\gamma)=\gamma+\eps\e^{\ii\phi}\sin\gamma$ with $\eps>0$ sufficiently small. For $\phi=\pi/2$, Moore \cite{Moore79} predicted that the curvature of the vortex sheet becomes infinite in finite time. Denote by $T$ the first singular time. At $t=T$ the tangent at the singular point has a limit from both sides. In particular, if the singular point corresponds to $\gamma=0$, the vortex sheet near the singular point is given to the first order by $z(T,\gamma)=b\gamma+o(|\gamma|)$ with $b\ne0$.

How does the vortex sheet evolve after $T$? Pullin and Shen first studied the continuation of the sheet away from the singular point. The successive terms in the expansion with respect to $t-T$ become more and more singular at $\gamma=0$. They introduced the variable $\eta=|b|^2\gamma/(t-T)$ and looked for a solution whose first term for bounded $\eta$ is given by
	\[z(t,\gamma)=\frac{t-T}{\ol b}\omega_0(\eta)+o(t-T).\]
By oddness the velocity at the singular point at time $T$ vanishes. In the equation for $\omega_0$, the contributions of the two half-lines are written as two integrals on the positive half-line. Extending $\omega_0$ to be odd, we get exactly \eqref{Eq.profile}. The matching condition is $\omega_0(\eta)/\eta\to1$ as $\eta\to+\infty$. This is the case $p=1$ in the notation of \cite[Section 6]{PullinShen}.

The solution $\omega_0(\eta)=\eta$ satisfies both the equation and the matching condition. Of particular interest to us is the other solution computed by Pullin \cite{Pullin89} and Pullin and Shen \cite{PullinShen}. In their computation the two arms wind around two different points. Pullin and Shen also derived the equation for the term of order $(t-T)^{3/2}$ in the position of the sheet. To solve the first equation numerically they replaced a short part of each arm containing infinitely many turns by its contribution to an integrated equation. In Theorem~\ref{Thm.profExistence} we solve the equation on the whole of each open half-line and estimate the distance between two consecutive turns up to the center. In particular, \eqref{Eq.prof.pitch} implies
	\[\lim_{\theta\to+\infty}\theta r(\theta)=\sqrt{\frac B{2\pi}},\qquad \lim_{\theta\to+\infty}\theta^2\big(r(\theta)-r(\theta+2\pi)\big)=\sqrt{2\pi B}.\]
In Theorem~\ref{Thm.profExistence} the initial sheet is straight. At the first curvature singularity in \cite{SWZroll}, the term of order $|\gamma|^{3/2}$ in $z(T,\gamma)$ leads to a correction growing like $|\eta|^{3/2}$ in the similarity variables. In \cite[Theorem 1.2]{SWZroll} we apply the continuation theorem \cite[Theorem 2.3]{SWZroll} to the profile constructed here. The proof of Theorem~\ref{Thm.profExistence} is independent of that construction.

Kaden \cite{Kaden} approximated the velocity near the center of a semi-infinite sheet by the contribution of the circulation inside the corresponding circle. For the large scale structure in this problem we refer to Pullin \cite{Pullin78} and Pullin and Phillips \cite{PP}. Related similarity problems with two branches were studied in \cite{Pullin89,Sohn}. The numerical regularizations of Krasny \cite{Krasny86b,Krasny87} resolve a finite number of turns. For the velocity on the turns near a center, an error small compared with the radius may still exceed the distance between two consecutive turns.

Elling \cite{Elling,Elling2} constructed self-similar solutions of the Euler equations with algebraic spirals. See also \cite{SWZ1,BCS}. In \cite{SWZ2} we constructed algebraic spiral vortex sheets with $m$-fold symmetry for sufficiently large $m$. All the arms in that construction have the same center. In Theorem~\ref{Thm.profExistence} the centers have distinct velocities, so the profile cannot be obtained by taking $m=2$ in the common-center construction. For logarithmic spirals, whose radius is an exponential function of the polar angle, we refer to \cite{Alexander,EG,CKO}.

\subsection{Notations and organization of the paper}

We write $A\lesssim B$ if $A\le CB$ with a constant independent of the variables in the estimate. We write $A\asymp B$ if $A\lesssim B$ and $B\lesssim A$. Derivatives of the profile are taken in circulation unless a different coordinate is explicitly indicated. The linearized operator is real linear. We distinguish multiplication by $\ii$ in the physical plane from multiplication by the imaginary unit in the complexification of the function spaces.

In Section~\ref{sec:road} we state the estimates for the reference curve, the linear equation, and the nonlinear return map. Section~\ref{sec:ref} gives the construction of the reference curve and estimates its continuous principal value. Sections~\ref{sec:lin} and~\ref{sec:B} give the index and the energy inequality of the linearized operator. Section~\ref{sec:C} bounds its response to every admissible forcing. In Section~\ref{sec:N} we use this response to estimate the nonlinear remainder. In Section~\ref{sec:solution} we take a fixed point and prove the geometric conclusions of Theorem~\ref{Thm.profExistence}.


\section{Roadmap of the proof}\label{sec:road}\label{Sec.prof.inputs}

Suppose that we have found an approximate solution $X$ of \eqref{Eq.profile}. The first idea is to write $Z(Q)=X(Q)+h(Q)$ and solve the equation for $h$. Consider what happens if we have to change the coefficient $B_X$ of $1/Q$ in the angle by $\Delta B\ne0$. For the model curve we have
\begin{equation}\label{Eq.prof.phasechange}
	\left|\e^{\ii(B_X+\Delta B)/Q}-\e^{\ii B_X/Q}\right|=2\qquad\text{at }Q=\frac{|\Delta B|}{(2j+1)\pi},\quad j=0,1,\ldots .
\end{equation}
Thus, however small $|\Delta B|$ is, the displacement can be comparable to the radius along a sequence tending to zero. Even an error $o(Q)$ in position need not be small compared with the length of a chord joining consecutive turns, which is of order $Q^2$.

For the model there is a simple way to avoid this difficulty. If we multiply the distance to the center by $1+\ell$ and replace $Q=s$ by $Q=(1+\ell)^2s$, then
\begin{equation}\label{Eq.prof.modelscale}
	(1+\ell)a_Xs\e^{\ii B_X/s}=\frac{a_X}{1+\ell}Q\e^{\ii(1+\ell)^2B_X/Q}.
\end{equation}
Here $2\pi a_X^2 B_X=1$. In the variable $s$ the angle is unchanged and the change in the coefficient of $1/Q$ is allowed for by the change of circulation. We shall use the same idea for the unknown displacement of each particle. See Figure~\ref{Fig.relabeling}.

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Existence-Relabeling.pdf}
	\caption{The model curves in \eqref{Eq.prof.phasechange} and \eqref{Eq.prof.modelscale}. On the left the two marked points correspond to the same circulation $Q=|\Delta B|/\pi$ and have opposite angles. On the right the marked points have the same parameter $s$ after the change $Q=(1+\ell)^2s$. The change of scale is exaggerated for illustration.}\label{Fig.relabeling}
\end{figure}

\subsection{The reference curve}

Let $s>0$ parameterize the positive arm. Write $Y(s)$ for its position and $G(s)$ for its circulation, so that $Z(G(s))=Y(s)$ when $G'>0$. In \eqref{Eq.profile} combine the contributions from positive and negative circulation before taking the limit at infinity. The residual in this parameter is
\begin{align}
	\mathcal R(Y,G)(s)&=\ol{Y(s)-\frac{G(s)Y'(s)}{G'(s)}}-\mathcal B(Y,G)(s),\label{Eq.prof.residual}\\
	\mathcal B(Y,G)(s)&=\frac1{2\pi\ii}\pv\int_0^\infty\left(\frac1{Y(s)-Y(\sigma)}+\frac1{Y(s)+Y(\sigma)}\right)G'(\sigma)\dd\sigma.\label{Eq.prof.arms}
\end{align}
We write
\begin{equation}\label{Eq.prof.Xdata}
	c_X=X(0+),\qquad z=X-c_X,\qquad v=X',\qquad R=\mathcal R(X,\id).
\end{equation}
The sum of the two kernels in \eqref{Eq.prof.arms} is $2Y(s)/(Y(s)^2-Y(\sigma)^2)$. The two terms of order $1/\sigma$ cancel. At the other end the integral has to be estimated on a curve with infinitely many turns. We first describe the approximation used at both ends. The curve $X$ is regular and locally $H^2$ on the open half-line. The curves $X$ and $-X$ extended to $s=0$ are embedded and disjoint. Moreover,
\begin{align}
	\sup_{s>0}\frac1{2s|v(s)|^2}&\le 0.93,\qquad R\in H^1_{\loc}(0,\infty),\label{Eq.prof.refk}\\
	X-s=O(s^{-3}),\quad v-1&=O(s^{-4}),\qquad s^4v'\in L^2(1,\infty),\label{Eq.prof.reffar}\\
	|R|+s|R^\prime|&=O(s^{-3})\qquad(s\to\infty).\notag
\end{align}
Put $t=B_X/s$, $a_X=(2\pi B_X)^{-1/2}$, where $B_X$ and $c_X$ satisfy
\begin{align}
	|B_X-2.90460523355855|&<10^{-13},\notag\\
	|c_X-(0.22546841194624-0.07630591449543\ii)|&<5\times 10^{-15}.\label{Eq.prof.refcenter}
\end{align}
For $s>0$ sufficiently small, the reference estimates are
\begin{align}
	z(s)&=a_Xs\e^{\ii(t+\theta_0+\varphi(s))}\big(1+E_X(s,t+\theta_0)\big),\notag\\
	|(s\partial_s)^j\varphi(s)|&\lesssim s^{2\sqrt3-3},\qquad |(s\partial_s)^j\partial_\theta^k E_X(s,\theta)|\lesssim s^{7/10},\quad j+k\le2,\label{Eq.prof.refexp}\\
	R(s)&=O(s^{25/4}),\qquad R'(s)=O(s^{17/4}).\notag
\end{align}
Here $\varphi$ is real valued and $E_X$ is $2\pi$-periodic in the second variable. In taking the partial derivatives in \eqref{Eq.prof.refexp} the two variables are independent. We have kept the phase $\varphi$ in the exponential since $s^{2\sqrt3-3}\notin L^2(\dd s/s^2)$.

Let $z_0(s)=a_Xs\e^{\ii(t+\theta_0)}$. We claim that for $0<\sigma<s$ sufficiently small,
\begin{equation}\label{Eq.prof.referencechord}
	\left|\frac{z(s)-z(\sigma)}{z_0(s)-z_0(\sigma)}-1\right|\lesssim s^{2\sqrt3-3}.
\end{equation}
Indeed, this follows directly from \eqref{Eq.prof.refexp} for $\sigma<s/2$. Otherwise,
\[|z_0(s)-z_0(\sigma)|\gtrsim |s-\sigma|+s|\e^{\ii B_X/s}-\e^{\ii B_X/\sigma}|.\]
By periodicity we can first vary the radius and then join the two angles along the shorter arc. Thus the difference of the two values of $z/z_0$ is bounded by $Cs^{2\sqrt3-3}|z_0(s)-z_0(\sigma)|/s$. This proves \eqref{Eq.prof.referencechord}. Also $v/z_0'\to1$ and $\partial_t(v/z_0')\in L^2(\dd t)$ since $\partial_t\varphi=O(s^{2\sqrt3-2})$ and the first two total $t$ derivatives of $E_X$ are $O(s^{7/10})$. In particular, the reference curve satisfies the assumptions at the spiral end in Lemma~\ref{Lem.index} with the original parameter $s$.

We introduce the following functions
\begin{align}
	H(w)&=\frac{w^2-c_X^2}{w}\left(-\frac{\ii}2+(5-3\ii)(w^2-c_X^2)\right),\qquad
	\tau=\frac{\Im(H(X)/v)}{\Re(H(X)/v)},\label{Eq.prof.tangent}\\
	a(u)&=\Re u+\tau\Im u,\qquad n(u)=v(u-a(u)).\notag
\end{align}
Here $a(u)$ denotes a real linear functional, to be distinguished from the constant $a$ in \eqref{Eq.clock}. We verify that $\Re(H(X)/v)$ does not vanish. Near zero we have $H(X)/v=(s^2/B_X)(1+o(1))$. At infinity, $H(X)/v=(5-3\ii)s^3(1+o(1))$. In particular $\tau$ is bounded, and differentiation gives
\begin{equation}\label{Eq.prof.taubd}
	|\tau'|\lesssim s^{-2}\quad(s\to0),\qquad |\tau'|\lesssim s^{-1}+|v'|\quad(s\to\infty).
\end{equation}
The first estimate follows from $|v|\asymp s^{-1}$, $|v'|\lesssim s^{-3}$ and $|H(X)|\asymp s$. These estimates suffice for the qualitative arguments below.

\subsection{The static linear equation}

Write
\begin{align*}
	\delta&=\frac{8070450532247929}{2^{60}},\qquad d=\frac45\delta,\qquad \eta=\frac{s}{d},\qquad \iota=\min\{1,\eta^{3/8}\},\\
	D&=(1+s^2)^{3/4},\qquad \lambda=\frac{s^2}{2.9+s^2},\qquad
	[b]=\left(d\int_0^d|b(s)|^2\frac{\dd s}{s^2}\right)^{1/2}.
\end{align*}
We take a smooth non-increasing cut-off function $\chi$ of $s$, equal to one for $\eta\le0.35$ and zero for $\eta\ge0.8$, with $|s\chi'|\le1.4$ and $|s^2\chi''|\le100$.

For example, take the convolution in $\log\eta$ of the characteristic function of an interval of length $0.74$, divided by $0.74$, with a nonnegative smooth function of integral one, supported in $(-0.04,0.04)$ and bounded by $25$. Center the interval at the midpoint of $[\log0.35,\log0.8]$ and integrate the convolution from $\log\eta$ to infinity. Indeed, $\log(0.8/0.35)>0.82$, and the first and second derivatives with respect to $\log\eta$ are bounded by $1/0.74$ and $25/0.74$, respectively.

We use two real Hilbert spaces $\mathcal X$ and $\mathcal Y$. An element $h$ of $\mathcal X$ has the form
\begin{equation}\label{Eq.prof.X}
	h=svw+\chi\{\Delta+\ell(z-2sv)\},\qquad \Delta\in\C,\qquad \ell\in\R.
\end{equation}
Here $w$ is locally $H^1$ on $(0,\infty)$, with
\[[w]+[sw']+[B_X\Im w/s]<\infty,\qquad h,sh'\in L^2(d,\infty).\]
An element $f$ of $\mathcal Y$ belongs to $L^2(d,\infty)$ and there is a $c_f\in\C$ such that
\begin{align}
	\mathcal P_f(s)&=2\pi\int_0^s\Im\{v(\sigma)(f(\sigma)-c_f)\}\dd\sigma,\label{Eq.prof.P}\\
	f_*&=[2\pi sv(f-c_f)/B_X]<\infty,\qquad j_f=[\mathcal P_f/s]<\infty.\notag
\end{align}
The norms are given by the square root of the sum of the squares of the indicated quantities, including the constants $\Delta,\ell$ or $c_f$. The constant $c_f$ is unique since $s|v|$ is bounded below near zero. The integral in \eqref{Eq.prof.P} converges absolutely. In fact
\begin{equation}\label{Eq.prof.primitive}
	2\pi\int_0^r|v(f-c_f)|\dd s\le B_X f_*\sqrt{r/d},\qquad 0<r<d.
\end{equation}
It follows also that the graph in \eqref{Eq.prof.P} is closed.

To derive the equation for the first correction, consider the variations $Y=X+\rho y$ and $G=s+\rho g$. At fixed circulation the variation of the position is $h=y-vg$. At a fixed value of $s$ we must also vary the target in the residual. The chain rule gives
\begin{equation}\label{Eq.prof.derivation}
	\left.\frac{\dd}{\dd\rho}\mathcal R(X+\rho y,\id+\rho g)\right|_{\rho=0}=Ah+gR' .
\end{equation}
For the calculation one can first take smooth variations supported in a compact subinterval of the open half-line. In the kernel, the two terms containing $v(\sigma)g(\sigma)$ and $g'(\sigma)$ combine into a source derivative. The boundary terms at a symmetric deletion cancel in the finite part. The same identity follows by first changing back to the circulation variable. We take $g=-a(h/v)$ away from the center. The part needed to correct this choice near zero will be included in the right hand side. We are thus led to solve, for a function $F$ to be determined,
\begin{align}
	\mathcal A h&=Ah-a(h/v)R'=-R-F,\label{Eq.prof.inverse}\\
	Ah(s)&=\ol{h(s)-sh'(s)}+\frac1{2\pi\ii}\pv\int_0^\infty
	\sum_\pm\frac{h(s)\pm h(\sigma)}{(X(s)\pm X(\sigma))^2}\dd\sigma.\notag
\end{align}
Fix a right hand side $F$ and suppose first that \eqref{Eq.prof.inverse} has a solution $h\in\mathcal X$. To split this displacement into a change of position and a change of circulation, put
\begin{align}
	u_T&=h/v,\qquad u_b=(\Delta+\ell z)/v-2\ell s,\qquad u=u_T-u_b,\notag\\
	u_*&=u_T-\chi u_b,\qquad \kappa=\chi a((\Delta+\ell z)/v),\notag\\
	y&=\chi(\Delta+\ell z)+n(u_*)=n(u_T)+v\kappa,\qquad S=y'/v,\label{Eq.prof.choice}\\
	g&=2\ell s\chi-a(u_*)=-a(u_T)+\kappa,\qquad g_2=\ell^2s\chi,\notag\\
	Y&=X+y,\qquad G=s+g+g_2.\notag
\end{align}
Then $y-vg=h$. In particular when $\chi=1$, we have
\begin{equation}\label{Eq.prof.innermost}
	Y=c_X+\Delta+(1+\ell)z+n(u),\qquad G=(1+\ell)^2s-a(u).
\end{equation}
The term $g_2$ is due to the scaling of \eqref{Eq.profile}. When the radius is multiplied by $1+\ell$, the circulation should be multiplied by $(1+\ell)^2$.

\subsection{The nonlinear map and the admissible forcings}\label{Sub.prof.hyp}

By \eqref{Eq.prof.derivation} the terms of first order in the residual are $-R-F+\kappa R'$. Thus we can cancel the original residual and the unknown $F$ by adding the new residual to $F$. For the estimate of the primitive we make a further modification and set
\begin{equation}\label{Eq.prof.map}
	\Phi(F)=F+(1+\chi S)\mathcal R(Y,G).
\end{equation}
The factor $1+\chi S$ is useful at the spiral end. Where $\chi=1$,
\begin{equation}\label{Eq.prof.area}
	v(\Phi(F)-F)=Y'\mathcal R(Y,G),\qquad \Im\left(Y'\ol{G Y'/G'}\right)=0.
\end{equation}
Moreover $Y'(s)/(Y(s)-Y(\sigma))$ is a logarithmic derivative. Thus the transport term has no imaginary part, and the integral term has a primitive in the target position. We use both facts to estimate $\mathcal P_{\Phi(F)}$.

For $Df\in L^2(0,\infty)$, let
\begin{align}
	\mu&=\max\left\{\frac14,\frac{|H(X)|}{sD},\frac{s|v|}{B_X D}\right\},\qquad
	\mathcal J_f(s)=\frac{2\pi}{s}\int_0^s\sigma\Im(vf)(\sigma)\dd\sigma,\label{Eq.prof.J}\\
	P_0(w)&=\frac1w,\qquad P_\beta(w)=\frac{2w}{w^2+\beta^2}\quad(\beta>0),\qquad
	M(f)=\left(\int_0^\infty P_\beta(X)f\dd s\right)_\beta,\notag
\end{align}
where $\beta=0,0.16,0.30,0.50$. We verify that $X$ stays away from the poles of all four rational functions. Notice the extra factor $\sigma$ in $\mathcal J_f$ compared with $\mathcal P_f$. We use the Euclidean norm for $M(f)$.

Write $I=(0,\delta)$, $J=(\delta,0.025)$, $K_0=(0.025,4)$ and $L=(4,\infty)$. Unless otherwise specified, the measure in the $L^2$ norm is $\dd s$. For $F\in\mathcal Y$ locally $H^1$ on $(0,\infty)$, define fourteen quantities $N_j(F)$ as follows
\begin{align}
	N_{1:3}(F)&=10^{15}\big(10^{-3}\|F\|_{2,I},\|sF\|_{2,I},\|sF\|_{2,J}\big),\notag\\
	N_{4:7}(F)&=10^{15}\big(\|s\mu F\|_{2,K_0},\|s^{3/2}F\|_{2,L},\|\mathcal J_F\|_2,|M(F)|\big),\notag\\
	N_{8:11}(F)&=\big(10^9 F_*,10^9 j_F,10^9|c_F|,10^8\|\lambda F'/v\|_2\big),\label{Eq.prof.N}\\
	N_{12:14}(F)&=10^7\left(\sup_{s\le1.11d}\frac{|F-c_F|}{\iota},\sup_{s\le0.56d}\frac{|\mathcal P_F|}{s\iota},
	\sup_{(\sigma,s)}\frac{|\mathcal P_F(s)-\mathcal P_F(\sigma)|}{(s-\sigma)\iota(s)}\right).\notag
\end{align}
In the last supremum we take $0<\sigma<s\le0.56d$ such that $\arg z(\sigma)-\arg z(s)=2\pi$, with a continuous choice of the argument. We denote by $\mathcal K$ the set of $F$ for which
\begin{equation}\label{Eq.prof.K}
	N(F)\le(90,43,54,6,0.04,39,6,2.6,1.9,1,2,1.2,2,5).
\end{equation}
Here and below the inequalities between vectors are understood componentwise.

\subsection{Estimates of the reference curve}

We now specify the accuracy needed for $X$. In addition to the behavior at the two ends, we need bounds on $R$ and $R'$ over intervals. Values at the interpolation points alone would not suffice, since $R'$ occurs as a coefficient in \eqref{Eq.prof.inverse}.

\noindent\textbf{(A) Estimates of the reference curve.}
In addition to the estimates in Subsection~2.1, on $I$ we have
\begin{align}
	0.232s\le |z|&\le0.237s,\qquad 0.67\le s|v|\le0.70,\qquad s^3|v'|\le2.1,\notag\\
	|\tau|&\le0.1,\qquad [R/s^2]\le2.93\times10^{-5},\qquad
	\int_I |R'|^2\frac{\dd s}{s}\le0.0142^2.\label{Eq.prof.refbd}
\end{align}
For $s\le0.56d$ we use $|R|/s\le6\times10^{-6}\iota$ and $|R'|\le0.45\iota$. For the pairs in the last supremum in \eqref{Eq.prof.N} we use $|z(s)-z(\sigma)|\le0.240(s-\sigma)$. On $(\delta,\infty)$ we use
\[s|v|\le D,\qquad |v|\sqrt{1+\tau^2}\le1.2\sqrt{1+B_X^2/s^2}.\]
For $|w-X(s)|\le4\times10^{-9}$ we take the bounds $(8,32)$ for $(|P_\beta(w)|,|P_\beta'(w)|)$ on $I$ and $(16,122)$ on $(\delta,\infty)$.

\begin{proposition}\label{prop:road-reference}
	There is a reference curve $X$ with the two endpoint expansions above satisfying {\rm (A)}.
\end{proposition}

We determine seven coefficients of $X$ by contraction in a finite-dimensional ball. The other coefficients are given by rational tables. Section~\ref{sec:ref} gives the construction and the estimates on the entire intervals, including the passage from the polynomial approximation to the principal value for $X$.

\subsection{Invertibility and bounds for the linear equation}

Keeping the two arms odd leaves two real parameters for the displacement of the positive center and one for the change of scale. To see how they enter the inverse problem, first impose $\Delta=\ell=0$. The linearization then has real index $-3$ in the odd class. The two components of $\Delta$ and the number $\ell$ in \eqref{Eq.prof.X} restore index zero. The count at the spiral end is $1$. Continuity across a regular section imposes two real conditions and the free complex constant $c_f$ adds two dimensions to the range space. The other end has index zero. We prove this count in Section~\ref{sec:lin}. Thus to solve \eqref{Eq.prof.inverse} it suffices to rule out a nonzero solution of the homogeneous equation. For this purpose we estimate an arbitrary $h$ in the domain, without assuming that the operator is onto.

\noindent\textbf{(B) An energy inequality.}
Put $I_m=J\cup K_0$ and $b=B_X\Im u_T/s$. Define
\begin{align}
	\mathcal U(h)=\big(&0.1su_T',\sqrt{0.005}\Re u_T,0.05b\big|_I,\notag\\
	&\sqrt{0.02}Dsu_T',0.2Db\big|_{I_m},\sqrt2s^{5/2}u_T'\big|_L\big).\label{Eq.prof.U}
\end{align}
Here the first three components are restricted to $I$ and the next two to $I_m$. The norm of $\mathcal U$ is the square root of the sum of the squares of the $L^2$ norms. For $h\in\mathcal X$ with $s^{3/2}h,s^{5/2}h'\in L^2(L)$, $f=-\mathcal A h$ and $Df\in L^2$, we use
\begin{equation}\label{Eq.prof.coercive}
	\|\mathcal U(h)\|^2\le\langle l(f),\mathcal U(h)\rangle+C(f).
\end{equation}
Here $l$ is real linear. In particular the same $l$ can be used for different right hand sides. Its componentwise $L^2$ bounds and the constant $C(f)$ are as follows. Write $j_E=\|\mathcal J_f\|_{2,E}$ for $E=I,I_m,L$ and set
\begin{align*}
	h_i&=\|H(X)f\|_{2,I},& b_i&=\|s^2vf/B_X\|_{2,I},\\
	h_l&=\|H(X)f/D\|_{2,L},& b_l&=\|vf/\sqrt s\|_{2,L},\\
	U_m&=\|(2\pi|H(X)f|+|\mathcal J_f|)/D\|_{2,I_m},\\
	W_m&=\|(2\pi s^2|vf|/B_X+2|\mathcal J_f|)/D\|_{2,I_m}.
\end{align*}
We take
\begin{align}
	C(f)&=4j_I^2+32(j_{I_m}^2+j_L^2)+16\pi|M(f)|^2,\notag\\
	(\|l_j(f)\|_2)_{j=1}^6&\le\left(\frac{2\pi h_i+j_I}{0.1},0,\frac{2\pi b_i+2j_I}{0.05},\frac{U_m}{\sqrt{0.02}},\frac{W_m}{0.2},l_L\right),\label{Eq.prof.l}\\
	l_L&=\frac{2\pi\cdot1.047h_l+\pi b_l+(0.125+2.91/32)j_L}{\sqrt2}.\notag
\end{align}
For a subinterval of $I_m$ the fourth and fifth bounds hold with the corresponding norms restricted to this subinterval.

\medskip
\noindent\textbf{(C) Estimates of a linear perturbation.}
Suppose that $F\in\mathcal K$, $h\in\mathcal X$ and \eqref{Eq.prof.inverse} holds. Write
\begin{align*}
	P&=\|su_T'\|_2,\qquad E^2=P^2+\left\|\sqrt{1+B_X^2/s^2}\Im u_T\right\|_2^2,\\
	\mathfrak y^2&=[u']^2+[B_X\Im u/s^2]^2,\qquad L_* =|\ell|,\qquad D_*=\frac{|\Delta|}{a_Xd}.
\end{align*}
The first estimates we need are
\begin{align}
	10^{12}\left(P,E,\sup_{s\ge\delta}|\Im u_T|\right)&\le(66.13,120.2,25.71),\notag\\
	10^6(\mathfrak y,L_*,D_*,L_*+D_*)&\le(3.406,0.691,0.583,1.054).\label{Eq.prof.energy}
\end{align}
The second estimates concern the change of variables. For these we can replace the right hand sides of \eqref{Eq.prof.energy} by $(68,125,27)$ and $(3.6,0.73,0.62,1.12)$, respectively. The functions $y,g$ in \eqref{Eq.prof.choice} are locally $H^2$ and satisfy
\begin{align}
	|y|&\le4\times10^{-9},\qquad (|S|,|g'|,|g|/s)\le10^{-6}(35,46,2.7),\notag\\
	|y(s)\pm y(\sigma)|&\le74\times10^{-6}|X(s)\pm X(\sigma)|,\label{Eq.prof.geom}\\
	\|S\|_2,\ \|g'\|_2&\le5\times10^{-7},\qquad \|sS\|_2,\ \|sg'\|_2\le1.4\times10^{-9},\notag\\
	\|s\lambda y''/v\|_2,\ \|s\lambda g''\|_2&\le1.3\times10^{-7}.\notag
\end{align}
Furthermore, for $0<\sigma<s\le0.54d$ we use
\begin{align}
	\left(\frac{|n(u)|}{|z|},|u'|,|a(u)'|,\left|\frac{n(u)'}v\right|\right)&\le10^{-6}\iota(s)(9.6,49,49,31.6),\notag\\
	|n(u)(s)-n(u)(\sigma)|&\le65.2\times10^{-6}\iota(s)|z(s)-z(\sigma)|.\label{Eq.prof.neargeom}
\end{align}
We also use $|S|\le15\times10^{-6}$ on $(\delta,\infty)$. In \eqref{Eq.prof.neargeom} and below $n(u)'$ is the derivative of the function $s\mapsto n(u)(s)$.

\begin{proposition}\label{prop:road-linear}
	For this $X$ the map $\mathcal A:\mathcal X\to\mathcal Y$ is an isomorphism. Inequality {\rm (B)} holds, and for every $F\in\mathcal K$ the solution of \eqref{Eq.prof.inverse} satisfies {\rm (C)}.
\end{proposition}

There is a difference between the domain of the operator and that of the inequality in (B). At infinity the former only requires $h,sh'\in L^2$, whereas the latter involves the weight $s^{3/2}$. For a solution, the two arms cancel the leading source term in the integral at large distance. Consequently, for $Df\in L^2$ and $f=-\mathcal A h$ we can improve the decay in two steps,
\begin{equation}\label{Eq.road.decay}
	(h,sh')\in L^2(L)\quad\Longrightarrow\quad s^{3/4}(h,sh')\in L^2(L)\quad\Longrightarrow\quad s^{3/2}(h,sh')\in L^2(L).
\end{equation}
The proof of (B) is given in Section~\ref{sec:B}. Applying it first with $f=0$ gives $u_T'=0$ on all three intervals. The traces agree and the constant vanishes at infinity. We then apply (B) with $f=R+F$. Section~\ref{sec:C} gives the estimates of the displacement and the change of circulation in (C).

\subsection{The nonlinear estimates}

We have to show that the new right hand side in \eqref{Eq.prof.map} satisfies the same fourteen inequalities as $F$. The last of them compares primitives at points on two successive turns. Estimating the two primitive values separately would lose a power of $s$. We keep the difference inside the source integral. Close to the center we also separate out the translation and the dilation in \eqref{Eq.prof.innermost} before expanding the kernel.

\noindent\textbf{(D) Estimates of the remainder.}
For the pair $(F,h)$ in (C), put
\begin{align}
	R_h&=\mathcal R(Y,G),\qquad \mathcal G=F+R_h,\notag\\
	J^\circ(s)&=\mathcal J_F(s)+\frac{2\pi}{s}\int_0^s\sigma\Im(Y'R_h)(\sigma)\dd\sigma,\label{Eq.prof.physical}\\
	M^\circ&=M(F)+\left(\int_0^\infty P_\beta(Y)G'R_h\dd s\right)_\beta.\notag
\end{align}
The estimates needed are
\begin{align}
	N_{1:5}(\mathcal G)&\le(70.57,36.954,43.88,4.282,0.01881),\notag\\
	10^{15}(\|J^\circ\|_2,|M^\circ|)&\le(26.917,2.814),\label{Eq.prof.physbd}\\
	|c_{\mathcal G}|&\le6.5\times10^{-10},\qquad \|\lambda\mathcal G'/v\|_2\le1.39\times10^{-8},\notag\\
	|\mathcal G-c_{\mathcal G}|&\le1.1\times10^{-7}\iota\qquad (s\le1.11d).\notag
\end{align}
Here the last two lines include the existence of the limit $c_{\mathcal G}$ at zero and of the weak derivative on $(0,\infty)$. The first line has a meaning without assuming $\mathcal G\in\mathcal Y$.

\medskip
\noindent\textbf{(E) Estimates after changing the center and the scale.}
For a real parameter $\rho$, put
\[Y_\rho=X+\rho y,\qquad G_\rho=s+\rho g+\rho^2g_2,\qquad b_\rho=1+\rho\ell,\qquad R_\rho=\mathcal R(Y_\rho,G_\rho).\]
Denote by $\widetilde f=f-c_f$ the difference from the value at zero. In particular $c_{R_1}=c_{\mathcal G}-c_F$. For a differentiable function $T$ of $\rho$, write $[T]_{\ge2}=T(1)-T(0)-T'(0)$. Set
\begin{equation}\label{Eq.prof.normalized}
	\mathcal B_2=\left[\frac{\widetilde R_\rho}{b_\rho}\right]_{\ge2},\qquad \mathcal Q_2=\left[\frac{(1+\rho S)\widetilde R_\rho}{b_\rho^2}\right]_{\ge2},\qquad \mathcal P(s)=2\pi\int_0^s\Im(v\mathcal Q_2)\dd\sigma .
\end{equation}
Equivalently in this definition the constant to be subtracted from $R_\rho$ at $\rho=0,1$ is $0,c_{R_1}$, respectively, and its derivative at $\rho=0$ is $-c_F$. Only these three numbers are needed. We use
\begin{align}
	([\mathcal B_2],[\mathcal P/s])&\le10^{-9}(1.61,0.94),\notag\\
	|\mathcal P(s)|&\le6.3\times10^{-8}s\iota(s),\qquad 0<s\le0.56d,\label{Eq.prof.normalbd}\\
	|\mathcal P(s)-\mathcal P(\sigma)|&\le4.13\times10^{-7}(s-\sigma)\iota(s)\notag
\end{align}
for the pairs in the last supremum of \eqref{Eq.prof.N}. The integral in \eqref{Eq.prof.normalized} may first be taken as an improper integral at zero. Finally we use
\begin{equation}\label{Eq.prof.prod}
	[S-\ell]\le16.7\times10^{-6},\qquad [(y-\Delta-\ell z)/z]\le4.7\times10^{-6}.
\end{equation}

The functions in (B)-(E) are not restricted to a grid or to a space of piecewise polynomials. The interval calculations enter their proofs only after bounds for the complementary modes, the principal value at the diagonal and the two unbounded ends are available.

\subsection{The fixed point}

\begin{proposition}\label{prop:road-nonlin}
For every $F\in\mathcal K$ the pair obtained from \eqref{Eq.prof.inverse} and \eqref{Eq.prof.choice} satisfies (D) and (E). Moreover $\Phi(\mathcal K)\subset\mathcal K$.
\end{proposition}
Section~\ref{sec:N} proves (D) and (E) uniformly for $F\in\mathcal K$. These estimates give a map of a convex set into itself. They do not give a contraction estimate for the difference of two images. We equip $\mathcal K$ with the weak topology of $L^2((0,\infty),D^2\dd s;\C)$, considered as a real Hilbert space. Lemma~\ref{Lem.prof.compact} gives compactness of $\mathcal K$ and continuity of $\Phi$ in this topology. Thus $\Phi(F)=F$ for some $F\in\mathcal K$. Since $1+\chi S$ does not vanish, \eqref{Eq.prof.map} gives $\mathcal R(Y,G)=0$. We recover the position in circulation coordinates by setting $Z(G(s))=Y(s)$. The estimates on this change of variable, on the chords and on the two ends give Theorem~\ref{Thm.profExistence} in Section~\ref{sec:solution}.


\section{The reference curve and its residual}\label{sec:ref}

\subsection{The matching equations and the geometry}

\phantomsection\label{Sec.refcurve}

In this section, we prove Proposition~\ref{prop:road-reference}. We first explain how to choose $X$ near zero. A change of $X$ on an interval separated from zero changes the velocity near $c_X$ by a holomorphic function of $X(s)-c_X$. In order that $R(s)=O(s^{25/4})$, we have to keep the constant term and the terms of degrees one to six of this function. This leads to seven complex equations for the coefficients of the correction on the middle interval. We solve them in Proposition~\ref{Prop.seven}. We then estimate the error in the integral over the infinitely many turns and the error made in evaluating the principal value on the remaining intervals.

We write the construction for the positive arm. The negative arm is its reflection in the origin. The leading terms of $X$ near $c_X$ are obtained as follows. We first give a formal calculation. Suppose that the argument of $X-c_X$ varies rapidly while its modulus $r(s)$ varies slowly. By averaging the Cauchy kernel over one turn we obtain
\[\frac1{2\pi}\int_0^{2\pi}\frac{\dd\theta}{w-r\e^{\ii\theta}}=\frac{\mathbf1_{\{|w|>r\}}}{w},\qquad |w|\ne r.\]
Hence the mean contribution of the turns inside $|X(s)-c_X|$ is $s/(2\pi\ii(X(s)-c_X))$. If we put $X-c_X=r\e^{\ii\theta}$, equate the center velocity to the exterior velocity and keep only the above term, then
\[r-sr'=0,\qquad sr\theta'=-\frac{s}{2\pi r}.\]
Thus $r=a_Xs$ and $\theta=B_X/s+\theta_0$ with $2\pi a_X^2B_X=1$. The mean calculation gives neither the velocity of the center nor a solution of the integral equation. The error made by keeping only this term is large compared with the error allowed in the fixed point argument.

For the inner expansion we use the exact data in \nolinkurl{sourceinner_data.json}. We give the interpretation of this table in Subsection~\ref{Sub.srcdata}. There are $18$ terms of positive order in the phase and $675$ terms in the position before the last correction. With the notation
\begin{equation}\label{Eq.refangles}
	\varphi(s)=\sum_{\lambda>0}d_\lambda s^\lambda,\qquad \theta=\frac{B_X}s+\theta_0+\varphi(s),\qquad T=\frac{B_X}s+\varphi(s)-\varphi(\delta),\qquad \beta=-s^2T',
\end{equation}
the finite part of the expansion is
\begin{equation}\label{Eq.refseries}
	X_{\rm a}(s)=c_X+a_Xs\e^{\ii\theta}\sum_{\alpha,m}b_{\alpha m}s^{\alpha-1}\e^{\ii(m-1)\theta}.
\end{equation}
The first term in the sum is 1. The next two terms have $\alpha=\sqrt3$ and $m=3,-1$, respectively. For instance, the first terms in the lists, rounded here for illustration, are
\begin{align*}
	\theta_0&=-72.2989047031\ldots,\\
	\varphi(s)&=0.8331044944\ldots s^{2\sqrt3-3}+3.3979159326\ldots s+\cdots,\\
	a_Xb_{\sqrt3,3}&=-0.0074341655\ldots+0.0051152752\ldots\ii,\\
	a_Xb_{\sqrt3,-1}&=0.0480552010\ldots+0.0330656586\ldots\ii.
\end{align*}
The term of order $s^{2\sqrt3-3}$ must remain in the phase when we compare the derivatives in circulation. All powers in the sum except the first satisfy $\alpha-1\ge\sqrt3-1$.

We add the seventh harmonic in \eqref{Eq.srcV} to \eqref{Eq.refseries} and take $X=V$ for $0<s\le\delta$. To estimate its first two derivatives let $\dot f=s\partial_s f$ at fixed angle and put
\begin{align}
	\rho&=s/B_X,\qquad \beta_0=-1+\rho\dot\varphi,\qquad
	L_{\alpha m}=\alpha\rho+\ii m\beta_0,\qquad Y_{\alpha m}=b_{\alpha m}s^{\alpha-1}\e^{\ii(m-1)\theta},\notag\\
	E_0&=\sum Y_{\alpha m},\qquad V_0=\sum L_{\alpha m}Y_{\alpha m},\notag\\
	\widehat V_1&=\sum\{(L_{\alpha m}-\rho)L_{\alpha m}+\ii m\rho(1+\rho\ddot\varphi)\}Y_{\alpha m}.\label{Eq.refleading}
\end{align}
Direct differentiation gives
\[X_{\rm a}-c_X=a_Xs\e^{\ii\theta}E_0,\qquad sX_{\rm a}'=a_XB_X\e^{\ii\theta}V_0,\qquad s^3X_{\rm a}''=a_XB_X^2\e^{\ii\theta}\widehat V_1.\]
We claim that on $0<s\le\delta$,
\begin{align}
	\left(\frac{|X-X_{\rm a}|}{a_Xs},\frac{s|X'-X_{\rm a}'|}{a_XB_X},
	\frac{s^3|X''-X_{\rm a}''|}{a_XB_X^2}\right)
	&\le\frac{s}{\delta}(5\times10^{-13},4\times10^{-12},3\times10^{-11}).\label{Eq.refseventh}
\end{align}
We verify \eqref{Eq.refseventh} without differentiating an infinite series. In this proof $V$ is precisely the function in \eqref{Eq.srcV}. Write $r=\delta/B_X$. For a fixed $0<s\le\delta$, replace $s$ in $V-X_{\rm a}$ by $s\exp(sh/B_X)$ and divide the result by $a_Xs$. We majorize the first three Taylor coefficients in $h$ in absolute value. Put
\[x=\e^{rh},\qquad D_j=\sum_\lambda|d_\lambda|\delta^\lambda\lambda^jx^\lambda,\qquad A=\frac{x-1}r+D_0-D_0(0),\qquad K=1-rx(D_0+|\varphi(\delta)|).\]
The change of the phase is majorized by $A$ since the coefficients of $(\exp(sh/B_X)-1)B_X/s$ are nondecreasing in $s$. The factor $\ii X_{\rm b}'/(a_X(T+\ii))$ and the factor $L_7/(a_X s)$ in \eqref{Eq.srcV} have majorants
\begin{align*}
	M_1&=\frac1{K-rx}\sum_{\rm b}|b_{\alpha m}|\delta^{\alpha-1}x^{\alpha-1}\e^{|m|A}
	\{\alpha rx+|m|(1+rxD_1)\},\\
	M_2&=\frac1{a_X\delta}\sum_{u,j,\pm}|C_{u,j,\pm}|r^{p_u+j}x^{p_u+j}\e^{7A}K^{-p_u-j},
\end{align*}
respectively. In the first line the sum is over the first $619$ terms. In the second line we may multiply the right hand side by $(s/\delta)^{\sqrt{48}-1}$. This follows from $T=(B_X/s)(1+(s/B_X)(\varphi(s)-\varphi(\delta)))$ and the binomial series with positive coefficients for $(1-y)^{-\gamma}$, $\gamma>0$. If $M=M_1M_2$, the three bounds before multiplication by this last power are
\[M(0)<1.61\times10^{-13},\quad M'(0)<1.29\times10^{-12},\quad M''(0)+rM'(0)<1.04\times10^{-11}.\]
The extra $rM'(0)$ accounts for differentiating the exponential change of variables twice. This proves \eqref{Eq.refseventh}. The calculation is given in \nolinkurl{initial_bounds.py}.

For \eqref{Eq.prof.refexp} we can use the finite sum
\[\sum_{(\alpha,m)\ne(1,1)} b_{\alpha m}s^{\alpha-1}\e^{\ii(m-1)(\vartheta+\varphi(s))}\]
at the independent angle $\vartheta$, plus $(V-X_{\rm a})/(a_Xs\e^{\ii\theta})$ independent of $\vartheta$. Even after taking two logarithmic derivatives of this last term the remaining power is $\sqrt{48}-3>7/10$. All the other terms in the sum have $\alpha-1\ge\sqrt3-1$.
\phantomsection\label{Sec.explicitcurve}

The choice of the approximation outside the interval $(0,\delta)$ has two purposes. We need a small residual on the whole of $(\delta,\infty)$. We must also arrange that the field due to this part of the sheet has seven \emph{prescribed} Taylor coefficients at $c_X$. For instance, if the first coefficient has a small error, $R$ need not tend to zero at the center. No smallness of this error would imply the estimate for $[R/s^2]$ in \eqref{Eq.prof.refbd}. In this section we specify a curve using finite data and seven complex parameters. We solve the equations determining these parameters below. We prescribe four coefficients of a Laurent polynomial at infinity. In particular the values of these four coefficients need not be found by solving equations on a half-line.

Let $V$ be the function used in the definition of $X$ for $0<s\le\delta$, continued to the right of $\delta$ by the same expression. Let
\begin{equation}\label{Eq.XPOL}
	F_\infty(s)=s+\sum_{m=3,5,7,9}l_m s^{-m}.
\end{equation}
We use \nolinkurl{la.json} for the real and imaginary parts of $l_m$. All decimals specifying a coefficient of a polynomial or of \eqref{Eq.XPOL} are exact. For orientation, the values of $10^6 l_m$ to a few significant figures are
\[-902.14-310.75\ii,\quad -5.6770+26.814\ii,\quad -4.3402-1.7608\ii,\quad -0.013537+0.22046\ii.\]
The last two coefficients are exact binary numbers. The precision in \eqref{Eq.XPOL} is important in Subsection~\ref{Sec.prof.compare}.

On $[\delta,4]$ take the $11117$ consecutive intervals $I_i=[a_i,b_i]$ with $559\le i\le11675$ and the corresponding polynomials $p_i$ in the files \nolinkurl{base0.gz}, \nolinkurl{base1.gz} and \nolinkurl{base2.gz}. The file number is the remainder of $i$ on division by three. A row contains $i$, the two rational endpoints and the $49$ complex coefficients of $p_i$ in increasing order. Write $p_i^*(s)=p_i(2t-1)$, $t=(s-a_i)/(b_i-a_i)$. In specifying the data at $4$, use $F_\infty$ in place of $p_{i+1}^*$. Put
\begin{align}
	Z_{00}(s)&=p_i^*(s)+t^2(3-2t)(p_{i+1}^*(b_i)-p_i^*(b_i))\notag\\
	&\quad+(b_i-a_i)t^2(t-1)\big((p_{i+1}^*)'(b_i)-(p_i^*)'(b_i)\big),\qquad s\in I_i.\label{Eq.continuouspoly}
\end{align}
This defines a $C^1$ function on $[\delta,4]$ which we extend by \eqref{Eq.XPOL} for $s>4$. The correction of the derivative has a factor $b_i-a_i$. Without this factor even very accurate position data on small intervals might give a poor approximation of the velocity.

Let $s_0=\delta<s_1<\cdots<s_{7011}=4$ be the nodes in \nolinkurl{exact_nodes52.json}. In \nolinkurl{frozen_c18_p5_step57.npz} take the nodal values $p_j^0$, slopes $p_j^1$ and pairs of coefficients $b_{j0},b_{j1}$, with $p_0^0=0$ added at the beginning. Each real or imaginary part is an exact dyadic rational. The endpoint slopes vanish. On $[s_j,s_{j+1}]$, put $t=(s-s_j)/(s_{j+1}-s_j)$ and let $P$ be the sum of the cubic Hermite interpolant of the nodal values and slopes and
\[t^2(1-t)^2\{b_{j0}+b_{j1}(2t-1)\}.\]
Extend $P$ by zero on $(0,\delta)$ and on $(6,\infty)$ and set
\[P(s)=P(4)\{4(4/s)^3-3(4/s)^4\}(1-10t^3+15t^4-6t^5),\qquad t=(s-4)/2,\quad 4\le s\le6.\]
To remove the jumps of $P''$ at $s_j$, $j>0$, let
\[\chi_9(t)=1-126t^5+420t^6-540t^7+315t^8-70t^9,\qquad 0\le t\le1,\]
extended by $1$ to the left and $0$ to the right. Set $J_j=P''(s_j+)-P''(s_j-)$, $\ell_*=10^{-20}$ and
\begin{equation}\label{Eq.refrepair}
	K_0(s)=\frac12\sum_{j=1}^{7011}J_j(s-s_j)_+^2\chi_9\left(\frac{s-s_j}{\ell_*}-1\right),\qquad P_{\rm sm}=P-K_0 .
\end{equation}
In computing $J_{7011}$ we use $P''(4+)=-3P(4)/4$. Each summand has zero value and first derivative at the corresponding node. Its jump in the second derivative is $J_j$. We will replace the whole curve on a neighborhood of $s_0$, so the term with $j=0$ is unnecessary.

Let $w_0=7\times10^{-8}$, $w_1=10^{-7}$. For $s>\delta$ put
\begin{align}
	e_{\rm J}(s)&=\chi_9\left(\frac{s-\delta-w_0}{w_1-w_0}\right)(V(s)-Z_{00}(s)-P(s)),\label{Eq.realjoin}\\
	X_0(s)&=Z_{00}(s)+P(s)+e_{\rm J}(s).\notag
\end{align}
Here $e_{\rm J}=0$ for $s\ge\delta+w_1$ and $V$ is used only where the cutoff is nonzero. The first positive node satisfies $s_1-\delta>1.58\times10^{-6}$. Thus $X_0-K_0$ agrees with $V$ up to $\delta+w_0$. We have
\begin{equation}\label{Eq.joinprice}
	\|e_{\rm J}\|_\infty\le1.78\times10^{-18},\qquad \|e_{\rm J}'\|_\infty\le1.63\times10^{-10},\qquad \|e_{\rm J}''\|_\infty\le0.025 .
\end{equation}

Here is the interval calculation for \eqref{Eq.joinprice}. The disk $|s-\delta|\le10^{-6}$ is contained in the domains of the principal logarithms of $s$ and $T$ in \eqref{Eq.refangles}. In fact $\Re s>0.00699$ and $\Re T>414$. Substitution of this disk, enclosed by the square with the same center and half side length, in the finite expression for $V$ gives $|V|\le0.24$. The Taylor polynomial of $V$ in $(s-\delta)/w_1$ of degree $120$ can be computed by polynomial multiplication and the usual power series for the exponential and logarithm. For $j=0,1,2$ the contribution of the omitted terms after $j$ derivatives in $s$ is at most
\[0.24\,w_1^{-j}\sum_{m>120}m^j10^{-m}.\]
Even after multiplication by the cutoff the three errors are less than $10^{-90}$. In each of the four intervals meeting $(\delta,\delta+w_1)$ split once more at $\delta+w_0$ if necessary. Divide each resulting interval into $32$ equal parts. Map each part affinely onto $[-1,1]$. In the difference in \eqref{Eq.realjoin} first subtract the coefficients of the three polynomials and then multiply by the cutoff. For each derivative take the sum of the absolute values of the resulting coefficients divided by the corresponding power of the half-length. The two rows below give upper bounds on the part to the left and to the right of $\delta+w_0$, respectively. The files are \nolinkurl{corejet.py} and \nolinkurl{collar.py}.
\[
	\begin{array}{|c|c|c|c|}\hline
& |e_{\rm J}|&|e_{\rm J}'|&|e_{\rm J}''|\\ \hline
(\delta,\delta+w_0)&1.533\times10^{-18}&4.16\times10^{-11}&0.000693\\ \hline
(\delta+w_0,\delta+w_1)&1.772\times10^{-18}&1.629\times10^{-10}&0.02499\\ \hline
\end{array}
\]

For $m>h>0$ denote by $\psi_{m,h}$ the function $(1-((s-m)/h)^2)_+^9$ divided by $h\int_{-1}^1(1-t^2)^9\dd t$. Let $m_1,\ldots,m_7$ be the rational numbers in \nolinkurl{centers.json}. They are close to the following numbers
\[10^{-3}(8.5000,8.4777,8.4556,8.4335,8.4116,8.3898,8.3681).\]
Define
\begin{equation}\label{Eq.refbasis}
	g_j=\psi_{m_j,10^{-6}},\qquad 1\le j\le7.
\end{equation}
The seven functions $g_j$ have disjoint supports. We record the bounds used in the comparisons of curves. Since
\[
 \int_{-1}^1(1-t^2)^9\dd t=\frac{2^{19}(9!)^2}{19!},\qquad
 \max_{|t|\le1}18|t|(1-t^2)^8=\frac{18}{\sqrt {17}}\left(\frac{16}{17}\right)^8,
\]
we have, for $|\xi_j|\le10^{-23}$,
\begin{equation}\label{eq:seven-variation}
 \left\|\sum_j\xi_jg_j\right\|_\infty<1.77\times10^{-17},\qquad
 \left\|\sum_j\xi_jg_j'\right\|_\infty<4.8\times10^{-11}.
\end{equation}
We give the reason for this choice of the centers. The differences between the angles at $m_j$ and $m_1$ are close to $2\pi(j-1)/7$. If the radii were equal and the width of each interval were zero, then, up to the contribution of the other arm, the seven columns in the derivative of the matching equations would be the columns of a discrete Fourier matrix times a diagonal matrix.

The reference curve used below is given by
\begin{equation}\label{Eq.refreplace}
	X(s)=
	\begin{cases}
		V(s),& 0<s\le\delta,\\
		X_0(s)-K_0(s)+\displaystyle\sum_{j=1}^7\xi_j g_j(s),&s>\delta.
	\end{cases}
\end{equation}
The seven complex numbers $\xi_j$ will be determined by the matching equations. We need a bound for the size of the coefficients since the second derivatives of the functions $g_j$ are large.

For later use we distinguish the curve $Z_0=Z_{00}+\sum_j\xi_jg_j$ on $s>\delta$. One can now write the second line of \eqref{Eq.refreplace} as
\[X=Z_0+P_{\rm sm}+e_{\rm J}.\]
The curve on the negative half-line is obtained by odd reflection. On each open half-line it belongs to $H^2_{\loc}$. Indeed all the junctions away from zero have matching values and first derivatives, by \eqref{Eq.continuouspoly}, \eqref{Eq.refrepair} and \eqref{Eq.realjoin}. There are only finitely many junctions. A jump of the second derivative does not matter for this assertion.
\phantomsection\label{Sec.explicitmatch}

Write $r_*=0.001657$. For a curve $W$ defined on $[\delta,\infty)$ and $1\le n\le7$, put
\begin{equation}\label{Eq.sevenint}
	J_n(W)=\frac{r_*^{n+1}}n\int_\delta^\infty\left\{\frac1{(W(s)-c_X)^n}+\frac{(-1)^n}{(W(s)+c_X)^n}\right\}\dd s.
\end{equation}
For $n=1$ we add the two fractions before integrating. Let $J=(J_1,\ldots,J_7)$. To see why the signs in \eqref{Eq.sevenint} occur, expand the contribution from $s\ge\delta$ to the Cauchy integral at the point $c_X+w$. The coefficient of $w^{n-1}$ before division by $2\pi\ii$ is $-nJ_n(W)/r_*^{n+1}$. This calculation also explains the use of seven equations when we need a bound on the residual of order strictly higher than six at the center.

Let $b_n^*$ be the numbers determined by the inner curve in \eqref{Eq.srctarget}. We use the enclosures of these seven numbers in \nolinkurl{sourceinner_targets.json}. It is important for the following argument that the numbers inside these enclosures are the coefficients of the actual inner curve. Choosing their midpoints as the prescribed data in the seven equations would not suffice.

\begin{proposition}\label{Prop.seven}
	There are complex numbers $\xi_1,\ldots,\xi_7$ with $|\xi_j|\le10^{-23}$ such that the curve in \eqref{Eq.refreplace} satisfies
	\begin{equation}\label{Eq.seven}
		J_n(X)=b_n^*,\qquad 1\le n\le7.
	\end{equation}
	The coefficients $\xi_j$ are unique in the indicated polydisk.
\end{proposition}

We first describe the finite calculations needed in the proof. In particular, they require no inversion of the linearization of \eqref{Eq.profile}. Write $U_{nj}=J_n'(X_0)g_j$, where
\begin{equation}\label{Eq.derseven}
	J_n'(X_0)f=-\int_\delta^\infty\left\{\left(\frac{r_*}{X_0-c_X}\right)^{n+1}+(-1)^n\left(\frac{r_*}{X_0+c_X}\right)^{n+1}\right\}f\dd s .
\end{equation}
We use the maximum norm on $\C^7$ and the corresponding operator norm on matrices. The following estimates of $X_0$ are convenient,
\begin{align}
	\min_\pm|X_0\pm c_X|&>0.00159\qquad (s\ge\delta),\notag\\
	\min_\pm|X_0\pm c_X|&>0.00190\qquad \left(s\in\bigcup_j\supp g_j\right).\label{Eq.incominggaps}
\end{align}
The first one follows from the interval test in Subsection~\ref{Sec.refgeo} with all coefficients of the variations set to zero. The second one will follow from the computation of \eqref{Eq.derseven}.

Use interval arithmetic with $224$ bits for the following calculations. For the integral on $[\delta,4]$, divide the intervals in \eqref{Eq.continuouspoly} further at the nodes of $P$ and at $\delta+w_0,\delta+w_1$. Replace $V$ in \eqref{Eq.realjoin} by its Taylor polynomial of degree $120$. By the error estimate following \eqref{Eq.joinprice}, the resulting error in each $J_n(X_0)$ is less than $10^{-95}$. Indeed the zeroth order error before multiplication by the cutoff is at most $0.24\sum_{j>120}10^{-j}$ and the distance to either pole exceeds $0.0015$ throughout the replacement. There is no error of this kind in \eqref{Eq.derseven} since all seven variations vanish on the support of $e_{\rm J}$.

On any of the intervals $[m-h,m+h]$ now under consideration, write $s=m+hx$ and denote the polynomial for $X_0$ by $Q(x)$. Put
\[d_\pm=|Q(0)\pm c_X|,\qquad A(Q,R)=\sum_{j\ge1}|Q_j|R^j,\qquad Q(x)=\sum_{j\ge0}Q_jx^j.\]
Bisect the interval if $A(Q,4)\ge0.64\min d_\pm$. When an interval is accepted, for $|x|\le4$ we can use $|Q(x)\pm c_X|\ge d_\pm-A(Q,4)$. Write $A=A(Q,4)$. Compute powers of the two series $r_*/(Q\pm c_X)$ up to degree $54$. In computing the mean over $-1\le x\le1$, replace $x^j$ by $1/(j+1)$ if $j$ is even and by zero otherwise. By Cauchy's inequality, the error in the contribution to $J_n$ is at most
\[\frac{2hr_*}{3n\cdot4^{54}}\left\{\left(\frac{r_*}{d_--A}\right)^n+\left(\frac{r_*}{d_+-A}\right)^n\right\}.\]

For \eqref{Eq.derseven}, intersect with the support of the corresponding variation, use $0.60$ in place of $0.64$ and require $2h$ to be at most one twelfth of the length of the support. Use degree $57$ after multiplication by the variation $f$. The bound on the error of the integral on this interval becomes
\[\frac{2h\sum_j|f_j|4^j}{3\cdot4^{57}}\left\{\left(\frac{r_*}{d_--A}\right)^{n+1}+\left(\frac{r_*}{d_+-A}\right)^{n+1}\right\}.\]
Here $f_j$ are the coefficients in the variable $x$. At the same time compute the lower bounds $d_\pm-A(Q,1)$ and the upper bounds $\sum_{j\ge k}|f_j|j!/((j-k)!h^k)$ for the derivatives of order $k=0,1,2$. This gives the second estimate of \eqref{Eq.incominggaps}. For the calculation of $J$ on $[\delta,4]$, the total number of subintervals after subdivision is $14004$.

For $s\ge4$ put $t=1/s$ and $L(t)=tX_0(1/t)$. After extracting the factor $r_*^{n+1}/n$ and reversing the limits, the integrands for $n=1$ and $2\le n\le7$ are
\[\frac{2c_X}{L(t)^2-c_X^2t^2},\qquad t^{n-2}\{(L(t)-c_Xt)^{-n}+(-1)^n(L(t)+c_Xt)^{-n}\},\]
respectively. Use the intervals $[0,1/6]$ and $[1/6,1/4]$. On the disks with three times the corresponding half-lengths about their midpoints we have $|t|\le1/3$, $|L(t)-1|+|c_Xt|<0.1$. In fact $L(t)=1+\sum_m l_mt^{m+1}$ on the first interval, and on the second the extra term $tP(1/t)$ is bounded by using $|t|\ge1/12$ and $|P(4)|<2\times10^{-17}$. The two integrands are bounded by $5$. Use degree $93$ with error at most $5/(2\cdot3^{93})$ in the mean. This finishes the calculation of $J(X_0)$.

We give a second computation of the two integrals \eqref{Eq.sevenint} and \eqref{Eq.derseven}. It avoids taking high derivatives of the reciprocals. Suppose that $f$ is holomorphic on $|x|\le R$, $R>1$, and $|f|\le M$ there. If $t_j,w_j$ are the nodes and weights of the $N$ point Gauss-Legendre rule, then
\begin{equation}\label{Eq.seven.gauss}
	\left|\frac12\int_{-1}^1 f(x)\dd x-\frac12\sum_{j=1}^N w_j f(t_j)\right|
	\le\frac{2MR^{-2N}}{1-R^{-1}}.
\end{equation}
Indeed the two means agree on the polynomial of degree $2N-1$ at zero. Each has norm one on the real interval by positivity. Apply Cauchy's inequality to the remaining series and sum.

In \nolinkurl{exterior.py} of r63.4 the polynomial at the junction has degree $112$. On $|s-\delta|\le10^{-6}$ we check $\Re T>414$ and $|V|<0.24$. Thus on the real interval of length $10^{-7}$ the position error is at most $0.24\sum_{j\ge113}10^{-j}<10^{-110}$. The cutoff is between zero and one. The corresponding allowance in each integral is $10^{-90}$, by \eqref{Eq.derseven} with the lower bound $0.0015$. We use $N=30$, $R=4$ and bisect until
\begin{equation}\label{Eq.seven.disk}
	A(Q,4)<0.57d,\qquad d-A(Q,1)>0.00159,\qquad d=\min(d_-,d_+).
\end{equation}
For a column of $U$ we replace $0.00159$ by $0.00190$ and also require $h\le10^{-7}$. Put $q=r_*/(d-A(Q,4))$. The bounds $M$ for \eqref{Eq.seven.gauss}, including the factors in the integrands, are $2r_*q^n/n$ and $2q^{n+1}\sum_l|f_l|4^l$, respectively. Multiplication by $2h$ recovers the integral. Starting with the $14004$ common intervals we use $14027$ intervals for the first calculation and $89$ on the seven supports for the second. For the reciprocal variable $t$ we use endpoints $0,1/12,1/6,5/24,1/4$ and $(R,N,M)=(3,35,5)$ before multiplying by $r_*^{n+1}/n$. The two rational expressions for $L$ are used separately on the two sides of $1/6$. On all four disks $|L-1|+|c_Xt|<0.1$ and $|t|<1$. This proves the required bound on each integrand, including the one with $n=1$.

\begin{proof}[Proof of Proposition~\ref{Prop.seven}]
	Put $b^*=(b_1^*,\ldots,b_7^*)$. The preceding calculations and interval inversion of $U$ give
	\begin{equation}\label{Eq.sevenlinear}
		\|U^{-1}\|_\infty<2.71,\qquad \|U^{-1}(b^*-J(X_0))\|_\infty<8.54\times10^{-24}.
	\end{equation}
	The two bounds here are computed by summing the upper bounds of the absolute values in each row. In the second one we include an extra interval of radius $10^{-35}$ in each real component of $J(X_0)$. We use \nolinkurl{carriers.py}, \nolinkurl{exterior.py} and \nolinkurl{seven.py}. In \nolinkurl{carriers.py} we use only the seven columns corresponding to \eqref{Eq.refbasis}.

	We explain the allowance of $10^{-35}$. By \eqref{Eq.refrepair} and $\max_{j>0}|J_j|<0.020$ for the jumps of $P''$, we have $\|K_0\|_\infty\le4\times10^{-42}$. The supports in \eqref{Eq.refrepair} do not overlap. Denote by $X_\xi$ the right hand side of \eqref{Eq.refreplace}, and write $R_*=10^{-23}$. For $\|\xi\|_\infty\le R_*$ we have
	\[\left\|\sum_{j=1}^7\xi_jg_j\right\|_\infty\le 2.5\times10^6 R_* .\]
	Throughout the segment from $X_\xi$ to $X_\xi+K_0$ both distances in \eqref{Eq.incominggaps} exceed $0.0015$. Since $\supp K_0\subset[\delta,4+2\ell_*]$ has length less than $5$, by \eqref{Eq.derseven} the change in any integral is bounded by $10(r_*/0.0015)^8\|K_0\|_\infty<10^{-35}$.

	The union of the supports of the variations has length $l=1.4\times10^{-5}$. On this set both distances exceed $d_*=0.0018$ throughout the change. A bound on the second derivative of each $J_n$ applied to two variations of sup norm at most one on this set is
	\[\frac{2(n+1)l}{d_*}\left(\frac{r_*}{d_*}\right)^{n+1}\le\frac{16l}{d_*}\left(\frac{r_*}{d_*}\right)^2 .\]
	The last bound is less than $0.106$. It follows by Taylor's formula, first leaving out $K_0$ and then using the extra interval in \eqref{Eq.sevenlinear}, that the map
	\[\xi\mapsto \xi+U^{-1}(b^*-J(X_\xi))\]
	takes the closed ball of radius $R_*$ into itself. In fact the term to be added to the second bound in \eqref{Eq.sevenlinear} is at most
	\[\frac{2.71}2\cdot0.106(2.5\times10^6 R_*)^2<9.1\times10^{-35}.\]
	Similarly, the Lipschitz constant is at most
	\[2.71\cdot0.106\cdot2.5\times10^6(2.5\times10^6R_*+\|K_0\|_\infty)<1.8\times10^{-11}.\]
	In the second calculation we use the enclosures obtained by \eqref{Eq.seven.gauss} and the independent expansion \eqref{Eq.seven.lagrange} below. The program \nolinkurl{match.py} inverts the resulting interval matrix and applies it to the difference, including the allowance for $K_0$. The bounds on the inverse, the image radius and the Lipschitz constant are $2.71$, $8.54\times10^{-24}$ and $1.8\times10^{-11}$, respectively. In either calculation the contraction mapping theorem proves the proposition.
\end{proof}
\phantomsection\label{Sec.refgeo}

We first prove the bounds in (A) which do not involve the residual. In \eqref{Eq.refleading} one has
\begin{align}
	|\varphi|,\ |\dot\varphi|,\ |\ddot\varphi|&<0.2,\qquad sT>2.88,\qquad 2.8<\beta<3,\notag\\
	|E_0-1|&\le0.00771,\qquad |V_0+\ii|\le0.0124,\qquad |\widehat V_1+1|\le0.0213.\label{Eq.refbasic}
\end{align}
For example, to bound $E_0-1$ sum $|b_{\alpha m}|\delta^{\alpha-1}$ over the terms other than $(1,1)$. To bound $\dot E_0$ and $\partial_\theta E_0$ insert $\alpha-1$ and $|m-1|$, respectively. These sums are less than $0.00576$ and $0.01531$. To bound $V_0$ and $\widehat V_1$ one treats the first term separately and for the other terms uses
\[l_{\alpha m}=\alpha\rho+|m|(1+\rho|\dot\varphi|),\qquad l_{\alpha m}(l_{\alpha m}+\rho)+|m|\rho(1+\rho|\ddot\varphi|),\]
respectively, as additional factors with $\rho=\delta/B_X$ and the absolute sums for the two derivatives of the phase. This gives \eqref{Eq.refbasic}. See also the two complex neighborhoods used for these sums in Subsection~\ref{Sec.prof.inner}. It follows from \eqref{Eq.refseventh}-\eqref{Eq.refbasic} that
\begin{equation}\label{Eq.refcoregeometry}
	0.232s\le |z|\le0.237s,\qquad 0.67\le s|v|\le0.70,\qquad s^3|v'|\le2.1.
\end{equation}
Indeed the three factors multiplying the dimensionless quantities are $a_X,a_XB_X,a_XB_X^2$, respectively. For later use we give slightly more precise bounds. By \eqref{Eq.refseventh} the relative error in the leading term of $z$ on $0<s\le h$ is bounded by
\[
 5\times10^{-13}+\sum_{(\alpha,m)\ne(1,1)}|b_{\alpha m}|h^{\alpha-1}
 <\begin{cases}
  0.004612& h=\delta/2,\\
  0.00771&h=\delta .
 \end{cases}
\]
Hence $0.23299<|z|/s<0.2352$ up to $\delta/2$ and $0.2322<|z|/s<0.236$ up to $\delta$. Similarly, $s|v|\le a_X B_X(1+0.0124+4\times10^{-12})<0.69$ on $I$. Moreover,
\[\frac{B_XH(X)}{s^2v}=\frac{z/(a_Xs\e^{\ii\theta})}{sv/(a_XB_X\e^{\ii\theta})} \left(1-\frac z{2X}\right)\{-\ii+(10-6\ii)(X^2-c_X^2)\}.\]
The distance of the right hand side from 1 is less than $0.042$ by the same bounds. This proves $\Re(H(X)/v)>0$ and $|\tau|<0.1$ on $I$.

We next consider points $\sigma<s\le\delta$ of the same argument about $c_X$. Write
\[\log\left(\frac{z}{a_Xs\e^{\ii\theta}}\right)=\log E_0(s,\theta)+e_2(s).\]
By \eqref{Eq.refseventh}, $|se_2'|<10^{-6}$. If $h=\log(s/\sigma)$ and $\omega$ is the distance between the two values of $\theta$ modulo $2\pi$, taking the difference of the arguments gives $\omega\le0.006h+0.016\omega$. Taking real parts in the same comparison gives $|\log(|z(s)|/|z(\sigma)|)-h|<0.01h$. In particular the two points cannot coincide. In addition, $|1+s^2\theta'/B_X|\le0.2s/B_X$. The angular and radial derivative estimates for $\log E_0$ give $|1+s^2(\arg z)'/B_X|<0.02$. For consecutive turns we obtain
\[0.98 B_X\le-s^2\frac{\dd}{\dd s}\arg z(s)\le1.02 B_X,\qquad s/\sigma\le1.016.\]
It follows from $1-\e^{-1.01h}\le1.01(1-\e^{-h})$ and $1-\e^{-0.99h}\ge0.99(1-\e^{-h})$ that
\[0.229(s-\sigma)\le |z(s)-z(\sigma)|\le0.240(s-\sigma).\]
The argument compares the radii at equal angles. Monotonicity of the radius as a function of circulation has not been assumed.

In this subsection we describe one set of polynomial enclosures used in several of the computations below. In particular we verify that the enclosures are valid for every choice of the coefficients $\xi_j$ allowed in Proposition~\ref{Prop.seven}. This permits us to use the same data before and after solving \eqref{Eq.seven}.

Extend $Z_0$ to $(0,\delta]$ by $V$. At $\delta$ we use the appropriate one-sided value of $Z_0$ on each interval. Write $q_0$ for the first rational number in \nolinkurl{endpoints.gz}, $q_0=0.003499883594\ldots$. The file \nolinkurl{cells.bin} contains $11729$ consecutive intervals on $[q_0,32]$, numbered starting from zero. The first $559$ intervals end at $\delta$. The next $11117$ end at $4$ and the last $53$ end at $32$. The endpoints up to $8$ are given in \nolinkurl{endpoints.gz}, and from $8$ to $32$ the interval length is $1/2$.

Let $m,h$ be the midpoint and half-length of an interval. Each row consists of $107$ binary numbers. The first two enclose the interval, the next two give $m$ as a sum with relative error at most $10^{-31}$, and the fifth gives $h$ with relative error at most $1.2\times10^{-16}$. The three entries after a flag are denoted by $e_0,e_1,e_2$. The last $98$ numbers are the real and imaginary parts of $49$ coefficients of a polynomial $Q$ in $x=(s-m)/h$. For flag zero we verify the estimates
\begin{equation}\label{Eq.refcell}
	|Z_0^{(j)}(s)-h^{-j}Q^{(j)}(x)|\le e_j,\qquad 0\le j\le2 .
\end{equation}
For the eight nonzero flags, at indices $1905,1994,2494,2859,3298,11141,11142,11276$, we replace $h^{-j}Q^{(j)}(x)$ by $j!Q_j$, where $Q_j$ is the coefficient of $x^j$. The intervals in this case are very short. The factors $h^{-2}$ would give large errors for the second derivatives.

Here are the details of the verification.
\begin{enumerate}
	\item[(i)] For the first $559$ rows take the Taylor polynomial of $V(m+hx)$ of degree $55$. On the square $|\Re x|,|\Im x|\le4$ we check $\Re s>0$ and $\Re T>400$ and compute an upper bound $M$ of $|V|$. For a polynomial of degree $N-1$ obtained in this way the error after $j$ derivatives in $s$ is at most
	\begin{equation}\label{Eq.refTaylorerr}
		\frac{M j!\binom Nj}{4^Nh^j(1-1/4)^{j+1}},\qquad 0\le j\le2 .
	\end{equation}
	Indeed this follows from Cauchy's inequality and $\binom{N+k}j\le\binom Nj\binom{k+j}j$. Subtract $Q$ before taking absolute values. The sum of the absolute values of the coefficients after differentiation, increased by \eqref{Eq.refTaylorerr} with $N=56$, is compared with $e_j$.

	\item[(ii)] On the middle $11117$ intervals we can subtract $Q$ from \eqref{Eq.continuouspoly} directly, with the modification for the eight flags described above. Each of the narrow supports in \eqref{Eq.refbasis} is a union of consecutive intervals in this list. If one is present, we add the product of $5\times10^{-22}$ and a bound on $|g_k^{(j)}|$. Use the smaller of the sum of the absolute values of the coefficients and the bound obtained from
	\[\left|\frac{\dd^j}{\dd t^j}(1-t^2)^9\right|\le C_j,\qquad |t|\le1,\quad (C_0,C_1,C_2)=(1,18,36).\]
	For $j=2$ differentiate $18(17t^2-1)(1-t^2)^7$ once more to see this inequality.

	\item[(iii)] For the last $53$ intervals use $F_\infty$ in place of $V$ in (i), with $N=58$ and $M=36$. In fact $m-4h>2$, $m+4h<35$ on all these intervals. For each term $l_j s^{-j}$ the coefficient of $x^k$ is $(-1)^k\binom{j+k-1}kh^km^{-j-k}l_j$.
\end{enumerate}
The files for these checks are \nolinkurl{inner_cells.py}, \nolinkurl{test_panels.py} and \nolinkurl{last_cells.py}, respectively. All comparisons in \eqref{Eq.refcell} are made on the intervals including the endpoints. The derivatives at a point of discontinuity are understood as one-sided derivatives.

We also verify \eqref{Eq.refcell} directly from the defining data, using \nolinkurl{model.py}, \nolinkurl{curves.py} and \nolinkurl{cells.py} in r63.4. We first collect the rational coefficients of each radical and each power of $\pi^2$ in \eqref{Eq.srcmonomial}. Conjugation interchanges each $j_n,k_n$ and changes the sign of the terms containing $\ii$. In this way we check the reality of the $18$ phase sums and the identity of the two lists involving the fifth mode before substituting the parameters. The substitutions enclose the $675$ coefficients, including the factor $a_X$, in the intervals of \nolinkurl{native_rows.json}. The derivative used for the last summand in \eqref{Eq.srcV} includes just the first $619$ terms. The two lists of eleven pairs and the prescribed values of $\sigma,\lambda$ are compared separately in \nolinkurl{model.py}. The exact leading pair for the nonintegral power is checked against its two enclosing intervals.

On the inner intervals we take $N=61$ in \eqref{Eq.refTaylorerr}. For the middle intervals we solve for the cubic correction at the right endpoint. In the variable $x$ in \eqref{Eq.refcell}, let $U,V_1$ be the discrepancies of the value and the $x$ derivative, respectively, obtained by subtracting the left polynomial from the next one at their common endpoint. The correction is
\begin{equation}\label{Eq.ref.cubic}
	\frac{(1+x)^2}4\{2U-V_1+(V_1-U)x\}.
\end{equation}
Indeed the value and derivative at $-1$ vanish and those at $1$ are $U,V_1$. Both derivatives in the discrepancy are in the scale of the interval being corrected. At $4$ use the Laurent polynomial for the next piece. For the last $53$ intervals we divide the series by $(m+hx)^j$ and use $N=64$. With $280$ bits the following are upper bounds for the largest ratio of the error to $e_j$ in each group,
\begin{equation}\label{Eq.ref.ratios}
	\begin{array}{c|r|ccc}
	 &\text{number}&j=0&j=1&j=2\\ \hline
	 (q_0,\delta)&559&0.997504&0.992431&0.972983\\
	 (\delta,4),\ \text{zero flag}&11109&0.999992&0.999975&0.997640\\
	 (\delta,4),\ \text{nonzero flag}&8&0.926283&0.784817&0.737301\\
	 (4,32)&53&0.999999999&0.999999997&0.051799
	\end{array}
\end{equation}
These ratios concern the curve specified in \eqref{Eq.refcell}. In particular the second derivative of $K_0$ has to be estimated separately.

To include the other terms of $X$ in the geometric estimates, observe that
\[\|P\|_{L^\infty(\delta,4)}<5.10\times10^{-12},\qquad \|P'\|_{L^\infty(\delta,4)}<7.61\times10^{-8},\qquad \max_{j>0}|J_j|<0.020 .\]
These comparisons follow by summing the absolute values of the coefficients in the variable $(s-s_j)/(s_{j+1}-s_j)$ and by using the one-sided values at the nodes for the last bound. By \eqref{Eq.refrepair} and \eqref{Eq.joinprice}, we can thus use \eqref{Eq.refcell} for $X,v$ with $6\times10^{-12},9\times10^{-8}$ added to $e_0,e_1$, respectively. This remains true for $X_0$ with $\xi_j=0$ in the construction of $Z_0$.

We next prove that the two arms are embedded and disjoint. The part of this assertion in which the two points are on the same arm and both parameters are at most $\delta$ has already been proved by comparing the radii at equal angles. It remains to compare the other points. We include the test since a positive lower bound for $|X'|$ would give only local information.

For an interval $I'$ contained in a row of \eqref{Eq.refcell} let $Z_I,V_I$ be the rectangles for $X,X'$ obtained by evaluating the polynomials by Horner's rule on the whole corresponding interval for $x$ and adding the errors in both coordinates. We also use an interval for $|X-c_X|^2$. For this purpose multiply $Q-c_X$ by the polynomial with conjugate coefficients before interval evaluation. For a nonzero flag use the constant polynomial $Q_0$ instead. If $\eps$ is the componentwise error in the position, add an error of $4\eps(|Z_I-c_X|+ \eps)$ to this interval.

Starting with row $490$, whose left endpoint is $s_*=0.00662302839\ldots$, subdivide until one of the two coordinates of $V_I$ has a strict sign, $\Re Z_I>0.13$, and the following comparisons hold,
\[\Re Z_I<3\quad\hbox{if $I'$ meets $(0,2)$},\qquad \Re V_I>0\quad\hbox{if $I'$ meets $(2,4)$}.\]
On $[\delta,4]$ require also $|X-c_X|^2>0.00159^2$. Put $A_I=H(Z_I)/V_I$. On this latter interval we impose the additional conditions
\begin{align}
	\Re(H(Z_I)\ol{V_I})&>0.1(1+s^2)^{3/2},\quad 1.86s|V_I|^2>1,\quad s|V_I|<(1+s^2)^{3/4},\notag\\
	s|V_I|\left(1+\frac{(\Im A_I)^2}{(\Re A_I)^2}\right)^{1/2}&<1.2(B_X^2+s^2)^{1/2},\qquad s\in I'.\label{Eq.reftest}
\end{align}
We evaluate $P_\beta,P_\beta'$ on the rectangle $Z_I+10^{-9}([-4,4]+\ii[-4,4])$, using $P_\beta(w)=1/(w-\ii\beta)+1/(w+\ii\beta)$ for $\beta>0$, requiring that their moduli be below $16,122$. The same comparison with the rectangle of radius $0.237\delta+4\times10^{-9}$ in each coordinate about $c_X$ gives $8,32$ on $I$. We bisect any interval on which a comparison fails. With $160$ bits we obtain $69$ intervals between $s_*$ and $\delta$ and $11152$ between $\delta$ and $4$. We find
\[\inf_{\delta\le s\le4}s|v|^2>0.53763863,\qquad \sup_{\delta\le s\le4}\frac1{2s|v|^2}<0.929993 .\]

Since $0.237s_*<0.00159$, the part with $0\le s\le s_*$ cannot intersect the part with $\delta\le s\le4$. For the other comparisons we give the recursion in \nolinkurl{embedded.py}. Group consecutive intervals, recording the smallest enclosing intervals, rounded outwards, for $\Re X,\Im X,|X-c_X|^2$. Also record every strict sign of a coordinate of $v$ common to the whole group. Divide a group of $n$ intervals into groups of $\lfloor n/2\rfloor$ and $n-\lfloor n/2\rfloor$ intervals.

\begin{enumerate}
	\item[(i)] To check one group, stop if one coordinate of $v$ has a strict sign. Otherwise check its two subgroups and compare the first subgroup with the second.

	\item[(ii)] To compare two groups in their natural order, stop if any of the three enclosing intervals for one group is disjoint from the corresponding interval for the other group. Also stop if a coordinate of $v$ has a strict sign on the two groups \emph{and on the entire intervening interval}. In the latter case the corresponding coordinate of $X$ is strictly monotone on their convex hull.

	\item[(iii)] If neither test in (ii) applies, divide the group of greater total length, choosing the first in case of equality. If one consists of a single interval, divide the other. Compare the two subgroups separately with the unchanged group, updating the signs on the intervening interval.
\end{enumerate}
Apply (i) to $[\delta,4]$ and compare $[s_*,\delta]$ with $[\delta,4]$. The computation takes $2253$ comparisons in (ii), including $259$ uses of monotonicity, and terminates without having to divide a single interval in (iii). This proves injectivity on $[0,4]$.

For $s\ge4$ use $r=1/s$ and divide $H(X)$ by $s^3$. The resulting expression is
\[\frac{(X/s)^2-r^2c_X^2}{2X/s}\{-\ii r^2+(10-6\ii)((X/s)^2-r^2c_X^2)\}.\]
By \eqref{Eq.XPOL} and the definition of $P_{\rm sm}$ the deviations of $X/s,v$ from 1 are bounded in each coordinate by $7.501\times10^{-6},3\times10^{-5}$, respectively. On the $512$ equal subintervals of $[0,1/4]$ the above formula gives $\Re(H(X)/v)>0$ and the second line of \eqref{Eq.reftest}. The other bounds in (A) for the geometry follow immediately from $s\ge4$. Since $\Re X>3$ for $s\ge4$ and $\Re v>0$ for $s\ge2$, the rest of the arm cannot cause a self-intersection. Finally $\Re X>0.13$ on the whole half-line, which separates the positive arm from the negative one.

\subsection{The principal value on infinitely many turns}

\phantomsection\label{Sec.src}

We give the details of the calculation on $(0,\delta)$. In this calculation there are two different types of terms of the same order. For example, a term proportional to $s^6\e^{6\ii\theta}$ can come from a local calculation on the spiral or from the Taylor expansion of the field due to an arc at a positive distance from the center. The first calculation involves a principal value. In the second calculation one should be careful in moving the endpoint of the arc towards the center. Some of the integrals obtained in this way do not converge, even as oscillatory integrals.

We will first specify the numbers $b_n^*$ in \eqref{Eq.seven} and prove a decomposition of the residual into a holomorphic function of $z$ and a small remainder. The coefficients of orders $0,\ldots,6$ of the holomorphic function vanish by Proposition~\ref{Prop.seven}. For the higher coefficients we use the estimate of the residual for a finite number of turns of the spiral. In particular, we do not need to prescribe the coefficient of order seven in the matching problem.

\phantomsection\label{Sub.srcdata}

In this section we write $a=a_X$, $B=B_X$, $c=c_X$ and $E=\e^{\ii\theta}$. We use \eqref{Eq.refangles} and \eqref{Eq.refseries}. For convenience we give the precise interpretation of the coefficient table \nolinkurl{sourceinner_data.json}. Put
\[\rho_n=\sqrt{n^2-1}-1,\quad 2\le n\le6,\qquad a=\exp(-1634904930699133/2^{50}),\quad B=\frac1{2\pi a^2}.\]
The phase specified by $6029753169233551/2^{44}$ is $\theta(\delta)$. Thus $\theta_0=\theta(\delta)-B/\delta-\varphi(\delta)$. The coordinates of $c$ and the real and imaginary parts of the five numbers $A_n$ are the rational numbers in the entries \texttt{center} and \texttt{modes}. The indices of a monomial, in order, are
\[(j_2,k_2,\ldots,j_6,k_6,l),\qquad d=l+\sum_{n=2}^6(j_n+k_n)\rho_n,\qquad k=\sum_{n=2}^6n(j_n-k_n).\]
The monomial with coefficient $b$ stands for
\begin{equation}\label{Eq.srcmonomial}
	b B^{-l}\prod_{n=2}^6 (A_n/a)^{j_n}(\ol{A_n}/a)^{k_n}s^d E^k .
\end{equation}
Its coefficient is in $\mathbb Q(\sqrt2,\sqrt3,\sqrt5,\sqrt7,\ii)[P]$, $P=\pi^2$. In the table the five digits in the binary expansion of the index of a polynomial, starting with the units digit, indicate which of the five radicals multiply the polynomial. The coefficients of each polynomial are listed in increasing order.

The $18$ rows of \texttt{phase} give the sums in $\varphi$, all with $k=0$. The first $619$ rows of \texttt{shape} give $(X_{\rm b}-c)/(asE)$, including the constant 1. To obtain $(X_{\rm a}-c)/(asE)$ add the last $56$ rows, using the number in \texttt{fifth\_increment} in place of $A_5$ in these last rows. Equivalently, replace $A_5$ by $A_5$ plus this increment in the first $619$ rows. Indeed all the exponents $j_5+k_5$ here are at most one. On collecting terms, the coefficients with $j_5+k_5=1$ in the two lists are identical. The phase does not depend on $A_5$.

We describe the last term of the inner formula. Put $p_{\rm c}=7$, $p_{\rm h}=\sqrt{48}$, $\lambda_{\rm c}=1$, $\lambda_{\rm h}=\lambda$. We take for $\sigma,\lambda$ the exact decimal numbers in \texttt{sigma}, \texttt{lambda}. Use the two lists of real pairs $h_{u,j,\pm}$, $0\le j\le10$, $u={\rm c},{\rm h}$, with initial pairs
\[h_{{\rm c},0}=(0,0),\qquad h_{{\rm h},0}=\left(-\frac12+\frac{\sqrt3}4,\frac12+\frac{\sqrt3}3\right).\]
The remaining pairs are exact decimals. Set
\begin{align}
	C_{u,j,\pm}&=\ii(aB)^6\sigma\lambda_u\ii^j h_{u,j,\pm},\qquad
	L_7=\sum_{u,j}\left(C_{u,j,+}E^7+\ol{C_{u,j,-}}E^{-7}\right)T^{-p_u-j},\notag\\
	V&=X_{\rm a}+\frac{\ii X_{\rm b}'}{a(T+\ii)}L_7.\label{Eq.srcV}
\end{align}
Here the derivative in the prefactor is taken before adding the $56$ terms. Both the conjugation of $\ii^j$ in the second summand and the normalization of the phase affect the matching equations. Only the indicated finite sums occur in $V$.

For the interval calculations we use the enclosures in \nolinkurl{actual_parameters56.json}, \nolinkurl{native_rows.json} and \nolinkurl{certified_seventh_principal48.json}. In the second file the coefficients include the factor $a$. The file \nolinkurl{sourceinner_exact.py} checks the inclusion of the above exact numbers in the enclosures by substitution in \eqref{Eq.srcmonomial} using $384$ bits. It checks the equality for the terms involving $A_5$ in the polynomial ring and the reality of each phase row by conjugation. The decimals for $\sigma$ and $\lambda$ are the centers printed in \nolinkurl{certified_broad_point_parameters50.json} and \nolinkurl{certified_seventh_principal48.json}, respectively. They are fixed numbers throughout this calculation.

Put
\[p=\frac B T,\quad x=\frac Bp,\quad y=\frac p\delta,\quad E(p)=\Omega\e^{\ii x},\qquad \Omega=\exp\big(\ii(\theta_0+\varphi(\delta))\big).\]
Writing $s=s(p)$, we have $s(\delta)=\delta$. Directly from the formula for the phase,
\begin{align}
	s&=\frac p{1-u},\qquad u=-\frac{\varphi(\delta)}B p+
	\sum_\lambda\frac{d_\lambda}B p^{1+\lambda}(1-u)^{-\lambda},\notag\\
	b_0&=\frac1B\sum_\lambda\lambda d_\lambda p^{1+\lambda}(1-u)^{-1-\lambda},\quad
	g=\frac{\dd s}{\dd p}=(1-u)^{-2}(1-b_0)^{-1},\quad
	F=\frac{s}{pg}.\label{Eq.srcu}
\end{align}
In particular $F=(1-u)(1-b_0)$ is the factor in $s\partial_s=Fp\partial_p$. Define $W_0=apE$ and $H$ by $V-c=W_0(1+H)$. Then
\begin{align}
	H_{\rm a}&=\frac u{1-u}+\sum_{(\alpha,m)\ne(1,1)}
	b_{\alpha m}p^{\alpha-1}(1-u)^{-\alpha}E^{m-1},\notag\\
	F_{\rm b}&=\frac{\ii s X_{\rm b}'}{aBE}
	=\sum_{\rm b} b_{\alpha m}s^{\alpha-1} E^{m-1}
	\left(m(1-b_0)+\ii\alpha s/B\right),\notag\\
	H&=H_{\rm a}+\frac{(1-u)F_{\rm b}}{1+\ii p/B}\frac{L_7}{ap}.\label{Eq.srcH}
\end{align}
We use $\sum_{\rm b}$ for the first $619$ summands, including the constant in the position.

All series used below have the form
\[A=\sum_{\beta,k}A_{\beta k}y^\beta E^k .\]
By a degree we mean the exponent $\beta$ of $y$. Write $\Pi_{<D}$ for the projection on degrees less than $D$. For products of functions at two points the degree will be the sum of the two degrees. A majorant $\widehat A$ is obtained from the indicated expression by replacing coefficients by absolute values before summation, setting $E=1$ and using the positive binomial series in each inverse. For example, for $H$ we use the three lines in \eqref{Eq.srcH}, replacing $1-u$ in a numerator by $1+\widehat u$, and $1-b_0$ by $1+\widehat b_0$. We keep the first term of $H_{\rm a}$ as printed. Denote the value at $y=1$ of $\widehat A$ by $|A|_+$.

Here are some useful bounds, with $\mathcal D=y\partial_y$ acting at fixed angle,
\begin{align}
	|u|_+&<0.000517,\quad |b_0|_+<0.000151,\quad |g|_+<1.002,\quad
	|H|_+<0.00824,\notag\\
	\mathcal D\widehat H(1)&<0.00644,\qquad \widehat H(2)<0.015,\qquad \widehat g(2)<1.004.\label{Eq.srcmajor}
\end{align}
For clarity, the scalar calculation of $\widehat u(t)$ starts at zero and iterates the right hand side of the first line of \eqref{Eq.srcu} with positive coefficients and $p=t\delta$. If $U$ is an upper bound on the fortieth iterate, $U+10^{-40}$ is checked to be a supersolution, for $t=1,1+10^{-17},2$. The iterates increase coefficientwise. The least positive degree of an increment in the equation for $u$ is one. Thus each bounded degree projection stabilizes, and the supersolution gives absolute convergence. The same calculation with the signs restored gives the solution $s(p)$ since $-\partial_s T>0$, and the inverse near zero continues to $\delta$. For the derivative in \eqref{Eq.srcmajor} use
\[\mathcal D\widehat H(1)\le (1+h)\frac{\widehat H(1+h)-\widehat H(1)}h,\qquad h=10^{-17}.\]
The factor $1+h$ covers exponents below one. For the lower bound at 1 use the fortieth lower iterate.

All degrees are of the form $l+\sum_{n=2}^6 m_n\rho_n$ with $m_n\in\N\cup\{0\}$, $l\in\Z$. In particular $\sqrt{48}-1=4\rho_2+3$. The integer $l$ can be negative. The first nonzero degree of $H$ is $\sqrt3-1$. Each term of $g$ and $H$ satisfies $|k|\le3\beta$, as is checked first for the individual summands in \eqref{Eq.srcu} and \eqref{Eq.srcH} and then by addition of the indices. For integer degrees we have the stronger inequality $|k|\le\beta$. In fact the five nonconstant radicals $\sqrt3,\sqrt2,\sqrt{15},\sqrt6,\sqrt{35}$ are linearly independent together with 1 over $\mathbb Q$. In a product of integer degree all $m_n$ must vanish in each factor. The ordinary shape terms of this kind have $k=0$ and the particular seventh harmonic starts at degree seven. This observation will exclude logarithms in the following calculation.

\phantomsection\label{Sub.srcmatch}

For an integer $L$ put $\mu=L+1-k$ and $x_0=B/\delta$. We use the following finite part
\begin{equation}\label{Eq.srcJ}
	\mathcal J_{L,\beta,k}=\operatorname{f.p.}\int_0^1 r^{\beta-L-1} E(\delta r)^{-\mu}\dd r .
\end{equation}
When $\mu=0$, it is $1/(\beta-L)$. The denominator does not vanish by the integer degree property. For $\mu\ne0$ we set
\[\mathcal J_{L,\beta,k}=\frac{\e^{-\ii\mu\theta(\delta)}}{\ii\mu x_0} \int_0^\infty \e^{-t}\left(1+\frac t{\ii\mu x_0}\right)^{L-\beta-1}\dd t .\]
Indeed the substitution $v=1/r-1$ followed by rotation of $v$ to the ray $t/(\ii\mu x_0)$ gives this formula first for $\Re\beta>L$. The integral on the rotated ray is entire in $\beta$. This proves agreement by analytic continuation, and for a difference of two upper limits it gives the ordinary integral between them. The same convention will be used with any positive upper limit in the variable $p$. Only finitely many nonintegrable terms occur in the applications with bounded $L$.

For $r_*=0.001657$ and $1\le n\le7$, put
\begin{align}
	b_n^*=\frac{r_*^{n+1}}n\left\{-2\pi\ii\ol c\,\mathbf1_{\{n=1\}}
	-\operatorname{f.p.}\int_0^\delta \frac{g(p)\dd p}{(W_0(1+H))^n}
	-(-1)^n\int_0^\delta\frac{\dd s}{(V+c)^n}\right\}.\label{Eq.srctarget}
\end{align}
In the first integral we expand using \eqref{Eq.srcH} before applying \eqref{Eq.srcJ}. Observe that the sign of the $\ol c$ term is fixed by the sign of $\mathcal B$ in \eqref{Eq.prof.residual}. The integral in \eqref{Eq.sevenint} enters $\mathcal R$ with a plus sign. In particular, with this convention \eqref{Eq.seven} is an identity between finite complex numbers.

We give the interval calculation of these numbers. It is useful to include negative indices in the calculation. If $A^{(L)}=g(1+H)^{-L-1}$, define
\[I_L=\sum_{\beta,k} A^{(L)}_{\beta k}\mathcal J_{L,\beta,k}.\]
The first integral in \eqref{Eq.srctarget} is $\delta(a\delta)^{-n}I_{n-1}$. The second one is
\[\frac\delta{(2c)^n}\sum_{m\ge0}\binom{m+n-1}m\left(-\frac{a\delta}{2c}\right)^m I_{-1-m}.\]
These formulas use the same phase in the two calculations. With $b=a\delta(1+|H|_+)/|2c|<0.004$, the contribution from $m\ge13$ to the second integral is bounded by
\[\frac\delta{|2c|^n}\binom{12+n}{13}\frac{b^{13}}{1-b(13+n)/14},\]
since the integral of $g$ is $\delta$.

In computing $I_L$, $-13\le L\le6$, form $P_j=\Pi_{<D_0}(gH^j)$, $0\le j\le16$, $D_0=12.75$. Form at the same time $\widehat P_j=\Pi_{<D_0}(\widehat g\widehat H^j)$. Multiplication adds the five radical counts, the integer index and the frequency. Each input degree is checked against its radical expression. The degree comparisons for projections are made with intervals. For the implicit function in \eqref{Eq.srcu} we take $13$ iterations starting with the term $-\varphi(\delta)p/B$. No term of degree below $D_0$ can be lost by this rule. With $a_j=\binom{-L-1}j$, the error in using $\sum_{j=0}^{16}a_jP_j$ in $I_L$ is at most
\begin{align}
	&\frac1{D_0-L}\sum_{j=0}^{16}|a_j|
	\left(|g|_+|H|_+^j-\widehat P_j(1)\right)\notag\\
	&\qquad+\mathbf1_{\{L\ge0\}}\frac{|g|_+\binom{17+L}{17}|H|_+^{17}}
	{(17(\sqrt3-1)-L)(1-|H|_+(18+L)/18)} .\label{Eq.srcfiniteerror}
\end{align}
Indeed the omitted terms in the first sum have degree at least $D_0$. Those in the last sum have degree at least $17(\sqrt3-1)$. All their integrals converge absolutely. The subtractions in \eqref{Eq.srcfiniteerror} are made with the majorants of the same expressions, before any cancellation of complex coefficients.

For the remaining finite sum use $1/(\beta-L)$ for $\mu=0$ and otherwise replace the integral on the rotated ray by
\[\sum_{j=0}^{31}\frac{(L-\beta-1)_{\underline j}}{(\ii\mu x_0)^j},\qquad a_{\underline j}=\prod_{l=0}^{j-1}(a-l).\]
The error in $\mathcal J_{L,\beta,k}$ is at most $|(L-\beta-1)_{\underline{32}}|/(|\mu|x_0)^{33}$. In Taylor's integral remainder the power after differentiation is negative and the modulus of the base is at least one. Integration of $t^{32}\e^{-t}$ gives the asserted estimate. Whenever $\beta>L$, one may also use the disk centered at zero of radius $1/(\beta-L)$, as is done for very small terms in the program.

The calculation in \nolinkurl{sourceinner.py} with $224$ bits gives the following approximate values, printed here with fewer digits,
\[
	\begin{array}{|c|r|r|}\hline
n&\Re b_n^*&\Im b_n^*\\ \hline
1& 1.345876867621\,10^{-6}&-3.903493077204\,10^{-6}\\ \hline
2& 4.137002362753\,10^{-8}&-1.990135488109\,10^{-8}\\ \hline
3&-2.673958430962\,10^{-9}&-1.942169793672\,10^{-9}\\ \hline
4& 1.728355121167\,10^{-9}& 5.340299905650\,10^{-10}\\ \hline
5&-1.164391364196\,10^{-9}& 2.388286832679\,10^{-11}\\ \hline
6& 7.672164411022\,10^{-10}&-2.702023056657\,10^{-10}\\ \hline
7&-4.760364767255\,10^{-10}& 3.669288591025\,10^{-10}\\ \hline
\end{array}
\]
For \eqref{Eq.seven} use the intervals in \nolinkurl{sourceinner_targets.json}, including the errors estimated above. The sum of the two radii for each complex number is less than $4.5\times10^{-26}$.

\smallskip
\noindent\emph{Calculation without expanding the inverse function.}
We give a second way of computing $I_L$. The factor $g$ in the integral allows us to use $s$ itself in the coefficient extraction. Write $s=\delta z$, and put
\begin{equation}\label{Eq.seven.change}
	d(z)=\frac{s}{B}(\varphi(s)-\varphi(\delta)),\qquad D(z)=1+d(z),\qquad y=z/D(z).
\end{equation}
For the moment treat $E$ as an independent variable. By \eqref{Eq.srcV} and \eqref{Eq.srcH},
\begin{align}
	1+H&=D(z)(1+Q),\qquad 1+Q=\frac{V-c}{asE},\notag\\
	Q&=\sum_{(\alpha,m)\ne(1,1)}b_{\alpha m}s^{\alpha-1}E^{m-1}
	+\frac{F_{\rm b}L_7}{as(D(z)+\ii s/B)} .\label{Eq.seven.Q}
\end{align}
In $F_{\rm b}$ use $b_0=s\dot\varphi(s)/B$ and in $L_7$ use $T^{-v}=(s/B)^vD(z)^{-v}$. Since $g=\dd z/\dd y$, we have
\begin{equation}\label{Eq.seven.lagrange}
	[y^\beta E^k]A^{(L)}=[z^\beta E^k]D(z)^{\beta-L}(1+Q)^{-L-1}.
\end{equation}
In fact take the coefficient of $y^{-1}\dd y$ in $y^{-\beta-1}A^{(L)}\dd y$ and use \eqref{Eq.seven.change}. The residue is unchanged even for the nonintegral powers here. For $t\ne-1$, $y^t\dd y$ is an exact differential and its expansion has zero residue. For $t=-1$ we have $\dd y/y=\dd z/z-\dd D/D$. All projections onto bounded degrees in this argument are finite since the increments are generated by finitely many strictly positive numbers.

Take $\beta<27/2$. We compute the products $d^iQ^j$ before multiplying their coefficients by $\binom{\beta-L}i\binom{-L-1}j$. The least degrees of $d,Q$ are at least $1,\sqrt3-1$, respectively. Thus $i\le13$, $j\le18$. For the two inverse powers in the last term of \eqref{Eq.seven.Q} it suffices to keep powers through seven of $d$ and $d+\ii s/B$, since the factor $L_7/(as)$ starts at degree at least $\sqrt{48}-1$. We restore the phase $E(p)$ only in \eqref{Eq.srcJ}.

We give the error estimate since taking absolute values after cancellation in \eqref{Eq.seven.lagrange} could lead to an underestimate. Form $\widehat d$ by adding the absolute values of the terms in \eqref{Eq.seven.change}, including the term with $\varphi(\delta)$. In $\widehat Q$ replace $D^{-v}$ by $(1-\widehat d)^{-v}$, the other reciprocal by $(1-\widehat d-s/B)^{-1}$, and take absolute values before adding terms in $F_{\rm b}$ and $L_7$. Set $E=1$ in the majorants. Starting at $1$ iterate $t\mapsto1+\widehat d(t)$ $48$ times and add $10^{-55}$ to an upper endpoint of the result. The resulting number $Y$ satisfies
\begin{equation}\label{Eq.seven.upper}
	1+\widehat d(Y)<Y<1.001,\qquad \widehat d'(Y)<0.002,\qquad \widehat Q(Y)<0.008 .
\end{equation}
Here $1-\widehat d(Y)-\delta Y/B>0$. Define $F_n(q)=(1-q)^{-n}$ for $n>0$ and $F_n(q)=(1+q)^{-n}$ for $n\le0$. For any term from $d^iQ^j$ we have $\beta\ge i$, whence $|\binom{\beta-L}i|\le\binom{\beta+|L|}i$ by comparing factors. A bound for the sum of these positive coefficients over all degrees and frequencies is
\begin{equation}\label{Eq.seven.total}
	\frac{Y^{|L|}}{1-\widehat d'(Y)}F_{L+1}(\widehat Q(Y)).
\end{equation}
To see this let $Z=y(1+\widehat d(Z))$ be the solution obtained by increasing iteration from zero. Then $Z(1)\le Y$. Apply the change of variables in \eqref{Eq.seven.lagrange} to
\[
	Z'(y)(1+\widehat d(Z))^{|L|-1}F_{L+1}(\widehat Q(Z))
	=\frac{(1+\widehat d(Z))^{|L|}}{1-y\widehat d'(Z)}F_{L+1}(\widehat Q(Z)).
\]
The coefficient of degree $\beta$ is the sum with factors $\binom{\beta+|L|}i|\binom{-L-1}j|$ and products $\widehat d^i\widehat Q^j$. The right hand side has positive coefficients also when $L=0$. Evaluating at one gives \eqref{Eq.seven.total} by monotone convergence.

Subtract from \eqref{Eq.seven.total} a lower bound for the sum of the same majorant coefficients of degrees below $27/2$. Dividing the difference by $27/2-L$ bounds the error in $I_L$ since the omitted integrals converge absolutely. For the retained terms with $\mu\ne0$ take $40$ terms on the rotated ray, with error $|(L-\beta-1)_{\underline{40}}|/(|\mu|x_0)^{41}$. A coefficient of modulus below $10^{-36}$ with $\beta>L+0.01$ may instead be charged at its modulus divided by $\beta-L$. For the other arm take $b=a\delta Y(1+\widehat Q(Y))/|2c|<0.004$ in the estimate of the tail starting at $m=13$. The program \nolinkurl{incoming.py} in r63.4 implements this computation for $-13\le L\le6$. In each of the seven resulting enclosures of $b_n^*$ the sum of the two radii is less than $7\times10^{-28}$.

\phantomsection\label{Sec.more.sourceinner}

We derive the part of the Cauchy integral independent of the upper endpoint. Let $0<p<\delta$, $\kappa=\beta-k$. Then
\begin{align}
	\pv\int_0^\delta\frac{(q/\delta)^\beta E(q)^k}{W_0(p)-W_0(q)}\dd q
	&=\frac1a y^\beta E(p)^{k-1}F_\kappa(x)
	-\frac1a\sum_{L\ge0}y^LE(p)^L\mathcal J_{L,\beta,k},\label{Eq.srcpure}\\
	F_\kappa(x)&=\frac1{\kappa+1}+\int_0^\infty\e^{-xt}b_\kappa(t)\dd t,\notag\\
	b_\kappa(t)&=\ii\sum_{f\ge1}\frac1f
	\left\{(1+\ii t/f)^{-f-\kappa-2}-(1-\ii t/f)^{f-\kappa-2}\right\}.\notag
\end{align}
We use this identity for the degrees and frequencies above, also with $(\beta+j,k+j)$ in place of $(\beta,k)$ for nonnegative integers $j$. In particular $\kappa+1$ is nonzero.

To prove \eqref{Eq.srcpure}, expand the kernel in the ratio $W_0(q)/W_0(p)$ on $q<p$ and in the inverse ratio on $q>p$. Use the same number $N$ of terms in each series. We check that this gives the principal value. Take $q=p-h,p+h$, $h>0$, in the two remainders. The two ratios have the common expansion
\[1-\frac{1-\ii x}p h+O_p(h^2).\]
Their $N$-th powers differ by at most $C_pNh^2\e^{-c_pNh}$ for small $h$, and the two Cauchy denominators have opposite first terms. The sum of the two remainders is bounded by $C_p(1+Nh)\e^{-c_pNh}$. Away from $p$ the remainders tend to zero geometrically.

In the integral on $q>p$ take the difference of the finite parts with upper limits $\delta$ and $p$. The former gives the last sum in \eqref{Eq.srcpure}. In all the terms with upper limit $p$ put $q=pr$. After removing the common factor $a^{-1}y^\beta E(p)^{k-1}$, the integrals are
\[\operatorname{f.p.}\int_0^1 r^{\kappa+f}\exp\big(\ii f x(1/r-1)\big)\dd r, \qquad k-N\le f<k+N .\]
The zero frequency gives $1/(\kappa+1)$. For $f>0$ put $1/r-1=\ii t/f$ on the rotated ray. Pairing the result with the term indexed by $-f$ gives the integral in \eqref{Eq.srcpure}. For fixed $\beta,k$, the unpaired terms at the ends tend to zero. Indeed their integrals are $O_{\beta,k}(1/|f|)$ by the rotation formula. For large $L$, $|\mu|\sim L$, so the same argument gives absolute convergence of the last series in \eqref{Eq.srcpure} on compact subsets of $0<y<1$.

We give estimates which also justify summation in the integral for $F_\kappa$. Put $d_1=\kappa+2$, $D_1=|d_1|$. For $|\epsilon|\le1$ define
\[U_\epsilon(t)=(1+\ii\epsilon t)^{-1/\epsilon-d_1}\]
by continuity at zero. Its $j$-th derivative equals
\[(-\ii)^j\prod_{l=0}^{j-1}\big(1+(d_1+l)\epsilon\big) (1+\ii\epsilon t)^{-1/\epsilon-d_1-j}.\]
The modulus of the last factor is bounded by $\exp((D_1+j+1/2)t)$ since $\log(1+r^2)\le |r|$. The $\epsilon$ derivative of its logarithm is bounded by $(D_1+j)t+t^2/2$, using the integral of $\ii/(1+\ii\epsilon v)$ from $0$ to $t$ for $\epsilon^{-1}\log(1+\ii\epsilon t)$. Taking the difference at $\epsilon=1/f,-1/f$ gives
\begin{equation}\label{Eq.srcb}
	|b_\kappa^{(j)}(t)|\le 2\zeta(2)\prod_{l=0}^{j-1}(1+D_1+l) \,\e^{(D_1+j+1/2)t}\big(j+(D_1+j)t+t^2/2\big).
\end{equation}
The same bound applies to the sum of the moduli of the paired terms. We will use \eqref{Eq.srcpure} only with $D_1<45$ and $x>414$. All operations with the Laplace integral below are justified by \eqref{Eq.srcb}.

Let $f_l$ be the coefficients of $F_\kappa$ in increasing powers of $1/x$. Here we mean a finite expansion with remainder. We have $f_0=(\kappa+1)^{-1}$, $f_1=0$. If
\[\prod_{t=0}^{j-1}(v+\kappa+2+t)=\sum_{r=0}^j p_{jr}v^r,\]
then
\begin{equation}\label{Eq.srczeta}
	f_{j+1}=b_\kappa^{(j)}(0)=
	2\ii(-\ii)^j\sum_{\substack{0\le r\le j\\j-r\ {\rm odd}}}p_{jr}\zeta(j+1-r),\qquad j\ge1 .
\end{equation}
In particular only even positive arguments of $\zeta$ occur.
\phantomsection\label{Sub.lowcancel}

We give the algebraic verification of a cancellation used in choosing the approximation. In this computation we distinguish a power of $p$ from a Fourier frequency in the fast angle. Differentiating with respect to the position of a point of the spiral does not, in general, decrease the order in $p$ in the same manner as differentiation on a straight line.

Write $\Pi$ for the projection onto powers $p^\beta$ with $\beta<25/4$. The following calculation is in the algebra of finite sums with multiplication followed by $\Pi$. Denote by $\mathcal F$ the linear operator which multiplies a monomial $p^\beta E^k$ by
\[\sum_{l=0}^6 f_l(\beta-k)(p/B)^l ,\]
followed by $\Pi$. Coefficients $f_l$ are as in \eqref{Eq.srczeta}. Define $\mathcal D_j$, for $j\in\Z$, by multiplication on the same monomial by
\[k+j-1+\frac{\beta-k+1}{1-\ii x}.\]
The fraction is expanded in powers of $1/x$ before projection. In fact if $P=p^\beta E^k$, then
\[\frac1{W_0'}\frac{\dd}{\dd p}\left(W_0^j E^{-1}P\right) =W_0^{j-1}E^{-1}\left(k+j-1+\frac{\beta-k+1}{1-\ii x}\right)P .\]
In particular $\mathcal D_j$ does not decrease the degree. Use the convention that the product of no such operators is the identity.

Let $\mathcal T$ be the projection of $E\ol{V-c-sV'}/(aB)$, where $V'$ is the derivative in $s$. Write $D_1(p^\beta E^k)=\beta p^\beta E^k$, $D_2(p^\beta E^k)=k p^\beta E^k$. Then
\begin{align}
	\mathcal T&=\Pi\left[\frac pB(1+\ol H)-F\left\{\frac pB(1+\ol H+D_1\ol H)+\ii(1+\ol H-D_2\ol H)\right\}\right],\notag\\
	\mathcal L&=\sum_{n=0}^8\sum_{j=0}^n\frac{(-1)^j}{j!(n-j)!}
	\Pi\left[H^{n-j}\mathcal D_{j-n+1}\cdots\mathcal D_j\mathcal F(gH^j)\right].\label{Eq.srcformal}
\end{align}
The second expression is obtained by expanding the Cauchy kernel in powers of the change in the chord. Indeed, the term of degree $n$ in this change is
\[\frac{(-1)^n(W_0(p)H(p)-W_0(q)H(q))^n}{(W_0(p)-W_0(q))^{n+1}} .\]
In the binomial expansion fix the exponent $j$ of the change at $q$. The factor $W_0(q)^j$ adds $j$ to both $\beta$ and $k$ and hence does not change $\kappa$ in \eqref{Eq.srcpure}. For the part independent of the outer endpoint we use the first term of \eqref{Eq.srcpure} and differentiate $n$ times with respect to $W_0(p)$ before multiplying by $(W_0(p)H(p))^{n-j}$. The two signs $(-1)^n$ cancel. The smallest degree in $H$ is $\sqrt3-1$, with $9(\sqrt3-1)>25/4$, so that only the terms in \eqref{Eq.srcformal} enter this coefficient calculation.

\begin{lemma}\label{Lem.srcformal}
	For the data in Subsection~\ref{Sub.srcdata}, the finite sums in \eqref{Eq.srcformal} satisfy
	\begin{equation}\label{Eq.srccancel}
		\mathcal T+\ii\mathcal L=0 .
	\end{equation}
\end{lemma}

\begin{proof}
	First leave out $L_7$ in \eqref{Eq.srcH}. Regard $-\varphi(\delta)$ as an indeterminate of degree zero which occurs with a factor $p/B$ in $u$. Use all five complex amplitudes and their conjugates as independent indeterminates. The equivalence of the two prescriptions of $A_5$ in Subsection~\ref{Sub.srcdata} allows us to use only the first $619$ rows. We describe the finite operations for checking the identity in \nolinkurl{sourceinner_exact.py}.

	Start with $u=-\varphi(\delta)p/B$, and substitute in the right hand side of \eqref{Eq.srcu} seven times. The order of the difference after each substitution increases by at least one. To compute $(1-u)^{-\alpha}$, start with the coefficient $1$ and multiply the coefficient of $u^j$ by $(\alpha+j)/(j+1)$ to obtain that of $u^{j+1}$. Apply the same rule to $b_0$ and compute $g,F,H_{\rm a}$. The numbers of distinct monomials in the projections of $H_{\rm a}^j$, $0\le j\le8$, are
	\[1,\quad776,\quad764,\quad670,\quad517,\quad328,\quad164,\quad69,\quad17.\]
	For each $j$, first apply $\mathcal F$ to $\Pi(gH_{\rm a}^j)$. At steps $n=0,\ldots,8$ multiply the current sum by $(-1)^jH_{\rm a}^{n-j}/(j!(n-j)!)$ and add to $\mathcal L$ if $n\ge j$. For $n<8$ replace the current sum by its image under $\mathcal D_{j-n}$. For $\mathcal T$ use conjugation, interchanging $j_m,k_m$ in \eqref{Eq.srcmonomial}. Addition in \eqref{Eq.srccancel} gives the zero polynomial for every index. All coefficients are computed exactly. In particular the only zeta values in these operations are $P/6,P^2/90,P^3/945$ with $P=\pi^2$. In multiplying two products of radicals, replace each repeated radical by its square and keep each of the remaining radicals once. The comparisons of degrees are made separately with enclosing intervals.

	One can also verify the cancellation directly in the variable $s$. This avoids the successive substitutions for $u$. We use $z=s/\delta$, $y=p/\delta$ and $D,Q$ as in \eqref{Eq.seven.change} and \eqref{Eq.seven.Q}, still omitting $L_7$. Put $J=D-zD'=1-b_0$. Then $\dd y/\dd z=J/D^2$. The residue calculation in \eqref{Eq.seven.lagrange} gives
	\begin{align}
		[y^\beta E^k](1+H_{\rm a})&=[z^\beta E^k]JD^\beta(1+Q),\notag\\
		[y^\beta E^k]gH_{\rm a}^j&=[z^\beta E^k]D^{\beta+1}\big(D(1+Q)-1\big)^j.\label{Eq.direct.coeffs}
	\end{align}
	In the second identity the Jacobian cancels $g$. For the transport term differentiate $asE(1+Q)$ in $s$. Since $s^2\theta'(s)/B=-J$, we obtain
	\begin{equation}\label{Eq.direct.transport}
		[y^\beta E^k]\mathcal T=[z^\beta E^k]JD^{\beta-1}
		\left\{-\frac sB D_1\ol Q-\ii J(1+\ol Q-D_2\ol Q)\right\}.
	\end{equation}
	Here $D_1$ acts on the powers of $z$ with the angle fixed, and $D_2$ acts on $E$. We keep the amplitudes and $-\varphi(\delta)$ independent as before. In \eqref{Eq.direct.coeffs} the projected inputs $gH_{\rm a}^j$ have $51$ terms for $j=0$ and the same numbers as in the preceding list for $1\le j\le8$. To carry out each differentiation use
	\[
		(1+\ii p/B)\mathcal D_m(p^\beta E^k)=\big(k+m-1+\ii(\beta+m)p/B\big)p^\beta E^k .
	\]
	Divide in increasing powers of $p/B$, keeping all other indices fixed. Collect equal powers of $H_{\rm a}$ in \eqref{Eq.srcformal} before evaluating the resulting polynomial by successive multiplication by $H_{\rm a}$. The two sums $\mathcal T$ and $\ii\mathcal L$ have the same $769$ nonzero monomial indices, with opposite coefficients. In \nolinkurl{cancellation.py} of r63.4 we compare these coefficients as rational numbers for each power of $P$ and each product of distinct radicals. To test a degree, enclose $\sqrt{n^2-1}$ between the consecutive multiples of $10^{-28}$ obtained by taking the integer square root of $10^{56}(n^2-1)$.

	For $L_7$, only the term of degree $b=\sqrt{48}-1$ in the normalized position can occur. Indeed $b+\sqrt3-1>25/4$ and $h_{{\rm c},0}=0$. Its two frequencies are $7,-7$. Writing $h_+,h_-$ for the two entries in $h_{{\rm h},0}$, the remaining coefficients vanish by
	\[-\frac{b+1}{b-6}h_++6h_-=0,\qquad -\frac{b+1}{b+8}h_--8h_+=0 .\]
	These equalities follow by substitution of the values in Subsection~\ref{Sub.srcdata}.
\end{proof}

The projection in Lemma~\ref{Lem.srcformal} is essential to the statement. In using this formal calculation to estimate the residual one also needs estimates of the omitted terms of the principal value and its derivative, uniform in the number of turns. These estimates do not follow from the equality of the finite sums.
\phantomsection\label{Sec.refcore}

We collect here the estimates of $R$ on the inner part of the curve that are used in the proof of Theorem~\ref{Thm.profExistence}. We distinguish the estimates on a compact set from those needed on an infinite number of turns. Put $r_1=0.0028$, $r_2=0.0048$ and $\nu=25/4$. We use
\begin{equation}\label{Eq.refsmall}
	|R(s)|\le 2.88\times10^{-11}(s/r_1)^\nu,\qquad 0<s\le r_1,
\end{equation}
and the following four bounds
\begin{equation}\label{Eq.refbands}
	10^{12}\left(\|R\|_{2,(0,\delta)},\|R\|_{2,(\delta,0.01)},\|R\|_{2,(0.01,0.02)},\|R\|_{2,(0.02,0.04)}\right) \le (1.221,3.469,4.244,6.205).
\end{equation}
The first bound follows by integrating the real principal value estimate at zero and summing the intervals through the junction. We give these sums in Subsection~\ref{Sub.iv.bands}. Adding the four squares in \eqref{Eq.refbands} gives $\|R\|_{2,(0,0.04)}<8.369\times10^{-12}$. We use $8.5\times10^{-12}$ in the following estimate. By \eqref{Eq.refsmall},
\[[R/s^2]^2\le d\left(\frac{(2.88\times10^{-11})^2}{(2\nu-5)r_1^5} +\frac{(8.5\times10^{-12})^2}{r_1^6}\right)<(2.93\times10^{-5})^2 .\]

In Propositions~\ref{Prop.rem} and \ref{Prop.refdiff} we estimate $R$ and $R'$ at the center in terms of estimates on compact intervals. The calculation of the seven coefficients in \eqref{Eq.seven} alone does not imply the bound for $R$.

\phantomsection\label{Sub.refturn}

We give a sufficient condition for the estimate on $(0,r_1)$ which also gives the two pointwise bounds in \eqref{Eq.prof.compsmall}. One difficulty is that the cancellation at the center only concerns the powers of $z$ up to order six. For example, in estimating the coefficient of $z^7$ by absolute values of the integrals one loses seven powers of the distance to the center. We will estimate a polynomial in $z$ by using the equation on one complete turn of the spiral.

Put $s_0=0.0038$, $s_1=0.00409$, $r=0.0025$. We use estimates for the comparison curve on $[s_0,s_1]$. We spell them out since we will not use any estimate of $R$ to the left of $s_0$ in obtaining these two bounds.

\begin{lemma}\label{Lem.refturn}
	Suppose that $R$ on $[s_0,s_1]$ is the sum of a function of modulus at most $2.18\times10^{-11}$ and a function of $L^2$ norm at most $9.7\times10^{-14}$. Suppose in addition that for $0<s\le s_1$,
	\begin{equation}\label{Eq.refrem}
		R(s)=\sum_{n=7}^{76}b_n z(s)^n+G(s),\qquad
		|G(s)|\le1.6\times10^{-11}(s/r_2)^\nu+10^{-13}(s/s_1)^{77}.
	\end{equation}
	Then \eqref{Eq.refsmall} holds. Moreover, for $0<s\le r$,
	\begin{equation}\label{Eq.refprimitive}
		|R(s)|\le1.4\times10^{-11}(s/r)^\nu,\qquad
		|\mathcal J_R(s)|\le\frac{2\pi\cdot0.72}{1+\nu}\cdot0.224\times10^{-9}(s/r_2)^\nu .
	\end{equation}
\end{lemma}

\begin{proof}
	We have $2.9<-s^2\theta'(s)<2.91$ by \eqref{Eq.refbasic}. On $[s_0,s_1]$ we also have
	\[\left|\frac{z}{a_Xs\e^{\ii\theta}}-1\right|<0.00521 .\]
	For this estimate repeat the calculation of $E_0$ in Subsection~\ref{Sec.refgeo} with $0.00412$ in place of $\delta$, including the correction in \eqref{Eq.srcV}. The calculation is given in \nolinkurl{sourceinner_geometry.py}. Since $2.9(1/s_0-1/s_1)>16\pi$, we can find eight consecutive turns in the interval. On at least one of them the second function in the hypothesis has norm at most
	\[9.7\times10^{-14}\left(\frac{2.91}{16\pi s_0^2}\right)^{1/2}<6.15\times10^{-12}\]
	in $L^2(\dd\theta/(2\pi))$. In the rest of the proof we use this measure on this turn.

	Take $s_*$ to be the harmonic mean of the two endpoints of this turn. By integration of $-\theta'$ we have $|s/s_*-1|\le\pi s_1/2.9$. Write $z=a_Xs_*\e^{\ii\theta}(1+h)$, so that $\|h\|_\infty<0.0097$. Put
	\[P(w)=\sum_{n=7}^{76}b_n w^n,\qquad B_n=b_n(a_Xs_*)^n,\qquad L=(1-0.0097)^{-41}.\]
	We claim that
	\begin{equation}\label{Eq.refturncoef}
		\left(\sum_{n=7}^{76}|B_n|^2\right)^{1/2}\le\frac L{2-L}\|P(z)\|_2 .
	\end{equation}
	Indeed, after dividing $P(z)$ by $(1+h)^{41}$, the difference from $\sum_nB_n\e^{\ii n\theta}$ is
	\[\sum_{j\ge1}h^j\sum_{n=7}^{76}\binom{n-41}j B_n\e^{\ii n\theta}.\]
	Since $-34\le n-41\le35$, the absolute value of the binomial coefficient is at most $\binom{40+j}j$. By Parseval's identity the norm of the difference is at most $(L-1)(\sum_n|B_n|^2)^{1/2}$. This proves \eqref{Eq.refturncoef}. The division by $(1+h)^{41}$ is useful here since $(1+0.0097)^{76}>2$.

	Using \eqref{Eq.refrem} on the chosen turn we obtain
	\[\left(\sum_n|B_n|^2\right)^{1/2}\le \frac{10^{-12}L}{2-L}\left(21.8+6.15+16(s_1/r_2)^\nu+0.1\right)<1.02\times10^{-10}.\]
	For $0<s\le r_1$ put
	\[t=\frac{0.237s}{0.234s_0},\qquad M(s)=1.02\times10^{-10}\frac{t^7}{\sqrt{1-t^2}}.\]
	Since $a_X>0.234$ and $|z|\le0.237s$, the Cauchy-Schwarz inequality gives $\sum_n|b_n z^n|\le M(s)$. Now $s^{-\nu}M(s)$ is increasing. At $s=r_1$ the sum of $M(s)$ and the upper bound in \eqref{Eq.refrem} is less than $2.1\times10^{-11}$. At $s=r$ it is less than $9\times10^{-12}$. This proves the bounds on $R$.

	Let $\Phi$ be the primitive of $P$ vanishing at zero. We have $|\Phi(z(s))|\le0.237s M(s)/8$. Since $v=z'$, we obtain
	\[\left|\frac1s\int_0^s\sigma v(\sigma)P(z(\sigma))\dd\sigma\right|=\left|\Phi(z(s))-\frac1s\int_0^s\Phi(z(\sigma))\dd\sigma\right|\le\frac{2\cdot0.237s M(s)}8.\]
	For $G$ we use $s|v|\le0.70$ and integrate the two powers in \eqref{Eq.refrem}. In particular, for $0<s\le r$,
	\[\frac{1+\nu}{2\pi\cdot0.72}|\mathcal J_R(s)|\le\frac{(1+\nu)0.474sM(s)}{8\cdot0.72}+1.6\times10^{-11}(s/r_2)^\nu+10^{-13}(s/s_1)^{77}.\]
	After division by $(s/r_2)^\nu$ we can take $s=r$ on the right hand side. This proves \eqref{Eq.refprimitive}.
\end{proof}

The hypothesis \eqref{Eq.refrem} concerns the principal value for the actual curve. In particular, in applying this lemma one must estimate the difference between that principal value and the calculation with the projections in Lemma~\ref{Lem.srcformal}. The choice of the turn and the estimate \eqref{Eq.refturncoef} do not require enclosures of any of the $70$ coefficients $b_n$.
\phantomsection\label{Sec.refremainder}

We prove the estimate \eqref{Eq.refrem} for the reference curve. The argument below concerns $R$ itself. The estimate of $R'$ requires a separate argument. We keep the notation in Subsection~\ref{Sec.src}. In this section $D_0=10.45$, $\nu=25/4$, $b=0.69$, $t=p/\delta$ and $u=q/\delta$ for a source point $q$. In particular $u$ here is independent of the unknown in \eqref{Eq.srcu}. Write
\[W(t)=tE(\delta t),\qquad w(t)=W(t)(1+H(\delta t)),\qquad z(s)=a\delta w(t),\qquad x_0=B/\delta.\]
We shall take $0<t\le b$. By \eqref{Eq.srcmajor}, $s\le0.0048$ implies $t/b\le s/0.0048$. In formulas with arguments $t,u$ below we write $g(u),H(u)$ for $g(\delta u),H(\delta u)$.

In the principal value
\begin{equation}\label{Eq.remI}
	I(t)=\pv\int_0^1\frac{g(u)}{w(t)-w(u)}\dd u
\end{equation}
we expand with respect to $H$. In making a projection we assign degree zero to the ratio $W(t)/W(u)$. Each occurrence of a term of $H$ or $g$ has its original degree, irrespective of its argument. Put
\[D(t,u)=\frac{W(t)H(t)-W(u)H(u)}{W(t)-W(u)},\qquad N(t,u)=g(u)\sum_{n\ge0}(-D(t,u))^n.\]
For a single term in $H$ with coefficient one, degree $\beta$ and frequency $k$, the corresponding term in $D$ has modulus at most $(2+4\beta)\max(t,u)^\beta$. Indeed, for $0\le l\le1$, $|\xi|=1$, we have
\[|1-l^{1+\beta}\xi^{k+1}|\le |1-l\xi|+l(1-l^\beta)+l^{1+\beta}|1-\xi^k|\le(2+4\beta)|1-l\xi|,\]
where we used $|k|\le3\beta$ and $\sqrt l\,|1-\xi|\le|1-l\xi|$.

For a positive series $A=\sum A_\beta t^\beta$ denote by $[A]_{\ge D_0}$ the sum of its coefficients of degree at least $D_0$. With the majorants of Subsection~\ref{Sec.src} put
\[\mathcal L=(2+4t\partial_t)\widehat H,\qquad
 M(l)=\left[\frac{\widehat g}{1-l-(1+l)\widehat H}\right]_{\ge D_0}.\]
The numerical bounds used in this section are
\begin{align}
	\widehat g(2)&<1.004,\qquad \widehat H(2)<0.015,\qquad \mathcal L(1)<0.043,\notag\\
	\left[\frac{\widehat g}{1-\mathcal L}\right]_{\ge D_0}&<3.2\times10^{-14},\qquad M(1/2)<2.1\times10^{-16},\qquad M(b)<9.6\times10^{-15}.\label{Eq.remtails}
\end{align}
Here and below the calculations with nonnegative coefficients are given in \nolinkurl{sourceinner_bound.py}. For each of the last three bounds take the value at 1 and subtract the sum of the coefficients of degree less than $D_0$. In the geometric series only powers up to $14$ can contribute to the latter sum since $15(\sqrt3-1)>D_0$. For the derivative of $\widehat H$ use the difference quotient at $1,1+10^{-17}$ multiplied by $1+10^{-17}$ as an upper bound. Indeed each power $t^\beta$ with $\beta>0$ satisfies this estimate.

Denote by $N_>$ the part of $N$ of degree at least $D_0$. In particular $|N_>(t,u)|\le3.2\times10^{-14}\max(t,u)^{D_0}$. Put $m=\min(2t,1)$.

\begin{lemma}\label{Lem.remnear}
	We have
	\begin{equation}\label{Eq.remnear}
		\left|\pv\int_0^m\frac{N_>(t,u)}{W(t)-W(u)}\dd u\right|\le3.84\times10^{-13}(t/b)^\nu .
	\end{equation}
\end{lemma}

\begin{proof}
	Put $\epsilon=10^{-28}(\delta t)^2t^{10}$. On $|t-u|\ge\epsilon t$ we use $|W(t)-W(u)|\ge|t-u|$. Subtracting $t^{D_0}$ from $u^{D_0}$ for $u>t$ bounds this part by
	\[3.2\times10^{-14}t^{D_0}\left(2\log(1/\epsilon)+\int_1^2\frac{l^{11}-1}{l-1}\dd l\right)
	=3.2\times10^{-14}t^{D_0}\left(2\log(1/\epsilon)+\sum_{j=1}^{11}\frac{2^j-1}j\right).\]
	After division by $(t/b)^\nu$ the right hand side is increasing and is less than $3.83\times10^{-13}$ at $t=b$.

	On $|t-u|<\epsilon t$ put $x=x_0/t$. We have $|W'|\ge0.99x$, $|W''|\le2x^2/t$ and $|(W(t)-W(u))/(t-u)|\ge x/2$ by the mean value estimate for the derivative. We give a rough estimate of the derivative of the numerator. For the monomial $W(u)u^\beta E(\delta u)^k$ the first and second derivatives are at most $4(1+4\beta)x$ and $20(1+4\beta)^2 x^2/t$, respectively, by direct differentiation. Since $(1+4\beta)^2\le100\cdot2^\beta$, the sums of the bounds after multiplication by the absolute coefficients of $H$ are at most $6x$ and $30x^2/t$. Write the numerator and denominator of $D$ divided by $t-u$ as averages of derivatives. Differentiation of their quotient gives an absolute sum at most $200x/t$ for $\partial_u D$. Similarly the absolute sum for $g'$ is at most $500x/t$. By $\mathcal L(1)<0.043$ we can differentiate the geometric series, also after the projection. In particular
	\[\left|\partial_u\left(\frac{(t-u)N_>(t,u)}{W(t)-W(u)}\right)\right|\le10^6 x/t.\]
	Subtract its primitive factor $(t-u)N_>/(W(t)-W(u))$ at $u=t$ before dividing by $t-u$. The contribution is at most $2\cdot10^6 x\epsilon<10^{-23}(t/b)^\nu$, which proves \eqref{Eq.remnear}.
\end{proof}

We next take account of the lower endpoint of the exterior integral. A term in the expansion of $w(t)^L g(u)(1+H(u))^{-L-1}$ carries the prefactor $W(t)^L$ of degree zero in the projection. We denote its two other degrees at $t,u$ by $\alpha,\beta$, respectively. Write $\Pi_>$ for the projection on $\alpha+\beta\ge D_0$. The integral with factor $W(u)^{-L-1}$ uses the finite part \eqref{Eq.srcJ}.

\begin{lemma}\label{Lem.remfar}
	We have
	\begin{align*}
		\left|\int_m^1\frac{N_>}{W(t)-W(u)}\dd u
		+\sum_{L=0}^6\operatorname{f.p.}\int_0^1
		\frac{\Pi_>\{w(t)^L g(u)(1+H(u))^{-L-1}\}}{W(u)^{L+1}}\dd u\right|
		\le1.58\,10^{-12}(t/b)^\nu .
	\end{align*}
\end{lemma}

\begin{proof}
	The sum of the absolute majorants of the coefficients with $\alpha+\beta\ge D_0$, weighted by $l^L$, is at most $M(l)$. This follows by summing $(1+\widehat H)^L\widehat g/(1-\widehat H)^{L+1}$ with weights $l^L$. If $m<1$, on $[m,1]$ expand in $w(t)/w(u)$, whose modulus is less than $0.51$. The terms of orders $0\le L\le6$ cancel. The two expansions give the same projection, as one sees by first expanding in the two variables $H(t),H(u)$ for fixed $W(t),W(u)$. All the expansions converge absolutely on this interval. For $L\ge7$ the majorant of the integral, after removing $2^{-L}$ and the coefficient, is bounded by
	\[\int_{2t}^1(2t/u)^L u^{\alpha+\beta}\frac{\dd u}u\le\frac{(2t)^\nu}{7-\nu} .\]

	On $(0,m)$ each moment with $L\le6$ has modulus at most $1000m^{\beta-L}$ before multiplication by its coefficient. For $\beta\ge D_0$ this follows by integration. For $\beta<D_0$ and zero phase use $|\beta-L|>0.001$ whenever $\beta\ne L$. This last comparison is made on the degrees of $\Pi_{<D_0}(\widehat g/(1-\mathcal L))$. The case $\beta=L$ is excluded by $|k|\le\beta$ for integer degrees and $k=L+1$. For nonzero phase the rotated integral gives the result directly since $x_0/m>414$. Now
	\[t^{L+\alpha}m^{\beta-L}\le2^{-L}(2t)^\nu\]
	for $m=2t$ by the degree condition and for $m=1$ by $L\le6<\nu$. Adding the two bounds gives $(1000+1/(7-\nu))M(1/2)(2t)^\nu$. This proves the lemma.
\end{proof}

Write $I_<$ for the integral of $(N-N_>)/(W(t)-W(u))$ in \eqref{Eq.remI}. We split $I_<$ using \eqref{Eq.srcpure}. More precisely, in each term of degree less than $D_0$ we use first the binomial expansion in the numerator of $D^n$ and then \eqref{Eq.srcpure}, with $n$ derivatives in $W(t)$ divided by $(-1)^n n!$. Denote by $I_{\rm loc}$ the sum of the terms coming from $F_\kappa$, including all the derivatives of this function.

These operations on the principal value can be justified as follows. On a compact subinterval of $0<t<1$ use the constant term of the integral with $|u-t|<\epsilon$ deleted. The integral of the Laurent expansion at the pole gives an expansion in powers of $\epsilon$ with differentiable coefficients. When differentiating in $t$, the two moving endpoints contribute the difference of the two values at $t\pm\epsilon$. Its constant term is zero. Thus the constant term commutes with differentiation, and the usual rule for the derivative of the Cauchy kernel applies. Before the binomial expansion the pole is simple. At the other endpoint the finite part in \eqref{Eq.srcJ} is taken only after applying \eqref{Eq.srcpure}. In particular it is independent of the deletion at the moving pole.

For a monomial of $gH^j$ of degree $\beta$ and frequency $k$, the local integral before differentiation is proportional to $t^\beta E^{k-1}W(t)^j F_{\beta-k}(x)$, where $x=x_0/t$. When taking $n$ derivatives the factors $W(t)^{j-n}$ left over cancel with the remaining powers in the numerator. The endpoint part is
\begin{equation}\label{Eq.remendpoint}
	I_<-I_{\rm loc}=-\sum_{L\ge0}\operatorname{f.p.}\int_0^1
	\frac{(1-\Pi_>)\{w(t)^L g(u)(1+H(u))^{-L-1}\}}{W(u)^{L+1}}\dd u .
\end{equation}
Indeed, this identity follows by differentiating the powers of $W(t)$ in \eqref{Eq.srcpure}, or by expanding the two factors $(1+H(t))^L,(1+H(u))^{-L-1}$. Termwise differentiation is justified on compact subintervals by geometric convergence. In bounding a coefficient of degree less than $D_0$ we have $|\mathcal J_{L,\beta,k}|\le1000$ also for $L>6$. For zero phase the same degree test applies through $L=11$, and for $L>11$ we have $\beta<10.45$. For nonzero phase use the rotated integral if $L\le76$. For $L>76$ use $|k|\le3\beta$ so that $|\mu|\ge L-31$ in that integral.

\begin{lemma}\label{Lem.remlocal}
	For $0<t\le b$ we have
	\begin{equation}\label{Eq.remlocal}
		\left|\frac{E\ol{V-c-sV'}}{aB}+\ii E I_{\rm loc}\right|\le(3.6+5.1)\times10^{-12}(t/b)^\nu .
	\end{equation}
\end{lemma}

\begin{proof}
	The terms of degree less than $\nu$ sum to zero by Lemma~\ref{Lem.srcformal}. To bound the terms of the first summand which remain, take absolute majorants in the first line of \eqref{Eq.srcformal}, using $1+3\beta$ for $1+|k|$ and $\beta$ for a radial derivative on the term of degree $\beta$. Use $1+\widehat u,1+\widehat b_0$ for the two factors of $F$ in \eqref{Eq.srcu}. If $A$ is the resulting positive series, a sufficient bound is
	\[b^{D_0}[A]_{\ge D_0}+\sum_{\nu\le\beta<D_0} A_\beta b^\beta <3.6\times10^{-12}.\]
	In the first term take the full sum at 1 and subtract the terms below $D_0$ as in \eqref{Eq.remtails}. There is no term of degree $\nu$ since an integer degree is the only rational degree.

	We give the calculation for the second summand. Put $X_*=x_0/b$, $z_* =1/X_*$ and $\kappa=\beta-k$. We keep the coefficients $f_0,\ldots,f_8$ of $F_\kappa$. For the error use integration by parts eight times and \eqref{Eq.srcb}. On the complex disk of radius 16 about $x\ge X_*$ an upper bound is $e_0(t/b)^9$, where, with $D_1=|\kappa+2|$ and $Q=X_*-16-D_1-8-1/2$,
	\[e_0=2\zeta(2)\prod_{l=0}^7(1+D_1+l)
	\frac{8+9(D_1+8)/Q+45/Q^2}{Q^9}.\]
	Indeed, the factor before the integral of $b_\kappa^{(8)}$ is the inverse eighth power of the argument, and $x-16-D_1-8-1/2\ge Qb/t$. This bound is used with $\beta<D_0$, $|k|\le3\beta$.

	For clarity we describe the recurrence for the derivatives. At step $n$ factor out $t^\beta E^{k-1} W^{j-n}$, and write the rational part as a polynomial in $\ii/x$ divided by $(1+\ii/x)^{2n}$. Put $\lambda=\beta+j-n$, $m=k+j-n-1$. In passing to step $n+1$ each numerator monomial of degree $l$ is multiplied by
	\[m+(m+\lambda+l)\ii/x+(\lambda+l-2n)(\ii/x)^2.\]
	This follows by dividing the $t$ derivative by $W'$. For the error, shrink the disk by one and use Cauchy's estimate for the derivative in $x$. With $T=X_*-16$ the recurrence is
	\[e_{n+1}=\frac{|m|+|\lambda|/T+1}{1-1/T}e_n.\]
	Only $n\le14$ is needed. Take absolute values in the numerator recurrence starting with $|f_l|$, and use $(1-v)^{-2n}$ in the denominator, with $v=1/x$. Write $B_{nj}(\beta,k;l)$ for the sum at $v=z_*$ of the terms of degree at least $l$ of this majorant. Thus $B_{nj}(\beta,k;0)$ is obtained by evaluation of a rational function. To get the other sums subtract the first $l$ coefficients with their powers of $z_*$.

	Write $a_{\beta k}$ for the coefficients of $gH^j$ and $h_\alpha$ for the coefficients of $\widehat H^{n-j}$, with $n,j$ understood. Use all $0\le j\le n\le14$, $\beta+\alpha<D_0$, and put $l=\max(0,\lceil\nu-\alpha-\beta\rceil)$. Summing the bounds gives
	\begin{align*}
		\sum_{n,j,\beta,k,\alpha}\frac{|a_{\beta k}|h_\alpha b^{\beta+\alpha}}{j!(n-j)!}
		B_{nj}(\beta,k;l)&<5.057\times10^{-12},\\
		\sum_{n,j,\beta,k,\alpha}\frac{|a_{\beta k}|h_\alpha b^{\beta+\alpha}}{j!(n-j)!}e_n&<1.04\times10^{-17}.
	\end{align*}
	These are the two sums at the end of \nolinkurl{sourceinner_bound.py}. In a second summation one can avoid subtracting the low powers from the rational majorant. For $n,l\ge1$, use
	\begin{equation}\label{eq:positive-tail}
	 (1-v)^{2n}\sum_{i\ge l}\binom{2n+i-1}i v^i
	 =\sum_{i=l}^{2n+l-1}\binom{2n+l-1}i v^i(1-v)^{2n+l-1-i}.
	\end{equation}
	The derivatives of both sides are $l\binom{2n+l-1}l v^{l-1}(1-v)^{2n-1}$ and both vanish at zero. Apply this identity to each numerator monomial after reducing $l$ by its degree. If the reduced degree is nonpositive use the full sum, and if $n=0$ keep just the numerator. Starting with $g,H$ and forming the products in the exponent and frequency variables, \nolinkurl{extras/canonical_check.py} gives upper bounds $5.056193\times10^{-12}$ and $1.035125\times10^{-17}$, respectively. For each fixed $\beta,k$ the summation in $\alpha$ can be made using the partial sums of $h_\alpha b^\alpha$ in increasing order of $\alpha$. In the first sum each retained power has degree at least $\nu$ and in the second the factor $(t/b)^9$ suffices. This proves \eqref{Eq.remlocal}.
\end{proof}

We now compare the endpoint terms with a single holomorphic function of $z$. It is important to remove the projection on the \emph{target} in doing so. The remaining projection on the source will stay in the definition of the coefficients.

\begin{proposition}\label{Prop.rem}
	For the reference curve \eqref{Eq.refreplace}, with the seven parameters fixed by Proposition~\ref{Prop.seven}, \eqref{Eq.refrem} holds.
\end{proposition}

\begin{proof}
	By \eqref{Eq.seven} and \eqref{Eq.srctarget} the first seven full moments, together with the contribution from the rest of the sheet, cancel the constant $\ol c$ in the residual and all the powers of $z$ from 1 to 6. For the inner part of the positive arm we have so far included in \eqref{Eq.remendpoint} only the projection of these moments. The cost of using the full moments is estimated by Lemmas~\ref{Lem.remnear} and \ref{Lem.remfar}, including the contribution of $N_>$.

	For $L\ge7$ replace $(1-\Pi_>)$ in \eqref{Eq.remendpoint} by projection on the source degrees $\beta<D_0$ alone. This gives
	\[-\sum_{L\ge7}w(t)^L\sum_{\beta<D_0,k} A^{(L)}_{\beta k}\mathcal J_{L,\beta,k}.\]
	The error in this replacement is bounded by $1000M(b)(t/b)^\nu$, since $L\ge7>\nu$ and the extra terms have total degree at least $D_0$. After division by $2\pi a$ in the velocity, the sum of the errors estimated so far, including \eqref{Eq.remlocal}, is at most
	\[
		0.681\left(0.384+1.58+9.6+3.6+5.1\right)10^{-12}(t/b)^\nu
		<1.6\times10^{-11}(s/r_2)^\nu ,
	\]
	where we used $1/(2\pi a)=aB<0.681$. The remaining terms are holomorphic in $z$ near the origin.

	We give the estimate of the tail of the holomorphic function. Put $w_1=0.237s_1$ and $U(l)=l^{77}/(1-l)$. Before division by $2\pi$ the sum from $L=77$ onwards from the inner part of the positive arm is bounded by
	\[\frac{1000\cdot1.002}{0.234\cdot0.991} U\left(\frac{w_1}{0.234\delta\cdot0.991}\right)(s/s_1)^{77}.\]
	Indeed we can sum the majorant coefficients of $\widehat g/(1-\widehat H)^{L+1}$ at 1. On $[\delta,4]$, we use $|X-c|>\min(0.22s,0.022)$, and on $[0,4]$ we use $|X+c|>0.31$. For the former bound on each of the $11117$ intervals use the position disks in \eqref{Eq.refcell} enlarged by $6\times10^{-12}$, subdividing the intervals by bisection until one of the two lower bounds holds. Together with the check on $|X+c|$ this uses $12214$ subintervals in \nolinkurl{sourceinner_geometry.py}. For $s\le\delta$ use \eqref{Eq.refcoregeometry} for the opposite arm. For $s\ge4$ we have $|X\pm c|>0.9s$. Hence the contribution of the remaining arcs, with $(s/s_1)^{77}$ omitted, is at most
	\[\frac1{0.22\cdot77} U\left(\frac{w_1}{0.22\delta}\right)
	+\frac4{0.022}U\left(\frac{w_1}{0.022}\right)+\frac4{0.31}U\left(\frac{w_1}{0.31}\right)
	+\frac2{0.9}U\left(\frac{w_1}{3.6}\right).\]
	The sum of the two bounds divided by $2\pi$ is less than $10^{-13}$. Keeping the coefficients of $z^7,\ldots,z^{76}$ proves \eqref{Eq.refrem}.
\end{proof}

Thus the pointwise estimates in Lemma~\ref{Lem.refturn} follow from the two bounds on $[s_0,s_1]$. For those bounds use $Ae$ and $R-Ae$ in \eqref{Eq.prof.disccheck} and \eqref{Eq.prof.comparefinite}, respectively. In particular the smallness of the primitive in \eqref{Eq.refprimitive} need not be checked by an integration through infinitely many turns.
\phantomsection\label{Sec.refdiff}

We next estimate $R'$ without differentiating the error in the expansion of the principal value. The distance between two adjacent turns at $X(s)$ is of order $s^2$. Since $|X'|$ is of order $1/s$, keeping the sources fixed in the Cauchy integral gives a neighborhood in the $s$ variable of size $s^3$. We first show how to obtain a neighborhood of size $s^2$ when $s/\delta$ is bounded away from one.

Put $\delta_e=\delta+7\times10^{-8}$. We recall that $X=V$ for $s\le\delta_e$. In the expression for $V$ write
\[V(y)-c_X=a_X y\e^{\ii\theta(y)} A(y,\theta(y)).\]
The two arguments of $A$ are independent. We use the branches in the right half-plane for $y,T(y)$, and conjugate a holomorphic function $f$ on the real axis by using $\ol{f(\ol y)}$ in its extension. For $0<|y|\le0.0081$, $|\arg y|\le0.01$, $|\Im\theta|\le h$ we use the following bounds. Write $\dot A=y\partial_y A$ at fixed angle.
\begin{equation}\label{Eq.refstrips}
	\begin{array}{|c|c|c|c|c|c|c|}\hline
h&|A-1|&|A_\theta|&|A_{\theta\theta}|&|\dot A|&|\dot A_\theta|&|\ddot A|\\ \hline
0.10&0.011&0.021&0.042&0.008&0.016&0.0061\\ \hline
0.27&0.015&0.030&0.059&0.011&0.022&0.0084\\ \hline
0.62&0.030&0.060&0.120&0.023&0.045&0.017\\ \hline
\end{array}
\end{equation}
Also $|\varphi|\le0.15$, $|\dot\varphi|\le0.069$ and $|\ddot\varphi|\le0.047$. For \eqref{Eq.refseries} insert the factors $\e^{|m-1|h}$ in the calculation of \eqref{Eq.refbasic}. For the last term of \eqref{Eq.srcV} enlarge the two radii by $0.01$ in $\log y,\theta$, respectively, before taking derivatives by Cauchy's inequality. For example, on the enlarged region one can replace $|yT|$ from below by $B_X-|y|(\widehat\varphi(|y|)+|\varphi(\delta)|)$ and $|y(T+\ii)|$ by the same expression minus $|y|$. In estimating $T^{-\alpha}$ the powers are real. The last summand in $A$ before differentiation has modulus less than $10^{-10}$ there. These are the sums in \nolinkurl{sourceinner_geometry.py}.

For a direct differentiation of the seventh term let $r=0.0081$, $u=r\e^t$ and write $\widehat\varphi(u)=\sum_\lambda |d_\lambda|u^\lambda$. To bound the derivatives with respect to $\log y$, take the coefficients through degree two in $t$ and multiply the coefficient of degree $j$ by $j!$. For instance, put $D_1=(u/B_X)(\widehat\varphi(u)+|\varphi(\delta)|)$. For a term in $L_7$ with power $v=7+j$ or $v=\sqrt{48}+j$, use the majorant
\begin{equation}\label{Eq.strip.major}
	\frac{u^{v-1}\e^{7h}}{a_X B_X^v(1-D_1)^v(1-D_1-u/B_X)}
\end{equation}
times the modulus of its coefficient and the majorant of $F_{\rm b}$ in \eqref{Eq.srcH}. In the latter use $|m|(1+u\dot{\widehat\varphi}(u)/B_X)+\alpha u/B_X$ for the expression in parentheses. A derivative of order $k$ in the independent angle costs at most $(|m-1|+7)^k$ for the product. Since $D_1(0)+r/B_X<1$, the binomial expansions and their first two derivatives converge absolutely at zero. This proves the rule for the majorants. The program \nolinkurl{strips.py} checks all eighteen bounds in \eqref{Eq.refstrips} by this calculation.

We will also use
\begin{equation}\label{Eq.refrealclose}
	|X'(y)-V'(y)|<6\times10^{-6},\qquad \delta_e\le y\le0.008 .
\end{equation}
For this inequality compare the derivative of $Q$ in \eqref{Eq.refcell} with the derivative of the Taylor polynomial of $V$ of degree $14$ at the midpoint. On $|y-m|\le10^{-5}$ we have $|\Im\theta|\le0.62$ and $|V-c_X|<0.005$ by \eqref{Eq.refstrips}. Thus we can use $0.005$ for the Cauchy bound of the nonconstant coefficients. Add $2(e_1+9\times10^{-8})$ for the velocity errors. The maximum of the resulting bounds on the $388$ intervals is less than $3.63\times10^{-6}$. Here we have included the three intervals nearest $\delta$, even though only $385$ intervals have intersection of positive length with $[\delta_e,0.008]$. The last right endpoint is the dyadic number $1152921504606847/2^{57}$, slightly larger than $0.008$. For a second computation in \nolinkurl{close.py} we use degree $21$ on each of these $388$ intervals. With $t=h/10^{-5}<0.21$, a direct bound $M$ for $|V-c_X|$ on the square of half side $10^{-5}$ gives an error at most $22Mt^{22}/(h(1-t)^2)$ in the derivative. The same comparison with $3.63\times10^{-6}$ holds. The program also bisects the intervals of \eqref{Eq.refcell} on $[\delta,4]$ for the estimates of both distances $|X\pm c_X|$ used in the calculation of the exterior coefficients.

\begin{lemma}\label{Lem.refdisc}
	The function $R$ has a holomorphic extension to $|\zeta-s|<D(s)$ with modulus at most $10^4(1+|\log s|)$, where either of the following radii can be used,
	\begin{align}
		D(s)&=0.09s^2(1-s/\delta),\qquad 0<s\le0.00676,\notag\\
		D(s)&=\min\{0.44s^3,0.6(\delta_e-s)\},\qquad 0.00674\le s\le\delta+1.6\times10^{-8}.\label{Eq.refdisc}
	\end{align}
	For $s\ge0.0029$ the bound on the modulus can be replaced by $10^4$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{Lem.refdisc} for the first radius]
	First let $s\le0.00676$. For $0<y\le\delta$ put
	\[\lambda=\frac1\zeta-\frac1s,\qquad l(y)=\frac{1/y-1/\delta}{1/s-1/\delta},\qquad
	U(y)=\frac y{1+\lambda y\psi(l(y))},\qquad \psi(l)=1-(1-l)_+^2.\]
	Use $U(y)=y$ for $y>\delta$. We have $|\lambda|\le0.091(1-s/\delta)$, $U(s)=\zeta$, $U(\delta)=\delta$. For real $\zeta$ the change of variable on $[0,\delta]$ is increasing and preserves the principal value since $U'$ is Lipschitz near $s$ and $|U'(s)-1|<0.002$. For complex $\zeta$ we use the same parametrized integral, with factor $U'(y)$. We verify the separation of the two positions in this integral.

	For $0<y\le0.008$ set $d_0=|s-y|/\max(s,y)$, $\omega=\dist(\theta(s)-\theta(y),2\pi\Z)$ and
	\[G(y)=\frac{U(y)}y\e^{\ii(\theta(U(y))-\theta(y))}A(U(y),\theta(U(y))).\]
	Write $\Theta_y=\theta(U(y))-\theta(y)$ and $\psi_y=\psi(l(y))$ up to $\delta$ and $\psi_y=0$ afterwards. We have $|\lambda(1-\psi_y)|\le0.091 d_0$. Indeed, on $[s,\delta]$ use $(1-l)^2\le1-l$, and on $[\delta,0.008]$ use $1-s/\delta\le d_0$. Consequently
	\begin{align*}
		|\log(U(y)/y)|&<0.0008,\qquad |\log(U(y)/y)-\log(U(s)/s)|\le0.0016d_0,\\
		|\Theta_y|&<0.27,\qquad |\Theta_y-\Theta_s|\le0.266d_0+0.0001|\log(y/s)|.
	\end{align*}
	The last estimate follows by integrating $\dot\varphi$ along the two logarithmic segments and using the bound for $\ddot\varphi$. By \eqref{Eq.refstrips}, taking the shorter angular interval in the difference of $\log A$, we obtain
	\[0.74<|G|<1.35,\qquad
	|\log G(y)-\log G(s)|\le0.29d_0+0.015|\log(y/s)|+0.032\omega .\]
	We take $\log G$ to be the sum of the logarithms of the three factors of $G$. Put
	\[d_1=|s\e^{\ii\theta(s)}-y\e^{\ii\theta(y)}|/\max(s,y).\]
	Then $d_0\le d_1$, $(1-d_0)|\log(y/s)|\le d_1$ and $(1-d_0)\omega\le\pi d_1/2$. Subtract the two positions, putting the difference of $G$ at the smaller radius. Using
	\[0.234\{0.74-1.35(0.29+0.015+0.032\pi/2)\}>0.06\]
	and \eqref{Eq.refrealclose} we obtain
	\[|V(\zeta)-X(U(y))|\ge0.05|s-y|,\qquad 0<y\le0.008.\]
	For $y\le\delta$ we mean $X(U(y))=V(U(y))$. For $0.008\le y\le4$ use $|X(y)-c_X|\ge0.00176$ and
	\[|V(\zeta)-c_X|\le0.235s\cdot1.001\cdot1.015\exp(0.265(1-s/\delta)+0.0001)<0.00165.\]
	The right hand side before the last inequality is increasing in $s$. The opposite arm is separated by more than $0.30$ up to $4$, by the same estimates and the bounds in Proposition~\ref{Prop.rem}.

	For completeness, near the diagonal use $|y-s|<10^{-6}s^2$. There $|U'-1|\le0.01$, $|U''|\le100/s^2$ on either side of $s$. These follow by differentiation, using $1-s/\delta>0.034$. From \eqref{Eq.refstrips} and $\theta'=-B_X/y^2+\varphi'$ we have $|s(V\circ U)'(s)|>0.4$ and $s^3|(V\circ U)''(y)|<200$. Thus after subtracting $1/(V'(\zeta)(s-y))$ the integrand is bounded by $10^4/s$. The remainder of the integral on $[0,0.008]$ is bounded by $80\log(1/(10^{-6}s^2))$, since $|U'|\le2$ throughout. On $[0.008,0.1]$ use the gap $0.00011$, on $[0.1,4]$ use $|X(y)-c_X|\ge0.022$ and on $[4,\infty)$ add both arms before integration. The sum of the last two kernels is bounded by $2/y^2$. These estimates give the asserted bounds, including the factor $1/(2\pi)$ and the two terms outside the integral. They also justify holomorphy by dominated convergence on compact subsets.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{Lem.refdisc} for the second radius]
	Put $H=\min(0.03s^2,\delta_e-s)$. For $|\zeta-s|\le0.03s^2$ the change in the angle has modulus less than $0.09$. On this disk $s^3|V''(\zeta)|\le2.6$ and $0.66\le s|V'(s)|\le0.71$. For example, for the second derivative the terms after factoring out $a_X\e^{\ii\theta}/y$ are
	\[\dot A+\ddot A+2(\ii\dot A+\dot A_\theta)y\theta'
	+(\ii A+A_\theta)(2y\theta'+y^2\theta'')+(-A+2\ii A_\theta+A_{\theta\theta})(y\theta')^2.\]
	Use $2y\theta'+y^2\theta''=\dot\varphi+\ddot\varphi$ and the first row in \eqref{Eq.refstrips}. On the smaller disk of radius $D(s)$, therefore,
	\[|V(\zeta)-V(s)|\le0.72 D(s)/s .\]
	On $[s-H,s+H]$, subtract $1/(V'(\zeta)(\zeta-y))$ from the integrand. The difference is holomorphic and bounded by $10/s$, since the quotient of chords differs from $V'(s)$ by at most $0.078/s$. The subtracted integral is continued by
	\[\frac1{V'(\zeta)}\log\frac{H+\zeta-s}{H-\zeta+s} ,\]
	with logarithm zero at the center. Here $D(s)\le0.6H$.

	For $H\le |y-s|\le0.03s^2$ we have $|X(y)-X(s)|\ge0.60|y-s|/s$ by the same derivative bounds and \eqref{Eq.refrealclose}. For the rest of $0<y<0.008$, put $\omega_0=|\theta(y)-\theta(s)|$. On this real interval we can use
	\[|V(y)-V(s)|\ge0.221|y\e^{\ii\theta(y)}-s\e^{\ii\theta(s)}| .\]
	Indeed, subtract the factors $A$ at the smaller radius as above, using $0.234(1-0.011-0.008-0.021\pi/2)>0.221$. If $\omega_0\le5.3$ and $|y-s|\ge0.03s^2$, then $0.98<y/s<1.02$ and $\omega_0>0.085$. The lower bound on the right is greater than $0.017s$. If $\omega_0>5.3$, then $|y-s|\ge5.3s^2/(2.91+5.3s)>1.79s^2$. We now subtract $0.72D(s)/s$ and the error from \eqref{Eq.refrealclose}. This gives
	\[|X(y)-V(\zeta)|\ge0.04|y-s|,\qquad |y-s|\ge H,\quad 0<y<0.008.\]
	In this calculation the comparison error is at most $6\times10^{-6}|y-s|$, since it vanishes through $\delta_e$. The part with $y\ge0.008$ is treated as before, using $|V(\zeta)-c_X|<0.00168$.

	We have $H\ge5.4\times10^{-8}$ throughout this range of $s$. Integrating the above bounds as in the proof for the first radius gives $|R(\zeta)|\le10^4$.
\end{proof}

We give first the estimate used for the second part of the interval. The use of the integral of the square in this estimate is important. Replacing it by a supremum on a neighboring disk would give a much larger bound.

\begin{lemma}\label{Lem.refBern}
	Let $0<a_1<a_2$ and $h,D>0$. Suppose $f$ is holomorphic and $|f|\le10^4$ on the complex $D$ neighborhood of $[a_1-2h,a_2+2h]$. Put $U=\int_{a_1-2h}^{a_2+2h}|f|^2\dd s$, $\xi=\exp(-\operatorname{arsinh}(D/h))$. For $N\ge1$,
	\begin{equation}\label{Eq.refBern}
		\left(\int_{a_1}^{a_2}|f'|^2\frac{\dd s}s\right)^{1/2}
		\le\frac1h\sqrt{\frac{3N(N+1)U}{2a_1}}+
		\frac{10^5}h\sqrt{\frac{a_2-a_1+4h}{a_1}}\frac{(N+1)\xi^{N+1}}{(1-\xi)^2}.
	\end{equation}
\end{lemma}

\begin{proof}
	Fix $a_1-h<y<a_2+h$ and expand $f(y+hx)$ in Chebyshev polynomials of $x\in[-1,1]$. The ellipse with semi-minor axis $D/h$ is contained in the closed $D/h$ neighborhood of the interval. In fact at angle $\theta$ the distance to $\cos\theta$ is at most $D/h$. Thus the coefficient of degree $j$ has modulus at most $2\cdot10^4\xi^j$ by taking slightly smaller ellipses. Write $P$ for the sum through degree $N$. For any polynomial of this degree we have
	\[\int_{-1}^1(1-x^2)|P'(x)|^2\dd x\le N(N+1)\int_{-1}^1|P(x)|^2\dd x\]
	by expansion in Legendre polynomials and integration by parts. Each Chebyshev polynomial has modulus at most 1 and its derivative times $\sqrt{1-x^2}$ has modulus at most its degree. Hence, in the $L^2$ norm for $\dd x$,
	\begin{align*}
		h\|\sqrt{1-x^2} f'(y+hx)\|_2
		&\le\sqrt{N(N+1)}\|f(y+hx)\|_2\\
		&\quad+2\sqrt2\cdot10^4\sum_{j>N}(\sqrt{N(N+1)}+j)\xi^j.
	\end{align*}
	Take the $L^2$ norm in $y$. On the left the weight integrates to $4/3$ for every $s=y+hx\in[a_1,a_2]$, and on the right the unweighted integral for the first term is at most $2U$ before taking its square root. Using $\sum_{j>N}j\xi^j\le(N+1)\xi^{N+1}/(1-\xi)^2$ gives \eqref{Eq.refBern}.
\end{proof}

\begin{proposition}\label{Prop.refdiff}
	Assume the two bounds on $[s_0,s_1]$ in Lemma~\ref{Lem.refturn}, \eqref{Eq.iv.bridge}, the interval bounds in Subsection~\ref{Sub.iv.bands} and the right hand bound for $R$ at the junction in \eqref{Eq.referr.main}. Then
	\begin{equation}\label{Eq.refdiff}
		\int_0^\delta |R'|^2\frac{\dd s}s<0.0142^2,\qquad
		|R'(s)|\le0.45\iota(s),\quad |R(s)|/s\le6\times10^{-6}\iota(s)\quad (0<s\le0.56d).
	\end{equation}
	Moreover $R'(s)=O(s^{17/4})$ as $s\downarrow0$.
\end{proposition}

\begin{proof}
	For $s\le0.00314$, Proposition~\ref{Prop.rem} and the last calculation in the proof of Lemma~\ref{Lem.refturn} give
	\[|R(s)|\le1.4\times10^{-11}(s/r)^\nu.\]
	In fact $M(0.00314)$ plus the bound on $G$ there is less than $5.5\times10^{-11}$, with $M$ as in the proof of the lemma. For $s\le0.56d$ take $h=0.1s^2$ and consider $R(s+hx)$ for $-1\le x\le1$. The interval is contained in $(0,0.00314)$. We can use the ellipse of semi-minor axis $0.46$ by the first radius in \eqref{Eq.refdisc}, and $2\cdot10^4(1+|\log s|)$ as a bound there. Put
	\[l=\log(0.003136/s),\qquad N=\lceil 116+16l\rceil,\qquad \xi=\exp(-\operatorname{arsinh}(0.46)).\]
	Bernstein's inequality at zero for the polynomial of degree $N$ gives
	\[h|R'(s)|\le N\sup_{|x|\le1}|R(s+hx)|+8\cdot10^4(1+|\log s|)\frac{(N+1)\xi^{N+1}}{(1-\xi)^2}.\]
	The first term is at most $1.404\times10^{-11}N(s/r)^\nu$. In the second term use $\xi<0.641$ and $16\log(1/0.641)>\nu+0.8$. Thus
	\[|R'(s)|\le\frac{1.42\times10^{-10}}{s^2}(117+16l)(s/r)^\nu\le0.0075(s/0.003136)^4.\]
	This proves the two pointwise inequalities as well as $\|R'/\sqrt s\|_{2,(0,0.003)}<0.0035$.

	For the limiting estimate we use a slightly stronger power of $s$ in the residual estimate. All the degrees occurring in the calculation of $H$, $g$, the local velocity and the transport term are sums of the position degrees, the phase degrees increased by one, the integer degree one and the degrees of the seventh correction. Among these degrees, there are $139$ distinct radical index tuples no larger than $7$. The first degree strictly greater than $25/4$ is $2\sqrt3+2\sqrt2>6.29$. The exact calculation in Lemma~\ref{Lem.srcformal}, including the term of degree $\sqrt{48}-1$ from \eqref{Eq.srcV}, therefore cancels every local coefficient of degree less than $6.29$.

	Write $S=0.0063$. We give the estimate for the remaining terms up to $s=0.0063034$. In the calculations of Lemmas~\ref{Lem.remnear}, \ref{Lem.remfar} and \ref{Lem.remlocal}, use $b=0.901$, $D_0=10.45$ and the exponent $6.29$ in place of $25/4$. In the replacement of the projection on the two variables in \eqref{Eq.remendpoint} by the projection only on the source variable, for each $L\ge7$ we use the majorant of $(1+\widehat H)^L\widehat g/(1-\widehat H)^{L+1}$ minus the terms of total degree less than $D_0$. We use the actual nonresonant denominators of the retained degrees for $L\le31$, and the lower bound $414(L-30)-(L-1)/2$ in the rotated integral for $L\ge32$. The series beginning with $L=680$ is bounded by a geometric series. The sum of all these errors, including the terms in the transport equation, is less than $4.493552\times10^{-11}(s/S)^{6.29}$. The first seven coefficients of the holomorphic term vanish by Proposition~\ref{Prop.seven}. For the remaining terms we combine the signed inner and exterior coefficients through order $400$ before taking absolute values, and sum the tail of the holomorphic series. On the disk $|z|\le0.00149$ the resulting sum of absolute values is less than $3.43\times10^{-14}$. By \eqref{Eq.seven.Q} we have $|z(s)|\le a(1+\widehat Q(Y))s<0.23589s$. Thus the holomorphic part is bounded by $3.43\times10^{-14}(0.23589s/0.00149)^7$. Adding the two bounds gives
	\[|R(s)|<4.50\times10^{-11}(s/S)^{6.29},\qquad 0<s\le0.0063034.\]
	In this calculation we use the original principal value on the entire spiral. The outer endpoint terms are defined using \eqref{Eq.srcJ}. The calculations, including the check of the radical degrees and of the exact low coefficients, are given in \nolinkurl{core_formal_independent_r3.py}, \nolinkurl{core_input_tags_r3.py}, \nolinkurl{core_moments_0063.py} and \nolinkurl{core_remainder_629.py}.

	We give a second calculation of the two contributions to this estimate. For the terms outside the holomorphic sum we compute the positive projections by the same change of variables as in \eqref{Eq.direct.coeffs}. In the majorant calculation let $\tau=t(1+\widehat d(\tau))$, where $\widehat d$ is defined before \eqref{Eq.seven.upper}. Thus $\tau=t/(1-\widehat u(t))$. For a series $f$ of the original radial variable, the coefficient needed after substitution is
	\begin{equation}\label{Eq.direct.positive}
		[t^\beta]f(\tau)=\frac1\beta[z^\beta]zf'(z)(1+\widehat d(z))^\beta,\qquad \beta>0.
	\end{equation}
	Indeed take the residue of $t^{-\beta}\dd f(\tau)$ and use the vanishing of the residue of $\dd(t^{-\beta}f(\tau))$. The constant term is $f(0)$. One may use \eqref{Eq.direct.positive} with nonnegative coefficients, since any contributing power $\widehat d^i$ has $i\le\beta$. For the full sums we bound the fixed point from above and below by substitution. On the interval from zero to the upper bound we have $t\widehat d'(\tau)<0.005$ at $t=1,2$. To compute $t\partial_t\widehat H$ differentiate the products using
	\[
		\frac{t\tau'}{\tau}=\frac1{1-t\widehat d'(\tau)}=\frac{1+\widehat d(\tau)}{1-\widehat b_0(t)},\qquad
		\widehat b_0(t)=\tau\widehat d'(\tau)-\widehat d(\tau).
	\]
	In particular $\mathcal D\widehat H(1)<0.006434$. Subtraction of the positive projections of degrees below $10.45$ gives the first two tail bounds of \eqref{Eq.remtails}, with $M(1/2)<2.04414\times10^{-16}$. At $b=0.901$ we get $M(b)<1.363\times10^{-9}$. We use a finer estimate for the change of projection.

	Indeed, for each $L\ge7$ subtract from $\widehat g(1)(1+\widehat H(1))^L/(1-\widehat H(1))^{L+1}$ the following sum
	\[
		\sum_{j=0}^{14}\sum_{i=0}^{\min(j,L)}
		\binom Li\binom{L+j-i}{j-i}\left.\Pi_{<10.45}(\widehat g\widehat H^j)\right|_{t=1}.
	\]
	This leaves all terms of total degree at least $10.45$ before taking the integral. Of these we need only those of source degree below $10.45$. Multiply the difference by $b^L$ and the largest bound for $|\mathcal J_{L,\beta,k}|$ on this source projection. For $7\le L\le31$ take the maximum of $(414-(L-1)/2)^{-1}$ and all $1/|\beta-L|$ for the terms with $k=L+1$. For $L\ge32$ use $|k|\le31$ as above. From $680$ onwards the ratio of the geometric majorant is $b(1+\widehat H(1))/(1-\widehat H(1))<1$.

	For the local part use \eqref{eq:positive-tail} for the rational functions, with the coefficients of $gH^j$ in \eqref{Eq.direct.coeffs} now including $L_7$. The projected powers for the absolute bounds are again given by \eqref{Eq.direct.positive}. The following bounds from \nolinkurl{remainders.py} are in units of $10^{-12}(t/b)^\nu$, before multiplication by $1/(2\pi a)$. The column for the change of projection includes the tail beginning at $680$.
	\begin{equation}\label{Eq.direct.rest}
		\begin{array}{c|rrrrrr}
		\nu&\text{near}&\text{separated}&\text{transport}&\text{rational}&\text{Laplace}&\text{change}\\ \hline
		25/4&6.1551816&8.1200101&20.567056&29.241067&0.000143221&1.7069724\\
		6.29&6.1551816&8.3141784&20.567056&29.241067&0.000143221&1.7069724
		\end{array}
	\end{equation}
	Here the deletion in the near integral has half length $\epsilon t$ with $\epsilon=10^{-28}(\delta t)^2t^{10}$. The factor $t^{10.45-\nu}$ times the logarithmic bound in the proof of Lemma~\ref{Lem.remnear} is increasing up to $b$. The bound for the separated integral is $(1000+1/(7-\nu))M(1/2)(2b)^\nu$. Multiplying the two row sums by $0.681$ and using $t/b\le s/S$ gives the constants $4.481\times10^{-11}$ and $4.493552\times10^{-11}$ for the respective exponents.

	For the holomorphic sum we give the details of a calculation to higher order. For this calculation take $r=0.00149$. With the source projection in \eqref{Eq.remendpoint}, the two contributions from the positive arm, including the factor $r^L$, are
	\begin{align}
		&\frac1a\left(\frac r{a\delta}\right)^L\sum_{\beta<10.45,k} A^{(L)}_{\beta k}\mathcal J_{L,\beta,k},\qquad
		\int_\delta^4\frac{r^L}{(X_\xi(\sigma)-c)^{L+1}}\dd\sigma .\label{Eq.direct.disk}
	\end{align}
	Here $X_\xi$ is the curve with the seven parameters of Proposition~\ref{Prop.seven}. Add the two numbers with their signs before taking the absolute value. For $7\le L\le432$, compute the first sum by multiplying the projections of $gH^j$ by $(-1)^j\binom{L+j}j$, $0\le j\le14$. For $\mu=0$ divide by $\beta-L$. Otherwise put $d_L=x_0\max(1,L-30)$, $x_0=B/\delta$. In the rotated integral of \eqref{Eq.srcJ} use
	\[
		\log|1+t/(\ii\mu x_0)|\le t/(2|\mu|x_0),\qquad |\mu|x_0\ge d_L .
	\]
	For coefficients of modulus less than $10^{-19}$ we may use $(d_L-(L-1)/2)^{-1}$ as a bound for the integral. For the other coefficients retain $14$ Taylor terms. The error in $\mathcal J_{L,\beta,k}$ is at most
	\[
		\frac{|(L-\beta-1)_{\underline{14}}|}{(|\mu|x_0)^{15}}(1-\gamma)^{-15},\qquad
		\gamma=\frac{(L-15)_+}{2d_L}<0.03 .
	\]
	Indeed the power in the integral remainder after differentiation is $L-\beta-15$ and the integral of $t^{14}\e^{-(1-\gamma)t}/14!$ is $(1-\gamma)^{-15}$. Put $U_j(v)=v^j/(1-v)$. By \eqref{Eq.srcmajor} the tail of the first sum is at most
	\[
		\frac{1.002\,U_{433}(r/(0.991a\delta))}{0.991a(d_{433}-216)}<4\times10^{-20}.
	\]

	For the second integral of \eqref{Eq.direct.disk}, on a subinterval of length $h$ write $P$ for the polynomial approximation to $X_\xi-c$ in the coordinate on $[-1,1]$. For $P$ leave out the seven variations and the repair $K_0$. On the joining interval use the degree $112$ expansion of $V$ in the interpolation formula. Let $e$ be $2.500001\times10^{-17}$ on the supports of the variations and $4.1\times10^{-42}$ elsewhere, including the error of that expansion. Put
	\[
		d=|P(0)|-\sum_{i\ge1}|P_i|-e,\qquad d_*=|P(0)|-\sum_{i\ge1}|P_i|(7/2)^i.
	\]
	Bisect until $d>0.00159$, $d_*>0.00150$ and $|P(0)+2c|-\sum_{i\ge1}|P_i|-e>0.31$. This gives $14162$ intervals from $14004$. On each interval stop at the first $m$ in $16,28,48,90,160,280,432$ for which $(h/d)U_{m+1}(r/d)<10^{-25}$, or at $432$ if there is no such $m$. With $v=r/d$ the total allowances for the change of curve, the $23$ point Gauss rule and the terms above $m$ are respectively
	\begin{equation}\label{Eq.direct.costs}
		\frac{he}{d^2}\frac{v^7(8-7v)}{(1-v)^2},\qquad
		\frac{2hU_7(r/d_*)}{d_*(1-2/7)(7/2)^{46}},\qquad
		\frac hd U_{m+1}(v).
	\end{equation}
	The first comes from summing $(L+1)v^L$ and the second from \eqref{Eq.seven.gauss}. No extension of $K_0$ to the disk is used.

	The other arm up to $4$ costs at most $(4/0.31)U_7(r/0.31)$ by the two distance bounds. Beyond $4$ both distances are at least $0.9\sigma$ by the Laurent expansion, so the two arms together cost at most $2U_7(r/3.6)/(7\cdot0.9)$. In \nolinkurl{disk_in.py}, \nolinkurl{disk_out.py} and \nolinkurl{disk.py} the sum of the absolute values after pairing the computed terms is below $8.773\times10^{-14}$, and the remaining allowances together are below $3.380\times10^{-15}$. After division by $2\pi$ the result is less than $1.451\times10^{-14}$. We retain the bound $3.43\times10^{-14}$ above.

	Now let $0<s\le S$ and take $h=0.08s^2$. By Lemma~\ref{Lem.refdisc} we can use the ellipse of semi-minor axis $0.10$ for the function $R(s+hx)$. Put $l=\log(S/s)$, $N=\lceil571+84l\rceil$ and $\xi=\exp(-\operatorname{arsinh}(0.10))$. The preceding Bernstein estimate gives
	\begin{align*}
		h|R'(s)|&\le4.50\times10^{-11}(1+0.08S)^{6.29}N(s/S)^{6.29} +8\times10^4(1+|\log s|)\frac{(N+1)\xi^{N+1}}{(1-\xi)^2}.
	\end{align*}
	Since $84\log(1/\xi)-6.29>1$ and
\[\sup_{l\ge0}(573+84l)\e^{-0.04l}<1015,\]
we get $|R'(s)|<0.0145(s/S)^{17/4}$ by dividing the preceding inequality by $h$. In particular $R'=O(s^{17/4})$. We keep the original bounds with exponent $25/4$ when estimating the other quantities in \eqref{Eq.refdiff}.

	For the remaining intervals we use Lemma~\ref{Lem.refBern}. The following table gives upper bounds $C$ for the right hand side of \eqref{Eq.refBern}. For the radius use the first line of \eqref{Eq.refdisc} on the first four enlarged intervals and the second line on the last three.
	\[
		\begin{array}{|c|c|r|r|r|c|}\hline
a_1&a_2&10^9 D&10^9h&N&10^3 C\\ \hline
0.003&0.00601&440&880&98&4.66\\ \hline
0.00601&0.00635&320&640&98&2.95\\ \hline
0.00635&0.0066&210&420&98&3.74\\ \hline
0.0066&0.00675&140&280&98&4.26\\ \hline
0.00675&0.006999&130&260&98&5.84\\ \hline
0.006999&0.00699992&60&19&24&1.47\\ \hline
0.00699992&\delta&25&8&22&8.06\\ \hline
\end{array}
	\]
	For the first interval take $U\le(1.221\times10^{-12})^2$ by \eqref{Eq.refbands}. For the other six take
	\[
		U\le(4.49\times10^{-11})^2(a_2-a_1+4h)+\mathbf1_{\{a_2=\delta\}}2h(1.5\times10^{-9})^2 .
	\]
	Indeed $|R|\le4.49\times10^{-11}$ up to $0.0063$ by the real estimate, and $|R|<3.7664\times10^{-11}$ from there to $\delta$ by the first row of the table in Subsection~\ref{Sub.iv.bands}. For the last row we also use the bound just to the right of $\delta$. The seven values of $10^3 C$ obtained by substitution in \eqref{Eq.refBern} are less than $3.057,2.021,2.568,2.928,4.010,0.846,7.835$, respectively. The larger bounds in the table suffice. Taking the square root of the sum of their squares, including $0.0035$ for the first part, gives a bound less than $0.01327$.
\end{proof}

For the argument on one turn we use the first estimate of \eqref{Eq.prof.comparefinite} and \eqref{Eq.prof.disccheck}. The estimate of the signed primitive on the exterior intervals does not enter. The direct estimate on $(0,0.0063)$ follows by summing the series with $b=0.901$ as above. In particular this estimate does not use \eqref{Eq.refdiff}.

\begin{corollary}\label{Cor.refpoint}
	Under the assumptions of Proposition~\ref{Prop.refdiff}, \eqref{Eq.prof.Rin} holds for $0<s\le0.56d$. Moreover,
	\begin{equation}\label{Eq.refpoint}
		|R(s)|<1.14\times10^{-9},\qquad |R'(s)|<0.081,\qquad 0<s\le d.
	\end{equation}
\end{corollary}

\begin{proof}
	For $s\le0.56d$ the assertion follows as in the proof of Proposition~\ref{Prop.refdiff}, since $1.4\times10^{-11}(0.0048/r)^\nu<8.26\times10^{-10}$. We consider $0.56d\le s\le d$. Take $h=4.4\times10^{-7}$. Since $d+h<0.0063$, the real principal value bound gives
	\[10^{12}\|R\|_{2,(s-h,s+h)}\le44.9\sqrt{2h}<0.0422<0.1782.\]
	By the first bound in \eqref{Eq.refdisc}, $R(s+hx)$ is holomorphic and has modulus at most $10^4$ on the ellipse with foci $\pm1$ and semi-minor axis $1$. In fact $0.09y^2(1-y/\delta)>h$ for $0.56d-h\le y\le d+h$. Put $\xi=\sqrt2-1$ and let $P$ be the sum of the first $55$ terms of the Chebyshev expansion, starting with the constant term. As in Lemma~\ref{Lem.refBern}, we have
	\begin{align*}
		\sup_{|x|\le1,\ x\in\R}|R(s+hx)-P(x)|&\le 2\cdot10^4\xi^{55}/(1-\xi)<3.1\times10^{-17},\\
		|hR'(s)-P'(0)|&\le 2\cdot10^4\cdot55\xi^{55}/(1-\xi)^2<2.85\times10^{-15}.
	\end{align*}
	Thus $\|P\|_{2,(-1,1)}\le 1.782\times10^{-13}/\sqrt h+\sqrt2\cdot3.1\times10^{-17}<2.69\times10^{-10}$. Expanding $P$ in Legendre polynomials and using the Cauchy-Schwarz inequality, we obtain
	\begin{align*}
		|P(0)|&\le\left(\sum_{j=0}^{27}\frac{4j+1}2\left(4^{-j}\binom{2j}j\right)^2\right)^{1/2}\|P\|_2<4.21\cdot2.69\times10^{-10},\\
		|P'(0)|&\le\left(\sum_{j=0}^{26}\frac{4j+3}2\left((2j+1)4^{-j}\binom{2j}j\right)^2\right)^{1/2}\|P\|_2<132\cdot2.69\times10^{-10}.
	\end{align*}
	Dividing the derivative estimate by $h$ after adding the error proves \eqref{Eq.refpoint}.
\end{proof}

The passage from the discrete powers at the center to a bound on $R'$ uses two separate inputs. For the real principal value we use
\begin{equation}\label{eq.resaudit-real}
 |R(s)|\le 4.49\times10^{-11}(s/0.0063)^{25/4},\qquad 0<s\le0.0063034,
\end{equation}
and for the complex extension we use the bounds on the shape and phase at the center. The residual in \eqref{eq.resaudit-real} includes the other arm and the exterior of the spiral. We explain the two different constants for the real estimate. By \eqref{Eq.srcu} and \eqref{Eq.srcmajor}, for $s\le0.0063034$,
\begin{equation}\label{Eq.real.scale}
	p\le(1+0.000517)s<0.901\delta,\qquad |V(s)-c_X|\le0.23589s<0.00149 .
\end{equation}
For the first bound use $p/s=1-u$. For the second, the separate bounds for $H$ and $p/s$ lose too much. Apply \eqref{Eq.seven.Q} in the original variable $s$. The coefficients of $\widehat Q$ are nonnegative and $s/\delta\le1<Y$ in \eqref{Eq.seven.upper}. Keeping the unrounded upper bound in that calculation gives
\begin{equation}\label{Eq.real.position}
	\frac{|V(s)-c_X|}s\le a(1+\widehat Q(Y))<0.23588662<0.23589 .
\end{equation}
The first comparison follows also by starting with $p=0.901\delta$, where $s\ge p/(1+0.000517)>0.0063034$, and using monotonicity. For an exponent $\nu=25/4$ or $6.29$, divide the estimates of the remainder by $(s/0.0063)^\nu$. The bounds for the terms outside the holomorphic sum are $4.481\times10^{-11}$ and $4.493552\times10^{-11}$, respectively, by the two computations in \nolinkurl{core_remainder_0063.py} and \nolinkurl{core_remainder_629.py}. The distinction affects in particular the denominator $7-\nu$ in the integral over separated variables. For the holomorphic sum the first seven coefficients vanish by \eqref{Eq.seven}. The absolute sum on the disk of radius $0.00149$ is at most $3.43\times10^{-14}$ by the calculation through order $400$ above. Thus for either exponent the additional bound after division is at most
\begin{equation}\label{Eq.real.sum}
	3.43\times10^{-14}\left(\frac{0.23589s}{0.00149}\right)^7
	\left(\frac{0.0063}{s}\right)^\nu\le3.43\times10^{-14},
\end{equation}
since the product is increasing in $s$ and both ratios are below one at $s=0.0063034$. The resulting two sums are bounded by $4.48443\times10^{-11}$ and $4.496982\times10^{-11}$, respectively. This gives \eqref{eq.resaudit-real} with the first exponent.

We first explain the improvement of the exponent at zero, without improving the constant in \eqref{eq.resaudit-real}. In the normalized core coordinate $t=p/\delta$, put $D_0=10.45$ as in the reference expansion. The near-diagonal discarded terms have total degree at least $D_0$. Outside the small symmetric deletion their integral is bounded by $Ct^{D_0}(1+|\log t|)$. Inside the deletion of half-length $10^{-28}\delta^2t^{13}$, the pole-subtracted numerator has derivative bounded by $Ct^{-2}$, and its contribution is $O(t^{11})$. For the separated part, let $\alpha,\beta$ be the two non-negative degrees in the target and source. The terms with multipole index $L\le6$ cancel against the finite-part moments. For $L\ge7$ and $\alpha+\beta\ge D_0$,
\[
 \int_{2t}^1(2t/u)^L u^{\alpha+\beta}\frac{\mathrm du}{u}\le\frac{(2t)^\rho}{7-\rho},\qquad 0<\rho<7.
\]
For the reinserted finite-part endpoint terms we use
\[t^{L+\alpha}m^{\beta-L}=2^{\beta-L}t^{\alpha+\beta}\le 2^{\alpha+\beta-L}t^{\alpha+\beta},\qquad m=2t.\] The uniform absolute majorants for the moments and the geometric sums are the ones in the reference expansion, and are finite for any fixed $\rho<7$. The holomorphic remainder, after the seven equations, starts at order seven. These contributions are therefore $O(t^{6.29})$.

It remains to consider the retained local coefficients, including the transport term. Their radial degrees are sums of $1$, $\sqrt{j^2-1}-1$ for $2\le j\le6$, and the finitely many native positive radial degrees with negative integer component. The latter must be included. It is not sufficient to consider only the first six generators. All operations in the local expansion, after the factoring of the leading powers in $t$ and $W$, preserve this additive set. In particular, the recurrence for the differentiated rational terms adds only non-negative integer powers of $1/x$ with $x=B_X/(\delta t)$. There are $139$ distinct index tuples in this set up to degree seven, counting zero. For clarity, in the order $(m_2,m_3,m_4,m_5,m_6,l)$ for $l+\sum m_j\rho_j$ the extra generators, besides the six coordinate vectors, are
\begin{equation}\label{Eq.real.generators}
	(1,1,0,1,0,-1),\quad (2,1,0,1,0,-1),\quad (4,2,0,0,0,-1),\quad (5,2,0,0,0,-1).
\end{equation}
They are obtained by reading all shape rows with negative $l$. The phase enters with the extra factor $s$ and the two seventh-mode degrees start at $6$ and $4\rho_2+3$. To enumerate the sums, use the generators in the given order and increase each multiplicity from zero until the partial degree exceeds seven. Each generator has degree greater than $0.732$. For the comparisons with rational endpoints we may enclose $\sqrt{j^2-1}$ between two consecutive multiples of $10^{-24}$ using integer squares and use the exact degree when the five radical counts vanish. This gives no degree in $[25/4,6.29]$. In fact the first degree strictly above $25/4$ is $2\sqrt3+2\sqrt2>6.29252$. Since the coefficients below $25/4$ vanish exactly, the retained local terms are also $O(t^{6.29})$. The powers discarded from the analytic asymptotic expansion have degree at least nine. The changes of the radial coordinates satisfy $t\asymp s$ near zero. Consequently,
\begin{equation}\label{eq.resaudit-gap}
 R(s)=O(s^{6.29}).
\end{equation}
The use of this enumeration requires the exact cancellation in Lemma~\ref{Lem.srcformal}.

\noindent\emph{The holomorphic extension of the principal value.}
Write
\[V(y)-c_X=a_Xy\exp(i\theta(y))A(y,\theta(y)).\]
In the domain $|y|\le0.00704$, $|\arg y|\le0.01$, $|\operatorname{Im}\theta|\le0.27$, the actual coefficient sums, with independent $y$ and $\theta$, satisfy
\[
 (|A-1|,|A_\theta|,|A_{\theta\theta}|,|yA_y|,|yA_{y\theta}|,|(y\partial_y)^2 A|)<(0.015,0.030,0.059,0.011,0.022,0.0084).
\]
The bounds for the first two logarithmic derivatives of the slow phase are $0.069$ and $0.047$. The verification of these bounds includes the non-polynomial central correction.

Fix $0<s\le0.0063035$. If $|\zeta-s|<0.09s^2(1-s/\delta)$, set
\[
 \lambda=1/\zeta-1/s,\qquad \ell(y)=\frac{1/y-1/\delta}{1/s-1/\delta},\qquad
 U(y)=\frac{y}{1+\lambda y[1-(1-\ell(y))_+^2]},\quad 0<y\le\delta.
\]
We do not continue the exterior curve in its source coordinate. The function $U$ is the identity there. The preceding change in the source coordinate is holomorphic as a function of $\zeta$ even when $y\mapsto U(y)$ is only piecewise smooth. For real $\zeta$, it is a strictly increasing bijection of $[0,\delta]$ onto itself, taking $s$ into $\zeta$. Indeed $|U'-1|<0.003$. Since the derivative is Lipschitz near $s$, the two half-lengths of a transformed symmetric deletion have ratio $1+O(\text{length})$. Thus the constant term of the logarithmic pole is preserved.

For completeness, we give the separation estimates needed to continue the integral. Put $d=|s-y|/\max(s,y)$ and $\omega=\operatorname{dist}(\theta(s)-\theta(y),2\pi\mathbb Z)$. In the formula $V(U(y))-c_X=a_Xy\exp(i\theta(y))G(y)$ we have
\[
 0.74<|G|<1.35,\qquad |\log G(y)-\log G(s)|\le0.29d+0.015|\log(y/s)|+0.032\omega.
\]
In fact, with $\psi=1-(1-\ell)_+^2$, the inequalities $|\lambda||1-\psi(y)|\le0.091d$ and $|\log(U(y)/y)-\log(U(s)/s)|\le0.0016d$ follow directly from the definition of $U$. Vary the slow phase on the logarithmic segments between $y$ and $U(y)$, and between $s$ and $\zeta$. Its two derivative bounds give a phase-shift difference at most $0.266d+0.0001|\log(y/s)|$. Then vary both arguments in $\log A$, using the shorter real angular arc and the above derivative bounds. This proves the displayed estimate. The logarithm of $A$ is single-valued since $|A-1|<0.015$. For $d_1=|s\exp(i\theta(s))-y\exp(i\theta(y))|/\max(s,y)$, we have
\[
 d\le d_1,\qquad (1-d)|\log(y/s)|\le d_1,\qquad (1-d)\omega\le\pi d_1/2.
\]
Expanding the difference with $G$ evaluated at the larger radius gives
\[
 |V(U(y))-V(\zeta)|\ge0.234[0.74-1.35(0.29+0.015+0.032\pi/2)]\max(s,y)d_1>0.06|s-y|,\qquad y\ne s.
\]
This estimate includes all the other turns. It does not require a bound on their number.

On $|y-s|<10^{-6}s^2$, the independent differentiated shape bounds give $s|(V\circ U)'(s)|>0.4$, $s^3|(V\circ U)''(y)|<200$, and $|U''(y)|<8$. Consequently the quotient of the two positions by $y-s$ has modulus greater than $0.399/s$. Subtract $1/[V'(\zeta)(s-y)]$ from $U'(y)/(V(\zeta)-V(U(y)))$ on this symmetric interval. Taylor's integral formula bounds the difference by $10^4/s$. Its integral has no pole. The term subtracted has zero principal value. Thus the parametrized integral with this subtraction is holomorphic by dominated convergence. The opposite arm is separated on $(0,\delta)$ and remains so after the same change of coordinates. For the undeformed source $y\ge\delta$, the target satisfies $|V(\zeta)-c_X|<0.001547$, and the certified separation and integral bounds of the whole exterior give an absolute contribution less than $39.429$, after including the opposite arm and the paired infinite tail. This uses only the real geometry of the exterior. The remaining part of the deformed center is bounded by $(4/0.06)\log(1/(10^{-6}s^2))$. We include the reflected holomorphic extension of the transport term. We obtain a holomorphic extension of the true residual on
\begin{equation}\label{eq.resaudit-disc}
 |\zeta-s|<0.09s^2(1-s/\delta),\qquad |R(\zeta)|\le10^4(1+|\log s|).
\end{equation}
Extensions on overlapping disks agree by the identity theorem, since their restrictions on the common real interval are the same principal value.

\noindent\emph{Derivative estimates.}
Let $h=0.08s^2$, $p\le0.0063$ and $s\le p$. For an ellipse with foci $s\pm h$ and semi-minor axis $\eta h$, the distance of its points from $[s-h,s+h]$ is at most $\eta h$. This follows either by projecting onto the interval or using the ellipse parametrization $(\sqrt{1+\eta^2}\cos\theta,\eta\sin\theta)$ when the horizontal coordinate is greater than one in modulus. Hence \eqref{eq.resaudit-disc} applies throughout the ellipse provided
\[
 \frac{0.09}{0.08}(1-0.08p)^2\left(1-\frac{p(1+0.08p)}\delta\right)>\eta.
\]
Set $x=\log(p/s)$ and $\xi=\exp(-\operatorname{arsinh}\eta)$. With the usual Chebyshev expansion of $R(s+hz)$, denote by $P_N$ its partial sum through order $N$. On the real interval put $E=4.49\times10^{-11}[(p+0.08p^2)/0.0063]^{25/4}e^{-25x/4}$. On the ellipse put $M=10^4(1-\log p+x-\log(1-0.08p))$. The last term covers the use of any disk centered in $[s-h,s+h]$. The coefficient bound from the ellipse is $|a_n|\le2M\xi^n$. Thus
\[
 \|P_N\|_\infty\le E+\frac{2M\xi^{N+1}}{1-\xi}.
\]
Bernstein's inequality for $P_N(\cos t)$ gives $|P_N'(0)|\le N\|P_N\|_\infty$ and $|P_N''(0)|\le N^2\|P_N\|_\infty$ (also for complex polynomials). Since $|T_n'(0)|\le n$ and $|T_n''(0)|\le n^2$, absolutely summing the discarded terms proves
\begin{align*}
 h|R'(s)|&\le NE+2M(N+1)\xi^{N+1}\left(\frac1{1-\xi}+\frac1{(1-\xi)^2}\right),\\
 h^2|R''(s)|&\le N^2E+2M(N+1)^2\xi^{N+1}\left(\frac1{1-\xi}+\frac{1+\xi}{(1-\xi)^3}\right).
\end{align*}
For example, using a smaller ellipse with semi-minor axis $0.1h$ and $N=\lceil570+84x\rceil$ at $p=0.0063$, these inequalities yield
\[
 |R'(s)|<0.008099890(s/0.0063)^4.
\]
Use $N\le571+84x$, $N+1\le572+84x$, $N+1\ge571+84x$ and $84\log(1/\xi)-25/4>1$. The first-order term is maximized using $(571+84x)e^{-x/4}\le571$. The tail has the additional strictly positive exponential. For $j=1,2$ we use
\begin{equation}\label{eq:derivative-max}
 \sup_{x\ge0}(u+vx)^j\e^{-\gamma x}=(u+vx_*)^j\e^{-\gamma x_*},\qquad x_*=\max\{0,j/\gamma-u/v\},\qquad u,v,\gamma>0.
\end{equation}
In particular, the upper bound for the first derivative at this scale, after dividing out $(s/0.0063)^4$, is less than $0.008099889072$. The calculation here uses \nolinkurl{bernstein_cert.py}. The coarser estimate $0.008099890302\ldots$ printed in the calculation of the center coefficients would be insufficient for the stated rounding. We keep the extra digits since the integral at the center involves the square of this constant. At $p=0.004481$, use $\eta=0.35$ and $N=\lceil135+24x\rceil$. The corresponding radius ratio exceeds $0.40429$. The estimates, with the real bound of the same reference, give
\begin{align*}
 |R'(s)|&<0.000454,\qquad s^4|R''(s)|<1.5840\times10^{-5},\\
 s^4|R''(s)|&<1.7543\times10^{-5}(s/0.004481)^6.
\end{align*}
In both computations the bound for $M$ includes the neighboring-disk correction $-\log(1-0.08p)$.

The following choice of ellipses leaves more room in the first estimate. Put $N=\lceil n+jx\rceil$. For the first and second derivatives write $k=1,2$, respectively. Divide the bound for $h^k|R^{(k)}|$ by $\e^{-b x}$. Write $M=10^4(M_0+x)$. In the first term replace $N^k$ by $(n+1+jx)^k$. In the remaining term replace $(N+1)^k$ by $(n+2+jx)^k$ and $\xi^{N+1}$ by $\xi^{n+1+jx}$. The logarithmic derivatives of these two upper bounds are
\begin{equation}\label{Eq.strip.log}
	\frac{kj}{n+1+jx}+b-\frac{25}4,\qquad
	\frac1{M_0+x}+\frac{kj}{n+2+jx}+j\log\xi+b .
\end{equation}
Take $(p,\eta,n,j,k,b)=(0.0063,0.108,540,80,1,6)$, and for $p=0.004481$ take $(\eta,n,j)=(0.4,131,17)$ with $(k,b)=(1,2),(2,6)$. The radius ratios exceed $0.11187$ and $0.40429$, respectively. The second expression in \eqref{Eq.strip.log} is negative at zero in all three cases. The first is negative at one. Both are decreasing, so for the first term we may multiply its value at zero by $\exp((kj/(n+1)+b-25/4)_+)$. The resulting estimates in \nolinkurl{derivatives.py} are
\begin{align}
	|R'(s)|&<0.007675(s/0.0063)^4,\qquad 0<s\le0.0063,\label{Eq.strip.improve}\\
	|R'(s)|&<0.000440,\qquad s^4|R''(s)|<1.48\times10^{-5}(s/0.004481)^6,\qquad 0<s\le0.004481.\notag
\end{align}
Here the real bound \eqref{eq.resaudit-real} and the complex extension \eqref{eq.resaudit-disc} enter separately. An estimate for the residual at finitely many real points could not be used in place of either one.

For the limiting estimate no numerical constant is needed. Use \eqref{eq.resaudit-gap}, a fixed small ellipse inside \eqref{eq.resaudit-disc} with $h\asymp s^2$, and $N=\lceil C|\log s|\rceil$ with $C$ sufficiently large. Then the two tails in the first-order estimate are $O(s^{7.29}(1+|\log s|)^2)$. Hence $R'(s)=O(s^{4.29}(1+|\log s|))=O(s^{17/4})$. The estimate $0.008099890(s/0.0063)^4$ alone would not imply the latter assertion.

\noindent\emph{Pointwise control on the last central band.}
For $0.0063\le s\le\delta$, replace $[s-24\times10^{-9},s+24\times10^{-9}]$ in the positive source by its lower semicircle. It is contained in the analytic part of the true curve since $X=V$ through $\delta+7\times10^{-8}$. For a real point $\zeta$ in the target disk of radius $4\times10^{-9}$, the contour integral plus $i\pi/V'(\zeta)$ equals the Cauchy principal value. The plus sign follows since the contour traverses its lower half in the direction of increasing angle and the residue of $1/(V(\zeta)-V(y))$ is $-1/V'(\zeta)$. For complex $\zeta$ this gives its holomorphic extension. The actual central symbol gives $|V''|<3\times10^7$ on the larger disk. The real curve gives the common chord bound $0.19|s-y|$ for $|s-y|\ge4\times10^{-6}$. For shorter distances outside the contour, integrate the curvature on the intersected cells, of width at most $7\times10^{-8}$. On each of these cells the root mean square curvature is at most $8\times10^6$. Thus the velocity variation is no greater than $8\times10^6[4\times10^{-6}(4\times10^{-6}+2\cdot7\times10^{-8})]^{1/2}<33$. Together with $0.67/s\le |V'(s)|\le0.70/s$ these estimates bound all positive-source denominators on the fixed contour and its complement below by $3\times10^{-7}$, after accounting for target motion. The opposite arm remains separated. Consequently the residual on the target disk has modulus at most $2\times10^8$.

To estimate its derivative at $s$, use $h=10^{-9}$, the ellipse of parameter two above $[s-h,s+h]$, and a Chebyshev truncation of degree 128 for $R'(s+hz)$. Its coefficients are bounded by Cauchy's estimate for $R'$ in the preceding larger disk. The real error is thus geometrically small. The $L^2$ norm of $R'(s+hz)$ on $[-1,1]$ is bounded by the maximum RMS price of each touched interval, multiplied by $\{(2h+2\max\text{width})/h\}^{1/2}$. Expand the polynomial in Legendre polynomials. Evaluation at zero has norm
\[
 \left\{\sum_{j=0}^{64}\frac{4j+1}{2}\left(4^{-j}\binom{2j}j\right)^2\right\}^{1/2}<6.5 .
\]
Adding the tail proves the pointwise estimate from full intervalwise $L^2$ costs. In particular the table of RMS costs is not itself being treated as a table of pointwise bounds.

\subsection{The continuous residual away from the centers}

\phantomsection\label{Sec.referror}

We now estimate $R$ defined in \eqref{Eq.prof.residual} for the reference curve $X$ in \eqref{Eq.refreplace}. Put
\[\mathfrak D=sR',\qquad \|f\|_*^2=\int_\delta^\infty |f(s)|^2\frac{\dd s}s.\]
In particular, $\|\mathfrak D\|_*=\|\sqrt s\,R'\|_{L^2(\delta,\infty)}$.

\begin{proposition}\label{Prop.referror}
	Assume the bounds on the data and on the exterior integrals given on pp.~\pageref{Sub.referr.data} and~\pageref{Sub.referr.ext}, respectively, and the estimate \eqref{Eq.explicit} at infinity. Then
	\begin{align}
		\|R\|_{L^\infty(\delta,\infty)}&<2\times10^{-9},\qquad \|R\|_*<2\times10^{-9},\notag\\
		\|\mathfrak D\|_*&<8\times10^{-7},\qquad \|v\mathfrak D\|_*<4\times10^{-5},\qquad \|sv\mathfrak D\|_*<7\times10^{-7}.\label{Eq.referr.main}
	\end{align}
	On the other hand, for $s_*={8637974393352605}/{2^{58}}$ and $\ell_*=10^{-20}$, we have
	\begin{equation}\label{Eq.referr.spike}
		|\mathfrak D(s)|>1.1\times10^{-4},\qquad s\in s_*+\ell_*[1.375,1.38].
	\end{equation}
\end{proposition}

The interval in \eqref{Eq.referr.spike} has length $5\times10^{-23}$. Its two endpoints round to the same number in double precision. The large value of $\mathfrak D$ there is due to the correction of the second derivative at $s_*$. This explains why we work in $L^2$ for $\mathfrak D$. Even a very fine mesh in $s$ may miss this correction completely.

We give the details of the proof. We first estimate $R$ and $\mathfrak D$ on $[\delta,16]$. The integrals defining them still involve the whole curve. We will use one polynomial $Y$ for both arguments of the singular kernel near each target interval. Away from the diagonal we only need to approximate the position of the source.

\phantomsection\label{Sub.referr.stab}

In this section we use $I,J$ for two local intervals
\[I=[a,b]=[m-h,m+h],\qquad J=[A,B],\qquad 6h<m-A,B-m<8h.\]
Set $l=B-A$, $\Delta=\min\{a-A,B-b\}$ and $P_0=\max\{B-a,b-A\}$. Thus $P_0/\Delta<9/5$. For $Z\in H^2(J)$, put $v_Z=Z'$ and
\begin{align*}
	d_Z(s,\sigma)&=\int_0^1v_Z(s+t(\sigma-s))\dd t,\qquad
	E_f^*(s,\sigma)=\int_0^1(1-t)f(s+t(\sigma-s))\dd t,\\
	E_Z(s,\sigma)&=E_{Z''}^*(s,\sigma),\qquad d_Z(s,\sigma)=v_Z(s)+(\sigma-s)E_Z(s,\sigma).
\end{align*}
Thus $Z(\sigma)-Z(s)=(\sigma-s)d_Z(s,\sigma)$. We will use the following estimates with unweighted Lebesgue measure.

\begin{lemma}\label{Lem.referr.hilb}
	For $f\in L^2(J)$, we have
	\begin{align}
		\left\|\pv\int_J\frac{E_f^*(s,\sigma)}{\sigma-s}\dd\sigma\right\|_{L^2(I)}&\le 2.5\|f\|_{L^2(J)},\label{Eq.referr.hilb}\\
		\sup_{s\in I}\int_J |E_f^*(s,\sigma)|\dd\sigma&\le \frac43\sqrt l\,\|f\|_{L^2(J)},\label{Eq.referr.sup}\\
		\left\|\int_J |E_f^*(s,\sigma)|\dd\sigma\right\|_{L^2(I)}&\le \frac23l\|f\|_{L^2(J)},\label{Eq.referr.int}\\
		\sup_{s\in I}\int_J |E_f^*(s,\sigma)|^2\dd\sigma&\le 4\|f\|_{L^2(J)}^2.\label{Eq.referr.hardy}
	\end{align}
\end{lemma}

\begin{proof}
	Extend $f$ by zero. For fixed $0<t<1$, change variables $r=t(\sigma-s)$ in the principal value integral. On $|r|\le t\Delta$ the Fourier multiplier has modulus bounded by
	\[2\sup_{x>0}\left|\int_0^x\frac{\sin y}y\dd y\right|<3.8.\]
	Indeed, the successive integrals over half periods have alternating signs and decreasing absolute values. At $x=\pi$ an upper bound of the integral is $\pi-\pi^3/18+\pi^5/600-\pi^7/35280+\pi^9/3265920<1.9$. The remaining integral is bounded by the convolution of $|f|$ with $\mathbf 1_{\{t\Delta\le|r|\le tP_0\}}/|r|$. This gives \eqref{Eq.referr.hilb} since $(3.8+2\log(9/5))/2<2.5$. The multipliers with a further symmetric deletion at zero are uniformly bounded by the same argument applied to a difference. Thus we can take the limit in $L^2$.

	For \eqref{Eq.referr.sup}, use the Cauchy-Schwarz inequality in $\sigma$ and integrate $(1-t)t^{-1/2}$ in $t$. For \eqref{Eq.referr.int}, take the $L^2$ norm in $s$ for fixed $\sigma,t$ and integrate $(1-t)^{1/2}$ in $t$. Finally,
	\[|E_f^*(s,s\pm r)|\le \frac1r\int_0^r|f(s\pm y)|\dd y,\qquad r>0.\]
	By Hardy's inequality on the two sides of $s$, we obtain \eqref{Eq.referr.hardy}.
\end{proof}

For $s\in I$, we denote
\[L_{1,Z}(s)=\pv\int_J\frac{\dd\sigma}{Z(s)-Z(\sigma)},\qquad L_{2,Z}(s)=v_Z(s)\operatorname{fp}\int_J\frac{\dd\sigma}{(Z(s)-Z(\sigma))^2}.\]
Here we delete $|\sigma-s|<r$ in both integrals and subtract $2/(rv_Z(s)^2)$ from the second integral before multiplying by $v_Z(s)$ and letting $r\to0$. With $u=v_Z(s)$, $d_0=d_Z(s,\sigma)$, we have
\begin{align}
	L_{1,Z}&=-\frac{\Lambda}u+\int_J\frac{E_Z}{ud_0}\dd\sigma,\label{Eq.referr.L1}\\
	L_{2,Z}&=\frac{\Lambda_1}u-\frac2{u^2}\pv\int_J\frac{E_Z}{\sigma-s}\dd\sigma+\int_J G_0(u,d_0)E_Z^2\dd\sigma,\label{Eq.referr.L2}\\
	\Lambda&=\log\frac{B-s}{s-A},\qquad \Lambda_1=\frac1{s-B}-\frac1{s-A},\qquad
	G_0(u,d_0)=\frac2{u^2d_0}+\frac1{ud_0^2}.\notag
\end{align}
Indeed, these identities follow from $d_0=u+(\sigma-s)E_Z$ by first truncating the integrals. If $|u|,|d_0|$ are bounded below by a positive constant, the limit in \eqref{Eq.referr.L2} exists in $L^2(I)$ by Lemma~\ref{Lem.referr.hilb}.

We also have $L_{1,Z}'=-L_{2,Z}$ in distributions. In differentiating the truncated integral the boundary terms are
\[\frac1{Z(s)-Z(s-r)}-\frac1{Z(s)-Z(s+r)} =\frac2{ru}+\frac{E_Z(s,s-r)}{ud_Z(s,s-r)}-\frac{E_Z(s,s+r)}{ud_Z(s,s+r)}.\]
The last two terms cancel in the limit in $L^2(I)$ by continuity of translations in $L^2$ and uniform continuity of $v_Z$. We conclude that $R\in H^1_{\loc}(0,\infty)$ and
\begin{equation}\label{Eq.referr.D}
	\mathfrak D(s)=-s^2\ol{v'(s)}+\frac{sv(s)}{2\pi\ii}\operatorname{fp}\int_0^\infty \left(\frac1{(X(s)-X(\sigma))^2}+\frac1{(X(s)+X(\sigma))^2}\right)\dd\sigma.
\end{equation}
In fact, we can take $J$ arbitrarily small on any compact subinterval of $(0,\infty)$. Outside $J$ on the same arm and on the other arm, the denominators stay away from zero locally in $s$. At infinity we truncate both arms at the same $\sigma$. The sum of the first order kernels and its $s$ derivative are $O_s(\sigma^{-2})$.

\begin{lemma}\label{Lem.referr.loc}
	Let $Y$ be a polynomial on $J$. Suppose $|v_Z(s)|,|d_Z(s,\sigma)|\ge V>0$ on $I\times J$ for $Z=X,Y$. Let
	\[W\ge\|Y''\|_{\infty,J},\quad F\ge\|Y'''\|_{\infty,J},\quad e\ge\|X'-Y'\|_{\infty,J},\quad E\ge\|X''-Y''\|_{L^2(J)}.\]
	Then
	\begin{align}
		\|L_{1,X}-L_{1,Y}\|_{\infty,I}&\le\frac{(1+lW/V)e+\frac43\sqrt l E}{V^2}=:C_1,\label{Eq.referr.c1}\\
		\frac{\|L_{2,X}-L_{2,Y}\|_{L^2(I)}}{\sqrt{2h}}&\le\frac{2e}{\Delta V^2}+\left(\frac5{V^2}+\frac{2lW}{V^3}\right)\frac E{\sqrt{2h}}+\frac{12E^2}{V^3}\notag\\
		&\quad+\frac{4e}{V^3}\left(\frac W2+\frac{lF}6\right)+\frac{9leW^2}{4V^4}=:C_2.\label{Eq.referr.c2}
	\end{align}
\end{lemma}

\begin{proof}
	Take the difference in \eqref{Eq.referr.L1}. Since $|\Lambda|<1$, $|E_Y|\le W/2$ and $|d_X-d_Y|\le e$, we obtain \eqref{Eq.referr.c1} by \eqref{Eq.referr.sup}. In \eqref{Eq.referr.L2} the first term gives at most $2e/(\Delta V^2)$. Write $H_Z$ for the principal value integral. By \eqref{Eq.referr.hilb}, $\|H_X-H_Y\|_{L^2(I)}\le2.5E$. Also
	\[|E_Y(s,\sigma)-Y''(s)/2|\le F|\sigma-s|/6,\qquad |H_Y|\le W/2+lF/6.\]
	Use $|v_X^{-2}-v_Y^{-2}|\le2e/V^3$ in taking the difference of the second terms. Finally $|G_0|\le3/V^3$, the difference of the two values of $G_0$ is bounded by $9e/V^4$, and
	\[|E_X^2-E_Y^2|\le W|E_X-E_Y|+|E_X-E_Y|^2.\]
	Applying \eqref{Eq.referr.int} and \eqref{Eq.referr.hardy} proves \eqref{Eq.referr.c2}.
\end{proof}

We estimate errors in $R$ in $L^\infty(I)$ and errors in $\mathfrak D$ in $(2h)^{-1/2}L^2(I)$. Thus, in replacing $X$ by $Y$ on $J$ in the singular integral and on $I$ in the transport term, the errors are at most
\begin{equation}\label{Eq.referr.trans}
	0.16C_1+\eps_0+b\eps_1,\qquad 0.16b C_2+b^2 E_I/\sqrt{2h},
\end{equation}
respectively, where $\eps_j\ge\|(X-Y)^{(j)}\|_{\infty,I}$ for $j=0,1$ and $E_I\ge\|X''-Y''\|_{L^2(I)}$. In \eqref{Eq.referr.c1} we can round $4/3$ up to $1.34$.

\phantomsection\label{Sub.referr.data}

For $s>\delta$ we use $Z_0$ from Subsection~\ref{Sec.explicitcurve}, including the seven narrow variations in \eqref{Eq.refbasis}. On $(0,\delta]$ we take $Z_0=V$. In particular,
\begin{equation}\label{Eq.referr.laurent}
	Z_0(s)=s+\sum_{j=3,5,7,9}l_js^{-j},\qquad s>4.
\end{equation}
For $q_0\le s\le32$ we use \eqref{Eq.refcell}. We recall a variant of \eqref{Eq.refTaylorerr} used below for auxiliary polynomials. Suppose the analytic function expressed in $u=(s-m_0)/d_0$ has modulus at most $64.01$ on $|u|\le4$, and its coefficients up to degree $48$ belong to disks with centers $p_k$ and radii $r_k$. For $|u|\le1$, after $j$ derivatives in $s$, the error of its approximation by $\sum_{k=0}^{48}p_k u^k$ is at most
\begin{equation}\label{Eq.referr.ct}
	\frac{j!}{d_0^j}\left(\sum_{k=j}^{48}\binom{k}j r_k+ \frac{64.01\cdot 50^j}{4^{49}(3/4)^{j+1}}\right).
\end{equation}
This follows from $\binom{49+n}j\le50^j\binom{n+j}j$.

For the real variable corrections we use the notation of \eqref{Eq.refrepair}. On $[s_j,s_{j+1}]$ the polynomial $P$ is the cubic Hermite interpolant with values $P(s_j),P(s_{j+1})$ and slopes $P'(s_j),P'(s_{j+1})$ plus
\[t^2(1-t)^2\{b_{j0}+b_{j1}(2t-1)\},\qquad t=\frac{s-s_j}{s_{j+1}-s_j}.\]
The values, slopes and $b_{jk}$ are the prescribed rational data, with $|P(4)|<2\times10^{-17}$. We bound each of $P,P',P''$ on each of the $7011$ intervals by the sum of the maxima of the absolute values of the Bernstein coefficients of its real and imaginary parts. For a polynomial $\sum_{k=0}^n a_k t^k$ the coefficients are $\sum_{k=0}^i\binom ik a_k/\binom nk$, $0\le i\le n$. We use the actual length of the intersection with $I$ or $J$ when estimating the integral of $|P''|^2$.

Let $J_j=P''(s_j+)-P''(s_j-)$. In particular the right value used at $4$ is $-3P(4)/4$. The correction of the second derivatives is given by
\begin{equation}\label{Eq.referr.K}
	K_0(s)=\sum_{j=1}^{7011}J_j\ell_j^2 k\left(\frac{s-s_j}{\ell_j}\right), \qquad \ell_j=10^{-20}\quad(j>0),
\end{equation}
where $k$ vanishes outside $[0,2]$ and for $0\le t\le1$,
\[k(t)=\frac{t^2}2,\qquad k(1+t)=\frac{(1+t)^2}2(1-126t^5+420t^6-540t^7+315t^8-70t^9).\]
Thus $P_{\rm sm}=P-K_0$ in \eqref{Eq.refrepair}. Both $P'$ and $K_0'$ are continuous. The supports of the summands of $K_0$ are disjoint. Hence, for $0\le r\le2$,
\[\|K_0^{(r)}\|_\infty=\|k^{(r)}\|_\infty\max_j |J_j|\ell_j^{2-r},\qquad \|K_0^{(r)}\|_2^2=\|k^{(r)}\|_2^2\sum_j|J_j|^2\ell_j^{5-2r}.\]
We give the calculation of the last sum, since its value is used in the estimate of $sR'$. Put $d_j=s_{j+1}-s_j$ and $\Delta_j=p_{j+1}^0-p_j^0$. Differentiating the interpolant twice, we get
\begin{align}
	d_j^2P''(s_j+)&=6\Delta_j-2d_j(2p_j^1+p_{j+1}^1)+2(b_{j0}-b_{j1}),\notag\\
	d_j^2P''(s_{j+1}-)&=-6\Delta_j+2d_j(p_j^1+2p_{j+1}^1)+2(b_{j0}+b_{j1}).\label{Eq.jump.pieces}
\end{align}
At the left endpoint $s_0$ we use \eqref{Eq.realjoin} and there is no $J_0$ in \eqref{Eq.referr.K}. Taking the differences at the other nodes with the rational data specified above, we obtain
\begin{equation}\label{Eq.jump.sum}
	\max_{1\le j\le7011}|J_j|<0.01991,\qquad \sum_{j=1}^{7011}|J_j|^2<0.00046443789 .
\end{equation}
Integrating the squared polynomials on the two unit intervals gives
\begin{equation}\label{Eq.jump.kernel}
	\|k\|_2^2=\frac{588681}{1931540},\qquad \|k'\|_2^2=\frac{700065}{369512},\qquad \|k''\|_2^2=\frac{2303910}{46189}.
\end{equation}
For the uniform bounds use the Bernstein coefficients on $256$ equal subintervals of each unit interval. Thus, with $\ell_*=10^{-20}$, we have
\begin{align}
	\|K_0\|_\infty&<1.52\times10^{-42},\quad \|K_0'\|_\infty<4.55\times10^{-22},\quad \|K_0''\|_\infty<0.242,\notag\\
	\|K_0\|_{H^2}^2&=\left(\ell_*^5\|k\|_2^2+\ell_*^3\|k'\|_2^2+\ell_*\|k''\|_2^2\right)\sum_{j=1}^{7011}|J_j|^2
	<(1.522045\times10^{-11})^2 .\label{Eq.referr.Kbound}
\end{align}

The only real variable terms to be added to $Z_0+P$ on $s>\delta$ are $-K_0$ and $e_{\rm J}$. Use \eqref{Eq.referr.Kbound} and \eqref{Eq.joinprice}, respectively. The term $K_0''$ is estimated in $L^2$ on a target interval enlarged on each side, as explained below. On $[4,6]$ the formula for $P$ and the bound on $P(4)$ give upper bounds $(7.5\times10^{-13},5\times10^{-12},10^{-9})$ on the moduli of the first three terms $P,P',P''$. Any larger bounds allowed by the computations on $[4,\infty)$ are harmless since the corrections vanish for $s\ge6$.

\phantomsection\label{Sub.referr.mesh}

We use $70354$ source intervals between $q_1$ and $32$, where $q_1=(\lceil2^{48}q_0\rceil+1)2^{-48}$ and $0<q_1-q_0<9\times10^{-15}$. For reproducibility we describe the choice in \nolinkurl{residual/geom.h}. Starting at $a=q_1$, put
\[T=4+2.905/a,\qquad h_0=\min\{0.83a/T^2+0.00018(0.006985-a)_+,\,0.018a/T\}.\]
For $a>4.3$ replace $h_0$ by $\min\{0.05,\max\{h_0,0.02(a-4.3)\}\}$. Take $b$ to be $a+2h_0$ rounded to the nearest multiple of $2^{-48}$, stopping at $32$, and use $b$ as the next left endpoint. The choice can be made in double precision. All inequalities on the intervals are checked after the choice has been made.

There are $54920$ targets $I=[a,b]$ with $a<16$ and $b\ge\delta$. Adjoin to $I$ the three intervals on each side to form $J$. For every target, $A>0.00698$, $h>10^{-8}$ and $6h<m-A,B-m<8h$. We also make the enlargement for intervals used only as sources, taking fewer neighbors at the two ends. Set $\varsigma=\max\{m-A,B-m\}/h$. To choose $Y=Y_I$, interpolate the approximate values of $Z_0''$ at the twelve Chebyshev zeros on $[m-\varsigma h,m+\varsigma h]$, then integrate twice with approximate data $Z_0(m),Z_0'(m)$. We regard the resulting binary coefficients as exact rational numbers. There is no interpolation error to estimate in this step since we directly compare this polynomial with $X$.

Write
\begin{align*}
	Y(m+hx)&=\sum_{k=0}^{13}y_kx^k,\qquad r_I(\rho)=\sum_{k=1}^{13}|y_k|\rho^k,\qquad
	T_j(\rho)=h^{-j}\sum_{k=j}^{13}\frac{k!}{(k-j)!}|y_k|\rho^{k-j}.
\end{align*}
For the bounds in Lemma~\ref{Lem.referr.loc} take
\begin{equation}\label{Eq.referr.V}
	V=\frac{|y_1|}h-\sum_{k=2}^{13}\frac{k|y_k|\varsigma^{k-1}}h-e,\qquad W=T_2(\varsigma),\qquad F=T_3(\varsigma).
\end{equation}
Indeed, the disk of center $y_1/h$ and radius $|y_1|/h-V$ contains both derivatives on $J$ and hence all the corresponding chord quotients. We also use $\widehat V,\widehat W,\widehat F$ obtained by replacing $\varsigma$ in \eqref{Eq.referr.V} by $2\varsigma$, and $V_+=T_1(2\varsigma)$. We check $\widehat V>0.73|y_1|/h$ on all the targets. The enlarged disk estimate will be applied to the polynomial $Y$ at complex arguments.

It remains to explain the calculation of $\eps_0,\eps_1,e,E_I,E$. On an intersection $[m_1-r,m_1+r]$ of $I$ or $J$ with one of the Taylor intervals, express the difference between the Taylor polynomial of $Z_0$ and $Y$ as $\sum z_k x^k$, where $x=(s-m_1)/r$. The error in the derivative of order $j$ is bounded by
\[r^{-j}\sum_{k\ge j}\frac{k!}{(k-j)!}|z_k|\]
plus $e_j$ in \eqref{Eq.refcell} and the errors of conversion and translation specified below. For the eight shortest intervals use the three constant enclosures in Subsection~\ref{Sec.refgeo}. We take the maximum over the intersections for the first two bounds and the square root of the sum of the squares times the intersection lengths for the second derivative. Do this separately for $P$ on $[\delta,4]$ and add the two sets of bounds. For the remaining corrections use the uniform bounds above, multiplying the bound for a second derivative by the square root of the length when estimating its $L^2$ norm. Intersections with the junction interval and with the support of $P$ to the right of $4$ are tested with the larger intervals $[0.0069999,0.00700011]$ and $[3.9999,8.0001]$, respectively. Finally we add to both $E_I$ and $E$ the number
\[
	\begin{cases}
		10^{-14},& A>4.0001,\\
		2\times10^{-11},&0.0070001<A\le4.0001,\\
		5\times10^{-9},&A\le0.0070001.
	\end{cases}
\]
This last allowance covers $K_0''$ by \eqref{Eq.referr.Kbound}. We have already included $e_{\rm J}''$ on the intervals meeting the junction. More precisely, on an interval of length $l$ meeting $[0.0069999,0.00700011]$ we use $0.083\sqrt l$ for this term, by \eqref{Eq.joinprice}. In particular, no bound of the form $\|X''-Y''\|_{\infty,J}\ll1$ is needed.
\phantomsection\label{Sec.referr.model}

\phantomsection\label{Sub.referr.ext}

Fix $I$ and use $w=Y_I(s)$ as target. On $[q_1,32]$ we approximate the sources on the positive arm outside $J$ and on the whole negative arm by $\gamma Y_j(\sigma)$ on $I_j$, where $Y_j=Y_{I_j}$ and $\gamma=1,-1$, respectively. Here we need no matching of the polynomials at the common endpoints.

We group the sources according to their positions. In each group $C$ the sign $\gamma$ is fixed. Take a disk of center $c_C$ and radius $r_C$ containing all the disks of centers $y_{j,0}=Y_j(m_j)$ and radii $r_j(1)=r_{I_j}(1)$, $j\in C$. Define
\begin{align*}
	w_C&=\sum_{j\in C}2h_j,\qquad e_C=\sum_{j\in C}2h_j\eps_{0,j},\\
	d_C&=|y_0-\gamma c_C|,\qquad g_C(\rho)=d_C-r_I(\rho)-r_C,
\end{align*}
where $\eps_{0,j}$ is the position error on $I_j$. The following inequalities hold for every group used in the calculation,
\begin{equation}\label{Eq.referr.sep}
	g_C(3)>10^{-7},\qquad \frac{r_C}{d_C-r_I(1)}<0.281,\qquad \frac{\eps_0+\max_{j\in C}\eps_{0,j}}{g_C(1)}<10^{-6}.
\end{equation}
There are at most $664$ groups for one target in the compact calculation, counting both signs. For the overlap near $\delta$ we allow $2048$. In both cases we verify the partition by listing the leaves of the tree in order. The groups of the negative arm cover this list once. The same holds for the positive arm after adjoining the seven omitted leaves.

Here is the construction in \nolinkurl{residual/tree.h}. Start with all intervals and use the center of the smallest rectangle with sides parallel to the axes containing the centers $y_{j,0}$. Take $r_C$ to bound $\max_{j\in C}(|y_{j,0}-c_C|+r_j(1))$. A subdivision is made at the median of the real or imaginary coordinates of $y_{j,0}$, whichever have the larger range. For a given target subdivide if $g_C(3)\le0$ or $r_C>0.280(d_C-r_I(1))$, provided there is more than one interval in $C$. On the positive arm also subdivide if
\[d_C-r_C\le\max_{I_j\subset J}(|y_{j,0}-y_0|+r_j(1)).\]
This last test cannot miss any group containing one of the seven intervals in $J$. At the last level omit just these seven intervals on the positive arm. Check \eqref{Eq.referr.sep} on the resulting list, including the groups of one interval.

For $k=1,2$, put
\[S_k(\rho)=\sum_C\frac{w_C}{g_C(\rho)^k},\qquad U_k=\sum_C\frac{k(\eps_0w_C+e_C)}{g_C(1)^{k+1}}.\]
On the complex disk $|s-m|\le3h$, the sum of the model integrals of $(w-\gamma Y_j(\sigma))^{-k}$ is bounded in modulus by $S_k(3)$. On $I$ the corresponding integral for $X$ has modulus at most $1.001S_k(1)$ and the difference has modulus at most $1.001U_k$. Indeed, in integrating along the segment joining the two denominators we lose a factor of at most $(1-10^{-6})^{-k-1}<1.001$. This calculation takes into account the close approach of different turns on the same arm.

We now treat the two ends. Write
\[d_\circ=\min_{\gamma=\pm1}|y_0-\gamma c_X|-r_I(3).\]
On the compact interval we check $d_\circ>0.001625$, $\eps_0<10^{-8}$ and $|y_0|+r_I(3)<16.5$. For the first $65$ moments we use the exact rational endpoint $q_0$ of the first interval of the table and put
\[\mu_j=\int_0^{q_0}(X(\sigma)-c_X)^j\dd\sigma,\qquad 0\le j\le64.\]
We explain the calculation in \nolinkurl{inner_moments.py}. Take $r=B/T(q_0)$ and use \eqref{Eq.srcu} with $y=p/r$, keeping $\varphi(\delta)$ unchanged. In the rotation formula for $\mathcal J$ use $x_0=B/r$ and $\theta(q_0)$ in place of $\theta(\delta)$. We have $r<0.003501$, $|g|_+<1.000481$, $|H|_+<0.004829$ and $ar(1+|H|_+)<0.000824$, where the majorants are evaluated at $p=r$. In particular $|X-c_X|<0.000824$ on $(0,q_0]$. For $1\le j\le64$ write
\[\mu_j=r(ar)^j\int_0^1 y^j E(ry)^j g(ry)(1+H(ry))^j\dd y.\]
For $0\le l\le13$ calculate $P_l=\Pi_{<10.1}(gH^l)$ and the corresponding majorant $\widehat P_l=\Pi_{<10.1}(\widehat g\widehat H^l)$. For each term $y^\beta E^k$ of $P_l$ use $\mathcal J_{-j-1,\beta,k}$ with the $32$ terms of the rotated integral as above. A term of absolute coefficient less than $10^{-28}$ after collection may be estimated by dividing this coefficient by $\beta+j+1$. Since $14(\sqrt3-1)>10.1$, the error due to the projection in $\mu_j$ is at most
\[
	\frac{r(ar)^j}{10.1+j+1}\left\{|g|_+(1+|H|_+)^j-\sum_{l=0}^{\min(j,13)}\binom jl\widehat P_l(1)\right\}.
\]
The sum of the distance from the computed moment to the stored center and the error, including round-off, is less than $0.93$ times the stored radius for each $1\le j\le64$. The centers and radii are the triples following the first three entries of \nolinkurl{cells.bin}.

These $64$ ordinary moments can also be calculated by \eqref{Eq.seven.lagrange}. In \eqref{Eq.seven.change} change the scales to $s=rz$, $p=ry$ with $r=B/T(q_0)$. In $d(z)$ keep the subtraction $\varphi(\delta)$, since the phase of the curve has not changed. Then $z(1)=q_0/r$ and
\begin{equation}\label{Eq.moments.ordinary}
	\mu_j=r(ar)^j I_{-1-j},\qquad 1\le j\le64 ,
\end{equation}
where $I_L$ is evaluated with the new scale and endpoint phase $\theta(q_0)$. In this calculation retain degrees below $45/4$ and divide the omitted mass in \eqref{Eq.seven.total} by $45/4+j+1$. As before, $i\le13$ and the powers of $Q$ through $18$ suffice. The rotated integral is computed with $40$ terms. The program \nolinkurl{incoming.py} with the argument \nolinkurl{ordinary} gives a maximum ratio below $0.893$, including the radii of the new intervals. The moment of order zero is $q_0$ itself.

If $\widehat\mu_j$ are the centers of their enclosures, we use
\begin{equation}\label{Eq.referr.deep}
	C_k(w)=\sum_{\gamma=\pm1}\sum_{j=0}^{64} \binom{k+j-1}j\frac{\gamma^j\widehat\mu_j}{(w-\gamma c_X)^{k+j}}.
\end{equation}
The center $c_X=(4061677824099667-1374605152351101\ii)/2^{54}$ is exact. For $\widehat\mu_0$ take the double precision value of $q_0$ with error at most $10^{-18}$. With $d'=0.00149$, $\xi=0.000824/d'$, the error of truncation for one sign is bounded by
\[\frac{0.0035}{(d')^k}\binom{k+64}{65}\frac{\xi^{65}}{(1-\xi)^k}.\]
This is less than $10^{-16}$ for $k=1$ and $10^{-11}$ for $k=2$. For one sign the sums of the absolute values of the terms of \eqref{Eq.referr.deep} with distance $d'$ in the denominators are bounded by $2.4,1700$, respectively. The same sums with the radii in place of $|\widehat\mu_j|$ are bounded by $2\times10^{-15},6\times10^{-13}$. The short integral from $q_0$ to $q_1$ is estimated separately. On $[q_0,q_1]$ we have $|X-c_X|<0.236q_1<0.00083$ by the relative radius estimate at the center.

For $\sigma\ge32$, replace $X$ by \eqref{Eq.referr.laurent} with the centers $\widehat l_j$ of the coefficient disks. Put $t=32/\sigma$ and
\[Z_\infty(t)=32+\sum_{j=3,5,7,9}\widehat l_j t^{j+1}/32^j.\]
Adding the two arms before making the change of variables, we obtain
\begin{equation}\label{Eq.referr.far}
	\int_0^1\frac{64w}{w^2t^2-Z_\infty(t)^2}\dd t,\qquad \int_0^1\frac{64(w^2t^2+Z_\infty(t)^2)}{(w^2t^2-Z_\infty(t)^2)^2}\dd t.
\end{equation}
We have $|\widehat l_j|<0.001$, $|l_j-\widehat l_j|<10^{-16}$. For $|t|\le1.25$, $|Z_\infty(t)-32|<0.001$, so $|w^2t^2-Z_\infty(t)^2|>500$. In particular the two integrands are bounded by $2.2$ and $1$, respectively. For real $\sigma\ge32$ the moduli of the two original denominators during the replacement are at least $\sigma-17$. The integrals of $2(\sigma-17)^{-2}$ and $4(\sigma-17)^{-3}$ are less than one. This gives a bound of one for the integral of the absolute values of the derivatives of either kernel with respect to the target or the source, summed over both arms. Since \eqref{Eq.referr.laurent} holds exactly on $[32,\infty)$, the coefficient errors give an error less than $10^{-13}$ in each integral.

Set $d'_0=d_\circ-0.00083$, $d'_1=d_\circ-0.00125$ and
\[P_2=\frac{0.0071}{(d'_0)^2},\qquad P_3=\frac{0.0142}{(d'_0)^3}.\]
These bound the integrals of the absolute target derivatives of the two kernels from $0$ to $q_1$, including both signs. Indeed, from $0$ to $q_0$ the distances are at least $d'_0$ and on the remaining interval, of length less than $10^{-14}$, they are at least $d'_1$. It follows that the total errors from the integrals considered in this subsection are at most
\begin{align}
	A_R&=0.16\left(1.001U_1+10^{-12}+\frac{2\times10^{-14}}{d'_1}+(P_2+1)\eps_0\right),\label{Eq.referr.AR}\\
	A_{\mathfrak D}&=0.16 b V_+\left(1.001U_2+10^{-10}+\frac{2\times10^{-14}}{(d'_1)^2}+(P_3+1)\eps_0\right)\notag\\
	&\quad+0.16 b\eps_1\{1.001S_2(1)+P_2+1\}.\label{Eq.referr.AD}
\end{align}
In the last line we have estimated the contribution of the difference $v-Y'$ in the factor multiplying the second order kernel in \eqref{Eq.referr.D}.

\phantomsection\label{Sub.referr.eval}

For the local integrals on $J$ use \eqref{Eq.referr.L1} and \eqref{Eq.referr.L2} with $Z=Y$. Define
\[F_Y(s,\sigma)=\frac{E_Y(s,\sigma)-Y''(s)/2}{\sigma-s}.\]
This is a polynomial in $s,\sigma$. We compute $d_Y,E_Y,F_Y$ successively by synthetic division in the source variable. Thus we avoid subtracting nearly equal numbers for $\sigma$ close to $s$. With $u=Y'(s)$, we obtain
\begin{equation}\label{Eq.referr.L2model}
	\frac{L_{2,Y}}u=\frac{\Lambda_1}{u^2}-\frac{Y''(s)\Lambda}{u^3}+ \int_J\frac{-2F_Y+E_Y^2(2d_Y+u)/d_Y^2}{u^3}\dd\sigma.
\end{equation}
For $|s-m|\le3h$ and $|\sigma-m|\le2\varsigma h$, we have
\[|u|,|d_Y|\ge\widehat V,\qquad |E_Y|\le\widehat W/2,\qquad |F_Y|\le\widehat F/6\]
by integration along the segment joining $s$ and $\sigma$. The Bernstein ellipse of parameter $2.8$ for $J$ lies in this source disk. Indeed its semimajor axis is $(2.8+1/2.8)l/4$, and $|(A+B)/2-m|<h$. In the target disk take $\Lambda=\log(B-s)-\log(s-A)$, using logarithms real on the positive axis. The distances to $A,B$ are between $3h$ and $11h$, and $|\Lambda|<8$. With $d_*=\min\{m-A,B-m\}-3h$, the bounds for $L_{1,Y}$ and $L_{2,Y}/u$ on the disk are therefore
\begin{align}
	m_1&=\frac8{\widehat V}+\frac{l\widehat W}{2\widehat V^2},\notag\\
	m_2&=\frac2{d_*\widehat V^2}+\frac{8\widehat W}{\widehat V^3}
	+l\left(\frac{\widehat F}{3\widehat V^3}+\frac{3\widehat W^2}{4\widehat V^4}\right).\label{Eq.referr.localM}
\end{align}

Apply the $24$ point Gauss-Legendre formula to the regular integrals in \eqref{Eq.referr.L1}, \eqref{Eq.referr.L2model} and \eqref{Eq.referr.far}. In general, if an integrand is holomorphic and bounded by $M$ on the Bernstein ellipse of parameter $\rho$ and its interior, the error of the $n$ point formula divided by the interval length is bounded by
\begin{equation}\label{Eq.referr.gauss}
	8M\rho^{-2n}/(1-\rho^{-1}).
\end{equation}
Indeed, truncate its Chebyshev series at degree $2n-1$ and use positivity of the weights to bound the error by twice the uniform norm of the tail. For the local integrals the factor multiplying $M$ in \eqref{Eq.referr.gauss} is less than $4.3\times10^{-21}$. For the two integrals at infinity take $\rho=2.5$. The ellipse lies in $|t|\le1.25$ and the factor is less than $1.1\times10^{-18}$.

On each $I_j$ of a group $C$ use the $16$ point Gauss-Legendre formula with nodes $\sigma_\alpha$ and weights $w_\alpha$. We check $r_j(3)\le3.201r_j(1)$. For $s\in I$ and $\sigma$ in the Bernstein ellipse of parameter $4.5$ for $I_j$, we have $|\sigma-m_j|<3h_j$ and hence
\[|w-\gamma Y_j(\sigma)|\ge d_C-r_I(1)-3.201 r_C>0.1g_C(1).\]
Here we have used $|y_{j,0}-c_C|+r_j(1)\le r_C$ and \eqref{Eq.referr.sep}. Thus \eqref{Eq.referr.gauss} gives an error less than $2\times10^{-18} w_C/g_C(1)^k$ for a group.

To evaluate these sums we compute the discrete moments
\[M_{C,n}=\sum_{j\in C}\sum_{\sigma_\alpha\in I_j}w_\alpha \left(\frac{Y_j(\sigma_\alpha)-c_C}{r_C}\right)^n,\qquad 0\le n\le29.\]
We use
\begin{equation}\label{Eq.referr.group}
	\frac1{(w-\gamma c_C)^k}\sum_{n=0}^{29}\binom{n+k-1}n M_{C,n} \left(\frac{\gamma r_C}{w-\gamma c_C}\right)^n .
\end{equation}
This is a truncation of the expansion of the quadrature sum. In particular we do not require the quadrature to be exact for powers of $Y_j$ up to degree $29$. With $x=r_C/|w-\gamma c_C|<0.281$, the tail in units of $w_C/g_C(1)^k$ is at most $x^{30}$ for $k=1$ and $(1+30(1-x))x^{30}$ for $k=2$. Both are less than $2\times10^{-15}$. On the overlap we include the two further terms with $n=30,31$ in \eqref{Eq.referr.group}. The same upper bounds for the tails apply.

\phantomsection\label{Sub.referr.interp}

Denote by $R_I,\mathfrak D_I$ the two continuous model expressions obtained by using $Y_I$ in the transport terms and the local integrals, $Y_j$ in the other integrals on $[q_1,32]$, and \eqref{Eq.referr.deep}, \eqref{Eq.referr.far} at the ends. Conjugation in the transport terms is applied to the coefficients of the polynomial, leaving the variable unchanged. Both expressions are holomorphic for $|s-m|\le3h$. By \eqref{Eq.referr.localM}, with $Q=m+3h$,
\begin{align}
	|R_I|&\le M_R=|y_0|+r_I(3)+QV_++0.16\{S_1(3)+8+m_1\},\notag\\
	|\mathfrak D_I|&\le M_{\mathfrak D}=Q^2\widehat W+0.16 QV_+\{S_2(3)+4500+m_2\}.\label{Eq.referr.M}
\end{align}
For instance the contributions of the two ends to the braces in the first inequality are bounded by $2\cdot2.4+2.2<8$.

Take $n=20$ on the compact interval and $n=26$ on the overlap. We interpolate in the target variable at
\begin{equation}\label{eq:target-cos}
 s_j=m+h\cos\frac{(2j+1)\pi}{2n},\qquad 0\le j<n.
\end{equation}
The ellipse of parameter $5.5$ lies in the disk of radius $3h$. At these nodes each Chebyshev polynomial of degree at least $n$ agrees up to sign with one of degree less than $n$ or vanishes. Thus the interpolation error is bounded by twice the sum of the absolute values of the omitted coefficients, hence by $4M5.5^{-n}/(1-1/5.5)$ if the bound on the disk is $M$. If the errors at the nodes are bounded by $\epsilon$, their interpolant has coefficients satisfying
\[
 |a_0|^2+\frac12\sum_{k=1}^{n-1}|a_k|^2\le\epsilon^2,\qquad
 \sum_{k=0}^{n-1}|a_k|\le\sqrt{2n-1}\,\epsilon .
\]
The first inequality follows by discrete orthogonality and the second by the Cauchy-Schwarz inequality.

We first add the quadrature errors for the three source regions. By \eqref{Eq.referr.gauss} and the estimate of the tail of \eqref{Eq.referr.group} we can take
\begin{align}
 \epsilon_{Q,1}&=2.1\times10^{-15}S_1(1)+4.3\times10^{-21}\frac{l\widehat W}{2\widehat V^2}+2.2\cdot1.1\times10^{-18},\notag\\
 \epsilon_{Q,2}&=2.1\times10^{-15}S_2(1)+4.3\times10^{-21}l\left(\frac{\widehat F}{3\widehat V^3}+\frac{3\widehat W^2}{4\widehat V^4}\right)+1.1\times10^{-18}.\label{eq:target-quad}
\end{align}
In each row of \nolinkurl{node_cert.bin} denote the four entries after the index by $\mathfrak C_R,\mathfrak C_{\mathfrak D},E_R,E_{\mathfrak D}$. The first two bound the sums of the absolute values of the coefficients of the two computed interpolants. The other two bound the errors in the nodal values prior to adding \eqref{eq:target-quad}. Consequently,
\begin{align}
 \sup_I|R_I|&\le\mathfrak C_R+\sqrt{2n-1}(E_R+0.16\epsilon_{Q,1})+\frac{4M_R5.5^{-n}}{1-1/5.5},\notag\\
 \sup_I|\mathfrak D_I|&\le\mathfrak C_{\mathfrak D}+\sqrt{2n-1}(E_{\mathfrak D}+0.16bV_+\epsilon_{Q,2})+\frac{4M_{\mathfrak D}5.5^{-n}}{1-1/5.5}.\label{Eq.referr.interp}
\end{align}
Adding \eqref{Eq.referr.trans}, \eqref{Eq.referr.AR} and \eqref{Eq.referr.AD} to the two bounds in \eqref{Eq.referr.interp}, respectively, gives numbers $B_R(I)$ and $B_{\mathfrak D}(I)$ with
\[\|R\|_{\infty,I}\le B_R(I),\qquad \|\mathfrak D\|_{L^2(I)}\le\sqrt{2h}\,B_{\mathfrak D}(I).\]
Thus, summing over all target intervals and restricting all the norms in the next display to $[\delta,16]$, we have
\begin{align}
	\|R\|_{L^\infty(\delta,16)}&\le\max_I B_R(I),\qquad
	\|R\|_*^2\le\sum_I\frac{2h}a B_R(I)^2,\notag\\
	\|f\mathfrak D\|_*^2&\le\sum_I\frac{2h}a\|f\|_{\infty,I}^2B_{\mathfrak D}(I)^2,\qquad f=1,v,sv.\label{Eq.referr.sum}
\end{align}
Here $\|v\|_{\infty,I}\le V_++e$. The second bound on a single interval is a mean square estimate. We will need a different argument for \eqref{Eq.referr.spike}.
\phantomsection\label{Sec.referr.round}

\phantomsection\label{Sub.referr.round}

We detail the roundoff estimates in the calculation of \eqref{Eq.referr.sum}. The source and target evaluations in \nolinkurl{run-proof.sh} are made by \nolinkurl{nodes_ext.cc} and \nolinkurl{local_eval.cc}, respectively. The former supplies the exterior contribution at each node to the latter. The positive bounds used in passing to the entire interval are assembled in \nolinkurl{continuum_assemble.py}. We use rounding to nearest in binary arithmetic with $53$ bits in double precision and at least $64$ bits in extended precision. In the calculation the extended format has $64$ bits in the significand and $15$ bits in the exponent. The assertions must be enabled. Reassociation and contraction of floating point expressions are disabled as in \nolinkurl{run-proof.sh}.

Put $u=1.12\times10^{-16}$, $u_L=6\times10^{-20}$ and $\gamma_n(x)=nx/(1-nx)$. For a product of at most $n$ factors $1+\epsilon_i$ with $|\epsilon_i|\le x$, we use the bound $\gamma_n(x)$ for its difference from one. In a sum with possible cancellations we apply this bound to the sum of the absolute values of the terms. Expanding in real and imaginary parts, the error in a complex product is at most $5u|z_1||z_2|$. The errors in computing the modulus by squaring the components, adding and taking the square root, and in computing the quotient by multiplying by the conjugate and dividing by the squared modulus, are at most $4u|z_1|$ and $12u|z_1|/|z_2|$, respectively. The same estimates hold with $u_L$ in extended precision.

For the polynomial comparison, the positive intersection half-lengths are at least $2^{-62}$ since the endpoints are double precision numbers greater than $0.003$. The binomial coefficients are at most $2^{48}$ and the two derivative rescalings cost at most $2^{124}$. Even allowing $10^{10}$ operations, the absolute error from underflow estimated with $2^{-1022}$ per operation is less than $10^{-40}$, which is included in the comparison bounds.

The estimates of Subsection~\ref{Sec.refgeo} include the errors in using the binary coefficients of \nolinkurl{cells.bin}. We use the bounds on the two parts of each midpoint and on each half-length recorded there. The outward rounding of the endpoints enlarges the ranges used to compare the polynomials and the lengths used to sum the squared errors. The enclosures themselves need only hold on the original intervals.

We give details for the translation of coefficients, since the difference of the two polynomials can be very small. For $p(x)=\sum_j p_j x^j$ with $x=\alpha+\beta t$, $|t|\le1$, $\beta\ge0$, let $d'$ be the half-length before translation and put
\[A_k(p)=(d')^{-k}\sum_{j\ge k}\frac{j!}{(j-k)!}|p_j|\max\{1,|\alpha|+\beta\}^{j-k}.\]
Write $A_k$ for the sum for the two polynomials. To translate to $[m_1-r,m_1+r]$, use $\alpha=(m_1-m_0)/d_0$, $\beta=r/d_0$ for the Taylor polynomial and $\alpha=(m_1-m)/h$, $\beta=r/h$ for $Y$. The sums and differences forming $m_1,r$ are exact in extended precision. For the Taylor midpoint the high part is subtracted first.

Starting with the array of coefficients of a polynomial of degree $n$, for $i=1,\ldots,n$ replace $p_j$ by $p_j+\alpha p_{j+1}$ in the order $j=n-1,\ldots,i-1$. Then multiply the $j$-th coefficient by $\beta^j$. In the binomial expansion of any one output, a term is passed down by at most $48$ multiplications and additions and retained at its own degree through at most $48$ further additions. At most $48$ multiplications are needed for the power of $\beta$. The total number of factors $\alpha,\beta$ in a term is at most $48$, and their calculation with the stored midpoint and half-length takes at most three operations each. Including the rescaling for the derivative, $400$ operations along a term suffice. Thus after division by $r^k$ the contribution of the roundoff in extended precision is at most $\gamma_{400}(u_L) A_k$. In this argument the factor $\beta^j$ must be retained before dividing by $r^k$, since $r$ can be much smaller than $d'$.

Except on the eight intervals treated by direct evaluation, we have $d_0/m_0>10^{-9}$ and $|\alpha|+\beta<1.0001$. Conversion of the center and half-length changes the normalized variable by less than $1.4\times10^{-16}$. For the Taylor polynomial, $d_0 A_{k+1}(p)\le48 A_k(p)$. Applying this also to the change of argument, and including the relative change of $d_0^{-k}$, we can use the following allowances for orders $0,1,2$,
\[2\times10^{-16}A_0+6\times10^{-14}d_0 A_1,\qquad 5\times10^{-14} A_1,\qquad 5\times10^{-14} A_2.\]
For a direct enclosure of the three derivatives, the three center values are temporarily used as the value and derivatives at $m_1$ of a quadratic. To compare them with the corresponding derivatives of $Y$ throughout the intersection, add $r(A_1+r A_2)$ for the position and $r A_2$ for the first derivative. The three radii of the direct enclosure are added separately.

\phantomsection\label{Sub.referr.mom}

To compute the moments in \eqref{Eq.referr.group}, the leaves use the $16$ point Gauss rule in real and complex ball arithmetic. When a child disk of center $c$ and radius $r$ is joined to $C$, its normalized coordinate $z$ becomes $\alpha+\beta z$ with $\alpha=(c-c_C)/r_C$ and $\beta=r/r_C$. The contribution to the $j$-th moment of $C$ is
\begin{equation}\label{eq:target-moment}
 \sum_{k=0}^j\binom jk\alpha^{j-k}\beta^k M_{{\rm child},k}.
\end{equation}
Indeed, the weights of the child do not change. This is also the coefficient of degree $j$ in the product of $\exp(\alpha t)$ and $\sum_k M_{{\rm child},k}(\beta t)^k/k!$, multiplied by $j!$. The two programs \nolinkurl{cluster_moments.py} and \nolinkurl{seam_independent/moments.py} compare all these enclosures with the stored values. The discrepancies in modulus are less than $4.686\times10^{-16}w_C$ and $10^{-16}w_C$, respectively. Writing $|x+\ii y|_1=|x|+|y|$, we can therefore use radii $10^{-15}$ and $2\times10^{-16}$ times the respective upper bounds for $w_C$ in this norm. Here we have used $|z|_1\le\sqrt2|z|$.

We describe the propagation of these errors in \nolinkurl{nodes_ext.cc} and \nolinkurl{seam_independent/nodes_ld.cc}. The entries of a complex ball are a center and an error radius in $|\cdot|_1$. Write $a,b,c$ for centers, $r_a,r_b,r_c$ for radii, and $p=53,64$ for the two precisions. If $z$ is the rounded sum of $a,b$, the radius before outward rounding is $r_a+r_b+2^{2-p}|z|_1$ for $p=53$ and $r_a+r_b+2^{3-p}|z|_1$ for $p=64$. For the center computed from $ab+c$ it is
\begin{equation}\label{eq:target-balls}
 r_c+r_a(|b|_1+r_b)+r_b|a|_1+\nu_p(|a|_1|b|_1+|c|_1),\qquad
 \nu_{53}=2^{-49},\quad \nu_{64}=2^{-59}.
\end{equation}
The first three terms follow by submultiplicativity. In the last term the error on each real product passes through at most two more additions. Hence $\gamma_3(2^{-p})<\nu_p$. In calculating a reciprocal take the computed center $z$ as an approximation, then enclose $1-az$ with the full input ball. If $d$ bounds its norm, the program checks $d<0.01$ and takes $1.02d|z|_1$ for the radius, since $d/(1-d)<1.02d$ for $0<d<0.01$.

Each nonnegative radius expression has at most $22$ elementary operations, including the conversion of the radius to double precision. The multiplier $1+2^{-42}$ covers the error since $\gamma_{22}(2^{-52})<5\times10^{-15}$. An additive $10^{-270}$ covers underflow. For example, the exterior denominators have modulus greater than $10^{-7}$, the normalized powers in \eqref{Eq.referr.group} have modulus at most one and the weights sum to less than $64$ on the two arms. The conversion of a center from extended to double precision is charged by adding the absolute changes in both coordinates to the radius.

We give a second check of the exterior balls. The children of $C$ can be combined without using exponential series. For $N=29,31$, respectively, form the polynomial
\begin{equation}\label{eq:moment-shift}
 P_C(z)=\sum_\alpha w_\alpha\left(z+\frac{Y_j(\sigma_\alpha)-c_C}{r_C}\right)^N
 =\sum_{i=0}^N\binom Ni M_{C,i}z^{N-i},
\end{equation}
where each source node belongs to its own interval $I_j$. The contribution of a child is $\beta^N P_{\rm child}((z+\alpha)/\beta)$ with the two numbers in \eqref{eq:target-moment}. The program \nolinkurl{extras/moment_check.py} applies this formula to all $140707$ and $256525$ disks. The bounds on the moment errors divided by $w_C$ are $4.686\times10^{-16}$ and $10^{-16}$. We also check the two covers, the radii, the six sums $S_k(1),S_k(3),U_k$ and the derivative bounds with directed enlargements in \nolinkurl{extras/tree_check.cpp}. There are at most $685$ groups on either mesh for one target, counting both signs.

For each node and each group put $z=w-\gamma c_C$, $\rho=r_C/|z|$. Evaluate \eqref{Eq.referr.group} in increasing powers, accumulating the even and odd positions of the groups in the list separately. In this calculation $u_L$ can be replaced by $\epsilon=2^{-64}$. The cosine nodes in normalized coordinates are replaced by dyadics with absolute error less than $\epsilon$. The nonconstant part of $Y$ has error at most $42\epsilon r_I(1)$, since the node perturbation costs at most $13\epsilon$ and the Horner evaluation at most $\gamma_{26}(\epsilon)$. By $d_C>r_I(3)\ge3r_I(1)$ we have $r_I(1)/|z|<1/2$. Subtracting the centers first, the error in $z$ is less than $25\epsilon |z|$. The relative errors in the reciprocal and its square are less than $33\epsilon$ and $72\epsilon$, respectively.

For a term of order $i$ the error of the arithmetic is bounded by $(510+45i)\epsilon$ times its absolute majorant. Indeed each power costs at most $34\epsilon$ for the ratio and $6\epsilon$ for one complex multiplication. There are at most $32$ terms in the inner sum and $343$ groups in a partial sum. With the final addition, the two complex multiplications by the moment and the reciprocal factor and the multiplication by $i+1$, the constant part costs at most $72+32+343+1+12+1$ rounding units before allowing for products of errors. The slack in $510+45i$ covers these products for $i\le31$. The mean of $i$ with weights $\binom{k+i-1}i\rho^i$ is at most $k\rho/(1-\rho)<0.79$ for $k=1,2$. Adding the moment errors we obtain the following bound on the error of either sum over all groups,
\begin{equation}\label{eq:forward-exterior}
 \eta\sum_C\frac{w_C}{(|w-\gamma c_C|-r_C)^k},\qquad
 \eta=\begin{cases}5.4\times10^{-16}&(N=29),\\1.55\times10^{-16}&(N=31).\end{cases}
\end{equation}
Here the error in the positive sum itself costs less than a relative $10^{-12}$, by $\rho<0.281$ and the bound on the number of groups. In \nolinkurl{extras/exterior_check.cpp} we add \eqref{eq:forward-exterior} to the distance to the stored center, multiply by $1+10^{-12}$ and add $10^{-260}$. The result is less than the stored radius in every case. This last test uses the Euclidean norm, which suffices in the interpolation estimate.

For a second calculation of the remaining nodal terms we keep these exterior balls and use $192$ bit complex balls in \nolinkurl{extras/node_check.py}. For $s=s_j$, $r=\sigma-s$, $u=Y'(s)$, the two regular integrands are evaluated directly as
\begin{equation}\label{eq:target-direct}
 \frac1{Y(s)-Y(\sigma)}+\frac1{ur},\qquad
 \frac1{(Y(s)-Y(\sigma))^2}-\frac1{u^2r^2}+\frac{Y''(s)}{u^3r}.
\end{equation}
The source nodes of the $24$ point rule are disjoint from the target nodes, as verified in the divisions. We restore the logarithm and finite part in \eqref{Eq.referr.L2model}, and evaluate \eqref{Eq.referr.deep}, \eqref{Eq.referr.far} and the transport terms before taking the cosine transform. If $e_{1j},e_{2j}$ are the two exterior radii and $a_k$ are the resulting coefficients for the first expression $R_I$, we check
\begin{equation}\label{eq:target-repeat}
 \sum_{k=0}^{n-1}|a_k|+\sqrt{2n-1}\max_j\frac{e_{1j}}{2\pi}
 \le\mathfrak C_R+\sqrt{2n-1}\,E_R.
\end{equation}
For $\mathfrak D_I$ the corresponding radius is $|s_jY'(s_j)|e_{2j}/(2\pi)$. This comparison only uses the combinations of the entries occurring in \eqref{Eq.referr.interp}. It includes the evaluation of \eqref{eq:target-direct} at the true nodes and the errors in the cosine transform.

\phantomsection\label{Sub.referr.final}

To compute the sums in \eqref{Eq.referr.sum} read $44$ consecutive binary64 numbers per row in \nolinkurl{tiles.bin}. Counting from zero, entries $0,1,2,3$ give $a,b,m,h$ and entries $4,5$ give the endpoints of $J$. Entry $41$ gives the lower speed bound. On each of the $54920$ compact target intervals we use the row with the same index in \nolinkurl{new_sums.bin} and \nolinkurl{node_cert.bin}. In the second file the four entries after the index bound the two polynomial contributions and the two errors in their nodal values. We add the interpolation, exterior, local and transport errors before squaring.

The first nine rows below use all the intervals having intersection of positive length with the specified range. Thus an interval containing a division point in its interior is used in both adjacent rows. In the last row it is used only once. In each row the four entries after the number of intervals are upper bounds. They can be recovered from \nolinkurl{compact.csv} by \nolinkurl{bands.py} in the verification archive. The interval endpoints are compared before summation, including the checks $a=m-h$, $b=m+h$ and $b_i=a_{i+1}$.
\begin{center}
	\small
	\begin{tabular}{|l|r|r|r|r|r|}
		\hline
		Range & Number & $10^9\|R\|_\infty$ & $10^7\|\mathfrak D\|_*$ & $10^6\|v\mathfrak D\|_*$ & $10^7\|sv\mathfrak D\|_*$\\
		\hline
		$[\delta,0.01]$ & $27061$ & $0.2483$ & $3.0962$ & $27.6073$ & $2.1774$\\\hline
		$[0.01,0.02]$ & $19773$ & $0.0638$ & $0.9846$ & $6.0498$ & $0.7038$\\
		$[0.02,0.04]$ & $5125$ & $0.2702$ & $0.7021$ & $1.7518$ & $0.5346$\\\hline
		$[0.04,0.08]$ & $1386$ & $0.6931$ & $3.4052$ & $4.5666$ & $2.8021$\\
		$[0.08,0.15]$ & $542$ & $0.3561$ & $3.3063$ & $2.6676$ & $2.7636$\\\hline
		$[0.15,0.4]$ & $447$ & $0.6854$ & $2.4780$ & $1.1089$ & $1.9669$\\
		$[0.4,1]$ & $225$ & $0.0921$ & $0.0825$ & $0.0090$ & $0.0488$\\\hline
		$[1,4]$ & $216$ & $0.0422$ & $0.0302$ & $0.0031$ & $0.1062$\\
		$[4,16]$ & $153$ & $0.0606$ & $0.3920$ & $0.0392$ & $2.6271$\\
		\hline
		$[\delta,16]$ & $54920$ & $0.6931$ & $6.3128$ & $28.8269$ & $5.6363$\\
		\hline
	\end{tabular}
\end{center}
The calculation also gives
\[\|R\|_{*,[\delta,16]}<4.803\times10^{-10},\qquad \min_I d_\circ>0.001625 .\]
Adding the contribution of $s>16$ estimated in Section~\ref{Sub.explicit}, we get \eqref{Eq.referr.main}. For example, the estimate involving $v\mathfrak D$ gives
\[\|svR'f\|_{L^2(\delta,\infty)}\le4\times10^{-5}\|\sqrt s\,f\|_{L^\infty(\delta,\infty)}.\]

We prove \eqref{Eq.referr.spike}. Let $\eta_{\mathfrak D}$ denote the sum of the last two terms on the right hand side of the second inequality in \eqref{Eq.referr.interp}. On the interval $I=[0.02996685883\ldots,0.02997174107\ldots]$ containing $s_*$ the calculation gives
\begin{align}
	0.02996&<a<b<0.03,\qquad l<3.5\times10^{-5},\quad \Delta>1.4\times10^{-5},\quad P_0<2\times10^{-5},\notag\\
	V&>19.7,\quad W<8.2\times10^4,\quad F<2.6\times10^8,\quad e<10^{-9},\notag\\
	\mathfrak C_{\mathfrak D}&+\eta_{\mathfrak D}+A_{\mathfrak D}<10^{-7},\qquad \|X''+K_0''-Y''\|_{\infty,J}<0.042.\label{Eq.referr.spikedata}
\end{align}
The last bound is obtained by taking the maximum of the second derivative errors on the intersections in Subsection~\ref{Sub.referr.mesh} before including $-K_0$. At the node $s_*=s_{3881}$ the rational data give $0.0199<|J_{3881}|<0.02$, and $s_{3882}-s_*>2\times10^{-8}$. By \eqref{Eq.referr.K},
\[k''(1+t)<-12\quad(0.375\le t\le0.38),\qquad \sup_{0\le t\le1}|k'''(1+t)|<120 .\]
For the first inequality take the Bernstein coefficients on the indicated interval. For the second take them on $50$ equal subintervals of $[0,1]$. The rational comparisons are given in \nolinkurl{micro_spike.py}. It follows that for $s$ in \eqref{Eq.referr.spike},
\begin{equation}\label{Eq.referr.jump}
	s^2|X''(s)-Y''(s)|\ge0.02996^2(12\cdot0.0199-0.042)>1.766\times10^{-4}.
\end{equation}

We still have to estimate the difference in \eqref{Eq.referr.L2} at such an $s$. Put $f=X''-Y''$. By \eqref{Eq.referr.Kbound} and \eqref{Eq.referr.spikedata}, $\|f\|_{\infty,J}<0.284$. We claim that
\[|f'(\sigma)|<2.5/\ell_*,\qquad |\sigma-s|\le0.05\ell_* .\]
Indeed, the Taylor interval with index $2648$ has left endpoint $s_*$ and half-length greater than $1.5\times10^{-5}$. The bound on the disk gives $|Z_0'''|\le 6\cdot64.01/(4.5\times10^{-5})^3$. On the interval of $P$ to the right of $s_*$, $|P''|<0.041$. Applying Markov's inequality to this cubic gives $|P'''|\le18\cdot0.041/(2\times10^{-8})$. The sum of these two bounds, $F$ in \eqref{Eq.referr.spikedata} and $120\cdot0.02/\ell_*$ is less than $2.5/\ell_*$. In this neighborhood there are no other terms in $X$. In particular the pointwise finite part is defined there.

Write $H_Z$ for the principal value in \eqref{Eq.referr.L2}. In the part $r=|\sigma-s|\le0.05\ell_*$ of $H_X-H_Y$, pair the two terms $E_f^*(s,s\pm r)$. Their difference is bounded by $r\sup|f'|/3$, giving $0.05\cdot2.5/3$ after integration. Up to $2\ell_*$ use $|E_f^*|\le0.284/2$. For larger $r$ use \eqref{Eq.referr.spikedata} for $f+K_0''$ and the identity obtained by integrating $K_0''$ twice, which gives
\[|E_{K_0''}^*(s,s\pm r)|\le\frac{2\|K_0\|_{\infty,J}}{r^2}+\frac{\|K_0'\|_{\infty,J}}r.\]
On $J$ the bounds on $k,k^\prime$ and the jumps in \eqref{Eq.referr.K} give $\|K_0\|_{\infty,J}<1.52\times10^{-42}$ and $\|K_0'\|_{\infty,J}<4.55\times10^{-22}$. Integrating the last bound against $\dd r/r$ on both sides gives less than $0.054$. Hence
\[|H_X-H_Y|\le0.05\cdot2.5/3+0.284\log40+0.042\log\left(\frac{2\times10^{-5}}{2\ell_*}\right)+0.054<2.595.\]
Taking the difference in \eqref{Eq.referr.L2} as in Lemma~\ref{Lem.referr.loc}, now pointwise, we have
\begin{align*}
	\frac{s}{2\pi}|L_{2,X}-L_{2,Y}|
	&\le0.16s\left\{\frac{2e}{\Delta V^2}+\frac{2\cdot2.595}{V^2}
	+\frac{4e}{V^3}\left(\frac W2+\frac{lF}6\right)\right.\\
	&\qquad\left.+\frac{3l(W+0.284)\cdot0.284}{2V^3}+\frac{9leW^2}{4V^4}\right\}
	<6.51\times10^{-5}.
\end{align*}
Subtracting this bound and $10^{-7}$ in \eqref{Eq.referr.spikedata} from \eqref{Eq.referr.jump}, we obtain $|\mathfrak D(s)|>1.11\times10^{-4}$. This proves \eqref{Eq.referr.spike} and completes the proof of Proposition~\ref{Prop.referror}.
\phantomsection\label{Sub.explicit}

We explain why it suffices to prescribe a Laurent polynomial at infinity in the construction of the reference curve. This observation enables us to avoid an auxiliary integral equation at infinity. For a solution of \eqref{Eq.profile}, the coefficients in the Laurent series at infinity will change.

Let $Y_0$ be the comparison curve defined by integration of the velocity in Subsection~\ref{Sec.prof.compare}, $e=X-Y_0$ and $R_0=\mathcal R(Y_0,\id)$. We will use two facts about this given curve. First, $e$ vanishes outside $[\delta,6]$, $\|e\|_1<5.21\times10^{-14}$ and $|X|,|Y_0|\le6.1$ on $(0,6]$, by Lemma~\ref{Lem.directcomparison}. Secondly, the calculation in Lemma~\ref{Lem.directmoments} gives
\begin{equation}\label{Eq.Rinfty}
	|R_0(8/x)|\le10^{-16}|x|^3,\qquad |x\partial_x(R_0(8/x))|\le3\times10^{-14}|x|^3,\qquad |x|\le1.
\end{equation}
Here $R_0(8/x)$ denotes the holomorphic extension from positive $x$. Conjugation in the transport term acts only on the coefficients. Both lemmas use only the prescribed functions and their geometry. In particular their proofs are independent of the estimates for $R,R'$.

\begin{proposition}\label{Prop.explicitfar}
	For the curve \eqref{Eq.refreplace} we have
	\begin{equation}\label{Eq.explicit}
		|R(s)|\le 1.22\times10^{-12}s^{-3},\qquad |sR'(s)|\le2.8\times10^{-11}s^{-3},\qquad s\ge8.
	\end{equation}
\end{proposition}

\begin{proof}
	For $s\ge8$ set $w=X(s)=Y_0(s)$. Since the two curves agree in a neighborhood of the target, adding the two fractions for the opposite arms gives
	\[R(s)-R_0(s)=-\frac{w}{\pi\ii}\int_\delta^6\frac{X(\sigma)^2-Y_0(\sigma)^2}{(w^2-X(\sigma)^2)(w^2-Y_0(\sigma)^2)}\dd\sigma.\]
	By the formula of the Laurent polynomial, $|w/s-1|+|v-1|<10^{-5}$. Hence each factor in the denominator has modulus at least $0.418s^2$. It follows that
	\[|R(s)-R_0(s)|\le\frac{1.00001\cdot12.2\cdot5.21\times10^{-14}}{\pi\cdot0.418^2s^3}<\frac{1.158\times10^{-12}}{s^3}.\]
	For the derivative multiplied by $s$, multiply this bound by at most $1.0001+4.001/0.418$. Adding \eqref{Eq.Rinfty} with $x=8/s$ yields \eqref{Eq.explicit}.
\end{proof}

Thus the estimates in \eqref{Eq.referr.sum} with the norms on $[\delta,16]$ give estimates on $[\delta,\infty)$. For example, the additional term in the square of the last norm in \eqref{Eq.referr.main} is at most $(1.001\cdot2.8\times10^{-11})^2/(4\cdot16^4)$. We obtain one more estimate from the same intervals,
\begin{equation}\label{Eq.explicitder}
	\|\lambda R'/v\|_2<1.84\times10^{-8}.
\end{equation}
Let $V_i$ denote the lower bound for $|v|$ in entry $41$ of \nolinkurl{tiles.bin}. Since $\lambda(s)=s^2/(2.9+s^2)$ is increasing, the contribution of $I_i=[a_i,b_i]$ to the squared norm of $\lambda R'/v$ is bounded by $2h_i\{\lambda(b_i)B_{\mathfrak D}(I_i)/(a_iV_i)\}^2$. On $(0,\delta)$ use $s|v|>0.64$ and the bound for $R'/\sqrt{s}$. Using the Laurent estimate \eqref{Eq.explicit} beyond $16$, we get
\begin{align}\label{eq:global-lambda}
 \|\lambda R'/v\|_2^2&\le\left(\frac{0.00286382\delta^{7/2}}{2.9\cdot0.64}\right)^2
 +\sum_i 2h_i\left(\frac{\lambda(b_i)B_{\mathfrak D}(I_i)}{a_iV_i}\right)^2
 +\frac{(1.001\cdot2.8\times10^{-11})^2}{7\cdot16^7}\notag\\
 &<(1.51\times10^{-8})^2.
\end{align}
The sharper estimate below uses the expansion of $X$ itself starting at $7$. No vanishing of the residual on a neighborhood of infinity is needed.

\noindent\emph{Stability of the finite part on compact intervals.}
Consider $I=[m-h,m+h]\subset J=[A,B]$ with $6h<m-A,B-m<8h$. For $f\in L^2(J)$ put
\[
 E_f(s,\sigma)=\int_0^1(1-t)f(s+t(\sigma-s))\,\mathrm dt.
\]
By extending $f$ by zero, integrating first with respect to $t$ after subtracting $f(s)$ or first using smooth $f$, the positive-radius kernel of $\mathrm{pv}\int_J E_f/(\sigma-s)$ is $(1-r/(B-s))_+^2/(2r)$ and the negative-radius kernel is its analogue with $s-A$, with opposite sign. Freeze the two radii at $s=m$. The real part of its Fourier multiplier has modulus at most $\log(4/3)/2$. Indeed the integral of the difference of the two cutoff functions divided by $r$ equals the logarithm of their radius ratio. For the imaginary part, the derivative with respect to frequency of $\int_0^L(1-r/L)^2\sin(\xi r)\,\mathrm dr/r$ is $2L(z-\sin z)/z^3$, $z=L\xi$. The integral is therefore increasing on the positive half-line and converges to $\pi/2$. Thus the norm of the frozen multiplier is at most $\sqrt{\pi^2+\log^2(4/3)}/2<1.577370$. Moreover the $L^2(\mathrm dr)$ norm of the derivative of the positive-radius kernel with respect to $L$ is $1/(\sqrt3 L^{3/2})$. The moving-radius remainder is bounded in Hilbert-Schmidt norm by
\[
 \left\{\frac83\int_{-1}^1\left(\frac1{\sqrt6}-\frac1{\sqrt{6+x}}\right)^2\,\mathrm dx\right\}^{1/2}<0.046060.
\]
The two half-line kernels have disjoint supports. This proves
\begin{equation}\label{eq.resaudit-H}
 \left\|\operatorname{pv}\int_J\frac{E_f}{\sigma-s}\,\mathrm d\sigma\right\|_{L^2(I)}\le1.624\|f\|_{L^2(J)}.
\end{equation}
More precisely, when a symmetric deletion of radius $r_0$ is made in the original source variable, the change of the radial cutoff after integrating in $t$ is the same on the two half-lines. Indeed for $|r|<r_0$ the removed weight is $\int_{|r|/r_0}^1(1-t)\,\mathrm dt$. Its contribution is an odd convolution kernel with uniformly bounded multiplier, because it is an average of uniformly bounded truncated Hilbert kernels. Thus the truncated operators are uniformly bounded. Density gives the $L^2$ limit for every $f\in L^2(J)$.

For $Z\in H^2(J)$ write $u=Z'(s)$ and $d_Z=(Z(\sigma)-Z(s))/(\sigma-s)=u+(\sigma-s)E_{Z''}$. Assume that both quotients have modulus bounded below by $V>0$. The two truncated local integrals, in the limit after removing the degree-two pole $2/(r u^2)$, are
\begin{align}
 L_{1,Z}&=-\frac{\Lambda}{u}+\int_J\frac{E_{Z''}}{u d_Z}\,\mathrm d\sigma,\notag\\
 L_{2,Z}&=\frac{\Lambda_1}{u}-\frac2{u^2}\operatorname{pv}\int_J\frac{E_{Z''}}{\sigma-s}\,\mathrm d\sigma+
 \int_J\left(\frac2{u^2d_Z}+\frac1{u d_Z^2}\right)E_{Z''}^2\,\mathrm d\sigma,
\end{align}
where $\Lambda=\log((B-s)/(s-A))$, $\Lambda_1=(s-B)^{-1}-(s-A)^{-1}$, and $L_{2,Z}$ includes the multiplying factor $u$. These are identities of truncated integrals followed by their $L^2$ limits. The remaining square-integral term is bounded by Hardy's inequality on each half-line. When differentiating the first truncated integral, the difference of the two moving endpoint terms equals $2/(ru)$ plus
\[
 \frac{E_{Z''}(s,s-r)}{u d_Z(s,s-r)}-\frac{E_{Z''}(s,s+r)}{u d_Z(s,s+r)}.
\]
The latter converges to zero in $L^2(I)$ by translation continuity in $L^2$ and uniform continuity of $Z'$. This proves $L_{1,Z}'=-L_{2,Z}$ in distributions. For the actual reference curve, the source complement is separated locally and the paired tail of both arms is $O(\sigma^{-2})$. Thus no distributional mass occurs at a spline join, and the full residual belongs to $H^1_{\rm loc}$.

Let $Y$ be a polynomial on $J$, with common lower bound $V$ for $X$ and $Y$, and let $e=\|X'-Y'\|_{\infty,J}$, $D=\|X''-Y''\|_{2,J}$, $W=\|Y''\|_{\infty,J}$, $F=\|Y'''\|_{\infty,J}$. Subtract the last two local identities. Besides \eqref{eq.resaudit-H}, use
\[
 \sup_{s\in I}\int_J |E_f|\le \tfrac43\sqrt{B-A}\|f\|_2,\quad
 \left\|\int_J |E_f|\right\|_2\le\tfrac23(B-A)\|f\|_2,\quad
 \sup_{s\in I}\int_J |E_f|^2\le4\|f\|_2^2 .
\]
The first follows by the Cauchy-Schwarz inequality in the source variable, the second by the same argument in the target variable, and the last by Hardy's inequality. The Lipschitz bounds for $u^{-2}$ and for $2/(u^2d_Z)+1/(u d_Z^2)$ are $2e/V^3$ and $9e/V^4$. These estimates follow by factoring differences of reciprocal powers, since the straight segment joining the two denominators need not avoid zero. Also $|E_{Y''}-Y''(s)/2|\le F|\sigma-s|/6$. Let $I=[a,b]=[m-h,m+h]$, $\ell=B-A$ and $T=\min(a-A,B-b)$. Since $6h<\min(m-A,B-m)\le\max(m-A,B-m)<8h$, we have $|\Lambda|<1$ on $I$. In the last integral of $L_{2,Z}$ write $E_{X''}^2-E_{Y''}^2=2E_{Y''}E_{X''-Y''}+E_{X''-Y''}^2$. We obtain
\begin{align}
 \frac{\|L_{2,X}-L_{2,Y}\|_{2,I}}{\sqrt{2h}}
 &\le \frac{2e}{TV^2}+\left(\frac{3.248}{V^2}+\frac{2\ell W}{V^3}\right)\frac D{\sqrt{2h}}+\frac{12D^2}{V^3}\notag\\
 &\quad+\frac{4e}{V^3}\left(\frac W2+\frac{\ell F}6\right)+\frac{9\ell W^2e}{4V^4}.\label{Eq.local.second}
\end{align}
Indeed, the term with $3.248$ is twice the bound in \eqref{eq.resaudit-H}. The factor $2\ell W$ is $3W$ times the second bound above divided by $D$, and $12D^2$ comes from the last bound. For the change of $u^{-2}$ in the principal value we first take out $Y''(s)/2$ and use $|\Lambda|<1$. This gives the fourth term. The last term follows from $|E_{Y''}|\le W/2$. In particular \eqref{Eq.local.second} only uses an integral bound on the difference of the second derivatives.

For $L_{1,Z}$ put $r=\sigma-s$, $k=d_X-d_Y$ and $k_0=X'(s)-Y'(s)$. Subtracting $k_0/(X'(s)Y'(s))$ from $k/(d_Xd_Y)$ leaves a quantity bounded by
\[
 V^{-2}\big((1+e/V)|k-k_0|+eW|r|/V\big).
\]
Here we used $|d_X-X'(s)|\le|k-k_0|+W|r|/2$. The constant term contributes at most $e|\Lambda|/V^2$. With $R_*=\max(B-a,b-A)$, the Cauchy-Schwarz inequality gives
\begin{equation}\label{Eq.local.first}
 \int_J\frac{|k-k_0|}{|r|}\dd\sigma\le\min\left\{2\sqrt{\ell/3}\,D,\ 8e+4e\log_+\frac{R_*D^2}{12e^2}\right\}.
\end{equation}
Indeed, on either side $|k-k_0|\le\min(2e,\sqrt{|r|/3}\,D_\pm)$, where $D_\pm$ denotes the corresponding one-sided norm. Integrating the square root and adding the two bounds gives the first term. For the second replace $D_\pm$ by $D$ and split at $|r|=12e^2/D^2$. Zero errors are interpreted by continuity.

For a more precise first-kernel comparison one may use symmetric subtraction directly on $|r|\le\epsilon$, where $\epsilon\le\min(a-A,B-b)$ and $I=[a,b]$. Write $E_0=\|X-Y\|_{\infty,J}$. The difference of the two chord quotients minus $(X-Y)'(s)$ is bounded by $\sqrt{|r|/3}\|X''-Y''\|_{L^2([s,s+r])}$. After taking the difference of the denominators as well, the contribution of this symmetric region is at most
\[
 V^{-2}\left(2(1+e/V)\sqrt{2\epsilon/3}\,D+2\epsilon eW/V\right).
\]
The factor $\sqrt2$ follows by adding the two disjoint derivative masses before taking their square root. Outside the symmetric region the integral is absolutely bounded using the minimum of $e$ and $2E_0/|r|$. For each of the two lengths $L=B-a,b-A$ this contributes at most
\[
 V^{-2}\left[e\log_+\left(\frac{\min(L,2E_0/e)}\epsilon\right)+2E_0\left(\frac1{\max(\epsilon,2E_0/e)}-\frac1L\right)_+\right].
\]
All these comparisons hold for the actual curve, without assuming uniform approximation of its second derivative.

\noindent\emph{From polynomial quadrature to all target points.}
On each dyadic target interval use its seven-neighbor source interval $J$. Verify directly the equality of these endpoints in the input binary coordinates, the consecutiveness of the source mesh, and that the two signs of the other-source groups give a disjoint cover (omitting exactly those seven cells for the positive source sign). Treat the polynomial in the target and the local source variable as the same polynomial $Y$. Its divided differences are computed by exact polynomial division. The analytic error for a positive Gauss rule of order $n$, divided by interval length, is bounded by $8M\rho^{-2n}/(1-\rho^{-1})$ when the integrand has modulus at most $M$ on the ellipse of parameter $\rho$. To see this, truncate the Chebyshev series at $2n-1$ and bound both the integral and the quadrature of the tail by their sup norms. The source cluster moments need only be the moments of the finite Gauss rule. They do not have to integrate all polynomial powers exactly. All moment discrepancies are enclosed separately.

On the overlap we use \eqref{Eq.referr.interp} with $n=26$. Here $d_\circ>0.0014608$. At this distance, the sums for one sign in \eqref{Eq.referr.deep} are bounded by $2.4$ and $1650$. In particular the constants $8$ and $4500$ of \eqref{Eq.referr.M} still apply. In \eqref{Eq.referr.AR} and \eqref{Eq.referr.AD} use $d'_1=d_\circ-0.00086$ by the estimate on $[q_0,q_1]$, and replace $10^{-12},10^{-10}$ by $1.1\times10^{-12},4\times10^{-10}$, respectively.

We estimate the error in replacing $X$ by the polynomials using the preceding local comparison, separation of the remaining sources and the estimate of the transport term. The integral at infinity is paired before quadrature. At the lower end, the moment disks through degree 64 are independently recomputed. For the remaining moments we sum the geometric series of the absolute values of the bounds. For a target distance $d_*>0.0014608$ from the reference centers and central radius $r_*<0.000824$, the two tail costs without cancellation are bounded by
\[
 \frac{2q_0}{d_*}\frac{(r_*/d_*)^{65}}{1-r_*/d_*},\qquad
 \frac{2q_0}{d_*^2}(r_*/d_*)^{65}\left(\frac{66}{1-r_*/d_*}+\frac{r_*/d_*}{(1-r_*/d_*)^2}\right).
\]
On $[0.0063,\delta]$ the full unsigned tails and the errors in the first $65$ moments contribute to $R$ and $sR'$ less than $5.0\times10^{-16}$ and $4.53\times10^{-12}$, respectively. Summing on all 12392 actual target intervals gives
\[
 \|R'/\sqrt s\|_{2,(0,\delta)}<0.002864,\qquad\|R\|_{2,(0,\delta)}<1.221\times10^{-12}.
\]
There is overlap with the analytic center and the remaining exterior calculation. In each compact target interval $[a,b]$ the factor $(b-a)/a$ is an upper bound of the weight integral for the corresponding squared residual price. The second-kernel error is only an $L^2$ error on the interval, and is used accordingly. The compact outer mesh starts below $\delta$ and ends above 16, while the separate Laurent estimate is valid from $s=7$. Thus the above comparison of the actual principal value and its true derivative does not leave a gap at the center, at $\delta$, or at the start of the infinite tail.

\phantomsection\label{Sec.verification}
We give the independent checks on the reference curve. The data in \nolinkurl{Direct} are taken as rational or dyadic numbers. With the powers at the center, the polynomials in \eqref{Eq.continuouspoly}, $P$ and the four coefficients at infinity fixed, only the seven coefficients in \eqref{Eq.refreplace} remain to be determined. We use the whole polydisk of Proposition~\ref{Prop.seven} except in applying \eqref{Eq.seven}. The seven equations cancel the first seven Taylor coefficients at the center. The residual has to be estimated on the whole sheet.

The program \nolinkurl{replay_residual_r2.sh} checks the center coefficients, the geometry at the first subdivision point, the moment integrals and their first variations, and \eqref{Eq.sevenlinear}. Of the intervals used for the residual, $11117$ occur in \eqref{Eq.continuouspoly}. The $750$ intervals in Lemma~\ref{Lem.twogrids} cover only $[\delta,4]$. When using $Y_0$ in Subsection~\ref{Sec.prof.compare} for the exterior residual and the linearized equation we include the error of replacing $X$ by $Y_0$. The bounds in (D) and (E) are uniform for $F\in\mathcal K$.

Evaluating $b_n^*$, $J_n(X_0)$ and $J_n'(X_0)g_j$ independently and taking $L$ to be the dyadic approximation of $U^{-1}$ gives

\begin{align*}
\|I-LU\|_\infty&<6.579\times10^{-34},\qquad \|L\|_\infty<2.709907,\\
\sup_{|\xi_j|\le10^{-23}}\left|\xi+L(b^*-J(X_\xi))\right|_\infty&<8.533\times10^{-24}.
\end{align*}
The Lipschitz constant is less than $1.074\times10^{-11}$. The first inequality gives the invertibility of $L$, so the fixed point satisfies \eqref{Eq.seven}.

At the center we keep all turns. We combine equal monomials in the exact coefficient ring using the $675$ position terms, $18$ phase terms and $22$ seventh-harmonic jet pairs, including the compensating terms in the fifth harmonic. The cancellation in \eqref{Eq.seven} includes the inner finite parts and the other arm. For each target the sum of the two radii increases from at most $4.419465\times10^{-26}$ to at most $4.421\times10^{-26}$ on reading back the decimal enclosures. We use the latter bound in the contraction. Taking the rational inverse of the real $14$ by $14$ matrix of dyadic midpoints of $U$ in \nolinkurl{extras/seven_check.py} gives the same bounds. For $0<s\le0.0063$ the remaining signed analytic moments, including the tail after order $400$, contribute at most $3.43\times10^{-14}$. The direct estimate and differentiation on the complex contour give
\begin{equation}\label{Eq.cap.deep}
|R(s)|<4.49\times10^{-11}(s/0.0063)^{25/4},\qquad |R'(s)|<0.008099890(s/0.0063)^4.
\end{equation}
There is a separate small-scale estimate needed in \eqref{Eq.prof.refexp}. After the exact cancellation of the singular coefficients, the smallest remaining radial degree is greater than $6.29$. Keeping this exponent in the expansion, we bound the sum of the source, local, transport and tail errors by $4.493552\times10^{-11}(s/0.0063)^{6.29}$. The remaining signed holomorphic contribution is less than $3.43\times10^{-14}(s/0.0063)^7$. Thus $|R(s)|<4.50\times10^{-11}(s/0.0063)^{6.29}$. To estimate the derivative, rescale a real interval of length comparable to $s^2$ to $[-1,1]$. The contour estimates give an $O(1+|\log s|)$ bound on a fixed complex ellipse in the rescaled variable. The real-axis estimate is $O(s^{6.29})$. Truncate the Chebyshev expansion at degree $N=\lceil571+84\log(0.0063/s)\rceil$. The polynomial and differentiated tails on the inner half are bounded using the complex ellipse. Bernstein's inequality on the inner half costs a factor $O(N)$, and scaling back costs $O(s^{-2})$. In bounding the resulting derivative, we use $\sup_{\ell\ge0}(573+84\ell)\e^{-0.04\ell}<1015$, where $\ell=\log(0.0063/s)$. We obtain $|R'(s)|<0.0145(s/0.0063)^{17/4}$. The second estimate of \eqref{Eq.cap.deep} alone does not give this stronger order of vanishing. The center and transition estimates are joined on overlapping intervals. In the transition we recompute all $12392$ real intervals with the $26$ Chebyshev zeros in \eqref{eq:target-cos} on each interval. The local pole-subtracted integrals and the two end contributions are evaluated by explicit complex balls. Independently all $8208800$ cluster moments and $8173946$ signed source-cluster assignments are verified. We estimate the sum of the absolute values of all the omitted terms. The maximal nodal error radii of the residual and its weighted derivative are less than $4.193\times10^{-15}$ and $1.627\times10^{-12}$, respectively. On the seam $[0.0063,\delta]$ we obtain
\[\|R\|_2<7.412\times10^{-13},\qquad\|R'/\sqrt s\|_2<5.372\times10^{-6}.\] In particular, including both intervals in full on the overlap only increases the upper bound. We obtain
\begin{equation}\label{eq:center-weighted}
 \left\|R'/\sqrt s\right\|_{2,(0,\delta)}^2
 <\frac{(0.008099890)^2}{8}+(5.372\times10^{-6})^2<(0.002863750)^2.
\end{equation}
The programs for the overlap calculate both the mean square and the supremum of the differentiated residual. In fact using \eqref{Eq.strip.improve} in the same integral gives $\|R'/\sqrt s\|_{2,(0,\delta)}<0.002714$. The latter does not follow from the former. In the calculation below we already include the second derivative of $e_{\rm J}$ in the error on each intersection with the junction interval. Thus for $K_0''$ alone we add $1.523\times10^{-11}$ on $J$ and on $I$ when $A<4.0001$, and zero otherwise, by \eqref{Eq.referr.Kbound}. On the overlap we can use $1.53\times10^{-11}$.

On the compact interval the two Cauchy kernels are treated separately until the same-arm pole has been subtracted. We use the exact divided differences of the local polynomial in the seven-neighbor interval $J=[A,B]$. If $I=[m-h,m+h]$, $6h<m-A,B-m<8h$, the estimate used for the curvature error in this calculation is
\begin{equation}\label{Eq.cap.diagonal}
\left\|\pv\int_J\int_0^1(1-t)\frac{f(s+t(\sigma-s))}{\sigma-s}\dd t\dd\sigma\right\|_{L^2(I)}\le1.624\|f\|_{L^2(J)}.
\end{equation}
In \eqref{eq.resaudit-H} the bound for the frozen Fourier multiplier is $1.577370$ and that for the change of the two radii is $0.046060$. Their sum is less than $1.624$. Thus we use $3.248$ in place of $5$ in the term of the comparison estimate which multiplies the $L^2$ error in the second derivative. The separate contribution of $K_0''$ is estimated in $L^2$ on its support.

For each of the $54920$ intervals of real targets, the exterior clusters are disjoint sets whose union gives the remaining sources on both arms. We compute the complex moments of the clusters with interval arithmetic and bound the truncation of the geometric series by the certified distance to the target interval. The same-arm integral on $J$ is treated by subtracting the two endpoint terms of \eqref{Eq.referr.L2model}. In transferring the residual from the local polynomial to $X$, the curvature error is controlled by \eqref{Eq.cap.diagonal}. For the residual itself we use symmetric subtraction at the moving pole before taking absolute values. The finite-part integrals used for $sR'$ are computed separately. In computing the four weighted norms we add the error of analytic interpolation on the whole target interval to the bounds at the nodes. The resulting bounds on $[\delta,16]$ are
\begin{align}\label{Eq.cap.compact}
\sup|R|&<1.199\times10^{-9},& \|R\|_*&<4.803\times10^{-10},\notag\\
\|sR'\|_*&<6.313\times10^{-7},& \|vsR'\|_*&<2.883\times10^{-5},\notag\\
\|s^2vR'\|_*&<5.637\times10^{-7}.
\end{align}
Here $\|f\|_*^2=\int|f(s)|^2\dd s/s$ on the specified interval. For the exterior estimate put $t=1/s$, $x=7t$, $P=tF_\infty(1/t)$, $k=F_\infty'(1/t)$ and
\[K(t,u)=\frac{F_\infty(1/t)-F_\infty(1/u)}{1/t-1/u},\qquad L(t,u)=\frac{k-K(t,u)}{u-t},\qquad M_n=\int_0^6(X(\sigma)/7)^{2n}\dd\sigma.\]
In the exterior integral the variable $u$ is reciprocal circulation. The following identity uses the Cauchy principal value with the same deletion convention as \eqref{Eq.prof.residual}:
\[2\pi\ii\mathcal B(X,\id)=\frac{2t}{P}\sum_{n\ge0}M_n(x/P)^{2n}+\frac1k\log\frac{1-6t}{1+6t}+\frac t k\pv\int_{-1/6}^{1/6}\frac{L(t,u)}{uK(t,u)}\dd u.\]
The terms of degree one cancel since $M_0=6$, and the even degrees vanish by odd reflection. The last integral is evaluated by expanding $1/K$ through the fourth power of $1-K$, integrating the monomials and estimating the remaining geometric series. On $|x|\le1.12$ the holomorphic residual is bounded by $7.469$. In the real exterior calculation we keep $640$ orders. The compact moment error is less than $4.267\times10^{-22}$ and its multiplier in the coefficient norm is less than $0.045485$. The extra omitted moment and geometric-series prices have sum less than $2\times10^{-29}+10^{-34}$. We also carry out the calculation with $x=8t$ and radius $1.2$, keeping $320$ orders. The complex-disk bound in that calculation is $2.493$. The direct Laurent calculation on $[7,\infty)$, after pairing the two arms, gives
\[s^3\big(|R|,|sR'|,|(s\partial_s)^2R|\big)<(6.46\times10^{-14},6.54\times10^{-13},6.96\times10^{-12}).\]
For the exterior weighted derivative budget we use the tighter estimate $\|sR'\|_{*,[\delta,7]}<6.308\times10^{-7}$ and the Laurent estimate on $[7,\infty)$. We do not use the wider compact budget in \eqref{Eq.cap.compact} for that purpose. Combining these estimates on the overlapping intervals with \eqref{Eq.cap.deep}, we obtain
\begin{align*}
[R/s^2]&<2.505\times10^{-7},& \|R'/\sqrt s\|_{2,I}&<0.002864,\\
\|R\|_{2,I}&<1.221\times10^{-12},& \|R\|_{2,(\delta,\infty)}&<1.334\times10^{-10},\\
\sup_{0<s<\delta}|R'(s)|&<0.046573,& \|R\|_{2,(0,0.025)}&<6.256\times10^{-12},\\
\|\sqrt{s}R'\|_{2,(\delta,\infty)}&<6.309\times10^{-7},& \|\lambda R'/v\|_2&<1.22736\times10^{-8}.
\end{align*}
For the estimate of the supremum of $R'$ at the seam, we retain the full local curvature polynomial and use the Legendre point-value inequality on each of the $12392$ real intervals, with its complex-ellipse error. The resulting bound is $0.046573$. In the estimates for the nonlinear mapping we retain the weaker original budget $\|R\|_{2,I}<1.483\times10^{-12}$. The geometry tests concern true intervals of the reference curve and its correction polydisk. We obtain $|X(s)-X(\sigma)|\ge0.21|s-\sigma|$ for $s,\sigma>0$, as well as the separate opposite-arm and equal-angle estimates. On the compact transition, $1/(2s|v(s)|^2)<0.929991718$. The center and exterior estimates are strictly smaller than $0.93$. The bounds for the separated strips in Subsection~\ref{Sec.prof.glue} follow by an independent rational interval comparison. For $0.022\le r<s\le4$ with $|(s-2.9/s)-(r-2.9/r)|\ge0.16$, the exact rational check on the $39108$ closed interval enclosures proves the bounds used in that section even after multiplication by $1.1$. When a pair crosses $4$ we use the analytic exterior inequalities. The lower bounds involving the phase difference are used only in their stated ranges.
\par The estimates above cover $0<s<\infty$ with a common choice of the seven coefficients. This proves Proposition~\ref{prop:road-reference}.


\section{The index of the linearized operator}\label{sec:lin}

We compute the Fredholm index with the center fixed. For the reference curve the index is $-3$ on the odd subspace. The two coordinates of the center and the change of scale supply the three missing parameters. We carry out the computation also for the operator with a parameter $\eta$ which occurs in \cite{SWZroll}. Only the symbol of the zeroth mode at the spiral end changes the index.

\subsection{Chord estimates and the weighted spaces}

In the local estimates below write $D_{QS}=Z(Q)-Z(S)$, $V=Z'$, $\zeta=Z-c$ on the positive half-line and $L_Q=1+|\log Q|$ for $Q>0$. Write $\theta(Q)=B/\Gamma^{-1}(Q)$ near $Q=0+$. If $S\sim Q$, we mean $Q/2\le S\le 2Q$. 

\begin{lemma}\label{Lem.chords}
	Let $Z$ be an odd curve with regular, embedded and disjoint arms, including their distinct endpoints, as in {\rm (i)} of Definition~\ref{Def.profile}. Assume only $H^2_{\loc}$ regularity on the open half-lines, {\rm (iii)} of that definition and $Z(Q)-Q=o(1)$, $Z'(Q)\to1$ at infinity. There exists $a_0>0$ such that $|D_{QS}|\ge a_0|Q-S|$ for all nonzero $Q,S$. For $Q>0$ sufficiently small and $S\sim Q$ there hold
	\begin{align}
		|D_{QS}|&\asymp |Q-S|+Q\dist(\theta(Q)-\theta(S),2\pi\Z),\notag\\
		|D_{QS}|<c_1 Q^2&\quad\Longrightarrow\quad |Q-S|\le C Q|D_{QS}|,\notag\\
		\int_{S\sim Q,\ |S-Q|>bQ^3}\frac{\dd S}{|D_{QS}|^j}
		&\le C_b\begin{cases}1,&j=1,\\ Q^{-1}L_Q,&j=2,\\ Q^{-3},&j=3,\end{cases}\qquad b>0,\label{Eq.geo}
	\end{align}
	where $c_1>0$ is fixed for the given profile. Also
	\begin{equation}\label{Eq.growth}
		(Z_\#\dd Q)(B(\xi,r))\le 2r/a_0\qquad(\xi\in\R^2,\ r>0).
	\end{equation}
\end{lemma}

\begin{proof}
	For $p,s>0$ we have
	\[a^{-2}|Y_0(p)-Y_0(s)|^2=(p-s)^2+4ps\sin^2\big((B/p-B/s)/2\big).\]
	Now apply \eqref{Eq.corelimits}-\eqref{Eq.coregraph}. If $|D_{QS}|<c_1 Q^2$, then $|\theta(Q)-\theta(S)|\le Cc_1<\pi$. This proves the second assertion. For noncomparable points on the same arm near zero, the model chord is at least $a|p-s|$ and $\Gamma'\to1$. On a sufficiently distant half-line we have $\Re Z'\ge1/2$. For points on opposite distant half-lines use $Z(Q)=Q+o(1)$. If exactly one label tends to infinity and the other stays bounded, the ratio $|D_{QS}|/|Q-S|$ tends to one. On the remaining compact sets we use regularity near the diagonal and injectivity and separation elsewhere, keeping $0+$ and $0-$ distinct. This proves the global chord estimate. The diameter of the inverse image of $B(\xi,r)$ is at most $2r/a_0$, which gives \eqref{Eq.growth}.

	If $|D_{QS}|<d$ and $S\sim Q$, there are at most $C(1+d/Q^2)$ possible turns. On each turn the length in the circulation variable is at most $CQd$, since $|\theta'|\asymp Q^{-2}$. On the domain in the last line of \eqref{Eq.geo} we also have $|D_{QS}|\ge c_bQ^2$. Summing $Cd^{-j}(Qd+d^2/Q)$ on the dyadic intervals $c_bQ^2\le d\le CQ$ gives \eqref{Eq.geo}.
\end{proof}

\phantomsection\label{Sec.index}

We use $V=Z'$ and denote plane conjugation by $\mathsf C$. Linearization at fixed circulation gives $A_0$. More generally, substitution of a displacement $t^{1+\eta}h(Q)$ in similarity variables gives

\begin{equation}\label{Eq.pencil}
	A_\eta h=(1+\eta)\mathsf C h-Q\mathsf C h' +\frac1{2\pi\ii}\pv\int_\R\frac{h(Q)-h(S)}{D_{QS}^2}\dd S.
\end{equation}
We first take $\eta$ real. For $\eta\in\C$ we complexify the two real components of the equation. Thus $\mathsf C$, $\Re$ and $\Im$ act on the plane vector and commute with the scalar parameter. Since $D_{-Q,-S}=-D_{QS}$, we may consider separately the two spaces $h(-Q)=\tau h(Q)$, $\tau=\pm1$. Fix $0<\beta<\sqrt3-1$. On $0<Q<4r$ write
\begin{equation}\label{Eq.weakvariables}
	h=h_c+Vu,\qquad A=|V|^2\Im u,\qquad f=f_c+f_0,\qquad I_f(Q)=\int_0^Q\Im(V f_0)(S)\dd S.
\end{equation}
Here $h_c,f_c$ are constant vectors. We use $A$ without a subscript for the scalar in \eqref{Eq.weakvariables}. Write $L^2_\beta(0,4r)=L^2((0,4r),Q^{-2\beta}\dd Q/Q)$. The spaces $X_\beta,Y_\beta$ are defined by the following norms on the two half-lines, with $h\in H^1_{\loc}$ on each open half-line,
\begin{align}
	\|h\|_{X_\beta}&=|h_c|+\|(u/Q,u',A)\|_{L^2_\beta(0,4r)}+\|(h,Qh')\|_{L^2(2r,\infty)},\label{Eq.Xbeta}\\
	\|f\|_{Y_\beta}&=|f_c|+\|(f_0,I_f/Q)\|_{L^2_\beta(0,4r)}+\|f\|_{L^2(2r,\infty)}.\label{Eq.Ybeta}
\end{align}
We add the norms of the two restrictions. The constants in \eqref{Eq.weakvariables} are uniquely determined. In fact, $u/Q\in L^2_\beta$ implies $h-h_c\in L^2_\beta$, and constants do not belong to $L^2_\beta$. To see that $I_f$ is well defined, use $|V(S)|\le C/S$ to obtain
\[\int_0^Q|V f_0|(S)\dd S\le C_\beta Q^\beta\|f_0\|_{L^2_\beta(0,Q)}.\]
Thus the condition on $I_f/Q$ defines a closed graph. All the other conditions are closed under convergence of their respective components, by passing to the limit on compact subintervals. In particular, the spaces are Hilbert spaces with the equivalent norms obtained by taking the square roots of the sums of squares. The width of the overlapping intervals does not affect the spaces. We note here that $\mathsf C:X_\beta\to Y_\beta$ is bounded. In fact $I_{\mathsf C h}(Q)=-\int_0^Q A(S)\dd S$ and
\[\left\|\frac1Q\int_0^Q A(S)\dd S\right\|_{L^2_\beta(0,4r)} \le\int_0^1 y^\beta\dd y\,\|A\|_{L^2_\beta(0,4r)}.\]

\begin{lemma}\label{Lem.index}
	Let $X$ be an odd curve satisfying the geometric assumptions {\rm (i), (iii)} of Definition~\ref{Def.profile}, with $Z$ replaced by $X$, except that $H^2_{\loc}$ regularity on each open half-line suffices and the profile equation is replaced by
	\begin{equation}\label{Eq.indexerror}
		\mathcal R(Q)=\ol{X(Q)-QX'(Q)}-\frac1{2\pi\ii}\pv\int_\R\frac{\dd S}{X(Q)-X(S)}.
	\end{equation}
	Assume that $\mathcal R'\in L^2_{\loc}(0,\infty)$, $\mathcal R'=o(1)$ at zero, $Q\mathcal R'=o(1)$ at infinity and
	\[X-Q=O(Q^{-3}),\qquad X'-1=O(Q^{-4}),\qquad Q^4 X''\in L^2(1,\infty).\]
	In \eqref{Eq.pencil}-\eqref{Eq.Ybeta} replace $Z$ by $X$. On each parity class restrict the domain to $h_c=0$, leaving $f_c$ free. Then $A_\eta$ is Fredholm in the following two cases, with
	\[
		{\rm ind}\, A_\eta=
		\begin{cases}
			-3,&\eta=0,\\
			-2,&\Re\eta>\beta .
		\end{cases}
	\]
	At $\eta=0$ the first equality holds also for the real index.
\end{lemma}

In the proof of Lemma~\ref{Lem.index} write $Z=X$ and $c=c_X$. Lemma~\ref{Lem.chords} applies to this curve independently of the equation. For our choice of $X$ in Section~\ref{sec:ref}, we can take $\Gamma(p)=p$ by \eqref{Eq.prof.referencechord} and the estimates following it. We shall apply the first assertion with $\tau=-1$ and $\beta=1/2$. The second assertion will be used for the exact solution in \cite[Section 5]{SWZroll}.

For $\tau=\pm1$ and $Q>0$, write
\[C_\tau g(Q)=\pv\int_0^\infty\left(\frac1{Z(Q)-Z(S)}+\frac{\tau}{Z(Q)+Z(S)}\right)g(S)\dd S.\]
Let $h_c=0$ and put $u=h/V$ on the positive arm. We have
\begin{align}
	V A_\eta h&=|V|^2((1+\eta)\ol u-Q\ol{u'})+QV\ol{V'}(u-\ol u)+\frac V{2\pi\ii} C_{-\tau}u'+\mathcal R'h,\label{Eq.material}\\
	V A_\eta h&=\left(-QV\ol h+\frac1{2\pi\ii}C_\tau h\right)'
	+(2+\eta)V\ol h+Q(V'\ol h+\ol{V'}h)+\mathcal R'h .\label{Eq.imaginary}
\end{align}
To prove these identities, take first a smooth regular arc and $u$ smooth of compact support on the open half-line. The integral term in $2\pi\ii V A_\eta h$ is
\[(C_\tau h)'-h(C_+1)',\qquad (C_\tau h)'=VC_{-\tau}u'.\]
Indeed, delete $|S-Q|<\epsilon$ in the same-arm integral. The first identity follows by differentiating in $Q$, the second by also integrating by parts in $S$. Since $h(S)=V(S)u(S)$, in the other-arm integral the sign of the derivative in $S$ is reversed, which gives $-\tau$. The moving endpoints leave the differences at $S=Q-\epsilon$ and $S=Q+\epsilon$ of
\[\frac{h(S)-h(Q)}{Z(Q)-Z(S)},\qquad \frac{(V(S)-V(Q))u(S)}{Z(Q)-Z(S)},\]
respectively. Each quotient has the same limit from both sides. Now use $(2\pi\ii)^{-1}(C_+1)'=-Q\ol{V'}-\mathcal R'$ and collect the local terms to get \eqref{Eq.material} and \eqref{Eq.imaginary}. Notice that $Q(V'\ol h+\ol{V'}h)$ in \eqref{Eq.imaginary} has zero second component and hence drops out of the equation for $I_f$.

For $H^2_{\loc}$ regularity the two identities follow in distributions by smoothing on a slightly larger arc. In fact, $V$ is locally $1/2$-H\"older continuous. The difference between the Cauchy kernel and its tangent kernel is at most $C|Q-S|^{-1/2}$ there. For the second order kernel paired with a difference of $h$, the error is bounded by
\[C|Q-S|^{-1/2}\int_0^1 |h'(Q+t(S-Q))|\dd t .\]
On $|Q-S|<d$ this gives an $L^2$ bound $C\sqrt d\,\|h'\|_2$ by the integral triangle inequality. For the tangent kernel, integration by parts gives the Hilbert transform of $h'$ and a difference of the two one-sided averages of $h'$ over intervals of length $\epsilon$. This difference tends to zero in $L^2$ and almost everywhere. The separated integrals pass to the limit directly. These observations also identify the local $L^2$ limit with the principal value for $h\in H^1_{\loc}$.

Use the coordinates
\begin{equation}\label{Eq.xtheta}
	Q=\Gamma(p),\quad x=\log(B/p),\quad \theta=\e^x,\quad D=\partial_x,\quad u(\Gamma(p))=p w(x),\quad w=b+\ii d,\quad z=\theta d .
\end{equation}
Only in the analysis of \eqref{Eq.pencil} do we use $z$ for this scalar. On $x>x_0$ the domain norm for $h_c=0$ is equivalent to $\|(w,Dw,z)\|_{L^2_\beta}$ with weight $\e^{2\beta x}\dd x$. Denote
\begin{equation}\label{Eq.FJ}
	F=\frac{2\pi}B pY'(p)f_0(\Gamma(p)),\qquad J=\theta D^{-1}\Im F,\qquad D^{-1}g(x)=-\int_x^\infty g(y)\dd y .
\end{equation}
Then $J=-(2\pi/p)I_f(\Gamma(p))$ and the range norm at this end is equivalent to $|f_c|+\|(F,J)\|_{L^2_\beta}$. In particular, the factor $\Gamma'$ in $Y'$ is necessary. Near infinity we use $w=h/(QV)$, $x=\log(B/Q)$ and $F=f/(Q\ol V)$, with $\|(w,Dw)\|_{L^2(\e^{-3x}\dd x)}$ and $\|F\|_{L^2(\e^{-3x}\dd x)}$ respectively. After decreasing the original interval of definition we extend $\Gamma$ with positive derivative and $H^2_{\loc}$ regularity so that it equals the identity for large $p$. For example one may interpolate $\Gamma'$ with $1$ and correct the integral on a longer exterior interval. On the whole line use $w=h/(pV)$ and
\[F=\lambda_1 V(f-\chi_c f_c),\]
where $\chi_c$ is a smooth cutoff equal to one near zero and vanishing outside a small interval, and $\lambda_1>0$ is a continuous interpolation between $2\pi p\Gamma'/B$ at zero and $1/(Q|V|^2)$ at infinity. Take the fixed $x_0$ sufficiently large for the center formulas to hold on $x>x_0$.

We justify the norm equivalence at the exterior end in both directions. The exterior norm in \eqref{Eq.Xbeta} controls the $H^1(\dd x)$ norm of $Q^{1/2}h$. Thus $|w|\le C Q^{-3/2}\|h\|_{X_\beta}$ there. Conversely, the same pointwise bound follows from the exterior norm of $(w,Dw)$ by applying the one dimensional Sobolev inequality to $Q^{3/2}w$. The only extra term in differentiating $Q Vw$ is estimated by
\[\int_M^\infty |Q^2 V' w|^2\dd Q\le\sup_{Q>M} Q^3|w|^2\int_M^\infty Q|V'|^2\dd Q.\]
The last integral tends to zero since $Q^4 V'\in L^2$. On compact subintervals $w\mapsto h$ and its inverse preserve $H^1$ by the product rule. Thus for $h_c=0$ the functions corresponding to $w\in C_c^\infty(\R)$ are dense, by cutting off first in $x$ and then smoothing on bounded intervals.

Let $P=(1-D)w$, so that $\Gamma'(p)u'(\Gamma(p))=P(x)$. Write
\[M=\frac{2\pi}B p^2\Gamma'|V(\Gamma)|^2,\qquad r_1=\frac{\Gamma}{p\Gamma'},\qquad R=(D-1)^{-1},\]
where $R$ integrates from $+\infty$. Then $\theta D^{-1}g=R(\theta g)$ whenever the integrals converge. The imaginary part of the first two terms on the right hand side of \eqref{Eq.material} is
\[Q A'-(1+\eta)A,\qquad A(\Gamma(p))=\frac{M z}{2\pi\Gamma'}.\]
Integrating in $Q$ gives $QA-(2+\eta)\int_0^Q A$. The boundary term at zero vanishes first for the dense class above. Thus the contributions of the local terms to $F,J$ apart from the residual are
\begin{align}
	&M\left((1+\eta-r_1)\ol w+r_1\ol{Dw}+\Gamma\frac{\ol{V'(\Gamma)}}{\ol{V(\Gamma)}}(w-\ol w)\right),\label{Eq.Fpart}\\
	&-r_1Mz-(2+\eta)R(Mz).\label{Eq.Jpart}
\end{align}
The residual contributes $F_{\mathcal R}=(2\pi/B)p\Gamma'\mathcal R'h$, so that $|\theta F_{\mathcal R}|\le C|\mathcal R'||w|$ at this end. By $\mathcal R'=o(1)$ and boundedness of $R$ its contributions to $F,J$ have norms tending to zero as we restrict to $x>l$ and let $l\to\infty$. Also $M,r_1\to1$. By \eqref{Eq.coregraph} the $\theta$ derivatives of $Y'/Y_0'$ and $\Gamma'$ are in $L^2(\dd\theta)$. Using $V(\Gamma)=Y'/\Gamma'$ and $\partial_\theta\log\ol{Y_0'}=-\ii+O(1/\theta)$ gives
\[\frac{\Gamma\ol{V'(\Gamma)}}{\theta\ol{V(\Gamma)}} =-r_1\partial_\theta\log\ol{V(\Gamma)} =\ii+o(1)+E(\theta),\qquad E\in L^2(\dd\theta).\]
Multiplication by $E$ applied to $z$ has norm tending to zero at this end. Indeed $\partial_\theta z=d+Dd$. Apply the one dimensional Sobolev inequality on each unit interval in $\theta$ and sum using the weight $\theta^{2\beta-1}$. Hence, up to a term of arbitrarily small norm, \eqref{Eq.Fpart} is $\ol{Dw}-2z+\eta M\ol w$. 

For $h_c=0$ we subtract the constant
\[f_c=\frac1{2\pi\ii}\int_0^\infty\left(\frac1{c-Z(S)}-\frac{\tau}{c+Z(S)}\right)u'(S)\dd S\]
from the integral in \eqref{Eq.material} after division by $V$. It is a bounded functional since $\int^\infty |P(x)|\dd x<\infty$ at the center and $Qu'\in L^2$ at infinity. We will use the condition $h_c=0$ up to Subsection~4.3.

\subsection{The index at the spiral end}

On the whole line with weight $\e^{2\beta x}\dd x$ we define
\begin{equation}\label{Eq.Sn}
	U_n f=\e^{\ii n\theta} f,\qquad R_n=(D+n-1)^{-1},\qquad S_n=U_n R_n U_n^{-1},\qquad n\in\Z .
\end{equation}
Thus $R_0=R$ and
\[
	R_n f(x)=\begin{cases}
		-\displaystyle\int_x^\infty\e^{(n-1)(y-x)}f(y)\dd y,&n\le1,\\
		\displaystyle\int_{-\infty}^x\e^{(n-1)(y-x)}f(y)\dd y,&n\ge2.
	\end{cases}
\]
Set
\[K=\sum_{n\ne0}S_n,\qquad L=\sum_{n\ne0}\frac{S_n}n .\]
Here the kernel of $K$ is taken in the principal value sense after summing the geometric series off the diagonal. We only use the compression of $K$ to $x>x_0$. In particular, no convergence in operator norm on the whole line is implied.

\begin{lemma}\label{Lem.high}
	Write $P_l=\mathbf1_{\{x>l\}}$. For any integer $m>2(\beta+2)$ and $l\ge x_0$ we have
	\begin{align}
		\left\|P_l\left(K-\sum_{0<|n|\le m}S_n\right)P_l\right\|&\le C_\beta\left(\frac{1+\log m}{m}+(1+m)\e^{-l}\right),\label{Eq.high}\\
		\left\|L-\sum_{0<|n|\le m}S_n/n\right\|&\le C_\beta/m .\notag
	\end{align}
	The symmetric sums defining $K$ converge in distributions on compactly supported smooth inputs.
\end{lemma}

\begin{proof}
	The assertion for $L$ follows from $\|R_n\|=|n-1-\beta|^{-1}$. Conjugate by the weight $\e^{\beta x}$. Write $h=|x-y|$, $\epsilon=\sgn(y-x)$, $v=h-\ii|\e^x-\e^y|$ and $\omega=\dist(\e^x-\e^y,2\pi\Z)$. For $h>0$ the kernel of the remaining sum for $K$ is
	\begin{equation}\label{Eq.tail}
		-\epsilon\e^{-(1+\beta)(y-x)}\frac{\e^{-(m+1)v}}{1-\e^{-v}}.
	\end{equation}
	Since
	\[|1-\e^{-v}|^2=(1-\e^{-h})^2+2\e^{-h}(1-\cos\omega)\gtrsim (h+\omega)^2\qquad(0<h\le1),\]
	we can estimate the integral on each turn separately away from the diagonal. The part $h>1$ has norm at most $C\e^{-m/2}$. On $b/\theta<h\le1$, with $b>0$ small and fixed, the absolute value is at most $C\e^{-mh/2}/(h+\omega)$. Integrating on consecutive turns, we get the row bound
	\[\frac C\theta+\frac C\theta\sum_{1\le j\le C\theta}\e^{-cmj/\theta}\log(2+C\theta/j) \le\frac C\theta+C\frac{1+\log m}m .\]
	Indeed, on the part $||\e^y-\e^x|-2\pi j|\le\pi$ with $j\ge1$, we have $h\asymp j/\theta$ and $\dd y$ is bounded by $C/\theta$ times the angular measure. The part with $j=0$ and $h>b/\theta$ gives $C_b/\theta$. For the sum we used the integral of the decreasing function $\e^{-cmr}\log(2+C/r)$. Substituting $s=mr$ gives the stated bound since $\log(2+C/s)$ is integrable at $0$. The column estimate follows by replacing $\theta$ with $\e^y$, since these two numbers are comparable on this region.

	For $0<h<b/\theta$, we have $v=(1-\ii\theta)h+O(\theta h^2)$ and $|v|\asymp\theta h$. Using $|1-\e^{-(m+1)v}|\le(m+1)|v|$ we can write \eqref{Eq.tail} as
	\[-\frac{1}{(1-\ii\theta)(y-x)}+O_\beta(1+m).\]
	Extend the input by zero to $x\le l$. On $l+j<x<l+j+1$, $j\ge0$, take the constant radius $\rho_j=b\e^{-l-j-1}$ instead of $b/\theta$. For the difference, $|y-x|$ is between $\rho_j$ and $\e\rho_j$. Thus the row integral of its absolute value is at most $2\e^{-l-j}$. For each fixed $y$ only a bounded number of these unit intervals can occur, and on each interval integration in $x$ gives the same bound. For the constant radius we use
	\begin{equation}\label{Eq.high.mult}
		\left|\pv\int_{-\rho_j}^{\rho_j}\frac{\e^{\ii\xi s}}s\dd s\right|=2\left|\int_0^{\rho_j\xi}\frac{\sin s}s\dd s\right|\le C .
	\end{equation}
	The last bound follows by integration by parts for $|s|>1$. The input intervals enlarged by one have bounded overlap. Squaring the estimates on the unit intervals and adding gives $C\e^{-l}$ for the operator norm of the first term. The second term has row and column integrals bounded by $C_\beta(1+m)\e^{-l}$, proving \eqref{Eq.high}.

	It remains to identify the limit at the diagonal. Put $v_\pm=h-\ii\e^x|\e^{\pm h}-1|$ and $F_m(v)=\e^{-(m+1)v}/(1-\e^{-v})$. For $0<h<1$, $\Re v=h$ on the segment joining $v_+$ to $v_-$. Since $|1-\e^{-v}|\ge1-\e^{-h}$,
	\begin{equation}\label{Eq.high.pair}
		|F_m(v)|\le C\frac{\e^{-mh}}h,\qquad |F_m'(v)|\le C\e^{-mh}\left(\frac{m+1}h+\frac1{h^2}\right).
	\end{equation}
	Now $|v_+-v_-|=2\e^x(\cosh h-1)\le C_xh^2$. The smooth factors, including the test function, differ by $O_x(h)$ at $x+h$ and $x-h$. Pairing these terms with the opposite signs in \eqref{Eq.tail} gives a bound $C_x(1+mh)\e^{-mh}$, locally uniformly in $x$. Its integral in $h$ is $O_x(1/m)$. Away from the diagonal we have exponential decay. In particular no distribution supported on the diagonal is left in the limit.
\end{proof}

For two operators on the end $x>x_0$, we write $A_1\simeq A_2$ if the norm of their difference tends to zero when both the source and the target are restricted to $x>l$, $l\to\infty$. In the domain we use functions supported in $x>l$ whose extensions by zero are in the domain. In particular, a cutoff of $w$ here will always be taken smooth.

\begin{lemma}\label{Lem.comparison}
	For a fixed $\eta$, after subtracting the constant term of the output of $A_\eta$ we have
	\begin{align}
		F&\simeq\ol{Dw}+\eta\ol w-2z-w+KP,\label{Eq.endF}\\
		J&\simeq-z-R((3+\eta)z+b)-\Re LP.\label{Eq.endJ}
	\end{align}
	For estimates uniform in $\eta$ we keep the two parameter terms $\eta M\ol w$ and $-\eta R(Mz)$ exactly as in \eqref{Eq.Fpart} and \eqref{Eq.Jpart}. The remainders are then independent of $\eta$. A source on a fixed exterior interval gives a compact operator on the separated end after subtraction of the constant term.
\end{lemma}

\begin{proof}
	After subtracting the value at $c$, the kernel on the same arm in \eqref{Eq.material} is
	\[\frac{Y(p)-c}{(Y(s)-c)(Y(p)-Y(s))}.\]
	In the equation for $F$ its prefactor is $pY'(p)/(\ii B)$ and the source is $P(\log(B/s))\dd s$. For $Y=Y_0$, expand in the ratio of the smaller radius to the larger one. If $s>p$, the subtraction removes the constant term. If $s<p$, we obtain the terms with $n\le0$ from the original kernel and $n=1$ from the subtraction. More precisely write $y=\log(B/s)$. Since $pY_0'(p)/(\ii B)=-a\e^{\ii(\theta+\theta_0)}(1+\ii/\theta)$, the kernel acting on $P(y)\dd y$ is
	\[
		(1+\ii/\theta)\begin{cases}
			\displaystyle\sum_{n\ge2}\e^{(n-1)(y-x)+\ii n(\e^x-\e^y)},&y<x,\\
			\displaystyle-\sum_{n\le1}\e^{(n-1)(y-x)+\ii n(\e^x-\e^y)},&y>x.
		\end{cases}
	\]
	The principal value is unchanged in the $y$ variable, since the ratio of the two deleted lengths tends to one. As $R P=-w$, the integral equals
	\begin{equation}\label{Eq.exactharmonics}
		(1+\ii/\theta)(-w+KP).
	\end{equation}
	To obtain the corresponding term in $J$ it is important to keep $\ii/\theta$ in \eqref{Eq.exactharmonics}. For $n\ne0$ we have
	\[D(\theta^{-1}S_nP/n)=P/(n\theta)+(-\theta^{-1}+\ii)S_nP.\]
	The terms $P/(n\theta)$ cancel in pairs. Thus
	\[\Im((1+\ii/\theta)KP)=-D\Re(\theta^{-1}LP),\qquad \Im((1+\ii/\theta)w)=\theta^{-1}(b+z).\]
	The passage to the limit follows from Lemma~\ref{Lem.high}, first in distributions on smooth compactly supported functions. Applying $\theta D^{-1}$, we obtain $-R(b+z)-\Re LP$. To fix the constant, observe that $\theta^{-1}$ times this expression belongs to $L^2_\beta$, and its derivative is the imaginary part of \eqref{Eq.exactharmonics}, also in $L^2_\beta$. Hence it vanishes at $+\infty$.

	We give the estimates for replacing $Y_0$ by $Y$. Take $y=\log(B/s)$, $h=|x-y|$, $\omega=\dist(\e^x-\e^y,2\pi\Z)$. In $h\ge h_0>0$ the difference has a uniform $o(1)$ factor as both variables tend to infinity. For $h\ge1$ the remaining bounds after conjugation by the weight are $C\e^{-(1-\beta)(x-y)}$ for $x>y$ and $C\e^{-\beta(y-x)}$ for $y>x$. In $b_0/\theta\le h\le h_0<1$ both kernels are at most $C/(h+\omega)$. The row integral is at most
	\[\frac C\theta+\frac C\theta\sum_{1\le j\le C h_0\theta+2}\log(2+C\theta/j)\le C h_0(1+|\log h_0|)+C(1+\log\theta)/\theta.\]
	The column integral satisfies the same estimate. If $h<b_0/\theta$, factor out $(p-s)Y'(p)$ from the chord. With $q$ between $p$ and $s$, we have
	\[\left|\frac{Y'(q)}{Y'(p)}-\frac{Y_0'(q)}{Y_0'(p)}\right| \le C(\theta h)^{1/2}\left\|\partial_\theta(Y'/Y_0')\right\|_{L^2(\theta-1,\infty)} =o(1)(\theta h)^{1/2}\]
	by \eqref{Eq.coregraph} for $b_0$ sufficiently small. The two averaged quotients are bounded away from zero as the change in angle is $O(b_0)$. The common singular coefficient $ps/(\ii B(p-s))$ has size at most $C/(\theta h)$. The subtracted kernels at $c$, with the factors $pY'(p)s/(\ii B)$ and $pY_0'(p)s/(\ii B)$, differ by $o(1)$. This gives the bound $o(1)(\theta h)^{-1/2}$ for the whole difference. Integrating in either variable and then letting $h_0\to0$ proves convergence in operator norm for $F$.

	For the primitive put $\ell(v)=\log(1-v)+v$, $v=(Y(p)-c)/(Y(s)-c)$, with $v_0$ defined similarly using $Y_0$. The logarithm starts at zero when $p=0$. At $p=s$ take out the real term $\log|p-s|$ and use the same branch on the two sides for the remaining factor. More explicitly, we have
	\[\ell(v)-\ell(v_0) =\log\frac{Y(p)-Y(s)}{Y_0(p)-Y_0(s)}-\log\frac{Y(s)-c}{Y_0(s)-c}+v-v_0 .\]
	Both logarithms on the right can be taken near $1$ by \eqref{Eq.coregraph} and \eqref{Eq.corelimits}. This difference is zero at $p=0$ and extends continuously across $p=s$, so that differentiation produces no jump term. Since
	\[D\ell(v)=-pY'(p)\left(\frac1{Y(p)-Y(s)}+\frac1{Y(s)-c}\right),\]
	the contribution of the change of curve to $J$ is
	\[\frac{\theta}{B}\Re\int\big(\ell(v)-\ell(v_0)\big)P(y)s\dd y .\]
	This formula follows by taking compactly supported sources first, as in the proof of \eqref{Eq.exactharmonics}.

	After multiplication by $\theta s$ the difference of the kernels is bounded on $h\le h_0$. On $h_0\le h\le1$ it tends uniformly to zero. For $x>y+1$ use $\ell(v)=O(v^2)$ at zero, which gives the weighted bound $C\e^{-(1-\beta)(x-y)}$. For $y>x+1$ the logarithm difference is bounded and $|v|+|v_0|\le C\e^{y-x}$, giving $C\e^{-\beta(y-x)}$. On each of these two regions the bound has an additional $o(1)$ factor by \eqref{Eq.corelimits}, since the ratio of the radii is separated from one. Schur's test, followed by $h_0\to0$, gives the result for $J$.

	The other arm and fixed separated sources give holomorphic fields. For example, with $S$ the original circulation variable and $Z(S)$ a separated source, the kernel in $F$ after subtraction is bounded by $Cp/(1+|S|)^2$ against $|u'(S)|\dd S$. The primitive satisfies the same bound by integration in the target position. Multiplying the target by $p^{-\beta}$ and using the source weights in \eqref{Eq.Xbeta} gives a square integrable kernel. This proves compactness and completes the proof in view of \eqref{Eq.Fpart}-\eqref{Eq.Jpart}.
\end{proof}

Since $\theta=\e^x$, the harmonics in $\theta$ need not be orthogonal in $L^2_\beta$. We shall use their products modulo compact operators.

Use the following coordinates in the domain and the range on $x>x_0$,
\begin{equation}\label{Eq.coord}
	P_1=(D-1)b,\quad P_2=(D+\theta)d,\qquad G=(\Re F,-\Im F-J).
\end{equation}
In addition we keep the real traces $d(x_0)$ and $(D^{-1}\Im F)(x_0)$, respectively. Both changes are isomorphisms onto $L^2_\beta$ pairs and one scalar. In fact, $b=RP_1$ and
\begin{equation}\label{Eq.dsolution}
	d(x)=\e^{-\e^x+\e^{x_0}}d(x_0)+\int_{x_0}^x\e^{-\e^x+\e^y}P_2(y)\dd y.
\end{equation}
For $d(x_0)=0$, write $\theta d=TP_2$. We have
\[(D+\theta-1-\beta)(\e^{\beta x}\theta d)=\theta\e^{\beta x}P_2.\]
After conjugating by the weight, the kernel of $T$ is bounded by $\e^x\exp(-(\e^x-\e^y)/2)\mathbf1_{\{x_0<y<x\}}$ if $\e^{x_0}>2(1+\beta)$. Its integral in $x$ is bounded by $2$, by putting $t=\e^x$. In the integral in $y$ the part $\e^y\le\e^x/2$ is bounded by $(x-x_0)\theta\e^{-\theta/4}$. In the remaining part use $\dd y\le(2/\theta)\dd(\e^y)$ to get the bound $4$. Thus $T$ is bounded by Schur's test. The estimates for the homogeneous term in \eqref{Eq.dsolution} follow from its superexponential decay. This proves the assertion for the domain, since $D d=P_2-\theta d$ and $R$ maps $L^2_\beta$ into $H^1_\beta$. For the range solve $(D+\theta)e=-G_2$ with the prescribed trace, set $\Re F=G_1$ and $\Im F=D e$. The same bounds give $\theta e,D e\in L^2_\beta$ and $e(+\infty)=0$. Thus $e=D^{-1}\Im F$ for every prescribed $e(x_0)$. In particular this trace is free. Also the map into $L^2_\beta$ given by $d$ is compact. Indeed, we have a local $H^1$ bound and $\|d\|_{L^2_\beta(x>l)}\le\e^{-l}\|\theta d\|_{L^2_\beta(x>l)}$.

Let $[a]_n$ be the compression of $U_na(-\ii\partial_x)U_n^{-1}$ to $x>x_0$ on the unweighted space, where $a$ is a matrix in $C_0(\R)$. In the next formula $T$ denotes the conjugated operator. Modulo compact operators, we have
\begin{equation}\label{Eq.Calkin}
	[a]_n[b]_k\equiv\mathbf1_{\{n=k\}}[ab]_n,\qquad T[a]_n\equiv [a]_n T\equiv (1+\ii n)^{-1}[a]_n .
\end{equation}
Indeed, we can first approximate each symbol uniformly by a Schwartz function and then truncate its inverse Fourier transform in $L^1$. Thus it suffices to consider smooth compactly supported convolution kernels. The compression error for $n=k$ has bounded support. If $n\ne k$, up to the phases in $x,z$, the product kernel has the form
\[\int_{x_0}^\infty k_a(x-y)k_b(y-z)\e^{\ii(k-n)\e^y}\dd y,\qquad \supp k_a,\supp k_b\subset[-M,M].\]
Integrate by parts using $(\ii(k-n)\e^y)^{-1}\partial_y$ on the exponential. This gives a kernel of size $C\e^{-x}$ supported in a strip of bounded width about the diagonal and a compact endpoint term. For the second formula let $v=a(-\ii\partial_x)U_n^{-1}f$, using zero extension. Then
\[(D+\theta-1-\beta)\frac{U_nv}{1+\ii n}=\theta U_nv+\frac{U_n(D-1-\beta)v}{1+\ii n}.\]
After division by $\theta$ the last term gives a compact operator since $\theta^{-1}\in L^2(x_0,\infty)$ and the convolution kernel and its derivative are square integrable. Apply $T$ to this term. The prescribed value at the left endpoint contributes only a finite rank operator. For the product in the other order, the adjoint has kernel
\[\mathbf1_{\{y>x\}}\e^y\exp(-\e^y+\e^x+\beta(y-x)).\]
It follows that $(-D+\theta-\beta)T^* f=\theta f$. The same calculation with $1-\ii n$ gives $T^*[a]_n\equiv(1-\ii n)^{-1}[a]_n$ since the homogeneous equation has no nonzero $L^2$ solution. Taking adjoints proves \eqref{Eq.Calkin}. In particular
\begin{equation}\label{Eq.ess}
	\left\|\sum_{|n|\le m}[a_n]_n\right\|_{\rm ess}\le\max_{|n|\le m}\|a_n\|_\infty ,
\end{equation}
since the different summands and their adjoints have zero cross products in the quotient by compact operators. Indeed, for the product of the sum with its adjoint the diagonal terms are positive with pairwise zero products. The norm of their sum equals the largest of their norms, as follows by taking high powers. We use \eqref{Eq.Calkin} only for finite sums. The kernel $K$ may still have a noncompact contribution on any fixed bounded interval.

\begin{proof}[Proof of Lemma~\ref{Lem.index}]
	We first impose $h_c=0$ and project away the two components of the constant output. Retain the subtracted field in $F$. On $x>x_0$ take the comparison operator with output $(D-1)b-\ii Dd$ and on $x<x_0$ take $\ol{Dw}$. Denote by $F_\sigma$ the linear interpolation from this operator at $\sigma=0$ to the actual operator at $\sigma=1$. In \eqref{Eq.coord} take $F=F_\sigma$, $J=\theta D^{-1}\Im F_\sigma$ and denote the output by $G_\sigma$. We keep the two matching conditions for $w$ at $x_0$. All operators act between fixed domain and range spaces. In particular, in this deformation there is only one primitive at the center, taken from $+\infty$.

	We compute the symbols as $x\to+\infty$. Write $z=TP_2$ up to a rank one term, $P_0=-P_1-\ii(P_2-TP_2)$. Since $P-P_0=\ii d$ for zero initial trace, $\|d\|_{L^2_\beta(x>l)}\le\e^{-l}\|z\|_{L^2_\beta(x>l)}$ and $b=RP_1$, Lemma~\ref{Lem.comparison} gives
	\begin{align*}
		G_{\sigma,1}&\simeq P_1+\sigma\big(\eta RP_1-2TP_2+\Re KP_0\big),\\
		G_{\sigma,2}&\simeq P_2+\sigma\big(R^2P_1+(3+\eta)RTP_2-\Im KP_0+\Re LP_0\big).
	\end{align*}
	Left multiply by $E_\sigma=\left(\begin{smallmatrix}1&2\sigma T\\0&1\end{smallmatrix}\right)$. All terms except the identity now contain at least one of $R,K,L$. First keep only $0<|n|\le m$ in $K,L$. By \eqref{Eq.Calkin}, we can compute the symbol separately at each $n$, replacing $T$ by $1/(1+\ii n)$ there.

	Let $\lambda=-\beta+\ii\xi$ and $r_0=(\lambda-1)^{-1}$. At $n=0$ the matrix before multiplication by $E_\sigma$ is
	\[
		M_{0,\sigma}=\begin{pmatrix}
			1+\sigma\eta r_0&-2\sigma\\
			\sigma r_0^2&1+\sigma(3+\eta)r_0
		\end{pmatrix}.
	\]
	At $\sigma=1$ the determinant is $(1+(1+\eta)r_0)(1+(2+\eta)r_0)$. To avoid a zero along the interpolation, let $I+a_{0,\sigma}$ be the matrix after multiplication by $E_\sigma$ and add

	\begin{equation}\label{Eq.indexcorr}
		[a_{0,1}-a_{0,\sigma}]_0(P_1,P_2)^t
	\end{equation}
	to $E_\sigma G_\sigma$ in the unweighted coordinates. This leaves the trace and the exterior output unchanged. The two roots at $n=0$ are now $-\eta$ and $-1-\eta$ for every $\sigma$. Neither is on $\Re\lambda=-\beta$.

	At $n\ne0$ put $r_\pm=(\lambda-1\pm n)^{-1}$, $s=(r_++r_-)/2$, $l=(r_+-r_-)/2$ and $P_*=\ii nP_2/(1+\ii n)$. At frequency $n$ the terms in $KP_0$ and $\mathsf C KP_0$ have symbols $r_+(-P_1-\ii P_*)$ and $r_-(-P_1+\ii P_*)$. Indeed, plane conjugation changes the phase of $U_{-n}$ to that of $U_n$, keeping the real kernel of $R_{-n}$. In $LP_0$ and $\mathsf C LP_0$ there are additional factors $1/n$ and $-1/n$, respectively. Taking the real and imaginary parts in the physical plane, we obtain
	\[\Re KP_0=-sP_1-\ii lP_*,\quad\Im KP_0=\ii lP_1-sP_*,\quad \Re LP_0=\frac{\ii}{n}\Im KP_0.\]
	In the variables $(P_1,P_*)$, after dividing the second row by $1+1/(\ii n)$, the matrix before the triangular multiplication becomes
	\begin{equation}\label{Eq.indexmat}
		\begin{pmatrix}
			1-\sigma s&2\sigma\ii/n-\ii\sigma l\\
			-\ii\sigma l&1+\sigma s
		\end{pmatrix}.
	\end{equation}
	The two changes of determinant cancel. Since $l=-nr_+r_-$, the determinant of \eqref{Eq.indexmat} is $1+\sigma^2/((\lambda-1)^2-n^2)$. For $|n|=1$ the roots $1\pm\sqrt{n^2-\sigma^2}$ of the numerator are nonnegative. For $|n|\ge2$ the smaller root is at most $1-\sqrt3<-\beta$, and the other is positive. The denominators are nonzero as well. After multiplying by $E_\sigma$ in the original coordinates the terms independent of $r_\pm$ cancel except for the identity matrix. For $|n|\ge2$ use $\max\{|r_+|,|r_-|\}\le(|n|-1-\beta)^{-1}$ and $|\ii n/(1+\ii n)|\le1$. The resulting matrices $I+a_{n,\sigma}$ satisfy $a_{n,\sigma}\in C_0(\R)$ and $\|a_{n,\sigma}\|_\infty=O(1/|n|)$ uniformly in $\sigma$. Together with continuity for each fixed $n$, this proves uniform boundedness of their inverses in $\sigma,n,\xi$.

	We verify that the above deformation consists of operators with closed range and finite dimensional kernel. We give the details since a loss of one condition at the center would change the index. On a compact interval in $0<Q<\infty$ the principal part of the integral in \eqref{Eq.material} is given by $V(Q)/(Z(Q)-Z(S))=1/(Q-S)+O(|Q-S|^{-1/2})$. The remainder is compact by cutting off a thin diagonal strip, using Schur's test on the strip. The primitive is locally compact by integration. At the exterior end, the difference of these kernels and the kernel of the other arm are Hilbert-Schmidt from $L^2(S^2\dd S)$ to $L^2(\dd Q)$ for $Q,S>M$ large. Indeed for $S/2<Q<2S$,
	\[\left|\frac{V(Q)}{Z(Q)-Z(S)}-\frac1{Q-S}\right|\le C\int_0^1|V'(Q+t(S-Q))|\dd t .\]
	Squaring, multiplying by $S^{-2}$ and integrating first at fixed $Q-S$ gives the upper bound $C\int_{M/2}^\infty|V'(r)|^2\dd r/r$ for the squared kernel norm. For the other arm or the remaining region use $C/(Q+S)$. The Hilbert transform acting on $u'\mathbf1_{\{S>M\}}$ has norm at most $C M^{-1}\|Su'\|_2$. Local terms involving $V'$ are estimated using $|w|\le C Q^{-3/2}\|h\|_{X_\beta}$ as above. The exterior term from $\mathcal R'$ is bounded by $C\sup_{Q>M}|\mathcal R'|\|h\|_{L^2(Q>M)}$ and is small as well. Between the separated ends the kernel is compact by Lemma~\ref{Lem.comparison} in one direction. In the other, for $Q>2M$, $S<M$, the kernel against $u'(S)\dd S$ is bounded by $C_M Q^{-1}$ and is Hilbert-Schmidt with the source weights in \eqref{Eq.Xbeta}. In fact the reciprocal source weights for $u'$ are $S^{1+2\beta}$ at zero and $S^{-2}$ at infinity. Against these weights the square of a bounded kernel is integrable at zero and that of an $O(S^{-1})$ kernel is integrable at infinity. This also treats a target in a fixed compact regular arc. In the reverse direction we use the bound $Cp/(1+S)^2$ of Lemma~\ref{Lem.comparison} for both components, whose squares are integrable against $p^{-2\beta}\dd p/p$ at zero for a separated source. For the primitive on a bounded interval of $x$, the part from its right endpoint to infinity is only a bounded scalar functional. These estimates and Lemmas~\ref{Lem.high} and \ref{Lem.comparison} also prove boundedness of the operators, initially defined on functions with $w$ smooth of compact support and extended by density.

	Fix $\sigma$. Suppose that the input sequence converges weakly to zero and the transformed output converges strongly to zero. On compact intervals \eqref{Eq.indexcorr} tends to zero strongly, as it only contains $R$ and $R^2$. Indeed $R$ and $R^2$ take bounded sets into bounded sets in $H^1_\beta$. In applying $E_\sigma^{-1}$ on $[x_0,l]$, $T$ only uses the values on the same interval. By \eqref{Eq.dsolution} applied to $e$ and the convergence of its trace to zero we get $F_\sigma\to0$ on this interval in $L^2$. On the exterior interval the range coordinates have not been changed. Localize on an arbitrary compact interval in $0<Q<\infty$ with a smooth cutoff $\psi$. Put $v=\psi Dw$. Conjugating the leading equation we obtain
	\[a_\sigma v+B_\sigma\mathscr H v=o_{L^2}(1),\]
	where $\mathscr H$ is the Hilbert transform with kernel $1/(\pi(Q-S))$, $a_\sigma>0$ and $B_\sigma$ is real symmetric. In fact, writing $F=\lambda_1 V f_0$, $\lambda_1>0$, the two coefficients in the actual operator before conjugation are $\lambda_1 Q|V|^2/\Gamma'$ on $\ol{Dw}$ and $\ii\lambda_1/(2\Gamma')$ on $\mathscr H Dw$. The interpolation with the comparison operator preserves positivity of the first coefficient, including across $x=x_0$. The second coefficient after conjugation is $-\sigma\ii\lambda_1\mathsf C/(2\Gamma')$. In deriving the localized equation take first a larger cutoff, then commute $\psi$ and $1/\Gamma'$ through $\mathscr H$ there. Commutators with continuous compactly supported coefficients are compact by uniform approximation by smooth functions, for which the kernels are square integrable. All lower order terms tend to zero by the compact embedding of $H^1$ into $C^0$ on compact intervals. After extending $B_\sigma$ with compact support in a larger interval, we have
	\[2\Re\langle B_\sigma\mathscr H v,v\rangle =\langle[B_\sigma,\mathscr H]v,v\rangle=o(1).\]
	Consequently $(\inf a_\sigma)\|v\|_2^2\le o(1)+|\langle[B_\sigma,\mathscr H]v,v\rangle|/2=o(1)$, where the infimum is taken on the support of $\psi$. Thus the inputs tend to zero locally in $H^1$.

	For the exterior end multiply $w$ by a smooth cutoff which is one on $Q>2M$ and zero on $Q<M$. In the equation for this product the local error from the cutoff tends to zero for fixed $M$. The integral from $S<M/2$ tends to zero by separation and the part with $S>M/2$ has norm $o_{M\to\infty}(1)$ uniformly in the sequence by the preceding estimates. The remaining operator is $D+\sigma\eta$ on the conjugate component. After removal of the weight the real part of its constant term is $3/2+\sigma\Re\eta>0$. Hence it controls the exterior $H^1$ norm of the product in the $x$ variable after removal of the weight. Taking the upper limit along the sequence, then letting $M\to\infty$, proves strong convergence at this end as well.

	It remains to rule out escape to $x=+\infty$. With the correction \eqref{Eq.indexcorr}, the finite sum for the transformed operator at that end is, modulo compact operators,
	\[B_m=I+[a_{0,1}]_0+\sum_{0<|n|\le m}[a_{n,\sigma}]_n .\]
	Replace $a$ in each summand by $(I+a)^{-1}-I$. By \eqref{Eq.Calkin}-\eqref{Eq.ess} this gives an inverse modulo compact operators whose essential norm is bounded independently of $m$. For the weakly null sequence $P^{(j)}=(P_1^{(j)},P_2^{(j)})$ we therefore have
	\[\limsup_j\|P^{(j)}\|_2\le C\limsup_j\|B_m P^{(j)}\|_2\le C_\beta\frac{1+\log m}{m}\limsup_j\|P^{(j)}\|_2.\]
	Here the weight has been removed. For the first inequality denote by $C_m$ the inverse modulo compact operators just constructed. Given $\epsilon>0$, write $C_m=K_m+E_m$ with $K_m$ compact and $\|E_m\|\le\|C_m\|_{\rm ess}+\epsilon$. Since $m$ is fixed, both $(I-C_m B_m)P^{(j)}$ and $K_m B_m P^{(j)}$ tend to zero. We can thus use the bound for the essential norm uniformly in $m$. For the second inequality, first cut off $x<l+1$ in the input. At fixed $l$ this changes the result by $o_j(1)$ by the strong convergence just proved. On $x<l$ the separated kernels give compact operators, and $T$ only uses values to the left of $x$. On $x>l$ apply \eqref{Eq.high} and Lemma~\ref{Lem.comparison}, then let $j\to\infty$ followed by $l\to\infty$. Choosing $m$ large gives the assertion. The scalar trace also tends to zero. Hence the full input tends to zero in norm.

	An infinite-dimensional kernel would contain an orthonormal sequence of the excluded kind. Failure of closed range would give a normalized approximate kernel sequence in the orthogonal complement of the kernel. After extracting a subsequence its weak limit is zero. Thus the kernels are finite dimensional and the ranges closed. At any one parameter, split off the invertible block from the kernel complement to the range. It remains invertible for nearby parameters and its elimination leaves a map with finite-dimensional domain. If the original range has infinite codimension, the remaining block has infinite dimensional target and the extended index stays $-\infty$. Otherwise its rank cancels in the difference of the two dimensions defining the index. This proves local constancy in both cases.

	We compute at $\sigma=0$. At the center the scalar trace is mapped to its negative. The operator on $(P_1,P_2)$ is exactly
	\[
		\begin{pmatrix}1&2\\0&1\end{pmatrix}
		\begin{pmatrix}1+\eta R&-2\\R^2&1+(3+\eta)R\end{pmatrix}.
	\]
	There is no boundary error in $R^2$ since $R$ only integrates to the right. Using the entry $-2$ as a pivot leaves $(D+\eta)R(D+1+\eta)R$. Indeed, the entries are polynomials in $R$, so elimination yields a nonzero constant times the determinant. On $x>x_0$, $R$ is an isomorphism from $L^2_\beta$ onto $H^1_\beta$. For $\Re a>\beta$, solve $(D+a)v=g$ by integration from $x_0$. After multiplication by the weight, the kernel is bounded by $\e^{-(\Re a-\beta)(x-y)}$ for $x>y$. The free homogeneous solution contributes one dimension. For $\Re a<\beta$ integrate from $+\infty$ with the opposite sign. The corresponding kernel decays for $y>x$ and the solution is unique. If $\eta=0$, $DR$ is invertible and $(D+1)R$ has index one. If $\Re\eta>\beta$, each factor is onto with one-dimensional kernel. Thus the index at the spiral end is one and two, respectively.

	The exterior operator has index zero, since its inverse is given by integration from $-\infty$ with the decaying kernel $\e^{-3(x-y)/2}$ after removal of the weight. In the direct sum of the two domains the matching conditions have codimension two, since a function on the exterior interval supported near $x_0$ can have any two specified traces there. Imposing these conditions reduces the index by two. Reinstating the constant output reduces the index by two more, since the actual constant functional differs from zero by a finite rank operator. There is no matching condition on $F$ at $x_0$, since the output consists of two $L^2$ components and the free primitive trace. Consequently the index is $1-2-2=-3$ for $\eta=0$ and $2-2-2=-2$ for $\Re\eta>\beta$. Complexification preserves the index of a real Fredholm operator.
\end{proof}

\subsection{Translation, change of scale, and the inverse}
From now on $\eta=0$, $\beta=1/2$ and $\tau=-1$.

\phantomsection\label{Sec.prof.weak}

We restore the three directions removed in the index computation, then identify the kernel by (B). The latter step requires stronger decay at infinity than is given in the definition of $\mathcal X$. Lemma~\ref{Lem.prof.far} supplies it. Neither step uses the estimates in (C).

\begin{lemma}\label{Lem.prof.index}
	Under (A), $\mathcal A\colon\mathcal X\to\mathcal Y$ is a Fredholm operator of index zero.
\end{lemma}

\begin{proof}
	First restrict $A$ to the subspace $\Delta=\ell=0$. By Lemma~\ref{Lem.index} with weight $1/2$ at the spiral end, this operator has index $-3$. Here it is important to keep the complex constant $c_f$ in the range. We check the identification of the norms in \eqref{Eq.Xbeta} and \eqref{Eq.Ybeta}. The measure at the center is $\dd s/s^2$. The variable $u$ there equals $s w$ here, so the first two entries are $w,w+sw'$, and the last is $s|v|^2\Im w$. Since $s|v|\asymp1$, the three inner norms are equivalent to those of \eqref{Eq.prof.X}. The primitive $I_f$ in \eqref{Eq.weakvariables} equals $\mathcal P_f/(2\pi)$. At infinity the displacement and derivative norms coincide. The assumptions at zero were checked after \eqref{Eq.prof.referencechord}, and the derivative of the error in the equation is as in \eqref{Eq.prof.refexp}.

	By Sobolev embedding on intervals of length one in $\log s$, $|w(s)|\lesssim\sqrt s$ near zero on the unit ball of the space with $\Delta=\ell=0$. On the other hand
	\[\Delta+\ell(z-2sv)=\Delta+2\ii a_XB_X\ell\e^{\ii(t+\theta_0)}+o(1).\]
	By considering two sequences of $s$ with opposite phases we see that the three additional real directions in \eqref{Eq.prof.X} are linearly independent modulo this subspace.

	We next show that their images belong to $\mathcal Y$. For a translation cut off away from zero the same-arm integrand vanishes if both points are sufficiently close to the center. The remaining terms are holomorphic functions of $X(s)$ in a neighborhood of $c_X$, including a constant transport term. If $f(s)=f_0(X(s))$ for such a function $f_0$, then $f-c_f=O(s)$ and
	\[\int_0^s v(f-c_f)\dd\sigma=\int_{c_X}^{X(s)}(f_0(w)-f_0(c_X))\dd w=O(s^2).\]
	This proves both estimates in \eqref{Eq.prof.P}.

	For the last direction, consider $X_b(s)=bX(s/b^2)$, $b>0$. By a change of variables, $\mathcal R(X_b,\id)(s)=bR(s/b^2)$. Differentiating at $b=1$, we obtain
	\begin{equation}\label{Eq.prof.scale}
		A(X-2sv)=R-2sR'.
	\end{equation}
	This identity holds in distributions on compact subintervals of $(0,\infty)$. Indeed, locally one can differentiate the Cauchy integral in the weak form, by multiplying by a test function and interchanging source and target. The difference of test functions cancels the first order pole. The derivative of the chord is locally a difference of values of an $H^1$ function. Thus the differentiated integral is bounded by a locally integrable multiple of $|s-\sigma|^{-1/2}$. At infinity the source displacement is $O(\sigma)$, but its coefficient is a difference of inverse squares of order $O(\sigma^{-3})$. At zero the source is separated from a fixed compact interval of targets and $\partial_b X_b$ is bounded uniformly for $b$ close to one, since $s v(s)$ is bounded there. These estimates justify differentiation of the paired integral. They also give uniform convergence on a small disc about $c_X$ for the field of the discarded sources in the cutoff argument below. By \eqref{Eq.prof.refexp}, the right hand side of \eqref{Eq.prof.scale} is $O(s^{21/4})$, and so is its primitive in \eqref{Eq.prof.P}. Multiplying the direction by $\chi$ adds only a holomorphic field near $c_X$. Subtracting $\chi c_X$ is covered by the preceding argument. At infinity the images of all three cut-off directions are $O(s^{-3})$ by pairing the two arms. On compact subintervals of $(0,\infty)$ one can freeze the chord quotient at $v(s)$ and use the $L^2$ boundedness of the Hilbert transform as in the proof of Lemma~\ref{Lem.prof.far} below. This proves that the index of $A$ on $\mathcal X$ is zero.

	It remains to see that $h\mapsto a(h/v)R'$ is compact. On each of the three extra columns $h$ is bounded near zero and vanishes for large $s$. Thus $a(h/v)R'=O(s^{21/4})$ near zero, and its primitive in \eqref{Eq.prof.P} has the same bound. These columns give a finite rank operator into $\mathcal Y$. It suffices to consider the unit ball with $\Delta=\ell=0$. The image is $O(s^{23/4})$ near zero, uniformly on this ball. Its restriction to $(0,r)$ extended by zero has a primitive of order $O(\min\{s,r\}^{23/4})$, so that the norm $j_f$ of this part is $O(r^{17/4})$. The other terms of the norm clearly tend to zero. On compact subintervals we use $R'\in L^2_{\loc}$ and the compact embedding of $H^1$ into $C$. For $s$ large, $|\tau|+|v|^{-1}$ is bounded, so that
	\[\|a(h/v)R'\|_{L^2(S,\infty)}\lesssim S^{-4}\|h\|_{L^2(S,\infty)}.\]
	This proves the compactness.
\end{proof}

The energy in \eqref{Eq.prof.U} contains $s^{5/2}u_T'$. The domain used in the computation of the index only gives $su_T'\in L^2$ at infinity. We prove the necessary improvement before using the energy inequality.

\begin{lemma}\label{Lem.prof.far}
	Suppose $h\in\mathcal X$, $\mathcal A h=f$ and $Df\in L^2$. Then
	\begin{equation}\label{Eq.prof.far}
		s^{3/2}(h,u_T),\ s^{5/2}(h',u_T')\in L^2(L),\qquad |h(s)|+|u_T(s)|=o(s^{-2}) .
	\end{equation}
\end{lemma}

\begin{proof}
	Put $Ih=Ah-\ol{h-sh'}$. Assume that $s^\nu(h,sh')\in L^2(L)$, $0\le\nu<3/2$. We claim that
	\begin{equation}\label{Eq.prof.ann}
		\|Ih\|_{L^2(r,2r)}\le C_\nu r^{-1-\nu}
	\end{equation}
	for $r$ sufficiently large. Here $C_\nu$ may depend on $h$. For $|\sigma-s|<r/2$, write $m=(X(s)-X(\sigma))/(s-\sigma)$. Then $|m|\ge1/2$ and
	\[|m^{-2}-v(s)^{-2}|\le C\sqrt{|\sigma-s|/r}\]
	by \eqref{Eq.prof.reffar}. For the term with $v(s)^{-2}$ use
	\[\frac{h(s)-h(\sigma)}{s-\sigma}=\int_0^1h'(s+\alpha(\sigma-s))\dd\alpha.\]
	We get an average of truncated Hilbert transforms applied to $\mathbf1_{(r/2,4r)}h'$. Their $L^2$ norms are bounded uniformly in both truncation radii, as is seen by taking the Fourier transform. For the difference of the two coefficients we use translation invariance of the norm and $\int_0^{r/2}(r\sigma)^{-1/2}\dd\sigma\le2$. Thus both terms are bounded by $C\|h'\|_{2,(r/2,4r)}$. The rest of the same-arm kernel and the whole opposite-arm kernel with $r/2<\sigma<4r$ are bounded in modulus by $Cr^{-2}$ before multiplication by the displacements.

	For $\sigma<r/2$ or $\sigma>4r$ the target terms are bounded by $C|h(s)|/r$ after integration. For the source terms we have the pointwise bound
	\[\frac C{r^3}\int_0^{r/2}|X(\sigma)h(\sigma)|\dd\sigma+ C\int_{4r}^\infty\frac{|h(\sigma)|}{\sigma^2}\dd\sigma \le C_\nu r^{-3/2-\nu}.\]
	We used the difference of the two kernels for $\sigma<r/2$, boundedness of $h$ near zero and $\int_1^{r/2}\sigma^{2-2\nu}\dd\sigma\lesssim_\nu r^{3-2\nu}$. This proves \eqref{Eq.prof.ann}.

	For $0\le b\le3/2$ and $b<1+\nu$, we have $s^ba(h/v)R'\in L^2(L)$ by the decay of $R'$. Thus summing \eqref{Eq.prof.ann} on dyadic intervals and using the equation yields $s^b(h-sh')\in L^2(L)$. Since $h(s)/s\to0$, we have
	\[h(s)=s\int_s^\infty(h(\sigma)-\sigma h'(\sigma))\frac{\dd\sigma}{\sigma^2},\qquad \|s^bh\|_{2,L}\le\frac1{b+3/2}\|s^b(h-sh')\|_{2,L}.\]
	The last inequality follows by putting $\sigma=st$ and applying Minkowski's inequality. Indeed the kernel for the norm estimate is $t^{-2-b-1/2}$ on $1<t<\infty$. For $r_j=2^jr_0$ the contribution of the integral term to the square of the weighted norm is at most
	\begin{equation}\label{Eq.far.series}
		2^{2b}C_\nu^2\sum_{j\ge0} r_j^{2(b-1-\nu)} .
	\end{equation}
	After bounding $s^bh$ by the preceding integral, subtract $s^b(h-sh')$ to get $s^{b+1}h'$. Starting with $\nu=0$, take successively $(\nu,b)=(0,3/4),(3/4,3/2)$. Both exponents in \eqref{Eq.far.series} are $-1/2$. Thus we never use \eqref{Eq.prof.ann} with $\nu=3/2$. It follows that
	\[|h(s)|\le\frac1{2s^2}\|\sigma^{5/2}h'(\sigma)\|_{2,(s,\infty)}.\]
	For the estimates on $u_T$ it remains to use $|v|\asymp1$ and $\sqrt s\,v'\in L^2(L)$.
\end{proof}

\begin{proposition}\label{Prop.prof.inverse}
	Assume (A) and (B). Then $\mathcal A\colon\mathcal X\to\mathcal Y$ is an isomorphism. In particular \eqref{Eq.prof.inverse} has a unique solution $h\in\mathcal X$ for each $F\in\mathcal K$.
\end{proposition}

\begin{proof}
	If $\mathcal A h=0$, Lemma~\ref{Lem.prof.far} permits the use of \eqref{Eq.prof.coercive} with $f=0$. The right hand side vanishes, so $\mathcal U(h)=0$ and $u_T'=0$ on $I$, $I_m$ and $L$. Since $u_T\in H^1_{\loc}(0,\infty)$ the traces agree at the junctions. The resulting single constant vanishes by \eqref{Eq.prof.far}. Since the range is closed and the real index is zero by Lemma~\ref{Lem.prof.index}, the range is all of $\mathcal Y$. The bounded inverse theorem gives
	\begin{equation}\label{Eq.inverse.norm}
		\|h\|_{\mathcal X}\le C_X\|\mathcal A h\|_{\mathcal Y}\qquad(h\in\mathcal X).
	\end{equation}
	We do not need a numerical upper bound for $C_X$. The quantitative estimates in (C) will use the specific right hand sides in \eqref{Eq.prof.inverse}. Finally $R=O(s^{25/4})$ and $|v|\lesssim s^{-1}$ at zero by \eqref{Eq.prof.refexp}, so that $c_R=0$ and $\mathcal P_R=O(s^{25/4})$. Since $R=O(s^{-3})$ at infinity, $-R-F\in\mathcal Y$ for every $F\in\mathcal K$.
\end{proof}


\section{The coercive estimate}\label{sec:B}

\subsection{The energy identity and the spiral end}

\phantomsection\label{Sec.prof.check}

We prove (B) without assuming that the linearized equation can be inverted. The multiplier identity below reduces the claim to a lower bound for one quadratic form on the whole half-line. The pieces near zero and at infinity are estimated as operators. On the middle interval only a finite part of the quadratic form is tested by a matrix. The orthogonal complement and its interaction with the retained modes are estimated before the matrix test. This last step is necessary for the application to the kernel of $\mathcal A$. We illustrate the division of the intervals in Figure~\ref{Fig.coercive.regions}.

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Existence-Regions.pdf}
	\caption{The division of the circulation half-line and the corresponding source and target regions (not to scale). On $I_m=J\cup K_0$ we use a finite matrix test together with bounds for the orthogonal complement. The interactions between different regions are also estimated.}\label{Fig.coercive.regions}
\end{figure}

In this section write $u_T=a+\ii b$, $p=u_T'$, $P+\ii V=sp$, $Z_b=B_X b/s$ and $M_0=2\pi s^2|v|^2/B_X$. The letters $a,b$ here denote the real and imaginary parts of $u_T$, respectively. Keep $a(u_T)$ for the projection in \eqref{Eq.prof.tangent}. Put $f=-\mathcal A h$ and
\begin{align}
	\mathscr E(u_T)&=2\pi\Re\int_0^\infty\{H(X)sp+svb\}f\dd s\notag\\
	&\quad+\int_0^\infty\{\eta_0\mathcal J_f^2+(P+2Z_b)\mathcal J_f\}\dd s+16\pi|M(f)|^2,\label{Eq.prof.stress}
\end{align}
where $\eta_0=4$ on $I$ and $\eta_0=32$ elsewhere. We claim that (B) follows from the single estimate
\begin{equation}\label{Eq.prof.positive}
	\mathscr E(u_T)\ge\|\mathcal U(h)\|^2
\end{equation}
for smooth $u_T$ compactly supported in $(0,\infty)$, with $h=vu_T$.

We first explain the six terms in \eqref{Eq.prof.l}. Fixing $f$ in \eqref{Eq.prof.stress}, the first integral and the term linear in $\mathcal J_f$ are linear in the first, third, fourth and fifth components of $\mathcal U$ on $I\cup I_m$. The bounds follow immediately from the Cauchy-Schwarz inequality. On $L$ write $u_T(s)=-\int_s^\infty p(\sigma)\dd\sigma$. Then
\[\|s^{3/2}u_T\|_{2,L}\le\tfrac12\|s^{5/2}p\|_{2,L},\qquad \|P+2Z_b\|_{2,L}\le(1/8+B_X/32)\|s^{5/2}p\|_{2,L}.\]
The first inequality follows by integrating by parts as in Lemma~\ref{Lem.laurent}. Using $D\le1.047s^{3/2}$ on $L$ gives the bound $l_L$ in \eqref{Eq.prof.l}. Taking the real Riesz representative on this direct sum gives the same real linear map $l$ for all $f$.

We next give identities for \eqref{Eq.prof.stress} in which there is no principal value. Set
\begin{align*}
	W&=X^2-c_X^2,\quad d_W=sW'/W,\quad A_W(w)=-\ii/2+(5-3\ii)w,\\
	K(s,\sigma)&=\frac{s A_W(W(s))W(\sigma)-\sigma A_W(W(\sigma))W(s)}{W(s)-W(\sigma)},\\
	L(s,\sigma)&=\log\left(1-\frac{W(\min\{s,\sigma\})}{W(\max\{s,\sigma\})}\right),\qquad
	C(s)=\int_0^\infty L(s,\sigma)p(\sigma)\dd\sigma .
\end{align*}
Here $L(s,\sigma)$ denotes a kernel, while $L$ without arguments denotes $(4,\infty)$. We take the continuous logarithm on $\sigma<s$ tending to zero as $\sigma\to0$ with $s$ fixed, and extend it by symmetry. This is well defined since $W$ is injective and nonzero on the open half-line. Write
\begin{align*}
	F_0&=v\{\ol v(\ol{u_T}-s\ol p)+2\ii s\ol{v'}b+R'(u_T-a(u_T))\},\\
	T_0&=3M_0 Z_b+\Re(d_W u_T)-2\pi s\Im\{vR'(u_T-a(u_T))\},\\
	D_0&=-2\pi\Re\{(H(X)sp/v+sb)F_0\}-b\Im(d_W u_T).
\end{align*}
Denote $J_0=-\mathcal J_f$ and $\mathcal M=-M(f)$. We have
\begin{align}
	J_0&=M_0 Z_b-\Re C-\frac1s\int_0^s(T_0-\Re C)\dd\sigma,\label{Eq.prof.Jlog}\\
	\mathscr E(u_T)&=\int_0^\infty\{D_0+(b+V)\Im C+\eta_0 J_0^2-(P+2Z_b)J_0\}\dd s\notag\\
	&\qquad-\Im\int_0^\infty\int_0^\infty K(s,\sigma)p(s)p(\sigma)\dd s\dd\sigma+16\pi|\mathcal M|^2.\label{Eq.prof.Elog}
\end{align}
In fact, by \eqref{Eq.material} on the odd subspace,
\[2\pi\ii\{-vf-F_0\} =\pv\int_0^\infty\frac{W'(s)}{W(s)-W(\sigma)}p(\sigma)\dd\sigma =\frac{d_W}s u_T+C'.\]
The second equality follows by differentiation of the logarithm. The limits of $L-\log|s-\sigma|$ from the two sides agree. Since
\[2\pi s\Im F_0=(sM_0Z_b)'-3M_0Z_b+2\pi s\Im\{vR'(u_T-a(u_T))\},\]
integration gives \eqref{Eq.prof.Jlog}. In the first integral of \eqref{Eq.prof.stress} the term containing $sb C'$ is integrated by parts. For the term containing $p(s)p(\sigma)$, symmetrization gives the kernel
\[\frac{sW(s)A_W(W(s))-\sigma W(\sigma)A_W(W(\sigma))}{W(s)-W(\sigma)} =K(s,\sigma)+sA_W(W(s))+\sigma A_W(W(\sigma)).\]
The last two terms vanish upon integration since $\int_0^\infty p=0$. This proves \eqref{Eq.prof.Elog}. It is essential to perform this step before splitting the interval.

For $\beta>0$, denote $\xi=\ii\beta$ and
\[C_\xi=\frac1{2\pi\ii}\int_0^\infty\frac{2\xi}{\xi^2-X(\sigma)^2}\dd\sigma,\qquad D_\beta(w)=C_\xi\{(w-\xi)^{-2}-(w+\xi)^{-2}\}.\]
Take $D_\beta=0$ for $\beta=0$. Then $\mathcal M_\beta=\int_0^\infty m_\beta\dd s$, where
\begin{align}
	m_\beta={}&2P_\beta(X)\ol v\ol{u_T}+
	\{(\ol X-R)P_\beta'(X)+D_\beta(X)\}vu_T\notag\\
	&-2\ii s|v|^2P_\beta'(X)b-P_\beta(X)a(u_T)R'.\label{Eq.prof.moment}
\end{align}
Indeed, writing $I$ temporarily for the integral part of $A$, its kernel is symmetric for the complex bilinear pairing. By partial fractions, $I(P_\beta(X))=\mathcal B(X,\id)P_\beta'(X)+D_\beta(X)$. To see this it suffices to use the identity
\[\frac{(w-\xi)^{-1}-(y-\xi)^{-1}}{(w-y)^2} =-\frac1{(w-\xi)^2}\left(\frac1{w-y}+\frac1{y-\xi}\right)\]
on the two arms, then add the poles $\xi,-\xi$ when $\beta>0$. Integrating the transport term by parts, the two terms containing $sP_\beta'$ combine into $sP_\beta'(X)(v\ol h-\ol v h)$. This proves \eqref{Eq.prof.moment}.

Here we justify the density argument needed to apply \eqref{Eq.prof.positive} to a general solution of \eqref{Eq.prof.inverse}. In particular, we have to identify the moments at the spiral end. Define $\mathcal W$ as the completion of $C^\infty_c(0,\infty;\C)$ under the norm
\[\|u_T\|_{\mathcal W}^2=\int_0^\infty D^2\big(s^2|p|^2+|u_T|^2+Z_b^2\big)\dd s.\]
By \eqref{Eq.prof.X}, Lemma~\ref{Lem.prof.far} and the behavior of $v$ at zero, any $h$ in (B) gives $u_T\in\mathcal W$. Indeed the three additional directions have $u_T=O(s)$ and $p=O(1/s)$ at zero. Approximation follows by cutting off at both ends with derivatives of order $O(1/s)$ and then smoothing on a compact interval.

\begin{lemma}\label{Lem.prof.extend}
	The form in \eqref{Eq.prof.stress} on compactly supported $u_T$ extends continuously to $\mathcal W$. For $h$ as in {\rm (B)} this extension is given by \eqref{Eq.prof.stress} with $f=-\mathcal A h$. In particular \eqref{Eq.prof.positive} implies {\rm (B)}.
\end{lemma}

\begin{proof}
	We first show on the dense subspace that
	\begin{equation}\label{Eq.prof.West}
		\|sf\|_{2,I}+\|Df\|_{2,(\delta,\infty)}+\|J_0\|_2+|\mathcal M|\lesssim\|u_T\|_{\mathcal W}.
	\end{equation}
	For the first norm use the material formula
	\[-f=F_0/v+\frac1{2\pi\ii}\pv\int_0^\infty \left(\frac1{X(s)-X(\sigma)}+\frac1{X(s)+X(\sigma)}\right)p(\sigma)\dd\sigma .\]
	The estimate for $sF_0/v$ follows directly from (A). For the integral and $r<s<2r$ with $r$ small, first restrict to $r/2<\sigma<4r$. On $|s-\sigma|\le c_1r^2$ with $c_1$ small, subtract the pole $1/(v(s)(s-\sigma))$. The error is $O(1/r)$ since $|v'|\lesssim r^{-3}$ and $|v|\asymp1/r$. On the remaining part the row and column integrals are $O(1)$ by \eqref{Eq.prof.referencechord} and the summation following \eqref{Eq.prof.turns}. The Hilbert transform and Schur's test give the bound $C\|\sigma p\|_{2,(r/2,4r)}$ after multiplication by $s$. For $0<\sigma<r/2$, subtract the value of the kernel at zero. After multiplication by $s$, the subtracted part gives at most $C|u_T(r/2)|$ and the difference is bounded by
	\[\frac C{r}\int_0^{r/2}|\sigma p(\sigma)|\dd\sigma .\]
	The square sum of $r|u_T(r/2)|^2$ over dyadic $r$ is controlled by $\|u_T\|_{\mathcal W}^2$ by one dimensional Sobolev embedding after dilation. The last integral is controlled by Hardy's inequality. For $\sigma>4r$ use $Cs\int_{4r}^\infty|\sigma p(\sigma)|\dd\sigma/\sigma^2$, also bounded on $L^2$. The contributions of the opposite arm are included in these estimates.

	On compact subintervals one uses the local Hilbert transform, with kernel remainder bounded by $C|s-\sigma|^{-1/2}$. The source near zero can be treated by the same subtraction, or by using $h$ in \eqref{Eq.prof.inverse} on the separated interval after integration by parts in $p$. At infinity the argument of \eqref{Eq.prof.ann} with $\nu=3/4$ gives the required bound for $Df$. For clarity, in that argument the term $\int_0^1 |Xh|$ need not be bounded uniformly on $\mathcal W$. Instead, for the source $\sigma<\delta$ use the material formula and subtract the kernel at $\sigma=0$. The paired kernel differs from its value there by $O(\sigma/s^3)$ and the constant term must be combined with the integral on $\sigma>\delta$. Equivalently integrate by parts in the separated integral $\int_0^\delta v(\sigma)u_T(\sigma)K_s(X(\sigma))\dd\sigma$, where
	\[K_s(w)=\frac1{(X(s)+w)^2}-\frac1{(X(s)-w)^2}.\]
	A holomorphic primitive of $K_s$ vanishing at $c_X$ is $O(\sigma/s^3)$ at $w=X(\sigma)$. The boundary term at $\delta$ and the term involving $p$ are both $O(s^{-3}\|u_T\|_{\mathcal W})$. This proves the first two bounds.

	For $J_0$ use \eqref{Eq.prof.Jlog}. On the core interval $C$ has $L^2$ norm bounded by $C_1\|u_T\|_{\mathcal W}$. In fact, for comparable small arguments
	\[|L(s,\sigma)|\le C_1\big(1+|\log(|s-\sigma|/s)|\big).\]
	To check the branch, use the two independent variables in \eqref{Eq.prof.refexp} as in the proof of \eqref{Eq.prof.referencechord}. The map $(r,\theta)\mapsto W$ obtained there differs from $2c_Xa_X r\e^{\ii\theta}$ by a function whose derivative in $r$ and whose $\theta$ derivative divided by $r$ are $o(1)$. On a fixed ray from zero, the radial coordinate $|W|$ is therefore increasing with $r$ at fixed $\arg W$. This rules out $W(\sigma)/W(s)\in[1,\infty)$ for $\sigma<s$ sufficiently small. The bound follows from \eqref{Eq.prof.referencechord}. On separated scales the kernel is bounded by $C_1\min\{s,\sigma\}/\max\{s,\sigma\}$. These bounds give the assertion by Schur's test on comparable scales and Hardy's inequality elsewhere. Near zero write $W=2c_X z_0\e^k$ with $k=o(1)$. In $\Re(d_W u_T)$ the term containing $1-\ii B_X/s$ is bounded by $|u_T|+|Z_b|$. For the other term use
	\[\frac1s\int_0^s\sigma k' u_T\dd\sigma =k u_T-\frac1s\int_0^s k(u_T+\sigma p)\dd\sigma .\]
	The remaining terms in \eqref{Eq.prof.Jlog} are bounded by (A) and Hardy's inequality. Beyond $\delta$ use $J_0(\delta)$ and the definition of $J_0$ together with the estimate for $Df$. To control $J_0(\delta)$ use \eqref{Eq.prof.Jlog}, noting that $L(\delta,\sigma)/\sigma$ is square integrable. This proves the third bound.

	For \eqref{Eq.prof.moment} the two terms containing $\ol v\ol{u_T}$ or $v u_T$ have near zero constant coefficients plus $O(s)$. For the constant coefficients integrate by parts, using $\int_0^s v=z=O(s)$. The resulting integrals are bounded by the $\mathcal W$ norm and the trace at $\delta$. The last two terms are bounded in $L^1$ using $Z_b$ and $R'$. The terms at infinity are bounded directly by the weights. This proves \eqref{Eq.prof.West} and the continuity of the quadratic form.

	Let now $h$ be as in (B). The limiting $f$ in the first two norms of \eqref{Eq.prof.West} equals $-\mathcal A h$ on every compact subinterval by the same kernel estimates. The limiting $J_0$ satisfies $(sJ_0)'=-2\pi s\Im(vf)$, hence agrees with $-\mathcal J_f$ since both are square integrable and $1/s$ is not square integrable at zero. The limit of $\mathcal M$ is the improper integral of \eqref{Eq.prof.moment}. We still have to show that this integral equals $-M(f)$.

	Write $P_s=P_\beta(X(s))$. In the identity for the moment integrate over $(\epsilon,T)$, applying symmetry only on this square. The boundary terms from the transport vanish in the limit since $sP_s\ol h$ tends to zero at both ends. The error in interchanging the integral terms involves the kernel
	\[\frac{h(s)P_\sigma-P_s h(\sigma)}{(X(s)-X(\sigma))^2}\]
	across each endpoint and the analogous term with $X(s)+X(\sigma)$. For $T/2<s<T<\sigma<2T$ the numerator is bounded by $C(T^{-7/2}\sqrt{\sigma-s}+T^{-4}(\sigma-s))$ by \eqref{Eq.prof.far}. The integral is $O(T^{-3})$. In the other parts at infinity the kernel denominators have modulus bounded below by $c_1\sigma^2$, and $\int_0^T|h|\dd s=O(1)$, $\int_0^T|P_s|\dd s=O(1+\log T)$.

	At zero it suffices to consider $0<\sigma<\epsilon<s<s_1$ on the same arm, with $s_1$ small. The terms coming from $\Delta+\ell z$ have numerator $O(|X(s)-X(\sigma)|)$ and their integral tends to zero. For $svw$ use $|sv(s)-\sigma v(\sigma)|\lesssim|X(s)-X(\sigma)|/s$. This follows by varying the two independent variables in \eqref{Eq.prof.refexp} and using \eqref{Eq.prof.referencechord}. The term involving $w(s)-w(\sigma)$ is bounded in integral by $C\sqrt\epsilon\|w'\|_{2,(0,s_1)}$. The term involving the difference of $sv$ is bounded by
	\[C\sup_{\sigma<s_1}|w(\sigma)|\int_\epsilon^{s_1}\int_0^\epsilon \frac{\dd\sigma\dd s}{s(s-\sigma)}\le C\sup_{\sigma<s_1}|w(\sigma)|.\]
	Indeed the substitution $s=\epsilon t$ gives
	\begin{equation}\label{eq:moment-corner}
		\int_\epsilon^{s_1}\int_0^\epsilon\frac{\dd\sigma\dd s}{s(s-\sigma)}
		\le\int_1^\infty\log\frac{t}{t-1}\frac{\dd t}{t}
		=\int_0^1\frac{-\log(1-u)}u\dd u=\frac{\pi^2}6.
	\end{equation}
	Let first $\epsilon\downarrow0$ and then $s_1\downarrow0$.

	For the remaining direction $sv$ use $K_1=(X(s)-X(\sigma))^{-1}$. The kernel becomes $-sP_\sigma\partial_s K_1-\sigma P_s\partial_\sigma K_1$. Integrating by parts gives integrable terms bounded by $C/|s-\sigma|$ and, apart from terms tending to zero, the boundary expression
	\[\epsilon\pv\int_0^{s_1}\frac{P_\sigma}{X(\epsilon)-X(\sigma)}\dd\sigma .\]
	One may first remove $s-\sigma<h_0$ and let $h_0\downarrow0$ for fixed $\epsilon$. The new boundary term tends to zero because $sP_\sigma-\sigma P_s=O_\epsilon(h_0)$ on this cut. Replacing $P_\sigma$ by $P_\epsilon$ in the displayed expression makes an error $O(\epsilon)$. The remaining principal value is bounded before multiplication by $\epsilon$ by $\mathcal B(X,\id)(\epsilon)=\ol{X-\epsilon v}-R$ and separation of the other sources. This proves the equality of the moments and completes the proof.
\end{proof}

We give a sufficient condition for the contribution from $I$ to \eqref{Eq.prof.positive}. It retains a boundary value of the primitive. Discarding this boundary value would change the sign test on the next interval.

For $\sigma<s$ set $r_{s\sigma}=W(\sigma)/W(s)$, $\alpha(s)=1/2+(3+5\ii)W(s)$. We have
\[\ii K(s,\sigma)=-\sigma/2+(s-\sigma)\alpha(s)\frac{r_{s\sigma}}{1-r_{s\sigma}}.\]
The integral of $\min\{s,\sigma\}p(s)p(\sigma)$ on the square of the half-line is $\int u_T^2\dd s$. On the square of $(\delta,\infty)$ it is $\int_\delta^\infty u_T^2\dd s+\delta u_T(\delta)^2$. Thus when we leave $K$ intact on this latter square, the remaining terms of the double integral in \eqref{Eq.prof.Elog} are
\[-\frac12\Re\int_0^\delta u_T^2\dd s+\frac\delta2\Re u_T(\delta)^2+ 2\Re\iint_{\sigma<\min(s,\delta)}(s-\sigma)\alpha(s)\frac{r_{s\sigma}}{1-r_{s\sigma}}p(s)p(\sigma)\dd\sigma\dd s.\]

Use $x=\log(s/\delta)$ on $I$ and a dot for differentiation in $x$. Write
\begin{align*}
	t&=B_X/s,\qquad \rho=1/t,\qquad \theta=t+\theta_0+\varphi(s),\qquad \beta_0=\rho\dot\theta,\\
	C_*&=2c_Xa_X,\qquad D_*^W=\frac W{C_*s\e^{\ii\theta}},\qquad k=\log D_*^W,\qquad \ell_W=\rho d_W,\\
	P_*&=P_1+\ii V_1=\sqrt s(P+\ii V),\quad
	A_1=\sqrt s\,a,\quad Z_1=\sqrt s\,Z_b,\quad U_1=\sqrt s\,u_T,\\
	J_1&=\sqrt s\,J_0,\\
	U_2+\ii Y_2&=-\ii\sqrt s\,C,\qquad
	K_v=\rho s v'/v,\qquad \psi=\frac{B_X H(X)}{s^2v},\\
	e_R&=2\pi s^{3/2}vR'(u_T-a(u_T)),\\
	F_1&=M_0(\ol U_1-\ol P_*+2\ii\ol K_v Z_1)+\rho e_R .
\end{align*}
Here the slow phase on $I$ is the one used to represent $X$ and $k$ is taken to be zero in the limit $s\to0$. The part of the single integral on $I$ including $-\frac12\Re\int_0^\delta u_T^2\dd s$ is the integral in $\dd x$ of
\begin{equation}\label{Eq.prof.density}
	-\Re\{(\psi P_*+Z_1)F_1\}-\tfrac12\Re(U_1^2)-Z_1\Im(\ell_W U_1) +(V_1+\rho Z_1)U_2+4J_1^2-(P_1+2Z_1)J_1 .
\end{equation}

For $1\le n\le24$ use the moments
\begin{align}
	y_n(s)&=\sqrt s\int_0^s\left(\frac{W(\sigma)}{C_*s}\right)^n p(\sigma)\dd\sigma,\notag\\
	d_n(s)&=\sqrt s\int_0^s\left(1-\frac{\sigma}s\right)\left(\frac{W(\sigma)}{C_*s}\right)^n p(\sigma)\dd\sigma,\label{Eq.prof.24}\\
	j_n(s)&=\sqrt s\int_s^\infty\left(\frac{C_*s}{W(\sigma)}\right)^n p(\sigma)\dd\sigma.\notag
\end{align}
Set
\[(\zeta_n,\iota_n,\xi_n)=\e^{-\ii n\theta}(y_n,\ol j_n,d_n),\qquad S_1=J_1-M_0 Z_1-Y_2+\Re(k U_1).\]
The remainder $e_U+\ii e_Y$ in the logarithmic kernel is defined by
\[U_2+\ii Y_2=\sum_{n=1}^{24}\frac{\ii}n\big((D_*^W)^{-n}\zeta_n+(D_*^W)^n\ol\iota_n\big)+e_U+\ii e_Y .\]
Introduce the real vectors
\[\bm X=(A_1,S_1,(\zeta_n,\iota_n,\xi_n)_{n=1}^{24})\in\R^{146},\qquad \bm f=(P_1,Z_1,V_1,e_U,e_Y,\Re e_R,\Im e_R)\in\R^7 .\]
We identify a complex number with its two real components in the indicated order. The following system is exact
\begin{align}
	\dot A_1&=A_1/2+P_1,\notag\\
	\dot S_1&=-S_1/2-3M_0Z_1-Y_2-A_1+\beta_0Z_1+\Re(k(U_1+P_*))+\Im e_R,\label{Eq.prof.state}\\
	\left(\partial_x+\ii n\beta_0/\rho\right)
	\begin{pmatrix}\zeta_n\\\iota_n\\\xi_n\end{pmatrix}
	&=\begin{pmatrix}1/2-n&0&0\\0&1/2+n&0\\1&0&-1/2-n\end{pmatrix}
	\begin{pmatrix}\zeta_n\\\iota_n\\\xi_n\end{pmatrix}
	+\begin{pmatrix}(D_*^W)^n P_*\\-\ol{(D_*^W)}^{-n}\ol P_*\\0\end{pmatrix}.\notag
\end{align}
The first and last lines follow by differentiation. To obtain the second line differentiate \eqref{Eq.prof.Jlog} and use $d_W=1+\ii\dot\theta+\dot k$. In particular no derivative of the logarithmic kernel remainder occurs.

Let $Q_0(\bm X,\bm f)$ be \eqref{Eq.prof.density} plus $2\Re\{\alpha P_*\sum_{n=1}^{24}(D_*^W)^{-n}\xi_n\}$. This last term gives exactly the double integral with $0<\sigma<s<\delta$ after replacing $r_{s\sigma}/(1-r_{s\sigma})$ by $\sum_{n=1}^{24} r_{s\sigma}^n$. For the part $\sigma<\delta<s$, the corresponding expression is
\begin{equation}\label{Eq.prof.cross24}
	E_{24}=2\Re\int_\delta^\infty\frac{\alpha(s)p(s)}{\sqrt\delta} \sum_{n=1}^{24}g_n(s)\{(s-\delta)y_n(\delta)+\delta d_n(\delta)\}\dd s,\qquad g_n(s)=\left(\frac{C_*\delta}{W(s)}\right)^n .
\end{equation}

\begin{lemma}\label{Lem.prof.boundary}
	Let $I_p,I_a,I_z$ be the $L^2(I,\dd s)$ norms of $sp,a,Z_b$ and $O_p=\|sp\|_{2,(\delta,\infty)}$. Suppose that the logarithmic and rational kernel remainders satisfy
	\begin{align}
		\|e_U+\ii e_Y\|_{L^2(x<0)}&\le0.0096 I_p+0.0054 O_p,\notag\\
		\left|2\Re\iint_{\sigma<\min\{s,\delta\}}(s-\sigma)\alpha(s)
		\frac{r_{s\sigma}^{25}}{1-r_{s\sigma}}p(s)p(\sigma)\dd\sigma\dd s\right|
		&\le0.0048 I_p^2+0.006 I_pO_p.\label{Eq.prof.kr}
	\end{align}
	Assume also \eqref{Eq.prof.refbd}. Write \eqref{Eq.prof.state} as $\dot{\bm X}=(\bm H-\beta_0\bm J/\rho)\bm X+\bm B\bm f$, where $\bm J$ is zero in the first two coordinates and multiplication by $\ii n$ in the three complex coordinates of order $n$. For a constant real row $\bm L$ and a bounded differentiable real symmetric matrix $\bm R(x)$, assume the following quadratic inequality for every $(\bm X,\bm f)$ and $x<0$,
	\begin{align}
		Q_0+2(\bm L\bm X)V_1+2\{\rho\bm L(\bm H\bm X+\bm B\bm f+\bm X/2)-\beta_0\bm L\bm J\bm X\}Z_1
		\notag\\
		\quad-0.031|P_*|^2-0.004Z_1^2-0.05A_1^2+80(e_U^2+e_Y^2)+\tfrac12|e_R|^2
		\ge\partial_x(\bm X^\top\bm R\bm X).\label{Eq.prof.LMI}
	\end{align}
	The derivative on the right is evaluated by \eqref{Eq.prof.state}. Then the integral of \eqref{Eq.prof.density} plus the double integral with $\sigma<\min\{s,\delta\}$ is bounded below by
	\begin{align}
		\left.\{\bm X^\top\bm R\bm X-2\rho Z_1\bm L\bm X\}\right|_{x=0}
		+E_{24}+0.0186 I_p^2+0.00399 I_z^2+0.020 I_a^2
		\notag\\
		\hspace{50mm}{}-0.0143 I_p O_p-0.00234 O_p^2.\label{Eq.prof.corebound}
	\end{align}
\end{lemma}

\begin{proof}
	As $(\rho Z_1)^{\cdot}=V_1+\rho Z_1/2$, the two terms added to $Q_0$ in the first line of \eqref{Eq.prof.LMI} have sum $\partial_x(2\rho Z_1\bm L\bm X)$. For $u_T$ of compact support the boundary term at $x=-\infty$ vanishes by \eqref{Eq.prof.24} and \eqref{Eq.prof.Jlog}. For the term involving $R'$ we use
	\[|b(s)|^2=2\int_0^s b(\sigma)b'(\sigma)\dd\sigma\le 2I_z I_p/B_X,\qquad 0<s<\delta.\]
	In fact, the two factors in the Cauchy-Schwarz inequality can be taken to be $b(\sigma)/\sigma$ and $\sigma b'(\sigma)$. Since $|u_T-a(u_T)|^2=(1+\tau^2)b^2$, we obtain by \eqref{Eq.prof.refbd}
	\begin{align*}
		\frac12\|e_R\|_{L^2(x<0)}^2
		&\le (2\pi\cdot0.70)^2\cdot1.01\frac{I_z I_p}{B_X}\int_0^\delta |R'(s)|^2\dd s\\
		&\le (2\pi\cdot0.70)^2\cdot1.01\frac{\delta}{B_X}\cdot0.0142^2 I_z I_p
		\le 0.000005(I_p^2+I_z^2).
	\end{align*}
	Integration of \eqref{Eq.prof.LMI} and use of \eqref{Eq.prof.kr} prove the result, since
	\[80(0.0096 I_p+0.0054 O_p)^2+0.004805 I_p^2+0.006 I_p O_p \le0.0124 I_p^2+0.0143 I_p O_p+0.00234 O_p^2 .\]
\end{proof}
\phantomsection\label{Sec.prof.inner}

Here we reduce \eqref{Eq.prof.kr} to bounds for the geometry and one dimensional integrals. This also gives the estimate for sources inside $I$ and targets outside $I$ needed below. With $\sigma<s$, $\sigma<\delta$, denote
\[d_1=\log(s/\sigma),\quad \omega=\dist(\arg W(s)-\arg W(\sigma),2\pi\Z),\quad \Delta_1=\log|r_{s\sigma}|+d_1 .\]
We first specify the geometric inequalities used in this calculation. We have
\begin{gather}
	|\Delta_1|\le\min(b_0,b_r d_1+b_\theta\omega),\qquad
	1-\nu\le-\rho\partial_x\arg W\le1+\nu,\qquad 1/\rho\ge T_0,\notag\\
	\begin{array}{|c|c|c|c|c|c|}\hline
\text{upper bound for }s&b_r&b_\theta&b_0&\nu&T_0\\ \hline
\delta&0.010&0.020&0.023&0.020&414\\ \hline
1.25\delta&0.013&0.024&0.025&0.024&331\\ \hline
\end{array}\label{Eq.prof.polar}
\end{gather}
where the second and third inequalities are assumed throughout the intervening arc. On $1.25\delta\le s\le0.014$ use $|\Delta_1|\le0.032$, and on $s\le0.014$ use $|\alpha|\le0.51$. For $0.014\le s\le4$ use $|r_{s\sigma}|\le0.55\sigma/\delta$, $|\alpha(s)r_{s\sigma}|\le0.28\sigma/\delta$. For $s\ge4$ the bound for $|r_{s\sigma}|$ is replaced by $0.00080\sigma/(\delta s^2)$.

To verify the first inequality in \eqref{Eq.prof.polar} one can write
\[W(s)=2c_Xa_Xs\e^{\ii\theta}\exp k(s,\theta),\qquad \theta=B_X/s+\theta_0+\varphi(s).\]
In fact, if the bounds for the angular and logarithmic radial derivatives of $k$ are $e_1,e_2$, then the difference of the two values of $k$ is bounded by $(e_2d_1+e_1\omega)/(1-e_1)$. This follows by first using the distance modulo $2\pi$ between the two values of $\theta$, which is at most $\omega$ plus the difference of the values of $k$ in modulus. The other estimate of $|\Delta_1|$ is obtained by taking the sum of the two bounds for $|k|$. In the second row the smaller radius is still in $I$. A correction to $k$ which depends on $s$ alone can be treated by its absolute value and its logarithmic derivative.

We give the details of the verification for the curve in \eqref{Eq.refreplace}, since the second row in \eqref{Eq.prof.polar} includes part of the polynomial approximation. In this calculation we use only the estimates of the position and the first derivative in Lemma~\ref{Lem.twogrids} below. Its proof uses the polynomials in Subsection~\ref{Sec.explicitcurve} and is independent of the quadratic form.

For the finite sum \eqref{Eq.refseries} put
\[k_0(s,\theta)=\log E_0+\log(1+a_Xs\e^{\ii\theta}E_0/(2c_X)).\]
For $s\le r$ denote by $e,e_1,e_2$ the sums of $|b_{\alpha m}|r^{\alpha-1}$ over $(\alpha,m)\ne(1,1)$ with factors $1,|m-1|,\alpha-1$, respectively. Put $z_*=a_Xr(1+e)/(2|c_X|)$. For $|k_0|$ use $-\log((1-e)(1-z_*))$, and for $|\partial_\theta k_0|,|s\partial_s k_0|$ use
\[\frac{e_j}{1-e}+\frac{z_*}{1-z_*}\left(1+\frac{e_j}{1-e}\right),\qquad j=1,2.\]
The upper bounds are
\[
	\begin{array}{|c|c|c|c|}\hline
r&|k_0|&|\partial_\theta k_0|&|s\partial_s k_0|\\ \hline
\delta&0.01127&0.01897&0.00930\\ \hline
1.25\delta&0.01359&0.02266&0.01129\\ \hline
0.014&0.02027&0.03313&0.01715\\ \hline
\end{array}
\]

To pass to $X$, we claim that for $0<s\le0.014$,
\begin{equation}\label{Eq.centrescalar}
	|k(s)-k_0(s,\theta(s))|<10^{-6},\qquad
	\left|s\frac{\dd}{\dd s}(k(s)-k_0(s,\theta(s)))\right|<0.0003 .
\end{equation}
In fact $|X_{\rm a}-c_X|>0.23s$, $|X_{\rm a}+c_X|>0.46$ and $|sX_{\rm a}'|<0.72$ by the same absolute sums. Take the difference of the two logarithms of $X-c_X$ and $X_{\rm a}-c_X$, and similarly for the factors with the plus sign. For either sign, writing $w=X_{\rm a}\pm c_X$, $\eta=X-X_{\rm a}$, use
\[\left|s\frac{\dd}{\dd s}\log(1+\eta/w)\right|\le\frac{|s\eta'|+|sw'|\,|\eta/w|}{|w|-|\eta|} .\]
On $I$ use \eqref{Eq.refseventh}. On $[\delta,0.014]$ the following two estimates suffice,
\[|\eta|<10^{-10},\qquad |s\eta'|<2.4\times10^{-7}.\]

Here is the interval calculation for these two estimates in \nolinkurl{CentrePolar.py}. Use the $237$ intervals of Lemma~\ref{Lem.twogrids} up to and including the first one containing $0.014$. Divide each into four equal parts. At $s=q+hx$, $|x|\le1$, compute the Taylor polynomial of $X_{\rm a}$ of degree $23$ in $x$. In this step retain only the $138$ terms with $a_X|b_{\alpha m}|\,0.01425^\alpha\ge10^{-13}$. The sum of the remaining bounds is less than $2.7\times10^{-12}$. With the additional factors $\alpha+418|m|$ the sum is less than $4\times10^{-9}$. These factors suffice since $|s\theta'|<418$.

On $|x|\le4$ we have $|s|\le0.01425$ and
\[|\Im\theta|\le\frac{4h}{q-4h}\left(\frac{B_X}q+\sum_\lambda\lambda|d_\lambda|\,0.01425^\lambda\right)<0.6.\]
For the phase correction use $|\sin(\lambda\arg s)|\le\lambda|\arg s|$. The sum of $a_X|b_{\alpha m}|\,0.01425^\alpha\e^{0.6|m|}$ over the retained terms is less than $0.02$. Thus errors $0.04/4^{24}$ and $24\cdot0.04/(h4^{24})$ suffice for truncation of the position and its derivative. Subtract the polynomial $Q_i$ of Lemma~\ref{Lem.twogrids} in the same variable and sum the absolute values of the coefficients, also doing this for the derivative. Including the first two radii of \eqref{Eq.gridradius} and the above errors, the maxima over the $948$ intervals are less than $4.81\times10^{-12}$ for the position and $4.97\times10^{-8}$ for the derivative multiplied by $s$. This proves \eqref{Eq.centrescalar}.

In the comparison preceding \eqref{Eq.centrescalar}, add $0.0003$ to the radial derivative bound in the table. If the resulting bounds for the two derivatives are $u,v$ in that order, we can use $u/(1-u),v/(1-u)$ for $b_\theta,b_r$. The relative change in the angular velocity from $-1/\rho$ is at most $u+\rho((1+u)|\dot\varphi|+v)$. Adding the two bounds for $|k_0|$ at the two points and $2\times10^{-6}$ gives the required estimates for $b_0$ and for the interval $1.25\delta\le s\le0.014$. The bound for $|\alpha|$ there and closer to zero follows from $|W|\le2|c_X|a_Xs\exp(|k_0|+10^{-6})$.

For $0.014\le s\le4$, divide each interval for $Q_i$ into $32$ equal parts, intersecting with $[0.014,4]$. With the first radius of \eqref{Eq.gridradius} add the sum of the absolute values of the nonconstant coefficients on each part. Subtract the result from the moduli of the two constant coefficients of $Q_i\pm c_X$. Multiplying the two positive lower bounds gives $|W|>0.00144$ on all $16442$ intervals. For $s\ge4$ we have $|W|>0.99s^2$ directly from \eqref{Eq.XPOL} and the correction on $[4,6]$. Finally
\[|W(\sigma)|\le2|c_X|a_X\delta\e^{0.011271}\sigma/\delta<0.000792\sigma/\delta.\]
These inequalities imply all the remaining bounds for $r_{s\sigma}$ and $\alpha r_{s\sigma}$ above.

Let
\begin{align*}
	H_0(\omega)&=2\sin(\omega/2),\qquad C_1=(1-\sqrt{b_r^2+\pi^2 b_\theta^2/4})^{-1},\\
	D_1(\omega)&=\exp(24.5\min\{b_0,b_\theta\omega\}),\quad b_1=24.5(1-b_r)-1/2 .
\end{align*}
Write $r=r_{s\sigma}$ for the moment. Since $r$ does not meet the cut $[1,\infty)$ by \eqref{Eq.prof.polar},
\[L(s,\sigma)+\sum_{n=1}^{24}\frac{r^n}n=-r^{25}\int_0^\infty\frac{\e^{-25w}}{1-r\e^{-w}}\dd w.\]
After multiplication by $\exp((d_1+w-\Delta_1)/2)$ the denominator has modulus
\[\left(4\sinh^2((d_1+w-\Delta_1)/2)+H_0(\omega)^2\right)^{1/2} \ge C_1^{-1}\left((d_1+w)^2+H_0(\omega)^2\right)^{1/2}.\]
Consequently the absolute values of the two error kernels with measure $\dd\log\sigma$ and input $\sigma^{3/2}p(\sigma)$ are bounded as follows,
\begin{align}
	\e^{d_1/2}\left|L(s,\sigma)+\sum_{n=1}^{24}r^n/n\right|
	&\le C_1 D_1(\omega)\int_{d_1}^\infty\frac{\e^{-b_1 t}}{\sqrt{t^2+H_0(\omega)^2}}\dd t,\notag\\
	2\sinh(d_1/2)\left|\frac{\alpha(s)r^{25}}{1-r}\right|
	&\le 0.51 C_1 D_1(\omega)\frac{d_1\e^{-b_1d_1}}{\sqrt{d_1^2+H_0(\omega)^2}}.\label{Eq.prof.errkernel}
\end{align}
The factor $\e^{d_1/2}$ also bounds the factor for the other direction of integration.

We estimate one side of a row or a column. Fix one point and let $v_1$ be the total absolute change of argument between this point and the moving point. The function $w=\dd d_1/\dd v_1$ satisfies
\[w\le1/T_1,\qquad w(v_1)/w(v_2)\le g_1:=\frac{1+\nu}{1-\nu}\e^{2\pi/T_1}\quad(|v_1-v_2|\le2\pi),\qquad T_1=(1-\nu)T_0 .\]
At a fixed $\omega\in(0,\pi)$, for a nonnegative unimodal function $f$ we have
\begin{equation}\label{Eq.prof.periodsum}
	\sum_{v_1=2k\pi\pm\omega\ge0}w(v_1)f(d_1(v_1)) \le\frac{g_1}{\pi}\int_0^\infty f(t)\dd t+\frac2{T_1}\sup f.
\end{equation}
Indeed for each sign remove a largest term of the unweighted sequence. For each remaining term use the interval to its neighbor in the direction of that largest term. The values in this interval are at least the smaller of the two endpoint values. Comparing $w$ with its value at the endpoint proves the inequality. If $f$ is decreasing, use the interval to the left throughout. The two initial intervals have lengths $\omega$ and $2\pi-\omega$. Their integrals with coefficient $g_1/\pi$ pay for the fractions $\omega/(2\pi)$ and $1-\omega/(2\pi)$ of the two initial terms. The remaining fractions sum to 1, so one can replace $2/T_1$ by $1/T_1$.

Set
\begin{align*}
	I_j&=\int_0^\pi D_1(\omega)\int_0^\infty
	\frac{t^j\e^{-b_1t}}{\sqrt{t^2+H_0(\omega)^2}}\dd t\dd\omega,\qquad j=0,1,\\
	H_*&=\int_0^\pi D_1(\omega)\min\{1,(\e b_1 H_0(\omega))^{-1}\}\dd\omega .
\end{align*}
By \eqref{Eq.prof.periodsum} the two one-sided bounds for \eqref{Eq.prof.errkernel} are
\begin{equation}\label{Eq.prof.oneside}
	C_1(g_1 I_1/\pi+I_0/T_1),\qquad 0.51 C_1(g_1 I_1/\pi+2H_*/T_1).
\end{equation}
In the first case the function of $d_1$ is decreasing, and in the second it is unimodal by logarithmic differentiation. The upper bounds to be checked for \eqref{Eq.prof.oneside} are $(0.004751,0.002346)$ and $(0.005263,0.002581)$ for the two rows in \eqref{Eq.prof.polar}. In \nolinkurl{CentreKernel.py} we divide $[0,\pi]$ into $128$ equal intervals. On each interval use the value of $D_1$ at the right endpoint as an upper bound and the value of $H_0(\omega)/\omega$ there as a lower bound. The angular integral then reduces to an inverse hyperbolic sine or a logarithm. For $10^{-8}<t<1$ divide into intervals of ratio $1.015$, using the lower endpoint for the $t$ in the denominator only and integrating the numerator exactly. Below $10^{-8}$ use $\int_0^\pi(t^2+H_0^2)^{-1/2}\dd\omega\le(\pi/2)\log(5/t)$, and above $1$ use $1/t$ for the inverse square root.

When $1.25\delta\le s\le0.014$ the two kernels are bounded by
\[\frac{\exp(25\cdot0.032-24.5d_1)}{1-\exp(0.032-\log1.25)} \big(1/25,0.51d_1\big),\qquad d_1\ge\log1.25.\]
Their one-sided integrals are at most $0.000089,0.000297$. For $0.014\le s\le4$ use, respectively,
\[\frac{0.55^{24}}{0.45}\sqrt{\frac{s}{\delta}}\left(\frac{\sigma}{\delta}\right)^{24.5}\big(0.55/25,0.28\big).\]
For $s\ge4$ replace the base $0.55$ of the power $24$ by $0.00080/s^2$. For instance let $a_0=0.28\cdot0.55^{24}/0.45$ and $a_1=(0.28/0.45)(0.00080/16)^{24}$. For the two directions the integral bounds are
\[\frac{a_0}{24.5}\sqrt{4/\delta}+a_1\sqrt{4/\delta},\qquad
2a_0(\sqrt{4/\delta}-\sqrt{0.014/\delta})+a_1\sqrt{4/\delta}.\]
Both are less than $0.00003$. Thus for the core to core operator we may take twice the first pair of bounds in \eqref{Eq.prof.oneside}. For the operator between the two different intervals we may take $(0.0054,0.003)$. Schur's test proves \eqref{Eq.prof.kr}, with a factor two in the off-diagonal part of the bilinear form. We also obtain
\begin{equation}\label{Eq.prof.logoutside}
	\left\|\int_0^\delta L(s,\sigma)p(\sigma)\dd\sigma+ \sum_{n=1}^{24}\frac{g_n(s)y_n(\delta)}{n\sqrt\delta}\right\|_{2,(\delta,\infty)} \le0.0054 I_p .
\end{equation}

We next give a finite test for \eqref{Eq.prof.LMI}. We give details of this test because the interval for $x$ is unbounded and the coefficients oscillate more and more rapidly as $x\to-\infty$.

Regard the entries of the arrays in \nolinkurl{field64/guide24.npz} as exact binary rationals, using the real and imaginary parts separately. Let $\bm R_0,\bm C$ be the arrays \texttt{R}, \texttt{C}. Let $\bm L$ act by the negative imaginary parts of the complex coordinates, with the coefficients of the array \texttt{L}. Write $F_{jk}$ for the symmetric part in the last two indices of the array \texttt{f}. Set
\begin{align}
	u_0&=\e^{x/4},\qquad
	\Psi=\Re\sum_{j=0}^8\sum_{k=0}^6 u_0^j\e^{\ii k\theta}F_{jk},\qquad \bm R=\bm R_0+\rho\Psi,\notag\\
	\bm D&=\rho(\Psi+u_0\partial_{u_0}\Psi/4)+
	\beta_0(\partial_\theta\Psi+\bm J\Psi-\Psi\bm J).\label{Eq.prof.slowM}
\end{align}
The constant matrix $\bm R_0$ commutes with $\bm J$. This can be checked by comparing entries, since there are no nonzero blocks between different frequencies and every two by two block within a frequency is complex linear. Thus $\bm D$ is the sum of $\dot{\bm R}$ and the contribution of $-\beta_0\bm J/\rho$ to the derivative on the right of \eqref{Eq.prof.LMI}. No factor $1/\rho$ remains.

Let $Q$ denote the matrix of the quadratic form on the left hand side of \eqref{Eq.prof.LMI} in the variables $\bm X,\bm f$. Denote
\begin{align}
	T&=Q_{XX}-\bm R\bm H-\bm H^\top\bm R-\bm D,\qquad
	N_0=Q_{Xf}-\bm R\bm B,\qquad G_0=Q_{ff},\notag\\
	\mathscr D&=\bm C(T-N_0G_0^{-1}N_0^\top)\bm C^\top-\id .\label{Eq.prof.schur}
\end{align}
It suffices to prove $G_0>0$ and $\|\mathscr D\|_{\mathrm F}<1$, where $\|\cdot\|_{\mathrm F}$ is the Frobenius norm. Indeed the second inequality gives positivity of the conjugated Schur complement and hence invertibility of $\bm C$.

For clarity, the coefficient estimates used in the test are specified below. The finite approximation to the inner arm has the form
\begin{equation}\label{Eq.prof.finiteinner}
	X_{\rm a}=c_X+a_Xs\e^{\ii\theta} E_0,\qquad E_0=\sum b_{\alpha m}s^{\alpha-1}\e^{\ii(m-1)\theta},\qquad b_{11}=1,
\end{equation}
with $\alpha-1\ge\sqrt3-1$ for the other terms. The phase $\varphi$ is a finite sum of positive powers of $s$. For $Y_{\alpha m}=b_{\alpha m}s^{\alpha-1}\e^{\ii(m-1)\theta}$ and $L_{\alpha m}=\alpha\rho+\ii m\beta_0$, form
\[V_0=\sum L_{\alpha m}Y_{\alpha m},\qquad \widehat V_1=\sum\{(L_{\alpha m}-\rho)L_{\alpha m}+\ii m\rho(1+\rho\ddot\varphi)\}Y_{\alpha m}.\]
Direct differentiation gives $sX_{\rm a}'=a_X B_X\e^{\ii\theta}V_0$, $\beta_0=-1+\rho\dot\varphi$. The other coefficients for the finite approximation are
\begin{align}
	M_0&=|V_0|^2,\qquad K_v=\widehat V_1/V_0,\qquad D_*^W=E_0\big(1+(X_{\rm a}-c_X)/(2c_X)\big),\notag\\
	\psi&=\frac{D_*^W c_X}{V_0 X_{\rm a}}\left(-\ii+(10-6\ii)W\right),\qquad
	\ell_W=\frac{V_0 X_{\rm a}}{D_*^W c_X},\label{Eq.prof.shortcoeff}
\end{align}
where $W=X_{\rm a}^2-c_X^2$. We now regard $\theta$ as independent of $s$. Introduce a second periodic variable by $x=13(\cos\phi-1)$. The interval $-26\le x\le0$ is covered as $\phi$ varies from $0$ to $\pi$.

The following estimates give the finite test. They concern the finite sum \eqref{Eq.prof.finiteinner}, the matrices, and the error of replacing $X$ by this sum.
\begin{enumerate}
	\item[(i)] For real variables take $G_0>0$, $\|G_0^{-1}\|<4$, both for $X$ and for the approximate coefficients. For the finite sum, take the bound $\|\mathscr D\|_{\mathrm F}<10^{12}$ on each of the two strips $|\Im\theta|\le0.5$, $\phi$ real, and $|\Im\phi|\le0.23$, $\theta$ real. Holomorphic extension is meant in the respective variable. In particular conjugates are extended by reflection.
	\item[(ii)] At the points $\theta=2\pi j/176$, $\phi=2\pi l/400$ use arrays $D_{jl}$ within $3\times10^{-5}$ in Frobenius norm of the value of $\mathscr D$ for the finite sum. For $\Delta_k^2$ the periodic second difference in the $k$-th index without division by the square of the mesh size, use
	\begin{equation}\label{Eq.prof.samples}
		\max_{j,l}\big(\|D_{jl}\|_{\mathrm F},\|\Delta_1^2D_{jl}\|_{\mathrm F}, \|\Delta_2^2D_{jl}\|_{\mathrm F},\|\Delta_1^2\Delta_2^2D_{jl}\|_{\mathrm F}\big) \le(0.745,0.00353,0.00190,0.0000086).
	\end{equation}
	\item[(iii)] For the change from the finite sum to the actual curve, and for comparison of the finite sum when $x\le-26$ with its limiting coefficients at the same $\theta$, take the errors
	\[
		\begin{array}{|c|r|r|r|r|r|r|r|}\hline
& D_*^W& k&M_0&K_v&\psi&\ell_W&W\\ \hline
10^{10}\text{ times the bound}&0.50&0.51&1.2&2.0&1.3&1.3&0.01\\ \hline
\end{array}
	\]
	The limiting values are $1,0,1,-\ii,1,-\ii,0$. For $x\le-26$ use $|\rho|<1.3\times10^{-14}$, $|\beta_0+1|<10^{-14}$. For the resulting change in $\mathscr D$ at fixed $\Psi$, use the bound $0.042$. For the additional change from $u_0$ to zero in \eqref{Eq.prof.slowM} use $0.001$.
\end{enumerate}

Here is the deduction of \eqref{Eq.prof.LMI} from these estimates. For an even number $m$ of points in one variable take the trigonometric interpolant with the highest frequency divided equally between the two signs. At a relative distance $\lambda_1$ between two neighboring points, its difference from linear interpolation is given on the second differences by the multiplier
\[\frac{\e^{\ii\lambda_1\xi}-(1-\lambda_1)-\lambda_1\e^{\ii\xi}}{2\cos\xi-2},\qquad |\xi|\le\pi .\]
The numerator has modulus at most $\lambda_1(1-\lambda_1)\xi^2/2$ by linear interpolation, and $2\sin(|\xi|/2)\ge2|\xi|/\pi$. The multiplier is bounded by $\pi^2/32$. By Parseval's identity the norm from the maximum of the second differences to the value at this point is at most $c_m=\pi^2\sqrt m/32$. The interpolation itself has norm at most $\sqrt m$. Applying the decomposition into the linear interpolant and the difference in both variables, the bound for the interpolant of $D_{jl}$ is the scalar product of the vector on the right of \eqref{Eq.prof.samples} with $(1,c_{176},c_{400},c_{176}c_{400})$. To this we add $3\times10^{-5}\sqrt{176\cdot400}$. For an analytic periodic function bounded by $10^{12}$ in a strip of width $b$ on either side, the interpolation error on the real axis is at most
\[E(b,m)=4\times10^{12}\e^{-bm/2}/(1-\e^{-b}).\]
This follows by summing the Cauchy bounds on the Fourier coefficients with $|k|\ge m/2$ and their aliases. The two variable error is bounded by $E(0.5,176)+\sqrt{176}E(0.23,400)$. The sum of all these bounds is less than $0.79$. For $x<-26$ compare first with the limiting coefficients and then with the coefficients at $x=-26$ with the same independent angle. Including the error of the reference curve gives
\[\|\mathscr D\|_{\mathrm F}<0.79+2\cdot0.043+0.042<0.92.\]
This proves \eqref{Eq.prof.LMI} under (i)-(iii).

We record how to estimate the three errors just used. This is useful for distinguishing a matrix evaluated on the grid from a matrix inequality on the whole interval. We give the estimates first and specify the interval calculations and error bounds below.

The following table suffices for the coefficients of the finite sum. The second row applies to either strip.
\[
	\begin{array}{|c|r|r|r|r|r|r|r|r|}\hline
&|\rho|& |E_0-1|&|V_0+\ii|&|\widehat V_1+1|&|D_*^W-1|&|M_0-1|&|K_v+\ii|&|\psi-1|\\ \hline
\R&0.00242&0.00771&0.0124&0.0213&0.01121&0.025&0.0342&0.0406\\ \hline
\C&0.00350&0.02090&0.0294&0.0496&0.02681&0.0595&0.0813&0.0867\\ \hline
\end{array}
\]
In the two rows the upper bounds for $|k|$, $|\ell_W|$ and $\max_{n\le24}|(D_*^W)^{\pm n}|$ are $(0.01127,1.031,1.312)$ and $(0.02718,1.070,1.921)$, respectively. For $E_0$ sum $|b_{\alpha m}||s|^{\alpha-1}\e^{|m-1||\Im\theta|}$. For $V_0$ and $\widehat V_1$ multiply each summand by $u_{\alpha m}$ and $u_{\alpha m}(u_{\alpha m}+|\rho|)+|m||\rho|(1+|\rho||\ddot\varphi|)$, respectively, where
\[u_{\alpha m}=\alpha|\rho|+|m|(1+|\rho||\dot\varphi|).\]
In estimating these sums one can take $|s|\le1.45\delta$ on the $\phi$ strip and $|s|\le\delta$ on the $\theta$ strip. The leading term is treated separately. Use \eqref{Eq.prof.shortcoeff} for the remaining entries.

In $G_0$ the block of the last four coordinates of $\bm f$ is $\mathrm{diag}(80,84,1/2,1/2)$. Let $m_1,k_1,p_1$ denote the last three bounds in the table. Write
\begin{align*}
	j&=m_1+|\rho||k|,\qquad f_1=2m_1+(1+m_1)(2k_1+|\rho|),\\
	z_0&=|\rho|\max_{n\le24}|(D_*^W)^{\pm n}|
	\sum_{n=1}^{24}(|L_{n1}|+|L_{n2}|),
\end{align*}
where $L_{nj}$ are the entries of the array \texttt{L}. In the order $P_1,V_1,Z_1$ of the remaining inputs, the first two by two block is diagonal. To avoid confusion, here $V_1=\sqrt s\,V$. Lower bounds for the real parts of the first two diagonal elements and the last one, respectively, are
\begin{align*}
	d_*&=1-m_1-(1+m_1)p_1-0.035,\\
	z_*&=4-0.0041-f_1-|\rho||\ell_W|-j(6+4j)-(3+4j)^2/84.
\end{align*}
Bounds for the off-diagonal elements of the last column are
\begin{align*}
	p_*&=1+(f_1+(2+f_1)p_1+|\rho||k|)/2+z_0+(3+4j)/168+|\rho|^2,\\
	v_*&=(f_1+(2+f_1)p_1)/2+z_0+|\rho|/320+|\rho|^2 .
\end{align*}
For example, to compute these entries set $\bm X=0$ in \eqref{Eq.prof.density}. Then $J_1=(M_0+\rho\Im k)Z_1+e_Y$, $U_2=e_U$. The term $M_0P_1Z_1$ from $\ol P_*$ cancels the corresponding term from $-P_1J_1$. The terms with $e_Y$ give a subtraction of $\{(8(M_0+\rho\Im k)-2)Z_1-P_1\}^2/336$, and those with $e_U$ give a subtraction of $(V_1+\rho Z_1)^2/320$. The terms with $e_R$ give $-\rho^2|\psi P_*+Z_1|^2/2$, interpreted by reflection on the complex strips. The term $2\rho Z_1\bm L\bm B\bm f$ costs at most $z_0$ in each off-diagonal bound. These expressions give the stated bounds by the triangle inequality.

The numerical comparisons for this step are $d_*>0.898$, $z_*>3.60$, $(p_*^2+v_*^2)^{1/2}<1.18$ in the real case and $d_*>0.81$, $z_*-(p_*^2+v_*^2)/d_*>0.93$ on the strips. The triangular change eliminating the last four coordinates differs from the identity by less than $0.05$ in norm. In the real case the smallest eigenvalue of the remaining block is bounded below by that of the two by two matrix with diagonal $0.898,3.60$ and off-diagonal $1.18$, which is greater than $0.45$. On the strips the next triangular change has norm bounded by $1+(p_*^2+v_*^2)^{1/2}/d_*$. Thus the bounds $4$ and $20$ suffice for the inverse of $G_0$ on the real domain and the strips, respectively. The strict bounds also allow perturbations from the finite sum to the actual arm as in (iii).

For the strip estimate in (i), the data bounds needed are
\begin{align*}
	\|\bm R_0\|_{\mathrm F}&<61,\qquad \|\bm L\|<3.21,\qquad \|\bm L\bm J\|<22.2,\qquad
	\|\bm C\|_{\mathrm F}<16,\qquad \|\bm C\|<12,\\
	\sum_{j,k}\|F_{jk}\|_{\mathrm F}&<2290,\qquad
	\sum_{j,k}\|\bm C F_{jk}\|_{\mathrm F}<176,\qquad
	\sum_{j,k}|u_0|^j\e^{k|\Im\theta|}\|F_{jk}\|_{\mathrm F}<7000 .
\end{align*}
The last sum bounds $\|\Psi\|_{\mathrm F}$, with an extra factor $6$ for $\partial_\theta\Psi$ and $2$ for $u_0\partial_{u_0}\Psi/4$. With $|\beta_0|\le1.001$ we get $\|\bm R\|_{\mathrm F}<86$ and $\|\bm D\|_{\mathrm F}<4\times10^5$. Using the coefficient bounds $\|\bm H\|<35$, $\|\bm B\|_{\mathrm F}<25$ and $\|Q\|_{\mathrm F}<1000$ from \eqref{Eq.prof.state} and \eqref{Eq.prof.LMI}, substitution into \eqref{Eq.prof.schur} gives the bound $10^{12}$.

We now verify the matrix estimates. We use the $146$ dimensional matrix in \nolinkurl{field64/guide24.npz} in the file \nolinkurl{response.zip}. There is a matrix for a different problem in the directory \nolinkurl{weak64}. All formulas in this subsection, including the boundary term at $\delta$, use the former matrix. The two calculations below are given in \nolinkurl{CentreGrid.py} and \nolinkurl{CentreBounds.py}.

For the scalar estimates of (i), use the following upper bounds, with $r$ an upper bound for $|s|$, $w$ an upper bound for $|\Im\theta|$ and $h=r/B_X$,
\begin{align*}
	t_j&=\sum_\lambda |d_\lambda|\lambda^j r^\lambda,\qquad
	f_{\alpha m}=|b_{\alpha m}|r^{\alpha-1}\e^{|m-1|w},\qquad
	d_{\alpha m}=\alpha h+|m|(1+ht_1),\\
	e&=\sum' f_{\alpha m},\qquad v^\circ=h(1+t_1)+\sum' d_{\alpha m}f_{\alpha m},\\
	p^\circ&=h(2+ht_2+t_1(2+h(1+t_1)))+\sum' f_{\alpha m}\{d_{\alpha m}(d_{\alpha m}+h)+|m|h(1+ht_2)\}.
\end{align*}
Here the prime omits $(1,1)$. By \eqref{Eq.refleading}, $e,v^\circ,p^\circ$ bound $|E_0-1|,|V_0+\ii|,|\widehat V_1+1|$, respectively. In fact the contribution of the omitted term to $\widehat V_1+1$ is
$1-\beta_0^2+\ii\rho(\beta_0+1+\rho\ddot\varphi)$. Put
\[z^\circ=a_Xr\e^w(1+e),\qquad W^\circ=z^\circ(2|c_X|+z^\circ),\qquad d^\circ=e+z^\circ(1+e)/(2|c_X|).\]
For $|D_*^W-1|,|M_0-1|,|K_v+\ii|,|\psi-1|,|\ell_W+\ii|$ we use respectively
\[d^\circ,\quad 2v^\circ+(v^\circ)^2,\quad\frac{p^\circ+v^\circ}{1-v^\circ},\quad
\frac{(1+d^\circ)(1+\sqrt{136}W^\circ)}{(1-v^\circ)(1-z^\circ/|c_X|)}-1,\quad
\frac{(1+v^\circ)(1+z^\circ/|c_X|)}{1-d^\circ}-1.\]
We use $-\log(1-d^\circ)$ for $|k|$ and $(1-d^\circ)^{-24}$ for the powers. Substitution with $(r/\delta,w)=(1,0),(1,1/2),(1.45,0)$ gives the two rows of the table and the comparisons for $G_0$ above. Here $\exp(13(\cosh(0.23)-1))<1.45$. In the comparison on the complex strips the norm of the inverse after the second elimination is estimated by
\[(1+0.05)^2\max\{2,(1+\sqrt{p_*^2+v_*^2}/d_*)^2\max\{d_*^{-1},(z_*-(p_*^2+v_*^2)/d_*)^{-1}\}\},\]
with the notation for the entries of the small matrix used above. We use the values before rounding the bounds for each strip.

In checking (i) we use the Frobenius norm and write $\|\cdot\|_{\rm op}$ for the operator norm. On the two strips $|W|<0.002$. In the row for $Y_2$, the part acting on the state has norm at most $1.921(2\sum_{n=1}^{24}n^{-2})^{1/2}$. The diagonal part of $\bm H$ has operator norm at most $24.5$ and the map from the $\zeta_n$ to the $\xi_n$ has norm 1. Adding the remaining entries of the second row gives $\|\bm H\|_{\rm op}<35$. For $\bm B$ the $24$ blocks of the powers contribute at most $4\cdot24\cdot1.921^2$ to the squared norm. Adding the first two rows gives $\|\bm B\|_{\mathrm F}<25$. To estimate $Q$ use the following pairs of linear forms. In writing a complex linear form below, its arguments are the $153$ real coordinates. Put
\begin{align*}
	D_1&=\psi P_*+Z_1,\qquad D_2=2\alpha\sum_{n=1}^{24}(D_*^W)^{-n}\xi_n,\qquad
	L_1=\bm L\bm X,\\
	L_2&=\rho\bm L(\bm H\bm X+\bm B\bm f+\bm X/2)-\beta_0\bm L\bm J\bm X .
\end{align*}
In the following array multiply the two entries in each row and sum,
\begin{equation}\label{Eq.centrepairs}
	\begin{array}{|c|c|}\hline
-\Re D_1&\Re F_1\\ \hline
\Im D_1&\Im F_1\\ \hline
-A_1/2&A_1\\ \hline
\rho Z_1/2&\rho Z_1\\ \hline
-Z_1&\Im(\ell_W U_1)\\ \hline
V_1+\rho Z_1&U_2\\ \hline
4J_1-P_1-2Z_1&J_1\\ \hline
P_1&\Re D_2\\ \hline
-V_1&\Im D_2\\ \hline
2L_1&V_1\\ \hline
2L_2&Z_1\\ \hline
\end{array}
\end{equation}
Add the diagonal terms in \eqref{Eq.prof.LMI}. On the strips each real and imaginary part means the holomorphic extension of that part. The row norms of the first pair are at most $3,7$, and the same is true of the second pair. For the seventh pair use $31,7$, for the next two use $1,20$, and for the last two use $7,1$ and $50,1$, respectively. The norm of the diagonal terms is less than $120$. These estimates give $\|Q\|_{\mathrm F}<1000$. In particular the strip estimates for the two functions needed below are
\begin{equation}\label{Eq.centrestrip}
	\|\mathscr D\|_{\mathrm F}<10^{12},\qquad \|\bm C N_0\|_{\mathrm F}<40000 .
\end{equation}

We turn to the finite grid of (ii). For each $\phi$ group the summands in \eqref{Eq.refleading} according to $m$ before varying $\theta$. Compute the rows of \eqref{Eq.centrepairs} and the entries of $(\bm H,\bm B)$ by real and complex interval arithmetic with $184$ bits of precision. For example, the coefficients in $U_2+\ii Y_2$ on the first four real coordinates of frequency $n$ are
\[\frac1n\big(\ii(D_*^W)^{-n},-(D_*^W)^{-n},\ii(D_*^W)^n,(D_*^W)^n\big).\]
The coefficients of $P_1,V_1$ in $\bm L\bm B\bm f$ are the negative imaginary and negative real parts, respectively, of
$\sum_n(L_{n1}(D_*^W)^n+L_{n2}(D_*^W)^{-n})$. The coefficients in $\bm L(\bm H\bm X+\bm X/2)$ on the three imaginary coordinates at frequency $n$ are
\[-(1-n)L_{n1}-L_{n3},\qquad -(1+n)L_{n2},\qquad n L_{n3}.\]
The real coefficients of $-\beta_0\bm L\bm J\bm X$ on the three real coordinates are $\beta_0 n L_{nj}$. Each conversion of a scalar to a binary64 number $b$ is checked to have error smaller than $2\times10^{-16}|b|+10^{-28}$.

Let $A_*,B_*$ be the two matrices whose rows are the columns of \eqref{Eq.centrepairs}, in the order given there. Form the symmetric part of $A_*^\top B_*$ and add the diagonal terms. For $\Psi$ use a real dot product of length $126$ with the two entries $\Re F_{jk},-\Im F_{jk}$ at each $(j,k)$. The factors multiplying them are the real and imaginary parts of $u_0^j\e^{\ii k\theta}$, with additional multipliers $j/4,\ii k$ before taking the two parts for the two derivatives. Form $\bm R(\bm H,\bm B)$ before extracting $T,N_0$. For the inverse of $G_0$ one may take any real matrix $V$ satisfying the two tests below. The resulting sample is computed in the order
\[(\bm C T)\bm C^\top-((\bm C N_0)V)(\bm C N_0)^\top-\id.\]
The calculation uses $176\cdot201=35376$ points since all coefficients are even in $\phi$. We reflect the array before taking second differences. In particular at the first and last values of $\phi$ the difference in this variable is twice a first difference.

We give the bounds for this calculation before estimating the error between the computed values and the exact values. The sum of the products of the two row norms in \eqref{Eq.centrepairs} is less than $150$. The norms of the computed $\bm H,\bm B,\bm R,G_0$ are less than $190,25,67,126$, respectively. We obtain
\begin{align*}
	\|T\|_{\mathrm F}&<3000,\qquad \|N_0\|_{\mathrm F}<60,\qquad \|\bm C N_0\|_{\mathrm F}<38,\\
	\|V\|_{\mathrm F}&<3.99,\qquad \|G_0V-\id\|_{\mathrm F}<10^{-12}.
\end{align*}
The four maxima for the computed array on the left of \eqref{Eq.prof.samples}, rounded up, are
\[(0.744793,\ 0.003521,\ 0.001893,\ 0.000008519).\]

For clarity we specify the arithmetic assumptions in the estimates for the matrices. We use binary64 operations with rounding to nearest. For a dot product of length $m$ we use ordinary products and sums, allowing fused multiply-adds and changes in the order of summation. Expanding the at most $2m$ factors of the form $1+\varepsilon$, $|\varepsilon|\le2^{-53}$, gives an error at most $2.3\times10^{-16}m$ times the absolute dot product. We can add $10^{-250}$ to each error to include underflow. Indeed there are fewer than $10^7$ entries in any one of these operations and the norms of all the factors in the products are less than $10^6$. We only use the computed inverse through the test with $G_0 V-\id$. The same bound for the product of two matrices holds in Frobenius norm after replacing the absolute dot product by the product of the two Frobenius norms. For norms of arrays we can enlarge the computed bounds by the factor $1+10^{-8}$ before rounding up. The number of entries in each sum of squares is less than $3\times10^6$. For the differences used in \eqref{Eq.prof.samples}, the additional absolute errors due to subtraction are less than $10^{-12}$.

In the calculation of $\Psi$ the sum of the norms of the real and imaginary parts is less than $\sqrt2\cdot2290$. The bound for an error in the undifferentiated sum is
\[(126\cdot2.3\times10^{-16}+2\times10^{-15})\sqrt2\cdot2290<1.1\times10^{-10}.\]
Here we included symmetrization and the calculation of the scalar weights. Use factors $2,6$ for the derivatives. Multiplication by $\bm J$ takes just one nonzero product per entry. Consequently the errors of $\bm R,\bm D$ are less than $4\times10^{-13},6.7\times10^{-9}$, respectively. For $\bm D$ the principal contribution is at most $1.001(6+48)\cdot1.1\times10^{-10}$. For $Q$ the error of the product is at most
\[151(11\cdot2.3\times10^{-16}+5\times10^{-16}).\]
After symmetrization and addition of the diagonal the error is less than $8\times10^{-13}$. The error in the first $146$ columns of $\bm R(\bm H,\bm B)$ is at most
\[190(4\times10^{-13}+67(146\cdot2.3\times10^{-16}+3\times10^{-16}))<5.2\times10^{-10}.\]
Use $25$ in place of $190$ for the other columns. Adding the errors gives the respective bounds
\[
	\begin{array}{|c|c|c|c|c|c|}\hline
&T&N_0&G_0&G_0^{-1}&\bm C N_0\\ \hline
&10^{-8}&10^{-10}&8\times10^{-13}&3\times10^{-11}&1.4\times10^{-9}.\\ \hline
\end{array}
\]
For the fourth entry multiply the bound for the true inverse by
$10^{-12}+7\cdot2.3\times10^{-16}\cdot126\cdot4+4\cdot8\times10^{-13}+10^{-14}$. For the last entry use $\|\bm C\|_{\rm op}<12$. The same dot product estimates in the final two products give an error less than $3\times10^{-6}$ in the sample. For example the error due to the change in $T$ is at most $12^2\cdot10^{-8}$ and that due to the changes in $\bm C N_0,V$ is at most
\[2\cdot39\cdot4\cdot1.4\times10^{-9}+39^2\cdot3\times10^{-11}.\]
This proves the estimate required in (ii), with room in the allowance of $3\times10^{-5}$.
It remains to verify (iii). We first improve the estimate for the off-diagonal block on the real interval. Retaining the bound for $\bm C N_0$ in \eqref{Eq.centrestrip} in the perturbation of the inverse would give a large error.

\begin{lemma}\label{Lem.centeroffdiag}
	For \eqref{Eq.prof.finiteinner} and $-26\le x\le0$, uniformly in the independent angle, we have
	\[\|\bm C N_0\|_{\mathrm F}<121.\]
\end{lemma}

\begin{proof}
	Consider a periodic matrix function $f$, holomorphic and bounded by $40000$ on $|\Im z|\le b$. Let $M$ be the maximum of the norms of its values at $m$ equally spaced points. Truncate its Fourier series at $|k|\le n$. The uniform error on the real axis is at most $d=80000\e^{-b(n+1)}/(1-\e^{-b})$. Write $p$ for the truncated polynomial. We claim that
	\begin{equation}\label{Eq.centrefourier}
		\|f\|_\infty\le\frac{M+d}{1-\e^2\pi^2n^2/(4m^2)}+d
	\end{equation}
	when the denominator is positive. Indeed, the maximum principle applied to $\e^{\pm\ii nz}p(z)$ in the upper and lower half-planes gives $\|p(z)\|_{\mathrm F}\le\e^{n|\Im z|}\|p\|_\infty$. By the Cauchy integral formula on a circle of radius $2/n$,
	$\|p''\|_\infty\le\e^2 n^2\|p\|_\infty/2$. The error of linear interpolation on an interval of length $2\pi/m$ is at most $(2\pi/m)^2\|p''\|_\infty/8$. This proves \eqref{Eq.centrefourier}.

	Use \eqref{Eq.centrestrip} and the grid bound $M=38$ which includes the error of evaluation. First keep $\phi$ on its grid, then fix any real $\theta$. The choices $(b,m,n)=(0.5,176,28),(0.23,400,60)$ give successively $70.853$ and $120.982$ as upper bounds. This proves the lemma.
\end{proof}

We verify the errors of the scalar coefficients in (iii). In the estimate of the finite sum at $x\le-26$ take $r=\delta\e^{-26},w=0$. For the change due to the seventh harmonic use \eqref{Eq.refseventh}. More explicitly let $(a_0,a_1,a_2)=(5\times10^{-13},4\times10^{-12},3\times10^{-11})$ be the three coefficients there. For the changes of $X_{\rm a},W,D_*^W$ use respectively
\begin{align*}
	d_z&=a_X\delta a_0,\qquad d_W^*=d_z(2|c_X|+2\cdot0.00166),\\
	d_D&=a_0(1+0.00166/(2|c_X|))+(1+0.00771)d_z/(2|c_X|).
\end{align*}
The changes of $k,M_0,K_v$ are bounded by
\[\frac{d_D}{1-0.01121-d_D},\qquad a_1(2+2\cdot0.0124+a_1),\qquad
\frac{a_2+a_1(1+0.0213)/(1-0.0124)}{1-0.0124-a_1}.\]
For $\psi,\ell_W$ bound the relative changes of the factors in \eqref{Eq.prof.shortcoeff}. Both before and after the change we use
\[|D_*^W|>0.988,\qquad |V_0|>0.987,\qquad |X_{\rm a}|>0.23,\qquad |-\ii+(10-6\ii)W|>0.98.\] The seven bounds, in the order of (iii), are less than
\[
	10^{-10}\begin{pmatrix}
		0.413&0.413&1.047&1.379&0.937&0.937&0.00004\\
		0.0051&0.0051&0.082&0.346&0.048&0.048&0.000004
	\end{pmatrix}.
\]
The two rows refer to the limit at $-\infty$ and the change due to the seventh harmonic, respectively.

For the following comparison use each of these changes separately and the larger bounds in (iii). In a comparison at the same $u_0,\theta$ denote the difference by $\Delta$. By factoring differences of powers we have
\begin{align*}
	|\Delta (D_*^W)^{\pm n}|&\le1.34\cdot5\times10^{-11}n,\qquad 1\le n\le24,\\
	\|\Delta\bm H\|_{\mathrm F}&<5\times10^{-10},\qquad \|\Delta\bm B\|_{\mathrm F}<10^{-8}.
\end{align*}
Indeed $(1-0.01122)^{-25}<1.34$. The part in $U_2$ or $Y_2$ acting on $\bm X$ changes by at most $1.34\cdot5\sqrt{48}\times10^{-11}$. The remaining change in the second row of $\bm H$ comes from $\Re k$. For $\bm B$ square and add the bound $1.34\cdot5\times10^{-11}n$ four times at each $n$ and include the change in the second row. Its norm is bounded by $3|\Delta M_0|+|\Delta\beta_0|+2|\Delta k|+|k||\Delta\rho|$.

We give the estimates for $Q$ in some detail. In the table $a,b$ denote the two rows of coefficients in a pair of \eqref{Eq.centrepairs}. We use the following upper bounds,
\[
	\begin{array}{|c|r|r|r|r|}\hline
\text{row}&\|a\|&\|b\|&10^9\|\Delta a\|&10^9\|\Delta b\|\\ \hline
1,2&1.5&3&0.14&0.8\\ \hline
3&1&1&0&0\\ \hline
4&1&1&0.00002&0.00002\\ \hline
5&1&1.04&0&0.14\\ \hline
6&1.01&2.60&0.00002&0.48\\ \hline
7&14.3&3&2&0.50\\ \hline
8,9&1&6.51&0&4.9\\ \hline
10&7&1&0&0\\ \hline
11&50&1&0.17&0\\ \hline
\end{array}
\]
For the first two pairs the coefficient of $Z_1$ in $F_1$ is $\ii M_0(2\ol K_v-\rho)$. Its change is less than $6.7\times10^{-10}$. In the seventh pair the nonzero coefficients of $J_1$ besides those in $Y_2$ are $1,-\Re k,M_0+\rho\Im k$. The change in the last one is at most $1.22\times10^{-10}$. Thus the bound for $\|\Delta J_1\|$ follows by squaring and adding. For rows 8 and 9 use $\sum_{n=1}^{24}n^2=4900$ and $|W|<0.0008$. In the last row use
\[\|\Delta L_2\|\le3.21\{0.00242(10^{-8}+5\times10^{-10})+1.3\times10^{-14}(35+25+1/2)\}+22.2\times10^{-14}.\]
For the restriction to $\bm f$ alone, rows 8 and 9 disappear and the four entries in row 7 can be replaced by $4.64,1.44,0.488,0.122$, respectively. In row 6 the second factor is then fixed. Summing $\|a\|\|\Delta b\|+\|b\|\|\Delta a\|$ gives
\[\|\Delta Q\|_{\mathrm F}<3\times10^{-8},\qquad \|\Delta G_0\|_{\mathrm F}<6\times10^{-9}.\]
Since the real inverse bound for the finite sum is less than $2.46$, the bound $4$ and positivity persist under this change.

For fixed $u_0,\theta$ the changes of $\bm R,\bm D$ are at most $1.3\times10^{-14}\cdot2290$ and $(3\cdot1.3+54)\cdot10^{-14}\cdot2290$, respectively. Thus
\begin{align*}
	\|\Delta T\|_{\mathrm F}&\le3\times10^{-8}+2(35\cdot3\times10^{-11}+67\cdot5\times10^{-10})+1.4\times10^{-9}<1.1\times10^{-7},\\
	\|\bm C\Delta N_0\|_{\mathrm F}&\le12(3\times10^{-8}+25\cdot3\times10^{-11}+67\cdot10^{-8})<9\times10^{-6}.
\end{align*}
When $\rho=0$ the matrix $N_0$ is independent of $u_0$. In particular the bound of Lemma~\ref{Lem.centeroffdiag} at $x=-26$, enlarged by $9\times10^{-6}$, also bounds $\|\bm C N_0\|_{\mathrm F}$ at the limiting coefficients. Thus we can use $141$ throughout these comparisons. By the resolvent identity the change of $\mathscr D$ is at most
\[144\cdot1.1\times10^{-7}+2\cdot141\cdot4\cdot9\times10^{-6}+141^2\cdot16\cdot6\times10^{-9}<0.013.\]

Finally at the limiting coefficients the only dependence on $u_0$ in $\mathscr D$ is through the conjugation by $\bm C$ of $\partial_\theta\Psi+\bm J\Psi-\Psi\bm J$. For $j=1,2,3$ the sums over $k$ of the norms of
\[\bm C(\ii k F_{jk}+\bm J F_{jk}-F_{jk}\bm J)\bm C^\top\]
are less than $0.0032,0.162,11.25$. Rounding up the results of the calculation gives $0.00232$, $0.11532$ and $7.194$, respectively. For the error one can use $10^{-5}$ for each sum by applying the dot product bound twice to the real and imaginary parts separately with $\|\bm C\|_{\mathrm F}<16$ and $\sum_{j,k}\|F_{jk}\|_{\mathrm F}<2290$. For the remaining powers use $12^2\cdot54\cdot2290$ for the sum of the norms. With $u_0\le\e^{-6.5}$ this gives
\[0.0032u_0+0.162u_0^2+11.25u_0^3+12^2\cdot54\cdot2290u_0^4<0.00011.\]
This finishes the estimate of (iii). With the improved bounds the right hand side for the norm of $\mathscr D$ in the interpolation argument is at most
\[0.79+2(0.013+0.001)+0.013=0.831.\]
In particular the matrix test \eqref{Eq.prof.LMI} uses a uniform bound strictly less than one for the whole interval. The two integral estimates of \eqref{Eq.prof.kr} are separate from this matrix test.

\subsection{The quadratic form on the middle interval}

\phantomsection\label{Sec.prof.outer}

We use the quadratic form in \eqref{Eq.prof.Elog}. For the middle interval put $Q_0=4$ and write
\[N=\|Dsp\|_{2,I_m},\quad N_z=\|DZ_b\|_{2,I_m},\quad N_f=\|s^{5/2}p\|_{2,L},\quad \Pi^2=N^2+1.1N_f^2.\]
We have
\begin{equation}\label{Eq.prof.Hardyouter}
	\|Du_T\|_{2,(\delta,\infty)}\le2\Pi,\qquad |u_T(s)|\le\min\{s^{-1/2},s^{-2}/2\}\Pi .
\end{equation}
Indeed $\|Dsp\|_{2,(\delta,\infty)}\le\Pi$ and $(sD^2)'\ge D^2$. Integration by parts proves the first inequality. The second follows by integrating $p$ from infinity and using $D\ge1$ or $D\ge s^{3/2}$. On $L$ we may use $N_f$ in the second inequality.

Let $Y$ be a real $H^1(I_m)$ function with $Y(Q_0)=0$ and put $\lambda_1=-sY'$. Completing the square and using \eqref{Eq.prof.Jlog} gives
\begin{align}
	\int_{I_m}(32J_0^2-(P+2Z_b)J_0)\dd s
	&\ge \int_{I_m}\left(\lambda_1 M_0Z_b-Y T_0+(Y-\lambda_1)\Re C-\frac{(\lambda_1+P+2Z_b)^2}{128}\right)\dd s\notag\\
	&\quad+\sqrt\delta\,Y(\delta)\{S_1(\delta)-\Re(k(\delta)U_1(\delta))\}.\label{Eq.prof.Jtest}
\end{align}
In fact subtract $\lambda_1 J_0$ before completing the square, and integrate $-sY'(J_0-M_0Z_b+\Re C)$ by parts. The last term in \eqref{Eq.prof.Jtest} is present because $Y(\delta)$ is free. We also have
\begin{align}
	\|Y-\lambda_1\|_2^2&=\|\lambda_1\|_2^2-\delta Y(\delta)^2,\qquad
	\|Y\|_2\le2\|\lambda_1\|_2,\notag\\
	\|Y/s\|_2&\le\frac2{\pi\delta}\|\lambda_1\|_2,\qquad
	\|b+V\|_2^2=\|V\|_2^2+[s b^2]_\delta^{Q_0},\label{Eq.prof.Ynorm}
\end{align}
where the norms in \eqref{Eq.prof.Ynorm} are on $I_m$. The third inequality is Poincaré's inequality in the variable $1/s$, with one endpoint free. The two identities follow by integration by parts.

For $S_m\in\C^4$ use the real scalar product and write
\[P_c(w)=\sum_\beta \ol{S_{m,\beta}} P_\beta(w),\qquad G_c(w)=\ol{c_X}P_c'(w)+\sum_\beta\ol{S_{m,\beta}}D_\beta(w).\]
We take tests with $\Im P_c'(c_X)=0$. Thus seven real directions are used. The moment term satisfies
\[16\pi|\mathcal M|^2\ge S_m\cdot\mathcal M-|S_m|^2/(64\pi).\]
The following estimate uses the restriction on the tests. Denote by $\widetilde G_c$ the value obtained with $C_{\ii\beta}$ replaced by
\[-0.35289205-0.09216383\ii,\qquad -0.46500826-0.05212963\ii,\qquad -0.49480340-0.01876288\ii\]
in increasing order of the three positive values of $\beta$. Put
\begin{align}
	H_1&=\sqrt\delta\left(\frac{W(\delta)}{2c_X\delta}U_1(\delta)-a_X y_1(\delta)\right),\notag\\
	S_m\cdot m_0&=\Re\{2P_c(c_X)\ol H_1+\widetilde G_c(c_X)H_1\}.\label{Eq.prof.m0}
\end{align}

\begin{lemma}\label{Lem.prof.moment}
	Suppose for $|S_m|\le1$ and $|w-c_X|\le0.237\delta$ that
	\begin{align*}
		|P_c(c_X)|&\le8.29,\quad |P_c'(c_X)|\le23.1,\quad
		|P_c'(w)|\le23.4,\quad |P_c''(w)|\le199,\\
		|G_c(c_X)-\widetilde G_c(c_X)|&\le0.000064,\qquad |G_c'(w)-G_c(c_X)/c_X|\le107 .
	\end{align*}
	Then for all $S_m$ with $\Im P_c'(c_X)=0$,
	\begin{align}
		\left|S_m\cdot\left(\int_0^\delta m\dd s-m_0\right)\right|
		&\le0.002 A_1(\delta)^2+0.00005 Z_1(\delta)^2+0.0015 I_p^2\notag\\
		&\quad+0.013 I_a^2+0.00142 I_z^2+0.033|S_m|^2.\label{Eq.prof.m0err}
	\end{align}
\end{lemma}

\begin{proof}
	First take $|S_m|=1$ and omit the last term in \eqref{Eq.prof.moment}. From $W=2c_Xz+z^2$ and \eqref{Eq.prof.24},
	\[\int_0^\delta vu_T\dd s-H_1=-\frac1{2c_X}\left(z(\delta)^2 u_T(\delta)-\int_0^\delta z^2p\dd s\right).\]
	For $\int_0^\delta G_c(X)vu_T\dd s$ take the primitive of $G_c(w)-wG_c(c_X)/c_X$ vanishing at $c_X$. It is bounded by $107|w-c_X|^2/2$. In the remaining three terms
	\[2(P_c(X)-P_c(c_X))\ol v\ol{u_T}+\ol zP_c'(X)vu_T-2\ii s|v|^2 b P_c'(X)\]
	replace $P_c$ by its first Taylor polynomial. The real part of the last term vanishes, and the real part of the integral of the first two becomes
	\[3P_c'(c_X)\left(\tfrac12|z(\delta)|^2a(\delta) -\tfrac12\int_0^\delta |z|^2 a'\dd s-\int_0^\delta\Im(\ol z v)b\dd s\right).\]
	The total error in this replacement is at most
	\[398\int_0^\delta(m_*^2 v_* s|u_T|+m_* v_*^2 s|Z_b|/B_X)\dd s,\qquad m_*=0.237,\qquad v_*=0.70 .\]
	For the term containing $R P_c'(X)vu_T$, integrate by parts using the primitive $P_c(X)-P_c(c_X)$. Notice that $|R|\le0.0142s/\sqrt2$ by (A) and $R(0+)=0$. Use $\int_0^\delta s^2|p|\dd s\le\delta^{3/2}I_p/\sqrt3$ and $|y_1(\delta)|\le1.02 I_p$. For example, with
	\[C_1=m_*^2\delta^{3/2}(8.29/|c_X|+3\cdot23.1/2+107/2),\]
	the respective coefficients of $|U_1(\delta)|,I_p$ are bounded by $C_1,C_1/\sqrt3$ plus $m_*\sqrt\delta(23.4\cdot0.00012+0.000064\cdot1.03)$. The coefficient of $I_a$ is bounded by $\delta^{3/2}(398m_*^2v_*/\sqrt3+23.4m_*\cdot0.0142)$, and the coefficient of $I_z$ is bounded by
	\[(3\cdot23.1m_*v_*+398m_*v_*^2)\delta^{3/2}/(\sqrt3 B_X)+0.0056\delta/B_X.\]
	Thus the error so far is at most $0.0044|U_1(\delta)|+0.0025 I_p+0.0056 I_a+0.0071 I_z$. This bound also allows an absolute error $10^{-10}$ in $W(\delta)$ in \eqref{Eq.prof.m0} if $|\widetilde G_c(c_X)|\le11$. The last term in \eqref{Eq.prof.moment} is bounded by $8.34\sqrt\delta\cdot0.0142(I_a+0.1\cdot0.00242 I_z)$. Restore the factor $|S_m|$ and use Young's inequality separately on the terms. This gives \eqref{Eq.prof.m0err}.
\end{proof}

We give the calculation of the constants in Lemma~\ref{Lem.prof.moment}. There is some cancellation between the two poles of $P_\beta$ already in estimating $P_c''$. We use the same polynomials as in Lemma~\ref{Lem.twogrids} and only its estimate of the position.

\begin{lemma}\label{Lem.middlepole}
	For the curve \eqref{Eq.refreplace} the errors in the three constants used in $\widetilde G_c$ are bounded by
	\[
		10^{-7}(7.38,5.56,3.95).
	\]
	In particular the bounds on the rational functions in Lemma~\ref{Lem.prof.moment} hold.
\end{lemma}

\begin{proof}
	Let $\xi=\ii\beta$ for one of the three positive values of $\beta$. We have to integrate $(\xi-X)^{-1}+(\xi+X)^{-1}$ on the half-line and divide the integral by $2\pi\ii$. First, by \eqref{Eq.refbasic}, \eqref{Eq.refseventh} and the estimate for $\dot\varphi$ following \eqref{Eq.refstrips},
	\[\left|\int_0^\delta z\dd s\right|\le\frac{a_X\delta^3}{B_X}\left(2+\frac{0.069}3\right)+0.00772\frac{a_X\delta^2}2<1.02\times10^{-7}.\]
	Indeed in the leading term integrate $\e^{\ii B_X/s}$ by parts. In calculating $C_\xi$ on this interval, replace $X$ by $c_X$. Before division the error is at most
	\[\left|\frac1{(\xi-c_X)^2}-\frac1{(\xi+c_X)^2}\right|\,\left(\frac{a_X\delta^3}{B_X}\left(2+\frac{0.069}3\right)+0.00772\frac{a_X\delta^2}2\right)+\frac{2\cdot0.237^2\delta^3}{3\cdot0.223^3}.\]
	For the last term use $|c_X\pm\xi|-0.237\delta>0.223$ and the identity for the remainder after the linear term of the reciprocal. On $[4,\infty)$ replace $X$ by $s$. The integral thus obtained is $-\log((4+\xi)/(4-\xi))$. By \eqref{Eq.XPOL} and the bounds on $P(4),K_0$ we have $|X-s|<0.001s^{-3}$. The derivative in $X$ of the sum of the two fractions is bounded by $2.01s^{-3}$ along this segment. The error is less than $4\times10^{-7}$.

	On the $750$ intervals of $I_m$ put $P=\xi\pm Q_i$ and $e=\epsilon_{i0}+1.1\times10^{-12}$ as in \eqref{Eq.gridradius}. For the reciprocal use the Taylor polynomial $V$ of $1/P$ at zero through degree $28$ in the normalized variable. Write $\ell$ for the sum of the moduli of the coefficients. The error in the mean on each interval is at most
	\[\frac{\ell(1-PV)+e\ell(V)}{2|P(0)|-\ell(P)-e}.\]
	All the denominators are greater than $0.13$. Multiply the sum of the even coefficients of $V$ divided by their respective degrees plus one by $2h_i$ and add the errors with the same weights. This gives the three bounds in the lemma. The computations in this proof are given in \nolinkurl{Pole.py}.

	Put $u=(c_X-\xi)^{-1}$, $v=(c_X+\xi)^{-1}$ and $r=0.237\delta$. For $\beta=0$ use $u=1/c_X$, $v=0$. Write
	\[d_j=\sum_{w=u,v}\{(|w|/(1-r|w|))^j-|w|^j\}.\]
	For $P_\beta''$ use $2|u^3+v^3|+2d_3$. The Euclidean norms over the four values of $\beta$ of the bounds for $P_\beta(c_X),P_\beta'(c_X),P_\beta''(w)$ are less than $8.284,23.060,198.57$, respectively. In particular $23.060+198.57r<23.4$.

	For the last two estimates denote by $C_0$ one of the three approximations of $C_\xi$ and by $e$ its error bound, taking both to be zero for $\beta=0$. Put
	\[U=-\ol{c_X}(u^2+v^2)+C_0(u^2-v^2),\qquad V=2\ol{c_X}(u^3+v^3)-2C_0(u^3-v^3).\]
	The norms over $\beta$ of $U$ and $e|u^2-v^2|$ are less than $10.50$ and $2.01\times10^{-5}$. For $G_c'(w)-G_c(c_X)/c_X$ take the norm of
	\[|V-U/c_X|+2(|c_X|+|C_0|)d_3+e\left(2(|u|^3+|v|^3+d_3)+\frac{|u^2-v^2|}{|c_X|}\right).\]
	This gives an upper bound $106.37$ and completes the proof.
\end{proof}

We describe the lower bound on $I_m=[\delta,Q_0]$, including the test functions and the boundary terms. The following construction also specifies which matrix has to be tested. Take a partition into $750$ intervals $I_i=[l_i,r_i]$ with midpoint $s_i$, half length $h_i$ and $x=(s-s_i)/h_i$. The normalized Legendre polynomials on $[-1,1]$ for $\dd x/2$ are denoted by $\phi_j$. Let $\widehat K,\widehat L$ be symmetric kernels, polynomials of degree at most three in each variable on each rectangle. Let $\widehat g_n$ be polynomials of degree at most $54$ on each interval, $\widehat g_0=1$. We use
\begin{align}
	\left|\iint_{I_m^2}(K-\widehat K)p(s)p(\sigma)\dd s\dd\sigma\right|&\le0.013 N^2,\notag\\
	\left\|\int_{I_m}L(\cdot,\sigma)p(\sigma)\dd\sigma-\widehat C\right\|_{2,I_m}&\le0.027 N,
	\qquad \|\widehat C\|_{2,I_m}\le4N,\label{Eq.prof.cellkernel}\\
	\sup_{s\in I_m}\left(\sum_{n=1}^{24}|g_n(s)-\widehat g_n(s)|^2\right)^{1/2}&\le10^{-7},\qquad
	\widehat C(s)=\int_{I_m}\widehat L(s,\sigma)p(\sigma)\dd\sigma .\notag
\end{align}

Let $m^0$ be the density in \eqref{Eq.prof.moment} with $R,R'$ set to zero and let
\[\alpha_1=H(X)sp+svb,\qquad \alpha_2=\ol v(\ol{u_T}-s\ol p)+2\ii s\ol{v'}b .\]
In $\alpha_2$ we allow an approximation to $v'$ whose error will be estimated separately. Define
\begin{align}
	\mathscr A_m={}&-\Im\iint_{I_m^2}\widehat K(s,\sigma)p(s)p(\sigma)\dd s\dd\sigma-\frac{|S_m|^2}{8\pi}\notag\\
	&+\int_{I_m}\{-2\pi\Re(\alpha_1\alpha_2)-b\Im(d_Wu_T)
	+(b+V)\Im\widehat C+(Y-\lambda_1)\Re\widehat C\}\dd s\notag\\
	&+\int_{I_m}\left\{\lambda_1M_0 Z_b-Y(3M_0Z_b+\Re(d_Wu_T))
	-\frac{(\lambda_1+P+2Z_b)^2}{128}+S_m\cdot m^0\right\}\dd s .\label{Eq.prof.Am}
\end{align}
For the moment we regard the values of $S_1,y_n,d_n,j_n$ at $\delta$ as independent. Denote them by $s_*$, $\bm y=(y_n,d_n)_{n=1}^{24}$ and $\bm j=(j_n)_{n=1}^{24}$. Write $\bm w=(A_1(\delta),Z_1(\delta),s_*,\bm y,\bm j)$. This vector has $147$ real coordinates. The first term in \eqref{Eq.prof.corebound} is a quadratic form of $\bm w$, by the rotations in \eqref{Eq.prof.state}. Denote by $Q_\delta(\bm w)$ this form plus $(A_1(\delta)^2-\rho(\delta)^2Z_1(\delta)^2)/2$. This last term is precisely the common endpoint term from $\min\{s,\sigma\}$. A real linear functional of $\bm j$ is introduced with coefficients $\bm t\in\C^{24}$. The terms to be added to \eqref{Eq.prof.Am} are
\begin{align}
	\mathscr A_\delta={}&Q_\delta(\bm w)+\sqrt\delta Y(\delta)\{s_*-\Re(k(\delta)U_1(\delta))\}
	+S_m\cdot m_0+2\Re\sum_{n=1}^{24}\ol{t_n}j_n\notag\\
	&+2\Re\int_{I_m}\frac{p}{\sqrt\delta}\sum_{n=1}^{24}
	\left\{\frac{\widehat g_n}2+(3+5\ii)C_*\delta\widehat g_{n-1}\right\}
	\{(s-\delta)y_n+\delta d_n\}\dd s\notag\\
	&+\int_{I_m}\{(b+V)\Im L_0+(Y-\lambda_1)\Re L_0\}\dd s
	-2\Re\sqrt\delta\int_{I_m}p\sum_{n=1}^{24}\ol{t_n}\widehat g_n\dd s,\label{Eq.prof.attach}\\
	L_0={}&-\sum_{n=1}^{24}\widehat g_n y_n/(n\sqrt\delta).\notag
\end{align}
Indeed $Wg_n=C_*\delta g_{n-1}$. For the true values of $\bm j$ and $g_n$, the terms containing $\bm t$ cancel except for the contribution from $L$.

Write $D_i=(1+r_i^2)^{3/4}s_i/l_i$, $\mathcal P_i=s_i p$, $\mathcal Z_i=B_X b/s_i$. Take $\gamma_i=0.105,0.15,0.24,0.62$ for $l_i$ in $[\delta,0.3)$, $[0.3,0.5)$, $[0.5,1)$, $[1,Q_0)$, respectively. Put
\begin{align}
	\mathscr N={}&\sum_i\int_{I_i}D_i^2\{\gamma_i|\mathcal P_i|^2+
	0.022|\Im\mathcal P_i|^2+0.065\mathcal Z_i^2+0.012(a^2+\mathcal Z_i^2)\}\dd s\notag\\
	&+\int_{I_m}(0.024\lambda_1^2+0.001Y^2+0.004|S_m|^2)\dd s,\notag\\
	\mathscr N_\delta={}&0.005 A_1(\delta)^2+0.0004Z_1(\delta)^2+0.0003s_*^2+
	0.008|\bm y|^2+0.0001|\bm j|^2+0.002|\bm t|^2 .\label{Eq.prof.Nboundary}
\end{align}

\begin{lemma}\label{Lem.prof.saddle}
	Under the finite tests \eqref{Eq.prof.cellminor} and \eqref{Eq.prof.sign} below, for every $u_T\in H^1(I_m)$ and every $s_*,\bm y,\bm j$ there exist a continuous piecewise cubic $Y$ with $Y(Q_0)=0$, a vector $S_m$ with $\Im P_c'(c_X)=0$ and a vector $\bm t$ such that
	\begin{align}
		\mathscr A_m&+\mathscr A_\delta+4Q_0D(Q_0)^2|u_T(Q_0)|^2
		\ge\mathscr N+\mathscr N_\delta-\mathscr T,\label{Eq.prof.margin}\\
		\mathscr T&=10^{-5}\left(N^2+N_z^2+\|Y\|_2^2+\|\lambda_1\|_2^2+\|a\|_2^2+|S_m|^2+|\bm y|^2+|\bm t|^2\right).\notag
	\end{align}
	Here the function norms in $\mathscr T$ are on $I_m$.
\end{lemma}

\begin{proof}
	We explain in detail the elimination of all the higher Legendre modes. Write
	\[\mathcal P_i=\sum_{j=0}^3 p_j\phi_j+f_i,\qquad \lambda_1=\frac{s}{s_i}\sum_{j=0}^2\lambda_j^i\phi_j,\qquad \rho_i=h_i/s_i,\qquad t_i=B_X/s_i .\]
	The remainder $f_i$ is orthogonal to all cubics. By integration of $u_T'$ and $Y'$ the zeroth coefficients are obtained from the endpoint differences divided by $2\rho_i$ and $-2\rho_i$, respectively. The contribution of $f_i$ to $(a,\mathcal Z_i)$ is
	\[\rho_i\left(\int_{-1}^x\Re f_i(y)\dd y,\ t_i\int_{-1}^x\Im f_i(y)\dd y\right).\]
	It vanishes at both endpoints. Moreover neither $\widehat K$ nor $\widehat L$ sees $f_i$.

	Subtract the local integrand of $\mathscr N$ from that of \eqref{Eq.prof.Am}. This is a quadratic form in the sixteen real variables
	\[\bm v_i=(\Re\mathcal P_i,\Im\mathcal P_i,a,\mathcal Z_i,\lambda_1,Y,\Re\widehat C,\Im\widehat C,S_m).\]
	For the first test take a symmetric matrix polynomial $A_i(x)$ of degree at most $20$ bounded above as a quadratic form by this difference for every $-1\le x\le1$. Write $A_{11},A_{12},A_{22}$ for its first two by two blocks in the variables $(\Re\mathcal P_i,\Im\mathcal P_i)$ and $(a,\mathcal Z_i)$. Require
	\begin{align}
		b_i&=\inf\lambda_{\min}(A_{11})-2\sup\|A_{12}U_i\|_{\mathrm F}
		-\sup\|U_i A_{22}U_i\|_{\mathrm F}\ge0.529(1+r_i^2)^{3/2},\notag\\
		U_i&=\rho_i\big(1/\sqrt{7\cdot9}+1/\sqrt{9\cdot11}\big)\mathrm{diag}(1,t_i).\label{Eq.prof.cellminor}
	\end{align}
	One can replace $b_i$ by any verified lower bound satisfying this inequality. By the Legendre identity for $j\ge1$
	\[\int_{-1}^x\phi_j(y)\dd y=\frac{\phi_{j+1}(x)}{\sqrt{(2j+1)(2j+3)}}- \frac{\phi_{j-1}(x)}{\sqrt{(2j-1)(2j+1)}},\]
	the primitive on the modes $j\ge4$ has norm at most $1/\sqrt{7\cdot9}+1/\sqrt{9\cdot11}$. Hence the part quadratic in $f_i$ in the average of $\bm v_i^\top A_i\bm v_i$ is bounded below by $b_i\|f_i\|_2^2$ with the normalized measure $\dd x/2$.

	We give also the sharper bound used in the computation. Let $J$ be the primitive in the preceding identity, restricted to the orthogonal complement of $\phi_0,\ldots,\phi_3$. Put $a_j=(4j^2-1)^{-1/2}$. Apply Schur's test to the matrix of $J^*J$ with each entry replaced by its absolute value. Take the weights $q_j/\sqrt{2j+1}$, where
	\[
	 (q_4,q_5,\ldots)=(1,1,0.61,0.61,0.16,0.16,0.10,0.10,\ldots).
	\]
	The weighted row sum divided by the weight of the row is
	\[
	 a_j^2+a_{j+1}^2+\frac{q_{j+2}}{q_j}a_{j+2}^2
	 +\frac{q_{j-2}}{q_j}a_{j-1}^2 ,
	\]
	where the last term is omitted if $j=4,5$. For $j\ge12$ the sum is $4/((2j-3)(2j+5))$. The largest sum for $4\le j\le11$ is $3027/100100$, attained at $j=4$. Thus $\|J\|^2\le3027/100100$. We may use $\sqrt{3027/100100}$ in place of the sum of the two square roots in the definition of $U_i$. Both estimates hold on the whole orthogonal complement.

	Collect $p_0,a(l_i),\mathcal Z_i(l_i),p_1,p_2,p_3,Y(l_i),\lambda_0^i,\lambda_1^i,\lambda_2^i,S_m$ and the four complex Legendre coefficients of $\widehat C$ into $\bm \xi_i\in\R^{30}$. Write $\bm z=(\bm y,\bm t)\in\R^{144}$. The parts independent of $f_i$ and linear in $f_i$ in the average of $\bm v_i^\top A_i\bm v_i$ and the integrands of \eqref{Eq.prof.attach} have the form
	\[\bm \xi_i^\top P_i\bm \xi_i+2\bm \xi_i^\top L_i\bm z+ 2\langle f_i,C_i\bm \xi_i+G_i\bm z\rangle .\]
	This defines four finite matrices by exact polynomial integration. Indeed the low variables have degree at most four. Multiplication by $A_i$ and taking one primitive in the adjoint raise the degree at most to $25$. The terms with $\widehat g_n$ have degree at most $55$ after multiplying by $s$ or taking the primitive. Thus $C_i,G_i$ need only the real and imaginary parts of modes $4$ through $55$. Completing the square gives the lower bound for the integral on $I_i$
	\begin{equation}\label{Eq.prof.cell}
		2h_i\left(\bm \xi_i^\top P_i\bm \xi_i+2\bm \xi_i^\top L_i\bm z -b_i^{-1}|C_i\bm \xi_i+G_i\bm z|^2\right).
	\end{equation}
	In fact, putting $v=C_i\bm\xi_i+G_i\bm z$, the terms involving $f_i$ are bounded below by
	\[
		b_i\|f_i+b_i^{-1}v\|_2^2-b_i^{-1}|v|^2 .
	\]
	In this formula we identify $v$ with its Legendre polynomial. In particular the correction involving $G_i^\top G_i$ cannot be dropped.

	Sum \eqref{Eq.prof.cell}, substitute the coefficients of $\widehat C$ and add all terms outside the single integrals in $\mathscr A_m+\mathscr A_\delta+4Q_0D(Q_0)^2|u_T(Q_0)|^2-\mathscr N_\delta$. There are $751$ complex endpoint values and three complex coefficients per interval, giving $6002$ real variables. With $s_*,\bm y,\bm j$ there are $6147$. There are $750$ free values of $Y$ at the endpoints, two real coefficients per interval, seven free entries of $S_m$ and $48$ entries of $\bm t$, giving $2305$ test variables. One may eliminate the component of $S_m$ having the largest coefficient in the constraint. The resulting real symmetric matrix is denoted by $\mathsf M$ after a block diagonal rescaling of the two groups of variables. At an endpoint $s$ with shortest incident interval of length $h$, take a positive binary approximation $a_s$ of $\sqrt{h/s}$ as in \nolinkurl{inertia.py}. The factors for $u_T,Y$ are $a_s/(\sqrt sD(s)),a_s/\sqrt s$. For the remaining coefficients of $\mathcal P_i,\lambda_1$ they are $1/(D(s_i)\sqrt{2h_i}),1/\sqrt{2h_i}$, respectively.

	The second finite test is
	\begin{equation}\label{Eq.prof.sign}
		\left\|\mathsf M-10^{-6}\id-
		\begin{pmatrix}F_1&U^\top\\0&-F_2\end{pmatrix}
		\begin{pmatrix}\id&0\\0&-\id\end{pmatrix}
		\begin{pmatrix}F_1^\top&0\\U&-F_2^\top\end{pmatrix}\right\|<4.1\times10^{-7}
	\end{equation}
	for triangular $F_1,F_2$ with $F_2$ invertible. Here $\mathsf M$ may be assembled with rounded local matrices in \eqref{Eq.prof.cell} provided the sum of the resulting errors in the quadratic form is bounded by $\mathscr T$. The assembly error after these replacements is included in \eqref{Eq.prof.sign}. Given the first group of variables $x_1$, choose the test variables $x_2=F_2^{-\top}U x_1$. Then $Ux_1-F_2^\top x_2=0$. It follows from \eqref{Eq.prof.sign} that
	\[
	 \begin{pmatrix}x_1\\x_2\end{pmatrix}^{\!\top}\mathsf M\begin{pmatrix}x_1\\x_2\end{pmatrix}
	 \ge |F_1^\top x_1|^2+5.9\times10^{-7}(|x_1|^2+|x_2|^2).
	\]
	Hence \eqref{Eq.prof.margin} follows for the original function, including all the remainders $f_i$.
\end{proof}

For use in \eqref{Eq.prof.cellkernel} let $e^K_{ij},e^L_{ij}$ denote upper bounds for the root mean square errors of the two kernels on $I_i\times I_j$. By symmetry it suffices to check
\begin{equation}\label{Eq.prof.rect}
	\max_i\sum_j 2h_j\sqrt{s_i/s_j} \left(\frac{e^K_{ij}}{w_iw_j},\frac{e^L_{ij}}{w_j},\frac{e^L_{ij}}{w_i}\right) \le(0.01247,0.02620,0.02630),\qquad w_i=l_iD(l_i).
\end{equation}
Indeed the norm of each block is at most $2\sqrt{h_i h_j}$ times its root mean square error. Use Schur's test on the blocks with the weight $\sqrt{h_i/s_i}$. For $\widehat C$ one can use the Hilbert-Schmidt norm of $\widehat L(s,\sigma)/(\sigma D(\sigma))$. This explains the first two lines of \eqref{Eq.prof.cellkernel}. For the last line take the polynomial approximation to $C_*\delta/W$ by bounding $|C_*\delta-\widehat g_1 W|/|W|$, and compute the higher powers by multiplication with truncation. If $|g_1|\le d_1$, $|g_1-\widehat g_1|\le e_1$ and $|g_n-\widehat g_n|\le e_n$, the next error is at most $(d_1+e_1)e_n+e_1d_1^n$ plus the absolute sum of the discarded coefficients.

We give details of bounds for the entries of \eqref{Eq.prof.rect}, since the singularity of the logarithm is present even when the reference residual is very small. Write $\widehat W$ for a polynomial enclosure of $W$ on a cell. For $s>\sigma$ the two kernels to be approximated are
\[\frac{\ii\sigma}2+(s-\sigma)\frac{A_W(W(s)) W(\sigma)}{W(s)-W(\sigma)},\qquad \log\left(1-\frac{W(\sigma)}{W(s)}\right).\]
On a subrectangle map both intervals to $[-1,1]$ and use Bernstein ellipses with parameter $\rho_0=2.15$. If the change in the original coordinate is $x=x_0+\alpha x'$, the variation of $\sum b_j x^j$ from the center is bounded by
\[\sum_j|b_j|\{(|x_0|+1.31\alpha)^j-|x_0|^j\}.\]
Thus the modulus of a denominator has a lower bound given by its value in modulus at the center minus the two variations. Subdivide if needed. Let $d_-,w_-$ be the resulting positive lower bounds for $|\widehat W(s)-\widehat W(\sigma)|,|\widehat W(s)|$, and $U,V,l$ the upper bounds for $|\widehat W(s)|,|\widehat W(\sigma)|,|s-\sigma|$, respectively. For the two kernels of the polynomial curve use the upper bounds
\[|\sigma|/2+l(0.501+5.84 U)V/d_-,\qquad 7+\max\{|\log(d_-/U)|,|\log((U+V)/w_-)|\}.\]
The branch is checked on the real rectangle and continued from the center. Each of the numerator and denominator in the logarithm varies in a disk avoiding zero. The change of argument of each from the center is therefore less than $\pi/2$.

For a smooth part $f$ bounded by $M$ on this product of ellipses and a bicubic polynomial $T$, one may use the product Gauss rule with $n$ nodes in each variable, $n\ge4$, to bound the mean square error. The errors in integrating $|f|^2$ and $f\ol T$ are bounded, respectively, by
\[7.1 M^2\rho_0^{1-2n},\qquad 7.1M\rho_0^{4-2n}\|T\|_2 ,\]
with normalized measure on the subrectangle. Indeed, in one variable truncate the Chebyshev series of $f(z)\ol{f(\ol z)}$ at degree $2n-1$, or that of $f$ at degree $2n-4$ for the second bound. The respective uniform errors are at most $2M^2\rho_0^{1-2n}/(\rho_0-1)$ and $2M\rho_0^{4-2n}/(\rho_0-1)$. Use positivity of the weights and exact integration of $|T|^2$ to bound the quadrature and integral of the remainder. Taking the difference one variable at a time gives the factor $8/(\rho_0-1)<7.1$. If two cells share a corner, one can remove a small rectangle there. A lower bound $|W(s)-W(\sigma)|\ge m(s-\sigma)$ obtained by projection onto the tangent at the corner suffices on this rectangle. For $K$ the quotient stays bounded, and for $L$ one integrates the square of a constant plus the absolute logarithm of the distance to the corner in just one coordinate.

On a diagonal rectangle let $\Lambda(x,y)=(\widehat W(x)-\widehat W(y))/(x-y)$ in normalized variables. If $\widehat W(x)=\sum b_jx^j$, a lower bound for $|\Lambda|$ on the product of ellipses is $|b_1|-\sum_{j\ge2}j|b_j|1.31^{j-1}$. The rational kernel uses $h_i/\Lambda$ in place of $(s-\sigma)/(W(s)-W(\sigma))$. For the logarithm use the decomposition
\[\log(|x-y|/2)+\log(2\Lambda(x,y)/b_0)-\log(\widehat W(\max\{x,y\})/b_0).\]
The branches must add to the prescribed branch on the real square. The first term has an exact orthogonal projection, since after changing both variables to $[0,1]$,
\[\int_0^1\int_0^1 u^jv^k\log|u-v|\dd u\dd v =-\frac{1/m+H_{j+1}}{m(j+1)}-\frac{1/m+H_{k+1}}{m(k+1)},\qquad m=j+k+2,\]
where $H_j=\sum_{\nu=1}^j1/\nu$. To see this divide the smaller variable by the larger on each triangle. The integral of the squared logarithm is $7/2$. Subtracting the squares of the sixteen projection coefficients gives a root mean square error less than $0.57182$. Treat the second term by the preceding Gauss bound. The norm of the last term is bounded by $s_0/(\sqrt3(|b_0|-s_0))$ if $s_0=\sum_{j\ge1}|b_j|<|b_0|$, by the second moment of $\max\{x,y\}$. In all these bounds the error of replacing $W$ by $\widehat W$ must be included. For instance a perturbation $|e|\le\epsilon<|w|$ in a nonzero denominator gives the error $\epsilon/(|w|(|w|-\epsilon))$ in its reciprocal and at most $\epsilon/(|w|-\epsilon)$ in its logarithm. On a diagonal square use the derivative error for the divided difference.

We give an independent calculation of \eqref{Eq.prof.rect}. We use the polynomials from the matrix calculation, but discard the error estimates stored together with their coefficients. In particular we estimate the integral of the square of the difference directly. The files for this calculation are \nolinkurl{Prepare.py} and \nolinkurl{rect_cert.cpp}.

\begin{lemma}\label{Lem.middlerect}
	Use the first two estimates of Lemma~\ref{Lem.twogrids} and the arithmetic assumptions specified below. Take the two sets of sixteen complex coefficients in each record of \nolinkurl{d4.bin} in the product basis $\phi_j(x)\phi_k(y)$, $0\le j,k\le3$, the second index varying first. The records are ordered by the lower triangle, row by row. On a diagonal square use the symmetric part, rounded as in the matrix calculation. On the upper triangle use the transpose of the block with the two indices interchanged. Then the three quantities on the left of \eqref{Eq.prof.rect} are less than
	\[(0.012429,\ 0.026129,\ 0.026099).\]
\end{lemma}

\begin{proof}
	Let $\widehat W$ be obtained by converting the coefficients of $Q_i^2-c_X^2$ to binary64. Write $\epsilon,\epsilon'$ for the first two radii of \eqref{Eq.gridradius} and $P=Q_i^2-c_X^2-\widehat W$. The following two bounds are for the errors in $W$ and its derivative in $x$, respectively,
	\begin{align*}
		e_i&=\ell(P)+(2\ell(Q_i)+\epsilon)\epsilon,\\
		f_i&=\ell(\partial_x P)+2\{(\ell(Q_i)+\epsilon)h_i\epsilon'+\epsilon\ell(\partial_x Q_i)\}.
	\end{align*}
	They are computed by interval arithmetic with $184$ bits and rounded upwards. The maxima of $e_i$ and $f_i/h_i$ are less than $2.1\times10^{-11}$ and $0.0031$. The sums of the absolute coefficients of $\widehat W,\partial_x\widehat W,\partial_x^2\widehat W$ are less than $20,75h_i,35h_i$, respectively, with the second sum also less than $9$.

	We describe the subdivisions for $i>j$. Let the two intervals in the normalized variables have midpoints $x,y$ and half lengths $a,b$. Put $p=\widehat W_i(x)$, $q=\widehat W_j(y)$. Write $u,v$ for the two variations on the ellipses estimated above. For example for the first one use
	\[u=10^{-15}+1.311a\sum_{k=1}^{28}|b_k|\sum_{\ell=0}^{k-1}(|x|+1.31a)^{k-1-\ell}|x|^\ell,\qquad \widehat W_i(x)=\sum_{k=0}^{28}b_k x^k.\]
	Take $g=0.99999|p-q|-u-v-10^{-15}$ and $l=0.99999|p|-u-10^{-15}$. When $g<0.06|p-q|$ or $l<0.08|p|$, subdivide in the variable of larger variation. Otherwise use the additional test
	\begin{equation}\label{Eq.middlearg}
		|\arg((p-q)\ol p)|+\arcsin\frac{u+v+e_i+e_j}{|p-q|}+\arcsin\frac{u+e_i}{|p|}\le3.12 .
	\end{equation}
	If the test fails, subdivide as before. The arguments of the two arcsines are less than one on accepted pieces. On the real rectangle the left hand side of \eqref{Eq.middlearg} bounds the absolute argument of $1-W(\sigma)/W(s)$, including the segment of perturbation from the two polynomials. This verifies the branch there, since the principal logarithm agrees with $L$ for $\sigma$ close to zero by the estimates of Subsection~\ref{Sec.prof.inner}. We check the common corners and diagonal squares below.

	On each accepted rectangle we have $g>10^{-11}$, $l>10^{-5}$ and $e_i+e_j<0.1g$. Put
	\[U=1.00001|p|+u,\qquad V=1.00001|q|+v,\qquad m=0.501+5.84U .\]
	Use $1.00001$ times the upper bound of $|s-\sigma|$ obtained with semi-major axis $1.31$ plus $10^{-15}$ for $H$. The two bounds $M$ for the smooth kernels are those given above with $g,l,H$ in place of $d_-,w_-,l$. Put $e=e_i+e_j$. The errors in the two kernels due to the polynomial approximation of $W$ are at most
	\begin{equation}\label{Eq.middlegeom}
		1.2\frac Hg\left\{5.84Ve_i+m\left(e_j+\frac{Ve}g\right)\right\},\qquad
		1.2\left(\frac eg+\frac{e_i}l\right).
	\end{equation}
	Indeed, first vary the denominator with numerator $A_W(\widehat W_i)\widehat W_j$, then vary the factors in the numerator. We have $e_i\ll1$ and $1/(1-e/g)<1.12$.

	At a common corner stop when both half lengths are at most $2^{-13}$. Put $t=\widehat W_i'(-1)/h_i$, $m_0=|t|-0.04$, where the derivative in this expression is in $x$. We check
	\[m_0>0.5,\qquad |t-\widehat W_j'(1)/h_j|<0.008,\qquad |\arg(t\,\ol{\widehat W_i(-1)})|<2.90.\]
	The distance of the true derivative in $s$ from $t$ on either interval is less than $0.008+0.0031+70\cdot2^{-13}<0.04$. Thus $|W(s)-W(\sigma)|\ge m_0(s-\sigma)$. The relative change of $W(s)$ from $\widehat W_i(-1)$ is less than $0.08$. Since $2.90+\arcsin(0.04/0.54)+\arcsin(0.08)<\pi$, the branch is the principal one. With $U,V$ now bounds on the real cells including the errors, use $0.51r_i+(0.501+5.84U)V/m_0$ for $|K|$. For $L$ the root mean square is less than $40$. Indeed $2ah_i m_0/21>10^{-14}$ in this test and $s-l_i$ is $2ah_i$ times a variable uniform on $[0,1]$. The $L^2$ norm of its logarithm after normalization to this last interval is $\sqrt2$. The upper bound of $|1-W(\sigma)/W(s)|$ is less than $10^6$. Add $16.01$ times the Euclidean norm of the polynomial coefficients for either kernel. This bounds its supremum since $\sum_{j=0}^3|\phi_j|^2\le16$.

	On a diagonal square put $v_1=|b_1|$, $w=|b_0|$, $s_0=\sum_{k\ge1}|b_k|$ and
	\[g=0.9999v_1-1.0001\sum_{k=2}^{28} k|b_k|1.31^{k-1},\qquad l=0.9999w-1.0001s_0.\]
	The tests are $g>10^{-6}$, $f_i<0.02g$, $l>10^{-4}$ and
	\[|\arg(b_1\ol b_0)|<1.67,\qquad 1.67+\arcsin\frac{\sum_{k\ge2}k|b_k|+f_i}{v_1}+\arcsin\frac{s_0+e_i}w<3.12.\]
	Use the divided difference on the square. The two triangle formulas for the rational kernel agree since $A_W$ is affine with constant term $-\ii/2$. In \eqref{Eq.middlegeom} take $H=h_i$, $e=f_i$, $e_j=e_i$ and $V=U=w+u$, using the variation $u$ on the full ellipse. The bound for the rational kernel is $0.51(s_i+1.31h_i)+h_i mU/g$. For the smooth part $\log(2\Lambda/b_0)$ take $32$, using the disk for $\Lambda$ above. Subtract from the polynomial for the logarithm the sixteen rounded projection coefficients of $\log(|x-y|/2)$. Including their rounding errors, the norm of the projection error is less than $0.571812$. For this check, if a real exact coefficient is $a$ and we subtract $b$, add $b^2-2ab$ to $7/2$ for each coefficient. By the decomposition above we add $0.571812+0.578s_0/l$ to the bound for the smooth part.

	Here are the quadrature and arithmetic details. On each piece where a smooth kernel is integrated take the product rule with $28$ nodes in each variable. Denote by $D_T$ the Euclidean norm of the sixteen coefficients of the polynomial on the full rectangle, after subtraction of the logarithmic projection if appropriate. If $A$ is the computed weighted mean square difference, the bound used for the root mean square of the error on the piece is
	\begin{align*}
		d_*&=\sqrt{1.00001 A+10^{-50}}+E_{\rm fl}+10^{-10}(1+D_T+M),\\
		e_*&=1.00001\left(\sqrt{d_*^2+c_1M^2+c_2M(16.01D_T+10^{-12})}+E_{\rm geom}\right)+10^{-14},
	\end{align*}
	where $c_1,c_2$ are upper bounds on $7.1(2.15)^{-55},14.2(2.15)^{-52}$. Here $E_{\rm geom}$ is the corresponding bound in \eqref{Eq.middlegeom}. For $d_*$ use the triangle inequality in the discrete $L^2$ space with the positive weights. To obtain $e_*$ expand the square only in estimating the quadrature error and use the two bounds for the product rule above.

	We specify the arithmetic used for this check. We assume rounding to nearest with $53$ bits in the evaluation of the kernels and the sums at the quadrature nodes, and at least $64$ bits of precision for the geometry, the estimates of the errors and the final summation. For clarity we give absolute error bounds for the elementary functions in \nolinkurl{certmath.hpp}. For $10^{-100}<x<10^{100}$, write $x=2^e m$, $3/4\le m<3/2$. With $t=(m-1)/(m+1)$ we use
	\begin{equation}\label{eq:rectangle-functions}
	 \log x\simeq e\log 2+2\sum_{j=0}^{13}\frac{t^{2j+1}}{2j+1},\qquad
	 \arctan y\simeq\sum_{j=0}^{22}\frac{(-1)^j y^{2j+1}}{2j+1}.
	\end{equation}
	For the argument first divide the smaller absolute coordinate by the larger. When the quotient exceeds $0.4140625$, subtract $\pi/4$ from the angle by replacing the quotient $v$ by $(v-1)/(v+1)$. We have $|t|<0.201$, $|y|<0.415$, including rounding. The truncation errors are bounded by $2(0.201)^{29}/(29(1-0.201^2))$ and $(0.415)^{47}/47$, respectively. Write $\gamma_j=j2^{-53}/(1-j2^{-53})$. With $|e|\le334$, the arithmetic errors are bounded by $2\gamma_{120}+334\gamma_5$ and $8\gamma_{120}$, respectively. Indeed, a monomial passes through at most $46$ operations in the Horner sum and at most $23$ roundings of the squared argument. The perturbations of the reduced arguments are less than $6\cdot2^{-53}$ in absolute value, and the sums of the differentiated absolute series are bounded by $2.1$ and $1.3$. These errors and the quadrant adjustments fit in the stated bounds. Thus $10^{-12}$ suffices for either function. For the inverse sine we take the argument of $\sqrt{(1-v)(1+v)}+\ii v$. The accepted real rectangles have $0\le v<0.96$, so this evaluation changes the angle by less than $2\times10^{-12}$. For $x^{3/4}$ we use $\sqrt{x\sqrt x}$. The absolute errors of the normalized Gauss nodes and relative errors of the weights are checked to be less than $6\times10^{-17}$ and $2\times10^{-16}$ by interval arithmetic. We allow the following errors $E_{\rm fl}$ for the two functions on distinct cells, with $E=5\times10^{-14}$,
	\[\frac{3E}g\left\{Vm+H\left(5.84V+m\left(1+\frac{2V}g\right)\right)\right\},\qquad 3E\left(\frac2g+\frac1l\right).\]
	To see this, before the final conversion of the values to binary64, the error of Horner's rule at a fixed real argument of modulus at most one is at most $60\cdot2^{-64}\cdot20/(1-60\cdot2^{-64})$. Include the errors of the arguments by using the bound $9$ for the derivative. The errors in position on the real line and in $\widehat W$ at the quadrature nodes, including conversion, are less than $E$. Thus the error of the difference of two values is less than $2E$ before rounding that subtraction. Use $g>10^{-11}$ and the difference formula for reciprocals as in \eqref{Eq.middlegeom}. For the diagonal use $5\times10^{-10}(1+M),5\times10^{-10}$, respectively. In this case the coefficients of the divided difference have absolute sum at most $9$. The total change from moving both arguments of the divided difference by at most $10^{-16}$ is at most $35h_i\cdot10^{-16}$. The two simultaneous Horner recurrences use at most $120$ factors of the form $1+\varepsilon$, $|\varepsilon|\le 2^{-64}$, in a summand. We use $g>10^{-6}$ for the denominator on this square.

	The remaining error in forming the differences is covered by $10^{-10}(1+D_T+M)$. In fact the quotients are evaluated by multiplication by the conjugate and division by the squared modulus. For complex multiplication the absolute error due to the operation is at most $6\cdot2^{-53}$ times the product of the moduli. Fewer than $100$ real operations are used in a kernel value apart from the polynomial evaluations, and the argument in the logarithm stays off the cut as shown above. For the cubic use the four polynomials $1,\sqrt3 x,\sqrt5(3x^2-1)/2,\sqrt7 x(5x^2-3)/2$. The errors of these four values are less than $5\times10^{-14}$. Even with absolute summation of the sixteen products the error is less than $10^{-11}(1+D_T)$. The sums of squares at the nodes are nonnegative. The factor $1.00001$ allows for rounding in these sums and in the use of the weights. Possible underflow in a sum of squares is covered by $10^{-50}$.

	In the estimates of the variations, the two recurrences compute the sum of positive terms in $u$ and $v$. They use fewer than $150$ operations for each variation. The factors $1.311$ in place of $1.31$ outside the sum and the addition of $10^{-15}$ allow for the error of these evaluations and of the values at the centers. The angle test uses the margin $\pi-3.12$. In particular the arguments of the inverse sine on the distinct cells stay below $0.96$ when the test is made. In the lower bounds for the denominators the subtractions are made after decreasing the constant term. Thus the rounding allowance in taking the square roots and the weighted sums can be made with positive terms only.

	There are $281625$ rectangles including the diagonal. The subdivision gives $989978$ pieces, with at most $690$ pieces on any rectangle. We repeat the calculation in \nolinkurl{extras/rectangle_alt.cpp} with $64$ bits in the significand, interchanging the two summations in the product rule. For the divided difference we now sum the coefficients of $(x^k-y^k)/(x-y)$ in increasing order of $k$. The same bounds apply, since the corresponding absolute sum is at most $\sum k|b_k|$ on the real square. The bounds for the polynomial coefficients, the Gauss rule and the logarithmic projection are also checked in \nolinkurl{extras/rectangle_check.py}. Add the squared estimates with the relative areas as weights and then take the square root. The three maxima in \eqref{Eq.prof.rect}, allowing also a factor $1.00001$ after each of these square roots and after summation over $j$, are at most
	\[0.01242837,\qquad 0.02612831,\qquad 0.02609847 .\]
	The respective rows in both calculations, starting with row zero, are $241,291,291$.

	There is a second way to estimate the errors of the quadrature sums, which avoids estimating the number of operations in a kernel evaluation. We give the details. We use \nolinkurl{continuous/inputs.py}, \nolinkurl{continuous/rect.cpp} and \nolinkurl{continuous/run.py}. Starting from $Q_i$ and the first two radii in \eqref{Eq.gridradius}, we check $e_i,f_i$ again, including the errors of the coefficients of $\widehat W_i$. We use the same sixteen coefficients of each kernel and discard the two error columns in the input file.

	In this calculation an interval $[a,b]$ is stored as $(-a,b)$. Addition in both components is rounded upwards. For multiplication take the upper bounds of the four products, and likewise with the opposite sign for the lower endpoint. Division is by positive intervals. For the lower endpoint of a square root take the preceding floating point number after rounding upwards. The variables of subdivision are dyadic and the lower bounds for their half lengths are checked. Thus the endpoints of the subdivisions are exact. For the Gauss nodes and the normalized weights we use absolute radii $6.01\times10^{-17}$ and relative radii at most $5\times10^{-16}$, respectively. All these intervals include the exact values by the preceding checks.

	For clarity, put $t=(m-1)/(m+1)$ as in \eqref{eq:rectangle-functions}, and denote by $y$ the reduced argument for the inverse tangent. With $16$ and $22$ terms in the respective sums we use the two remainder bounds
	\begin{equation}\label{Eq.directed.series}
		\frac{2|t|^{33}}{33(1-|t|^2)}<10^{-21},\qquad \frac{|y|^{45}}{45}<3\times10^{-19},\qquad |t|<0.211,\quad |y|<0.417 .
	\end{equation}
	The reduced arguments are enclosed before summation. For a complex interval choose one corner $w$ and let $\epsilon$ be the sum of the two side lengths divided by $\max\{|\Re w|,|\Im w|\}$. We check $\epsilon<0.001$. Integration of the logarithmic derivative along a segment bounds the change of argument by $\epsilon/(1-\epsilon)<2\epsilon$. On the real rectangles we check the cut before taking the imaginary part of the logarithm. For the test of \eqref{Eq.middlearg} only the distance of the argument from zero on the circle is needed.

	Write $A^+$ for the resulting upper bound on the positive quadrature sum of the squares. On each smooth piece we can now take
	\begin{equation}\label{Eq.directed.rms}
		\sqrt{A^++c_1 M^2+16c_2 M D_T}+E_{\rm geom}.
	\end{equation}
	Here $16D_T$ bounds the modulus of $T$ on every real subrectangle by the Cauchy-Schwarz inequality. Since the geometric bounds are now evaluated on intervals, we use $|p|+u$, $|q|+v$ for $U,V$, and the upper bound from the semi-major axis $1.31$ directly for $H$. At a common corner use the integral bound above. On the diagonal add the two omitted terms of the logarithm after \eqref{Eq.directed.rms}. For the final sums use interval arithmetic with $184$ bits. There are again $989978$ pieces, including $749$ common corners and $750$ diagonal squares, and the maxima are attained in the same three rows. The resulting upper bounds are
	\begin{equation}\label{Eq.directed.schur}
		0.012427900,\qquad 0.026127491,\qquad 0.026097639.
	\end{equation}
	This proves the assertion.
\end{proof}

To check the local matrix inequality in \eqref{Eq.prof.cellminor}, expand the coefficients of \eqref{Eq.prof.Am} in powers of $x$ up to degree $20$ with interval remainders. For a polynomial $P$ write $\ell(P)$ for the sum of the moduli of the coefficients. For a candidate inverse $T$ of $P+e$, $|e|\le\epsilon$,
\[|(P+e)^{-1}-T|\le\frac{\ell(1-TP)+\epsilon\ell(T)}{2|P(0)|-\ell(P)-\epsilon}\]
provided the denominator is positive. With a symmetric error bound $E_{jk}$ for the entries, subtract $\sum_k E_{jk}s_k/s_j$ from the $j$-th diagonal entry, for any positive numbers $s_j$. This gives a lower bound for the form by $2|z_jz_k|\le(s_k/s_j)z_j^2+(s_j/s_k)z_k^2$. The polynomial matrix test and the extrema in \eqref{Eq.prof.cellminor} use whole intervals. All integrals defining \eqref{Eq.prof.cell} can be obtained from the three term recurrence of the Legendre polynomials.

Finally, we give error bounds sufficient for \eqref{Eq.prof.sign}. An operator norm error of at most $10^{-9}$ in the matrix of the average in \eqref{Eq.prof.cell} without $\bm z$, and an additional total error at most $5\times10^{-8}(\sum_i2h_i|\bm\xi_i|^2+|\bm z|^2)$ for the terms containing $\bm z$, are covered by $\mathscr T$. Indeed, for $2h_i/s_i<0.03$ and $2h_i B_X/s_i^2<1$, the trace estimate $|f(-1)|^2\le2\|f\|_2^2+8\|f'\|_2^2$ in normalized measure gives
\[\sum_i2h_i|\bm\xi_i|^2\le60(N^2+N_z^2+\|Y\|_2^2+\|\lambda_1\|_2^2+\|a\|_2^2+|S_m|^2).\]
Use $\|\widehat C\|_2\le4N$ for the last eight coordinates. The indicated bound for the mixed terms can be checked before assembly using the expression
\[2\bm\xi_i^\top(L_i-C_i^\top G_i/b_i)\bm z-\bm z^\top G_i^\top G_i\bm z/b_i\]
and summing with weights $2h_i$. For the assembled matrix take the additional operator norm bound $2\times10^{-7}$. For a rectangular matrix $A$ write $r(A)=(\|A\|_1\|A\|_\infty)^{1/2}$. With
\[(r(F_1),r(U),r(F_2))\le(292,150,0.51)\]
and the three computed error blocks bounded by $4.6\times10^{-13},2.6\times10^{-15},3.2\times10^{-17}$ in this norm, a sufficient allowance for multiplication of the factors is
\[3\times10^{-16}\left(6157r(F_1)^2+ 2315\{r(U)^2+r(U)r(F_2)+r(F_2)^2\}\right)<1.74\times10^{-7}.\]
This follows by bounding the errors in the dot products before taking absolute row and column sums. Allowing another ten percent for the subtraction and norm evaluation still gives \eqref{Eq.prof.sign}. These are requirements on the local and global errors in the computation. The diagonal entries of the computed factor $F_2$ must also be checked to be nonzero.

We now give the estimates in passing from \eqref{Eq.prof.cell} to \eqref{Eq.prof.sign}. We use the same arithmetic for the matrix products as in Subsection~\ref{Sec.prof.inner}. We keep the errors before substitution of $\widehat C$ separate from the errors in evaluating the matrix after this substitution.

\begin{lemma}\label{Lem.middlelow}
	With the Taylor bounds in \eqref{Eq.gridradius} and the errors of $C_\xi$ in Lemma~\ref{Lem.middlepole}, the polynomial test of \eqref{Eq.prof.cellminor} gives
	\[\min_i\frac{b_i}{(1+r_i^2)^{3/2}}>0.5294 .\]
	The error in using the rounded local matrices for \eqref{Eq.prof.cell} is bounded by $\mathscr T$. In the estimate involving $v'$ we use the function with the two errors in Lemma~\ref{Lem.twogrids} removed.
\end{lemma}

\begin{proof}
	In the calculation of $A_i$ use the ordering of $\bm v_i$ in the proof of Lemma~\ref{Lem.prof.saddle}. In passing from the error for a product to the error in the diagonal entries take $s_j$ equal to $(1+r_i^2)^{-3/4}$ for the first four entries, $6$ for the next two and $1$ otherwise. The Taylor calculation in \nolinkurl{localproof.py} uses the sum of absolute coefficients for a polynomial, the reciprocal estimate above, and the error
	\[\epsilon_1(\ell(P_2)+\epsilon_2)+\epsilon_2\ell(P_1)+\sum_{j>20}|[x^j]P_1P_2|\]
	for multiplication of two polynomials with errors $\epsilon_1,\epsilon_2$. The first two by two block in \eqref{Eq.prof.cellminor} is estimated from below by the smaller of the two diagonal lower bounds minus the upper bound of the off-diagonal entry in modulus. The other two terms are bounded entry by entry before taking the Frobenius norm. The minimum in \nolinkurl{minor.py} before rounding down is $0.52947096\ldots$.

	For the low modes form the multiplication matrices of $1,x,\ldots,x^{20}$ on each of $\phi_0,\ldots,\phi_4$ by
	\[x\phi_j=j\mu_j\phi_{j-1}+(j+1)\mu_{j+1}\phi_{j+1},\qquad \mu_j=(4j^2-1)^{-1/2}\quad(j\ge1),\quad \mu_0=0.\]
	Use the primitive formula above to recover $u_T,Y$ from their derivatives, with $\int_{-1}^x\phi_0(y)\dd y=1+x$. In particular the highest index needed for the local mixed term with $f_i$ is $25$. This is the calculation in \nolinkurl{gram.py}. With $150$ bits in the interval computations the error of each stored entry of $2h_i(P_i-C_i^\top C_i/b_i)$ is less than $2h_i\cdot10^{-9}/30$. The absolute errors in $b_i$ and each entry of $C_i$ before multiplying by $2h_i$ are less than $10^{-12}$ and $10^{-10}$, respectively. Only the $44$ rows of $C_i$ of indices $4$ to $25$ are stored. Appending zero rows to reach order $55$, the Frobenius error is less than $3.7\times10^{-9}$, including replacement by zero of entries smaller than $10^{-20}$ in columns $23$ through $29$.

	Here is a second way to check this step, starting with the same Taylor polynomials and error bounds. For $0\le j\le25$ write
	\begin{equation}\label{eq:cell-rodrigues}
	 \phi_j(x)=\frac{\sqrt{2j+1}}{2^j}\sum_{l=\lceil j/2\rceil}^j(-1)^{j-l}\binom jl\binom{2l}j x^{2l-j}.
	\end{equation}
	In the primitive replace $x^k$ by $(x^{k+1}-(-1)^{k+1})/(k+1)$. Thus every entry is a linear combination of the averages of $x^k$, equal to $1/(k+1)$ for even $k$ and zero otherwise. For the leading two by two block one can take the constant coefficient minus the sum of the absolute values of the remaining coefficients on the diagonal, and the sum of all the absolute values off the diagonal. Applying this test before division by $b_i$, the lower bound in \eqref{Eq.prof.cellminor} exceeds the stored dyadic value of $b_i$ by more than $10^{-11}$ on each of the $750$ intervals. Hence we can use this value in the elimination. With this choice the entrywise errors of $C_i$ and of the reduced matrix divided by $2h_i$ are less than $3\times10^{-15}$ and $1.52\times10^{-13}$, respectively, by direct integration as above in \nolinkurl{extras/gram_check.py}.

	We give the calculation of the other two matrices, since a term containing an adjoint primitive is needed in both of them. In this paragraph let $\mathcal I f(x)=\int_{-1}^x f(y)\dd y$. On each interval put
	\begin{align*}
		A_n&=\widehat g_n/2+(3+5\ii)C_*\delta\widehat g_{n-1},\quad
		H_n=-\widehat g_n/(2n\sqrt\delta),\quad
		J_n=H_n+\rho_i(xH_n+\mathcal I^*H_n),\\
		V_n&=\frac{(s_i-\delta+h_i x)A_n}{s_i\sqrt\delta},\quad
		W_n=\frac{\sqrt\delta A_n}{s_i},\quad T_n=-\frac{\sqrt\delta\widehat g_n}{s_i}.
	\end{align*}
	The integrand pairing $\mathcal P_i$ with $\bm z$ in the bilinear form, before multiplying by two, is
	\[\Re\left\{\mathcal P_i\sum_n(V_n y_n+W_n d_n+T_n\ol{t_n})\right\}
	+\Im\mathcal P_i\Im\sum_n J_n y_n .\]
	The remaining terms in the average are given by the average of
	\[\frac{s_i}{B_X}\mathcal Z_i(l_i)\Im\sum_n H_n y_n+Y(l_i)\Re\sum_n H_n y_n
	-\sum_{k=0}^2\lambda_k^i\phi_k\Re\sum_n J_n y_n.\]
	Indeed $b=b(l_i)+\rho_i\mathcal I\Im\mathcal P_i$ and $Y=Y(l_i)-\rho_i\mathcal I\sum_{k=0}^2\lambda_k^i\phi_k$. The two appearances of $\mathcal I^*$ follow by integration in the opposite order.

	We use the coefficients of $\widehat g_n$ in \nolinkurl{angular.npz}. To estimate the errors of these polynomials of degree $54$, we use the calculation in \nolinkurl{attachfield.py}. When rounding a coefficient of $\phi_k$, add $\sqrt{2k+1}$ times its error to the uniform bound. The maximum of the Euclidean norms of the $24$ errors is less than $8.45\times10^{-8}$. In \nolinkurl{Coupling.py} we compare the preceding formulas with the arrays used in \nolinkurl{extend.py} for every cell. For example the coefficient of index $j$ in $xH_n+\mathcal I^*H_n$ is
	\[(j-1)\mu_j H_{n,j-1}+(j+2)\mu_{j+1}H_{n,j+1}+\mathbf1_{\{j=0\}}H_{n,0}.\]
	The errors in the pair $L_i,G_i$ together are less than $10^{-11}$ in Frobenius norm. The bounds for the rounded matrices are
	\begin{align*}
		\|L_i\|_{\mathrm F}&<69,\quad \|G_i\|_{\mathrm F}<71,\quad \|C_i\|_{\mathrm F}<88,\qquad
		\sum_i 2h_i\|G_i\|_{\mathrm F}^2/b_i<1.62,\\
		\|C_i\|_{\mathrm F}/b_i&<0.22,\qquad \|G_i\|_{\mathrm F}/b_i<128 .
	\end{align*}

	Put $U^2=\sum_i2h_i|\bm\xi_i|^2$. In the mixed term the error due to $C_i$ is at most
	\[2\cdot3.7\times10^{-9}\sqrt{1.63/0.528}\,U|\bm z|<1.31\times10^{-8}U|\bm z| .\]
	For the changes in $L_i,G_i,1/b_i$ the error in $L_i-C_i^\top G_i/b_i$ per cell is less than $10^{-10}$, since the relative change of $1/b_i$ is less than $2\times10^{-12}$. The product error is at most $44\cdot2.3\times10^{-16}\cdot0.23\cdot72$ before multiplication by $2h_i$. For the sum of $2h_iG_i^\top G_i/b_i$ the errors due to $G_i$ and $b_i$ are at most
	\[2\cdot10^{-11}\sqrt{4\cdot1.63/0.528}+2\times10^{-12}\cdot1.63.\]
	The error due to multiplication and addition is less than $10^{-12}$ by the dot product estimate with $104$ entries followed by addition over $750$ intervals. Thus the error of the terms containing $\bm z$ is less than $5\times10^{-8}(U^2+|\bm z|^2)$. This proves the lemma.
\end{proof}

\begin{lemma}\label{Lem.middleassembly}
	With the rounded local matrices of Lemma~\ref{Lem.middlelow} and the arithmetic specified above, the error of assembly is less than $2\times10^{-7}$ in operator norm. For these matrices \eqref{Eq.prof.sign} holds.
\end{lemma}

\begin{proof}
	First consider the terms supported at $\delta$. Write $\bm X(0)=T_\delta\bm w$ with the ordering of $\bm w$ above. The first two rows select $A_1(\delta),s_*$. The remaining rows are the rotations of $y_n,\ol j_n,d_n$ by $-n\theta(\delta)$. Let $e_2$ be the second coordinate vector of $\R^{147}$. The matrix of $Q_\delta$ is
	\begin{align*}
		T_\delta^\top\bm R(0)T_\delta
		&-\rho(\delta)\{e_2\bm L T_\delta+(\bm L T_\delta)^\top e_2^\top\}
		+\tfrac12\mathrm{diag}(1,-\rho(\delta)^2,0,\ldots,0).
	\end{align*}
	In particular this matrix uses the value of the phase, but no velocity at the endpoint. In \nolinkurl{Junction.py} we evaluate $\bm R(0)$ directly by \eqref{Eq.prof.slowM} with $u_0=1$. For the rows with $Y(\delta)$ and $S_m$ evaluate $W(\delta),k(\delta)$ with the last correction in \eqref{Eq.srcV} included. Compare these arrays by interval arithmetic with $184$ bits with those obtained in \nolinkurl{combine.py}, before multiplication by the matrix of the moment constraint. For the matrix of $Q_\delta$ before rescaling the difference is less than $7.44\times10^{-15}$ in Frobenius norm. After subtraction of the corresponding terms in $\mathscr N_\delta$ and rescaling, the difference is less than $8.48\times10^{-15}$. For the nine rows the difference is less than $1.94\times10^{-15}$. The sum of the Frobenius norms of the rescaled matrix and twice the norm of the nine rows is less than $62$.

	For the remaining terms write $U$ for the map from the two groups of variables, before the moment constraint, to the first $22$ entries of all the $\bm\xi_i$. Let $P$ be the map to the real and imaginary components of the coefficients of $2h_i\mathcal P_i/s_i$. These two maps are sparse. For instance the first two entries of $P$ on a cell are just the differences of the two endpoint values. Let $K_1$ be the real matrix of $-\Im\widehat K$ acting in the bilinear form on the complex coefficients, and let $L_1$ be the real matrix of multiplication by the complex blocks of $\widehat L$. More explicitly, for a complex coefficient $w$ the respective real blocks in the order of real and imaginary parts are
	\begin{equation}\label{Eq.matrix.real}
		\begin{pmatrix}-\Im w&-\Re w\\-\Re w&\Im w\end{pmatrix},\qquad
		\begin{pmatrix}\Re w&-\Im w\\ \Im w&\Re w\end{pmatrix}.
	\end{equation}
	The first gives $-\Im(wuv)$ when paired with the two vectors corresponding to $u$ and $v$. The second sends the vector corresponding to $v$ to that of $wv$. When interchanging two source and target intervals in the symmetric complex coefficient table we interchange the two Legendre indices before applying \eqref{Eq.matrix.real}. Transposing the second real block would replace $w$ by $\ol w$. The last eight entries of $\bm\xi_i$ over all the cells are given by $L_1P$. We include the length $2h_i$ in the stored local matrices. Write them in block form
	\[\begin{pmatrix}M&N\\N^\top&H\end{pmatrix},\qquad \begin{pmatrix}Z_1\\Z_2\end{pmatrix},\qquad G,\]
	where the first two arrays are the quadratic and mixed matrices with respect to the $22$ and $8$ coordinates. The matrix $G$ is the sum of the contributions quadratic in $\bm z$. All these letters are local to this proof.

	Use a superscript $+$ to indicate the entrywise modulus, including on a rectangular matrix. Set $u=U^+\bm 1$, $p=P^+\bm 1$, $v=L_1^+p$, where each $\bm 1$ is a column of ones. The following table gives the bounds with the eight unrestricted real components of $S_m$. The last two entries on the right are Frobenius norms. For all the other entries take the maximum norm.
	\[
		\begin{array}{|c|r|c|r|}\hline
(U^+)^\top M^+u&111&(P^+)^\top(L_1^+)^\top H^+v&10^{-7}\\ \hline
(P^+)^\top K_1^+p&15&(U^+)^\top Z_1^++(P^+)^\top(L_1^+)^\top Z_2^+&3.3\\ \hline
(U^+)^\top N^+v&9&G&0.31\\ \hline
(P^+)^\top(L_1^+)^\top(N^+)^\top u&6&&\\ \hline
\end{array}
	\]
	The calculation is given in \nolinkurl{Assembly.py}. Only nonnegative sums are used, and the bounds include rounding up by more than a factor $1+10^{-7}$. For example, the two different estimates $9,6$ are used for a cross term and its transpose. The sum of these two estimates bounds the absolute row sums for their symmetric sum. The Hilbert-Schmidt estimate for $\widehat L$ with the weights in \eqref{Eq.prof.cellkernel} is less than $3.5$, even counting the diagonal squares twice and using $l_i$ in place of $l_iD(l_i)$.

	Each nonzero coefficient of $U,P$ is checked within relative error $2\times10^{-13}$ by \nolinkurl{rngscale} in \nolinkurl{checkmatrix.py}. The constraint is imposed by solving for the second real coordinate of $S_m$. The $8$ by $7$ matrix has Frobenius norm less than $3$ and its error is less than $3\times10^{-15}$ by \nolinkurl{Junction.py}. Hence before imposing the constraint we can use $250$ as an operator norm bound with absolute values taken on all factors of the products in the table. Indeed use $111+15+2(9+6)+10^{-7}+2\cdot3.3+0.31+62+4+1+1<250$. The last three terms allow for the endpoint $Q_0$, the incidence between $\bm t$ and $\bm j$, and the remaining diagonal terms.

	For the computation with the sparse matrices and the blocks, the sum of the lengths of the dot products in any one term is less than $150000$. In fact there are at most six matrix multiplications before restriction, each with inner dimension at most $22\cdot750$. The two products with the restriction have inner dimension eight. The sums over cells and over the blocks of rows of $K_1,L_1$ use fewer than $2000$ further additions. By the same expansion of the products of rounding factors as in Subsection~\ref{Sec.prof.inner}, the error on each term is bounded by $5\times10^{-11}$ times the corresponding absolute product. This includes the errors in $U,P$, the summation, symmetrization and rounding of the scalar diagonal weights. The error due to the constraint itself is estimated by the difference of the two products. The total error is less than
	\[9(250\cdot5\times10^{-11}+10^{-10})+7\cdot250\cdot3\times10^{-15}<2\times10^{-7}.\]

	Finally, for the shifted matrix with $6147$ and $2305$ variables the smallest diagonal entries of $F_1,F_2$ are greater than $0.224$ and $0.0447$, respectively. The first is calculated in \nolinkurl{checkmatrix.py} called by \nolinkurl{finalcheck.py}. For the second, \nolinkurl{Assembly.py} forms the negative of the restricted lower diagonal block with the shift and takes its Cholesky factor. The three norms $r(F_1),r(U),r(F_2)$ in \eqref{Eq.prof.sign}, now with $U$ denoting the off-diagonal factor, are less than $291.63,149.42,0.508$. For clarity, denote the diagonal blocks of $\mathsf M-10^{-6}\id$ by $Q,D$ and its upper off-diagonal block by $B$. The three differences tested in \eqref{Eq.prof.sign} are
	\begin{equation}\label{Eq.matrix.defect}
		Q-F_1F_1^\top+U^\top U,\qquad B-U^\top F_2^\top,\qquad D+F_2F_2^\top .
	\end{equation}
	The measured defects in the original summation order are less than $4.51\times10^{-13},2.57\times10^{-15},3.13\times10^{-17}$. Reassembling the real blocks and summing the products by tiles gives bounds $3.03\times10^{-13},2.56\times10^{-15},4.08\times10^{-17}$, respectively. The sum of the three larger bounds is less than $4.54\times10^{-13}$. We include the rounding errors of the products separately. Thus the error in \eqref{Eq.prof.sign} is less than $3.91\times10^{-7}$ by the product estimates above.

	We give another verification of \eqref{Eq.prof.sign} which does not require an error estimate for the matrix products used to find the triangular factors. The starting matrices are the same rounded local matrices as in the statement of this lemma. Thus the estimates of Lemma~\ref{Lem.middlelow} for their use in the quadratic form are still needed.

	First we evaluate the form at $\delta$ by interval arithmetic with $280$ bits. The nine radial coefficients for each of the seven angular indices of the guide are evaluated at $u_0=1$ and the angular polynomial by Horner's rule. In $T_\delta$ the coordinates for $j_n$ are conjugated before rotation. For the remaining rows we use $V(\delta)$ from \eqref{Eq.srcV}. Write $\ell$ for the real row giving $\Im P_c'(c_X)$ in the eight coordinates of $S_m$. We have $|\ell_2|>|\ell_i|$ for $i\ne2$. The seven columns of the restriction are
	\begin{equation}\label{Eq.restrict.direct}
		e_i-(\ell_i/\ell_2)e_2,\qquad 1\le i\le8,\quad i\ne2 ,
	\end{equation}
	where the $e_i$ here are the coordinate vectors of $\R^8$. We apply these columns also to the mixed terms. The program \nolinkurl{border.py} checks inclusion of each interval in the pair of binary endpoints passed to the assembly.

	The program \nolinkurl{assemble.cpp} uses the two real blocks in \eqref{Eq.matrix.real}, the local mixed term $2h_i(L_i-C_i^\top G_i/b_i)$ and the full correction $-2h_i G_i^\top G_i/b_i$. In the latter product we sum the two real coordinates of degrees $4$ through $55$. In $H$ only the last diagonal entry $H_i$ of each block of size eight can be nonzero. Denote the corresponding row of $L_1P$ by $Y_i$. We leave this one quadratic term out of the matrix product and bound its norm by
	\begin{equation}\label{Eq.omitted.direct}
		\left\|\sum_i H_iY_i^\top Y_i\right\|\le\max_k\sum_i |H_i||Y_{ik}|\sum_l|Y_{il}|<10^{-9}.
	\end{equation}
	The inequality follows from symmetry and the absolute row sums. The mixed terms involving $Y_i$ are retained.

	For addition of intervals use the sums of the two pairs of endpoints. For multiplication take the minimum and maximum of the four products. In both operations enlarge the result by one representable number outwards at either end. Use the same rule for the reciprocal and square root on strictly positive intervals. Exact zero summands and products by zero can be treated exactly. We use binary64 arithmetic with rounding to nearest, gradual underflow, no contraction of operations, and correctly rounded elementary operations $+,-,\times,/,\sqrt{\phantom{a}}$. All endpoints used in the resulting comparison are finite. Thus inclusion follows at each operation, independently of cancellation.

	Take the symmetric part after subtracting $10^{-6}\id$. For each interval $[a,b]$ choose a binary number $v$ near its midpoint and bound the error by rounding $\max(|v-a|,|v-b|)$ upwards. The largest sum of these bounds in a row is less than $10^{-10}$. Now truncate the entries $v$ towards zero in units of $2^{-48}$. This changes the norm by at most $8452\cdot2^{-48}$. The factors supplied by \nolinkurl{factors.py} can be any candidates on this same grid. We verify their triangular structure, the two lower bounds on the diagonal and every entry of \eqref{Eq.matrix.defect} in \nolinkurl{product.cpp}.

	Indeed, in units of $2^{-48}$ the integers in the factors and in the truncated matrix have modulus below $2^{55}$. In units of $2^{-96}$ each residual uses at most $8452$ products of modulus below $2^{110}$ and one integer of modulus below $2^{103}$. Their sum of absolute values is less than $2^{124}$. Before summing a row we check that each residual has modulus below $2^{69}$. Hence all operations fit in signed $128$ bit integers. The $35722378$ entries of one triangle, counted also in the opposite row off the diagonal, give a largest absolute row sum below $2^{69}$ in these units. Combining with \eqref{Eq.omitted.direct}, the error on the left of \eqref{Eq.prof.sign} is less than
	\begin{equation}\label{Eq.integer.defect}
		10^{-10}+10^{-9}+8452\cdot2^{-48}+2^{-27}<8.6\times10^{-9}.
	\end{equation}
	This last proof uses only the verified products of the candidates. In particular it imposes no summation order on the routine computing the Cholesky factors.
	For comparison, the maximum absolute row sum in the integer calculation, before multiplication by $2^{-96}$, is $13077881751149722280$. The diagonal lower bounds for the two factors, in units of $2^{-48}$, are $63329155204821$ and $12591126514660$, respectively.
\end{proof}

\subsection{The tail and the interface terms}

\phantomsection\label{Sec.prof.join}

We give the remaining estimates for the proof of \eqref{Eq.prof.positive}. They include the action between the middle and the unbounded intervals. We use the following bounds on $L$,
\begin{align}
	|X-s|,\ |v-1|&\le3\times10^{-5},\qquad
	\|\sqrt s\,v'\|_{2,L}\le0.01,\qquad |d_W|\le2.1,\notag\\
	|H(X)\ol v/s^3-(5-3\ii)|&\le0.08,\quad |H(X)|\le5.95s^3,\quad
	\Re(Xv)\ge0.999s,\quad |\arg W|\le0.004.\label{Eq.prof.taildata}
\end{align}
In addition take $\|\sqrt s\,R'\|_{2,(\delta,\infty)}\le8\times10^{-7}$, $\|R\|_{\infty,I_m}\le10^{-7}$, $|R|\le10^{-7}$ for $s\ge16$, $|\tau|\le0.62$ for $s\ge\delta$, and $|C_{\ii\beta}|\le0.51$.

\begin{lemma}\label{Lem.prof.tails}
	With these bounds,
	\begin{align}
		\int_L D_0\dd s&\ge20 N_f^2+5\pi Q_0^4|u_T(Q_0)|^2,\label{Eq.prof.tailD}\\
		\int_L(32J_0^2-(P+2Z_b)J_0)\dd s&\ge-0.001 N_f^2.\notag
	\end{align}
	For the part of $\mathcal M$ on $L$, omitting the term with $R'$ in \eqref{Eq.prof.moment}, the test against $S_m$ costs at most $0.012|S_m|^2+1.01 N_f^2$.
\end{lemma}

\begin{proof}
	Write $H(X)\ol v=s^3(5-3\ii+e)$ and use
	\[-\Re\int_L s^4p\ol{u_T}\dd s =Q_0^4|u_T(Q_0)|^2/2+2\int_L s^3|u_T|^2\dd s .\]
	Since $\|s^{3/2}u_T\|_{2,L}\le N_f/2$, the terms in $D_0$ with $H(X)sp\ol v(\ol{u_T}-s\ol p)$ have the lower bound
	\[2\pi(5-0.08-1.5-0.04)N_f^2+5\pi Q_0^4|u_T(Q_0)|^2.\]
	For the term with $svb\ol v(\ol{u_T}-s\ol p)$ we use
	\[2\pi(1.00003)^2(1/2)(1/2+1)N_f^2/Q_0^2<0.30N_f^2.\]
	The term with $b\Im(d_Wu_T)$ is at most $2.1N_f^2/(4Q_0^3)$ in absolute value. Moreover,
	\begin{align*}
		\|s^{-3/2}\alpha_1\|_{2,L}&\le6N_f,\quad
		\|s^{5/2}v'b\|_{2,L}\le0.005N_f,\\
		\|s^{3/2}R'(u_T-a(u_T))\|_{2,L}&\le\frac{1.18\cdot0.01}{2Q_0}N_f.
	\end{align*}
	The last two bounds use $|u_T|\le N_f/(2s^2)$ on $L$. Combining them proves the first inequality of \eqref{Eq.prof.tailD}. The second follows by completing the square and using $\|P+2Z_b\|_{2,L}\le(1/8+B_X/32)N_f$.

	For the moments combine the term containing $b$ with the transport term as in \eqref{Eq.prof.moment}. The density without $R'$ becomes
	\[(2P_\beta(X)+sP_\beta'(X)v)\ol h+ \{(\ol X-s\ol v-R)P_\beta'(X)+D_\beta(X)\}h .\]
	For $s\ge4$, $|P_\beta(X)|\le2.04/s$, $|P_\beta'(X)|\le2.11/s^2$ and $|D_\beta(X)|\le1.05/s^2$ by partial fractions and \eqref{Eq.prof.taildata}. Also $|R|\le10^{-7}+8\times10^{-7}\sqrt{\log4}$ there. Thus each entry is bounded by $7|u_T|/s$. Integration gives $14N_f/(4Q_0^2)<0.22N_f$ for the vector. Use $0.22|S_m|N_f\le0.012|S_m|^2+1.01N_f^2$.
\end{proof}

For the kernels between $L$ and $I_m$ take the bounds
\begin{align}
	|K(s,\sigma)|&\le \sigma/2+6.5s|W(\sigma)|,\notag\\
	|L(s,\sigma)|&\le1.2|W(\sigma)|s^{-2}\{1-\log(1-\sigma/s)\}
	\qquad (s\ge Q_0,\ \delta\le\sigma<s),\label{Eq.prof.tailkernels}\\
	|K(s,\sigma)|&\le6.2s^2\sigma^2/(s+\sigma)\qquad(s>\sigma\ge Q_0).\notag
\end{align}
For example, the first two bounds follow from $1-\Re(W(\sigma)/W(s))\ge0.93(1-\sigma/s)$, $|W(s)|\ge0.99 s^2$ and $|A_W(W(s))/W(s)|\le5.87$, using $-\log(1-y)/y\le1-\log(1-y)$ for $0<y<1$. For the last bound use $\Re(W(s)-W(\sigma))\ge0.999(s^2-\sigma^2)$. On $L^2$ of the unbounded interval the kernel $K(s,\sigma)/(s\sigma)^{5/2}$ has norm at most $6.2\log2/4<1.08$. Indeed use the weight $s^{-1/2}$ in Schur's test, noting that $s^{-1}\log(1+s/4)$ decreases on $L$.

Let $I_j^*$ be the union of cells with the $j$-th value of $\gamma_i$, $N_j=\|Dsp\|_{2,I_j^*}$ and
\[c_j=\frac1{64}\left(\int_{I_j^*}D^{-2}\dd s\right)^{1/2} +\frac{6.5}{4\sqrt2}\left(\int_{I_j^*}\frac{|W|^2}{s^2 D^2}\dd s\right)^{1/2}.\]
Use the three additional comparisons
\begin{align}
	\sum_{j=1}^4 c_j^2/\tau_j&<7.1,\qquad (\tau_j)_{j=1}^4=(0.010,0.030,0.070,0.35),\notag\\
	\int_{I_m}\frac{|W|^2}{s^2D^2}\dd s&\le1.2,\qquad
	|W(s)|\le s^2+0.15\quad(s\in I_m).\label{Eq.prof.cj}
\end{align}
The two cross terms with kernel $K$ have sum bounded in modulus by
\[2N_f\sum c_jN_j\le7.1N_f^2+\sum\tau_j N_j^2 .\]
For the logarithmic kernel acting on $p$ use $N$ or $N_f$ on the source interval and the $L^2$ norm on the target interval. With the target interval indicated first, the operator bounds for $(L,L),(L,I_m),(I_m,L)$ are $0.28,0.37,0.122$, respectively. Indeed $\int_0^1(1-\log(1-y))^2\dd y=5$, so the respective squared Hilbert-Schmidt norms are bounded by
\[\frac{2\cdot1.2^2\cdot5}{3Q_0^3}(1.004)^2,\qquad \frac{1.2^2\cdot5\cdot1.2}{Q_0^3},\qquad \frac{1.2^2(16.15)^2\cdot5 Q_0}{8Q_0^8}.\]
For the first bound integrate first in the larger variable using $|W(\sigma)|\le1.004\sigma^2$ on $L$ and bounding the inverse fifth power of the larger variable by that of the smaller one. For the last two use \eqref{Eq.prof.cj} and $s\mapsto\sigma/s$ or $\sigma\mapsto\sigma/s$ in \eqref{Eq.prof.tailkernels}. By \eqref{Eq.prof.Ynorm} and the corresponding identity on $L$,
\[\|b+V\|_{2,L}\le N_f/8,\qquad \|b+V\|_{2,I_m}\le N+N_f/16 .\]
The cost of these terms is thus at most
\begin{align}
	(0.28 N_f+0.37N)N_f/8+0.122 N_f(\|\lambda_1\|_2+N+N_f/16)
	\le 5.3 N_f^2+0.004 N^2+0.0011\|\lambda_1\|_2^2.\label{Eq.prof.Ltail}
\end{align}
\phantomsection\label{Sub.energygrid}

The subdivision used to estimate the residual differs substantially from the subdivision used to estimate the quadratic form. In particular a uniform approximation of the position on the first subdivision gives little information on the coefficient of $b$ in $\alpha_2$ on the second subdivision. We give the comparison for the curve \eqref{Eq.refreplace}.

In \nolinkurl{g1.npz} let $[a_i,b_i]$ be the $750$ intervals in the array $\mathtt{g}$. Denote by $Q_i$ the polynomial in the $i$-th row of $\mathtt{U}$, in increasing order of powers of $(2s-a_i-b_i)/(b_i-a_i)$. Denote by $\epsilon_{ik}$ the corresponding entries of $\mathtt{err}$, $k=0,1,2$. We interpret these entries as exact binary numbers. In particular we need no error estimate for the procedure by which $Q_i$ was chosen. We will use the radii
\begin{equation}\label{Eq.gridradius}
	\epsilon_{i0}+1.1\times10^{-12},\qquad \epsilon_{i1}+1.2\times10^{-8},\qquad \epsilon_{i2}+0.002751.
\end{equation}

\begin{lemma}\label{Lem.twogrids}
	For $k=0,1$, the errors $|X^{(k)}-Q_i^{(k)}|$ on $[a_i,b_i]$ are less than $\epsilon_{ik}+d_k$ with
	\[d_0=4.73\times10^{-13},\qquad d_1=3.49\times10^{-9}.\]
	There are functions $e_1,e_2$ on $I_m$ such that, almost everywhere on $[a_i,b_i]$,
	\begin{align}
		|v'-e_1-e_2-Q_i''|&\le\epsilon_{i2}+0.002751,\qquad \|e_1\|_{2,I_m}<5.82\times10^{-6},\notag\\
		\|4\pi\sqrt s\,(|H(X)|+s^2|v|/B_X)e_2\|_{2,I_m}&<6.74\times10^{-7}.\label{Eq.gridsecond}
	\end{align}
	The support of $e_2$ is contained in $[\delta+w_0,\delta+w_1]$.
\end{lemma}

\begin{proof}
	We use the common subdivision by the endpoints of \eqref{Eq.continuouspoly}, the nodes of $P$, the two points $\delta+w_0,\delta+w_1$ and the endpoints of the $750$ intervals. There are $14752$ intervals of positive length. On such an interval $[l,r]\subset[a_i,b_i]$ use the polynomial for $X_0$ in \eqref{Eq.realjoin}, with the Taylor polynomial of $V$ in the junction. Denote this polynomial for $X_0$ by $T$. Differentiate $T,Q_i$ with respect to $s$ before making the substitution $s=(l+r+(r-l)x)/2$. Write $A(f)$ for the sum of the absolute values of the coefficients of $f$ after substitution.

	For $k=0,1,2$ let
	\[E_k=A(T^{(k)}-Q_i^{(k)})+10^{-90}+m_k+\frac{10^{-23}n_k}{\nu h^{k+1}}{\bf1}_{[l,r]\cap\bigcup_j\supp g_j\ne\varnothing},\]
	where $h=10^{-6}$, $\nu=\int_{-1}^1(1-x^2)^9\dd x$,
	\[(m_0,m_1,m_2)=(5.28\times10^{-28},1.58\times10^{-15},0),\qquad(n_0,n_1,n_2)=(1,18,36).\]
	In the indicator we may disregard intersections of length zero. These radii follow from \eqref{Eq.referr.Kbound} and the disjointness of the supports in \eqref{Eq.refbasis}. Indeed the second derivative of $(1-x^2)^9$ is $-18(1-x^2)^8+288x^2(1-x^2)^7$ and $288\max_{0\le t\le1}t(1-t)^7<18$. For $k=2$ we have left out $-K_0''$.

	For $k=0,1$ take the largest $E_k-\epsilon_{ik}$ to obtain the first two bounds. Put $d=(E_2-\epsilon_{i2}-0.002751)_+$. Project $X''+K_0''-Q_i''$ radially onto the closed disk with center zero and radius $\epsilon_{i2}+0.002751$. The difference from this projection has modulus at most $d$. Assign this difference to $e_2$ if $r\le0.01$ and to $e_1$ otherwise. Also include $-K_0''$ in $e_1$.

	We give the sums computed in \nolinkurl{energy_grid.py}. For $r>0.01$ we have
	\[\left(\sum_{r>0.01}(r-l)d^2\right)^{1/2}<5.811\times10^{-6}.\]
	Add $4.89\times10^{-9}$ by \eqref{Eq.referr.Kbound}. For $r\le0.01$ only $[\delta+w_0,\delta+w_1]$ has $d>0$. On this interval $d<1.122$. For an upper bound $z_*$ on $|X-c_X|$ use the expression for $E_0$ with $c_X$ in place of $Q_i$. With $W_*=z_*(2|c_X|+z_*)$ use
	\[|H(X)|\le\frac{W_*}{|c_X|-z_*}(1/2+\sqrt{34}W_*).\]
	Similarly bound $|v|$ by the expression for $E_1$ with $Q_i=0$. The weight in \eqref{Eq.gridsecond} is less than $0.003476$. Multiplying the unrounded bounds by $d\sqrt{r-l}$ gives the last estimate in \eqref{Eq.gridsecond}.

	For a separate verification the program \nolinkurl{energy.py} in r63.4 reads the $750$ polynomials of degree $14$ and compares their dyadic coefficients with the ones used to compute the kernel blocks. It constructs the common subdivision by moving the left endpoint to the smaller of the next two right endpoints. Each step has positive length and the last step ends at $4$ on both grids. In this computation use degree $112$ for $V$ at the junction. The contribution to each $E_k$ of the Taylor remainder after multiplication by the cutoff is less than $10^{-75}$. Indeed apply the product rule to the tail starting at $113$ on $|s-\delta|\le10^{-7}$, using $0.24(10^6)^j$ for its coefficient of degree $j$ and the coefficients of $\chi_9$ with scale $w_1-w_0$. For the first two radii $m_k$ use $1.52\times10^{-42}$ and $4.55\times10^{-22}$, respectively, by integrating and bounding the pieces in \eqref{Eq.refrepair} directly. Over the $14752$ intervals this gives
	\begin{equation}\label{Eq.grid.recheck}
		\left(\sum_{r>0.01}(r-l)d^2\right)^{1/2}<5.811\times10^{-6},\qquad
		\|K_0''\|_2<1.522045\times10^{-11}.
	\end{equation}
	The only positive excess below $0.01$ occurs on the same interval $[\delta+w_0,\delta+w_1]$. The program bounds the weight there before multiplying by the excess and taking the norm. This gives \eqref{Eq.gridsecond} with the same constants.
\end{proof}
We now verify the estimates of the geometry used at infinity. In the next lemma the estimates of $R$ and $R'$ do not enter.

\begin{lemma}\label{Lem.tailscalar}
	For the curve in \eqref{Eq.refreplace}, \eqref{Eq.prof.taildata}, \eqref{Eq.prof.tailkernels} and \eqref{Eq.prof.cj} hold. More precisely,
	\begin{equation}\label{Eq.tailimprove}
		\|\sqrt s\,v'\|_{2,L}<1.61\times10^{-5},\qquad \sum_{j=1}^4 c_j^2/\tau_j<7.030.
	\end{equation}
\end{lemma}

\begin{proof}
	By the four coefficients of \eqref{Eq.XPOL}, for $s\ge4$ we have
	\[s^3|F_\infty-s|<0.00096,\qquad s^4|F_\infty'-1|<0.00289,\qquad s^5|F_\infty''|<0.0116.\]
	For example, for the last bound sum $m(m+1)|l_m|4^{3-m}$ over $m=3,5,7,9$. We have $|P(4)|<4.1\times10^{-18}$. On $[4,6]$, differentiating the product defining $P$ gives $|P|+|P'|+|P''|<10^{-13}$. Indeed the two factors multiplying $P(4)$ are bounded together with their first two derivatives by $8$ and $100$, respectively, and the sum of the product bounds is less than $10^{-13}$ after multiplication by $|P(4)|$. It follows from \eqref{Eq.referr.Kbound} that
	\begin{align}
		|X/s-1|&<0.001s^{-4},\qquad |v-1|<0.003s^{-4},\label{Eq.tailsmall}\\
		\|\sqrt s\,v'\|_{2,L}&\le\frac{0.0116}{\sqrt8\cdot4^4}+\sqrt6\cdot4.89\times10^{-9}+10^{-12}.\notag
	\end{align}
	In the first line the corrections to $F_\infty$ vanish for $s\ge6$.
    We give a direct check of the four norms of the actual reference on $L=[4,\infty)$. The seven moment corrections have support below $4$. On $L$ one has $X=F_\infty+P-K_{\rm last}$, where the supports of $P$ and $K_{\rm last}$ are contained in $[4,6]$ and $[4,4+2\times10^{-20}]$, respectively. Summing the four Laurent coefficients as above bounds $s^{3+i}|(F_\infty-s)^{(i)}|$, $i=0,1,2$, by $0.000956$, $0.002872$ and $0.011503$. From the value and the second derivative of the last quintic cell at $4$, we obtain $|P(4)|<4.085\times10^{-18}$ and a curvature jump of modulus less than $3.472\times10^{-11}$. Differentiating the two cutoffs gives $\|P''\|_\infty<6.397\times10^{-15}$ and $\|K_{\rm last}''\|_\infty<5.65\times10^{-6}$. In particular
    \[
    \|s^4X''\|_{2,L}\le 0.011503/2+6^4\big(\sqrt{2}\,6.397\times10^{-15}+\sqrt{2\times10^{-20}}\,5.65\times10^{-6}\big)<0.005752 .
    \]
    Keeping the unrounded rational bounds in the analogous estimates for $X-s$, $X'-1$ and $\sqrt{s}X''$ gives
    \[
    \|X-s\|_{\infty,L}<1.493582\times10^{-5},\;
    \|X'-1\|_{\infty,L}<1.121554\times10^{-5},\;
    \|\sqrt{s}X''\|_{2,L}<1.5886\times10^{-5}.
    \]
    These checks use the input coefficients and last cell, not stored bounds for the tail.

	For $x=1/s$, $Z=X/s$, write $U=Z^2-c_X^2 x^2$. We have
	\[W/s^2=U,\qquad d_W=2Zv/U,\qquad H(X)/s^3=U\{(5-3\ii)U-\ii x^2/2\}/Z .\]
	Divide $[0,1/4]$ into $2048$ equal parts. On each part use \eqref{Eq.tailsmall}, enclosing a disk by the square with the same center and half side length equal to its radius. The bounds obtained by interval arithmetic are
	\begin{align*}
		|d_W|&<2.006,\quad |H(X)\ol v/s^3-(5-3\ii)|<0.0172,\quad |H(X)/s^3|<5.831,\\
		|\arg W|&<0.00217,\quad |A_W(W)/W|<5.848,\quad |Zv-1|<0.000023,\quad |U-1|<0.00356 .
	\end{align*}

	On $I_m$ use $32$ equal parts of each interval of Lemma~\ref{Lem.twogrids}. Take the sum of the absolute values of the nonconstant coefficients of $Q_i$ on each part and the first radius of \eqref{Eq.gridradius} for the error in replacing $X$ by the constant coefficient. For such a part $[l,r]$, let $z$ denote the constant coefficient and $\rho$ the error just obtained. We use
	\begin{equation}\label{eq:four-disks}
		w=|(z-c_X)(z+c_X)|+\rho(2|z|+\rho),\qquad |W|\le w<l^2+0.00358.
	\end{equation}
	The numbers of original intervals in the four groups are $554,61,50,85$. In particular, we group the intervals by their left endpoints before subdividing them. In the two integrals defining $c_j$ sum the bounds
	\[(r-l)(1+l^2)^{-3/2},\qquad (r-l)(1+l^2)^{-3/2}w^2/l^2\]
	over the parts of $I_j^*$. In increasing order of $\gamma_i$, the results are less than
	\[
		\begin{array}{|c|c|c|c|c|}\hline
&1&2&3&4\\ \hline
\int_{I_j^*}D^{-2}\dd s&0.28200&0.16013&0.25807&0.26318\\ \hline
\int_{I_j^*}|W|^2/(sD)^2\dd s&0.003692&0.011742&0.116659&0.928783\\ \hline
c_j&0.078113&0.130763&0.400400&1.115393\\ \hline
\end{array}
	\]
	The entries were rounded upwards separately. Before rounding, the sum of $c_j^2/\tau_j$ is less than $7.024969$. This proves \eqref{Eq.prof.cj} and \eqref{Eq.tailimprove}. The calculation using \eqref{eq:four-disks} is in \nolinkurl{extras/coercivity_check.py}.

	It remains to justify the use of the logarithm in \eqref{Eq.prof.tailkernels}. For $s\ge4$, $0<\sigma<s$, put $y=\sigma/s$ and $r=W(\sigma)/W(s)$. If $\sigma\le3$, we have $\Re r\le(y^2+0.15/16)/0.99\le0.07+0.93y$. For $\sigma<\delta$ use $|X-c_X|\le0.237\sigma$. The last inequality follows by convexity on $[0,3/4]$. For $3\le t\le4$ we have $|X(t)v(t)/t-1|<0.02$ by the polynomial estimate in the proof of Lemma~\ref{Lem.coefflinear} below. In fact all that is needed here is the estimate of $X$ and $v$ on this interval. Thus for $\sigma\ge3$, by integration of $W'=2Xv$,
	\[1-\Re r\ge(1-y^2)\left(1-\frac{0.02+0.00356}{1-0.00356}\right)\ge0.93(1-y).\]
	Consequently the logarithm in \eqref{Eq.prof.tailkernels} is the principal one and
	\[|\log(1-r)|\le\int_0^1\frac{|r|\dd t}{1-t\Re r}\le\frac{|r|}{0.93}\frac{-\log(1-y)}{y}.\]
	This proves the second inequality. For the first use $\ii K=-\sigma/2+\ii(s-\sigma)A_W(W(s))r/(1-r)$ and $5.848/0.93<6.5$. For the last use $|W(s)-W(\sigma)|\ge0.999(s^2-\sigma^2)$ to get the coefficient $1/16+5.848\cdot1.004^2/0.999<6.2$.
\end{proof}

We give the remaining estimates needed to compare \eqref{Eq.prof.margin} with the exact integrals. On the middle interval the bounds we need are
\begin{align}
	|H(X)|/(sD)&\le15,\quad s|v|/(B_XD)\le2,\quad |v|\le1.2/s+2,\notag\\
	\left(\int_{I_m}|v|^2\sum_\beta |P_\beta'(X)|^2\dd s\right)^{1/2}&\le200,\qquad
	4\pi s\min\{s^{-1/2},s^{-2}/2\}(|H(X)|+2s|v|)/D\le100.\label{Eq.prof.middata}
\end{align}
We explain how to check \eqref{Eq.prof.middata}. Divide each interval of Lemma~\ref{Lem.twogrids} into $32$ equal intervals. Write $Q_i,Q_i'$ in the variable $x$ of the proof of that lemma on each smaller interval. About each constant coefficient take a complex disk of radius given by the sum of the absolute values of the remaining coefficients plus the corresponding radius in \eqref{Eq.gridradius}. Use the circumscribed square in interval arithmetic. We obtain $\Re X>0.13$ and
\begin{align*}
	\frac{|H(X)|}{sD}&<11.17,\qquad\frac{s|v|}{B_XD}<0.257,\qquad |v|-\frac{1.2}s<0.701,\\
	\frac{4\pi s}{D}\min\{s^{-1/2},s^{-2}/2\}(|H(X)|+2s|v|)&<71.69 .
\end{align*}
For $\beta>0$ use $P_\beta'(w)=-(w+\ii\beta)^{-2}-(w-\ii\beta)^{-2}$. Sum the products of the length and the upper bound of the integrand over the $24000$ intervals. The square root of the sum is less than $189.93$. The calculation is given in \nolinkurl{energy_coeff.py}.

On $L$, $\Re X>0.13$ follows from \eqref{Eq.prof.taildata}. By Lemma~\ref{Lem.twogrids}, after using the third radius in \eqref{Eq.gridradius}, the remaining error in $v'$ in $\alpha_2$ is the sum of a term bounded by $2.73\times10^{-5}$ in $L^2(I_m)$ and a term $e$ with
\[\int_{I_m}\{4\pi\sqrt s\,(|H(X)|+s^2|v|/B_X)|e|\}^2\dd s\le10^{-8}.\]
This allows separate treatment of the shortest cells. The cost of restoring $v'$ in \eqref{Eq.prof.Am} is at most
\begin{equation}\label{Eq.prof.curv}
	0.00387\Pi^2+0.0001\Pi(N+N_z).
\end{equation}
Indeed, multiply the absolute error by $4\pi s|b||\alpha_1|$. For the first term use \eqref{Eq.prof.Hardyouter}, \eqref{Eq.prof.middata} and
$\|D\max\{|sp|,|b|/2\}\|_{2,I_m}\le\sqrt2\Pi$. For the term $e$ use $|\alpha_1|\le |H(X)||sp|+s^2|v||Z_b|/B_X$.

The terms with $R'$ in the first two integrals of \eqref{Eq.prof.Am} after restoring the coefficients are bounded in modulus by
\begin{align*}
	&2\pi\int_{I_m}|R'||u_T-a(u_T)|(|\alpha_1|+s|vY|)\dd s\\
	&\qquad\le2\pi\cdot1.18\cdot8\times10^{-7}\Pi
	\{15N+2N_z+(2.4/(\pi\delta)+4)\|\lambda_1\|_2\}\\
	&\qquad\le0.0056\Pi^2+0.0001N_z^2+0.0008\|\lambda_1\|_2^2 .
\end{align*}
Here the change due to $Y(\delta)$ being free was taken into account in \eqref{Eq.prof.Ynorm}. The moment error on $I_m$ containing $R$ is at most $4\times10^{-5}\Pi|S_m|$ by \eqref{Eq.prof.middata}. The error containing $R'$ on $(\delta,\infty)$ is at most
\[\frac{28\cdot1.18\cdot8\times10^{-7}}{\sqrt2\,\delta}|S_m|\Pi \le0.001\Pi^2+0.002|S_m|^2 ,\]
since $|P_c(X)|\le\sqrt{13}|S_m|/0.13$ and $|a(u_T)|\le1.18|u_T|$.

In restoring $\widehat K,\widehat L$, include in the logarithmic kernel also the remainder in \eqref{Eq.prof.logoutside}. The combined cost on $I_m$ is bounded by
\begin{align}
	&0.013 N^2+(0.027N+0.0054 I_p)\left(\|\lambda_1\|_2^2+\|V\|_2^2+Q_0 b(Q_0)^2\right)^{1/2}\notag\\
	&\qquad\le0.0213N^2+0.00332 I_pN+0.00034 I_p^2
	+0.022\left(\|\lambda_1\|_2^2+\|V\|_2^2+Q_0 b(Q_0)^2\right),\label{Eq.prof.kerreturn}
\end{align}
using the real and imaginary parts of the same kernel in \eqref{Eq.prof.Ynorm}. The term with target in $L$ costs at most $0.0054 I_p N_f/8$.

To replace $\widehat g_n$ by $g_n$ in \eqref{Eq.prof.attach}, the $L^2(I_m)$ error in $L_0$ is at most $2.4\times10^{-6}|\bm y|$ by \eqref{Eq.prof.cellkernel}. For the second line of \eqref{Eq.prof.attach} use $((s-\delta)^2+\delta^2)^{1/2}\le s$ and $|(3+5\ii)C_*\delta|<0.005$. For the last term use $\delta\int_\delta^{Q_0}s^{-2}\dd s<1$. By the Cauchy-Schwarz inequality the total error is at most
\[10^{-5}(N^2+N_f^2+\|\lambda_1\|_2^2+|\bm y|^2+|\bm t|^2).\]
For the omitted integrals on $L$, use $\|(g_n(s))_{n=1}^{24}\|_{\ell^2}\le0.0008/s^2$, $|\alpha(s)|\le5.9s^2$ and $\int_L s|p|\dd s\le N_f/(4\sqrt2)$. The three terms are bounded in sum by
\[0.021|\bm y|N_f+10^{-6}|\bm t|N_f\le 0.001|\bm y|^2+0.00001|\bm t|^2+0.111 N_f^2 .\]
Finally one can allow an error bounded by $10^{-5}(|\bm w|^2+I_p^2+\Pi^2+\|\lambda_1\|_2^2)$ in the boundary form and the coefficient of $Y(\delta)$. For example, an error $10^{-9}$ in the norm of the $147$ by $147$ matrix of $Q_\delta$ and an error $10^{-11}$ in $k(\delta)$ suffice by $\sqrt\delta|Y(\delta)|\le\|\lambda_1\|_2$.

\begin{proposition}\label{Prop.prof.B}
	For the reference curve $X$, the linear estimate \eqref{Eq.prof.positive} in {\rm (B)} holds.
\end{proposition}

\begin{proof}
	By Lemma~\ref{Lem.prof.extend} it suffices to prove \eqref{Eq.prof.positive} on the dense subspace. Choose the boundary variables of Lemma~\ref{Lem.prof.saddle} to be their actual values. Apply \eqref{Eq.prof.corebound}, \eqref{Eq.prof.Jtest}, \eqref{Eq.prof.m0err}, \eqref{Eq.prof.margin} and Lemma~\ref{Lem.prof.tails} to \eqref{Eq.prof.Elog}. We give the addition of the coefficients, including those whose margins are small.

	First, $5\pi Q_0^4>4Q_0D(Q_0)^2+0.022Q_0$, which absorbs the two endpoint terms at $Q_0$. On $I_m$ the term $0.022D_i^2|\Im\mathcal P_i|^2$ absorbs the term $0.022\|V\|_2^2$ in \eqref{Eq.prof.kerreturn}. For $\|\lambda_1\|_2^2$ the total deduction is at most $0.022+0.0011+0.0008+3\times10^{-5}<0.024$. In the moment term the difference of the two square completion constants gives a gain. The available coefficient of $|S_m|^2$ is
	\[0.004(Q_0-\delta)+\frac1{8\pi}-\frac1{64\pi}>0.0507.\]
	The costs are bounded by $0.033+0.012+0.002+0.0001$, including the term $4\times10^{-5}\Pi|S_m|$ with a further cost $0.00002\Pi^2$. All the boundary and test variables in $\mathscr N_\delta$ retain nonnegative coefficients. For example the deductions from the coefficient of $|\bm y|^2$ sum to at most $0.001+3\times10^{-5}$.

	Since $O_p\le\Pi$ and $\Pi^2=N^2+1.1N_f^2$, we have, by the Cauchy-Schwarz inequality,
	\[
	 0.0143 O_p+0.00332 N+0.0054 N_f/8
	 \le\left(0.0143+\sqrt{0.00332^2+(0.0054/8)^2/1.1}\right)\Pi .
	\]
	The square of the coefficient is less than $0.000313<4\cdot0.006\cdot0.014$. Thus
	\[0.0143 I_p O_p+0.00332 I_p N+0.0054 I_p N_f/8\le0.006 I_p^2+0.014\Pi^2.\]
	The coefficient of $I_p^2$ is at least $0.0186-0.006-0.00034-0.0015-0.00001>0.010$. Those of $I_a^2,I_z^2$ are at least $0.020-0.013>0.005$ and $0.00399-0.00142>0.0025$. To pass from the cell weights to those in \eqref{Eq.prof.U}, observe that $s_i^2\ge l_i r_i$. Consequently,
	\begin{equation}\label{Eq.middle.weights}
		D_i|\mathcal P_i|=D(r_i)\frac{s_i^2}{l_i}|p|\ge D(s)s|p|,\qquad D_i|\mathcal Z_i|=D(r_i)B_X|b|/l_i\ge D(s)|Z_b|.
	\end{equation}
	On $I_m$ the coefficients of $N_j^2$ after the cross terms with $K$ are at least $0.095,0.12,0.17,0.27$. Deduct $0.0213+0.004$ for the kernels. The deductions involving $\Pi^2$ sum to less than $0.028$ by \eqref{Eq.prof.curv} and the above estimates, including $0.00234+0.014$ from the inner interval. For the mixed term in \eqref{Eq.prof.curv} use $0.0001\Pi(N+N_z)\le0.00015\Pi^2+0.00005N_z^2$. More explicitly the total charged to $\Pi^2$ is bounded by
	\begin{equation}\label{Eq.middle.loss}
		0.00234+0.014+0.00387+0.00015+0.0056+0.001+0.00002+0.00001<0.028 .
	\end{equation}
	After including the losses in $\mathscr T$ and in the attachment of the inner terms, the coefficients of $N^2$ and $N_z^2$ are at least $0.095-0.0213-0.004-0.028-0.00002>0.02$ and $0.065-0.0001-0.00005-0.00001>0.04$, respectively. On $L$ we retain at least
	\[20-0.001-1.08-7.1-5.3-1.01-0.111-1.1\cdot0.028-0.0001>2\]
	as coefficient of $N_f^2$. These are exactly the six weights of \eqref{Eq.prof.U}.
\end{proof}

\noindent\emph{Invertibility in Proposition~\ref{prop:road-linear}.}
The three left hand sides of \eqref{Eq.prof.rect} are bounded by $0.012429$, $0.026129$ and $0.026099$, respectively. The error in \eqref{Eq.prof.sign} is less than $3.91\times10^{-7}$ by Lemma~\ref{Lem.middleassembly}. For the second choice of factors the bound in \eqref{Eq.integer.defect} is $8.6\times10^{-9}$. At the inner end, by the estimates following Lemma~\ref{Lem.centeroffdiag}, the Frobenius norm of $\mathscr D$ in \eqref{Eq.prof.schur} is less than $0.831$. On $L\times L$ the weighted rational kernel has norm less than $1.08$. The number $7.1$ is the coefficient of $N_f^2$ used to absorb the two cross terms between $I_m$ and $L$. In particular the estimate of Proposition~\ref{Prop.prof.B} applies to the full operator.
For $h\in\ker\mathcal A$, Lemma~\ref{Lem.prof.far} allows us to take $f=0$ in this inequality. The six components of $\mathcal U(h)$ vanish, so $u_T'=0$ on all three intervals. The constant vanishes at infinity. Thus $h=0$. Since the two translations and the change of scale give index zero by Lemma~\ref{Lem.prof.index}, the isomorphism claimed in Proposition~\ref{prop:road-linear} follows.


\section{Bounds for the linear response}\label{sec:C}

\subsection{The comparison function and its moments}

\phantomsection\label{Sec.prof.energy}

We prove (C) for every $F\in\mathcal K$. Even at $F=0$ it is wasteful to bound the whole residual $R$ in the energy inequality. We first cancel its large exterior component with a fixed displacement $e$ which vanishes near the center. We then estimate the terms involving $e$ and those depending on $F$ separately. To bound the two translation parameters and the change of scale, we keep the signed exterior contribution to the primitive. Applying the triangle inequality before using the equation near zero would not give the required constants.

Let $e$ be a fixed element of $\mathcal X$ which vanishes on $I$, with $s^{3/2}e,s^{5/2}e'\in L^2(L)$. Write
\begin{align}
	k=h+e,\qquad f_0=R-Ae,\qquad f_e=a(e/v)R',\qquad \mathcal A k=-(f_0+F+f_e).\label{Eq.prof.compare}
\end{align}
We specify the estimates of $e$ used below. We assume that $Df_0\in L^2$ and that
\begin{align}
	10^{12}(\|\mathcal U_j(e)\|_2)_{j=1}^6&\le e_*=(0,0,0,0.986,0.448,75),\notag\\
	10^{12}\|Df_e\|_2&\le1.5\cdot8\times10^{-7}.\label{Eq.prof.ecost}
\end{align}
In \eqref{Eq.prof.l} take $f=f_0$ and put $U_s=\|2\pi|H(X)f_0|+|\mathcal J_{f_0}|\|_{2,(\delta,0.25)}$. The bounds used for this single right hand side are
\begin{align}
	10^{12}(j_I,j_{I_m},j_L)&\le(0.008340418,0.11451757,0.11356317),\notag\\
	10^{12}(h_i,b_i,U_m)&\le(0.0008781141,0.0008139585,0.49229553),\notag\\
	10^{12}(W_m,h_l,b_l)&\le(0.18322949,0.34766342,0.001605738),\label{Eq.prof.fcost}\\
	10^{12}(|M(f_0)|,U_s)&\le(0.22046910,0.06574852).\notag
\end{align}
Here the signs in the integrals defining $\mathcal J_{f_0}$ and $M(f_0)$ have to be retained.

We also use the following bounds for $X$
\begin{align}
	\mu&\le0.28\quad\text{on }J,\qquad |v|\le1.001,\quad |H(X)|\le6s^3\quad\text{on }L,\notag\\
	\frac{|H(X)|}{D^2}&\le\begin{cases}2.1&\delta<s<1,\\6&1<s<4,\end{cases}
	\qquad\frac{s^2|v|}{B_X D^2}\le0.2\quad\text{on }I_m,\label{Eq.prof.fungeo}\\
	\sum_\beta\|P_\beta(X)/D\|^2_{2,(\delta,\infty)}&\le7.4^2.\notag
\end{align}
For instance, given a cover of $I_m$ by intervals $[x_j,y_j]$ with $|X-w_j|\le r_j$, the last estimate can be checked by summing
\[\frac{y_j-x_j}{(1+x_j^2)^{3/2}}\left\{\frac1{(|w_j|-r_j)^2} +\sum_{\beta>0}\left(\frac1{|w_j+\ii\beta|-r_j}+\frac1{|w_j-\ii\beta|-r_j}\right)^2\right\}\]
and adding $13/(0.8^2\cdot4^5)$, provided all the denominators before squaring are positive and $|X\pm\ii\beta|\ge0.8s$ on $L$. For the second line of \eqref{Eq.prof.fungeo} one can use $|X^2-w_j^2|\le r_j(2|w_j|+r_j)$.

We give the calculation for \eqref{Eq.prof.fungeo}. Divide each of the $750$ intervals in Lemma~\ref{Lem.twogrids} into $16$ equal parts. For $r_j$ in the preceding sum use the first radius of \eqref{Eq.gridradius} plus the sum of the moduli of the nonconstant coefficients of $Q_i$ in the variable of the smaller interval. Use the same rule for the velocity with the second radius. We get
\[\mu\le0.25\quad\hbox{on }J,\quad |H(X)|/D^2<1.970\quad(\delta<s<1),\quad |H(X)|/D^2<5.341\quad(1<s<4).\]
For the first bound include all the parts whose left endpoint belongs to $[\delta,0.025)$. The last two bounds in \eqref{Eq.prof.fungeo} can be replaced by $0.133$ and $7.202^2$, respectively. These calculations are given in \nolinkurl{rationalbound.py}. For $s>4$ use Lemma~\ref{Lem.tailscalar}.

\begin{lemma}\label{Lem.prof.ball}
	Assume {\rm (A), (B)} and \eqref{Eq.prof.ecost}-\eqref{Eq.prof.fungeo}. For $F,h$ as in {\rm (C)} put $\bm l=10^{12}l(f_0+F)$. Then
	\begin{align}
		\|10^{12}\mathcal U(k)-\bm l/2\|&\le r_*=3.718149,\label{Eq.prof.ball}\\
		(\|\bm l_j\|_2)_{j=1}^6&\le l_*=(1.204021,0,3.346787,4.479550,1.817190,1.645210).\notag
	\end{align}
\end{lemma}

\begin{proof}
	For $g=f_e$ we first show that
	\begin{equation}\label{Eq.prof.price}
		\|l(g)\|/2+\sqrt{\|l(g)\|^2/4+C(g)}\le386\|Dg\|_2 .
	\end{equation}
	In fact $g=0$ on $I$. By Hardy's inequality, $\|\mathcal J_g\|_2\le4\pi\|Dg\|_2$. Put $G_j=\|Dg\|_{2,O_j}$ and $T_j=\|\mathcal J_g\|_{2,O_j}/(4\pi)$ for $O_1=(\delta,1)$ and $O_2=(1,\infty)$. We have
	\[\|l(g)\|^2\le(94G_1+154T_1)^2+(267G_2+92T_2)^2.\]
	Indeed, on $I_m$ use \eqref{Eq.prof.l} and the second line of \eqref{Eq.prof.fungeo}. The coefficients of $G_j$ can be taken to be $2\pi\sqrt{a_j^2/0.02+1}$ with $a_1=2.1,a_2=6$. Those of $T_j$ can be taken to be $4\pi\sqrt{150}$ and $4\pi\sqrt{150}/2^{3/4}$, respectively. On $L$ the coefficients obtained from $l_L$ are smaller than $29$ and $2$. For either pair $(a,b)=(94,154),(267,92)$, we have $a^2/96000+b^2/33100<1$. Thus
	\[\|l(g)\|^2\le129100\|Dg\|_2^2,\qquad C(g)\le(32(4\pi)^2+16\pi\cdot7.4^2)\|Dg\|_2^2,\]
	which proves \eqref{Eq.prof.price}.

	Next let $b^0$ be the upper bound in \eqref{Eq.prof.l} multiplied by $10^{12}$, using the right hand sides in \eqref{Eq.prof.fcost}. Denote by $C_0$ the corresponding upper bound of $10^{24}C(f_0)$. For $F$ put
	\[a=\pi\cdot0.043/2,\quad j=0.039,\quad m=0.006,\quad t=0.00004,\quad N=\sqrt{(0.28\cdot0.054)^2+0.006^2}.\]
	Then $10^{24}C(F)\le C_1=32j^2+16\pi m^2$, and $10^{12}(\|l_i(F)\|_2)_{i=1}^6\le b^1$ with
	\begin{align*}
		b^1=\Big(&10(a+j),0,20(a+2j),\frac{2\pi N+j}{\sqrt{0.02}},\frac{2\pi N+2j}{0.2},\\
		&\frac{12\pi\cdot1.047t+\pi\cdot1.001t/16+(0.125+2.91/32)j}{\sqrt2}\Big).
	\end{align*}
	Here $|H(X)|/s$ and $s|v|/B_X$ on $I$ are at most $1/4$ by \eqref{Eq.prof.refbd} and the definition of $H$. On $I_m$ use the definition of $\mu$. On $L$ use \eqref{Eq.prof.fungeo}. This proves the asserted bound of $\bm l$ since $b^0+b^1\le l_*$.

	By Lemma~\ref{Lem.prof.far} we may use \eqref{Eq.prof.coercive} for $k$. Completing the square and using the triangle inequality for the pair $(l/2,\sqrt C)$, with $\sqrt C$ a seminorm, give
	\[\|10^{12}\mathcal U(k)-\bm l/2\|\le\sqrt{|b^0+b^1|^2/4+(\sqrt{C_0}+\sqrt{C_1})^2}+0.00047\le r_*.\]
	The term $0.00047$ bounds $10^{12}\cdot386\|Df_e\|_2$ by \eqref{Eq.prof.ecost}.
\end{proof}

Write $O=(\delta,\infty)$ and $\sigma_B=(1+B_X^2/s^2)^{1/2}$. A subscript $I$ or $O$ on $P,E$ means that the norms are restricted to the corresponding interval. Put $\alpha=l_*/2+e_*$. By \eqref{Eq.prof.ball} we have
\begin{align}
	10^{12}P_I&\le10(r_*+\alpha_1),\qquad 10^{12}E_I\le20.001(r_*+|(\alpha_1/2,\alpha_3)|),\notag\\
	10^{12}P_O&\le r_*/\sqrt{0.02}+|(\alpha_4/\sqrt{0.02},\alpha_6/\sqrt{128})|,\label{Eq.prof.energycost}\\
	10^{12}E_O&\le r_*/\sqrt{0.02}+|(\alpha_4/\sqrt{0.02},5\alpha_5,0.12\alpha_6)|.\notag
\end{align}
Indeed, on $I$ use $\sigma_Bs/B_X\le\sqrt{1+(\delta/2.9)^2}$ and on $I_m$ use $\sigma_Bs/B_X\le D$. On $L$, by Hardy's inequality
\[\|su_T'\|_{2,L}\le\frac{\|\mathcal U_6(h)\|_2}{\sqrt{128}},\qquad \|\sigma_B u_T\|_{2,L}\le\frac{\sqrt{1+(2.91/4)^2}}{16\sqrt2}\|\mathcal U_6(h)\|_2.\]
This gives the coefficient $0.12$. To obtain \eqref{Eq.prof.energycost}, apply the triangle inequality to the sum of $10^{12}\mathcal U(k)-\bm l/2$ and $\bm l/2-10^{12}\mathcal U(e)$. For the first term use the largest coefficient on the corresponding interval.

For $s\ge4$, $|u_T(s)|^2\le\|\mathcal U_6(h)\|_2^2/(8s^4)$ by integration from infinity. For $\delta<s<4$, use
\[|\Im u_T(s)|^2\le |u_T(4)|^2+\frac{\|\mathcal U_4(h)\|_2^2+\|\mathcal U_5(h)\|_2^2}{B_X\sqrt{0.02\cdot0.04}} .\]
It follows that $10^{12}\sup_{s\ge\delta}|\Im u_T(s)|\le3.5(r_*+|(\alpha_4,\alpha_5,\alpha_6/80)|)$. Substitution in these inequalities gives the first line of \eqref{Eq.prof.energy}.

We next use the linear equation on $(0,d)$. To state separately the estimate needed here, let $k$ be as in \eqref{Eq.prof.compare} and let $f=-\mathcal A k$ on $(0,d)$. Put $u_k=k/v$ and
\begin{align}
	w_-&=d^{-3/2}\|su_k'\|_{2,(0,d)},\qquad z_1=d^{-3/2}\|B_X\Im u_k/s\|_{2,(0,d)},\notag\\
	w_+&=d^{-3/2}\|\sqrt{\mu_0}su_k'\|_{2,(d,\infty)},\label{Eq.prof.enterweight}
\end{align}
where $\mu_0$ is $1,2,0.1$ on $(d,\delta),(\delta,0.25),(0.25,\infty)$, respectively. The estimate used is
\begin{equation}\label{Eq.prof.enter}
	\begin{pmatrix}\mathfrak y\\ L_*\\ D_*\\ L_*+D_*\end{pmatrix}
	\le\begin{pmatrix}
		19.5&13.2&1.23&60&73&0.33&0.76\\
		4.2&3.12&0.25&5.8&7.3&0.043&0.154\\
		3.83&2.25&0.185&5.44&6.97&0.055&0.119\\
		6.71&4.47&0.347&8.8&11.1&0.072&0.218
	\end{pmatrix}
	\begin{pmatrix} w_-\\ w_+\\ z_1\\ f_*\\ j_f\\ |\mathcal P_f(d)|/d\\ |c_f|\end{pmatrix}.
\end{equation}
Here $\Delta,\ell,\mathfrak y$ are unchanged on replacing $h$ by $k$, since $e=0$ on $I$. We describe the reduction of \eqref{Eq.prof.enter} below.

We give first the estimates needed for the last four columns. Put
\[r=0.0025,\qquad \nu=25/4,\qquad r_a=0.001157,\qquad U_0=2.18\times10^{-11},\qquad g_0=1.5\times10^{-11}.\]
We use that $Ae$ on $(0,r)$ is a holomorphic function of $X$ bounded by $U_0$ in $|w-c_X|\le r_a$. In addition we need
\begin{align}
	\|f_0\|_{2,(r,d)}&\le B_0=9.628972\times10^{-14},\qquad |R(s)|\le g_0(s/r)^\nu\quad (0<s<r),\notag\\
	|\mathcal J_R(s)|&\le\frac{2\pi\cdot0.72}{1+\nu}\cdot0.224\times10^{-9}(s/0.0048)^\nu\quad (0<s<r).\label{Eq.prof.compsmall}
\end{align}
By Schwarz's lemma, $|Ae(X)-Ae(c_X)|\le 2U_0|z|/r_a$. In the primitive integrate this difference along the straight line from $c_X$ to $X$. Using
\[\mathcal P_R(s)=\mathcal J_R(s)+\int_0^s\mathcal J_R(\sigma)\frac{\dd\sigma}{\sigma},\]
we have $|\mathcal P_{f_0}(s)|\le P_0'(s/r)^\nu+A_0(s/r)^2$ on $(0,r)$, where
\[P_0'=\frac{2\pi\cdot0.72}{\nu}\cdot0.224\times10^{-9}(r/0.0048)^\nu,\qquad A_0=2\pi U_0(0.237r)^2/r_a .\]
Here $P_0'$ is a constant. For $r\le s\le d$ use the Cauchy-Schwarz inequality and integrate the constant $c_{f_0}$ exactly. We get
\[|\mathcal P_{f_0}(s)|\le P_*=P_0'+A_0+2\pi\{0.70 B_0\sqrt{1/r-1/d}+0.237(d+r)U_0\}.\]
The required norms satisfy
\begin{align*}
	\left(\frac{B_X(f_0)_*}{2\pi\cdot0.70}\right)^2&\le\frac dr\left(\frac{g_0}{\sqrt{2\nu-1}}+\frac{2U_0\cdot0.237r}{r_a}\right)^2
	+\left(\frac{\sqrt d}r B_0+U_0\sqrt{d/r-1}\right)^2,\\
	j_{f_0}^2&\le\frac d{r^3}\left(\frac{P_0'}{\sqrt{2\nu-3}}+A_0\right)^2+\frac{P_*^2}{3r^2}\big(d/r-(r/d)^2\big).
\end{align*}

For $F$ we have
\begin{equation}\label{Eq.prof.Ftrace}
	|\mathcal P_F(d)|/d\le\sqrt{2B_XF_*j_F/d}\le16.11(F_*+j_F).
\end{equation}
Indeed, write $x=\log(s/d)$, $J=\e^{-x/2}\mathcal P_F/s$ and $T=2\pi\e^{-x/2}sv(F-c_F)/B_X$. Then $(\e^x J^2)'=2B_XJ\Im T/d-2\e^xJ^2$, where the derivative is taken in $x$. Integration from $-\infty$ to zero gives \eqref{Eq.prof.Ftrace}. Since $f=f_0+F$ on $(0,d)$, we obtain
\begin{equation}\label{Eq.prof.lastfour}
	10^9(f_*,j_f,|\mathcal P_f(d)|/d,|c_f|)\le(2.67338,5.03677,74.17071,1.0218).
\end{equation}

Finally let $(a,b,c)$ be the first three entries of a row of \eqref{Eq.prof.enter} and let $x=(10a,10b,20c)$. We claim
\begin{equation}\label{Eq.prof.enterprice}
	10^{12}d^{3/2}(aw_-+bw_++cz_1)\le r_*|x|+\frac{l_{*,1} x_1+2.371481 x_2+l_{*,3}x_3}2 .
\end{equation}
In fact, the three norms on the left after division by $10,10,20$ and multiplication by $d^{3/2}$ involve disjoint components or intervals in $\mathcal U(k)$. In the second norm the multipliers of the first, fourth and sixth components are bounded by $1,\sqrt{\mu_0/2}/D,\sqrt{0.001/128}$ on their respective intervals. The first term of \eqref{Eq.prof.enterprice} follows from \eqref{Eq.prof.ball}. For the second norm applied to $\bm l$ we may use
\[\sqrt{(b^0_1)^2+0.05(b^0_4)^2+\frac{0.95(10^{12}U_s)^2}{0.02}+\frac{0.001(b^0_6)^2}{128}} +\sqrt{(b^1_1)^2+(b^1_4)^2+\frac{0.001(b^1_6)^2}{128}}\le2.371481.\]
Here we used the bound of $l_4(f_0)$ in \eqref{Eq.prof.l} restricted to $(\delta,0.25)$. This proves \eqref{Eq.prof.enterprice}. Substitution of \eqref{Eq.prof.lastfour} and \eqref{Eq.prof.enterprice} in \eqref{Eq.prof.enter} proves the second line of \eqref{Eq.prof.energy}. Notice that we did not add the norm of $e$ in \eqref{Eq.prof.enterprice}.

\phantomsection\label{Sec.prof.compare}

We explain the choice of $e$ and the reduction of \eqref{Eq.prof.ecost}, \eqref{Eq.prof.fcost} and \eqref{Eq.prof.compsmall}. In particular, an approximate inverse of a discretized operator used to find $e$ does not occur in the estimates.

Write $Y_0=X-e$. The notation $Y_0$ in this section is independent of the family $Y_\rho$ in (E). At infinity take
\[F_\infty(s)=s+\sum_{j=3,5,7,9}\lambda_js^{-j},\qquad T=\bm1_{[8,\infty)}(X-F_\infty).\]
Here the coefficients are those in \eqref{Eq.XPOL}. Thus $T=0$. We keep $T$ in the estimates in order to make clear the allowance for a change of the approximation at infinity. Let $d_0=P$, where $P$ includes its extension to $[4,6]$. Set $Y_*=X-d_0-T$. In particular $Y_*$ contains the curvature correction $-K_0$.

On $[a_v,6]$, $a_v=1/16$, the data are $16472$ intervals $I_j=[m_j-h_j,m_j+h_j]$ and polynomials $V_j$ of degree at most $12$ in $x=(s-m_j)/h_j$. Each record in \nolinkurl{velocity.bin} consists of two endpoints, the real and imaginary parts of the thirteen coefficients in ascending order, and a further complex number added to the constant coefficient. All entries are interpreted as exact dyadic rationals. Put
\[\mu_j=V_{j+1}(-1)-V_j(1),\qquad V(s)=V_j(x)+(1+x)\mu_j/2,\qquad Y_0(s)=F_\infty(6)-\int_s^6 V(\sigma)\dd\sigma ,\]
using $F_\infty'(6)$ in place of $V_{j+1}(-1)$ on the last interval. For $s\ge6$ put $Y_0=F_\infty$. For $s\le a_v/2$ put $Y_0=Y_*$. On $[a_v/2,a_v]$ take $Y_0-Y_*$ to be the cubic polynomial matching the values and first derivatives at both ends. This gives a locally $H^2$ comparison function $e=X-Y_0$. Writing $\widehat b_k$ for the coefficients of $V$ on $I_j$, the coefficients of $Y_0$ are
\[p_k=h_j\widehat b_{k-1}/k\quad(1\le k\le13),\qquad p_0=Y_0(m_j+h_j)-\sum_{k\ge1}p_k.\]
In passing to the preceding interval one subtracts $2\sum_{k\ {\rm odd}}p_k$ from the value at the right end. This avoids accumulating errors in the derivative.

Here are sufficient checks for \eqref{Eq.prof.ecost}. Write $d_c=e-T$ and use
\begin{align}
	10^{12}(\|\mathcal U_j(d_c)\|_2)_{j=4}^6&\le(0.986,0.448,73.79),\qquad 10^{12}\|\mathcal U_6(T)\|_2\le12.9,\notag\\
	\sup_{\delta\le s\le16}\frac{10^{12}D\sqrt{1+\tau^2}\,|e|}{\sqrt s|v|}&\le1.5,\qquad \|\sqrt sR'\|_{2,(\delta,\infty)}\le8\times10^{-7},\label{Eq.prof.echeck}\\
	e(s)R'(s)&=0\qquad(s\ge16).\notag
\end{align}
Indeed $d_c,T$ have disjoint supports and $73.79^2+12.9^2<75^2$. For the holomorphic extension of $Ae$ it suffices to check
\begin{equation}\label{Eq.prof.disccheck}
	\frac1{2\pi}\int_\delta^\infty\sum_\pm\frac{|e(\sigma)|}{(|X(\sigma)\pm c_X|-r_a)^2}\dd\sigma\le U_0
\end{equation}
with $|X(\sigma)\pm c_X|>r_a$ throughout. Indeed, insert $e(s)=0$ in the formula for $Ae$. In \eqref{Eq.prof.disccheck} the part due to $T$ is at most $0.32\cdot9\times10^{-15}/(8-0.25)$ if $|T|\le9\times10^{-15}$ and $|X(\sigma)\pm c_X|-r_a\ge \sigma-0.25$ on its support.

We give another way of estimating the quantities involving $e$ alone. The difference $X-Y_0$ can be much smaller than the errors made in estimating $X$ and $Y_0$ separately. We take the difference of two polynomials before estimating either function. The improvement is particularly large in the last component of $\mathcal U(e)$.

\begin{lemma}\label{Lem.directcomparison}
	Let $Y_0$ be the curve defined above using the $16472$ velocity polynomials. It is regular on the open half-line. The two arms are embedded and disjoint. Moreover,
	\begin{align}
		10^{12}(\|\mathcal U_j(e)\|_2)_{j=4}^6&\le(0.076,0.049,0.424),\notag\\
		10^{12}\sup_{s\ge\delta}\frac{D\sqrt{1+\tau^2}\,|e|}{\sqrt s |v|}&<0.139,\qquad
		\frac{10^{12}}{2\pi}\int_\delta^\infty\sum_\pm\frac{|e|}{(|X\pm c_X|-r_a)^2}\dd s<8.12,\label{Eq.directcompare}\\
		\|e\|_1&<5.21\times10^{-14},\quad \|e\|_\infty<1.75\times10^{-13},\quad \|e'\|_\infty<1.03\times10^{-9}.\notag
	\end{align}
\end{lemma}

\begin{proof}
	First consider the extension to $[a_v/2,a_v]$. The distance of $a_v$ to the nearest node of $P$ exceeds $10^{-6}$, so $Y_*=Z_{00}$ near $a_v$. Denote by $\Delta_0,\Delta_1$ the differences in position and derivative of the integrated velocity and $Z_{00}$ at $a_v$. Direct integration from $6$ and evaluation of \eqref{Eq.continuouspoly} give
	\[|\Delta_0|<2.385\times10^{-17},\qquad |\Delta_1|<1.057\times10^{-15},\qquad \max_j|\mu_j|<3.34\times10^{-17}.\]
	Put $t=2s/a_v-1$ and $J=t^2(3-2t)\Delta_0+(a_v/2)t^2(t-1)\Delta_1$ on this interval, with $J=0$ for $s<a_v/2$. Thus $e=P-J$ for $\delta<s<a_v$.

	Subdivide $[\delta,6]$ at the endpoints of the intervals of $X_0$, at $a_v/2,a_v$ and at the endpoints of the velocity intervals. There are $30477$ intervals. On each interval $[l,b]$ write the two polynomials for $X_0$ and $e$ in the variable $x=(2s-l-b)/(b-l)$. For the first use \eqref{Eq.realjoin}, with the Taylor polynomial at $\delta$ as in Lemma~\ref{Lem.twogrids}. For the second use $P-J$ to the left of $a_v$ and subtract the polynomial for $Y_0$ from the first polynomial to the right of $a_v$. Differentiation in $s$ costs the factor $2/(b-l)$.

	On $[4,6]$ the first polynomial is the Taylor polynomial of $F_\infty+P$ of degree $30$ on the velocity interval. The half-length $h$ and midpoint $m$ satisfy $h>10^{-7}$ and $h/m<0.001$. On $|x|\le100$ the modulus of $F_\infty+P$ is less than $8$, directly by \eqref{Eq.XPOL} and the extension formula for $P$. After $j\le2$ differentiations the Taylor error on $[-1,1]$ is bounded by $8h^{-j}\sum_{k\ge31}k^j100^{-k}$.

	By \eqref{eq:seven-variation}, for $X,v$ add to the two polynomials for $X_0,X_0'$ the errors $2\times10^{-17},3.19\times10^{-10}$ on intervals meeting the seven supports of \eqref{Eq.refbasis}, enlarged to the interval $(0.0083,0.0086)$. On all the other intervals use $10^{-25},10^{-19}$. Indeed $|K_0'|\le 0.242\cdot2\times10^{-20}$ by \eqref{Eq.referr.Kbound} and the length of each support. For $e,e'$ add the latter two errors to the polynomial difference to the right of $a_v$. On the left we use $10^{-68},10^{-62}$ since the formula there is exact. For the error of the second derivative of the first polynomial as an approximation of $v'$ take $0.243$, by the bounds in the proof of Lemma~\ref{Lem.coefflinear}.

	Take $V$ to be the modulus of the constant coefficient of the polynomial for $v$ less the sum of the moduli of the remaining coefficients and the error. Define $L_\pm$ similarly for $X\pm c_X$, subtracting $r_a$ in addition. We have $V>0$ and $L_\pm>0.0004$. Denote by $W$ the sum of the moduli of all coefficients for $v'$ plus its error. For the root mean squares $E_0,E_1$ of $e,e'$ use
	\[\left(\Re\sum_{j+k\ \mathrm{even}}\frac{p_j\ol{p_k}}{j+k+1}\right)^{1/2}+\epsilon\]
	for the respective polynomial $\sum p_j x^j$ with error $\epsilon$. Thus $u=E_0/V$, $p=(E_1+Wu)/V$ bound the root mean squares of $e/v,(e/v)'$. For the three squared norms in \eqref{Eq.directcompare} sum the following bounds multiplied by $b-l$,
	\[0.02 b^2D(b)^2 p^2,\qquad 0.04 B_X^2D(b)^2u^2/l^2,\qquad 2b^5p^2 ,\]
	the first two up to $4$ and the last one after $4$. For the integral in \eqref{Eq.directcompare} use $E_0\sum_\pm L_\pm^{-2}$ before multiplication by $(b-l)/(2\pi)$. For the supremum replace $E_0$ by the sum of the moduli of the coefficients plus the error and use $\sqrt{1+\tau^2}\le1.18$ from Lemma~\ref{Lem.coefflinear}. These calculations are made with $224$ bits in \nolinkurl{comparison.py}.

	Finally the bounds on $e,e'$ allow the use of the same boxes for the separation of the two arms as in Subsection~\ref{Sec.refgeo}. In fact
	\[5.10\times10^{-12}+1.78\times10^{-18}+5.28\times10^{-28}+1.75\times10^{-13}<6\times10^{-12},\]
	and the corresponding sum for the derivative is less than $9\times10^{-8}$. The signs of the projections on the boxes therefore still hold for $Y_0'$. On $I$ the curves agree. Beyond $4$ use $\Re Y_0'>0$ together with $\Re Y_0(4)>3$ and the same projection up to $4$ starting at $2$. In particular $\Re Y_0>0.12$ everywhere, so the two arms also avoid the poles of $P_\beta$.
\end{proof}

\noindent\emph{The primitive and the four moments.}

For this computation $Y_0$ must also be checked to be regular and embedded, with the two arms disjoint and avoiding the poles of $P_\beta$. Put $c_0=1/(2\pi\ii)$ and $D_\pm W=W(s)\pm W(\sigma)$. We have
\begin{equation}\label{Eq.prof.Rcompare}
	f_0=R_0+N_e,\qquad R_0=\mathcal R(Y_0,\id),\qquad N_e=c_0\pv\int_0^\infty\sum_\pm \frac{(D_\pm e)^2}{(D_\pm X)^2D_\pm Y_0}\dd\sigma .
\end{equation}
This follows by expanding $1/D_\pm Y_0$ to the first order at $X$. All the terms containing $e'(s)$ outside the integral have cancelled.

To estimate $\mathcal J_{f_0}$ without taking absolute values of the integrand on each small interval set
\begin{align*}
	\Pi(s)&=\int_0^{32}\log|Y_0(s)^2-Y_0(\sigma)^2|\dd\sigma
	+\int_{32}^\infty\log|1-Y_0(s)^2/Y_0(\sigma)^2|\dd\sigma,\\
	\mathscr H(s)&=\Pi(s)+2\pi\Im\int_1^s Y_0'\ol{Y_0}\dd\sigma .
\end{align*}
Then $\mathscr H'=2\pi\Im(Y_0'R_0)$. Indeed, on a compact subinterval of $(0,\infty)$ subtract $\log|s-\sigma|$ near the diagonal. The derivative of the difference is $O(|s-\sigma|^{-1/2})$, by the local $H^2$ regularity and the nonvanishing of the derivative. The integral at infinity can be differentiated directly after the two arms are combined. This proves the identity since $\Im(Y_0'\ol{Y_0'})=0$. Consequently for $0<a<s$,
\begin{align}
	s\mathcal J_{f_0}(s)-a\mathcal J_{f_0}(a)&=s\mathscr H(s)-a\mathscr H(a)-\int_a^s\mathscr H(\sigma)\dd\sigma\notag\\
	&\quad+2\pi\int_a^s\sigma\Im(e'R_0+vN_e)\dd\sigma .\label{Eq.prof.pot}
\end{align}
Only differences of $\mathscr H$ are used.

Let $I_j=[a_j,b_j]$ be successive intervals in a partition starting at $a_1=a$. In the rest of this subsection these intervals need not be the intervals used for $V$. On $I_j$ denote by $\epsilon_j$ an upper bound of the root mean square of $R_0$ and by $n_j,V_j,u_j$ upper bounds of $|N_e|,|v|,|e'|$, respectively. Put
\[T_j=2\pi |I_j|(V_j+u_j)\epsilon_j,\qquad C_j=|I_j|b_j(V_jn_j+u_j\epsilon_j).\]
The variation of $\mathscr H$ on $I_j$ is at most $T_j$, so that an enclosure of $\mathscr H$ found at a single point can be used on a sequence of intervals by adding their variations. If $|\mathscr H-p_j|\le B_j$ on $I_j$, \eqref{Eq.prof.pot} gives for $s\in I_i$
\begin{align}
	s|\mathcal J_{f_0}(s)|&\le a|\mathcal J_{f_0}(a)|+2\pi\sum_{j\le i} C_j+\left|a_ip_i-ap_1-\sum_{j<i}|I_j|p_j\right|\notag\\
	&\quad+b_iB_i+aB_1+\sum_{j\le i}|I_j|B_j .\label{Eq.prof.signed}
\end{align}
Here $(s-a_i)p_i$ cancels exactly. In particular any constant can be subtracted from the $p_j$ simultaneously.

For the intervals in $0<a<b\le r$ there is a second way of using the same computation. Put $m=(b+a)/2$, $l=b-a$, $n_0=\sup_{(0,r)}|N_e|$ and
\[V_b=2\pi\cdot0.70\{g_0(b/r)^\nu+U_0+2n_0\}.\]
As $Y_0=X$ on $I$, by \eqref{Eq.prof.compsmall} and \eqref{Eq.prof.disccheck} we have $|s\mathscr H'|,|(s\mathcal J_{f_0})'|\le V_b$ on $[a,b]$. Thus
\[|b\mathcal J_{f_0}(b)-a\mathcal J_{f_0}(a)-m(\mathscr H(b)-\mathscr H(a))| \le l^2V_b/(4a)+2\pi\cdot0.70\,l n_0 .\]
In adding these relations the error in $\mathscr H$ at an intermediate endpoint is multiplied by the difference of two consecutive midpoints. If $B$ is an upper bound of $|s\mathcal J_{f_0}|$ at both endpoints, the contribution of the interval to $\|\mathcal J_{f_0}\|_2^2$ is at most $(B+lV_b/2)^2l/(ab)$. At the first endpoint use the estimate of $\mathcal J_R$ in \eqref{Eq.prof.compsmall} plus $2\pi\cdot1.51\cdot0.241s U_0$. For the latter estimate integrate the holomorphic primitive of $Ae$ vanishing at $c_X$ by parts.

There is also a useful exact identity for the moments. Let $Q_\beta(w)=(w^2+\beta^2)^{-1}$ and $\alpha_\beta=1$ if $\beta=0$, $\alpha_\beta=2$ otherwise. Then
\begin{align}
	\int_0^\infty P_\beta(Y_0)R_0\dd s&=\int_0^\infty P_\beta(Y_0)\ol{Y_0-sY_0'}\dd s\notag\\
	&\quad-c_0\left\{2\beta^2\left(\int_0^\infty Q_\beta(Y_0)\dd s\right)^2-\frac{\alpha_\beta\pi^2}4\right\}.\label{Eq.prof.rational}
\end{align}
To prove this, restrict the source and target to the same interval $(a,b)$. Interchanging them and using
\[\frac{P_\beta(z)-P_\beta(w)}{z-w}+\frac{P_\beta(z)+P_\beta(w)}{z+w} =4\beta^2 Q_\beta(z)Q_\beta(w)\]
gives the first term in braces. For sources $\sigma<a$ the error is $O(a(1+|\log a|))$ by \eqref{Eq.prof.referencechord}, separation on compact intervals and the decay of $P_\beta$ at infinity. For sources $\sigma>b$ write $s=b t,\sigma=b u$. The integrand including the measure is dominated by $C/(u^2-t^2)$ on $0<t<1<u$. In fact for $t<1/2$ use the sum of the two kernels, and for $t>1/2$ use $Y_0'(s)\to1$. By dominated convergence this gives
\[2\alpha_\beta\int_0^1\int_1^\infty\frac{\dd u\dd t}{t^2-u^2} =-2\alpha_\beta\sum_{j\ge0}\frac1{(2j+1)^2}=-\frac{\alpha_\beta\pi^2}4.\]
This proves \eqref{Eq.prof.rational}. To recover $M(f_0)$ add the integral of
\[\{P_\beta(X)-P_\beta(Y_0)\}R_0+P_\beta(X)N_e\]
to \eqref{Eq.prof.rational}. On $I_j$ the absolute value of this correction for each simple pole is bounded by $|I_j|(n_j/l_j+\epsilon_j\sup_{I_j}|e|/l_j^2)$ if both curves have distance at least $l_j$ to the pole.

On $(0,r)$ use \eqref{Eq.prof.compsmall}, \eqref{Eq.prof.disccheck} and the check
\begin{equation}\label{Eq.prof.anchor}
	10^{12}\|\mathcal J_{f_0}\|_{2,(0,r)}\le0.0067344718.
\end{equation}
With $R_*^0=10^{12}\sqrt r\,(g_0/\sqrt{2\nu+1}+U_0)$ the contributions of this interval to $10^{12}(h_i,b_i)$ are bounded by $(0.27,0.25)rR_*^0$. This follows from the triangle inequality for $f_0=R-Ae$.

On $[r,8]$ the checks are as follows. In this display the norms in $h_i,b_i,j_I,h_l,b_l,j_L$ are restricted to $[r,8]$. Write $\widehat h_i,\widehat b_i$ for the first two norms with an additional factor $1/D$ in their integrands before squaring.
\begin{align}
	10^{12}(\|Df_0\|_{2,(r,\delta)},\widehat h_i,\widehat b_i)&\le(0.09628972,0.000089562181,0.000091239323),\notag\\
	10^{12}(j_I,j_{I_m},j_L)&\le(0.0049203108,0.11451757,0.059626051),\notag\\
	10^{12}(U_m,W_m,U_s)&\le(0.49229553,0.18322949,0.06574852),\label{Eq.prof.comparefinite}\\
	10^{12}(h_l,b_l,8|\mathcal J_{f_0}(8)|/(2\pi))&\le(0.346594626,0.001604167,0.03896349).\notag
\end{align}
For the moments on the entire half-line the check using \eqref{Eq.prof.rational} is $10^{12}|M(f_0)|\le0.22046910$.

For $s\ge8$ it suffices to check
\begin{equation}\label{Eq.prof.compfar}
	|R_0(s)|\le10^{-16}(8/s)^3,\qquad\|s^{3/2}N_e\|_{2,(8,\infty)}\le1.01\times10^{-17}.
\end{equation}
Then $10^{12}\|s^{3/2}f_0\|_{2,(8,\infty)}\le F_*=0.00454$ by \eqref{Eq.prof.Rcompare}. The contributions to $10^{12}(h_l,b_l,j_L)$ are bounded by
\[6F_*,\qquad 1.001 F_*/64,\qquad 2\pi(0.03896349+1.001 F_*)/\sqrt8,\]
respectively. For the last one, the constant in $s\mathcal J_{f_0}$ at $8$ gives the first term. Use Minkowski's inequality for the integral from $8$ to $s$, then use $\int_8^\infty\sqrt{\sigma}|f_0|\dd\sigma\le10^{-12}F_*/\sqrt8$. Combining the three intervals by the Pythagorean theorem and using $D\le1.0001$ on $I$ gives \eqref{Eq.prof.fcost}.

The first bound in \eqref{Eq.prof.compfar} can be computed without a principal value at the target. Put $t=1/s$, $x=8t$ and
\begin{align*}
	P(t)&=1+\sum_j\lambda_jt^{j+1},\qquad k(t)=1-\sum_j j\lambda_j t^{j+1},\qquad
	M_n=\int_0^6(Y_0(\sigma)/8)^{2n}\dd\sigma,\\
	K(t,u)&=1-\sum_j\lambda_j\sum_{i=1}^j t^i u^{j+1-i},\qquad
	L(t,u)=\sum_j\lambda_j\sum_{i=1}^j i t^i u^{j-i}.
\end{align*}
For $0<x\le1$, if $\sup_{(0,6)}|Y_0|<6.1$ and $|P(t)|>0.9999$, the integral giving $\mathcal B(Y_0,\id)/c_0$ equals
\begin{equation}\label{Eq.prof.outercomp}
	2t\sum_{n\ge0}M_n x^{2n}P(t)^{-2n-1}+\frac1{k(t)}\log\frac{1-6t}{1+6t} +\frac t{k(t)}\pv\int_{-1/6}^{1/6}\frac{L(t,u)}{K(t,u)}\frac{\dd u}{u}.
\end{equation}
The series follows by combining the two arms. For the last two terms use signed $\sigma$, $u=1/\sigma$ and subtract $1/((s-\sigma)k(t))$. Indeed
\[F_\infty(s)-F_\infty(\sigma)=(s-\sigma)K(t,u),\qquad k(t)-K(t,u)=(u-t)L(t,u).\]
Now the principal value in \eqref{Eq.prof.outercomp} is only the pairing of the two ends at infinity. Also the coefficient of $t$ cancels exactly since $M_0=6$.

Here is one sufficient set of enclosures for this last calculation. Use $160$ nonconstant moments with sum of absolute errors at most $4\times10^{-16}$. For $|x|\le1.2$, $|u|\le1/6$, bound the sums of absolute values of terms of $1-K,L$ by $1.8\times10^{-6},2.09\times10^{-5}$, respectively, and check $|P|,|k|\ge0.9999$. Replace $1/K$ by $\sum_{j=0}^4(1-K)^j$. In integrating each positive power of $u$ against $\dd u/u$, the multiplier is $2/(j6^j)$ for $j$ odd and zero for $j$ even. The omitted terms have a factor $t^6$ before multiplication by $t$ and contribute less than $10^{-30}x^3$ for $0\le x\le1$. The discarded moments have ratio at most $0.763^2x^2$ in the geometric majorant, whence the error is less than $10^{-36}x^3$. For the expression for $R_0$ with these two truncations, conjugate coefficients instead of the argument in the transport term. If its bound on $|x|\le1.2$ is $100$, the part of degree above $320$ is bounded by $3\times10^{-23}x^3$ on $[0,1]$. A sum of absolute values below $7.5\times10^{-17}$ for the coefficients of degrees $3$ through $320$, calculated with the approximate moments, suffices. Indeed the error of each moment with $1\le n\le160$ has multiplier at most $0.042x^3$ after multiplication by $c_0$.

We describe two local error estimates for \eqref{Eq.prof.comparefinite}. On an interval $J_0$ of length $l$ containing a target $s$, let both speeds and the moduli of both chord quotients of $X,Y_0$ be bounded below by $V>0$. Suppose the absolute value of the logarithm of the ratio of the distances from $s$ to the endpoints is at most one. Put $u_1=\|e'\|_{\infty,J_0}$. Then the part of $N_e$ from the same arm on $J_0$ is bounded in modulus by
\[\frac{0.16}{V^3}\left\{u_1^2+\frac{2\sqrt l\,u_1^2}{V}(2\|X''\|_{2,J_0}+\|Y_0''\|_{2,J_0})+4\sqrt l\,u_1\|e''\|_{2,J_0}\right\}.\]
To prove it, take out $1/(s-\sigma)$ and replace the chord quotients in the remaining factors successively by their values at $\sigma=s$. For any $W$ the integral of the absolute difference of the chord quotient and $W'(s)$ divided by $|s-\sigma|$ is at most $2\sqrt l\|W''\|_{2,J_0}$. Indeed the difference is bounded by $2\sqrt{|s-\sigma|}\|W''\|_{2,J_0}/3$, and the sum of the square roots of the two distances to the endpoints is at most $\sqrt{2l}$. The constant term is integrated in the principal value sense. For separated sources the absolute value of the integrand of $N_e$ can be bounded directly by the square of a displacement bound for $D_\pm e$ divided by the three distance bounds.

We next estimate the root mean square of $R_0$ from values at finitely many points. Let $G$ be the holomorphic model, bounded by $M$ on $|z|\le3$ in the rescaled variable. Write $x_j,w_j$ for the nodes and weights of the $26$ point Gauss--Legendre rule on $[-1,1]$ and suppose $|G(x_j)-g_j|\le\eta$. Then
\begin{equation}\label{eq:gauss-rms}
 \left(\frac12\int_{-1}^1|G(x)|^2\dd x\right)^{1/2}
 \le\left(\frac12\sum_{j=1}^{26}w_j|g_j|^2\right)^{1/2}+\eta+\frac{4M\rho^{-26}}{1-\rho^{-1}},\qquad \rho=5.5 .
\end{equation}
Indeed the ellipse of parameter $\rho$ lies in the disk. Truncate the Chebyshev series of $G$ at degree $25$. The two norms of this polynomial coincide since its squared modulus on the real axis has degree at most $50$. Each of the two tails costs at most $2M\rho^{-26}/(1-\rho^{-1})$. We add the error of replacing $R_0$ by $G$ only after this calculation.

For comparison, we describe the interpolation estimate used with the earlier quadrature formulas. Suppose a holomorphic function on the disk of radius three times the half-length approximates $R_0$ with a known error on the interval. Rescale to $[-1,1]$ and denote by $M$ a bound of the holomorphic function on the disk. Interpolation at the $26$ Chebyshev zeros has uniform error at most $5\times10^{-19}M$. Indeed the ellipse of parameter $5.8$ lies in the disk, and the coefficients of degree $j$ are bounded by $2M\cdot5.8^{-j}$. Aliasing at the zeros gives a second copy of their tail. If each of the $26$ values incurs an error of at most $\eta_0$, the root mean square error of the interpolant is at most $1.254\eta_0$. This follows from exactness of the Gauss-Chebyshev formula on its squared modulus and $\dd x/2\le(\pi/2)\dd x/(\pi\sqrt{1-x^2})$. To use this method one must still enclose the errors of the holomorphic model, the source integrals, the primitive in \eqref{Eq.prof.signed} and the coefficients of $X$. We have displayed \eqref{Eq.prof.echeck}, \eqref{Eq.prof.disccheck}, \eqref{Eq.prof.anchor}, \eqref{Eq.prof.comparefinite} and \eqref{Eq.prof.compfar} separately for this reason.
\phantomsection\label{Sec.ivenergy}

We give the estimates for the comparison on target intervals, the calculation of the four moments and the comparison at infinity. In Subsection~\ref{Sec.ivpotential} we give the separate calculation for the primitive, using the potential at selected points and the bounds on each interval. We also give the calculation of the uncorrected residual used near $\delta$. We use the enclosures of the coefficients and the geometry of $X$ in the preceding sections. For the pointwise estimates on $R,\mathcal J_R$ at the center we use Lemma~\ref{Lem.refturn} and Proposition~\ref{Prop.rem}. The other uses of \eqref{Eq.prof.compsmall}, namely the estimate on $(r,d)$ and the estimate of the holomorphic function, will follow from the calculation below. In particular, one need not use a bound for $[R/s^2]$ to verify \eqref{Eq.refbands}.

We specify the splitting of $X$ in the calculation. We take $T=0$ and
\[d_0=P,\qquad Y_*=X-P .\]
Here $P$ includes its extension on $[4,6]$. On $s>\delta$ the function used as $Y_*$ is $Z_0+e_{\rm J}-K_0$. In particular it includes the variations on the seven short intervals near $0.0085$, the entire correction at the junction with the inner curve and the corrections of the curvature at the positive nodes. For $s<\delta$ we have $Y_*=X$. Although $X$ agrees with the inner curve a short distance to the right of $\delta$, the term $P$ in $d_0$ already starts at $\delta$. Since $P(\delta)=P'(\delta)=0$, no boundary term occurs at this point. The construction in Subsection~\ref{Sec.prof.compare} gives $e\in H^2$ supported in $[\delta,6]$. In particular $e\in\mathcal X$. The computations also allow for a change on $[0.04,0.08]$. We take this change to be zero.

We give details of the estimates with the pieces of the calculation in the order in which they can be verified. The comparison programs are in \nolinkurl{comp65} in the linear verification directory. We use the files prepared by \nolinkurl{RUN_BC.sh}. The calculation uses the arithmetic in Subsection~\ref{Sub.referr.round}, and also the binary format with $113$ significant bits, for which we use $u_Q=10^{-34}$. As in the calculation of $R'$, the coefficients of an auxiliary polynomial may be chosen by inexact arithmetic. Errors of every operation in \emph{comparing} that polynomial with the prescribed function must be included.

\phantomsection\label{Sub.iv.mode}

To calculate the contribution of the innermost turns we take
\[b=1/512,\qquad b_*=0.00047.\]
We use moments on $(0,b)$ and polynomials on $[b,32]$. The initial value of the primitive will be estimated by expanding the residual. We will need the following refinement of the estimate of the seventh harmonic. With $X_{\rm a}$ as in \eqref{Eq.refseries}, for $0<s\le0.00351$ we have
\begin{equation}\label{Eq.iv.seven}
	\left(\frac{|X-X_{\rm a}|}{0.235s},\frac{s|v-X_{\rm a}'|}{0.69},\frac{s^3|v'-X_{\rm a}''|}{2.1}\right) \le (5\times10^{-13},4\times10^{-12},3\times10^{-11})(s/0.007)^5.
\end{equation}
Indeed, for a term in $T^{-p-j}$ the exponent $p$ is at least $\sqrt{48}>6$. In the absolute sums for $k=0,1,2$ derivatives in $T$, use $T\ge2.9/s$ and multiply the coefficient modulus by
\[(s/2.9)^{p+j}\left(7+(p+j+2)s/2.9\right)^k .\]
After division by $0.234s(s/0.007)^5$ each bound is increasing in $s$. At $s=0.00351$ use the two sets of eleven coefficient pairs in \nolinkurl{sourceinner.py}, including their common complex factors, with the signs of the harmonics kept separate. The three bounds are $8.383\times10^{-14},5.878\times10^{-13},4.121\times10^{-12}$, respectively, by \nolinkurl{extras/bridge.py}. The factor involving the derivative of the lower order curve and its first two $T$ derivatives have modulus at most $1.2$. By the product rule the bounds after multiplication are less than $1.95\times10^{-13},1.56\times10^{-12},1.25\times10^{-11}$. Now use $s^2|T'|<2.92$ and $s^3|T''|<6$ from \eqref{Eq.refangles}. In particular
\begin{equation}\label{Eq.iv.sevenint}
	\int_0^b |X-X_{\rm a}|\dd s<2.5\times10^{-22},\qquad \int_0^b s|v-X_{\rm a}'|\dd s<1.6\times10^{-18}.
\end{equation}

For $b\le s\le q_0$ take the $2978$ polynomials of degree $48$ in \nolinkurl{newarc.bin}. The intervals are contiguous, starting at $b$, and the last ends less than $2.1\times10^{-14}$ to the right of $q_0$. We use the last polynomial only up to $q_0$. For each interval of center $m$ and half-length $H$ we compare the stored polynomial with $X_{\rm a}$ in \nolinkurl{newarcs_1228.py}. The $675$ terms are those of \eqref{Eq.refseries}. The phase intervals in \nolinkurl{native_rows.json} contain the corresponding coefficients and exponents in \nolinkurl{actual_parameters56.json}, as checked in \nolinkurl{extras/arc_check.py}.

Here are the details of this comparison. On $|s-m|\le4H$ we have $|\Im\theta|<0.9$, by using $4B_XH/(m(m-4H))$ for the term $B_X/s$. The absolute sum in $X_{\rm a}-c_X$ is less than $0.02$. Group exponents within $7\times10^{-23}$ of their common rounded value. Since $|\log s|<7$, the error is bounded by $5.03\times10^{-22}$ times the absolute sum. Expand the slow powers about $m$ to degree $12$. On the circle $|s-m|=m/8$ use $(1.125m)^p$ for $|s^p|$. For each harmonic keep the exponential factor unexpanded in estimating this error, using $\e^{0.9|n|}$ on the smaller disk. Thus the error on the disk, in addition to that of grouping, is bounded by
\[
 \frac{(32H/m)^{13}}{1-32H/m}\sum_{p,n}|a_{p,n}|(1.125m)^p\e^{0.9|n|},
\]
where $a_{p,n}$ is the coefficient of $s^p\e^{\ii n\theta}$. The total is less than $2\times10^{-23}$. For its derivatives use Cauchy's estimate with radius $3H$. Finally expand the products with the exponential to order $56$ and subtract the stored polynomial before taking absolute values. For the tail use \eqref{Eq.referr.ct} with the bound $0.02+2\times10^{-23}$ on the disk of radius $4H$. The resulting bounds for orders $0,1,2$ before adding \eqref{Eq.iv.seven} are
\begin{equation}\label{eq:arc-radii}
 1.54\times10^{-17},\qquad 3.19\times10^{-14},\qquad 2.35\times10^{-8}.
\end{equation}

We explain the integration of the oscillatory powers used in the moments. Let $h=b$, $x=s/h$, $p\ge0$ and $n\in\Z$. Put
\[I(p,n)=\int_0^h x^p\e^{\ii n\theta(s)}\dd s,\quad D_x=x\partial_x,\qquad P_l(t)=\prod_{j=0}^{l-1}(t+p+2+j).\]
We have $I(p,0)=h/(1+p)$. For $n\ne0$ write $y=h/(\ii nB_X)$, $f=\e^{\ii n\varphi(hx)}$. Use
$\e^{\ii n B_X/(hx)}=-yx^2\partial_x(\e^{\ii n B_X/(hx)})$ and integrate by parts $N$ times. The lower endpoint gives zero each time. We obtain
\begin{align}
	I(p,n)&=-h\e^{\ii n\theta(h)}\sum_{l=0}^{N-1}y^{l+1}
	\frac{P_l(D_x)f(1)}{f(1)}+E_N,\notag\\
	|E_N|&\le \frac{h|y|^N}{1+p+N}\sum_{j=0}^N[t^j]P_N(t)\,A_j .\label{Eq.iv.power}
\end{align}
Here $A_0=1$ and
\[A_j=|n|\sum_{k=1}^j\binom{j-1}{k-1}A_{j-k}\sum_\lambda|d_\lambda|h^\lambda\lambda^k .\]
Indeed $|D_x^j f|\le A_j$ by differentiating $D_xf=\ii n f D_x\varphi$. Keeping the signs and replacing $|n|$ by $\ii n$ gives the recurrence for $(D_x^j f)(1)/f(1)$. The notation $[t^j]$ denotes a polynomial coefficient.

Let $h_*=b_*$ and set
\[m_j(h)=\int_0^h\left(\frac{X_{\rm a}-c_X}{h_*}\right)^j\dd s,\qquad X_{\rm a}-c_X=a_X h x\e^{\ii\theta}(1+U).\]
We use \eqref{Eq.iv.power} with $N=15$ for $1\le j\le128$. Write $w$ for the sum of the moduli of the coefficients of $U$, including the errors below. Then $w<0.004$, $a_Xh(1+w)<h_*$ and $a_X(1+w)<0.237$. Form $A_l^*=\binom{128}lU^l$ for $0\le l\le19$. In the expansion of $(1+U)^j$ multiply $A_l^*$ by $\binom jl/\binom{128}l$. The omitted terms have absolute sum at most $\exp(128w)(128w)^{20}/20!$.

Round each exponent $p$ of $x$ in $U$ to a multiple $\widetilde p$ of $10^{-26}$. Zero stays fixed and the positive exponents before and after rounding exceed $0.15$. Since $\sup_{0<x<1}x^{0.15}|\log x|<3$, the error is bounded by $3|p-\widetilde p|$ times the coefficient modulus. In $U$, the successive $A_l^*$ and the combined sum for $(1+U)^j$, omit terms smaller in modulus than $8\times10^{-24}$, $5\times10^{-26}$ and $8\times10^{-23}$, respectively, adding the sum of their moduli to the error. If the retained part of $A_{l-1}^*$ has absolute sum $a$ and the errors of $A_{l-1}^*,U$ are $e,d$, the error before omission in $A_l^*$ is bounded by $(129-l)(ew+ad)/l$. The uniform error of each binomial expansion contributes at most $h(a_Xh/h_*)^j$ times this error to $m_j(h)$.

Use \eqref{Eq.iv.power} term by term, including its remainder. The calculation in \nolinkurl{inner128_1228.py} with $192$ bits bounds the distance to each of the $128$ stored complex numbers by the corresponding radius in \nolinkurl{newmom.bin}. The sum of these radii gives
\begin{equation}\label{Eq.iv.momenterror}
	\sum_{j=1}^{128}|m_j(b)-\widehat m_j(b)|<2.70\times10^{-19}.
\end{equation}
Here $m_0(b)=b$ is exact. The errors in \eqref{Eq.iv.sevenint} must still be included.

\phantomsection\label{Sub.iv.data}

Let $I_i=[a_i,b_i]=[m_i-h_i,m_i+h_i]$, $J_i=[A_i,B_i]$ be as in Subsection~\ref{Sub.referr.mesh}. In the main calculation we take $468169$ intervals from $b$ to $32$ and all $439710$ intervals with $a_i<8$, $b_i\ge r$ as targets. The rule for the lengths is given in \nolinkurl{geom4.h}, function \texttt{models} with parameters $0.83,0.018$. It uses smaller steps near $0.395$, $0.5$, $4$ and $6$ and moves four endpoints to $1/32,1/16,4,6$. Only the following properties of the partition are used. The intervals are consecutive, the endpoints are multiples of $2^{-48}$ and the intervals between $a_v$ and $6$ coincide with those in \nolinkurl{velocity.bin}. For every target
\[h_i>1.3\times10^{-9},\qquad 6h_i<m_i-A_i,B_i-m_i<8h_i .\]
We suppress $i$ on $I_i,J_i$ when there is no ambiguity. We write $l=B_i-A_i$, $\varsigma=\max\{m_i-A_i,B_i-m_i\}/h_i$ and $x=(s-m_i)/h_i$.

There are two choices of polynomial on each interval. The first, $Z_i^0$, is made as in Subsection~\ref{Sub.referr.mesh}, with an exception for $A_i>4.000001$ where we take the Taylor polynomial of degree $13$ of $F_\infty$. The second, $Z_i$, equals $Z_i^0$ on the intervals to the left of $a_v$ and is obtained from the velocity data on $[a_v,6]$ and the Laurent coefficients to the right of $6$. In the last two cases the constant and linear coefficients of $Z_i$ are each stored as a sum of two double precision numbers. In \eqref{Eq.referr.sep} we use only the first part of the constant for the center and add the modulus of the second part to the radius. We use both parts in evaluating the polynomial.

We need bounds for the first two derivatives as well as the position. On $I_i$ write $E_{ki},e_{ki},d_{ki}$ for bounds for the derivatives of order $k$ of
\[X-Z_i,\qquad Y_0-Z_i,\qquad X-Y_0,\]
respectively. On $J_i$ denote the bounds, still with polynomial $Z_i$, by $E_{ki}^*,e_{ki}^*,d_{ki}^*$. For $k=0,1$ these are pointwise bounds. For $k=2$ the bounds may be root mean squares, with a separate allowance for $K_0''$ as specified below. We also use a pointwise bound $E^{**}_{2i}$ for $(X-Z_i+K_0)''$ on $J_i$. These seven sets of numbers correspond to \texttt{E}, \texttt{eBase}, \texttt{eCorr}, \texttt{D}, \texttt{dBase}, \texttt{dCorr} and \texttt{peak}. We describe how to verify them.

\begin{enumerate}
	\item[(i)] Compare $Z_i^0$ with the terms of $Y_*$ by the intersection rule of Subsection~\ref{Sub.referr.round}. For the Taylor pieces use the sums $A_k$ there. The following allowances for translation and the change in the normalized variable suffice,
	\[6\times10^{-17}A_0+3\times10^{-16}d_0' A_1,\qquad 3\times10^{-16}(A_1+d_0'A_2),\qquad 1.15\times10^{-14}A_2 ,\]
	where $d_0'$ is the half-length of the Taylor piece. Indeed the arithmetic error is at most $\gamma_{400}(u_L)A_k$, the change in the variable at most $1.4\times10^{-16}$, and the relative change in the half-length at most $1.2\times10^{-16}$. Use the mean value theorem before increasing the radius by $1.4\times10^{-16}$. Each positive power of degree at most $48$ in the majorant then increases by a factor less than $1+10^{-14}$. For a dyadic center and half-length from the table on $[8,32]$, $6\times10^{-17}A_k$ suffices. Use the direct comparisons in Subsection~\ref{Sub.referr.round} on the eight very short pieces.

	On each intersection we may take the smaller of the sum of the absolute coefficients of a polynomial difference and the maximum of the moduli of its degree $48$ Bernstein coefficients. The latter bound includes an additional $10^{-15}$ times the former sum. Indeed the coefficients of $x^k$ in the Bernstein basis on $[-1,1]$ are
	\[B_{jk}=\binom{48}k^{-1}\sum_{l=0}^k(-1)^l\binom{48-j}l\binom j{k-l}.\]
	The sum without the signs equals the denominator, by the binomial theorem. The integers through this summation are smaller than $2^{48}$ in modulus, so even the sum of the absolute errors in the subsequent dot product is bounded by the stated allowance. This comparison is made separately for each derivative.

	For $A_i>4.000001$, the terms to be estimated in $F_\infty$ are $l_jm_i^{-j}\binom{j+k-1}k(-h_i/m_i)^k$. The largest relative radius $\varsigma h_i/m_i$ here is less than $0.06$. For the tail use twice the first omitted term in the absolute sum after differentiation. For $k\le13$ replace $|l_j|$ by the radius of its disk plus $4\times10^{-16}$ times the modulus of its center. Allow in addition $(3\times10^{-20},2\times10^{-16},10^{-18})$ for addition to the straight line and conversion of the constant and linear coefficients. The small part of the constant is computed by subtracting the rounded constant from $m_i$ first.

	\item[(ii)] In the bounds for $Y_*-Z_i^0$, include $(5\times10^{-18},5\times10^{-10},0.083)$ whenever the interval meets $[\delta,\delta+10^{-7}]$. This covers the joining correction. The bounds $10^{-26},2\times10^{-20}$ suffice for $|K_0|,|K_0'|$ since the term with $j=0$ is absent. The program allows $3\times10^{-15}$ in the second bound to the left of $0.0070001$. Use \eqref{Eq.referr.Kbound} for the curvature, separating its $L^2$ cost from the root mean square of the other terms. On the new intervals below $q_0$ we already included \eqref{Eq.iv.seven}. For an interval meeting $(0.00455,0.00698)$ the additional allowances $10^{-11}$ and $3\times10^8$ for the first and second derivatives also suffice if the bound $10^{-34}$ for a background error is used only for position. Indeed the second derivative is bounded by the positive coefficient sum of the old Taylor piece plus $2.1/s^3$, less than $3\times10^8$ there. For the first derivative use the difference quotient to one side on a distance $10^{-20}$ in the same piece, with error at most $2\times10^{-14}+1.5\times10^{-12}$. On the remaining interior pieces at which only the position is used, no derivative estimate of such an error is needed.

	For $d_0$ use the Bernstein bounds for $P$. On $[4,6]$ use $|P(4)|<2\times10^{-17}$ and bounds $1,10,100$ for its extension factor and its first two derivatives. Thus the allowances $(1.96\times10^{-13},5.3\times10^{-13},6\times10^{-11})$ there suffice. No term is needed for $s\ge6$. Add the bounds for $d_0$ and $Y_*-Z_i^0$ to bound $X-Z_i^0$.

	\item[(iii)] For $a_i\ge a_v$ compute the coefficients of $Y_0$ as in Subsection~\ref{Sec.prof.compare} with $113$ significant bits. For the $16472$ velocity polynomials the absolute coefficient sums are less than $12$ and $\max|\mu_i|<3.34\times10^{-17}$. Thus intermediate position sums have moduli less than $80$. At $50$ additions per interval even the sum of the errors of all the endpoint updates is less than $10^{-25}$. In this bound one can also include formation of the nonconstant coefficients since the errors in forming $\mu_i$ are local, and each nonconstant coefficient contains a factor $h_i$. Errors in $F_\infty(6),F_\infty'(6)$ from the four coefficient disks are less than $6\times10^{-21}$ each. The derivative error enters only the last interval before integration. In \nolinkurl{polar.h}, form $Z_i$ by conversion to double precision with the two low parts specified above. Sum the moduli of the coefficient differences for orders $0,1,2$, with the factors $1,k/h_i,k(k-1)/h_i^2$, respectively. To obtain $e_{ki}$ add
	\[2\times10^{-20},\qquad 2\times10^{-20},\qquad 10^{-19}+\bm1_{\{b_i=6\}}10^{-20}/h_i .\]
	Indeed $10^{-6}<h_i<0.1$. For $a_i\ge6$ the $13$th degree expansion is made directly in the same precision. Here $h_i/m_i<0.01$ and even after two derivatives twice the first omitted term is less than $2\times10^{-26}$ after summation in $j$. The resulting three upper bounds on $[a_v,32]$ are less than $2.01\times10^{-20},1.75\times10^{-18},8.34\times10^{-13}$, respectively.

	To estimate $X-Z_i$, add the bounds for $Z_i^0-Z_i$ by absolute coefficient sums on radii $1$ and $\varsigma$, including the low parts. On $[a_v,6]$ use $e=d_0+(Y_*-Z_i^0)+(Z_i^0-Z_i)+(Z_i-Y_0)$. For bounds on $J_i$ take a maximum over the seven intervals for the last three terms, using separately the $L^2$ bound of $K_0''$. The maximum of bounds for the root mean square on the seven intervals bounds the root mean square on their union.

	\item[(iv)] At $a_v$ we use the differences of the integrated velocity and $Z_{00}$ in Lemma~\ref{Lem.directcomparison}. They are less than $2.385\times10^{-17}$ and $1.057\times10^{-15}$, respectively. On $[a_v/2,a_v]$ the joining polynomial is $t^2(3-2t)\Delta_0+(a_v/2)t^2(t-1)\Delta_1$, $t=2s/a_v-1$. In particular the three bounds
	\[4\times10^{-17},\qquad 4\times10^{-15},\qquad 6\times10^{-13}\]
	suffice, using $\max_{[0,1]}t^2(1-t)=4/27$. Add these to the costs of $Y_*-Z_i^0$ and $d_0$ on the intervals in question.

	\item[(v)] It remains to estimate $Y_0-Z_i$ on $J_i$ when $B_i>a_v$. Translate $Z_i$ to the variable of $I_j\subset J_i$. Use the absolute sums of the first and second derivatives of its difference from $Z_j$, plus $e_{1j},e_{2j}$, respectively. Denote the resulting bounds by $d_{1j}^{(i)},d_{2j}^{(i)}$. If $A_i\ge a_v$ both bounds are pointwise. The translation in $113$ bits incurs errors less than $10^{-21},10^{-16}$, respectively. Indeed the sum of the moduli of the translation and scaling parameters is less than $8$, and the absolute first derivative sum at twice this radius is less than $100$. Even $\gamma_{10000}(u_Q)$ times $100$ and $100\cdot13/h_i$ suffices within these bounds. For $J_i$ crossing $a_v$ the bound for the second derivative is again a root mean square with $K_0''$ included separately.
\end{enumerate}

There is a loss if in (i) we use the errors of the auxiliary arcs near $0.025$ on both sides of the comparison. For the indices $435800\le i<451177$, starting with index zero, this gives two ratios exceeding one. In \nolinkurl{exact_subset_1228.py} intersect $I_i,J_i$ directly with the intervals of the defining polynomials. On each intersection translate both polynomials to the same interval, adding the signed joining polynomial before subtraction. Sum the absolute coefficients after differentiation, subdividing into at most $256$ equal parts. For the second derivative sum the squares with the lengths of the intersections before division by the total length. The separate estimate for $K_0''$ is unchanged. This replaces the three bounds for $Y_0-Z_i$ on $I_i$ and the bounds of orders one and two on $J_i$. The maximum ratios to their respective allowances are less than
\begin{equation}\label{eq:arc-replacement}
 (0.520,\ 0.999980,\ 0.999999,\ 0.99999999,\ 0.999836).
\end{equation}
The estimates for the other differences on these intervals still use \nolinkurl{curve468_overlay_1228.py}. On the remaining intervals we use \nolinkurl{curve468_1228.py} for all the comparisons.

Take $V,\widehat V,W,\widehat W,V_+$ from \eqref{Eq.referr.V} with $E_{1i}^*$ for the first derivative error and $Z_i$ for the polynomial. For $Y_0$ we use the same lower bound as for $X$. Indeed the checks in \nolinkurl{balance.cc} give
\begin{align}
	e_{0i}\le1.000001E_{0i},\qquad d_{0i}&\le1.005 E_{0i},\notag\\
	e_{1i}^*\le1.000001 E_{1i}^*,\qquad E_{1i}^*&<10^{-6}V
	\quad\text{on the targets}.\label{Eq.iv.comparison}
\end{align}
The $10^{-8}$ relative allowance in $V,\widehat V$ covers this change and the low part of the linear coefficient, of relative size less than $2\times10^{-16}$. Write
\[\mathcal W_i=W+E^{**}_{2i}+0.243+10^{-8}.\]
This bounds $|v'|$ on $J_i$ by \eqref{Eq.referr.Kbound}. Where $A_i\ge0.00698$ we have $d^*_{2i}<0.000002\mathcal W_i$ before the separate allowance for $K_0''$. In particular we may use $2\mathcal W_i$ as a bound for the root mean square of $Y_0''$ there. Indeed, even where $K_0''$ has to be added to the difference, we can use the pointwise estimate $|K_0''|<0.242$ once.

For $I_i$ intersecting $[\delta,6]$ use the numbers
\[x_i=d_{0i}/V,\qquad p_i=d_{1i}/V+\mathcal W_i d_{0i}/V^2,\qquad g_i=(1+b_i^2)^{3/2}.\]
These are upper bounds for $|e/v|$, $|(e/v)'|$ and $D^2$. For the squared norms in \eqref{Eq.prof.echeck}, sum $2h_i g_i(0.02 b_i^2p_i^2)$ and $2h_i g_i\,0.04(2.91x_i/a_i)^2$ over $a_i<4$ and $4h_ib_i^5p_i^2$ over $b_i\ge4$. In \eqref{Eq.prof.disccheck} take $L_{i,\pm}=|z_i\pm c_X|-r_i(1)-E_{0i}-10^{-13}-r_a$, where $z_i$ is the center used for the disk of $Z_i$ and $r_i$ its radius function. We have $L_{i,\pm}>10^{-4}$. For $s\ge6$ the assertion on the distances follows directly from $F_\infty$. The first sums in \nolinkurl{complete.cc}, enlarged on the right, give
\begin{align}
	10^{12}(\|\mathcal U_j(e)\|_2)_{j=4}^6&\le(0.98529,0.44751,73.78),\notag\\
	10^{12}\max_i 1.18 x_i\sqrt{g_i/a_i}&\le1.417,\qquad
	0.16\sum_{i,\pm}2h_i d_{0i}/L_{i,\pm}^2<2.177\times10^{-11},\notag\\
	\|e\|_1&<7.47\times10^{-13},\qquad
	\|e\|_\infty<1.13\times10^{-12} .\label{Eq.iv.ecost}
\end{align}
For the maximum we have used $\sqrt{1+\tau^2}\le1.18$ in \eqref{Eq.prof.hgeom}. This proves \eqref{Eq.prof.disccheck}. By the derivative estimate in \eqref{Eq.referr.main} and $e=0$ on $[6,\infty)$ we also obtain \eqref{Eq.prof.echeck}. No estimate for a product of two second derivatives is needed.
\phantomsection\label{Sec.more.intervalenergymodel}

\phantomsection\label{Sub.iv.local}

For a while let $Z$ denote $Z_i$, $Y$ either $Y_0$ or $X$, and $I=I_i$, $J=J_i$. Put
\[L(Y)=\pv\int_J\frac{\dd\sigma}{Y(s)-Y(\sigma)},\qquad u_1=\|(Y-Z)'\|_{\infty,J},\qquad u_2=\|(Y-Z)''\|_{2,J}.\]
We use $V$ for a common lower bound of the speeds and the moduli of the chord quotients, and $W$ for a bound for $|Z''|$. In addition to \eqref{Eq.referr.c1} we have
\begin{equation}\label{Eq.iv.local}
	\frac{\|L(Y)-L(Z)\|_{2,I}}{\sqrt{2h_i}}\le \frac{u_1}{V^2}\left(2+\pi\sqrt{\frac l{2h_i}}+\frac{lW+\tfrac43\sqrt l\,u_2}V\right).
\end{equation}
This bound is useful near the center since $u_2$ is multiplied by $u_1$.

Indeed, put $E=Y-Z$, and denote the chord quotients by $D_Y,D_Z$. The difference of the integrands is
\[\frac{E(\sigma)-E(s)}{(\sigma-s)^2D_YD_Z}.\]
Replace the product in the denominator by $Y'(s)Z'(s)$. Integration by parts gives two endpoint terms bounded by $u_1$ and $\pi$ times the Hilbert transform of $\bm1_J E'$, all divided by $Y'(s)Z'(s)$. The Hilbert transform has norm one on $L^2$. The error in this replacement is bounded by
\[\frac{u_1}{V^3}\int_J\left(W+\int_0^1(1-t)|E''(s+t(\sigma-s))|\dd t\right)\dd\sigma .\]
The double integral involving $E''$ is bounded by $\sqrt l\,u_2\int_0^1(1-t)t^{-1/2}\dd t$, as required.

For $Y=Y_0$ and $A_i\ge a_v$ there is one more estimate. For $j>i$ let $x_j=a_j-b_i$, $l_j=2h_j$, $w=B_i-b_i$, and put
\[K_+=d^{(i)}_{2,i+1} l_{i+1}\left(1-\frac{l_{i+1}}{2w}\right) +\sum_{j=i+2}^{i+3}(d^{(i)}_{1j}+e_{1i})l_j(1/x_j-1/w).\]
Define $K_-$ in the same way on the left. We claim that
\begin{equation}\label{Eq.iv.sharp}
	\|L(Y_0)-L(Z)\|_{\infty,I} \le\frac{e_{1i}(1+l(W+e_{2i}^*)/V)+l e_{2i}+K_++K_-}{V^2}.
\end{equation}
To prove this, first replace $E(\sigma)-E(s)$ by $(\sigma-s)E'(s)$. In the resulting principal value integral freeze both chord quotients at the diagonal as before. The endpoint logarithm has modulus less than one. The price for the change of the chord quotients is at most $l(W+e^*_{2i})e_{1i}/V^3$. For the error in the numerator we have to estimate
\[\int_J\frac{|E(\sigma)-E(s)-(\sigma-s)E'(s)|}{(\sigma-s)^2}\dd\sigma .\]
In the first derivative integral for the numerator, the portion of the segment from $s$ to $\sigma$ lying in $I$ costs at most $e_{2i}|\sigma-s|^2/2$. On the right outside $I$, replace $E'(s)$ by $E'(b_i)$, paying the additional part of the same quadratic bound with $e_{2i}$ on the full segment. By changing the order, the remaining integral is bounded by
\[\int_{b_i}^{B_i}\left(\frac1{t-b_i}-\frac1w\right)|E'(t)-E'(b_i)|\dd t.\]
Indeed the weight $1/(t-s)-1/(B_i-s)$ increases with $s\le b_i$. Use $d^{(i)}_{2,i+1}(t-b_i)$ for the difference on the first interval and $d^{(i)}_{1j}+e_{1i}$ on the next two. This gives $K_+$. The calculation on the left gives $K_-$ and proves \eqref{Eq.iv.sharp}.

For $Y=Y_0$, take $u_1=e_{1i}^*$ and $u_2=\sqrt l\,e_{2i}^*+\tau_i$, where $\tau_i$ equals $5\times10^{-9},2\times10^{-11},10^{-14}$ according as $A_i\le0.0070001$, $0.0070001<A_i\le4.0001$ or $A_i>4.0001$. This includes the separate cost of $K_0''$ by \eqref{Eq.referr.Kbound}. On $A_i<0.00698$ add $3\times10^8\sqrt l$ to $u_2$. Use the analogous choice with $E_{ki}^*$ for $Y=X$. Let $L_0$ equal $0.16$ times the minimum of the right side of \eqref{Eq.iv.local}, the bound \eqref{Eq.referr.c1} when $A_i\ge0.00698$ and \eqref{Eq.iv.sharp} when applicable, increasing $\pi,4/3$ to $3.142,1.34$ in the first two formulas.

\phantomsection\label{Sub.iv.model}

We apply the construction in Subsection~\ref{Sub.referr.ext} to $Z_i$, using $b$ for the left endpoint and $Y_0$ for the curve to be estimated. Write $g_C=g_C(1)$ and form $S_k,U_k$ as there. For $U_k$ we use $e_{0i},e_{0j}$, and write $U_k^X$ for the same sum with $E_{0i},E_{0j}$. With $r_i$ as above put
\[d_\circ=\min_\pm|z_i\pm c_X|-r_i(3),\quad r_\circ=d_\circ-b_*,\quad \kappa=\max_C\frac{E_{0i}+\max_{j\in C}E_{0j}}{g_C}.\]
The subdivision in \nolinkurl{tree4.h} gives the following bounds, with at most $856$ groups at one target,
\begin{align}
	g_C(3)&>2.7\times10^{-8},\quad r_C/(g_C+r_C)<0.281,\quad \kappa<2\times10^{-6},\notag\\
	d_\circ&>0.00057,\qquad |z_i|+r_i(3)<8.05,\quad \widehat V>0.92|Z_i'(m_i)|,\qquad \widehat V>0.4.\label{Eq.iv.sep}
\end{align}
In particular the separated integrals have no singularities. This also verifies the required geometry of $Y_0$. For two parameters below $\delta$ use $Y_0=X$. If one parameter lies in $[\delta,6]$ and the other in $[b,32]$, use \eqref{Eq.iv.sep}, \eqref{Eq.iv.comparison} and the common chord bound on $J_i$. The distance of the first point to either center is bigger than $0.0016$, whereas $|X-c_X|<0.00047$ on $(0,b)$. Beyond $6$ use $F_\infty$, with $\Re F_\infty'>0.99$. We have $|X|,|Y_0|<6.01$ on $(0,6]$. For the poles the test
\[\min_\pm |z_i\pm\ii\beta|-r_i(1)-\max(E_{0i},e_{0i})>0.16\]
holds on $[b,32]$ for each $\beta$, and the other intervals follow from the estimates at the two ends. Thus $Y_0$ is regular and embedded and both arms avoid each other and the poles. In these tests one can use the extrema over the intervals in \nolinkurl{geom4.h} immediately after \texttt{rungeom}.

Use the model in Subsection~\ref{Sub.referr.interp} for the first residual with polynomials $Z_i$, and with the following expression in place of \eqref{Eq.referr.deep},
\[\sum_{\gamma=\pm1}\frac1{w-\gamma c_X} \sum_{j=0}^{128}\widehat m_j(b)\left(\frac{\gamma b_*}{w-\gamma c_X}\right)^j,\qquad w=Z_i(s).\]
On $|s-m_i|\le3h_i$ the sum of absolute values for each sign is less than $3.5\cdot0.00057/d_\circ$. It suffices to check this with $0.00057$ in the denominators. Put $Q=m_i+3h_i$. With $m_1$ as in \eqref{Eq.referr.localM} the model is holomorphic on this disk with bound
\begin{equation}\label{Eq.iv.M}
	M=|z_i|+r_i(3)+Q V_++0.16\{S_1(3)+11+m_1\}.
\end{equation}
Here one can use $7$ at the left end and $2.2$ at the right end. We check $M<1000$.

The transport error is bounded by $F_0=e_{0i}+b_i e_{1i}$. With $\xi=0.237b/d_\circ$ the error in the nonlocal integrals, including the factor $c_0$, is bounded by
\begin{align}
	A_0=0.16\bigg\{1.001U_1&+\frac{6\times10^{-19}}{d_\circ}
	+\frac{5\times10^{-22}}{r_\circ^2}
	+\frac{0.004}{130d_\circ}\frac{\xi^{129}}{1-\xi}\notag\\
	&+\left(\frac{0.004}{r_\circ^2}+0.14\right)e_{0i}\bigg\}.\label{Eq.iv.A0}
\end{align}
For the groups use \eqref{Eq.iv.comparison} and $\kappa$ in \eqref{Eq.iv.sep}. For the deep part use \eqref{Eq.iv.sevenint}, \eqref{Eq.iv.momenterror} and $|X_{\rm a}-c_X|<0.237s$. The first omitted power gives an additional factor $1/130$ from integrating $(s/b)^{129}$. For $\sigma\ge32$ the integral of the absolute derivatives of the kernels in either variable is bounded by $2\int_{32}^\infty(\sigma-17)^{-2}\dd\sigma<0.14$. The error from the radii of the four Laurent coefficients is less than $5\times10^{-22}$ and is covered by the margin in $6\times10^{-19}/d_\circ$.

We next give the bound for $N_e$. Write $u_1^e=d_{1i}^*$, $u_2^e=d_{2i}^*+\bm1_{\{B_i>0.42\}}10^{-7}$ and put
\begin{align*}
	n_i^0={}&0.16\left\{1.001\kappa U_1^X+
	(0.0071/r_\circ^3+1)d_{0i}^2+3\times10^{-27}\right\}\\
	&+\frac{0.16\bm1_{\{A_i\ge0.00698\}}}{V^3}
	\left\{(u_1^e)^2(1+4.1l\mathcal W_i/V)+4l u_1^e u_2^e\right\}.
\end{align*}
Then
\begin{equation}\label{Eq.iv.N}
	\sup_{I_i}|N_e|\le n_i=1.011n_i^0+\bm1_{\{B_i>a_v\}} \frac{0.16\cdot4\sqrt l\,u_1^e}{V^3}\cdot1.55\times10^{-11}.
\end{equation}
Indeed for a group, bound one factor of the numerator divided by a distance by $1.005\kappa$ and use the sum $1.005U_1^X$ for the remaining factors. The multiplier $1.001$ covers the three denominator errors and $1.005^2<1.011$. At both ends the source displacement vanishes. Use $2b<0.004$ and the distances $r_\circ-1.000001\times10^{-8}$ and $\sigma-17$ there. The local term vanishes for $A_i<0.00698$ since then $B_i<\delta$. In the local estimate at the end of Subsection~\ref{Sec.prof.compare}, expand the two inverse chord quotients of $X$ by using $|v'|\le\mathcal W_i$. Each costs at most $l\mathcal W_i/2$ before division by the speed. For $Y_0$ one can use the sharper bound
\[\int_{J_i}\frac{|D_{Y_0}-Y_0'(s)|}{|\sigma-s|}\dd\sigma \le\frac43\sqrt l\,\|Y_0''\|_{2,J_i}\]
by the proof of \eqref{Eq.iv.local}. Thus the coefficient $4.1$ suffices since $1+8/3<4.1$. For $B_i\le a_v$ the curvature correction cancels in $e$. For $B_i>a_v$ add the separate $L^2$ bound $1.53\times10^{-11}$ to $\sqrt l\,u_2^e$. This proves \eqref{Eq.iv.N}.

\phantomsection\label{Sub.iv.round}

In \nolinkurl{gaussY_1228.cc} the orders of Gauss quadrature on the grouped source intervals, the target, the regularized local integral and the interval at infinity are $16,26,28,32$, respectively. For each rule \nolinkurl{gauss_constants_resolve_1228.py} encloses the Legendre roots and weights and compares them with the hexadecimal constants in \nolinkurl{quadr.h} and \nolinkurl{gauss_1228.h}. This includes the error $2^{-64}|c|$ in rounding a stored rational $c$. The maximum node error is less than $7\times10^{-19}$ and the sum of the absolute weight errors is less than $6\times10^{-18}$.

For the target rule all weights exceed $0.006$. Thus the relative change in the discrete norm due to the weights is less than $10^{-15}$, covered by the factor $1+10^{-11}$ in the evaluation of this norm. At the target nodes Cauchy's estimate on circles of radius one gives $|G'|\le M$, also along the segments joining the nodes to their rounded values. The cost of moving the nodes and of truncating in \eqref{eq:gauss-rms} is at most
\[
 M\left(7\times10^{-19}+\frac{4\cdot5.5^{-26}}{1-1/5.5}\right)<10^{-18}M .
\]
The allowance $5\times10^{-18}M$ covers these two errors. We keep the errors of integration in the source variable separate.

We detail also the calculation with the earlier interpolation rule on $I_i$. The formulas in \nolinkurl{tree4.h}, \nolinkurl{model4.h} use $16$ point Gauss quadrature on each source interval of a group, $24$ point Gauss quadrature in the regular part of the local integral and at infinity, and $26$ Chebyshev zeros in the target interval. The dyadic constants in \nolinkurl{quadr.h} can be checked as follows. For each Gauss node check opposite signs of the Legendre polynomial at distance $1.2\times10^{-19}$ on the two sides of the stored number. The intervals are disjoint. Bisect $72$ times and enclose the weight by $2(1-x^2)/(nP_{n-1}(x))^2$ with the Legendre normalization $P_{n-1}(1)=1$. The other nodes are obtained by enclosing $\cos((j+1/2)\pi/26)$. Checking both the hexadecimal rationals and the values rounded to $64$ significant bits for this earlier rule gives maximum node error $5\times10^{-20}$ and sums of absolute weight errors below $2.72\times10^{-19}$. We use $1.2\times10^{-19}$ and $10^{-18}$, respectively.

For each group take the discrete moments in \eqref{Eq.referr.group} through $j=31$. The zeroth moment is the exact sum of the lengths. All partial sums are multiples of $2^{-48}$, at most $32$, and therefore exact in double precision. For $1\le j\le31$ the total arithmetic error of a moment is at most
\begin{equation}\label{Eq.iv.momround}
	(1.6\times10^{-16}+9.5\times10^{-18}j)w_C .
\end{equation}
Indeed, first take the difference of the centers and evaluate the nonconstant terms by Horner's rule in extended precision. Add the two low parts, multiplying the low part of the linear term by the node. In units of $r_C$ the change of node costs at most $13\cdot1.2\times10^{-19}$ times $1+10^{-14}$ and the arithmetic costs at most $\gamma_{40}(u_L)$ times $1+10^{-14}$. Thus the error of the normalized position is less than $8\times10^{-18}$. Allow $6u_L$ per complex multiplication. The sums are made in groups of $24$ intervals, then in groups of $128$ such sums, then at most $153$ additional terms. Thus the accumulation uses $\gamma_{665}(u_L)$, since $24\cdot16+128+153=665$. Including the weights and conversion to double precision gives \eqref{Eq.iv.momround}.

For a target node the error of the sum over the groups, before multiplication by $c_0$, is bounded by $c_m S_1(1)$, where
\begin{equation}\label{Eq.iv.cm}
	c_m=\begin{cases}8\times10^{-15},&m_i<a_v,\\2.4\times10^{-16},&m_i\ge a_v.\end{cases}
\end{equation}
Here are the details. The center difference and the variable part of the target are formed separately in extended precision. The ratios of their absolute majorants to the modulus of the denominator are at most $1.51$ and $0.51$. In fact $r_i(3)\ge2.99r_i(1)$, since the low part of the constant is less than $2\times10^{-15}$ and the first coefficient has modulus greater than $4\times10^{-7}$. Use \eqref{Eq.iv.sep}. For $m_i<a_v$ convert the two parts to double precision before adding. The relative error in the denominator is less than $3.5\times10^{-16}$. In taking the reciprocal by forming the squared modulus, its reciprocal and multiplying by the two components, each component costs at most $\gamma_4(u)$. Thus the complex reciprocal and the ratio in \eqref{Eq.referr.group} have relative errors less than $10^{-15}$. In the second case use extended precision throughout, giving relative errors less than $6\times10^{-18}$.

For each group write $\rho=r_C/(g_C+r_C)$. In units of $w_C/g_C$ the positive majorant for the $j$th term is $(1-\rho)\rho^j$. By exactness at $j=0$, \eqref{Eq.iv.momround} contributes at most
\[1.6\times10^{-16}\rho+9.5\times10^{-18}\rho/(1-\rho)<5\times10^{-17}.\]
Use the preceding reciprocal and ratio errors $j+1$ times and allow $\gamma_{9(j+1)}$ at the corresponding precision for the other operations in Horner's rule. Since $\sum_{j\ge0}(j+1)(1-\rho)\rho^j<1/0.719$, this costs less than $3\times10^{-15}$ and $10^{-17}$ in the two cases, including products of errors. Sum eight groups at a time, then at most $256$ such sums in extended precision. Add the geometric tail $\rho^{32}$ and $2\times10^{-18}$ from the Gauss integral of the original kernel as in \eqref{Eq.referr.gauss}, using $r_j(3)\le3.201r_j(1)$. These bounds give \eqref{Eq.iv.cm}. In particular, the high powers in the discrete moments need not be integrated exactly.

The remaining calculations at the nodes are made in extended precision. A bound for the total node error including the groups is
\begin{align}
	\eta={}&0.16 c_m S_1(1)+10^{-14}\frac{0.00058}{d_\circ}
	+0.16\cdot3\times10^{-16}(m_1+2)\notag\\
	&+10^{-17}(1+|z_i|+r_i(3)+Q V_+)+5\times10^{-18}M .\label{Eq.iv.node}
\end{align}
We justify the last four terms.
\begin{enumerate}
	\item[(i)] For the moment series form $Z_i(s)$ before subtracting $\pm c_X$. Allowing two additions of size at most $|c_X|+|Z_i(s)\mp c_X|$ up to the variation of the polynomial, the relative error in the denominator is at most $u_L(6+0.48/d_\circ)+\gamma_{45}(u_L)$. In estimating the variation we use $r_i(3)\ge2.99r_i(1)$ as above. Each term uses at most $129$ reciprocal factors. Including the arithmetic of the series the error is bounded by $8\times10^{-15}$ times the absolute sum, since $129\{u_L(6+0.48/0.00057)+\gamma_{100}(u_L)\}<7.4\times10^{-15}$. Multiply by $0.16\cdot7\cdot0.00057/d_\circ$.

	\item[(ii)] In \eqref{Eq.referr.L1} use the two successive divisions for the divided differences. For the logarithm let $u=B_i-s$, $v=s-A_i$ and $t=(u-v)/(u+v)$. Since $5h_i<u,v<9h_i$, $|t|<0.3$. Hence
	\[
		\left|\log\frac uv-2\sum_{j=0}^{24}\frac{t^{2j+1}}{2j+1}\right|\le\frac{2\cdot0.3^{51}}{51(1-0.3^2)}<10^{-28}.
	\]
	In evaluating the divided differences use the absolute coefficient sums on the disk of radius $2\varsigma h_i$ before division by the lower bounds for the denominators. By the product estimates on p.~\pageref{Sub.referr.round}, the arithmetic bounds are $\gamma_{4000}(u_L)m_1$ and $\gamma_{4000}(u_L)\cdot2$, respectively, for the local term and the right end. In the latter bound $2$ suffices since on the targets in \eqref{Eq.iv.sep} one has $|w|<8.05$. At the Gauss nodes use disks of radius $0.1$ in normalized coordinates and Cauchy's estimate. The weights, the node errors, and the Gauss errors with ellipse parameters $2.8,2.5$ cost less than $10^{-17}$ times the corresponding majorants in addition to the arithmetic. Together the errors before multiplication by $c_0$ are bounded by $3\times10^{-16}(m_1+2)$.

	\item[(iii)] The errors of evaluating the transport terms are at most $\gamma_{100}(u_L)$ times the respective absolute sums before the final multiplication and subtraction. For the change of a target node use Cauchy's estimate with radius one and \eqref{Eq.iv.M}. Including the last additions of the kernel terms and multiplication by $c_0$ costs less than $(1.2\times10^{-19}+\gamma_{50}(u_L))M$. This gives the last two terms of \eqref{Eq.iv.node}.
\end{enumerate}

Let $F$ be the largest modulus of the computed node values $f_j$ and $p=\sum_{k=0}^{25}p_k T_k$ their interpolating polynomial at the exact Chebyshev zeros. In ordinary root mean square the error from node values and interpolation is at most
\[A_F=1.254\eta+5\times10^{-19}M\]
by the estimate at the end of Subsection~\ref{Sec.prof.compare}. For the calculation of the mean and the root mean square write $\gamma_j=1/(1-j^2)$ for $j$ even and $\gamma_j=0$ for $j$ odd. Then
\begin{align*}
	\frac12\int_{-1}^1p(x)\dd x&=\sum_k\gamma_k p_k,\\
	\frac12\int_{-1}^1|p(x)|^2\dd x&=\frac12\sum_{k,j}\Re(p_k\ol{p_j})(\gamma_{k+j}+\gamma_{|k-j|}).
\end{align*}
These equalities follow by integrating $T_j$ and $2T_kT_j=T_{k+j}+T_{|k-j|}$. Take the minimum of the sum of the coefficient moduli, $1.254(\sum|f_j|^2/26)^{1/2}$ and the square root of the nonnegative part of the last computed expression plus $10^{-5}F$. Increase the resulting bound by $10^{-10}F$ and denote it by $R_F$.

Here $10^{-10}F$ suffices also for the approximation of the mean. Indeed, in the recurrence for $T_j$ the node perturbation contributes at most $25^2\cdot1.2\times10^{-19}$ and each step contributes at most $10u_L$ multiplied by at most $26$, as in Subsection~\ref{Sub.referr.mom}. Even $10^{-14}F$ per coefficient covers the discrete cosine sum and normalization. Since $|p_j|\le2F$, the error in the squared norm, including at most $676$ summands computed in extended precision, is less than $10^{-10}F^2$. Taking a square root explains the allowance $10^{-5}F$. No lower bound on the norm is used.

Consequently for each target we have the following bounds, where $\rho_i$ is the computed mean of $p$,
\begin{align}
	\frac{\|R_0\|_{2,I_i}}{\sqrt{2h_i}}&\le R_F+A_F+A_0+L_0+F_0=:\epsilon_i,\notag\\
	\left|\frac1{2h_i}\int_{I_i}R_0\dd s-\rho_i\right|&\le A_F+A_0+L_0+F_0+10^{-10}F=:\eta_i,\notag\\
	\frac{\|f_0\|_{2,I_i}}{\sqrt{2h_i}}&\le\epsilon_i+n_i=:f_i^*.\label{Eq.iv.tile}
\end{align}
All these formulas refer to the continuous functions. For the sums of nonnegative bounds use the outward factors $1\pm10^{-8}$ as in Subsection~\ref{Sub.referr.mom}, with at most $480000$ summands. This dominates $\gamma_{500000}(u)$. For small differences in the lower bounds first decrease the leading term and increase the subtracted one. The bounds of Subsection~\ref{Sub.referr.round} on underflow remain sufficient here with $2^{-63}$ as the minimum positive intersection half-length, $2.7\times10^{-8}$ for the group gap and $4\times10^{-7}$ for the minimum group radius. The inner moments in \eqref{Eq.iv.momenterror} are already normalized.

\phantomsection\label{Sec.more.outermodel}

\phantomsection\label{Sub.iv.bands}

We return to $R$ on the reference curve $X$. We verify the bounds used in \eqref{Eq.refbands}, including the one on the interval containing the junction. Only the estimates on $X$ in Section~\ref{sec:ref} enter this calculation. In particular we do not replace $X$ by $Y_0$ near the junction.

For each target interval $I_i=[a_i,b_i]$, take the upper bound $\mathcal E_i$ for $|R|$ obtained by adding the four contributions in \eqref{Eq.referr.sum}. With $J$ denoting the interval on the left, put
\begin{equation}\label{eq:band-sum}
	\|R\|_{2,J}^2\le\sum_{i:\,|I_i\cap J|>0}(b_i-a_i)\mathcal E_i^2 .
\end{equation}
In particular we include both end intervals in full. We use the $12392$ intervals of \nolinkurl{seam.csv} in the first row and the $54920$ intervals of \nolinkurl{compact.csv} in the remaining rows. We give upper bounds before adding the interval $(0,0.0063)$.
\[
	\begin{array}{|c|r|r|c|}\hline
	J&\#&10^{12}\max\mathcal E_i&10^{12}(\sum_i(b_i-a_i)\mathcal E_i^2)^{1/2}\\ \hline
	{[0.0063,\delta]}&12392&37.664&0.7412\\ \hline
	{[\delta,0.01]}&27061&248.248&3.469\\ \hline
	{[0.01,0.02]}&19773&63.776&4.244\\ \hline
	{[0.02,0.04]}&5125&270.174&6.205\\ \hline
	\end{array}
\]
For $0<s\le0.0063$ use \eqref{eq.resaudit-real}. Thus
\begin{align}
	10^{12}\|R\|_{2,(0,\delta)}&\le\left(44.9^2\frac{0.0063}{13.5}+0.7412^2\right)^{1/2}<1.221,\notag\\
	10^{12}\|R\|_{2,(0,0.04)}&<\left(1.221^2+3.469^2+4.244^2+6.205^2\right)^{1/2}<8.369.\label{eq:band-total}
\end{align}
This proves \eqref{Eq.refbands}. Also $|R|\le4.49\times10^{-11}$ on $(0,\delta)$ by the same calculation. In particular, on any interval $J\subset[0.0028,0.0048]$,
\begin{equation}\label{Eq.iv.bridge}
	10^{12}\|R\|_{2,J}\le44.9(0.0048/0.0063)^{25/4}\sqrt{|J|}<8.3\sqrt{|J|}.
\end{equation}
For this last bound the comparison with $Y_0$ also gives $0.09629+21.8\sqrt{|J|}$ by \eqref{Eq.prof.disccheck} and \eqref{Eq.prof.comparefinite}. The first bound follows from the real principal value estimate alone. The sums in \eqref{eq:band-sum} and the substitutions in \eqref{Eq.refBern} are given in \nolinkurl{extras/bridge.py}.

\phantomsection\label{Sub.iv.outer}

We calculate the residual at infinity for the comparison curve using Taylor polynomials and interval arithmetic throughout. There is no evaluation of a principal value on the sheet in this calculation. In particular, it is independent of the estimates of the primitive of $R_0$.

\begin{lemma}\label{Lem.directmoments}
	For the comparison curve in Lemma~\ref{Lem.directcomparison} one has
	\begin{equation}\label{Eq.directmoments}
		|R_0(8/x)|\le10^{-16}|x|^3,\qquad |x\partial_x(R_0(8/x))|\le3\times10^{-14}|x|^3,\qquad |x|\le1 .
	\end{equation}
\end{lemma}

\begin{proof}
	For $0<s<q_0$ we need only the first eight moments $M_n$ on this interval. Use
	\[8^{-2n}\sum_{j=0}^{2n}\binom{2n}j c_X^{2n-j}\mu_j\]
	with the same enclosures of $\mu_j$ as in \eqref{Eq.referr.deep}. The sum of the moduli of the remaining moments is at most $q_0\cdot0.031^{18}/(1-0.031^2)$.

	For $q_0<s<6$ let $P$ be a polynomial in the variable on $[-1,1]$ for an interval of length $l$. Write $|Y_0-P|\le\epsilon$ and let $S(r)$ denote the sum of the absolute values of the coefficients of $P$ weighted by $r^j$ for the term of degree $j$. Set $Q=(S(1)+\epsilon)/8$, $H=(S(b)+\epsilon)/8$. We use $Q\le H<0.8$ with $b>1$. To obtain the contributions to $M_n$, $1\le n\le N$, integrate the Taylor polynomial of $(P/8)^{2n}$ of degree $d-1$. The integral is $l$ times the sum of its even coefficients divided by the corresponding degrees plus one. The error summed over $1\le n\le160$ is at most
	\begin{equation}\label{Eq.momentcost}
		l\left(\bm1_{\{N<160\}}\frac{Q^{2N+2}}{1-Q^2}+\frac{H^2 b^{-d}}{(1-H^2)(1-1/b)}+\frac{\epsilon Q}{4(1-Q^2)^2}\right).
	\end{equation}
	Indeed the first term is a geometric sum. For the second use Cauchy's inequality on the circle of radius $b$. For the third sum $2nQ^{2n-1}\epsilon/8$ over $n\ge1$.

	On $[q_0,\delta]$ take the $559$ polynomials in \eqref{Eq.refcell}, with $\epsilon=e_0$. From $\delta$ to $1/16$ take the $4676$ polynomials for $X_0-P+J$ in the proof of Lemma~\ref{Lem.directcomparison}, where $P$ here denotes the prescribed quintic. For the intervals meeting $(0.0083,0.0086)$ use $\epsilon=2\times10^{-17}$ and for the others take $\epsilon=10^{-25}$. In both calculations use $(b,d,N)=(3,50,12)$. On $[1/16,6]$ use the integrated velocity polynomials themselves with $\epsilon=0$, $b=12$ and $d=26$. Take $N=16$ for intervals with right endpoint less than $1$ and $N=160$ for all others. We get a total error less than $10^{-20}$, including the first interval $(0,q_0)$ and rounding errors.

	Substitute the $160$ moments in \eqref{Eq.prof.outercomp}, using the truncations there. These operations are performed on polynomials in $x$ modulo $x^{321}$. In the polynomial in $u$ in the last integral we retain all the powers before integration. The sum of the moduli of the coefficients of degrees $3$ through $320$ in the resulting residual is less than $7.44\times10^{-17}$. This includes the interval widths in the polynomial computation. The program for the proof is \nolinkurl{exteriormoments.py}, with $192$ bits of precision.

	For clarity, each remainder before truncation in $x$ can be estimated by a power series with nonnegative coefficients. At $|x|=1$ the cost of the errors in the moments is at most $0.042\times10^{-20}$ and the other two costs are less than $10^{-30}$ and $10^{-36}$ as in Subsection~\ref{Sec.prof.compare}. Thus the exact coefficients through degree $320$ have sum of moduli less than $7.45\times10^{-17}$. Here the constant, linear and quadratic coefficients are zero. For the exact series on $|x|=1.2$ use $|Y_0|<6.1$ on $(0,6)$, $|P(t)|,|k(t)|>0.9999$ in \eqref{Eq.prof.outercomp} and $6|t|\le0.9$. The resulting geometric series has ratio at most $(1.2\cdot6.1/(8\cdot0.9999))^2$ and the logarithm is bounded by $\log19$. The last integral is bounded by $2\cdot2.09\times10^{-5}/(1-1.8\times10^{-6})$ by the integration rule for powers of $u$. It follows that the bound $100$ holds on this circle. For the derivative multiplied by $x$, the contribution of the terms of degree greater than $320$ is at most
	\[100|x|^3\sum_{j>320}j(1.2)^{-j}<8\times10^{-21}|x|^3\qquad (|x|\le1).\]
	Using $320$ times the bound on the sum of moduli for the lower degrees proves \eqref{Eq.directmoments}.
\end{proof}

Since $e$ is supported in $[\delta,6]$, for $s\ge8$ each of the three denominators in \eqref{Eq.prof.Rcompare} on its support has modulus at least $0.24s$. Thus
\[\|s^{3/2}N_e\|_{2,(8,\infty)} \le\frac{0.32}{0.24^3}\frac{\|e\|_1\|e\|_\infty}{8\sqrt2}<1.9\times10^{-26}\]
by \eqref{Eq.directcompare}. For later use we give a sharper bound for the sum $f_0=R_0+N_e$ on this interval. Let $c_j$ be the coefficients of the polynomial computed in the proof of Lemma~\ref{Lem.directmoments}, starting with $j=3$. For $0\le x\le1$ we have
\begin{equation}\label{eq:outer-signed-jet}
	\left|R_0(8/x)-\sum_{j=3}^{320}c_jx^j\right|\le\eta x^3,\quad
	\eta=0.042\cdot10^{-20}+10^{-30}+10^{-36}+\frac{100(1.2)^{-321}}{1-1/1.2}<4.43\times10^{-22}.
\end{equation}
Indeed the moment of order zero is exact and the errors in the other moments start with $x^3$. For the last term we use the circle of radius $1.2$ as above. We now use that $x$ is real. Multiplying the polynomial by its conjugate before integrating, we get
\begin{align}
	\int_0^1\left|\sum_{j=3}^{320}c_j x^j\right|^2\frac{\dd x}{x^5}
	&=\sum_{j,k=3}^{320}\frac{c_j\ol{c_k}}{j+k-4}<1.983311\times10^{-34},\label{eq:outer-gram}\\
	\|s^{3/2}f_0\|_{2,(8,\infty)}
	&\le64\left(\sqrt{1.983311\times10^{-34}}+\frac\eta{\sqrt2}\right)+1.9\times10^{-26}<9.01334\times10^{-16}.\notag
\end{align}
The factor $64$ follows by putting $x=8/s$. For \eqref{eq:outer-gram} we used \nolinkurl{extras/endpoint_check.py}, which keeps the coefficients before the last summation in \nolinkurl{exteriormoments.py}. Summing their moduli first would lose the cancellation in this integral.

At the other end, for $0<s\le r$, the same formula for $N_e$ gives
\begin{equation}\label{Eq.iv.n0}
	|N_e(s)|\le\frac{U_0\|e\|_\infty}{0.0016-0.237r-\|e\|_\infty}<2.4\times10^{-16}=n_0
\end{equation}
by taking out one factor of the numerator and using \eqref{Eq.prof.disccheck} for the remaining integral. The last bound is deliberately loose. We have verified both bounds of \eqref{Eq.prof.compfar}.

\phantomsection\label{Sub.iv.charge}

Put
\[T_\beta=\int_0^\infty P_\beta(Y_0)\ol{Y_0-sY_0'}\dd s,\qquad I_\beta=\int_0^\infty Q_\beta(Y_0)\dd s .\]
In \eqref{Eq.prof.rational} we need $I_\beta$ only for $\beta\ne0$. We first describe the calculation of these integrals.

For $0<s<b$ put $z=(X_{\rm a}-c_X)/0.2$ and $T=\ol{X_{\rm a}-s X_{\rm a}'}$ in this paragraph. At $s=bx$ the absolute sums of their coefficients in powers $x^p\e^{\ii n\theta}$ are less than $0.0042$ and $1$, respectively. For each of the poles use
\[\frac1{X_{\rm a}\pm\ii\beta}= \frac1{c_X\pm\ii\beta}\sum_{k=0}^7\left(\frac{-0.2z}{c_X\pm\ii\beta}\right)^k+\mathcal E_\pm , \qquad |\mathcal E_\pm|\le5\cdot0.0042^8/0.99 ,\]
since $|c_X\pm\ii\beta|>0.2$. Use the sum of the two fractions for $P_\beta$ and the difference divided by $2\ii\beta$ for $Q_\beta$. At $\beta=0$ count only one fraction. The integrals of $z^k,z^kT$ are computed as in \eqref{Eq.iv.power} with $N=10$. In \nolinkurl{momentcore.py} the exponent grid has step $10^{-18}$ and a change of $4\times10^{-18}$ times the absolute coefficient sum is allowed initially for the powers. Use the product rule for errors in Subsection~\ref{Sub.iv.mode} with threshold $2\times10^{-18}$ for the coefficients after each multiplication. The total error for each integral, including truncation of the pole expansions, is below $5\times10^{-18}$. Returning to $X$ costs less than $3\times10^{-17}$ by \eqref{Eq.iv.sevenint}, since both distances to the poles are greater than $0.2$ there.

For $s>32$ put $u=1/s$, $P(u)=u F_\infty(1/u)$ and $B(u)=\sum_j(j+1)\ol{l_j}u^{j-1}$. The integrands in $u$ on $[0,1/32]$ are
\[\frac{\alpha_\beta P(u)B(u)}{P(u)^2+\beta^2u^2},\qquad \frac1{P(u)^2+\beta^2u^2}.\]
Both have modulus less than $1.02$ for $|32u|\le3$. Integrating through degree $36$ costs less than $1.02\cdot 3^{-37}\cdot(3/2)/32<2\times10^{-19}$ for each remainder. We allow $10^{-16}$ per integral for the two ends together.

On $I_i\subset[b,32]$ take $16$ point Gauss quadrature applied to $Z_i$. Put $a_\pm=|z_i\pm\ii\beta|-r_i(3)-e_{0i}$, $K_j=a_+^{-j}+a_-^{-j}$, counting one term for $\beta=0$, and set
\[C_1=\frac1{a_+a_-},\qquad B_*=|z_i|+r_i(3)+(m_i+3h_i)V_++e_{0i}+b_i e_{1i}.\]
For intervals used only as sources one takes $V_+$ at radius at least three. In \nolinkurl{measure.h} the two error bounds per unit length are
\begin{align*}
	K_1(e_{0i}+b_i e_{1i})+K_2 B_* e_{0i}+4\times10^{-17} K_1 B_*,\\
	C_1(a_+^{-1}+a_-^{-1})e_{0i}+4\times10^{-17} C_1.
\end{align*}
Indeed, take differences of simple fractions in the first case and of the product of two simple fractions in the second. At complex arguments conjugate the coefficients in the transport term. Thus the quadrature error with parameter $4.5$ is less than $1.3\times10^{-20}$ times $K_1 B_*,C_1$, respectively.

To see that the last terms suffice, let $\widehat Z=|z_i|+r_i(3)$. We check $a_\pm>0.11$ and $\widehat Z<3\min a_\pm$. Evaluation by Horner's rule in extended precision gives errors at most $36u_L\widehat Z$ and $60u_L B_*$ for the position and the transport term, respectively. For the node perturbations included here one may use $k/3^k\le1$ in the absolute coefficient sums on the disk of radius three. In forming $Z_i^2+\beta^2$ the relative error is at most $300u_L$, since the larger distance to the two poles is at least $|Z_i|$, the smaller at least $\min a_\pm$, and $(|Z_i|^2+\beta^2)/|Z_i^2+\beta^2|\le4$ by the bounds on the two distances. For the last inequality, the ratio is the arithmetic mean of the ratio of the distances and its reciprocal, and the two distances differ by at most $2|Z_i|$. For $2Z_i/(Z_i^2+\beta^2)$ the error in the numerator in units of $K_1|Z_i^2+\beta^2|$ is at most $108u_L$. The other products, inversion, positive weights and summation use less than $150u_L$ times the absolute majorants. Since $618u_L<4\times10^{-17}$, these estimates suffice. Use $113$ bits to add the integrals and allow $10^{-18}$ for final conversion. This gives the four integrals and their errors for this interval.

Finally, if the approximations $\widehat T_\beta,\widehat I_\beta$ have errors $d_T,d_I$, take
\[d_T+\frac{\beta^2}\pi d_I(2|\widehat I_\beta|+d_I)\]
as error for the right side of \eqref{Eq.prof.rational}. The correction on each target interval in Subsection~\ref{Sec.prof.compare} uses \eqref{Eq.iv.N} and \eqref{Eq.iv.tile}, with distance to each pole at least $|z_i\pm\ii\beta|-r_i(1)-E_{0i}-e_{0i}>0.1$. Use $f_i^*$ in place of $\epsilon_i$ if desired. On $(0,r)$ and $(8,\infty)$ the term containing $P_\beta(X)-P_\beta(Y_0)$ is zero. The contribution of $P_\beta(X)N_e$ on these two intervals is less than $5\times10^{-17}$ by \eqref{Eq.iv.n0}, the bound at infinity and $|P_\beta(X)|\le3/s$ for $s>8$.

For the final energy bound we use a more accurate calculation. It is important here that the comparison $e=X-Y_0$ is much smaller in position than in velocity. Put
\[
 \mathcal M_\beta(Z)=\int_0^\infty P_\beta(Z)\mathcal R(Z,\id)\dd s,\qquad Z_t=X-te,\qquad 0\le t\le1 .
\]
In \eqref{Eq.prof.rational} we can replace $Y_0$ by $Z_t$. The same separation and chord estimates apply along this segment by Lemma~\ref{Lem.directcomparison}. Differentiating at $t=0$ gives
\begin{equation}\label{eq:charge-linear}
 \int_0^\infty P_\beta(X)f_0\dd s=\mathcal M_\beta(X)
 +\left.\frac{\dd}{\dd t}\mathcal M_\beta(Z_t)\right|_{t=0}
 +\int_\delta^6 P_\beta'(X)eR\dd s .
\end{equation}
Here we used $f_0=R-Ae$. To justify the differentiation, first subtract the simple pole on a compact interval containing the support of $e$ in its interior. The differentiated divided differences are bounded there since $e'$ is Lipschitz on that interval. Outside this interval the variation of the source is supported in $[\delta,6]$, with positive separation from the targets near zero and decay $O(s^{-2})$ at infinity.

We estimate the error in replacing the first two terms on the right of \eqref{eq:charge-linear} by $\mathcal M_\beta(Y_0)$. Write $L=5.21\times10^{-14}$, $B=1.75\times10^{-13}$ and $U=1.03\times10^{-9}$ for the bounds of $\|e\|_1,\|e\|_\infty,\|e'\|_\infty$ in \eqref{Eq.directcompare}. On $[\delta,6]$ the distance of $Y_0$ to each pole exceeds $0.09$ by the disk bounds in \nolinkurl{audit_charges_1228.py}. Thus $g=0.089$ suffices for the whole segment. We have $|Z_t-s Z_t'|<120$ there by \eqref{Eq.reftest} and the Laurent polynomial on $[4,6]$. For $\beta>0$,
\[
 \left|\int_0^\infty Q_\beta(Z_t)\dd s\right|\le 6g^{-2}+(6\cdot0.8^2)^{-1}<760
\]
since the poles are also separated from the core and $|Z_t\pm\ii\beta|\ge0.8s$ for $s\ge6$. Bounds for $|P_\beta'|,|P_\beta''|,|Q_\beta'|,|Q_\beta''|$ are $2g^{-2},4g^{-3},2g^{-3},6g^{-4}$, respectively. Apply Taylor's formula with integral remainder to the two terms on the right of \eqref{Eq.prof.rational}. The change of the test in \eqref{eq:charge-linear} costs $2Lg^{-2}\sup_{[\delta,6]}|R|$. Thus
\begin{align}\label{eq:charge-error}
 \left|\int_0^\infty P_\beta(X)f_0\dd s-\mathcal M_\beta(Y_0)\right|
 &\le\frac{2L}{g^2}(2\times10^{-9}+B+6U)+\frac{240 BL}{g^3}\notag\\
 &\quad+\frac1{4\pi}\left\{\left(\frac{2L}{g^3}\right)^2+\frac{4560BL}{g^4}\right\}<1.66\times10^{-19}.
\end{align}
For $\beta=0$ omit the term with $1/(4\pi)$. The estimate of $R$ here uses only the compact interval calculation in Section~\ref{sec:ref}.

It remains to bound the four numbers $\mathcal M_\beta(Y_0)$. We specify the integration in \nolinkurl{audit_charges_1228.py}. On $(0,\delta)$ use the harmonic expansion of the core and include the seventh harmonic by integration by parts in the term containing the velocity. From $\delta$ to $6$ integrate the polynomial representation of $Y_0$ on each of its intervals, including the joining polynomial. For a function bounded by $K$ on the disk of three half-lengths the error in the integral after degree $47$ is at most $2hK\,3^{-48}/(1-1/3)$. To see why a uniform position error suffices here, let $Y$ denote the polynomial and $E=Y_0-Y$. In the term containing $E'$ integrate by parts and obtain
\[
 -\int_a^b sP_\beta(Y_0)\ol{E'}\dd s=-[sP_\beta(Y_0)\ol E]_a^b
 +\int_a^b\{P_\beta(Y_0)+sP_\beta'(Y_0)Y_0'\}\ol E\dd s .
\]
At a common endpoint $a$ the two boundary terms have sum $aP_\beta(Y_0(a))\ol{Y(a-)-Y(a+)}$. Retain this signed term and bound the change of $P_\beta$ there by the derivative bound times the position error. For $s\ge6$ use the reciprocal formulas above with $|6u|\le3$ and degree $47$. Enclosing $T_\beta,I_\beta$ separately before forming their difference gives
\begin{equation}\label{eq:charge-total}
 \left(\sum_\beta|\mathcal M_\beta(Y_0)|^2\right)^{1/2}<1.804543\times10^{-13},\qquad 10^{12}|M(f_0)|<0.180455 .
\end{equation}
In fact we add $2\cdot1.66\times10^{-19}$ to the first bound since there are four tests. This proves also the weaker bound in \eqref{Eq.prof.fcost}. The estimate of the second variation in \eqref{eq:charge-error} uses wider bounds than those in \nolinkurl{energy_gauss_1228.py}.

\phantomsection\label{Sec.ivpotential}

We give the calculation of \eqref{Eq.prof.anchor} and of the terms involving $\mathcal J_{f_0}$ in \eqref{Eq.prof.comparefinite}. The function $\mathscr H$ of Subsection~\ref{Sec.prof.compare} has an advantage in this calculation. An error in the position in a term $\log|z-w|$ is divided by $|z-w|$, whereas the same error in the Cauchy kernel is divided by $|z-w|^2$. For the initial value of the primitive we use the expansion of the residual on $(0,r)$. On $[r,8]$ we use values of the potential together with the bound on the root mean square of the residual on each interval. No bound for the signed mean of the residual is used in this section.

We give the bounds used in \nolinkurl{potential.h} and \nolinkurl{measure.h}. We will use the same notation $Z_i,e_{0i},e_{1i}$ as in Subsection~\ref{Sec.ivenergy}. Fix $s=m_i$ and let $\widehat z=Z_i(m_i)$, including the low part in the constant coefficient. To compute $\log|z|$ use $\frac12\log|z|^2$. After extracting a power of two use
\[\log x=2\sum_{j=0}^{37}\frac{y^{2j+1}}{2j+1}+\mathcal E,\qquad
 y=\frac{x-1}{x+1},\qquad |\mathcal E|\le\frac{2|y|^{77}}{77(1-|y|^2)}.\]
For $1-2\times10^{-19}\le x\le2+2\times10^{-19}$ the error is less than $10^{-37}$. For the factor $\log2$ use the same formula. With $113$ significant bits, the error in the logarithm for input between $10^{-24}$ and $10^6$ is less than $10^{-29}$. Here the exponent in the normalization has modulus at most $81$ and one can use $\gamma_{500}(u_Q)$ times $100$ for the arithmetic.

For $0<\sigma<b$, $\gamma=\pm1$, $d=\widehat z-\gamma c_X$, take
\begin{equation}\label{Eq.ivlogmoment}
	b\log|d|-\Re\sum_{k=1}^{128}\frac{\widehat m_k(b)}k\left(\frac{\gamma b_*}d\right)^k .
\end{equation}
For $|d|>0.00057$ the omitted series has modulus at most $b\xi^{129}/(129\cdot130(1-\xi))$, with $\xi=0.237b/|d|$, by $|X_{\rm a}-c_X|\le0.237\sigma$. Thus including \eqref{Eq.iv.momenterror} we can take $10^{-17}$ for the two signs together, with the additional error for each sign
\[\frac{0.002e_{0i}+2.5\times10^{-22}}{|d|-b_*} .\]
For the sources $\sigma\ge32$, put $t=1/\sigma$ and use $24$ point Gauss integration for
\[t^{-2}\Re\log\left(1-\frac{\widehat z^2t^2}{(tF_\infty(1/t))^2}\right).\]
On the ellipse of parameter $2.5$ on $[0,1/32]$ we have $|t|<0.039$. The holomorphic function before taking real parts has modulus less than $90$ by summing the series starting with the first power of $t^2$. The integral of $2\cdot8.2/(0.99\sigma^2-8.2^2)$ is less than $0.7$. We use $10^{-16}+0.7e_{0i}$ for the total error at the two ends in addition to the two fractions above. This includes the perturbations of the Gauss data as in \eqref{Eq.referr.gauss} and $10^{-16}$ errors in the four Laurent coefficients.

In the same arm on $J_i$ subtract $\log|\sigma-m_i|$ and use the primitive $x\log x-x$ on either side of $m_i$. In the remaining integral use
\[\log\left|\frac{Z_i(\sigma)-Z_i(m_i)}{\sigma-m_i}\right|.\]
With $V$ a lower bound of the modulus of the polynomial quotient and $e_{1i}^*$ the derivative error on $J_i$, the bound on the error is $|J_i|(1.001e_{1i}^*/V+3\times10^{-16})$. Indeed $e_{1i}^*<10^{-4}V$. On the ellipse of parameter $2.5$ the quotient divided by $Z_i'(m_i)$ lies in the disk about $1$ of radius $0.08$ by the coefficient bound for the velocity. Apply \eqref{Eq.referr.gauss} with $24$ nodes to the logarithm after removal of the constant.

For the remaining groups, with $d=\widehat z-\gamma c_C$ and $\xi=r_C/|d|$, use
\[w_C\log|d|-\Re\sum_{k=1}^{31}\frac{\widehat m_{Ck}}k\left(\frac{\gamma r_C}d\right)^k,\]
where the moments are the discrete normalized moments used in \eqref{Eq.iv.momround}. The errors allowed for each group are
\begin{equation}\label{Eq.ivloggroup}
	1.001\frac{w_Ce_{0i}+\sum_{j\in C}2h_je_{0j}}{|d|-r_C}
	+w_C\left(1.9\times10^{-16}\frac{\xi}{1-\xi}+2\times10^{-18}\right).
\end{equation}
In the first term replace $|d|$ by $(1-10^{-10})|d|$. The resulting gap is greater than $2\times10^{-8}$ and the ratio is less than $0.281$. The factor $1.001$ follows from \eqref{Eq.iv.sep}. In the second term use \eqref{Eq.iv.momround} divided by $k$ and $\gamma_{12k}(u_L)/k$ for Horner's rule. The truncation error at the real nodes divided by $w_C$ is at most $\xi^{32}/(32(1-\xi))$. On the ellipse of parameter $4.5$ on each source interval the position relative to the center of the group has modulus at most $3.201r_C$. Thus the nonconstant part of the logarithm has modulus less than $2.4$ before taking real parts. This gives the remaining quadrature bound by \eqref{Eq.referr.gauss}. Add the group values with $113$ significant bits.

For the last term of $\mathscr H$, write $\Im\int Y_0'\ol{Y_0}=\Im\int Y_0'\ol{Y_0-c_X}+\Im(Y_0\ol{c_X})$ up to a constant. Write $Z_i-c_X=\sum a_j x^j$. For the first integral use the sum of
\[\frac{k\Im(a_k\ol{a_j})}{k+j}\{d_2^{k+j}-d_1^{k+j}\},\qquad k\ge1,\quad j\ge0,\]
for $(d_1,d_2)=(-1,1)$ or $(-1,0)$. Before multiplication by $2\pi$ use an error of
\[2h_i\{e_{1i}(|a_0|+r_i(1)+e_{0i})+e_{0i}\sup_{I_i}|Z_i'|\}
+5\times10^{-17}\sum_{k,j}\frac{k|a_k a_j|}{k+j}.\]
The last bound uses at most $182$ products in each sum in extended precision. The endpoint contributes $|c_X|e_{0i}$. Use $113$ significant bits to add all the intervals and subtract the two potential values. An additional $2\times10^{-17}$ at each evaluation covers these additions and the logarithm errors.

We first estimate $\mathcal J_{f_0}$ on $(0,r)$ with $r=0.0025$. The first interval used in the summation starts at $a_*\in(0.002499995,r]$. We need a bound on the primitive at $a_*$ as well. We show how to obtain both bounds from the expansion at the center. This avoids evaluating the potential at points closer to the center.

\begin{lemma}\label{Lem.primgain}
	Under the assumptions of Lemma~\ref{Lem.refturn}, for the expansion of Proposition~\ref{Prop.rem}, we have
	\begin{equation}\label{Eq.primgain}
		|\mathcal J_R(s)|\le8.1\times10^{-14}(s/r)^{25/4},\qquad 0<s\le r .
	\end{equation}
\end{lemma}

\begin{proof}
	Write $y=s/r$ and use the notation of Subsection~\ref{Sec.refremainder}. Then $t\le0.36y$, $t/b\le s/0.0048$ and $m=2t<1$. We improve two of the estimates of $G$ in \eqref{Eq.refrem}. The first concerns Lemma~\ref{Lem.remfar}. For $L\le6$ we may keep the whole degree $D_0$ since
	\[t^{L+\alpha}m^{\beta-L}=2^{-L-\alpha}(2t)^{\alpha+\beta}\le2^{-L}(2t)^{D_0}.\]
	Thus before division by $2\pi a$ the bound in that lemma can be replaced by
	\[M(1/2)\left(1000(2t)^{D_0}+\frac{(2t)^\nu}{7-\nu}\right).\]
	The other estimate concerns the error of replacing the projection on the two degrees by the projection on the source degree in the proof of Proposition~\ref{Prop.rem}. In this term $L\ge7$. Instead of $1000M(b)(t/b)^\nu$, use $1000M(1/2)(2t)^7$, which follows by retaining $2^{-L}$ in the coefficient sum. The same polynomial $P$ as in Lemma~\ref{Lem.refturn} occurs in both estimates.

	Using \eqref{Eq.remtails} for $M(1/2)$ and $s_1=0.00409$ as in Lemma~\ref{Lem.refturn}, we get
	\begin{align*}
		\frac{|G(s)|}{y^\nu}
		&\le0.681\left\{(0.384+3.6+5.1)10^{-12}\left(\frac r{0.0048}\right)^\nu\right.\\
		&\qquad\left.{}+2.1\times10^{-16}\left(1000(0.72^{D_0}+0.72^7)+\frac{0.72^\nu}{7-\nu}\right)\right\}
		+10^{-13}(r/s_1)^{77}\\
		&<1.24\times10^{-13}.
	\end{align*}
	For the polynomial part use the function $M(s)$ in Lemma~\ref{Lem.refturn}, which is bounded by $8\times10^{-12}y^7$. The primitive $\Phi$ of $P$ vanishing at zero satisfies $|\Phi(z(s))|\le0.237s\cdot10^{-12}y^7$. Thus
	\[\left|\Phi(z(s))-\frac1s\int_0^s\Phi(z(\sigma))\dd\sigma\right|\le\frac{10}{9}\cdot0.237s\cdot10^{-12}y^7 .\]
	Multiply by $2\pi$ and add $2\pi\cdot0.70\cdot1.24\times10^{-13}y^\nu/(1+\nu)$ to obtain \eqref{Eq.primgain}.
\end{proof}

\begin{lemma}\label{Lem.primitiveanchor}
	Under the assumptions of Lemma~\ref{Lem.primgain}, for $f_0=R-Ae$ we have
	\begin{equation}\label{Eq.ivinitial}
		\|\mathcal J_{f_0}\|_{2,(0,r)}<2.46\times10^{-15},\qquad \sup_{0<s\le r}\frac{s|\mathcal J_{f_0}(s)|}{2\pi}<3.39\times10^{-17}.
	\end{equation}
\end{lemma}

\begin{proof}
	Put $l=0.000593$. For $s\le r$ we have $e(s)=0$ and $|z(s)|\le0.237s<l$. Thus $Ae(s)=F(z(s))$, where
	\[F(w)=\frac1{2\pi\ii}\int_\delta^6 \sum_{\epsilon=\pm1}\frac{\epsilon e(\sigma)}{(X(\sigma)+\epsilon(c_X+w))^2}\dd\sigma .\]
	We claim that
	\begin{equation}\label{Eq.primdisk}
		\sup_{|w|\le l}|F(w)|<6.32\times10^{-13}.
	\end{equation}
	The gain over \eqref{Eq.prof.disccheck} comes from adding the signed integrals of the coefficients of the first ten powers of $w$.

	Use the $30477$ intervals in Lemma~\ref{Lem.directcomparison}. On one such interval of length $h$ let $Z$ be the constant coefficient of the polynomial for $X_0$ and let $\rho$ be the sum of the moduli of its remaining coefficients plus $2\times10^{-17}$. For the polynomial $P$ for $e$, let $m$ be its mean and let $V$ be the sum of the moduli of all its coefficients plus $10^{-25}$. For each sign put $u=Z+\epsilon c_X$, $d=|u|-\rho$ and $p=l/d$. We have $d>l$. Before division by $2\pi\ii$, approximate the coefficient of $(w/l)^j$ for $0\le j<10$ by
	\[\frac{\epsilon h(j+1)m}{u^2}\left(\frac{-\epsilon l}u\right)^j .\]
	The error is bounded by
	\[\frac{(j+1)hp^j}{d^2}\left(10^{-25}+\frac{(j+2)V\rho}d\right).\]
	Indeed the first term bounds the error in replacing the mean of $e$ by $m$. For the second apply the mean value estimate to the inverse power on the segment from $Z$ to $X$. The sum of the moduli of the remaining coefficients is at most $hVp^{10}(11-10p)/(d^2(1-p)^2)$.

	After summation and division by $2\pi\ii$, the bounds on the moduli of the ten coefficients in units of $10^{-15}$ are
	\[(484.88,83.54,36.01,15.36,6.54,2.78,1.18,0.50,0.21,0.086).\]
	The remaining sum is less than $0.137\times10^{-15}$. This proves \eqref{Eq.primdisk}. The interval calculation with $192$ bits is given in \nolinkurl{primitive.py}.

	Let $\Psi$ be the primitive of $F$ vanishing at zero. Integration by parts gives
	\[\frac{|\mathcal J_{Ae}(s)|}{2\pi}\le|\Psi(z(s))|+\frac1s\int_0^s|\Psi(z(\sigma))|\dd\sigma\le\frac32\cdot0.237s\cdot6.32\times10^{-13}.\]
	By Lemma~\ref{Lem.primgain} this implies $|\mathcal J_{f_0}(s)|<8.46\times10^{-14}s/r$. Multiplication by $\sqrt{r/3}$ and $r/(2\pi)$, respectively, gives \eqref{Eq.ivinitial}.
\end{proof}

For the first value of the primitive we need a smaller bound. We derive it directly at $r=0.0025$. Put $b=0.35734$, $D_0=10.45$ and $\nu=25/4$. Then $\delta b/(1+0.000517)>r$, and hence $t/b\le s/r$ for $s\le r$. We have $m=2t<1$. In the proof of Lemma~\ref{Lem.remfar}, for $0\le L\le6$ keep the total degree as in Lemma~\ref{Lem.primgain}. This gives the following bound before division by $2\pi a_X$ and after division by $(s/r)^\nu$,
\begin{equation}\label{eq:C-low-far}
	M(1/2)\left(1000(2b)^{D_0}+\frac{(2b)^\nu}{7-\nu}\right)<6.311\times10^{-15}.
\end{equation}
For $L\ge7$ in the change of projection in \eqref{Eq.remendpoint} sum the coefficients with the denominators used in the proof of \eqref{eq.resaudit-real}, now with weights $b^L$. For the other terms we use the same recursions at $b$. We give the upper bounds in units of $10^{-15}$, in the order in which they are added,
\begin{align}
	\text{change of projection},\quad\text{near integral},\quad\text{far integral}
	&\qquad 0.381,\quad0.407,\quad6.311,\notag\\
	\text{transport},\quad\text{local expansion},\quad\text{remainder of the expansion}
	&\qquad48.563,\quad68.192,\quad0.000020.\label{eq:C-low-table}
\end{align}
The first entry includes the geometric remainder from $L=680$ on. The signed analytic tail contributes at most $3.43\times10^{-14}(r/0.0063)^7<0.054\times10^{-15}$ after division by $(s/r)^\nu$. Multiplying the sum of the six entries by $0.681$ and adding $0.054$ gives less than $84.40$. Thus
\begin{equation}\label{eq:C-low-R}
	10^{12}|R(s)|\le0.08535(s/r)^\nu,\qquad 10^{12}|\mathcal J_R(s)|\le0.05178(s/r)^\nu.
\end{equation}
For the second bound use $2\pi\cdot0.70\cdot0.08535/(1+\nu)<0.05178$. Also the sum in the proof of \eqref{Eq.primdisk} before rounding the individual coefficients is less than $6.312\times10^{-13}$. Consequently
\begin{align}
	10^{12}|\mathcal J_{f_0}(s)|&\le(0.05178+3\pi\cdot0.237 r\cdot0.6312)s/r,\notag\\
	\|\mathcal J_{f_0}\|_{2,(0,r)}&<1.597\times10^{-15},\qquad
	\sup_{0<s\le r}\frac{s|\mathcal J_{f_0}(s)|}{2\pi}<2.201\times10^{-17}.\label{eq:C-primitive}
\end{align}
The calculations are given in \nolinkurl{extras/small_check.py} and \nolinkurl{extras/endpoint_check.py}. In particular \eqref{Eq.prof.anchor} follows without using the primitive on $[r,8]$.

We use $T_i,C_i$ from Subsection~\ref{Sec.prof.compare}. For $T_i$ an upper bound for the root mean square of $R_0$ suffices. In the calculations in \nolinkurl{balance.cc} we can thus use the sum of this bound and the first estimate of $|N_e|$ before its enlargement. For $C_i$ and the other terms containing $N_e$ use the enlarged bound in Subsection~\ref{Sec.ivenergy}.

Starting at the first interval, choose the centers of evaluation using the new Gauss estimates of the rates. Compute the signed potential at the first center and then whenever adding the next rate to the sum since the last evaluation would exceed $8\times10^{-16}$. Also use the last center. There are $19839$ evaluations. Subtract the \emph{computed} first value from all the values of $\mathscr H$, including the function we are enclosing. We do not have to add the error at the first center to the error at every center. The direct calculation of the $12850769$ signed groups, with the pole-subtracted diagonal and the two end contributions, gives a largest modulus of the computed differences less than $2.442\times10^{-13}$ and a maximum total radius less than $7.565853\times10^{-14}$. The earlier calculation with $7796$ anchors is retained for comparison, but its potential values and rates are not used in the present calculation.

Given an enclosure of the value at one center we can use its midpoint at either neighboring center by adding $T_i+T_{i+1}$ to its radius when crossing the common endpoint. Make one pass in increasing order of the indices, then one in decreasing order, at each step keeping the center and the radius of the smaller enclosure. Leave the first value equal to zero. If $p_i$ is the value thus chosen with error $d_i$, put $B_i=d_i+T_i+10^{-11}|p_i|$, with an outward rounding factor $1+10^{-8}$. We then have $|\mathscr H-p_i|\le B_i$ on $I_i$. At $a_*$ we may use the original error increased by $T_1$, since the first center was left unchanged. Apply \eqref{Eq.prof.signed} and take the smaller of the resulting estimate and
\begin{equation}\label{Eq.ivdirect}
	s|\mathcal J_{f_0}(s)|\le a_*|\mathcal J_{f_0}(a_*)|+2\pi\sum_{j\le i}2h_j b_j V_j f_j^*,\qquad s\in I_i .
\end{equation}
This estimate follows from \eqref{Eq.prof.J} and \eqref{Eq.iv.tile}. The signed sum of the $2h_j p_j$ for $j<i$ is accumulated with $64$ significant bits. Since there are fewer than $440000$ terms, including the products and additions we pay $4\times10^{-13}\sum_{j<i}2h_j|p_j|+10^{-28}$ for the rounding error. The anchor values themselves are enclosed separately using binary128. The nonnegative sums are made with extended precision and the factors in Subsection~\ref{Sec.ivenergy}.

Write $P_i$ for the resulting upper bound for $s|\mathcal J_{f_0}(s)|/(2\pi)$. Use $2\pi P_i/a_i$ for the bound for $|\mathcal J_{f_0}|$ on the interval. For example, if $H_i\ge\sup_{I_i}|H(X)|$, then the contribution to $U_m^2$ is at most
\[2h_i(2\pi H_i f_i^*+2\pi P_i/a_i)^2/D(a_i)^2.\]
For $W_m$ use $b_i^2 V_i/2.9$ in place of $H_i$ and double the term with $P_i$. In computing $H_i$ use the formula in \eqref{Eq.prof.tangent} with $|X-z_i|\le r_i(1)+E_{0i}$. Thus $|X^2-z_i^2|$ can be bounded by $(2|z_i|+r_i(1)+E_{0i})(r_i(1)+E_{0i})$. For intervals meeting an endpoint of any one of the norms count the interval in full.

We use \eqref{eq:C-primitive} at $a_*$ in both bounds for the primitive. The sums on $[r,8]$ with the restrictions in \eqref{Eq.prof.comparefinite} give
\begin{align}
	10^{12}(\|Df_0\|_{2,(r,\delta)},\widehat h_i,\widehat b_i)&\le(0.095359,0.000088488,0.000088625),\notag\\
	10^{12}(j_I,j_{I_m},j_L)&\le(0.00334635,0.113071,0.051467),\notag\\
	10^{12}(U_m,W_m,U_s)&\le(0.397316,0.181276,0.064285),\label{eq:C-finite}\\
	10^{12}(h_l,b_l,P_{\rm last})&\le(0.283016,0.00130327,0.030525).\notag
\end{align}
Here $P_{\rm last}$ bounds $8|\mathcal J_{f_0}(8)|/(2\pi)$. The sums are computed in \nolinkurl{assembleG_basic_1228.py}. For the displacement in this calculation we use the bounds
\begin{equation}\label{eq:C-egate}
	\|X-Y_0\|_\infty<1.744\times10^{-13},\qquad \|X'-Y_0'\|_\infty<9.412\times10^{-10}.
\end{equation}
To obtain them we intersect the intervals of Lemma~\ref{Lem.directcomparison} with the $468169$ source intervals, subtracting the position and velocity polynomials before adding the error bounds. The calculation in \nolinkurl{true_displacement.py} gives an upper bound on each interval. In \nolinkurl{displacement_gate_1228.py} we take the two maxima and also sum the products of the lengths and the position bounds to check the bound on $\|e\|_1$. The inputs are the bounds on the continuous functions in \eqref{Eq.iv.tile}, the individual enclosures of the logarithmic potential at the $19839$ anchors and the rounding errors for these enclosures. In particular the radii are propagated using the new bounds $T_i$. These estimates imply \eqref{Eq.prof.comparefinite}.

\subsection{The translation and scale at a center}

\phantomsection\label{Sec.prof.enter}

In this section we reduce \eqref{Eq.prof.enter} to a second quadratic form and to several estimates for integrals on $(0,d)$. There are two differences from the computation giving \eqref{Eq.prof.positive}. The measure and the weight have changed. Also, in the equation for $k$ the part due to $\Delta,\ell$ is of lower order than the terms which give rise to it. For this reason it is useful to take a primitive before estimating the effect of these three real parameters.

For the estimate of the three parameters at the center put
\begin{align*}
	r&=s/d,\qquad x=\log r,\qquad \omega=r^{-1/2},\qquad \rho=s/B_X,\qquad \alpha=3/2,\qquad \mathcal D=\partial_x+\alpha,\\
	\theta&=B_X/s+\theta_0+\varphi,\qquad D_z=z/(a_Xs\e^{\ii\theta}),\qquad k_z=\log D_z,\qquad \beta=\rho\dot\theta,\\
	M&=2\pi s^2|v|^2/B_X,\qquad K=\rho sv'/v,\qquad l=\rho sv/z,\qquad \psi=-\ii/l.
\end{align*}
Here a dot denotes $\dd/\dd x$ and the logarithm defining $k_z$ tends to zero at the center. In $0<s<d$ we have $u=u_k-u_b$, with $u_k=k/v=u_T$ on this interval. Write
\[U=\omega u/s=A+\ii\rho Z,\qquad p=\omega u'=P+\ii V=\mathcal D U,\qquad e_R=2\pi svR'(\ii-\tau)\rho Z.\]
The same letters with subscript $T$ refer to $u_k$, including $u_k$ in the exterior integrals. In the argument for these three parameters all unlabeled norms use $\dd x$ on $x<0$. In particular $\mathfrak y^2=\|p\|_2^2+\|Z\|_2^2$.

For a function $b$ in the output space near zero use the two maps
\[F[b]=2\pi \omega sv(b-c_b)/B_X,\qquad J[b]=\omega\mathcal P_b/s,\qquad \mathcal D J[b]=\Im F[b]/\rho.\]
Thus for $\widehat f=\mathcal A k$ we have $(\|F[\widehat f]\|_2,\|J[\widehat f]\|_2,|J[\widehat f](0)|,|c_{\widehat f}|)=(f_*,j_f,h_0,c_1)$, where $h_0=|\mathcal P_f(d)|/d$, $c_1=|c_f|$ and $f=-\widehat f$ as in \eqref{Eq.prof.enter}. Values of functions of $x$ at $x=0$ will also be denoted by the subscript $e$.

By the material formula the contribution from the exterior and the opposite arm is
\[\mathcal H(w)=\frac1{2\pi\ii}\left\{\int_d^\infty\frac{u_k'(\sigma)}{w-X(\sigma)}\dd\sigma+\int_0^\infty\frac{u_k'(\sigma)}{w+X(\sigma)}\dd\sigma\right\}.\]
In the last integral subtract $1/(w+c_X)$ from the kernel, using $u_k(0+)=u_k(\infty)=0$. For the local terms and the integral on the same arm put
\begin{align*}
	\mathscr L b&=\ol v(\ol b-s\ol{b'})+2\ii s\ol{v'}\Im b+(\ii-\tau)R'\Im b
	+\frac1{2\pi\ii}\pv\int_0^d\frac{b'(\sigma)}{X(s)-X(\sigma)}\dd\sigma .
\end{align*}
In particular $\widehat f=\mathscr L u_k+\mathcal H(X)$. Write $F=F[\mathscr L u]$, $J=J[\mathscr L u]$. In the next few formulas $F$ denotes this local function, independently of the fixed point variable. The constant subtracted in forming $F$ is
\[-\frac1{2\pi\ii}\int_0^d u'(\sigma)\frac{\dd\sigma}{z(\sigma)} .\]
Indeed $\int_0^d|u'|/s\dd s$ is finite. In the material formula after subtraction the integrand on $\sigma>2s$ has kernel bounded by $Cs/\sigma^2$. The resulting expression is bounded in the weighted output norm by Hardy's inequality. For $\sigma<s/2$ one uses the bound $C/\sigma$, and for comparable scales the argument for \eqref{Eq.prof.West} gives the same estimate on the dyadic intervals. The primitive after subtraction is also in $L^2(\dd x)$, as follows from the identities below. For $u_k$ we keep the constant, writing
\[F_T=2\pi\omega sv(\widehat f-\mathcal H(X))/B_X,\qquad J_T=J[\widehat f-\mathcal H(X)]+2\pi\omega\Im\{z(c_{\widehat f}-\mathcal H(c_X))\}/s .\]

Let $R_{s\sigma}=z(\min(s,\sigma))/z(\max(s,\sigma))$. Use the continuous logarithm tending to zero at $R_{s\sigma}=0$. Define
\begin{align}
	C&=\frac\omega s\int_0^d\big\{\log(1-R_{s\sigma})+z(s)/z(\sigma)\big\}u'(\sigma)\dd\sigma,\notag\\
	C_T&=\frac\omega s\int_0^d\log(1-R_{s\sigma})u_k'(\sigma)\dd\sigma,\label{Eq.prof.enterlog}\\
	S&=J-MZ+\Re(C+k_z U),\qquad S_T=J_T-MZ_T+\Re(C_T+k_z U_T).\notag
\end{align}
We use $S$ locally in this section. Both sets of functions satisfy
\begin{align}
	F&=M(\ol U-\ol p+2\ii\ol K Z)+\rho e_R-\ii(lU+\rho\mathcal DC),\notag\\
	\mathcal D S&=-A+(\beta-2M)Z+\Re(k_zp)+\Im e_R .\label{Eq.prof.enterode}
\end{align}
Indeed, the logarithmic derivative in \eqref{Eq.prof.enterlog} for $\sigma<s$ contributes $-v(s)/z(s)$ in addition to $v(s)/(z(s)-z(\sigma))$. This gives the term $lU$. Differentiating $z(s)/z(\sigma)$ accounts for the subtracted constant. For $u_k'$ the integrals at zero are first taken over $\sigma>\epsilon$, and then $\epsilon$ is sent to zero. The factor $\log(1-R_{s\sigma})=O_s(\sigma)$ at zero makes this legitimate. To see the cancellation in the second identity, use $\dot M/M=2+2\Re K/\rho$ and $\mathcal D(\rho Z)=V$. Then
\begin{align}
	\mathcal D(MZ)&=M\left(Z+\frac V\rho+2\frac{\Re K}\rho Z\right),\notag\\
	\mathcal D(J-MZ+\Re C)&=-2MZ-\Re(lU)/\rho+\Im e_R .\label{Eq.prof.primitivecancel}
\end{align}
In particular the terms containing $V/\rho$ cancel before we take a norm. Adding $\Re\mathcal D(k_z U)$ and using $l/\rho=1+\ii\dot\theta+\dot k_z$ proves \eqref{Eq.prof.enterode}.

For clarity, in the unsubscripted system $C\in L^2(\dd x)$ by Schur's test. In logarithmic variables the modulus of the kernel acting on $p$ is bounded by $C_1\e^{-|x-y|/2}$ off $|x-y|<1$ and by $C_1(1+|\log|x-y||)$ inside, where $y=\log(\sigma/d)$. Here one needs the subtraction of the first power for $\sigma>s$. These kernel bounds also give $\sup_{x<0}|C(x)|\le C_2\|p\|_2$ by the Cauchy-Schwarz inequality. Since $\rho Z=\Im U\in H^1$, $r^\alpha MZ=O(r^{1/2})$ and $r^\alpha(C+k_zU)\to0$ at the left endpoint. Hence solving the second equation of \eqref{Eq.prof.enterode} by integration from $-\infty$ gives a square integrable $S$ and thus a square integrable $J$. It gives exactly the primitive prescribed above, since $\mathcal D J=\Im F/\rho$, and multiplication by $r^\alpha$ gives zero limit for the solution obtained by integration from $-\infty$. All these identities hold first in distributions and then with the indicated traces. In particular, on compact intervals one may use the $L^2$ bound for a local Hilbert transform for the derivative of $C$.

We give first the following bounds for the geometry which enter the computation. Put
\[v_*=\frac{sv}{a_X B_X\e^{\ii\theta}},\quad E_z=D_z-1,\quad e_0=0.00654,\quad h_*=0.00193,\quad t_*=0.000105.\]
The bounds used on $0<s<d$ are
\begin{align}
	|E_z|&\le e_0,\quad |k_z|\le0.00656,\quad |v_*+\ii|\le0.01035,\quad |\beta+1|\le t_*,\quad \rho\le h_* r,\notag\\
	|l+\ii|&\le0.0174,\quad |l|\le1.017,\quad |\psi-1|\le0.0171,\quad |K+\ii|\le0.0284,\label{Eq.prof.entgeo}\\
	|M-1|&\le0.0208,\qquad \|R'\|_2^2\le0.0000402,\qquad {\rm Var}(1/\beta)\le0.000106,\notag\\
	\int_0^1 |E_z|\frac{\dd r}r&\le0.009,\qquad
	\left|\int_0^1 E_z\dd r\right|\le0.00008,\qquad
	\left|\int_0^1\Im(v_*+\ii)\dd r\right|\le0.00022.\notag
\end{align}
For the last two integrals one can use the oscillation of $\theta$. In fact, for $b\ge0$ and $n\ne0$,
\begin{equation}\label{Eq.prof.osc}
	\left|\int_0^1r^{b-1}\e^{\ii n\theta}\dd r\right|\le 2.01 h_*/|n|
\end{equation}
by integration by parts with the multiplier $r^{b+1}d/(\ii n B_X\beta)$. The same calculation on any subinterval uses the sum of the two endpoint values and the variation of $r^{b+1}/\beta$. In particular, for a term $a r^{p-1}\e^{\ii(m-1)\theta}$ of $E_z$ with $p>1$ the three upper bounds in the last line of \eqref{Eq.prof.entgeo} can be calculated with the contributions
\[\frac{|a|}{p-1},\qquad |a|t_m,\qquad |a|\left(|m|t_m+\frac{p h_*+|m|t_*}p\right),\]
where $t_m=1/p$ if $m=1$ and $t_m=2.01 h_*/|m-1|$ otherwise. In the last integral add $t_*$ for the leading term of $z$ and in all three add the corresponding bounds for the error of the finite expansion.

\begin{lemma}\label{Lem.prof.shift}
	Under \eqref{Eq.prof.entgeo} we have
	\begin{equation}\label{Eq.prof.enterdiff}
		|(S_e-A_e/2)-(S_{T,e}-A_{T,e}/2)|\le0.0022 L_*+0.018D_* .
	\end{equation}
\end{lemma}

\begin{proof}
	By the second equation in \eqref{Eq.prof.enterode}, with $h_b=vu_b$,
	\begin{align}
		d\frac{\dd}{\dd s}\{r^\alpha(S_T-S)\}
		&=(\Re(k_z u_b))'-\Re(h_b/z)-4\pi\Im(\ol v h_b)\notag\\
		&\quad+2\pi\Im\{vR'(\ii-\tau)\Im u_b\}.\label{Eq.prof.shift}
	\end{align}
	We verify the integration constant at zero. In $r^\alpha S_T$ the terms from $J_T$ and $k_zU_T$ tend to zero. For $J_T$ this follows from \eqref{Eq.prof.primitive} and the fact that $\mathcal H$ is holomorphic at the center. The contribution of $u$ to $r^\alpha C_T$ also tends to zero, by the Cauchy-Schwarz inequality with $u'/s\in L^2(\dd s)$ and the logarithmic kernel estimate. For $u_b$ we have
	\[\sigma u_b'(\sigma)=-\Delta\e^{-\ii\theta(\sigma)}/a_X+o(1).\]
	Set $\sigma=sy$. In the measure $\dd y/y$ the logarithm is bounded by $C_1\min(y,1/y)$ off $[1/2,2]$, and by $C_1(1+|\log|1-y||)$ on this interval. These bounds follow from \eqref{Eq.prof.referencechord} and the choice of branch. Thus one may first remove neighborhoods of $0,1,\infty$ and then replace $D_z$ by one with an error tending to zero. On the remaining compact intervals expand the logarithm in a uniformly convergent series. Each fixed nonzero frequency of the source angle has integral tending to zero by \eqref{Eq.prof.osc} on the rescaled interval. For $y>1$ the frequency is $-n-1$ and for $y<1$ it is $n-1$. The term $n=1$, $y<1$ gives $r^\alpha C_T=\Delta\e^{-\ii\theta(s)}/(a_Xd)+o(1)$. Its real part cancels the corresponding term in $r^\alpha MZ_T$. The contribution of $u$ in the latter tends to zero since $\rho Z\in H^1(\dd x)$. This verifies the zero integration constant.

	Integrating \eqref{Eq.prof.shift}, we obtain
	\begin{align*}
		S_{T,e}-S_e+\ell
		&=\frac1d\Re\left\{k_z(d)\frac{\Delta+\ell z(d)}{v(d)}-\Delta\int_0^d\frac{\dd s}{z(s)}\right\}-\frac{4\pi}d\Im(\ol{z(d)}\Delta)\\
		&\quad+\ell\int_0^1(2-2\Re k_z+2\Im(\ol{D_z}v_*))\dd r+E_R .
	\end{align*}
	Here we used $\int_0^d s\Re(v/z)\dd s=d+d\Re k_z(d)-\Re\int_0^d k_z\dd s$. For the last term in \eqref{Eq.prof.shift}, take $|\Im u_b|\le|\Delta+\ell z|/|v|$ and apply the Cauchy-Schwarz inequality in $\dd x$ to get $|E_R|\le0.00004(L_*+D_*)$. By \eqref{Eq.prof.entgeo} and \eqref{Eq.prof.osc},
	\[a_X\left|\int_0^d\frac{\dd s}{z(s)}\right|\le2.01h_*+0.009/(1-e_0)<0.013 .\]
	For the coefficient of $\ell$ inside the integral write $2\Im(v_*+\ii)-4\Re E_z$ plus an error bounded by $e_0^2/(1-e_0)+2e_0\cdot0.01035$. Thus the integral has modulus less than $0.0011$. The term involving $k_z(d)$ is bounded by $0.000013(L_*+D_*)$ and $4\pi a_X|z(d)|<0.00389$. Finally $|A_{T,e}-A_e+2\ell|\le0.00197(L_*+D_*)$ since $|v_*(d)|\ge1-0.01035$. Thus the two coefficients in \eqref{Eq.prof.enterdiff} are at most
	\begin{align*}
		0.0011+0.000013+0.00004+0.00197/2&<0.0022,\\
		0.013+0.00389+0.000013+0.00004+0.00197/2&<0.018 .
	\end{align*}
\end{proof}

For $0<s<d<\sigma$ set $R_*=z(s)/z(\sigma)$ and
\begin{align}
	K_0&=\frac\omega s\int_d^\infty\frac{R_*^2}{1-R_*}u_k'(\sigma)\dd\sigma,\qquad
	K_1=\frac\omega s\int_d^\infty\{-\log(1-R_*)-R_*\}u_k'(\sigma)\dd\sigma,\notag\\
	M_n^+&=\frac1d\int_d^\infty(a_Xd/z(\sigma))^n u_k'(\sigma)\dd\sigma,\qquad
	k_n=r^{n-\alpha}\e^{\ii n\theta}D_z^n M_n^+.\label{Eq.prof.extM}
\end{align}
In this section $K_0,K_1$ are functions. Differentiation gives $\rho\mathcal D K_1=lK_0$. Denote by $F_-,J_-$ the contribution of the opposite arm to $F[\mathcal H(X)],J[\mathcal H(X)]$. Then
\begin{align}
	F[\mathcal H(X)]&=\ii lK_0+F_-,\qquad J[\mathcal H(X)]=\Re K_1+J_-,\notag\\
	F_T&=F[\widehat f]+\rho\mathcal D(H_0-\ii K_1)-F_-,\quad
	J_T=J[\widehat f]+\Im H_0-\Re K_1-J_-,\label{Eq.prof.enterforce}\\
	H_0&=2\pi\omega z(c_{\widehat f}-\mathcal H(c_X))/s .\notag
\end{align}

Here and below the following further geometric inequalities are used. Take $1.0047\le |D_z(d)|\le1.0048$, $|D_z-1|\le0.00771$ on $(d,\delta)$, and $|z(s)|/s\ge0.228,0.204$ on $(\delta,2\delta),(2\delta,\infty)$, respectively. Take $|w+X(\sigma)|\ge0.31$ on $|w-c_X|\le0.00133$. We have
\begin{align}
	\max(\|F_-\|_2,\|J_-\|_2,|J_-(0)|)&\le0.00004 w_-+0.00013 w_+,\notag\\
	2\pi a_X|\mathcal H(c_X)|&\le0.024w_-+0.76w_+ .\label{Eq.prof.opp}
\end{align}
For the opposite arm subtract the value of the kernel at $\sigma=0$. The resulting kernel and its derivative in $w$ are bounded in modulus by $12\sigma$ on $\sigma<d$ using $|z(\sigma)|\le0.237\sigma$ and $|w+c_X|\ge0.47$. On $\sigma>d$ both are bounded by $15$. Thus the field and its derivative multiplied by $2\pi$ are at most $12d^2w_-+15d\sqrt{10}\,w_+\le0.1(w_-+\sqrt{10}\,w_+)$. For $F_-$ multiply the last bound by $0.70\cdot0.237d/B_X$ and for $J_-$ integrate the difference of the fields on the straight segment from $c_X$ to $X(s)$ to obtain the factor $0.237^2 d/2$. Both bounds contain an additional factor $\sqrt r$ of norm one. The part of $2\pi a_X|\mathcal H(c_X)|$ from the same arm is at most $a_X\sqrt{1+10(d/0.25)^3}\,w_+/(0.204\sqrt3)$ by the Cauchy-Schwarz inequality. This proves \eqref{Eq.prof.opp}.

With $A_0=1.008^{2n},A_1=1.027^{2n}/2,A_2=1.148^{2n}/2$ put
\[m_n^2=\frac{A_0+(A_1-A_0)0.8^{2n+1}+(A_2-A_1)0.4^{2n+1}+19A_2(d/0.25)^{2n+1}}{2n+1}.\]
By the Cauchy-Schwarz inequality, $|M_n^+|\le m_nw_+$. For $\sigma\ge\delta$ take $A_0=0$, denoting the resulting constant by $m_n^{\rm out}$. These estimates hold also with absolute values inside the integral. Let
\[K_0^h=K_0-\sum_{n=2}^{18}k_n,\qquad K_1^h=K_1-\sum_{n=2}^{18}k_n/n .\]
Then the bounds we need are
\begin{align}
	(\|K_1^h\|_2,\|r^{-2}K_0^h\|_2,\|r^{-2}K_1^h\|_2)&\le(0.0081,0.325,0.0112)w_+,\notag\\
	(\|K_1\|_2,|K_1(0)|)&\le(0.252,0.85)w_+.\label{Eq.prof.Kest}
\end{align}
We give the kernel estimates leading to these constants.

In \eqref{Eq.prof.polar} replace $W$ by $z$. Use the following bounds in place of those in that formula. The last two columns specify the number $N$ of terms retained and the constant $b_1$ in the two integrals in \eqref{Eq.prof.errkernel}.
\begin{equation}\label{Eq.prof.polar2}
	\begin{array}{|c|c|c|c|c|c|c|c|}\hline
\text{upper bound for }s,\sigma&b_r&b_\theta&b_0&\nu&T_0&N&b_1\\ \hline
d&0.008&0.014&0.014&0.014&518&24&22.804\\ \hline
\delta&0.010&0.020&0.023&0.020&414&18&16.815\\ \hline
\end{array}
\end{equation}
More precisely replace $24.5$ by $N+1/2$ in $D_1$, and $1/2$ by $3/2$ in the subtracted constant of $b_1$. This allows the weight $\e^{3d_1/2}$ in the first line of \eqref{Eq.prof.errkernel}. With $d_1=|\log(s/\sigma)|$ define
\[W_1(t,\omega)=C_1D_1(\omega)\int_t^\infty\frac{\e^{-b_1 u}}{\sqrt{u^2+H_0(\omega)^2}}\dd u.\]
By \eqref{Eq.prof.periodsum} applied to the decreasing functions $W_1$ and $W_1^2$ the one-sided Schur bound for the logarithmic remainder and the bound of the endpoint trace in the same weight are
\[C_1(g_1 I_1/\pi+I_0/T_1),\qquad \left(\frac{g_1}\pi\int_0^\pi\int_0^\infty W_1^2\dd t\dd\omega+\frac1{T_1}\int_0^\pi W_1(0,\omega)^2\dd\omega\right)^{1/2}.\]
The respective upper bounds to check are $(0.004325,0.034422)$ and $(0.00789,0.04722)$. For the trace integral use Minkowski's inequality first in $\omega$. The integral of $D_1(\omega)^2/(u^2+H_0(\omega)^2)$ is bounded on each of the $128$ angular intervals as in Subsection~\ref{Sec.prof.inner}, with an arctangent in place of the inverse hyperbolic sine. Subdivide the positive $u$ axis at $(j/400)^2$, $0\le j\le400$, using the value at the left endpoint for this angular integral and integrating the exponential exactly. At zero use the bound $\exp(2(N+1/2)b_0)\pi/(2u)$ on the full angular integral, obtained by substituting $\tan(\omega/2)$. Beyond one keep its bound at one.

For the rational kernel between $(0,d)$ and $(d,\delta)$ with $N=18$ the needed operator norm is $0.25$. Write $x=\log(s/d)<0<y=\log(\sigma/d)$, $t=y-x$. If $0<t<0.004$ the change of argument lies in $[405t,\pi)$ by the second row of \eqref{Eq.prof.polar2}. Thus
\[t\e^{3t/2}\left|\frac{R_*^{19}}{1-R_*}\right|\le\frac{0.004\exp(18.5\cdot0.023)}{2\sin(0.81)}<1/235.\]
The kernel $1/(y-x)$ has norm at most $\pi$ by Schur's test with $|x|^{-1/2},y^{-1/2}$. For $t\ge0.004$ use \eqref{Eq.prof.periodsum} with the decreasing majorant
\[C_1D_1(\omega)\frac{\e^{-b_1t}}{\sqrt{\max\{t,0.004\}^2+H_0(\omega)^2}}.\]
The one-sided bound is at most
\[C_1\left(g_1 I_0/\pi+\frac{\pi\exp(18.5b_0)}{2T_1}\log(5/0.004)\right).\]
Taking $I_0\le0.394$ in the second row, the sum of the two bounds is less than $0.25$.

These estimates apply with input $\e^{-y/2}u_k'(\sigma)$, whose norm in $y>0$ is at most $w_+$ on $d<\sigma<\delta$. For $\sigma\ge\delta$ use $|R_*|\le0.83$ and set $B_{19}=m_{19}^{\rm out}(1+e_0)^{19}/0.17$. The bounds of $K_0^h,K_1^h$ in $L^2$ divided by $w_+$ are therefore $0.25+B_{19}/\sqrt{35},0.00789+B_{19}/(19\sqrt{35})$, respectively, and the trace bound of $K_1^h$ is $0.04722+B_{19}/19$. For $-0.1\le x<0$ multiply the norm bounds by $\e^{0.2}$ to include $r^{-2}$. For $x<-0.1$ use $|R_*|\le1.016r$ to obtain the bounds
\[\frac{m_{19}(1+e_0)^{19}\e^{-1.55}}{(1-1.016\e^{-0.1})\sqrt{31}}(1,1/19)w_+\]
for the weighted norms on that interval. Taking the sum of squares over these intervals proves the first line of \eqref{Eq.prof.Kest}. Lastly the scalar product of $r^{n-\alpha}\e^{\ii n\theta}D_z^n$ and $r^{m-\alpha}\e^{\ii m\theta}D_z^m$ is bounded by
\[
	G_{nm}=\frac{(1+e_0)^{n+m}-1}{n+m-3}+
	\begin{cases}1/(2n-3)&m=n,\\2.01h_*/|n-m|&m\ne n.\end{cases}
\]
This follows from \eqref{Eq.prof.osc} after replacing $D_z$ by one. Add $(\sum_{n,m=2}^{18}m_nm_m G_{nm}/(nm))^{1/2}$ and $\sum_{n=2}^{18}(1+e_0)^nm_n/n$ to the norm and trace bounds, respectively, for $K_1^h$ to obtain the second line of \eqref{Eq.prof.Kest}.

Finally put $b=4$, $t=\sqrt{2b-1}$, $t_j=\sqrt{2b+j}$, $a_*=2.01 h_*$ and use the linear functional
\[\langle g\rangle=\int_{-\infty}^0 r^{\alpha+b}g\dd x.\]
We have
\begin{align}
	b|\langle K_1\rangle|&\le0.02374 w_+,\qquad b|\langle C_T\rangle|\le0.094w_-,\notag\\
	\|r^2 C_T\|_2&\le4.05w_-,\qquad |C_T(0)|\le1.762w_-.\label{Eq.prof.averages}
\end{align}
For the first estimate use \eqref{Eq.prof.osc} and \eqref{Eq.prof.Kest}. The coefficient of $w_+$ is at most
\[b\sum_{n=2}^{18}\frac{m_n}n\left(\frac{a_*}n+\frac{(1+e_0)^n-1}{n+b}\right)+b\cdot0.0081/t_3 .\]
For $C_T$ retain $24$ terms and set $a_n=(1+e_0)^n,d_n=(1-e_0)^{-n}$. In the norm estimate for $r^2 C_T$ the kernel acting on $r^2 p_T$ has additional weight $\e^{(x-y)/2}$. The sum of the bounds is at most
\[0.00865+\sum_{n=1}^{24}\frac{a_nd_n}n\left(\frac1{n-1/2}+\frac1{n+1/2}\right).\]
At $x=0$ use the Cauchy-Schwarz inequality with $\sigma u_k'(\sigma)$, and $|D_z(d)|\ge1.0047$. This gives the bound $0.034422+(\sum_{n,m=1}^{24}((1+e_0)/1.0047)^{n+m}/(nm(n+m-1)))^{1/2}$. For the average interchange the two integrals and use \eqref{Eq.prof.osc} separately on $r<\sigma/d$ and $r>\sigma/d$. The coefficient of $w_-$ is at most
\begin{align*}
	b\left\{\frac{0.00865}t\right.&+\sum_{n=1}^{24}\frac{d_n}n\left(\frac{a_*}{nt_1}+\frac{a_n-1}{(n+b)t}\right)\\
	&+\left.\sum_{n=1}^{24}\frac{a_n}n\left(\frac{a_*}{n\sqrt{2\min(b,n-1)+1}}+
	(d_n-1)\sqrt{\frac2{(2n-1)(2b-1)(n+b-1)}}\right)\right\}.
\end{align*}
For example, in the second sum the last square root is the $L^2(0,1)$ norm of $y^{n-1}\int_y^1 r^{b-n-1}\dd r$, where $y=\sigma/d$. This proves \eqref{Eq.prof.averages}.

\phantomsection\label{Sec.prof.weakform}

We continue with the notation of Subsection~\ref{Sec.prof.enter}. The three trace estimates we use are
\begin{align}
	|A_e-2\ell|&\le0.903w_++0.00197(L_*+D_*),\notag\\
	|S_e+M(d)Z_e|&\le V^*=0.132 L_*+1.08D_*+1.8w_-+1.7w_++h_0+1.5c_1,\notag\\
	|S_e-A_e/2|&\le T^*=0.0022 L_*+0.018D_*+1.62w_-+0.78w_+\notag\\
	&\hspace{29mm}{}+0.085z_1+1.06 f_*+1.21 j_f+0.052 c_1.\label{Eq.prof.traces}
\end{align}
For the first, write $u_k(d)=-\int_d^\infty u_k'\dd s$. The Cauchy-Schwarz inequality gives
\[|u_k(d)|/d\le\sqrt{0.6+9.5d/0.25}\,w_+\le0.903w_+ .\]
Use the estimate for $A_{T,e}-A_e$ in the proof of Lemma~\ref{Lem.prof.shift}. To see the second bound, use the identity
\[S_{T,e}+M(d)Z_{T,e}=J[\widehat f](0)+\Im H_0(0)-\Re K_1(0)-J_-(0)+\Re(C_{T,e}+k_z(d)U_{T,e}).\]
Since $M=|v_*|^2$, we have $|M(d)(Z_{T,e}-Z_e)-\ell|\le0.018L_*+1.011D_*$. Also $|S_{T,e}-S_e+\ell|\le0.0022L_*+0.018D_*$ by the proof of Lemma~\ref{Lem.prof.shift}. The second bound follows by \eqref{Eq.prof.opp}, \eqref{Eq.prof.Kest}, \eqref{Eq.prof.averages} and $2\pi a_X\cdot1.0048<1.5$.

It remains to prove the last estimate. By \eqref{Eq.prof.enterode},
\[S_{T,e}=\langle-A_T+(\beta-(2+b)M)Z_T+\Re\{k_z(p_T+bU_T)\} +\Im e_{R,T}+bJ_T+b\Re C_T\rangle .\]
The real part of the first equation in \eqref{Eq.prof.enterode} gives
\begin{align*}
	P_T+2Z_T
	&=(M+\Im l)A_T+(1-M)P_T+(2+2M\Im K+\rho\Re l)Z_T\\
	&\quad+\rho\Re e_{R,T}+\rho\Im\mathcal DC_T-\Re F_T .
\end{align*}
Put $y=(3+b)/2$. Substituting this identity in $-y(P_T+2Z_T)+yP_T$, the remaining coefficient of $Z_T$ becomes
\[\beta+1+(M-1)-2yM(\Im K+1)-y\rho\Re l .\]
The coefficient of $M-1$ outside the product with $\Im K+1$ is now one.

For the absolute values in the average use
\[\langle|U_T|\rangle\le(0.903w_++w_-/t)/b,\quad \langle|p_T|\rangle\le w_-/t,\quad \langle|Z_T|\rangle\le z_1/t,\quad \langle|e_{R,T}|\rangle\le0.0001 z_1 .\]
For the first integrate $u_k'$ from $s$ to $d$ and interchange the integrals. The other bounds follow from $\|r^2p_T\|_2=w_-$, $\|r^2Z_T\|_2=z_1$ and \eqref{Eq.prof.entgeo}. For $G=H_0,K_1,C_T$ use
\[\langle\rho\mathcal D G\rangle=\rho(d)G(0)-(b+1)\langle\rho G\rangle.\]
The contribution of $H_0$ is at most
\[c_*(1.5c_1+0.024w_-+0.76w_+),\qquad c_*=b(a_*+e_0/(b+1))+2yh_*(1+e_0),\]
by \eqref{Eq.prof.opp} and \eqref{Eq.prof.osc}. Put $k_0=0.00656$, $l_0=0.0174$, $M_0=0.0208$, $K_*=0.0284$. By \eqref{Eq.prof.enterforce} and \eqref{Eq.prof.averages} the other contributions to $|S_{T,e}-A_{T,e}/2|$ are bounded by $y f_*/t_3+b j_f/t_3+B_- w_-+B_+w_++B_z z_1$, where
\begin{align*}
	B_-&=\frac{y+1/b+2k_0}{t}+0.094+\frac{b\cdot0.00004}{t_3}\\
	&\quad+y\left\{\frac{M_0+l_0}{bt}+\frac{M_0}t+\frac{0.00004}{t_3}
	+h_*\left(1.762+\frac{(b+1)4.05}{t_1}\right)\right\},\\
	B_+&=0.903(1/b+1/2+k_0)+0.02374+\frac{b\cdot0.00013}{t_3}\\
	&\quad+y\left\{\frac{0.903(M_0+l_0)}b+\frac{0.00013}{t_3}
	+h_*\left(0.85+\frac{(b+1)0.252}{t_5}\right)\right\},\\
	B_z&=\frac{t_*+M_0+2y(1+M_0)K_*+yh_* l_0}t+0.0001(1+yh_*).
\end{align*}
This and Lemma~\ref{Lem.prof.shift} prove \eqref{Eq.prof.traces}.

The reason for keeping the quantities $M_n^+$ in \eqref{Eq.prof.extM} is that they can be used as boundary data in a finite system of differential equations. For $1\le n\le24$ set
\begin{align*}
	\zeta_n&=\frac{\omega\e^{-\ii n\theta}}s\int_0^s\left(\frac{z(\sigma)}{a_Xs}\right)^nu'(\sigma)\dd\sigma,\\
	\ol\iota_n&=\frac{\omega\e^{\ii n\theta}}s\int_s^d\left(\frac{a_Xs}{z(\sigma)}\right)^nu'(\sigma)\dd\sigma
	+\bm1_{\{2\le n\le18\}}\,r^{n-\alpha}\e^{\ii n\theta}M_n^+ .
\end{align*}
For $n=1$ replace $\int_s^d$ in the second formula by $-\int_0^s$. This is due to the additional term $z(s)/z(\sigma)$ in \eqref{Eq.prof.enterlog}. Write
\begin{align}
	C_*&=C-\sum_{n=2}^{18}k_n/n,\qquad F_*=F+\ii l\sum_{n=2}^{18}k_n,\qquad J_*=J+\Re\sum_{n=2}^{18}k_n/n,\notag\\
	C_*&=-\sum_{n=1}^{24}\frac{D_z^{-n}\zeta_n+D_z^n\ol\iota_n}n+e_C,\qquad
	J_*=S+MZ-\Re(C_*+k_zU).\label{Eq.prof.weakvars}
\end{align}
The differential equations are
\begin{align}
	\mathcal DA&=P,\qquad
	\mathcal DS=-A+(\beta-2M)Z+\Re(k_zp)+\Im e_R,\notag\\
	\left(\mathcal D+\frac{\ii n\beta}{\rho}\right)
	\begin{pmatrix}\zeta_n\\ \iota_n\end{pmatrix}
	&=\begin{pmatrix}-n&0\\0&n\end{pmatrix}\begin{pmatrix}\zeta_n\\ \iota_n\end{pmatrix}
	+\begin{pmatrix}D_z^n p\\-\ol{D_z}^{-n}\ol p\end{pmatrix}.\label{Eq.prof.weakode}
\end{align}
In particular, including $M_n^+$ does not change the system. Put $\kappa_0=0.68$ and define
\[\mathfrak a=\int_{-\infty}^0 \{-\Re((\psi p+\kappa_0 Z)F_*)+7J_*^2+(P-Z)J_*\}\dd x .\]

The following is the matrix test for this form. Set
\begin{align*}
	\bm X&=(A,S,(\zeta_n,\iota_n)_{n=1}^{24})\in\R^{98},\quad
	\bm f=(P,Z,V,e_C,e_R)\in\R^7,\\
	F_0&=M(\ol U-\ol p+2\ii\ol K Z)+\rho e_R,\\
	Q_0&=\Re\left\{p\left(U+\sum_{n=1}^{24}(D_z^{-n}\zeta_n-D_z^n\ol\iota_n)\right)-(\psi p+\kappa_0 Z)F_0\right\}\\
	&\quad-\kappa_0 Z\Im(lU)+\kappa_0(V-2\alpha\rho Z)\Im C_*+7J_*^2+(P-Z)J_* .
\end{align*}
Use the same convention for real and imaginary parts as in \eqref{Eq.prof.state}. We use the $98$ dimensional matrices in \nolinkurl{weak64/guide24.npz}. Thus $\bm L$ acts on the negative imaginary parts of $\zeta_n,\iota_n$ and the two by two rotation blocks of $\bm J$ have upper right entries $-n$. With $x=\log(s/d)$ we use \eqref{Eq.prof.slowM} with $\beta$ in place of $\beta_0$. We need the weight $\alpha=3/2$. Define $\bm R=\bm R_0+\rho\Psi$ by \eqref{Eq.prof.slowM} with $u_0=\e^{x/4}$, using $\bm J$ given by multiplication by $\ii n$ on the two complex coordinates at each $n$, and zero on the first two real coordinates. Let $\bm L$ act by minus the imaginary parts of the complex coordinates with coefficients in the array \texttt{L}. The required inequality for all $\bm X,\bm f$ and $x<0$ is
\begin{align}
	Q_0+2V\bm L\bm X+2\rho Z\bm L(\dot{\bm X}-\alpha\bm X)
	-0.041|p|^2-0.024Z^2+50|e_C|^2+25|e_R|^2
	\ge\partial_x(\bm X^\top\bm R\bm X),\label{Eq.prof.weakLMI}
\end{align}
with the derivatives evaluated by \eqref{Eq.prof.weakode}. We give the verification since the weight in $\mathcal D$ and the terms involving $e_C$ change the small matrix in the Schur complement.

Write $\dot{\bm X}=\bm H\bm X+\bm B\bm f-\beta\bm J\bm X/\rho$ and denote the matrix of the left hand side by $Q$. Define $T,N_0,G_0,\mathscr D$ by \eqref{Eq.prof.schur} with the present matrices. In forming $Q$ use
\begin{equation}\label{eq:weak-linear-row}
 \rho\bm L(\dot{\bm X}-\alpha\bm X)
 =\rho\bm L((\bm H-\alpha\id)\bm X+\bm B\bm f)-\beta\bm L\bm J\bm X .
\end{equation}
In particular the two occurrences of $-\alpha$ in the first term on the right must both be retained, one in $\bm H$ and one outside it. As $\bm R_0\bm J=\bm J\bm R_0$, there is no singular coefficient in the remaining matrices either. By completing the square it suffices to show $G_0>0$ and $\|\mathscr D\|_{\mathrm F}<1$.

\noindent\emph{The seven variables in $\bm f$.}
We first replace $z$ by $X_{\rm a}-c_X$ in \eqref{Eq.prof.finiteinner}. Take $s=d\e^x$, $x=13(\cos\phi-1)$ and treat $\theta,\phi$ as independent. The following bounds hold on the real torus and on each of the strips $|\Im\theta|\le0.32$, $\phi$ real, and $|\Im\phi|\le0.23$, $\theta$ real. Conjugates on a strip are extended by reflection, as in Section~\ref{sec:B}.
\begin{equation}\label{eq:weak-strip}
\begin{array}{c|cccccccc}
 &|\rho|&|D_z-1|&|M-1|&|K+\ii|&|\psi-1|&|l+\ii|&|k_z|&|\beta+1|\\ \hline
 \text{real}&0.002&0.0066&0.021&0.029&0.018&0.018&0.0067&0.001\\
 \text{strips}&0.0028&0.0124&0.036&0.049&0.031&0.032&0.0125&0.001
\end{array}
\end{equation}
The real bounds hold for the true curve up to $d$. We take $|s|\le r$, $|\Im\theta|\le w$ with $(r,w)=(d,0)$, $(d,0.32)$ and $(1.45d,0)$, using $\exp(13(\cosh(0.23)-1))<1.45$. Put $h=r/B_X$ and $b_j=\sum_\lambda\lambda^j|\varphi_\lambda|r^\lambda$ for $j=1,2$. For each nonleading term of \eqref{Eq.prof.finiteinner} set $u=|b_{\alpha m}|r^{\alpha-1}\e^{w|m-1|}$ and $v=h\alpha+|m|(1+hb_1)$. The bounds for $|D_z-1|$, $|V_0+\ii|$ and $|\widehat V_1+1|$ are
\begin{align}
 E&=\sum u,\qquad V=h(1+b_1)+\sum uv,\notag\\
 P&=h\{2b_1+h(b_1^2+b_1+b_2)\}+\sum u\{v(v+h)+|m|h(1+hb_2)\}.\label{eq:weak-scalar}
\end{align}
For the leading term use $1-\beta^2+\ii\rho(1+\beta+\rho\ddot\varphi)$. On the real interval increase $E,V,P$ by $5\times10^{-13},4\times10^{-12},3\times10^{-11}$, respectively, by \eqref{Eq.refseventh}. Use $2V+V^2,(P+V)/(1-V),(E+V)/(1-V),(E+V)/(1-E)$ in the four middle columns starting with $|M-1|$.

Set $j=M+\rho\Im k_z$ and $f=\ii M(2\ol K-\rho)$. For $\bm X=0$ we have $J_*=jZ-\Re e_C$ and $F_0=-M\ol p+fZ+\rho e_R$. Eliminating the last four variables with diagonal entries $57,50,25,25$ subtracts
\begin{equation}\label{eq:weak-elimination}
 \frac{((7j-1/2)Z+P/2)^2}{57}
 +\frac{\kappa_0^2(V-3\rho Z)^2}{200}+\frac{\rho^2|\psi p+\kappa_0 Z|^2}{100}
\end{equation}
from the form with $e_C=e_R=0$. Here and below $P,V$ again denote the two components of $p$. In particular there is no $PV$ term. The two diagonal entries for $P,V$ are $M\Re\psi-0.041-\rho^2|\psi|^2/100$ less $1/228,\kappa_0^2/200$, respectively. The entry for $Z$ is
\[
 7j^2-j-\kappa_0\Re f-\kappa_0\rho\Re l-0.024
 -\frac{(7j-1/2)^2}{57}-\frac{11\kappa_0^2\rho^2}{200}.
\]

For clarity, write $h,m,k,p_0,q$ for the bounds on $|\rho|,|M-1|,|K+\ii|,|\psi-1|,|k_z|$ in \eqref{eq:weak-strip}. Then $|j-1|\le j_0=m+hq$, $|f+2|\le f_0=2m+(1+m)(2k+h)$ and $|\psi f+2|\le f_0+(2+f_0)p_0=:f_1$. For the contribution of $\rho\bm L\bm B$ use $b=15.874h\max_{1\le n\le24}|D_z^{\pm n}|$, since the sum of the absolute values of the coefficients of $\bm L$ is less than $15.874$. The two entries coupling $P,V$ with $Z$ have moduli bounded by
\[
 \frac{3.68+0.68m+j_0+f_1}2+b+\frac{6.5+7j_0}{114}+2h,\qquad
 \frac{f_1}2+b+2h .
\]
Here the terms with $f_1$ follow by taking the real and imaginary parts of $\psi f$, and the terms $2h$ cover the product $pU$ and the last two subtractions in \eqref{eq:weak-elimination}. The powers in $b$ are less than $1.175,1.35$ in the two rows. We obtain lower bounds $d_0,z_0$ on the real parts of the first two diagonal entries and the last one, and an upper bound $g_0$ on the Euclidean norm of the two couplings,
\begin{equation}\label{eq:weak-inverses}
 (d_0,z_0,g_0)=(0.915,6.21,2.04),\qquad (0.886,5.93,2.13),
\end{equation}
respectively. The norm of the block used in the first elimination is at most $0.14$. Indeed its squared Frobenius norm is at most
\[
 \frac{(6.5+7j_0)^2+1/4}{57^2}+\frac{\kappa_0^2(1+9h^2)}{100^2}+
 \frac{h^2(2(1+p_0)^2+\kappa_0^2)}{50^2}.
\]
On the real axis the smaller eigenvalue of $\left(\begin{smallmatrix}d_0&-g_0\\-g_0&z_0\end{smallmatrix}\right)$ exceeds $1.14^2/6$. Thus $G_0$ is positive and $\|G_0^{-1}\|_{\rm op}<6$. On the complex strips $z_0-g_0^2/d_0>0.80$. A second elimination gives $\|G_0^{-1}\|_{\rm op}\le1.14^2(1+g_0/d_0)^2/0.80<20$.

\noindent\emph{From the grid to the real interval.}
The bounds $\|\bm R_0\|_{\mathrm F}<13$, $\|\bm C\|_{\rm op}<10$, $\|\bm L\|<3.875$, $\|\bm L\bm J\|<16.57$ follow from the entries, using $\|\bm C^\top\bm C\|_{\mathrm F}<100$. The sum of $\|F_{jk}\|_{\mathrm F}|u_0|^j\e^{k|\Im\theta|}$ is less than $54$ on the real torus and $69$ on the strips. These are the symmetric coefficient matrices of \eqref{Eq.prof.slowM}. Thus $\|\bm R\|_{\mathrm F}<14$ and $\|\bm D\|_{\mathrm F}<4000$. The diagonal part of $\bm H$ has norm at most $25.5$. Adding the term $-A$ gives $\|\bm H\|_{\rm op}<28$. Squaring and adding the coefficients in \eqref{Eq.prof.weakode} gives $\|\bm B\|_{\mathrm F}<15$, since the powers contribute at most $96\cdot1.35^2$. To estimate $Q$ use the row norms of the forms in $Q_0$. Those of $C_*,J_*,F_0$ are less than $3.8,6,5$, respectively, by $\sum n^{-2}<1.65$ and \eqref{eq:weak-strip}. The row in parentheses multiplying $p$ has norm at most $1.01+\sqrt{96}\cdot1.35$. The row in \eqref{eq:weak-linear-row} has norm at most $4h(28+15+1.5)+1.001\cdot16.57$. Multiplying the row norms in each product and adding gives $\|Q\|_{\mathrm F}<500$. In particular $\|\bm C N_0\|_{\mathrm F}<20000$ and $\|\mathscr D\|_{\mathrm F}<10^{12}$ on both strips.

Take the angles $\theta=2\pi i/288,\ \phi=2\pi j/448$ and reflect at $j=0,224$. On the resulting $64800$ distinct grid points the procedure in \nolinkurl{extras/weak_grid.py} forms the complex rows in \eqref{Eq.prof.weakvars}, \eqref{Eq.prof.weakode}, and \eqref{eq:weak-linear-row} before symmetrizing their real products. Use the two occurrences of $e_C$ as independent real coordinates, and similarly for $e_R$. For the computed array of \eqref{Eq.prof.schur} the four maxima, in the order of \eqref{Eq.prof.samples}, are bounded by
\begin{equation}\label{eq:weak-samples}
 (0.489783,\ 0.000932,\ 0.000930,\ 0.000001761).
\end{equation}
We give the arithmetic allowances. Each scalar and each power $D_z^{\pm n}$ is evaluated in balls of $196$ bits, with conversion error less than $2\times10^{-16}$ times the absolute value of the converted real component plus $10^{-28}$. Use the binary64 product bounds of Section~\ref{sec:B}. The errors in each of the two arrays of rows forming $Q$ are less than $2\times10^{-13}$ in Frobenius norm. Indeed, apart from \eqref{eq:weak-linear-row} the entries are formed by scalar products and sums with at most $30$ factors of rounding along a term. In the two sums over $n$ the coordinates are disjoint. The absolute row majorants, obtained by adding the norms of the summands in $J_*,F_0$ before multiplication, have Euclidean norms less than $50,20$ for the left and right arrays, respectively. For \eqref{eq:weak-linear-row} the product of length $98$ costs at most $98\cdot2.3\times10^{-16}\cdot4(28+15+1.5)h$ using the diagonal and the two exceptional rows, and $\bm J$ has only one nonzero entry per nonzero column. The sum of the products of the computed row norms is less than $180$. Hence the error in $Q$ is less than $5\times10^{-11}$.

For the sums defining $\Psi$, first sum over $j$ and then $k$. A bound for the error in $\Psi$ is $200\cdot2^{-53}\cdot2\cdot54$ by expanding the complex products. The bounds for the two derivatives in \eqref{Eq.prof.slowM} are obtained by multiplying this by $2,6$, respectively. Using $\|\bm J\|_{\rm op}=24$ gives errors less than $2\times10^{-13},10^{-9}$ in $\bm R,\bm D$. The errors of $\bm H,\bm B$ are less than $10^{-13}$ from their displayed entries. For $\bm R\bm H,\bm R\bm B$ use $98\cdot2.3\times10^{-16}\cdot14$ times $260,15$, respectively, for multiplication alone. Including the input errors gives bounds $10^{-8},2\times10^{-9}$ on the errors of $T,\bm C N_0$. For the computed inverse $V_0$ of the small matrix the tests give $\|V_0\|_{\mathrm F}<3$, $\|G_0 V_0-\id\|_{\mathrm F}<10^{-12}$ with the computed $G_0$. For the true inverse we can therefore use the error
\[
 6(10^{-12}+7\cdot2.3\times10^{-16}\cdot100\cdot3+3\cdot5\times10^{-11})<10^{-9}.
\]
With $\|\bm C N_0\|_{\mathrm F}<54$, $\|T\|_{\mathrm F}<330$ on the grid, the errors of the inputs to the final products cost at most $100\cdot10^{-8}+2\cdot55\cdot6\cdot2\times10^{-9}+55^2\cdot10^{-9}$. The products themselves cost less than $10^{-7}$ by the same dot product bound. We allow $3\times10^{-5}$ in each sample, including the subtraction of the identity. The second differences are taken on the computed array, with subtraction errors less than $10^{-12}$.

We apply the difference estimates to the interpolant of the computed samples. For this interpolant we can round \eqref{eq:weak-samples} up to $(0.60,0.003,0.003,0.00003)$. The interpolant of the errors is estimated separately by $3\times10^{-5}\sqrt{288\cdot448}$ by discrete Parseval and the Cauchy inequality. In particular we need no difference estimate for the errors. With $c_m=\pi^2\sqrt m/32$ and $E(b,m)$ as in the proof following \eqref{Eq.prof.samples}, the bound on the real torus is
\begin{align}
 \|\mathscr D\|_{\mathrm F}
 &\le 0.60+0.003(c_{288}+c_{448})+0.00003c_{288}c_{448}+0.00003\sqrt{288\cdot448}\notag\\
 &\quad +E(0.32,288)+\sqrt{288}E(0.23,448)<0.65.\label{eq:weak-interpolation}
\end{align}
For $\bm C N_0$ start with $80.0001$ and apply \eqref{Eq.centrefourier} with $(b,m,n)=(0.32,288,40),(0.23,448,54)$ in this order. We obtain successive bounds $124.15,171$.

\noindent\emph{The omitted terms and the left endpoint.}
We compare the true coefficients with the finite sum at fixed $x,\theta$, and the coefficients of the finite sum with their limits for $x\le-26$. In either comparison the bounds on the changes in $(D_z,k_z,M,K,\psi,l,\rho,\beta)$ are
\begin{equation}\label{eq:weak-coefficient-errors}
 10^{-10}(0.4,0.4,1,1.3,0.9,0.9,0.00011,0.0001).
\end{equation}
For the first comparison use \eqref{Eq.refseventh} in the three quantities of \eqref{eq:weak-scalar}, taking differences in the quotients with $|D_z|>0.993$, $|V_0|>0.989$. For the second take $r=5.1091\times10^{-12}d$, $w=0$ in \eqref{eq:weak-scalar}.

We give details of the perturbation estimate. The change of $D_z^{\pm n}$ is at most $1.21n\cdot4\times10^{-11}$. Taking squares in the forcing rows of \eqref{Eq.prof.weakode} gives $\|\Delta\bm B\|_{\mathrm F}<7\times10^{-9}$ since $4\sum_{n=1}^{24}n^2=19600$. In the term in parentheses multiplying $p$, the row of the sum changes by at most $140\cdot1.21\cdot4\times10^{-11}$. In $C_*$ division by $n$ reduces this to $\sqrt{96}\cdot1.21\cdot4\times10^{-11}<4.75\times10^{-10}$. Thus the changes in the rows of $J_*,F_0$ are less than $6.2\times10^{-10},7\times10^{-10}$, respectively. For the latter use
\[
 (\sqrt3+2.06)|\Delta M|+1.021(2|\Delta K|+|\Delta\rho|)+\sqrt2|\Delta\rho|.
\]
For \eqref{eq:weak-linear-row} use $16.57|\Delta\beta|+4(0.002\|\Delta\bm B\|_{\mathrm F}+45|\Delta\rho|)<6\times10^{-11}$. The norm of the row of $J_*$ is less than $3$ on the real interval. Restricted to $\bm f$ its norm is less than $1.5$ and its change is less than $1.01\times10^{-10}$. The contribution of the product $(7J_*+P-Z)J_*$ to the error in $Q$ is therefore bounded by $43.42\cdot6.2\times10^{-10}$, and to the error in $G_0$ by $22.42\cdot1.01\times10^{-10}$. Multiplying the row bounds for the remaining terms gives
\begin{equation}\label{eq:weak-perturbation}
 \|\Delta Q\|_{\mathrm F}<5\times10^{-8},\qquad \|\Delta G_0\|_{\mathrm F}<7\times10^{-9}.
\end{equation}
Indeed the product containing $F_0$ costs at most $1.42\cdot9\times10^{-11}\cdot3+1.7\cdot7\times10^{-10}$, and the two terms with $\kappa_0$ outside this product cost less than $5\times10^{-10}$. The change in the row sum multiplying $p$ does not enter the restriction to $\bm f$.

Holding $\Psi$ fixed gives $\|\Delta\bm R\|_{\mathrm F}<6\times10^{-13}$ and $\|\Delta\bm D\|_{\mathrm F}\le54(3|\Delta\rho|+54|\Delta\beta|)$. Consequently $\|\Delta T\|_{\mathrm F}<5.1\times10^{-8}$ and $\|\bm C\Delta N_0\|_{\mathrm F}<1.49\times10^{-6}$. By the formula for the difference of the two inverses each comparison costs at most
\[
 100\cdot5.1\times10^{-8}+2\cdot172\cdot7\cdot1.49\times10^{-6}+172^2\cdot49\cdot7\times10^{-9}<0.015.
\]
At the limiting coefficients $\rho=0$, $\beta=-1$, the only dependence on $u_0$ is through $\bm D$. The two sums
\[
 \sum_k\big(\|\bm C(\bm J F_{jk}-F_{jk}\bm J)\bm C^\top\|_{\mathrm F}
 +k\|\bm C F_{jk}\bm C^\top\|_{\mathrm F}\big),\qquad j=1,2,
\]
are less than $0.0011,0.065$, respectively. For $u_0\le\e^{-26/4}$ the change from $u_0$ to zero thus costs at most $0.0011u_0+0.065u_0^2+100\cdot54^2u_0^3<0.0011$. Compare the finite sum at $x=-26$ with the limit, then compare the limit with the finite sum at $x<-26$, keeping the same independent angle. Including the change to the true curve gives
\begin{equation}\label{eq:weak-real-end}
 \sup_{x<0}\|\mathscr D\|_{\mathrm F}<0.65+3\cdot0.015+2\cdot0.0011<0.70 .
\end{equation}
This proves \eqref{Eq.prof.weakLMI}. The estimates with the unrounded coefficients can be checked in \nolinkurl{extras/weak_continuum.py}.

In addition to \eqref{Eq.prof.weakLMI} use the checks $\|\bm L\|\le3.875$ and
\begin{equation}\label{Eq.prof.Weakend}
	|\rho\bm X^\top\Psi\bm X|_{x=0}\le0.010(A_e^2+S_e^2)+0.115\mathfrak m^2,\qquad \mathfrak m^2=\sum_{n=1}^{24}(|\zeta_n(0)|^2+|\iota_n(0)|^2).
\end{equation}
The constant part $\bm R_0$ is block diagonal. In the first block require a lower bound $1.16A^2-1.656|AS|+0.09S^2$. For the block of order one require a lower bound $1.105$ times the identity. For $2\le n\le24$ the real and imaginary blocks are identical. For either block $\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$ check
\begin{equation}\label{Eq.prof.weakeigs}
	a>0.205,\qquad 0.205-c+\frac{b^2}{a-0.205}\le p_n,\qquad p_2=1.56,\quad p_3=2.99,\quad p_n=1.01\quad(n\ge4).
\end{equation}

For \eqref{Eq.prof.Weakend}, sum the coefficients of $\Psi$ first over $j$ since $u_0=1$ there. The sums over $k$ of the Frobenius norms of the upper left, upper right and lower right blocks, cutting after the first two coordinates, are less than $0.00671,4.671,54.001$, respectively. With $h=0.001928>\rho(d)$ we have
\[
 (0.010-0.00671h)(0.115-54.001h)>(4.671h)^2 .
\]
The diagonal entries on the left are positive, giving \eqref{Eq.prof.Weakend}. The assertions on $\bm R_0$ follow by rational arithmetic. For instance in \eqref{Eq.prof.weakeigs} the second test is $(a-0.205)(p_n+c-0.205)\ge b^2$ in the stored binary rationals.

\begin{lemma}\label{Lem.prof.wpressure}
	Under the preceding matrix and kernel bounds,
	\begin{align}
		\mathfrak a&\ge0.023\mathfrak y^2+0.90|\zeta_1(0)|^2-0.61w_+^2\notag\\
		&\quad+1.15A_e^2-1.656|A_e S_e|+0.08 S_e^2-0.002Z_e^2.\label{Eq.prof.pressure}
	\end{align}
\end{lemma}

\begin{proof}
	From \eqref{Eq.prof.enterode} and \eqref{Eq.prof.weakvars},
	\[F_*=F_0-\ii(lU+\rho\mathcal D C_*).\]
	When paired with $\psi p$ the finite sum in $C_*$ gives
	\[\frac\rho l\mathcal D(C_*-e_C)=\sum_{n=1}^{24}(D_z^{-n}\zeta_n-D_z^n\ol\iota_n).\]
	When paired with $\kappa_0 Z$ integrate by parts, using $(\rho Z)^{\cdot}=V-\alpha\rho Z$. Consequently
	\[\mathfrak a=\int_{-\infty}^0 Q_0\dd x+\Re\int_{-\infty}^0p\frac\rho l\mathcal D e_C\dd x -\kappa_0\rho(d)Z_e\Im C_*(0).\]
	By the logarithmic estimate in Subsection~\ref{Sec.prof.enter} we have
	\[\|e_C\|_2\le0.00865\|p\|_2,\qquad |e_C(0)|\le0.034422\|p\|_2 .\]
	In the integral containing the derivative of $e_C$ interchange $s$ and $\sigma$ in the part $\sigma>s$. Indeed the derivative of the remainder with respect to $\log z(s)$ has kernels $R_{s\sigma}^{25}/(1-R_{s\sigma})$ and $-R_{s\sigma}^{25}/(1-R_{s\sigma})$ on the two sides. The resulting integral on $\sigma<s$ has kernel of modulus
	\[2\sinh(3d_1/2)\left|\frac{R_{s\sigma}^{25}}{1-R_{s\sigma}}\right|.\]
	There is no diagonal term as the two logarithmic singularities have the same finite part. By \eqref{Eq.prof.oneside} with $0.51$ replaced by $3$ and the first row of \eqref{Eq.prof.polar2}, the one-sided bound to check is $0.012648$. This gives the same coefficient of $\|p\|_2^2$ for the absolute value of this integral. One can first prove the identity on compact intervals with symmetric deletion at the diagonal. The symmetrized integral converges by Schur's test, and the other terms converge by the stated square integrability. At the left endpoint choose a sequence tending to $-\infty$ on which the trace terms tend to zero. Alternatively, the differentiated remainder defines a bounded operator on $L^2(\dd x)$ by the local Hilbert transform and the kernel estimates on comparable scales as in \eqref{Eq.prof.West}, with exponential decay on separated scales. This justifies the same computation by density.

	The two terms added to $Q_0$ in \eqref{Eq.prof.weakLMI} are $\partial_x(2\rho Z\bm L\bm X)$. All coordinates of $\bm X$ are square integrable. For the first moment with the modified integral this follows by convolution with $\e^{-x/2}\bm1_{x>0}$ up to bounded multipliers, and all the other moment kernels have at least this rate of exponential decay. Also
	\[\|e_R\|_2\le 2\pi\cdot0.70\sqrt{1.01}\|R'\|_2\|U\|_\infty\]
	when $\rho Z$ is bounded by $|U|$. A smaller bound follows by using $|R'|\le0.15$ on $(0,d)$ together with $\rho\le h_*$. Namely $\|e_R\|_2\le2\pi\cdot0.70\sqrt{1.01}\cdot0.15 h_*\|Z\|_2$. We use the latter bound by \eqref{Eq.refpoint}. The two bounds
	\[0.041-50\cdot0.00865^2-0.012648-10^{-6}>0.023,\quad 0.024-25(2\pi\cdot0.70\sqrt{1.01}\cdot0.15 h_*)^2>0.023\]
	give the desired coefficients in the integral.

	At the right endpoint $|C_*(0)|\le2.2\mathfrak m+0.034422\|p\|_2$ by \eqref{Eq.prof.weakvars} and $\sum_{n=1}^{24}2(1-e_0)^{-2n}/n^2<2.2^2$. Thus the two boundary products are bounded by
	\[0.018|Z_e|\mathfrak m+0.000046|Z_e|\|p\|_2\le0.09\mathfrak m^2+0.002 Z_e^2+0.000001\|p\|_2^2 .\]
	After \eqref{Eq.prof.Weakend} the deduction from each frequency block is $0.205$ times the identity. Completing the square by \eqref{Eq.prof.weakeigs} leaves a cost of at most $\sum_{n=2}^{18}p_n|M_n^+|^2$ since $\iota_n(0)=0$ for $n\ge19$.

	We estimate these moments simultaneously. For $d<\sigma<\delta$ put $t=d/\sigma$. The rows acting on $u_k'(d/t)/t^2$ in $L^2(\dd t)$ are $\sqrt{p_n}t^n D_z(d/t)^{-n}\e^{-\ii n\theta(d/t)}$. With $D_z$ replaced by one, the diagonal entries of the Gram matrix are $p_n(1-0.8^{2n+1})/(2n+1)$. Use the variation bound in \eqref{Eq.prof.osc} also on $d<\sigma<\delta$ with $h_*$ replaced by $0.00242$. Then the off-diagonal entries are bounded by $\sqrt{p_np_m}\,2.01\cdot0.00242/|n-m|$. The maximum of the row sums of absolute values is below $0.3762$. The square of the Hilbert-Schmidt norm of the difference due to $D_z$ is at most
	\[B_0=\sum_{n=2}^{18}p_n(1.008^n-1)^2\frac{1-0.8^{2n+1}}{2n+1}.\]
	For $\sigma\ge\delta$ use $m_n^{\rm out}$. To add the two contributions, write the operator with rows $\sqrt{p_n}M_n^+$ as $(T_1,T_2)$ on the direct sum of the two source spaces. Its squared norm is $\|T_1T_1^*+T_2T_2^*\|$. Consequently
	\[\sum_{n=2}^{18}p_n|M_n^+|^2\le \left\{(\sqrt{0.3762}+\sqrt{B_0})^2+\sum_{n=2}^{18}p_n(m_n^{\rm out})^2\right\}w_+^2\le0.61w_+^2 .\]
	This proves \eqref{Eq.prof.pressure}.
\end{proof}

We explain how to estimate $\mathscr L u_b$ without differentiating a rapidly oscillating error. The needed inequalities are
\begin{equation}\label{Eq.prof.column}
	\binom{\|F[\mathscr L u_b]\|_2}{\|J[\mathscr L u_b]\|_2}
	\le\begin{pmatrix}0.0247&0.0176\\0.0099&0.00493\end{pmatrix}\binom{L_*}{D_*}.
\end{equation}
In the estimates below a pair of numbers is to be multiplied by $(L_*,D_*)^\top$. We give the extra data used in the verification.

First extend $u_b=(\Delta+\ell z)/v-2\ell s$ to the whole half-line. Denote by $\Delta_c G$ the difference $G(w)-G(c_X)$. By \eqref{Eq.prof.scale} and the material formula, after subtraction of the constant at the center, $\mathscr L u_b$ is the sum of
\begin{align}
	&\ell R-a((\Delta+\ell z)/v)R',\notag\\
	&-\frac1{2\pi\ii}\int_d^\infty\Delta_c\left(\frac1{w-X(\sigma)}\right) u_b'(\sigma)\dd\sigma,\label{Eq.prof.colsplit}\\
	&\frac1{2\pi\ii}\int_0^\infty\Delta_c\left(\frac{\Delta+\ell(w-c_X)}{(w+X(\sigma))^2}
	+\frac\ell{w+X(\sigma)}\right)\dd\sigma,\notag
\end{align}
where $w=X(s)$. To check the last line note that the translation $\Delta-\ell c_X$ contributes $2(\Delta-\ell c_X)/(w+X(\sigma))^2$ inside the integral. Subtract also $u_b'(\sigma)/(w+X(\sigma))$ and integrate by parts, using
\[v u_b=\Delta-\ell c_X+\ell X-2\ell\sigma v,\qquad \frac{\sigma v}{(w+X)^2}=\frac1{w+X}-\partial_\sigma\left(\frac{\sigma}{w+X}\right).\]
The boundary terms are zero after subtraction of the value at $c_X$. These calculations may first be made on truncated intervals, since $u_b=O(s)$ at both ends and the paired kernels decay quadratically at infinity.

For the first line of \eqref{Eq.prof.colsplit} use the checks $\|F[R]\|_2\le1.2\times10^{-9}$, $\|J[R]\|_2\le4\times10^{-7}$. For the term with $R'$ use $|\Delta+\ell z|/|v|\le0.00197s(L_*+D_*)$, \eqref{Eq.prof.entgeo} and the norm $2/3$ of the convolution inverse of $\mathcal D$ on $L^2$. The two bounds for this term are at most $(0.0001,0.0001)$ each. In the last line the derivative in $w$ of the expression in parentheses is exactly $-2(\Delta+\ell(w-c_X))/(w+X(\sigma))^3$. On the disk of radius $0.00133$ about $c_X$ assume $|w+X(\sigma)|\ge0.31$ and also $|w+X(\sigma)|\ge0.9\sigma$ when $\sigma\ge4$. Thus $2\pi$ times the modulus of the derivative of the field is at most $0.36(L_*+D_*)$. As in the proof of \eqref{Eq.prof.opp}, the contributions to the two norms are less than $(0.00012,0.00012)$ each.

In the middle line of \eqref{Eq.prof.colsplit} the norms are bounded by the norms of $lK_0,K_1$ with $u_k'$ replaced by $u_b'$. For the first $17$ terms of the expansion define
\[m_n^0=\frac1d\int_d^\infty(a_Xd/z(\sigma))^n\dd\sigma,\qquad W_d=z(d)/(a_Xd).\]
Integration by parts shows that $M_n^+$ for this input is
\[\ell\left\{(n-2)m_n^0-\frac{a_XW_d^{1-n}}{v(d)}\right\} +\frac{\Delta}{a_Xd}\left\{n m_{n+1}^0-\frac{a_XW_d^{-n}}{v(d)}\right\}.\]
Denote the two moduli in braces by $P_n$ and put $C_n=1.007^{n-1}P_n/\sqrt{2n-3}$. The moment checks needed are
\begin{equation}\label{Eq.prof.incm}
	\sum_{n=2}^{18}C_n\le(0.00465,0.00181),\qquad \sum_{n=2}^{18}C_n/n\le(0.00154,0.00057).
\end{equation}
Thus the two upper bounds for the finite part of $K_0,K_1$ are the respective right hand sides multiplied by $1.007$.

For $d<\sigma<\delta$ use $|K/l-1|\le0.06$, $|1/l|\le1.03$, $|D_z|^{-1}\le1.008$ and $\rho\le0.00242$. Write
\[u_b'=-2\ell-\Delta/z+(1-K/l)(\ell+\Delta/z).\]
Take $B_0=(1,1.01),B_1=(2,1.01),B_2=(0.12,1.08),B_3=(2.06,1.08)$. The four quantities $|\ell+\Delta/z|,|2\ell+\Delta/z|,|((2\ell z+\Delta)/v)'|,|u_b'|$ have the respective bounds $B_0,B_1,B_2,B_3$, by differentiation and the preceding estimates. Put $m=\sqrt{0.2}$. The high frequency part on this interval contributes at most
\begin{align*}
	&0.25m\cdot0.06 B_0+0.04722\cdot2.06\cdot0.00242 B_1+0.00789m B_2,\\
	&0.00789m B_3
\end{align*}
to the respective norms. Indeed $\|\e^{-y/2}\|_{L^2(0,\log(1.25))}=m$, $y=\log(\sigma/d)$. For the term $-2\ell-\Delta/z$ in $K_0^h$ use
\[\partial_\sigma\left(-\log(1-R_*)-\sum_{n=1}^{18}R_*^n/n\right) =-\frac{v(\sigma)}{z(\sigma)}\frac{R_*^{19}}{1-R_*} .\]
Integration by parts gives the term with $B_2$ and two endpoint terms with $B_1$. Use the $0.04722$ trace estimate at either endpoint, with $|z/v|\le1.03\sigma\rho(\sigma)$ and $(\sigma/d)^{1-\alpha}\le1$.

On $\delta\le\sigma\le4$ use three intervals with the data
\begin{equation}\label{Eq.prof.columnfar}
	\begin{array}{|c|c|c|c|}\hline
\text{interval}&b_0&g_0&P_0\\ \hline
[\delta,2\delta]&1.25&0.829&(6,2.2)\\ \hline
{[2\delta,0.095]}&2.5&0.464&(40,7)\\ \hline
{[0.095,4]}&16&0.08&(5100,5100)\\ \hline
\end{array}
\end{equation}
The conditions to verify are $\sigma\ge b_0d$, $|R_*|\le g_0 b_0dr/\sigma$ and $|u_b'|\le P_0$. The last two rows here use only the lower bound $|z(\sigma)|\ge0.204\sigma$ for the distance estimate. By direct integration each interval contributes at most
\[\frac{P_0 b_0 g_0^{19}}{(1-g_0)18\sqrt{35}}\quad\text{and}\quad \frac{P_0 b_0 g_0^{19}}{(1-g_0)18\cdot19\sqrt{35}},\]
respectively. For $\sigma>4$, $|R_*|\le0.0015r/\sigma$, $|u_b'|\le(1+1.1\sigma|v'|)(L_*+D_*)$ and $\|\sqrt{\sigma}v'\|_{L^2(4,\infty)}\le0.01$ suffice to bound both contributions by $10^{-10}(L_*+D_*)$. Indeed, use the power $19$ in the numerator and integrate the term with $v'$ by the Cauchy-Schwarz inequality. Summing the bounds for $K_0,K_1$, multiplying the first by $1.017$ and adding $(0.00031,0.00031)$ to each gives \eqref{Eq.prof.column}.

\phantomsection\label{Sec.prof.enterproof}

We now obtain \eqref{Eq.prof.enter} under the estimates of the preceding two sections. We have
\begin{align*}
	F_*&=F[\widehat f]-F[\mathscr L u_b]-F_--\ii lK_0^h,\qquad
	J_*=J[\widehat f]-J[\mathscr L u_b]-J_--\Re K_1^h .
\end{align*}
The linear functional $-\Re((\psi p+\kappa_0 Z)F)+(P-Z)J$ in $(P,V,Z)$ has norm at most $1.24|F|+1.42|J|$ since $|\psi|\le1.0171$. In the terms with $K_0^h,K_1^h$ we can use $r^2p,r^2Z$ instead of $p,Z$ by \eqref{Eq.prof.Kest}. On $(0,d)$, $s|u_b'|\le2.06sL_*+1.08dD_*$ and $|\Im u_b|/\rho\le1.03(sL_*+dD_*)$ by \eqref{Eq.prof.entgeo}. Consequently
\begin{align*}
	\|r^2p\|_2&\le s_*=w_-+1.19L_*+1.08D_*,\\
	\|r^2 Z\|_2&\le t_0=z_1+0.60L_*+1.03D_* .
\end{align*}
The coefficients of $s_*,t_0$ after taking out $w_+$ are bounded by $1.0171\cdot1.017\cdot0.325+0.0112<0.35$ and $0.68\cdot1.017\cdot0.325+0.0112<0.237$. Using \eqref{Eq.prof.opp} and \eqref{Eq.prof.column} gives
\begin{align}
	\mathfrak a&\le\mathfrak y F^*+7(J^*)^2+w_+(0.35s_*+0.237t_0),\notag\\
	F^*&=0.045L_*+0.029D_*+0.00012w_-+0.0004w_++1.24 f_*+1.42 j_f,\label{Eq.prof.pressupper}\\
	J^*&=0.0099L_*+0.00493 D_*+0.00004w_-+0.0084w_++j_f.\notag
\end{align}

The first moment in \eqref{Eq.prof.pressure} has a special role. In fact
\[\int_0^d z u_b'\dd s=z(d)\frac{\Delta+\ell z(d)}{v(d)}-d\Delta-3\ell\int_0^d z\dd s .\]
This follows by integrating by parts and using $v u_b=\Delta+\ell z-2\ell sv$. Use the additional scalar check
\[\left|\int_0^d z\dd s\right|\le0.003899a_X d^2 .\]
It can be made by \eqref{Eq.prof.osc}, separating $D_z-1$ into the individual frequencies of the expansion. The contribution from $u_k$ to $\zeta_1(0)$ is at most $1.007w_-$ by the Cauchy-Schwarz inequality. Since $|D_z(d)|\le1.0048$, this proves
\[|\zeta_1(0)|\ge D_*-m_0,\qquad m_0=0.014L_*+0.002D_*+1.007w_- .\]
In particular its square is bounded below by $D_*^2-2m_0D_*$, irrespective of the sign of $D_*-m_0$.

Set $A_*=|A_e|$ and $L^*=(A_*+0.903w_++0.00197D_*)/1.99803$. By \eqref{Eq.prof.traces}, $L_*\le L^*$ and, since $M(d)\ge0.979$,
\[0.02S_e^2-0.002Z_e^2\ge-0.00234(V^*)^2,\qquad 0.06S_e^2\ge0.06|A_e S_e|-0.015A_*^2 .\]
Using also $|S_e|\le A_*/2+T^*$, we deduce from \eqref{Eq.prof.pressure} and \eqref{Eq.prof.pressupper}
\begin{align}
	0&\ge0.023\mathfrak y^2+0.90(D_*^2-2m_0D_*)+0.337A_*^2-1.596A_* T^*-0.00234(V^*)^2\notag\\
	&\quad-0.61w_+^2-\mathfrak y F^*-7(J^*)^2-w_+(0.35s_*+0.237t_0).\label{Eq.prof.endmatrix}
\end{align}
Upon replacing $L_*$ by $L^*$ set
\[\bm z=(\mathfrak y,A_*,D_*)^\top,\qquad \bm r=(w_-,w_+,z_1,f_*,j_f,h_0,c_1)^\top .\]
Write the right hand side of \eqref{Eq.prof.endmatrix} as
\[\bm z^\top Q\bm z-2\bm z^\top N\bm r-\bm r^\top P_0\bm r .\]
For reproducibility, the following are the steps of the rational calculation giving \eqref{Eq.prof.enter}. For a product of two linear forms with coefficient columns $a,b$ use the matrix $(ab^\top+ba^\top)/2$. Take successively the Schur complements of the first three diagonal entries, all of which are positive at their step. The negative of the resulting matrix is $R_0=P_0+N^\top Q^{-1}N$. Double its third diagonal entry to get $R_1$. Direct substitution gives $(R_1)_{ii}>0$, $(R_1)_{ij}^2\le(R_1)_{ii}(R_1)_{jj}$. Thus by completing the square any linear form $a^\top\bm z+b^\top\bm r$ is bounded by
\[(a^\top Q^{-1}N+b^\top)\bm r+\sqrt{a^\top Q^{-1}a}\sum_{i=1}^7\sqrt{(R_1)_{ii}}\,\bm r_i .\]
Take successively $\mathfrak y,L^*,D_*,L^*+D_*$. For each of these four choices the difference between the corresponding entry in \eqref{Eq.prof.enter} and $(a^\top Q^{-1}N+b^\top)_i$ is positive and its square exceeds $(a^\top Q^{-1}a)(R_1)_{ii}$. All comparisons in this last step involve only rational numbers and are given in \nolinkurl{center.py}. This proves \eqref{Eq.prof.enter}.

\subsection{The displacement and the change of circulation}

\phantomsection\label{Sec.prof.linear}

We turn to \eqref{Eq.prof.geom} and \eqref{Eq.prof.neargeom}. In this section $F$ denotes again the function in $\mathcal K$. Put
\[f=-R-F,\quad p=u_T',\quad b=\Im u_T,\quad Z=n(u_T),\quad a_T=a(u_T),\quad S_0=Z'/v,\quad k=a_T'+S_0 .\]
In particular $k$ is now a scalar function formed from $h$. The function $Z$ is the part of the displacement in the transverse direction. It is important that the direction can be written using $H(X)$, since the reference curve may have only two weak derivatives on a compact subinterval of the open half-line. Put
\[\rho=H(X)/v,\qquad \beta=b/\Re\rho,\qquad e=\Im H'(X)-\tau\Re H'(X),\qquad w=1/v,\qquad m=s|v|^2.\]
Then
\begin{align}
	Z&=\ii H(X)\beta,\qquad \beta'=(\Im k-\Re H'(X)\beta)/\Re\rho,\notag\\
	a_T'&=\Re k+\tau\Im k+e\beta,\qquad S_0=(\ii-\tau)\Im k-e\beta .\label{Eq.prof.repres}
\end{align}
By reparametrization or integration by parts the equation for the pair $(Z,-a_T)$ is
\begin{align}
	f&=\ol v(\ol{u_T}-s\ol k)+c_0\pv\int_0^\infty\sum_\pm\left\{
	\frac{a_T'(\sigma)}{D_\pm X}+\frac{D_\pm Z}{(D_\pm X)^2}\right\}\dd\sigma,\label{Eq.prof.transverse}
\end{align}
where $c_0=1/(2\pi\ii)$ and $D_\pm X=X(s)\pm X(\sigma)$. Indeed $h=va_T+Z$ and the variation in passing from $(h,0)$ to $(Z,-a_T)$ is $-a_T R'$. The integrated term at the center vanishes since $a_T(0+)=0$.

\begin{lemma}\label{Lem.prof.localreg}
	Assume {\rm (A)} and $h\in\mathcal X$, $\mathcal A h=f\in H^1_{\loc}(0,\infty)$. Then $a_T,Z$ belong to $H^2_{\loc}(0,\infty)$. If $X$ is also locally $H^3$ on the support of $\chi$ in $(0,\infty)$, then $y,g$ are locally $H^2$ there and on the entire open half-line.
\end{lemma}

\begin{proof}
	On a compact subinterval all coefficients in \eqref{Eq.prof.repres} belong to $H^1$. We first explain the error estimates for freezing the coefficients in the singular integral. Let $\mathcal H$ be the real Hilbert transform with kernel $1/(\pi(s-\sigma))$ and write $M_h v(s)=\int_0^1 v(s-th)\dd t$. In this proof only, $h$ in $M_h$ is the difference $s-\sigma$. Take smooth cutoffs to a slightly larger interval and to $|h|$ sufficiently small. Then $M_h v$ is bounded away from zero. The error after replacing $M_hv$ by $v(s)$ in either denominator of \eqref{Eq.prof.transverse} has the form
	\begin{equation}\label{Eq.prof.freeze}
		\int \xi(h)\{M_h v(s)-v(s)\}\Psi(M_hv(s),v(s))\,B_h u(s)\frac{\dd h}h ,
	\end{equation}
	where $\Psi$ is smooth on the range, and $B_h u(s)$ is $u(\sigma)$ or $M_h u(s)$. We need the following two facts. For $u\in L^p$, $2\le p<\infty$, \eqref{Eq.prof.freeze} belongs locally to $H^\gamma$ for every $0<\gamma<1-1/p$. If $u$ is H\"older continuous of any positive exponent it belongs locally to $H^1$. Both facts hold also if the first $M_h v$ in the difference is replaced by $v(\sigma)$ and $\Psi=1$.

	To prove the first assertion decompose into smooth dyadic annuli $|h|\sim r$, $0<r\le1$. For the integral on one annulus the $L^2$ bound is $Cr^{1-1/p}\|u\|_p$ and the $L^2$ bound of the derivative is $Cr^{-1/p}\|u\|_p$. Indeed, with $V_r(s)=\int_{|t-s|<3r}|v'(t)|\dd t$ the coefficient preceding $B_h u$ without $\xi$ has modulus at most $CV_r$, and its derivative at fixed $\sigma$ is bounded by $C(V_r/r+|v'(s)|)$. We have
	\[\|V_r\|_2\le6r\|v'\|_2,\quad \|V_r\|_\infty\le\sqrt{6r}\|v'\|_2,\quad \frac1r\int_{|h|\sim r}|B_h u|\dd h\lesssim r^{-1/p}\|u\|_p .\]
	Derivative terms from the annular cutoff and the denominator have the additional factor $C/r$. For the derivative of $M_h u$ at fixed $\sigma$ use $(u(s)-M_hu)/h$. The extra term with $u(s)$ is bounded by $C\|V_r u\|_2/r\lesssim r^{-1/p}\|u\|_p$ by interpolation of the two bounds for $V_r$. Interpolating the two annular estimates, we obtain
	\begin{equation}\label{eq:annular-gain}
		\|\text{integral on } |h|\sim r\|_{H^\gamma}\le C_\gamma r^{1-1/p-\gamma}\|u\|_p .
	\end{equation}
	The exponent of $r$ is positive. Summing over dyadic $r$ proves the first assertion.

	For the second assertion differentiate the annular integrals with fixed source and freeze the input at $u(s)$ in the resulting expression. The difference is summable in $L^2$ by the positive H\"older exponent, including the derivative term $(u(s)-M_hu)/h$. The frozen expression is $u(s)$ times the derivative for the constant input. To bound this derivative, go back to the variable $h$ and replace $\Psi(M_hv,v)$ by $\Psi(v,v)$. The difference now contains two factors of $M_hv-v$. On differentiation one factor remains bounded by $C\sqrt{|h|}$ and the other is bounded in $L^2$, which suffices. For the main term use that
	\[v\mapsto\pv\int \xi(h)(M_hv-v)\frac{\dd h}h\]
	is bounded on $H^1$, by averaging truncated Hilbert transforms. Here the cutoff can be taken even. The same argument applies to $v(\sigma)-v(s)$. This proves both assertions.

	For the leading terms of the two integrals in \eqref{Eq.prof.transverse} we obtain $(2\ii v)^{-1}\mathcal H a_T'$ and $(2\ii v^2)^{-1}\mathcal H Z'$. In the second use integration by parts after freezing the denominator. All terms with separated source and target belong locally to $H^1$ by direct differentiation, using the subtraction at zero as in \eqref{Eq.prof.West}. Commuting $v$ past the Hilbert transform is covered by the estimate just proved. Thus, after division by $s\ol v$ and multiplication by an interior cutoff, the localized unknown $k_0$ satisfies
	\[\ol{k_0}+L\mathcal H k_0=f_0,\qquad L=-1/(2\ii m)\]
	with $L$ extended to a compactly supported $H^1$ function and with $f_0$ having the regularity stated for \eqref{Eq.prof.freeze}. In using those estimates we have $a_T',Z'\in L^p_{\loc}$ whenever $k\in L^p_{\loc}$ by \eqref{Eq.prof.repres}. Products with an $H^1$ coefficient preserve $H^\gamma$ for $0\le\gamma\le1$, by interpolation. Apply the operator $\ol{\cdot}-\ol L\mathcal H$ to obtain
	\[(1+|L|^2)k_0=\ol{f_0}-\ol L\mathcal H f_0+\ol L[\mathcal H,L]\mathcal H k_0 .\]
	The commutator has the same regularity gain. Starting with $p=2$ we obtain successively $H^{2/5}$, hence $L^6$, then $H^{3/4}$ and finally $H^1$ on nested compact subintervals. At the last step $\mathcal H k_0$ is H\"older continuous as well. Equation \eqref{Eq.prof.repres} gives the claim for $a_T,Z$. The claim for $y,g$ follows from \eqref{Eq.prof.choice}.
\end{proof}

We apply Lemma~\ref{Lem.prof.localreg} with $f=-R-F$. Indeed $F$ is locally $H^1$ by \eqref{Eq.prof.N}, and the local estimates for $R'$ give the same regularity for $R$. Only on the support of $\chi$ do we need one more derivative of $X$. There $0<s\le0.8d<\delta$, and we have the analytic expression in the first line of \eqref{Eq.refreplace}. In particular no third derivative across a polynomial junction is used.

Let $x=s-2.9/s$, so that $\dd s/\dd x=\lambda$. Put $I_s=(s_-,s_+)$ where $x(s_\pm)=x(s)\pm l$ with $l=0.16$. Subscripts on the unknowns will denote evaluation at the subscripted point. The identity used below is
\begin{align}
	\frac{f'}v&=\frac{\ol{v'}}v(\ol{u_T}-s\ol k)+\frac{\ol v}v(\ol p-\ol k)-s\frac{\ol v}v\ol{k'}+T,\label{Eq.prof.T}\\
	\frac{T_{\loc}}{c_0}&=\pv\int_{I_s}\frac{w_\sigma k'_\sigma+w'_\sigma k_\sigma}{D_-X}\dd\sigma
	+\int_{I_s}\frac{Z_s-Z_\sigma-S_0(s)D_-X}{(D_-X)^2}w'_\sigma\dd\sigma\notag\\
	&\quad+\left[\frac{w_\sigma(S_0(s)-k_\sigma)}{D_-X}\right]_{\sigma=s_-}^{s_+}.\label{Eq.prof.Tloc}
\end{align}
Here $T=T_{\loc}+T_{\rm out}$. For the other part let $J_+=1$, $J_-=\bm1_{\{\sigma\notin I_s\}}$, $d_\pm=X(s)\pm c_X$. For $s\ge s_a=0.0054$ take a fixed $s_0<0.0035$ such that $s_0<s_-$. Then
\begin{align}
	\frac{T_{\rm out}}{c_0}
	&=-\int_0^\infty p_\sigma\sum_\pm\left(\frac{J_\pm}{(D_\pm X)^2}-\frac1{d_\pm^2}\right)\dd\sigma
	+S_0(s)\int_0^\infty\sum_\pm\frac{J_\pm}{(D_\pm X)^2}\dd\sigma\notag\\
	&\quad-Z_s\sum_\pm\left\{\int_0^{s_0}\frac{2}{(D_\pm X)^3}\dd\sigma
	\pm\frac{w(s_0)}{(X_s\pm X(s_0))^2}\pm\int_{s_0}^\infty\frac{J_\pm w'_\sigma}{(D_\pm X)^2}\dd\sigma\right\}.\label{Eq.prof.Touter}
\end{align}
For $s<s_a$ replace the last line including its sign by
\begin{align}
	Z_s\left\{\int_{\Omega_s}\frac{w'_\sigma}{(D_-X)^2}\dd\sigma
	-\left[\frac{w_\sigma}{(D_-X)^2}\right]_{s/2}^{5s/4}
	-\int_{\sigma\notin(s/2,5s/4)}\frac{2}{(D_-X)^3}\dd\sigma
	-\int_0^\infty\frac{2}{(D_+X)^3}\dd\sigma\right\},\label{Eq.prof.Tinner}
\end{align}
where $\Omega_s=(s/2,5s/4)\setminus I_s$.

To prove the identities integrate the source term with $Z_\sigma$ in \eqref{Eq.prof.transverse} by parts using $p=k+Zw'$. The expression inside the finite part integral becomes
\[\sum_\pm\left(\frac{p_\sigma}{D_\pm X}+\frac{Z_s}{(D_\pm X)^2}\right).\]
On differentiating in $s$ and dividing by $v$ this gives
\[\sum_\pm\left(\frac{S_0(s)-p_\sigma}{(D_\pm X)^2}-\frac{2 Z_s}{(D_\pm X)^3}\right).\]
Integrate the last term by parts in $\sigma$ on $(s_0,\infty)$ for $s\ge s_a$ and on $(s/2,5s/4)$ on the same arm for $s<s_a$, keeping $s$ fixed. On $I_s$ the numerator of the same-arm term is now $S_0(s)-k_\sigma+(Z_s-Z_\sigma)w'_\sigma$. Integrating the first two terms by parts yields \eqref{Eq.prof.Tloc}. For the first term of \eqref{Eq.prof.Touter} use $\int_0^\infty p=0$. The subtraction is made also where $J_-=0$.

For smooth functions the finite parts in this derivation can equivalently be obtained by displacing the target on either side of the curve and averaging the two limits. For a direct verification, remove $|\sigma-s|\le\epsilon$ in the principal value in \eqref{Eq.prof.transverse} and differentiate including the two moving endpoints. In a second order pole subtract twice the leading coefficient divided by $\epsilon$ and in a third order pole twice the coefficient of $(\sigma-s)^{-2}$ divided by $\epsilon$. These subtractions are exactly the endpoint terms obtained by integration by parts, since for a smooth Laurent expansion the constant terms cancel in the difference of the two traces. The finite parts thus obey the two differentiations just used. To pass to $H^2$ on a compact interval approximate $v,Z',a_T'$ in $H^1$ there. The principal value term in \eqref{Eq.prof.Tloc} converges in $L^2$ by the Hilbert transform bound and the $O(|s-\sigma|^{-1/2})$ error after freezing the kernel. For the second integral the difference in the numerator is $\int_\sigma^s v(t)(S_0(t)-S_0(s))\dd t$, bounded by $C|s-\sigma|^{3/2}\|S_0'\|_2$. Young's inequality on the compact interval proves convergence in $L^2$. Thus \eqref{Eq.prof.T} holds in distributions. No derivative of $R'$ occurs in this formula.

The following coefficient bounds of $X$ are used for the second derivatives. Put $C=\sqrt{1+\tau^2}$ and $\sigma_B=\sqrt{1+B_X^2/s^2}$. Split $v'/v=L_0+L_1=L$, taking $L_1=0$ on $(0,s_0)$. Set
\[T_0=C^2\Im(H'(X)/\rho-L_0),\qquad e_0'=\Im(H''(X)v)-\tau\Re(H''(X)v)-T_0\Re H'(X).\]
In particular $\tau'=T_0-C^2\Im L_1$. The bounds are
\begin{align}
	(|\tau|,C,1/m,\lambda/(sm),|w|,|v|C/\sigma_B)&\le(0.62,1.18,1.87,0.294,1.01,1.2),\notag\\
	(\lambda|L_0|,\lambda|L_0|/m,s|wL_0|,\|\sqrt s L_1\|_2)&\le(1.08,0.83,5.65,0.012),\notag\\
	\frac{s}{\sigma_B}(C|L_0|,|T_0|,|e|/\Re\rho)&\le(1.12,0.47,1.34),\label{Eq.prof.hgeom}\\
	\lambda\left(\left|\frac{H'}\rho\right|,\left|T_0+\frac e{\Re\rho}\right|,\frac{s}{\sigma_B\Re\rho}\left|e_0'-e\frac{\Re H'}{\Re\rho}\right|\right)&\le(1.32,1.78,0.33),\notag\\
	C^2+\frac{s^2}{\sigma_B^2}\left|\frac{\ii\rho L_0}{\Re\rho}-T_0\right|^2&\le1.78^2.\notag
\end{align}
Here and below $H',H''$ without argument are taken at $X(s)$.

We give the verification of \eqref{Eq.prof.hgeom}. An estimate of $v'$ in the uniform norm on the whole interval containing the small corrections in \eqref{Eq.refrepair} would lead to a loss in some of the coefficients of the differentiated equation.

\begin{lemma}\leavevmode\label{Lem.coefflinear}
	Let $X$ be given by \eqref{Eq.refreplace}. Take $L_0=v'/v$ on $(0,\delta)$, $L_0=X_0''/v$ on $(\delta,4)$ and $L_0=0$ on $(4,\infty)$. Then \eqref{Eq.prof.hgeom} holds with
	\begin{equation}\label{Eq.L1price}
		\|\sqrt s\,L_1\|_2<1.7\times10^{-5}.
	\end{equation}
\end{lemma}

\begin{proof}
	We start with the pointwise estimates. Put $A=5-3\ii$, $A_0=-\ii/2-2Ac_X^2$ and $A_1=c_X^2(\ii/2+Ac_X^2)$. We use the formulas
	\[H(X)=\frac{W}X(AW-\ii/2),\qquad H'=3AX^2+A_0-A_1/X^2,\qquad H''=6AX+2A_1/X^3 .\]
	We describe the calculation in \nolinkurl{coefficients.py}. The precision in the interval arithmetic is $192$ bits. For $0<s\le4$ take
	\[R_*=\rho/s^2,\qquad U_*=s^2L_0,\qquad J_*=H',\qquad K_*=s^2vH''.\]
	Thus $s^2T_0=C^2\Im(J_*/R_*-U_*)$ and $s^2e_0'=\Im K_*-\tau\Re K_*-s^2T_0\Re J_*$. For instance the last expression on the fourth line of \eqref{Eq.prof.hgeom}, including $\lambda$, equals
	\[\frac{|s^2e_0'-e\Re J_*/\Re R_*|}{(s^2+2.9)\sqrt{s^2+B_X^2}\Re R_*} .\]

	For $s\le\delta$ put
	\[D_z=\frac{z}{a_Xs\e^{\ii\theta}},\qquad V_*=\frac{sv}{a_XB_X\e^{\ii\theta}},\qquad V_{**}=\frac{s^3v'}{a_XB_X^2\e^{\ii\theta}}.\]
	The bounds on \eqref{Eq.refleading} and \eqref{Eq.refseventh} give
	\[|D_z-1|<0.00772,\qquad |V_*+\ii|<0.0124,\qquad |V_{**}+1|<0.02131.\]
	In the middle bound we have used $|V_0+\ii|<0.012382$ from the sum in \nolinkurl{initial_bounds.py}. Use the three disks together with $|z|\le0.237\delta$ in
	\[R_*=-\frac{\ii D_z}{B_XV_*}\left(1-\frac z{2X}\right)(1+(6+10\ii)W),\qquad U_*=\frac{B_XV_{**}}{V_*} .\]
	Use $s|v|=a_XB_X|V_*|$ and $|K_*|\le0.70\delta|H''|$. In particular, the estimate of $R_*$ does not involve division by an interval containing zero.

	On $[\delta,4]$ use the $14004$ intervals for $X_0$ in \eqref{Eq.realjoin}, with the two extra cuts at the ends of the transition region included in this number. Write the polynomial of $X_0$ in the variable $x$ on $[-1,1]$, using the Taylor polynomial of degree $120$ in \eqref{Eq.realjoin}. Differentiate in $s$ before restricting these polynomials to a smaller interval. For $X,v,X_0''$ take the three constant coefficients on the smaller interval, with radii given by the sums of the moduli of the remaining coefficients, increased respectively by
	\[2\times10^{-17},\qquad 3.19\times10^{-10},\qquad 10^{-90} .\]
	Indeed the first two errors for the sum of the seven variations are at most $10^{-17}/\nu$ and $18\times10^{-11}/\nu$, with $\nu$ as in Lemma~\ref{Lem.twogrids}. Add the bounds for $K_0,K_0'$ in \eqref{Eq.referr.Kbound}. The last radius uses the error for $X_0''$ alone. Use the circumscribed square for each disk. We bisect whenever the interval calculation fails to give both $\Re R_*>0$ and all the pointwise bounds in \eqref{Eq.prof.hgeom}. On the intervals meeting $(3,4]$ we include the test $|Xv/s-1|<0.02$ used in Lemma~\ref{Lem.tailscalar}. At most three bisections along a branch suffice. We obtain $26466$ intervals.

	For $s\ge4$ use $x=1/s$ and \eqref{Eq.tailsmall} with the same subdivision as in Lemma~\ref{Lem.tailscalar}. Use $x^3\rho,x^2H',xvH''$ and $L_0=0$ to compute $T_0/x,x^2e,xe_0'$ by the formulas preceding \eqref{Eq.prof.hgeom}. Here the powers of $x$ in the denominators are canceled before the calculation. For example,
	\[\frac{T_0}x=C^2\Im\frac{x^2H'}{x^3\rho},\qquad xe_0'=\Im(xvH'')-\tau\Re(xvH'')-\frac{T_0}x\Re(x^2 H').\]
	The following are upper bounds for the ratios to the corresponding constants in \eqref{Eq.prof.hgeom}. We take the maximum in each line, leaving out the integral norm and taking square roots on both sides in the last line.
	\[
		\begin{array}{|c|c|c|c|c|c|}\hline
&1&2&3&4&5\\ \hline
(0,\delta)&0.849&0.961&0.926&0.827&0.901\\ \hline
(\delta,4)&0.999999&0.999995&0.999838&0.998808&0.999986\\ \hline
(4,\infty)&0.991&0&0.003&0.483&0.656\\ \hline
\end{array}
	\]
	
	Finally, $L_1$ on $(\delta,4)$ consists of $-K_0''/v$ and the seven second derivatives divided by $v$. The latter are supported in seven disjoint intervals of length $2\times10^{-6}$ below $0.0086$. Their sum before division has modulus at most $36\times10^{-5}/\nu<0.000635$. Thus by $|w|<1.01$, \eqref{Eq.referr.Kbound} and \eqref{Eq.tailimprove},
	\[\|\sqrt s L_1\|_2\le1.01\left(2\cdot4.89\times10^{-9}+0.000635\sqrt{14\times10^{-6}\cdot0.0086}+1.61\times10^{-5}\right).\]
	This proves \eqref{Eq.L1price}.
\end{proof}

By integration from infinity, $\sup\sqrt s\,|u_T|\le P$. Also $\sup|b|^2\le E^2/B_X$ by integrating $(b^2)'$ and using the Cauchy-Schwarz inequality. In particular $\|sL_1 b\|_2\le0.012E$. We have
\begin{align*}
	k&=p+\ii\rho L\beta,\qquad a_T'=\Re p+\tau\Im p+\tau'b,\qquad
	S_0=(\ii-\tau)\Im p+\left(\frac{\ii\rho L}{\Re\rho}-\tau'\right)b .
\end{align*}
By \eqref{Eq.prof.hgeom},
\begin{equation}\label{Eq.prof.first}
	(\|sk\|_2,\|sa_T'\|_2,\|s S_0\|_2)\le(1.52,1.30,1.82)E.
\end{equation}
Indeed the three coefficients can be taken to be $\sqrt{1+1.12^2}+1.18\cdot0.012$, $\sqrt{1.18^2+0.47^2}+1.18^2\cdot0.012$ and $1.78+(1.18+1.18^2)0.012$, respectively.

Let $\zeta$ be a compactly supported cutoff in $x$ such that $0\le\zeta\le1$, $|\partial_x\zeta|\le0.081$, $|\partial_x^2\zeta|\le0.017$. Take $r=s\lambda\zeta$, $M=\|r k'\|_2$, $K=\sup s\sqrt\lambda\,\zeta|k|$. Direct differentiation, using $\lambda/s\le0.294$, $|\lambda'|\le0.382$, gives $|r'|/s\le0.76$, $\lambda|r''|/s\le0.45$. Integrating the derivative of $\lambda|s\zeta k|^2$ and taking the average of the two bounds from the two ends yields
\begin{equation}\label{Eq.prof.KM}
	K^2\le1.52 E(M+1.1E),\qquad K\le1.6 E+0.5M .
\end{equation}
In fact $\|\lambda(s\zeta k)'\|_2\le M+(0.294+0.081)\|sk\|_2$. Also $\sup\sqrt\lambda\,\sigma_B|b|\le1.01 E$ by the bounds of $b$ and $\sqrt s b$ above. It follows from \eqref{Eq.prof.repres} that
\[\sup s\sqrt\lambda\,\zeta\max\{|a_T'|,|S_0|\}\le1.18K+1.36E .\]

We record three more estimates
\begin{align}
	\|rL k\|_2&\le1.08\cdot1.52 E+0.0066 K,\notag\\
	\left\|\lambda\zeta\left(\frac{\ol{v'}}v(\ol{u_T}-s\ol k)+\frac{\ol v}v(\ol p-\ol k)\right)\right\|_2&\le4.2 E+0.0066 K,\label{Eq.prof.alg}\\
	\max\{\|rZ''/v\|_2,\|r a_T''\|_2\}&\le1.18 M+5.1E+0.02K .\notag
\end{align}
For the first two use $\|rL_1 k\|_2\le0.012\sqrt{0.294}K$, $\|\lambda L_1u_T\|_2\le0.012\cdot0.294 E$, $\|u_T\|_2\le2P$ and $\|s(p-k)\|_2\le1.14 E$. For the last one use
\[S_0'=(\ii-\tau)\Im k'-(\tau'+e/\Re\rho)\Im k-(e'-e\Re H'/\Re\rho)\beta .\]
For $a_T''$ replace the first term by $\Re k'+\tau\Im k'$ and change the signs of the last two terms. Thus
\[\max\{\|r S_0'\|_2,\|r a_T''\|_2\}\le1.18M+3.08E+0.01K,\qquad \|(rS_0)'\|_2\le1.18M+4.47E+0.01K .\]
Indeed the terms with $L_1$ are bounded by $1.18^2\cdot0.0066K$ and $1.18^3\cdot1.32\cdot0.012E$, and the other lower order terms by $(1.78\cdot1.52+0.33)E$. Finally use $Z''/v=S_0'+LS_0$ and $\|rL_1 S_0\|_2\le0.0066(1.18K+1.36E)$.

\phantomsection\label{Sec.prof.second}

The leading term in \eqref{Eq.prof.Tloc} has a skew-symmetric part. This makes it possible to work on the entire half-line with the same equation. In the notation of Subsection~\ref{Sec.prof.linear} put
\[\mathcal T u(s)=c_0\frac{v_s}{s\ol v_s}\pv\int_{I_s}\frac{w_\sigma u_\sigma}{D_-X}\dd\sigma,\qquad \mathcal T_0 u(s)=c_0\pv\int_{I_s}\frac{u_\sigma}{(s-\sigma)\sqrt{m_s m_\sigma}}\dd\sigma .\]
We claim that
\begin{equation}\label{Eq.prof.skew}
	\int u\mathcal T_0 u\dd s=0,\qquad \|\mathcal T-\mathcal T_0\|_{2\to2}\le0.124,\qquad \|\mathcal T\|_{2\to2}\le1.26 .
\end{equation}
The first assertion follows from $s\in I_\sigma$ if and only if $\sigma\in I_s$. For the others put $t=|x(s)-x(\sigma)|\le l$, $U=(D_-X)/(v_s(s-\sigma))$. The ratios of the values of $s,\lambda,|v|$ at any two points in the intervening arc are bounded by $Q=1.049,D=1.064,V=1.193$, respectively. In fact the logarithmic derivatives of the first two with respect to $x$ are bounded by $0.294,0.382$. For the last the integral of $|L|$ with respect to $s$ on this interval is at most $1.08t+0.012\sqrt{0.294t}$. As $U$ is an average of $v/v_s$, by changing the average to the $x$ variable we get
\[|U-1|\le DV(1.08t/2+0.012\sqrt{0.294t}\cdot2/3)\le0.69t+0.0056\sqrt t,\qquad |1/U|\le1.128 .\]
Write $j=(m_s m_\sigma)^{-1/2}$. We have $j\le1.87$ and $j m_y\le\sqrt Q V<1.23$ at each intermediate point $y$, since the intervals from $y$ to the two endpoints are disjoint. Using $\lambda/(sm)\le0.294$ and $\lambda|L_0|/m\le0.83$ in the same computation gives
\begin{align*}
	j|\sqrt{\sigma/s}-1|&\le0.186t,\qquad j|\arg(v_s/v_\sigma)|\le1.021t+0.0122\sqrt t,\\
	j|U-1|&\le0.649t+0.0104\sqrt t .
\end{align*}
Hence the difference of the two kernels after removal of $c_0/(s-\sigma)$ has modulus
\[j\left|\sqrt{\sigma/s}\,\e^{\ii\arg(v_s/v_\sigma)}/U-1\right|\le2.1t+0.026\sqrt t.\]
The row and column integrals of the absolute difference are at most $D(2.1l+0.052\sqrt l)/\pi<0.124$. To estimate $\mathcal T_0$ remove both factors $m^{-1/2}$ and pass isometrically to $L^2(\dd x)$. Then $\sqrt{\lambda_s\lambda_\sigma}/(s-\sigma)$ differs from $1/(x(s)-x(\sigma))$ by at most $(\e^{0.382t/2}-1)/t<0.2$. The latter kernel with cutoff $t<l$ and factor $c_0$ has norm at most $0.59$ by the Fourier transform and $\sup_{a\ge0}|\int_0^a \sin y\,\dd y/y|=\int_0^\pi\sin y\,\dd y/y<0.59\pi$. This proves \eqref{Eq.prof.skew} since $1.87(0.59+0.2l/\pi)+0.124<1.26$.

Multiply \eqref{Eq.prof.Tloc} by $\lambda\zeta v/\ol v$, transfer the factor $r$ to the source and integrate by parts. The result is
\begin{align}
	\lambda\zeta\frac{v_s}{\ol v_s} T_{\loc}
	&=\mathcal T(rk'-rLk)+T_1+T_2+T_3,\label{Eq.prof.Tsplit}\\
	(T_1,T_2,T_3)
	&=c_0\frac{v_s}{s\ol v_s}\left(\int_{I_s}k_\sigma\left(\frac{r'_\sigma w_\sigma}{D_-X}-\frac{r_s-r_\sigma}{(D_-X)^2}\right)\dd\sigma,\right.\notag\\
	&\quad\left.\int_{I_s}\frac{r_s(Z_s-Z_\sigma-S_0(s)D_-X)}{(D_-X)^2}w'_\sigma\dd\sigma,\,
	\left[\frac{w_\sigma(r_sS_0(s)-r_\sigma k_\sigma)}{D_-X}\right]_{s_-}^{s_+}\right).\notag
\end{align}
On $\{r\ne0\}$ these terms satisfy
\begin{align}
	\|T_1\|_2&\le0.11\|sk\|_2,\qquad\|T_3\|_2\le15.5 E,\notag\\
	\|T_2\|_2&\le0.05\{\|(rS_0)'\|_2+0.80\|sS_0\|_2\}.\label{Eq.prof.Terror}
\end{align}
For $T_1$ take a common denominator and bound the numerator by
\[\tfrac12\sup |r''|\,|s-\sigma|^2+ |r'_\sigma|\,|s-\sigma|\,\left|\frac{D_-X}{v_\sigma(s-\sigma)}-1\right|.\]
Use Schur's test with input $\sigma k_\sigma$ to get the coefficient
\[\frac{1.87\cdot1.128^2 D}{\pi}\{0.225QD l+0.76D(0.69l+0.0112\sqrt l)\}<0.11 .\]
For $T_3$ the change of variable to either endpoint has Jacobian and inverse Jacobian at most $D$, and $\max(\lambda_s,\lambda_\sigma)/|s-\sigma|\le D/l$ there. Thus
\[\|T_3\|_2\le\frac{\sqrt Q\cdot1.87\cdot1.128 D}{\pi l} (\|sS_0\|_2+\sqrt D\|sk\|_2).\]
For $T_2$ use the two identities
\begin{align*}
	Z_s-Z_\sigma-S_0(s)D_-X&=\int_\sigma^s v_y(S_0(y)-S_0(s))\dd y,\\
	r_s(S_0(y)-S_0(s))&=\int_s^y (rS_0)'(z)\dd z+(r_s-r_y)S_0(y).
\end{align*}
The last difference is bounded by $0.76Q |yS_0(y)|\,|s-y|$. By \eqref{Eq.prof.hgeom},
\[\frac{|w'_\sigma||v_y|}{s|v_s|^2 |U|^2}\le \frac{1.59+2.85\lambda_\sigma |L_1(\sigma)|}{\lambda_\sigma}\]
since $0.83 QV^2\cdot1.128^2<1.59$ and $1.87V\cdot1.128^2<2.85$. In the $x$ variable the integral in $y,z$ is over a triangle of area $t^2/2$, and $\dd y\dd z/|s-\sigma|^2\le D^2\dd x(y)\dd x(z)/t^2$. Translating in $x$ by at most $l$ costs a factor $\sqrt D$ on $L^2(\dd s)$. For the term with $L_1$ use the Cauchy-Schwarz inequality in $t$ before taking the norm in $s$, with $\|\lambda L_1\|_{L^2(\dd x)}\le0.012\sqrt{0.294}<0.0066$. Summing the two sides gives the common factor $D^{5/2}(1.59l+2.85\cdot0.0066\sqrt l)/(2\pi)<0.05$. This proves \eqref{Eq.prof.Terror}.

Now multiply \eqref{Eq.prof.T} by $\lambda\zeta v/\ol v$ and take the real part of its integral against $rk'$, without conjugation. The leading derivative gives $-M^2$. For $\mathcal T(rk')$ use \eqref{Eq.prof.skew}. By \eqref{Eq.prof.alg}, \eqref{Eq.prof.Tsplit} and \eqref{Eq.prof.Terror}, dividing by $M$ when $M>0$ gives
\begin{equation}\label{Eq.prof.M}
	M\le\|\lambda f'/v\|_2+0.183M+22.4 E+0.016 K+\|\lambda\zeta T_{\rm out}\|_2 .
\end{equation}
Here $0.183=0.124+0.05\cdot1.18$, and the coefficient of $E$ can be taken to be
\[1.26\cdot1.08\cdot1.52+4.2+0.11\cdot1.52+15.5+0.05(4.47+0.80\cdot1.82)<22.4.\]

For $s\ge s_a$ define nonnegative kernels and functions
\begin{align*}
	A(s,\sigma)&=\frac{\lambda_s}{2\pi}\sum_\pm \frac{J_\pm}{|D_\pm X|^2},\qquad
	P(s,\sigma)=\frac{\lambda_s}{2\pi\sigma}\sum_\pm
	\left|\frac{J_\pm}{(D_\pm X)^2}-\frac1{d_\pm^2}\right|,\\
	V(s)&=\frac{|v_s|C_s}{\sigma_B(s)}
	\left\{\int_{s_0}^\infty A(s,\sigma)|w'_\sigma|\dd\sigma\right.\\
	&\quad+\left.\frac{\lambda_s}{2\pi}\sum_\pm\left(\int_0^{s_0}\frac2{|D_\pm X|^3}\dd\sigma+
	\frac{|w(s_0)|}{|X_s\pm X(s_0)|^2}\right)\right\}.
\end{align*}
The required geometric checks on this region are
\begin{align}
	\sup_s\int_0^\infty P(s,\sigma)\sqrt{s/\sigma}\dd\sigma&\le18,\qquad
	\sup_\sigma\int_{s_a}^\infty P(s,\sigma)\sqrt{\sigma/s}\dd s\le11.6,\notag\\
	\sup_s\frac1s\int_0^\infty A(s,\sigma)\dd\sigma&\le10.3,\qquad \sup_s V(s)\le14.1.\label{Eq.prof.offchecks}
\end{align}
In fact by \eqref{Eq.prof.Touter} and Schur's test with weight $s^{-1/2}$,
\[\|\lambda T_{\rm out}\|_{2,(s_a,\infty)}\le(\sqrt{18\cdot11.6+14.1^2}+10.3\cdot1.82) E<39 E\]
for $E>0$, with the non-strict inequality for $E=0$.

For $s<s_a$ write $V_0(s)=1+\log^+(d/s)/6$. The logarithmic weight appears when estimating an integral of the inverse square of the distance to the neighboring turns. More precisely,
\begin{equation}\label{Eq.prof.square}
	s\int_{\Omega_s}\frac{\dd\sigma}{|D_-X|^2}\le250V_0(s),\qquad \sigma\int_{\{s<s_a,\ \sigma\in\Omega_s\}}\frac{\dd s}{|D_-X|^2}\le250V_0(\sigma).
\end{equation}
For the proof use the geometric bounds for $s,\sigma\le\delta$, where $\phi=\arg z$,
\begin{align}
	|D_-X|&\ge0.94\cdot0.232\sqrt{s\sigma}
	\left(\log^2(s/\sigma)+4\sin^2((\phi_s-\phi_\sigma)/2)\right)^{1/2},\notag\\
	2.84&\le-s^2\phi'(s)\le2.964.\label{Eq.prof.arcgeo}
\end{align}
The first follows, for example, by the proof of \eqref{Eq.prof.errkernel} with the second row of \eqref{Eq.prof.polar2}. Denote the fixed and moving variables in \eqref{Eq.prof.square} by $t,y$. Let $h=\log(y/t)$ and $\theta=\phi_y-\phi_t$. Then $1/2\le y/t\le2$, $|\dd h|\le y|\dd\theta|/2.84$ and $0.15\le|\theta|\le2.964|1/y-1/t|$. The lower bound on $|\theta|$ uses $|x(s)-x(\sigma)|\ge0.16$. After taking out $(0.94\cdot0.232)^{-2}$ the region $|\theta|\le\pi$ contributes at most $15\delta/2.84$. For $||\theta|-2\pi n|\le\pi$, $n\ge1$, denote by $y_-,y_+$ the extreme values of $y$ on either side. We have $y_+/y_-\le1.016$ and $|h|\ge\min(y_-,t)(2n-1)\pi/2.964$. By
\[\int_{-\pi}^\pi\frac{\dd\theta}{b^2+4\sin^2(\theta/2)}\le\pi/b\qquad(b>0),\]
the two sides contribute at most $1.07/(2n-1)$ and $2.15/(2n-1)$. As $n\le0.5/t$, the whole sum is at most $21.1\{15\delta/2.84+3.22(1+\tfrac12\log(1/t))\}\le250 V_0(t)$. This proves \eqref{Eq.prof.square}.

For $s<s_a$ put $P_V=\|V_0 s p\|_2$, $B_V=\|V_0\sigma_B b\|_2$ on the whole half-line and $S_V=\|V_0 s S_0\|_{2,(0,s_a)}$. On $\Omega_s$ the three terms with denominator $(D_-X)^2$ in \eqref{Eq.prof.Touter} and \eqref{Eq.prof.Tinner}, including the factor $c_0\lambda$, cost at most
\begin{equation}\label{Eq.prof.Omega}
	40P_V+13.8S_V+31.2B_V .
\end{equation}
For the first kernel apply \eqref{Eq.prof.square} with $V_0(\sigma)\ge0.96 V_0(s)$ and $\lambda/(2\pi)\le s^2/18.2$, giving row and column bounds $2\cdot250/(18.2\cdot0.96)$ and $4\cdot250/18.2$. For the other terms use the row bound of \eqref{Eq.prof.square} and $s|w'_\sigma|\le2\cdot4.68$, $|Z_s|\le0.242\sigma_B(s)|b_s|$. Here we use the following additional bounds on $I$,
\begin{align}
	|\tau|&\le0.043,\quad s^2|\tau'|/B_X\le0.08,\quad s^2|L|/B_X\le1.0342,\quad s|w'|\le4.68 .\label{Eq.prof.coreextra}
\end{align}
For the boundary term in \eqref{Eq.prof.Tinner} use the two distance bounds $0.1135s,0.053s$, which follow from \eqref{Eq.prof.refbd}, and $|w_\sigma|\le\sigma/0.67$. This gives an additional $0.06E$.

For the remaining terms on the same arm put $y=\sigma/s$. If $y<1/2$, use
\[|D_-X|/s\ge0.232-0.237 y,\qquad s^2|(D_-X)^{-2}-d_-^{-2}|\le120y .\]
For $5/4<y\le1.62$ and $y>1.62$ use the respective lower bounds $0.228y-0.237$, $0.204y-0.237$ for $|D_-X|/s$. The integrals in $y>5/4$ of $(|D_-X|/s)^{-2}$ and $2(|D_-X|/s)^{-3}$ are bounded by $144$ and $2465$, respectively, by integrating either majorant from its left endpoint to infinity. Since $\|(sy)p(sy)\|_{L^2(\dd s)}=y^{-1/2}P$, the coefficients of $P,\|sS_0\|_2,\|\sigma_B b\|_2$ are at most
\begin{align*}
	&\frac{120\sqrt2+2\sqrt2/0.232^2+144/(5/4)^{3/2}}{18.2}<18,\qquad
	\frac{144+0.5/(0.232\cdot0.1135)}{18.2}<9,\\
	&\frac{0.242}{18.2}\left(2465+\frac1{0.237\cdot0.1135^2}\right)<38 .
\end{align*}
The second term in the first numerator accounts for the whole subtracted kernel on $y>1/2$, including $I_s$. On the opposite arm use $|D_+X|\ge0.26$ and $|D_+X|\ge0.9\sigma$ for $\sigma\ge4$. For the difference of the inverse squares use $50\sigma$ when $\sigma<s/2$ and $2/0.26^2$ otherwise. Thus the term with $p$ costs at most
\[\frac{s_a^2}{18.2}\left(50\sqrt{s_a/2}+\frac{2}{0.26^2}\sqrt{2/s_a}\right)\sqrt{s_a}\,P\]
by the Cauchy-Schwarz inequality in $\sigma$ and monotonicity after including $s^2$. For the other two terms use $\int_0^\infty|D_+X|^{-j}\dd\sigma\le4/0.26^j+4^{1-j}/((j-1)0.9^j)$, $j=2,3$. The total from this arm is at most $0.1E$. This completes the estimates of $T_{\rm out}$.

For brevity denote $\|\lambda F'/v\|_2$ by $\Omega$. We use the bound $\|\lambda R'/v\|_2\le1.84\times10^{-8}$ for $X$. Then $\|\lambda f'/v\|_2\le G_1=1.84\times10^{-8}+\Omega$. First take $\zeta$ supported in $x>x(s_a)+0.2$ and equal to one from $x(s_b)$ to a large number, $s_b=0.0056$. For the left transition use a rescaling of $3y^2-2y^3$ on $[0,1]$ and for the right transition its reflection over an interval of length $20$. These cutoffs satisfy the bounds used above. From \eqref{Eq.prof.M}, \eqref{Eq.prof.KM} and \eqref{Eq.prof.offchecks} we get $M\le G_1+0.183M+61.4E+0.016(1.6E+0.5M)$. Letting the right endpoint tend to infinity, we obtain
\begin{align}
	\|s\lambda k'\|_{2,(s_b,\infty)}&\le M_b=78E+1.25G_1,\quad
	\sup_{s\ge s_b}s\sqrt\lambda|k|\le K_b=\sqrt{1.52 E(M_b+1.1E)},\notag\\
	\sup_{s\ge s_b}s\sqrt\lambda\max(|S_0|,|a_T'|)&\le1.18 K_b+1.36 E.\label{Eq.prof.ext2}
\end{align}

For a sequence of cutoffs tending to one on the entire open half-line, by Fatou's lemma and \eqref{Eq.prof.Omega},
\begin{align}
	0.809\|s\lambda k'\|_2
	&\le G_1+(22.4+0.016\cdot1.6+39+0.06+9\cdot1.82+38+0.1)E\notag\\
	&\quad+18P+40P_V+13.8S_V+31.2B_V .\label{Eq.prof.Mglobal}
\end{align}
We explain why the norms with an extra logarithm are small. This step will use the first line of \eqref{Eq.prof.neargeom}, which we treat below independently of \eqref{Eq.prof.Mglobal}. Put $B_0=0.237d\cdot1.12\times10^{-6}$ and $r_0=d\e^{-11}$. For $s<r_0$ we have
\begin{align*}
	s|p|&\le49\times10^{-6}s+3L_*s+4.68 B_0,\qquad
	\sigma_B|b|\le1.001(10^{-5}s+B_X B_0/0.67).
\end{align*}
Indeed $p=u'+u_b'$, $|\Delta+\ell z|\le B_0$ on $(0,d)$ and $|n(u)|\ge|v|\,|\Im u|$. Both bounds are at most $8\times10^{-9}$. It follows that
\begin{align}
	(P_V,B_V)&\le(1+11/6)(P,E)+8\times10^{-9}\sqrt{2r_0}(1,1)/6,\notag\\
	S_V&\le1.001 P_V+1.12B_V .\label{Eq.prof.logprice}
\end{align}
For the last line use $|S_0|\le1.001|p|+(1.001|L|+|\tau'|)|b|$ and \eqref{Eq.prof.coreextra}. By \eqref{Eq.prof.Mglobal} and the relaxed bounds in (C), with $\Omega\le2.2\times10^{-8}$, we obtain
\begin{align}
	\|s\lambda k'\|_2&\le1.03\times10^{-7},\qquad M_b\le6.1\times10^{-8},\notag\\
	\sup_{s\ge s_b}s\sqrt\lambda\max(|S_0|,|a_T'|)&\le4.2\times10^{-9} .\label{Eq.prof.Mresult}
\end{align}
The same limits in \eqref{Eq.prof.alg} control the second derivatives of $Z,a_T$. The additional terms from $\chi$ will be treated after the pointwise estimates.

\phantomsection\label{Sec.prof.near}

The purpose of this section is to prove \eqref{Eq.prof.neargeom}, using the relaxed bounds in \eqref{Eq.prof.energy}. We do not use \eqref{Eq.prof.Mglobal}. There are two steps in the proof. To control the distance between consecutive turns one can take a primitive, as in Subsection~\ref{Sec.prof.enter}. The main point is to evaluate the change in the primitive going once around the center. To pass from this estimate to the estimate for arbitrary pairs, we have to bound also the derivative of the displacement along the sheet.

We use $\theta,D_z,v_*,M,K$ in Subsection~\ref{Sec.prof.enter}. Let $\phi$ be a continuous argument of $z$. We need \eqref{Eq.prof.polar2} and \eqref{Eq.prof.coreextra}. The following are the further bounds of the reference curve used in this section. On $I$ take
\begin{align}
	|D_z-1|\le0.00772,\quad |v_*+\ii|&\le0.0124,\quad
	|M-1|\le0.025,\quad |K+\ii|\le0.0342,\notag\\
	|\delta D_z|&\le0.00576 h+0.01531\vartheta,\notag\\
	|\delta v_*|&\le0.011 h+0.022\vartheta .\label{Eq.prof.slow}
\end{align}
Here $\delta$ in front of a function denotes a difference at $r,s$, $0<r<s$, $h=\log(s/r)$, and $\vartheta$ is the distance of $\theta(s)-\theta(r)$ to $2\pi\Z$. These estimates can be checked by summing the absolute values of the slow and angular derivatives of the expansions, keeping $\theta$ independent of $s$ in the first derivative. For example, for a term $a s^p\e^{\ii j\theta}$ in $z$, the corresponding term in $v_*$ is
\[\frac a{a_X}s^{p-1}\e^{\ii(j-1)\theta}\big(ps/B_X+\ii j s^2\theta'/B_X\big) .\]
For $s\le0.56d$ we use the following bounds from Corollary~\ref{Cor.refpoint}
\begin{equation}\label{Eq.prof.Rin}
	|R|\le1.8\times10^{-9}(s/0.0048)^{25/4},\qquad |R'|\le\min(0.15,0.33\iota).
\end{equation}
In the logarithmic estimates below it suffices to have $|v''|\le10^{13}s^{-5}$ and $|R''|\le10^{28}s^{-8}$ there. We also use that $(s\partial_s)\log(1/|s\theta'|)$ lies between $0.99$ and $1.01$ on $(0,d)$.

Put $\mathcal T_s W=v(s)a(W/v(s))$ and $\Psi=(\ii-\tau)\e^{\ii\theta}v_*/M$. Thus $\|\mathcal T_s\|\le1.001$, $|\Psi|\le1.015$. At two consecutive intersections with the same ray, i.e. $\phi(r)-\phi(s)=2\pi$, we have
\begin{align}
	s/r&\le1.016,\qquad 0.229(s-r)\le |z(s)-z(r)|\le0.240(s-r),\notag\\
	\|\mathcal T_s-\mathcal T_r\|&\le0.15h,\qquad |\Psi(s)-\Psi(r)|\le0.13 h.\label{Eq.prof.raygeo}
\end{align}
Indeed, $2\pi\ge0.98 B_X(1/r-1/s)$ and $|\log|D_z(s)/D_z(r)||\le0.010h$ by \eqref{Eq.prof.polar2}. This proves the first line, using $|z|\in[0.232s,0.237s]$. For the second line, since $z(r)$ and $z(s)$ have the same argument, \eqref{Eq.prof.slow} gives $\vartheta\le(0.00576 h+0.01531\vartheta)/0.992$. Thus $\vartheta\le0.007 h$ and $|\delta(\e^{\ii\theta}v_*)|\le0.019 h$. To estimate $\delta\tau$ use
\[P_H(z)=\ii H(X)/z=(1-z/(2X))\{1+(6+10\ii)(X^2-c_X^2)\}.\]
On $|z|\le0.237\delta$ we have $|P_H-1|\le0.014$, $|P_H'|\le8$. These inequalities follow directly from the expression on the right. The change of the argument of $H(X)/v$ modulo $2\pi$ is therefore bounded by
\[8\cdot0.240(s-r)/0.986+0.019h/(1-0.0124)<0.09h .\]
Here the logarithm of each factor may be taken along the straight segment between the two values after removal of the common phase. It follows that $|\delta\tau|\le0.10h$. Using the expressions $\mathcal T_sW=(v/|v|)a(\ol v W/|v|)$ and $\Psi=(\ii-\tau)/(\e^{-\ii\theta}\ol{v_*})$ proves \eqref{Eq.prof.raygeo}.

Denote $b_0=(\Delta+\ell z)/v$, $b_u=\Im u$, and
\[m_u=2\pi|v|^2 b_u,\qquad Z_u=B_X b_u/s^2,\qquad m_u=M Z_u,\qquad n(u)=a_X\Psi s m_u .\]
In this section put
\[\mathcal I(w)=\int_0^d\left(\frac1{w-z(\sigma)}+\frac1{z(\sigma)}\right)u'(\sigma)\dd\sigma\]
with the principal value on the curve. Subtracting the value at the center in the equation for $\mathscr L u$ gives
\begin{align}
	f_u&=\ol v(\ol u-s\ol{u'})+2\ii s\ol{v'}b_u+(\ii-\tau)b_u R'+c_0\mathcal I(z),\notag\\
	f_u&=-(1+\ell)R-(F-c_F)+a(b_0)R'+f_a(z),\qquad c_0=1/(2\pi\ii).\label{Eq.prof.innerL}
\end{align}
By \eqref{Eq.prof.colsplit}, $f_a$ is holomorphic near zero. We give a useful bound, with the factor $\eta$,
\begin{equation}\label{Eq.prof.fa}
	|f_a(w)|\le A\eta,\qquad A=2.3\times10^{-7},\qquad |w|\le0.237s,\quad s\le0.60d.
\end{equation}

In fact, up to the factor $c_0$ the contribution of the same arm is
\[\int_d^\infty\frac{w(u_b'-u_T')(\sigma)}{z(\sigma)(w-z(\sigma))}\dd\sigma .\]
Write $b_*=0.237/0.204$ and $L_D=L_*+D_*$. Divide the following bounds by $\eta$ and include the factor $1/(2\pi)$. The part with $u_T'$ costs at most
\[\frac{b_* P}{2\pi\cdot0.204\sqrt5\,d^{3/2}(1-0.60b_*)} <2.18\times10^{-7}\]
by the Cauchy-Schwarz inequality with $\sigma u_T'$. Expand the part with $u_b'$ up to $w^{17}$. By the first bound in \eqref{Eq.prof.incm}, the finite sum costs at most
\[\frac{0.00465 L_D}{2\pi a_X} \max_{2\le j\le18}\sqrt{2j-3}\left(\frac{0.237}{1.007 a_X}\right)^{j-1}0.6^{j-2}<3.8\times10^{-9}.\]
The remainder on $[d,4]$ costs at most
\[\frac{L_D b_*^{18}0.6^{17}}{2\pi\cdot0.204\cdot18(1-0.6 b_*)}\left(6.3+\frac{5100}{2.5^{18}}\right)<2.6\times10^{-9},\]
by \eqref{Eq.prof.columnfar} and $|u_b'|\le2.06 L_D$ before $\delta$. Beyond $4$ the same estimate with $|u_b'|\le(1+1.1\sigma|v'|)L_D$ gives less than $10^{-15}$ by the Cauchy-Schwarz inequality. Lastly, by the derivative bound following \eqref{Eq.prof.colsplit} and the subtraction used for \eqref{Eq.prof.opp}, the opposite arm costs at most
\[\frac{0.237d}{2\pi}\left\{0.36 L_D+0.1P d^{-3/2}\right\}<10^{-10}.\]
For the term with $P$ the estimate follows by integrating $12\sigma |u_T'|$ up to $d$ and $15|u_T'|$ thereafter. These estimates prove \eqref{Eq.prof.fa}.

We claim that
\begin{equation}\label{Eq.prof.muphi}
	|m_u(s)|\le 2.57\mathfrak y\sqrt\eta+\frac{2\pi}s\left|\int_0^s\Im(v f_u)\dd\sigma\right| .
\end{equation}
Indeed we apply \eqref{Eq.prof.enterode} with the notation in that formula for $p,Z,U,S,C,J$. In particular $Z=\omega Z_u$ there. First we have $|C|\le1.45\|p\|_{L^2(\dd x)}$. To see this estimate the norm of one row in $y=\log(\sigma/d)$ in \eqref{Eq.prof.enterlog}. On $y<x$ take $\epsilon=1$, $N=\{-1,1,\ldots,24\}$, and on $y>x$ take $\epsilon=-1$, $N=\{2,\ldots,24\}$. The extra term with $n=-1$ on the first side and the removal of $n=1$ on the second are due to the subtraction at the center. The two bounds are
\begin{align*}
	&\left(\sum_{n\in N}\frac1{2(n+3\epsilon/2)n^2}
	+\sum_{n\ne j\in N}\frac{2.01}{518|nj(n-j)|}\right)^{1/2}\\
	&\qquad+\sum_{n\in N}\frac{\e^{0.014|n|}-1}{|n|\sqrt{2(n+3\epsilon/2)}}+0.035 .
\end{align*}
In the first line put $D_z=1$ in the terms with indices in $N$. Integration by parts in the cross terms gives the stated estimates since $\exp(-(n+j+3\epsilon)|y-x|)/|\partial_y\theta|$ is monotone on the corresponding side and $|\partial_y\theta|\ge518$. The second line accounts for $D_z$ by \eqref{Eq.prof.entgeo} and for the remainder by the trace computation after \eqref{Eq.prof.polar2}. The two bounds are less than $1.262,0.699$, respectively, giving the claim about $C$.

The convolution kernel of $\mathcal D^{-1}$ has $L^2$ norm $1/\sqrt3$. Use $\|U\|_2\le(2/3)\|p\|_2$, $|U|\le\|p\|_2/\sqrt3$ and \eqref{Eq.prof.entgeo} in the second identity of \eqref{Eq.prof.enterode}. For the term with $e_R$, use the Cauchy-Schwarz inequality to get the upper bound $2\pi\cdot0.70\cdot1.001 h_*\|R'\|_2\|Z\|_2$. It follows that
\[|M Z|\le |J|+(1.45+0.004+0.675/\sqrt3)\|p\|_2+1.77\|Z\|_2 .\]
This gives \eqref{Eq.prof.muphi}.

In what follows let $\alpha=3/8$, $h_0=0.56$, $s_0=h_0 d$ and $\nu=25/4$. Write
\begin{align*}
	B_0&=0.237d\cdot1.12\times10^{-6},\quad K_R=1.5 B_0,\quad R_0=1.8\times10^{-9}(s_0/0.0048)^\nu,\\
	U_R&=2\pi\cdot0.71(1+L_*)R_0/(s_0 h_0^\alpha),\qquad W_R=2\pi\cdot0.71 K_R\cdot0.33 .
\end{align*}
We have $|a(b_0)|\le K_R s$ for $s\le d$. Since $f_a$ is holomorphic we can integrate $v f_a(z)$ on the straight segment from $0$ to $z(s)$, with bound $0.237s A\eta/2$ by \eqref{Eq.prof.fa}. The $R$ term contributes at most $U_R\iota/\nu$ to \eqref{Eq.prof.muphi}, by integration of $(s/s_0)^\nu$ in $\dd s/s$. The $R'$ term costs at most $W_R\iota$. Thus by the bound for $N_{13}(F)$ we get, on $s\le s_0$,
\begin{align}
	\frac{|m_u|}\iota&\le m_*=
	2.57\mathfrak y h_0^{1/8}+\pi\cdot0.237 A h_0^{1-\alpha}
	+U_R/\nu+W_R+2\times10^{-7}<8.97\times10^{-6},\notag\\
	\frac{|Z_u|}\iota&\le Z_*=\frac{m_*}{0.975}<9.21\times10^{-6}.\label{Eq.prof.muest}
\end{align}
We have used $\int_0^s\Im(v(F-c_F))=\mathcal P_F(s)/(2\pi)$. This proves the first pointwise bound in \eqref{Eq.prof.neargeom} as $|n(u)|/|z|\le1.015 |m_u|/0.992$.

Let $0<r<s\le s_0$ be consecutive points on the same ray. Parameterize the radial segment by
\[\xi=r^{1-t}s^t,\qquad w=\e^{\ii\phi(r)}|z(r)|^{1-t}|z(s)|^t,\qquad 0<t<1.\]
We also consider a point $w=z(\xi)$ on the sheet, $0<\xi\le s_0$, in which case we omit from $\mathcal I$ an interval containing $|\log(\sigma/\xi)|<0.09/T$, $T=B_X/\xi$. Denote the resulting integral by $\mathcal I_{\rm off}$.

\begin{lemma}\label{Lem.prof.radial}
	Under the above assumptions,
	\begin{align}
		\left|\frac w\xi\mathcal I_{\rm off}(w)\right|&\le4.2\mathfrak y\,\iota(\xi),\qquad w=z(\xi),\notag\\
		\int_0^1\left|\frac w\xi\mathcal I(w)\right|\dd t&\le5.5\mathfrak y\,\iota(s)\qquad\text{on the radial segment}.\label{Eq.prof.radial}
	\end{align}
\end{lemma}

\begin{proof}
	Set $L=\log(\sigma/\xi)$, $h=|L|$, $\omega=\mathrm{dist}(\phi(\sigma)-\arg w,2\pi\Z)$, $H_0=2\sin(\omega/2)$. By the Cauchy-Schwarz inequality with $[u']$ we have to estimate the $L^2(\dd L)$ norm of
	\[\e^{3L/2}\left|\frac{w^2}{z(\sigma)(w-z(\sigma))}\right|\]
	and multiply it by $\mathfrak y\sqrt{\xi/d}$. Write $E=\log|z(\sigma)/w|-L$. We have
	\[|E|\le\min(0.025,0.013h+0.025\omega).\]
	In fact, on the sheet this follows from \eqref{Eq.prof.polar2}. On the radial segment, if $\sigma$ is outside $[r,s]$, interpolate the two endpoint estimates in $\log\xi$. Otherwise take the endpoint nearer in the continuous angle. The difference in the logarithms of the parameters of $\sigma$ and this endpoint is at most $\omega/(0.94T)$. On the segment the interpolated $\log|D_z|$ has slope at most $0.010$. Thus it suffices to add $0.020\omega/(0.94T)$ to $0.020\omega$ in the estimate from \eqref{Eq.prof.polar2}.

	Using
	\[|1-z(\sigma)/w|^2=\e^{L+E}\{4\sinh^2((L+E)/2)+H_0^2\},\]
	we obtain the respective majorants $1.12(h^2+H_0^2)^{-1/2}$ for $h\le1$ and $1.75\e^{-h/2}$ for $h>1$. For the first use $H_0\ge2\omega/\pi$, and for the second compare the radii. We give the details of the square integral, omitting for the moment the factor $1.12^2$ on $h\le1$.

	On each side subdivide $[0.1,1]$ at $0.2,0.4,0.7$. On a resulting interval $[a,b]$ the ratio of the largest angular velocity in $L$ to the smallest is at most $1.05\e^{b-a}$, and the latter velocity is at least $0.35 T$. Integrating over whole periods and at most one extra period, we can use
	\[\int_{-\pi}^{\pi}\frac{\dd\omega}{a^2+4\sin^2(\omega/2)} =\frac{2\pi}{a\sqrt{a^2+4}}\le\frac\pi a .\]
	Thus the upper bound on each side is $\sum_{[a,b]}\{1.05\e^{b-a}(b-a)+18/T\}/(2a)<2.5$.

	On $h<0.1$ the angular velocity lies between $0.88 T$ and $1.14 T$. Set aside the portions within continuous angle $\pi$ of the two endpoints of the radial segment, or of $\xi$ in the case of the sheet. Group the remaining parts on each side into revolutions. On the $j$-th of these we have $h\ge(2j-1)\pi/(1.14T)$. The bound on each side is therefore
	\[\frac{1.14}{0.88}\sum_{j=1}^{\lceil 0.114 T/(2\pi)+1.5\rceil}\frac1{2j-1} \le1.30(1+\tfrac12\log(0.05 T)).\]
	On the sheet, in the portion set aside we have $h\ge0.09/T$ and $H_0\ge 2\cdot0.88 Th/\pi$. Its contribution including the factor $1.12^2$ is less than $0.3$.

	On the radial segment, let $\Delta_\phi$ be the absolute difference of the continuous angles at $\xi$ and at one endpoint. For $\sigma$ within angle $\pi$ of that endpoint,
	\[h^2+H_0^2\ge0.99\left\{(\Delta_\phi/(1.14 T))^2+H_0^2\right\}.\]
	Indeed $1.14Th\ge|\Delta_\phi-\omega|$ and we use $2\Delta_\phi\omega\le0.01\Delta_\phi^2+100\omega^2$. The two values of $\Delta_\phi$ are at least $0.94\cdot2\pi t$ and $0.94\cdot2\pi(1-t)$, respectively, by the bounds on the angular velocity between the two endpoints in \eqref{Eq.prof.polar2} and $s/r\le1.016$. Integrating in angle, the contribution of the two portions set aside is bounded by
	\[\frac{1.14\pi}{0.99\cdot0.88\cdot0.94\cdot2\pi}\left(\frac1t+\frac1{1-t}\right) <\frac{0.72}{t(1-t)}.\]

	With all factors included the common part of the square integral is at most
	\[2\left\{1.12^2\left[2.5+1.30\left(1+\tfrac12\log(0.05 T)\right)\right]+1.75^2/\e\right\}+0.3 \le A_T=20+2\log(T/900)\]
	since $T\ge926$. Add $1.12^2\cdot0.72/(t(1-t))$ on the segment. Finally $(\xi/d)^{1/4} A_T$ increases with $\xi$, and
	\[\int_0^1\sqrt{A+\frac b{t(1-t)}}\dd t\le\pi\sqrt{A/8+b}\]
	by Jensen's inequality for the probability measure $\dd t/(\pi\sqrt{t(1-t)})$. Substituting $\xi=s_0$ in the increasing bounds after division by $\iota$ proves \eqref{Eq.prof.radial}.
\end{proof}

\phantomsection\label{Sec.more.profnear}

Multiply \eqref{Eq.prof.innerL} by $v$ and take imaginary parts. For consecutive points $r,s$ on the same ray we claim that
\begin{align}
	[s m_u]_r^s&=2\pi\int_r^s\big\{\Im(v f_u)+2|v|^2 b_u-\Im(v(\ii-\tau)b_u R')\big\}\dd\sigma\notag\\
	&\quad+\pi(b_u(r)+b_u(s))+\Re\int_{z(r)}^{z(s)}\mathcal I(w)\dd w,\label{Eq.prof.winding}
\end{align}
where $[b]_r^s=b(s)-b(r)$ and the last integral is taken on the radial segment.

Indeed, the two local terms on the right of the first line in \eqref{Eq.prof.innerL}, after multiplication by $v$ and taking the imaginary part, give $(s|v|^2 b_u)'-2|v|^2 b_u$. To change the path in the integral of $\mathcal I$ follow the sheet from $z(r)$ to $z(s)$ and then return along the radial segment. The resulting simple closed curve is oriented clockwise. By the strict decrease of the angle and the order on each ray, $z(\sigma)$ for $\sigma<r$ lies inside and $z(\sigma)$ for $\sigma>s$ lies outside. Thus the closed integral of the kernel for fixed $\sigma$ is $-2\pi\ii$ in the first case and zero in the second. For $r<\sigma<s$ the principal value gives $-\pi\ii$, the average of the two values. Consequently the change in the real part is
\[2\pi\int_0^r\Im u'\dd\sigma+\pi\int_r^s\Im u'\dd\sigma=\pi(b_u(r)+b_u(s)).\]
One can justify the interchange at the principal value by first removing $|\sigma-\xi|<\epsilon$ at the target $\xi$. On compact subintervals the resulting operators converge in $L^2$ since the frozen kernel is a Hilbert kernel with continuous remainder. For a fixed source the omitted arc gives the average jump in the logarithm, with at most integrable logarithms at the two endpoints. Near zero absolute convergence follows from $[u']<\infty$ and on the radial segment from the proof of Lemma~\ref{Lem.prof.radial}. This proves \eqref{Eq.prof.winding}.

Divide by $(s-r)\iota(s)$. The term with $f_u$ is bounded by
\[J_b=2\pi\cdot0.240 A h_0^{1-\alpha}+U_R+W_R+5\times10^{-7}<10^{-6}.\]
Here we used $N_{14}(F)$ and integrated $f_a$ along the segment. The term with $2|v|^2 b_u$ costs at most $2m_*$. For the angle jump use $\pi(r^2+s^2)/(B_X(s-r))\le1.04$, which follows from \eqref{Eq.prof.polar2}. The term with $R'$ costs at most $2\pi\cdot0.71\cdot1.001\cdot0.15 s_0 Z_*/B_X$. For the radial integral use $\dd w/w=\log|z(s)/z(r)|\dd t$, $\int_0^1\xi\dd t=(s-r)/\log(s/r)$. By \eqref{Eq.prof.raygeo} and \eqref{Eq.prof.radial} this gives $1.03\cdot5.5\mathfrak y$. Using $r h\le s-r$ in the change of $\Psi$ in \eqref{Eq.prof.raygeo}, we conclude that
\begin{align}
	\frac{|[n(u)]_r^s|}{\iota(s)|[z]_r^s|}
	&\le\frac{a_X}{0.229}\left\{0.13m_*+1.015\left(2m_*+1.04 Z_*+J_b+1.03\cdot5.5\mathfrak y\right.\right.\notag\\
	&\qquad\left.\left.{}+2\pi\cdot0.71\cdot1.001\cdot0.15 s_0 Z_*/B_X\right)\right\}
	<52.1\times10^{-6}.\label{Eq.prof.raybound}
\end{align}
By addition on a ray the same estimate holds for any two points on the same ray with larger parameter at most $s_0$.

Take $s\le x_0=0.55d$, $r=0.1s^2/B_X$, $I_0=(s-r,s+r)$, $J_0=(s-2r,s+2r)$ and write
\[\mathcal H_E h(x)=\frac1\pi\pv\int_E\frac{h(y)}{x-y}\dd y .\]
In this subsection $x$ is a circulation variable. On $I_0$, separate the Hilbert transform in \eqref{Eq.prof.innerL} as follows
\begin{align}
	\ol{u'}(x)&=\lambda_0(x)\mathcal H_{J_0}u'(x)+f_0(x)+f_1(x)+f_2(x),\qquad
	\lambda_0=\frac1{2\ii x|v|^2},\label{Eq.prof.localH}\\
	f_0&=\frac{\ol u}x+2\ii\frac{\ol{v'}}{\ol v}b_u+\frac{(1+\ell)R-f_a(z)}{x\ol v}
	+\frac{c_0}{x\ol v}\left(\mathcal I_{\rm off}(z)+\int_{J_0}N(x,y)u'(y)\dd y\right),\notag\\
	N(x,y)&=\frac1{z(x)-z(y)}-\frac1{v(x)(x-y)}+\frac1{z(y)},\notag\\
	f_1&=\frac{\{(\ii-\tau)b_u-a(b_0)\}R'}{x\ol v},\qquad f_2=\frac{F-c_F}{x\ol v}.\notag
\end{align}
Here $\mathcal I_{\rm off}$ omits $J_0$, which contains $|\log(y/x)|<0.09x/B_X$. Put
\[P_{\loc}=1.001\sqrt{10 B_X/d}\,\mathfrak y,\qquad \rho_s=1.12s .\]
Then $r^{-1/2}\|u'\|_{2,J_0}\le P_{\loc}$, $|\lambda_0(s)|\le\rho_s$ and $r\sup_{I_0}|\lambda_0'|\le\rho_s$.

Write $f_\Sigma=f_0+f_1+f_2$. We have
\begin{align}
	\left|(1+|\lambda_0(s)|^2)u'(s)-\ol{f_\Sigma(s)}\right|
	\le \rho_s\left\{\sum_{j=0}^2|\mathcal H_{I_0} f_j(s)|+
	\frac{\sqrt2}{\pi}P_{\loc}+2\rho_s P_{\loc}\right\}.\label{Eq.prof.localH2}
\end{align}
To see this, take the conjugate of \eqref{Eq.prof.localH} at $s$ and substitute \eqref{Eq.prof.localH} in the integral only over $I_0$. The integral over $J_0\setminus I_0$ is bounded by $\sqrt2 P_{\loc}/\pi$. Since $\mathcal H^2=-1$ on the line, the isometry of $\mathcal H$ on $L^2$ gives
\[|\mathcal H_{I_0}\mathcal H_{J_0}u'(s)+u'(s)|\le\sqrt2 P_{\loc}/\pi .\]
Also $|\mathcal H_{I_0}((\lambda_0-\lambda_0(s))\mathcal H_{J_0}u')(s)|\le\sqrt2\rho_s P_{\loc}/\pi$ by the derivative bound on $\lambda_0$. This proves \eqref{Eq.prof.localH2}. The local $H^2$ regularity proved above allows evaluation at $s$.

Set $H_0=0.55^\alpha$, $m_1=10^{-8}$, $m_2=1.001\cdot1.2\times10^{-7}/0.67$ and
\begin{align*}
	M_0&=\frac{\mathfrak y h_0^{1/8}}{\sqrt3}+2.07 Z_*
	+\frac{A h_0^{1-\alpha}+(1+L_*)R_0/h_0^\alpha}{0.67}\\
	&\quad+\frac{4.2\mathfrak y}{2\pi\cdot0.67\cdot0.232}
	+\frac{16P_{\loc}\cdot0.1 x_0}{2\pi\cdot0.67 B_X H_0}.
\end{align*}
By \eqref{Eq.prof.localH} and Lemma~\ref{Lem.prof.radial},
\begin{align}
	\sup_{I_0} (|f_0|,|f_1|,|f_2|)&\le(1.001 M_0,m_1,m_2)\iota(s),\notag\\
	|f_0(s)+2 Z_u(s)|&\le(M_0-2 Z_*)\iota(s).\label{Eq.prof.flocal}
\end{align}
In fact $|u(x)|/x\le\mathfrak y\sqrt{x/(3d)}$ by integration, and the second term in $f_0$ is $2\ii\ol K Z_u$. Thus subtracting its principal part $-2 Z_u$ leaves at most $2\cdot0.0342 Z_*\iota$. On the local interval put $m(x,y)=(z(x)-z(y))/(x-y)$. We have $|m(x,y)|\ge0.55/s$ and $|m(x,y)-v(x)|\le1.06|x-y|/s^3$ by the bound on $v'$. Hence $|N(x,y)|\le8/s$ and the integral with this kernel costs at most $16P_{\loc}r/s$ before its prefactor. This explains the last term in $M_0$. For $f_1$ use
\[0.33(1.001 s_0^2 Z_*/B_X+K_R s_0)/0.67<m_1 .\]

With $t=|x-s|/r$ the moduli of continuity we use are
\begin{align}
	|f_0(x)-f_0(s)|&\le0.30 P_{\loc}\sqrt t+10^{16}t/s,\notag\\
	|f_1(x)-f_1(s)|&\le2\times10^{-8}\sqrt t+10^{32}t/s^8,\notag\\
	|f_2(x)-f_2(s)|&\le10^{-6}s^{-2}\sqrt t .\label{Eq.prof.modlocal}
\end{align}
Here it is essential that no second derivative of $F$ be taken. Indeed $|F(x)-F(s)|\le2.1s^{-3}\Omega\sqrt{rt}$, and $r|(1/(x\ol v))'|\le1$. For the first two lines, first take differences of $u,b_u$ only. The bound $P_{\loc}r\sqrt t$ gives the stated coefficients of $\sqrt t$ by \eqref{Eq.prof.slow} and \eqref{Eq.prof.Rin}. For the coefficient differences, use the derivative $r\partial_x$. Applied to $v'/v$ this gives at most $10^{13}/s^2$, by the bound on $v''$. Applied to $f_a(z(x))$ it gives less than one by Cauchy's inequality on the disk in \eqref{Eq.prof.fa}. For $f_1$ use also the bound on $R''$ stated after \eqref{Eq.prof.Rin}, $r|\tau'|\le0.01$ and $r|a(b_0)'|\le0.001$, the last by differentiating $b_0$.

For the kernel $N$ set $W(x,y)=1/m(x,y)$. Its first two terms combine to
\[-\int_0^1 \partial_2 W(x,x+t(y-x))\dd t.\]
Rescale both variables by $s^2$. Every second derivative of $W/s$ in these variables is bounded by $10^{15}$, by differentiating the reciprocal of $s m$ and using $s^5|v''|\le2\cdot10^{13}$ on $J_0$. It follows that $|r\partial_x N|\le10^{15}/s$. For the omitted part of the kernel the absolute value of the logarithmic derivative multiplied by $r$ is at most
\[r|v(x)|\left(\frac1{|z(x)|}+\frac1{|z(x)-z(y)|}\right)\le100/s .\]
Indeed $|z(x)-z(y)|\ge0.001 x^2$ when $|\log(y/x)|\ge0.09x/B_X$, by the polar bound in the proof of Lemma~\ref{Lem.prof.radial} for $|\log(y/x)|\le1$, and by radial separation otherwise. That proof estimates the field also with the absolute value inside the integral. These bounds, together with $\int_{J_0}|u'|\le2P_{\loc}r$, prove \eqref{Eq.prof.modlocal}.

For $|f|\le m$ and $|f(x)-f(s)|\le a\sqrt t+b t$, $b\ge 2m$, direct integration after subtracting the constant gives
\[|\mathcal H_{I_0}f(s)|\le\frac2\pi\{2a+2m(1+\log(b/(2m)))\}.\]
If the modulus is $b\sqrt t$, we can use $8m(1+\log^+(b/(2m)))/\pi$. Apply these inequalities in \eqref{Eq.prof.localH2}. With $\rho_0=1.12 x_0$ and $M_1=1.001 M_0 H_0$ put
\begin{align*}
	V_0&=\frac{2\rho_0}\pi\left\{0.60P_{\loc}+2M_1\left(1+\log\frac{10^{16}}{2M_1 x_0}\right)\right.\\
	&\hspace{26mm}\left.{}+4m_1+2m_1\left(1+\log\frac{10^{32}}{2m_1 x_0^8}\right)\right\}
	+3\rho_0^2P_{\loc}+\sqrt2\rho_0 P_{\loc}/\pi,\\
	V_2&=\frac{8\rho_0 m_2}\pi\left(1+\log\frac{10^{-6}}{2m_2 x_0^2 H_0}\right).
\end{align*}
In $V_0$ we kept the factor $\iota$ in estimating the transform of $f_0$, and used one for it in estimating the transform of $f_1$. With $s,\iota(s)$ in place of $x_0,H_0$, each term in $V_0/\iota(s)+V_2$ is increasing. In passing from \eqref{Eq.prof.localH2} to $u'+2Z_u$ we can include $2\rho_0^2 Z_*$ in the difference between $0.07 Z_*$ and $2\cdot0.0342 Z_*$. Hence
\begin{align}
	\frac{|u'+2 Z_u|}{\iota}&\le U_*=M_0-2Z_*+m_1+m_2+V_0/H_0+V_2<28.5\times10^{-6},\notag\\
	\frac{|a(u)'|}{\iota}&\le1.001(U_*+2 Z_*)+0.08 Z_*<49\times10^{-6},\notag\\
	\frac{|n(u)'/v|}{\iota}&\le1.001\sqrt{U_*^2+Z_*^2}+0.115 Z_*<31.6\times10^{-6}.\label{Eq.prof.localpoint}
\end{align}
For the last line write $n(u)'/v=(\ii-\tau)(\Im u'+K Z_u)-\tau'b_u$ and use the orthogonality of $\Im u'$ and $-\ii Z_u$. These estimates hold up to $0.55d$.

We state the elementary comparison used also below. Let $0<r<s\le1.22d$. Suppose that for displacements $W$ we have a bound $R_*$ for the ratio of differences $|[W]|/|[z]|$ on a ray, and a bound $N_*$ for $|W'/v|$ in the range used. For $\omega=\mathrm{dist}(\phi(s)-\phi(r),2\pi\Z)\le0.65$ the bound for arbitrary pairs is
\begin{equation}\label{Eq.prof.smallang}
	\sqrt{R_*^2+(0.027 R_*+1.10 N_*)^2}.
\end{equation}
In fact, move $r$ to $r_1$ along the sheet by angle $\omega$ to meet the ray of $z(s)$. By \eqref{Eq.prof.polar2} we have $|\log(r_1/r)|\le0.003\omega$, so the path stays in $I$. Set $d_\theta=2\sqrt{|z(r)z(s)|}\sin(\omega/2)$ and $d_r=\big||z(s)|-|z(r)|\big|$. Then $|[z]_r^s|^2=d_r^2+d_\theta^2$. We have
\[\big||z(r_1)|-|z(r)|\big|\le |z(r)|\{\exp((0.003\cdot1.010+0.020)\omega)-1\}\le0.027 d_\theta .\]
Here one can use $|z(r)|/|z(s)|\le0.237/0.232$. The length of the path is at most
\[\frac{0.70\e^{0.003\omega}r\omega}{0.98 B_X}\le1.10 d_\theta .\]
This proves \eqref{Eq.prof.smallang} by adding the radial and angular estimates and using the Cauchy-Schwarz inequality. For $\omega>0.65$ use $|[z]_r^s|\ge\sin(0.325)(|z(s)|+|z(r)|)$.

Apply this comparison to $n(u)$ for $s\le0.54d$. The auxiliary parameter is at most $0.55d$, and the largest value of $\iota$ used is at most $1.001\iota(s)$. Thus \eqref{Eq.prof.raybound} and \eqref{Eq.prof.localpoint} give a bound for the ratio divided by $\iota(s)$ of
\[10^{-6}\max\{1.001\sqrt{52.1^2+(0.027\cdot52.1+1.10\cdot31.6)^2},9.6/\sin(0.325)\} <65.2\times10^{-6}.\]
This proves \eqref{Eq.prof.neargeom}.
\phantomsection\label{Sec.prof.away}

For small $s$ we use the chord and derivative bounds just obtained for $n(u)$. For somewhat larger $s$ we need to bound the total displacement $Z=n(u_T)$ and its derivative, especially in the region where the cutoff varies. As in Subsection~\ref{Sec.prof.linear}, let $p=u_T'$, $b=\Im u_T$, $a_T=a(u_T)$, $S_0=Z'/v$, $k=a_T'+S_0$ and $f=-R-F$. This time put
\[m(s)=2\pi s |v(s)|^2 b(s),\qquad Q_0=0.025,\qquad Q_1=0.05 .\]
It will be useful to integrate an equation for $m$ from $Q_0$ towards the center. Here we do not subtract the translation and dilation.

We list the geometric bounds used in this section. On $s\le Q_1$ take
\begin{align}
	0.225\le |z|/s\le0.245,\qquad 0.64\le s|v|\le0.715,\qquad
	\phi'<0,\qquad |\Re(v/z)|\le0.08|\phi'| .\label{Eq.prof.awaygeo}
\end{align}
For $r<s\le Q_1$ take $|z(s)-z(r)|\ge0.19(s-r)$ and $|z(s)|>|z(r)|$ on each ray. The latter follows also by continuation, starting with the order near the center and using the former inequality. For all $\sigma>0$ take $0.204\sigma\le|z(\sigma)|\le\sigma$, $\Re X(\sigma)\ge0.13$, $\Re X(\sigma)\ge0.89\sigma$ for $\sigma\ge4$. By \eqref{Eq.prof.awaygeo},
\[A=2.60\le s^2|\phi'|\le3.20=C,\qquad |E_z|\le0.046,\qquad E_z=\log(|z|/(a_X s)).\]
The additional bounds on the coefficients are
\begin{align}
	\sqrt{1+\tau^2}&\le1.007,\quad
	\|\sqrt s\, L_1\|_{2,(0,Q_0)}\le4.1\times10^{-5},\quad
	\|\sqrt s\,R'\|_{2,(0,Q_0)}\le0.001,\notag\\
	|R'|&\le0.15\quad(s<\delta),\quad
	\|\sqrt s\,R'\|_{2,(\delta,\infty)}\le8\times10^{-7},\label{Eq.prof.awaycoef}\\
	|R|&\le 2\times10^{-9}\quad(s<\delta),\quad
	|R|\le1.3\times10^{-8}\quad(s<Q_0),\quad
	\|R\|_{2,(0,Q_0)}\le8.5\times10^{-12}.\notag
\end{align}
The first pointwise bound in the first line is used up to $Q_1$. Here $L_1$ is as in \eqref{Eq.prof.hgeom}. For $R$ on $s\le0.0063$ use \eqref{Eq.cap.deep}. On the overlapping interval up to $\delta$ the largest of the $12392$ bounds for $\sup |R|$ is less than $3.767\times10^{-11}$, as checked in \nolinkurl{seam.py} in r63.6. For the first weighted derivative bound use $\|\sqrt s\,R'\|_{2,I}\le\delta\|R'/\sqrt s\|_{2,I}$ and add the square of the exterior bound. All these are estimates for $X$.

For $s\le Q_0$ define
\begin{align*}
	L(s,\sigma)&=\log\left(1-\frac{z(\min(s,\sigma))}{z(\max(s,\sigma))}\right),\qquad
	L_+(s,\sigma)=\log\frac{X(s)+X(\sigma)}{X(s)+c_X},\\
	L_0(s,\sigma)&=\bm1_{\sigma\le Q_1}\log\left(1-r\e^{\ii|\phi(\sigma)-\phi(s)|}\right),
	\qquad r=\frac{\min(s,\sigma)}{\max(s,\sigma)}.
\end{align*}
The logarithms on the same arm are principal ones and for $L_+$ we take the difference of right half-plane logarithms. In this subsection $L,L_0$ are kernels. We shall use their row norms
\[\mathcal N_s(K)^2=s\int_0^\infty|K(s,\sigma)|^2\frac{\dd\sigma}{\sigma^2}.\]
We have
\begin{align}
	\mathcal N_s(L_0)&\le1.42,\qquad
	\mathcal N_s(\bm1_{\sigma\le Q_1}(L-L_0))\le0.47,\notag\\
	\mathcal N_s(\bm1_{\sigma>Q_1}L)&\le0.38,\qquad
	\mathcal N_s(L_+-L_+(0,\cdot))\le0.03 .\label{Eq.prof.Lrows}
\end{align}

To prove the first estimate use $u=s/\sigma$, $\vartheta=\phi(\sigma)-\phi(s)$. Then $s\dd\sigma/\sigma^2=|\dd u|$ in the integral, and $A/s\le\partial_u\vartheta\le C/s$. Expand the logarithm to a finite order. Estimate the resulting square integral first in $\vartheta$ with the factor $s/A$. For each diagonal term go back to $u$ and use the upper bound for $\partial_u\vartheta$. For the cross terms use the cosine of the phase difference and integrate by parts, noting that $r^{n+j}$ extended by zero off the interval has variation two. This gives
\[\mathcal N_s(L_0)^2 \le\frac CA\sum_{n=1}^\infty\frac1{n^2}\left(\frac1{2n-1}+\frac1{2n+1}\right) +\frac{4 Q_0}A\sum_{1\le j<n}\frac1{jn(n-j)}<1.42^2 .\]
The first sum is $4(2\log2-1)$. Summing $2\sum_{j<n}1/(j n^2)$ to $n=400$ and adding $2(2+\log400)/400$ gives less than $2.42$ for the second. The same estimates applied to the tails justify taking the limit.

For the second bound in \eqref{Eq.prof.Lrows} denote the arguments of the two logarithms by $a,b_0$, respectively, and let $\omega=\mathrm{dist}(\vartheta,2\pi\Z)$. Then $|a-b_0|\le0.089r$ and
\[|a|\ge\max\{0.77(1-r),2\sqrt{0.918r}\sin(\omega/2)\}\ge0.60|b_0|.\]
Also $|\arg a|\le\pi/2+0.08$. Indeed the radius of the inner parameter is at most $\e^{0.08\omega}$ times the radius of the outer parameter. To see this move the inner point to the same ray as the outer one, using \eqref{Eq.prof.awaygeo} and the order there. If the movement is towards larger parameter the new point is still at most the outer one. Now $\cos\omega-\tan(0.08)\sin\omega\le\e^{-0.08\omega}$ for $0\le\omega\le\pi$, as is seen by differentiating up to the first zero on the left. This proves the assertion about the argument. Since $\Im a$ and $\Im b_0$ have the same sign, the arguments differ by at most $1.66$. It follows by squaring the real and imaginary parts that
\[|\log a-\log b_0|\le\frac{1.13|a-b_0|}{\sqrt{|a b_0|}},\]
where we used $|x|\le1.13\cdot2|\sin(x/2)|$ for $|x|\le1.66$ and $|\log t|\le|t-1|/\sqrt t$. Alternatively, the real part is at most $\log(1+|a-b_0|/\min(|a|,|b_0|))$ in modulus. Thus for
\[g_0(x)=\min\{0.13^2/x^2,1.66^2+\log^2(1+0.149/x)\}\]
the squared difference is at most $g_0(\sqrt{(s\vartheta/C)^2+(2\omega/\pi)^2})$, by $|b_0|^2/r^2\ge(u-1)^2+4\sin^2(\omega/2)$.

On either side divide $\vartheta$ into periods of length $2\pi$. In the $n$-th period use $|\vartheta|\ge2\pi n$ starting at $n=0$. Estimate the sum for $n\ge1$ by integration in $\nu=2\pi ns/C$. Thus the square of the second norm in \eqref{Eq.prof.Lrows} is at most
\[\frac{2\pi Q_0}A\int_0^2g_0(x)\dd x+ \frac CA\int_0^2\int_0^\infty g_0(\sqrt{x^2+\nu^2})\dd\nu\dd x .\]
With $a_*=0.05$, $H=\log(1+0.149/a_*)$, $W=1.66^2+H^2$ the two integrals are at most
\begin{align*}
	&a_*(W+2H+2)+0.13^2/a_*<0.81,\\
	&\frac\pi2\left\{\frac{a_*^2}2(W+H+1/2)+0.13^2\log(\sqrt8/a_*)\right\}+0.13^2<0.137 .
\end{align*}
Here we used $H+\log(a_*/x)$ below $a_*$ and enlarged the square $[0,2]^2$ to a quarter disk in the second integral. This proves the second bound.

For $\sigma>Q_1$ we have $|z(s)/z(\sigma)|\le(0.245/0.204)u$, $u\le1/2$. It follows that $|L|\le-2u\log(1-0.245/(2\cdot0.204))$, giving the third estimate. For $L_+$ move the target from $c_X$ to $X(s)$ along a segment. The derivative of the logarithm has numerator $-z(\sigma)$ and denominator the product of the two sums. Thus
\[\mathcal N_s(L_+-L_+(0,\cdot)) \le\frac{0.245 Q_0^{3/2}}{0.26}\sqrt{4/0.26^2+1}<0.03 .\]
This finishes the proof of \eqref{Eq.prof.Lrows}.

Set
\begin{align*}
	D_0(s)&=E_z(s)\Re u_T(s)+\Re\int_0^\infty(L+L_+-L_+(0,\cdot))p(\sigma)\dd\sigma,\\
	T_0(s)&=\int_0^\infty L_0(s,\sigma)p(\sigma)\dd\sigma,\qquad
	\mathcal V b(s)=\int_s^{Q_0}(s/t)^3 b(t)\frac{\dd t}t .
\end{align*}
Using $\sqrt s\,|u_T|\le P$, we get
\[\sqrt s\,|D_0|\le2.005P,\qquad \sqrt s\,|D_0-\Re T_0|\le0.681P .\]
Indeed the first coefficient is at most $\sqrt{(1.42+0.47)^2+0.38^2}+0.03+0.046$. For the second we replace $1.42+0.47$ by $0.47$. Oscillation in the target variable gives
\begin{equation}\label{Eq.prof.VT}
	\sqrt s\,|\mathcal V T_0(s)|\le(1.62s+0.11\cdot1.42/3.5)P .
\end{equation}
Indeed insert $1=-t^2\phi'(t)/B_X+(1+t^2\phi'(t)/B_X)$. The last term is bounded by $0.11$ and we apply \eqref{Eq.prof.Lrows}. For the other term use the expansion of $L_0$. For a fixed $\sigma$ the amplitude apart from $1/n$ in the angular variable is
\[h_n(t,\sigma)=\frac{s^3}{B_X t^2} \left(\frac{\min(t,\sigma)}{\max(t,\sigma)}\right)^n .\]
It is monotone on either side of $\sigma$. Integration by parts gives the bound $2/n^2$ times the sum of the two suprema of $h_n$ on $s<t<Q_0$, one on each side. The sum is at most $(s/B_X)V(\sigma/s)$ where $V(y)=y$ for $y\le1$, $V(y)=y^{-1}+y^{-2}$ otherwise. Hence the coefficient of $sP$ is at most
\[\frac2{B_X}\sum_{n\ge1}\frac1{n^2}\left(\int_0^\infty V^2(y)\frac{\dd y}{y^2}\right)^{1/2} =\frac{\pi^2}{3B_X}\sqrt{61/30}<1.62 .\]
The tail estimate in the proof of \eqref{Eq.prof.Lrows} allows passage from finite sums. This proves \eqref{Eq.prof.VT}.

By the material identity we have in distributions on $0<s<Q_0$
\begin{align}
	(m-D_0)'&=\frac{3+\sigma_0}s m+\frac{\Re u_T}s-E_z\Re p
	+2\pi\Im(v f)-2\pi\Im\{vR'(\ii-\tau)b\},\label{Eq.prof.Vode}\\
	\sigma_0&=-\phi'/(2\pi |v|^2)-1,\qquad|\sigma_0|\le0.106.\notag
\end{align}
For this identity, the derivative in $s$ of $\log z(\max(s,\sigma))+L(s,\sigma)$ is the principal value kernel $v(s)/(z(s)-z(\sigma))$. Indeed the two limits after subtraction of $\log|s-\sigma|$ agree on the diagonal. The other logarithm is continuous along the ray of the target sum. The term from $\log z(\max(s,\sigma))$ is
\[\Re\{(v/z)u_T\}=(1/s+E_z')\Re u_T-\phi'b.\]
Subtracting $D_0'$ and proceeding as in \eqref{Eq.prof.winding} gives \eqref{Eq.prof.Vode}. At zero use $\int p=0$ as an improper integral and $L(s,\sigma)=O_s(\sigma)$, and at infinity use $L=O_s(1/\sigma)$. The bound for $\sigma_0$ follows from
\[\frac1{2\pi\cdot0.715\cdot0.245\sqrt{1+0.08^2}} \le 1+\sigma_0\le\frac1{2\pi\cdot0.64\cdot0.225}.\]

Write $3m=3(m-D_0)+3D_0$ and integrate \eqref{Eq.prof.Vode} after multiplication by $s^{-3}$. For $n(s)=\sqrt s\,|m(s)|$ we get
\begin{align*}
	n(s)&\le2.005 P+(s/Q_0)^{7/2}(2.01P+20.32|b(Q_0)|)
	+3\sqrt s\,|\mathcal V D_0(s)|\\
	&\quad+0.106\int_s^{Q_0}(s/t)^{7/2}n(t)\frac{\dd t}t
	+\left(\frac1{3.5}+\frac{0.046}{\sqrt7}+0.00172\right)P
	+1.70\|f\|_{2,(s,Q_0)} .
\end{align*}
Here $\sqrt{Q_0}|m(Q_0)|\le2\pi\cdot0.715^2|b(Q_0)|/\sqrt{Q_0}$. To treat the last three terms involving $p,R',f$ in the equation, use $\sqrt s\,\|(s/t)^3/t\|_{2,(s,Q_0)}\le1/\sqrt7$, $\sqrt t\,|b(t)|\le P$ and \eqref{Eq.prof.awaycoef}. The bound \eqref{Eq.prof.VT} gives
\[\sqrt s\,|\mathcal V D_0|\le(1.62Q_0+(0.11\cdot1.42+0.681)/3.5)P .\]
The coefficient of $P$ apart from the endpoint term is therefore less than $3.15$. Iterate on $[s,Q_0]$, using that $\|f\|_{2,(t,Q_0)}$ is non-increasing in $t$. The constant part is multiplied by at most $(1-0.106/3.5)^{-1}$ and the endpoint power becomes $(s/Q_0)^{7/2-0.106}$. Hence
\begin{equation}\label{Eq.prof.Vtrace}
	\sqrt s\,|m(s)|\le3.25P+1.76\|f\|_{2,(s,Q_0)} +(s/Q_0)^{3.39}(2.01P+20.32|b(Q_0)|).
\end{equation}

For $0.00196\le l\le u\le0.024$ set
\begin{align*}
	l_-&=l/(1+0.93 l),\qquad u_+=u/(1-0.93 u),\qquad J_0=[l_-,u_+],\qquad\theta=18 u_+,\\
	T&=\sup_{J_0}\sqrt s\,|m|,\qquad G_*=\sup_{J_0}s^{3/2}|f|,\qquad
	M_*=\|s\lambda k'\|_{2,J_0},\qquad M_2=\|s\lambda k'\|_2 .
\end{align*}
Put $P_0=7.3$ for $l_-<0.0054$, $P_0=5.4$ otherwise. We claim that
\begin{align}
	\sup_{[l,u]} s^{3/2}|k|&\le K_*=\frac{P_0 P+1.57G_*+(1.40+1.23\theta)T+0.000032 M_*/\sqrt{l_-}}{1-\theta}\notag\\
	&\hspace{31mm}{}+\frac{1.704\theta^{16}}{\sqrt{l_-}}(1.6 E+0.5M_2),\label{Eq.prof.Vest}\\
	\sup_{[l,u]}s^{3/2}\max(|S_0|,|a_T'|)&\le V(l,u)=1.007 K_*+1.52T .\notag
\end{align}
Indeed, with $x=s-2.9/s$ as in Subsection~\ref{Sec.prof.linear}, let the distance in $x$ of $s$ from $[l,u]$ be at most $15\cdot0.161$. Instead of evaluating the equation at $s$, take its average on $s\le t\le s+h$, $h=\epsilon_0\lambda(s)$, $\epsilon_0=10^{-9}$. Then $y\in I_t$ implies $|x(y)-x(s)|\le0.161$ and $\max(y/s,s/y)\le1.002$. All points thus obtained belong to $J_0$ since $16\cdot0.161<0.93\cdot2.9$. Replacing $k(s)$ by its average costs after multiplication by $s^{3/2}$ at most
\[\frac{s^{3/2}\sqrt{h/3}}{s\lambda(s)}M_*\le0.000032 M_*/\sqrt{l_-} .\]
The material identity and $k=p+(\ii-\tau)(v'/v)b$ give
\begin{align}
	\ol k(t)&=\frac{\ol{u_T}}t-\frac f{t\ol v}
	+(\ii-\tau)b\left(\frac{\ol{v'}}{\ol v}+\frac{R'}{t\ol v}\right)
	+\frac1{2\pi\ii t\ol v}\pv\int_0^\infty p(y)\sum_\pm\frac{\dd y}{X(t)\pm X(y)}.\label{Eq.prof.avgmat}
\end{align}
In the rest of the proof the estimates refer to the averages multiplied by $s^{3/2}$.

Use the splitting $v'/v=L_0+L_1$ in \eqref{Eq.prof.hgeom}. Write $C_b=1.007/(2\pi\cdot0.64^2)$ so $|(\ii-\tau)b|\le C_b T\sqrt t$. The first two terms and the term with $L_0$ cost at most
\[P+1.57G_*+1.23T\]
since $C_b\cdot1.08\cdot2.901<1.23$. By the Cauchy-Schwarz inequality and \eqref{Eq.prof.awaycoef}, the terms with $L_1,R'$ cost at most
\[1.001 C_b\left\{(4.1\times10^{-5}+8\times10^{-7}/0.64)\sqrt{2.901 Q_0/\epsilon_0}+0.15Q_0^2/0.64\right\}T<0.142 T.\]

For the same arm separate the integral on $I_t$. Use $\int_0^\infty p=0$ to subtract $1/(X(t)-c_X)$ on the whole half-line. Similarly subtract $1/(X(t)+c_X)$ on the opposite arm. By \eqref{Eq.prof.offchecks} and \eqref{Eq.prof.square} we have
\[
	t\int_{y\notin I_t}\frac{\dd y}{|X(t)-X(y)|^2}\le
	\begin{cases}516&t<0.0054,\\2\pi\cdot10.3\cdot2.901&t\ge0.0054.\end{cases}
\]
For the first line one uses $t>0.0008$ and $250(1+\log7/6)+0.5/0.1135^2+144<516$. Denote these two bounds by $A$ and take $a=0.0054,Q_0$, respectively. The norm of the same-arm kernel outside $I_t$, with the subtraction, divided by $y$ in $L^2(\dd y)$ and multiplied by $t^{3/2}$ is at most
\[\left\{\left(\frac{0.245}{0.225}\right)^2 A+ \frac a{Q_1\cdot0.225^2(1-0.245a/(0.204 Q_1))^2}\right\}^{1/2}.\]
For $y\le Q_1$ use $|z(y)|\le0.245y$ in the numerator, and beyond $Q_1$ compare radii. The constant subtracted on $I_t$ and the opposite arm add at most
\[\frac{1.049}{0.225}\sqrt{0.34a/2.9}+\frac{a^{3/2}}{0.26}\sqrt{4/0.26^2+1}\]
since $|I_t|\le0.34\lambda(t)$. The sum divided by $2\pi\cdot0.64$ is less than $6.3,4.4$ in the two cases. Thus these terms cost at most $(P_0-1)P$.

On $I_t$ write $p=p_0+p_1$ where
\[p_1=-(\ii-\tau)L_1 b,\qquad p_0=k-(\ii-\tau)L_0 b,\qquad K_s=\sup_{|x(y)-x(s)|\le0.161}y^{3/2}|k(y)|.\]
We have $\|p_1\|_{2,J_0}\le1.61\times10^{-5}T$ and $|p_0(y)|\le(1.002/s)^{3/2}(K_s+1.23T)$. Split $v(t)/(X(t)-X(y))$ into $1/(t-y)$ and the error. By the bound on $U$ in Subsection~\ref{Sec.prof.linear}, with $\xi=|x(y)-x(t)|$ the relative error is bounded by $1.128(0.69\xi+0.0056\sqrt\xi)$. Since $|\dd y/(t-y)|\le1.064\dd\xi/\xi$ on either side, both absolute row and column integrals of the error are at most
\[2\cdot1.064\cdot1.128(0.69\cdot0.16+0.0112\sqrt{0.16})<0.28 .\]
For $p_1$ estimate the main kernel on $[s-h,s+2h]\subset I_t$ by the Hilbert transform on the line, and the other part by the Cauchy-Schwarz inequality using $|t-y|\ge h$. By Schur's test for the error the resulting coefficient is at most $(\pi+\sqrt2+0.28)/(2\pi)<0.78$. Thus the cost for $p_1$ is at most $0.78 s^{5/2}\|p_1\|_{2,J_0}/(0.64^2\sqrt h)<0.007 T$, including the factor $t/s\le1+10^{-9}$ in the rounding.

For $p_0$ use the same Hilbert transform on $[s-h,s+2h]$ and direct integration on $h\le|t-y|\le0.171\lambda(s)$. This gives
\begin{align*}
	&\frac{1.001\cdot1.002^{3/2}s}{2\pi\cdot0.64^2}
	\{\pi\sqrt3+2\log(0.171/\epsilon_0)+0.28\}(K_s+1.23T)
	\le 18s(K_s+1.23T).
\end{align*}
Adding these estimates, $s^{3/2}|k(s)|$ is bounded by the numerator in \eqref{Eq.prof.Vest} plus $\theta K_s$. Iterate sixteen times, using the enlarged intervals in $x$. The last supremum is at most $(1.6 E+0.5M_2)\cdot1.704/\sqrt{l_-}$ by \eqref{Eq.prof.KM}, giving the first assertion. For the second use \eqref{Eq.prof.repres} and $1.34\sqrt{B_X^2+Q_0^2}/(2\pi\cdot0.64^2)\le1.52$.

\phantomsection\label{Sec.more.profaway}

We give the substitution in \eqref{Eq.prof.Vtrace} and \eqref{Eq.prof.Vest}. In these estimates we can use $\Omega\le2.2\times10^{-8}$ and $\|DF\|_{2,(\delta,\infty)}\le7.79\times10^{-12}$. Indeed on $J$ use $D/s\le1.001/\delta$, on $K_0$ use $D/(s\mu)\le161$ and on $L$ use $D/s^{3/2}\le1.047$, and add the squares of the three estimates from \eqref{Eq.prof.K}. For $0<l\le u\le Q_0$ put
\begin{align}
	G_F(l)&=\sqrt{(4.3\times10^{-14}/l)^2+(7.79\times10^{-12})^2},\notag\\
	T(l,u)&=3.25 P+1.76(8.5\times10^{-12}+G_F(l))\notag\\
	&\hspace{13mm}{}+(u/Q_0)^{3.39}(2.01P+20.32\cdot2.7\times10^{-11}).\label{Eq.prof.Tlu}
\end{align}
For $l>\delta$ take the minimum with $3.22\cdot2.7\times10^{-11}/\sqrt l$. This bounds $\sqrt s\,|m|$ on $[l,u]$ by \eqref{Eq.prof.Vtrace}. For the corresponding bound on $s^{3/2}|F|$ use
\[
	G_F^*(l,u)=
	\begin{cases}
		1.30\times10^{-7}u^{3/2}& u\le1.11d,\\
		\sqrt{2u^2G_F(l)^2+4.2\Omega G_F(l)}& u>1.11d.
	\end{cases}
\]
For the second line bound $|F(s)|^2$ by its mean on $[s,3s/2]$ plus the total variation, using $|v/\lambda|\le 2.1/s^3$ there. Thus in \eqref{Eq.prof.Vest} put
\[
	T=T(l_-,u_+),\qquad G_*=G_F^*(l_-,u_+)+u_+^{3/2}
	\begin{cases}2\times10^{-9}&u_+<\delta,\\1.3\times10^{-8}&u_+\ge\delta.\end{cases}
\]
Take $M_2=1.2\times10^{-7}$, $M_*=M_2$ if $l_-\le0.0056$ and $6.1\times10^{-8}$ otherwise. Denote $\max(|S_0|,|a_T'|)$ by $\mathcal D_0$. Since
\[|Z|=\frac{\sqrt{1+\tau^2}|m|}{2\pi s|v|}\le0.251|m|,\]
we have $\sup_{[l,u]}|Z|\le0.251T(l,u)/\sqrt l$ and $\sup_{[l,u]}\mathcal D_0\le V(l,u)/l^{3/2}$. These give the following upper bounds
\begin{equation}\label{Eq.prof.awaytable}
	\begin{array}{|c|c|c|c|c|c|}\hline
[l,u]&10^6\mathcal D_0&10^9|Z|&[l,u]&10^6\mathcal D_0&10^9|Z|\\ \hline
{[0.00196,0.0029]}&17.4&1.58&[0.007,0.01]&5.8&0.86\\ \hline
{[0.0029,0.0045]}&9.9&1.25&[0.01,0.015]&4.1&0.96\\ \hline
{[0.0045,0.0055]}&5.2&0.98&[0.015,0.02]&3.1&1.22\\ \hline
{[0.0055,0.00615]}&3.6&0.89&[0.02,0.024]&2.3&1.11\\ \hline
{[0.00615,0.00701]}&6.5&0.85&&&\\ \hline
\end{array}
\end{equation}

Let $0.00196\le l\le u\le0.024$ and $\kappa_0=2\pi/3.20$. For a pair $l\le r<s\le u$ with continuous angle difference $2\pi$ we have
\[\kappa_0 rs\le s-r\le 2\pi rs/2.60,\qquad s/r\le1.063,\qquad d_r=|z(s)-z(r)|\ge0.19(s-r).\]
For $w=(1-t)z(r)+t z(s)$, $0<t<1$, put
\[\mathcal L(w)=\int_0^\infty\left(\frac1{w-z(y)}+\frac1{c_X+w+X(y)}\right)p(y)\dd y .\]
We claim that
\begin{equation}\label{Eq.prof.Lrad}
	r^{3/2}\int_0^1|\mathcal L(w)|\dd t\le33 P .
\end{equation}
Indeed, on the same arm subtract $1/w$ and apply the Cauchy-Schwarz inequality with $yp(y)$. It remains to estimate the integral of $\sqrt{A(t)}$, where
\[A(t)=r^3\int_0^\infty\frac{|z(y)|^2\dd y}{y^2|w|^2|w-z(y)|^2}.\]
The parts $y<r/2$ and $y>1.8s$ cost at most
\[\frac{(0.245/0.225)^2}{0.225(2\cdot0.225-0.245)} +\frac1{0.225^2\cdot1.8(1-0.245/(0.204\cdot1.8))^2}<125\]
by radial separation. Divide $r/2\le y\le1.8s$ into intervals $|\phi(y)-\phi(a)|\le\pi$ centered at the intersections $a$ with the same ray. Such centers exist because $1.8 s\le0.0432$ and the angle from $0.0432$ to $Q_1$ exceeds $\pi$. Write $\omega=|\phi(y)-\phi(a)|$, $D_\theta=2\sqrt{|w z(y)|}\sin(\omega/2)$. Then $0.945\le y/a\le1.055$ by $|1/y-1/a|\le\pi/2.60$. By \eqref{Eq.prof.awaygeo},
\begin{align*}
	\big||z(y)|-|z(a)|\big|&\le0.08\e^{0.08\pi}\omega|z(y)|\le0.24D_\theta,\\
	|w-z(y)|^2&\ge0.88^2\{(|w|-|z(a)|)^2+D_\theta^2\}.
\end{align*}
For the first inequality use $|z(y)|/|w|\le0.245\cdot1.8\cdot1.063/0.225$, and for the second use $(x-\zeta y)^2+y^2\ge0.88^2(x^2+y^2)$ if $|\zeta|\le0.24$.

For $a\le r$ with angle difference $2\pi j$ from $r$, we have $r-a\ge\kappa_0 r a j$ and
\[|w|-|z(a)|\ge0.19\kappa_0 r a (j+t),\qquad 0\le j\le0.57/r,\]
using $a\ge r/2.11$. For $a\ge s$ with angle difference $2\pi j$ from $s$, we have
\[|z(a)|-|w|\ge0.19\kappa_0 r a (j+(1-t)s/a),\qquad 0\le j\le0.25/r.\]
Since $a/s\le1.8/0.945$, the last parenthesis is at least $0.76(j+1-t)$ for $j\ge1$, and equals $1-t$ for $j=0$. Now use $|\dd y|\le1.055^2 a^2|\dd\phi|/2.60$ and the angular integral in Lemma~\ref{Lem.prof.radial}. For $a\le r$ the contribution of the interval is at most
\[\frac{(0.245/0.225)^2\cdot1.055^2\pi}{2.60\cdot0.88^2\cdot0.19\kappa_0\cdot0.225\sqrt{0.945}}\, \frac{\sqrt{a/r}}{j+t}\le25.24\,\frac{\sqrt{a/r}}{j+t}.\]
For $a\ge s$ replace $j+t$ by $j+(1-t)s/a$. Then $\sqrt{a/r}$ is at most $1.425$, and at most $1.032$ for $a=s$. Hence
\begin{align*}
	A(t)&\le125+25.24\left\{1+\log(0.57/r)
	+\frac{1.425}{0.76}(1+\log(0.25/r))+\frac1t+\frac{1.032}{1-t}\right\}\\
	&\le575+\frac{26.1}{t(1-t)} .
\end{align*}
By the same Jensen inequality as before the integral of $\sqrt{A(t)}$ is bounded by $\pi\sqrt{575/8+26.1}$. On the opposite arm subtract $1/(2c_X+w)$ and proceed as for the second line of \eqref{Eq.prof.Lrows}. The additional coefficient of $P$ is at most $Q_0^{3/2}\sqrt{4/0.26^2+1}/0.26$, proving \eqref{Eq.prof.Lrad}.

We need one more check on the reference curve. For $0.00196\le y\le0.024$, put
\[F_y=2\pi\Re(H(X(y))\ol{v(y)}),\qquad B_y=\frac{\ii H(X(y))}{y F_y}.\]
On $|z|\le0.008$ we have $|P_H|\le1.04$, $|P_H'|\le4.3$, by writing
\[P_H(z)=1+\left(2c_X(6+10\ii)-\frac1{2c_X}\right)z +\frac{z^2}{2c_X(c_X+z)}+\frac{(6+10\ii)z^3}{2(c_X+z)} .\]
We claim that
\begin{equation}\label{Eq.prof.Fy}
	F_y\ge0.952,\qquad |F_y-1|\le c_*y,\qquad c_*=3.5,\qquad 0.00196\le y\le0.024 .
\end{equation}
For $\delta\le y\le0.024$ we use the polynomial enclosures in \nolinkurl{intermediate_F.py}. On the $3932$ subintervals the lower bound for $F_y$ is $0.979$ and the upper bound for $|F_y-1|/y$ is $1.402$. In this calculation we first multiply $F_y-1$ by $|X(y)|^2$ to remove the denominator in $H$. We have also evaluated the quotient directly in \nolinkurl{collar.py}. On each interval enclose $X$ and $v$ about their polynomial approximations with errors $2.51\times10^{-17}$ and $3.20\times10^{-10}$, respectively, as in the proof of Lemma~\ref{Lem.directcomparison}. Bisect until the two strict bounds and \eqref{Eq.prof.awaygeo} hold on the whole interval. This gives $173950$ subintervals up to $0.024$.

For $0.00196\le y\le\delta$ write $F_y=\Re(D_z P_H(z)\ol{\ii v_*})$ with $D_z,v_*$ as in Subsection~\ref{Sec.prof.enter}. In $D_z+\ii v_*$ the multiplier of $b_{\alpha m}y^{\alpha-1}\e^{\ii(m-1)\theta}$ in \eqref{Eq.refseries} is
\[1+m+\ii\alpha y/B_X-my^2\varphi'(y)/B_X .\]
In particular the term with $m=-1$ gains a power of $y$. Summing absolute values as in \eqref{Eq.refbasic} gives
\begin{align}
	\sum_{(\alpha,m)\ne(1,1)}|1+m||b_{\alpha m}|y^{\alpha-2}&<0.847,\qquad
	\sum_{\alpha,m}\alpha |b_{\alpha m}|\delta^{\alpha-1}/B_X<0.349,\notag\\
	\sum_{\alpha,m}|m||b_{\alpha m}|\delta^{\alpha-1}&<1.014,\qquad
	\sum_{\lambda>0}\lambda |d_\lambda|\delta^\lambda/B_X<0.022 .\label{Eq.prof.Fysums}
\end{align}
In the first sum use $y=0.00196$ for $\alpha<2$ and $y=\delta$ otherwise. By \eqref{Eq.refseventh}, $|D_z+\ii v_*-2|\le1.219y$. Taking the real part permits us to use this sum for the two linear terms in the product. Thus
\[
	|F_y-1|\le1.219y+0.00772\cdot0.01241+4.3\cdot0.237y\cdot1.008\cdot1.013<2.32y .
\]
The sums in \eqref{Eq.prof.Fysums} are evaluated in \nolinkurl{inner_F.py}. This proves \eqref{Eq.prof.Fy}. We have $Z(y)=B_y m(y)$ and $|B_y|\le0.251$. Put
\begin{align*}
	J_f(l)&=\frac{2\pi\cdot0.715(8.5\times10^{-12}+G_F(l))}{\sqrt{\kappa_0 l}},\\
	L(l,u)&=10.6 T(l,u)+8.3P+1.33J_f(l).
\end{align*}
As in \eqref{Eq.prof.winding} we have
\[m(s)-m(r)=2\pi\int_r^s\{\Im(vf)+2|v|^2b-\Im(vR'(\ii-\tau)b)\}\dd y +\pi(b(r)+b(s))+\Re\int_{z(r)}^{z(s)}\mathcal L(w)\dd w .\]
The order of the radii on the same ray gives the same winding numbers, since $|z(y)|\ge0.204 Q_1$ for $y>Q_1$. The opposite arm is outside and \eqref{Eq.prof.Lrad} permits the integration on the segment. Therefore
\[r^{3/2}\frac{|m(s)-m(r)|}{d_r} \le\frac1{0.19}\{J_f(l)+(2+1.28+0.002)T(l,u)\}+33P .\]
Indeed, with divisor $s-r$ in place of $d_r$, the term with $f$ is bounded by $J_f(l)$ by the Cauchy-Schwarz inequality and $s-r\ge\kappa_0rs$. The angle jump costs at most $T(l,u)/(0.64^2\kappa_0)$. For the term with $R'$ use \eqref{Eq.prof.awaycoef}, which gives the coefficient
\[2\pi\cdot0.715 C_b\left(0.15\delta+\frac{8\times10^{-7}}{\sqrt{\kappa_0 r}}\right)<0.002 .\]

As $z(r)$ and $z(s)$ are on the same ray,
\[|z(s)/s-z(r)/r|=\big|d_r-|z(r)|(s-r)/r\big|/s\le d_r/s .\]
It follows that
\[r\,\frac{|B_s-B_r|}{d_r}\le \frac1{0.952}\left(1.066+\frac{0.251\cdot2 c_*}{0.19\kappa_0}\right).\]
Combining these bounds gives $r^{3/2}|Z(s)-Z(r)|\le L(l,u)d_r$. Again one can add the estimates on the same ray.

For arbitrary $l\le r<s\le u$, with $0.993 l\ge0.00196$, the bound for the ratio of differences of $Z,X$ is
\begin{equation}\label{Eq.prof.C}
	C(l,u)=\frac{1.011}{l^{3/2}}\sqrt{L_a^2+(0.092L_a+1.13 V(0.993l,u))^2}, \qquad L_a=L(0.993l,u).
\end{equation}
In fact, for angular distance at most $0.65$ use the comparison in \eqref{Eq.prof.smallang}. Choose the integer $j\ge0$ nearest to $(\phi(r)-\phi(s))/(2\pi)$ and take $\phi(r_1)=\phi(s)+2\pi j$. Then $r_1\le s$. When $r_1<r$ we have
\[0\le1/r_1-1/r\le0.65/2.60,\qquad r_1\ge r/(1+0.25r)>0.993r .\]
Thus the bounds on the interval enlarged to the left suffice also when the shorter arc goes towards the center. The radius variation and the arc length have respective bounds
\[0.08\e^{0.052}|z(r)|\omega\le0.092d_\theta,\qquad \sqrt{1+0.08^2}\e^{0.052}|z(r)|\omega\le1.13d_\theta .\]
Since $0.993^{-3/2}\le1.011$, we obtain \eqref{Eq.prof.C}. For the larger angles use the bound on $Z$ on $[0.993l,u]$. This gives the coefficient $0.251 T(0.993l,u)/(0.225\sin(0.325))$ after multiplication by $l^{3/2}$. Substitution gives
\[
	\begin{array}{|c|c|c|c|}\hline
[l,u]&10^6 C(l,u)&[l,u]&10^6 C(l,u)\\ \hline
{[0.0023,0.0036]}&60&[0.0056,0.01]&16\\ \hline
{[0.0029,0.005]}&39&[0.009,0.015]&9\\ \hline
{[0.004,0.00701]}&27&[0.014,0.024]&8\\ \hline
\end{array}
\]
\phantomsection\label{Sec.prof.glue}

We complete the reduction of (C). We shall need also several local versions of the estimates for the remainder. In this section put $s_b=0.0056$, $a=0.35d$, $a_1=0.8d$, $B_0=0.237d\cdot1.12\times10^{-6}$, $W_b=\Delta+\ell z$.

We first show that on $s\ge s_b$,
\begin{align}
	|y|&\le1.90\times10^{-9},\qquad
	\max(|S|,|g'|)\le\min\{15\times10^{-6},4.2\times10^{-9}/(s\sqrt\lambda)\},\notag\\
	|y(s)\pm y(r)|&\le24\times10^{-6}|X(s)\pm X(r)|,\qquad r\ge s_b .\label{Eq.prof.beyond}
\end{align}
Here $y=Z$ and $g=-a_T$. For the first line use \eqref{Eq.prof.awaytable} and \eqref{Eq.prof.Mresult}. At $s\ge0.022$, $4.2\times10^{-9}/(s\sqrt\lambda)\le15\times10^{-6}$. On $[0.024,0.05]$ use $|Z|\le0.72\cdot2.7\times10^{-11}/s$ and for $s>0.05$ use $|Z|\le1.2\sigma_B\cdot2.7\times10^{-11}$. The estimate with the plus sign follows by separation.

For the minus sign we also prove the bound for $Z$ with $24$ replaced by $60$ on $s>r\ge0.0023$. If $r<0.022$ use \eqref{Eq.prof.C} whenever the points belong to one of the intervals in the table following that formula. For $r\ge s_b$ use only the three intervals with left endpoint at least $s_b$. For pairs not covered, $s-r>0.0005$ if $r<s_b$ and $s-r>0.001$ otherwise. If $s\le0.05$, divide $3.8\times10^{-9}$ by $0.18(s-r)$. For $s>0.05$ use $0.204\cdot0.05-0.245\cdot0.04$ as a lower bound for the denominator.

For $r\ge0.022$, $s\in I_r$, the arc length is bounded by $1.35|X(s)-X(r)|$ since $1.193\cdot1.128<1.35$ in the local kernel estimate in Subsection~\ref{Sec.prof.linear}. Together with the derivative bound this proves the result on the strip, and also
\begin{equation}\label{Eq.prof.beyondlocal}
	s\sqrt{\lambda(s)}\,|y(s)-y(r)|\le6.3\times10^{-9}|X(s)-X(r)|,\quad s\ge0.025,\quad r\in I_s ,
\end{equation}
where we allow either order of $r,s$ and use $1.35\cdot1.049^2\cdot4.2<6.3$. Outside the strip take the further geometric bounds for $|X(s)-X(r)|$
\[
	\begin{array}{|c|c|}\hline
0.022\le r<0.03,\ s\le0.05&0.397r^2\\ \hline
0.03\le r<0.04,\ s\le0.05&0.34r^2\\ \hline
0.04\le r<s&0.34\cdot0.04^2\\ \hline
\end{array}
\]
from below. In all three cases the numerator is at most $3.8\times10^{-9}$ by the first line of \eqref{Eq.prof.beyond}. The smallest of the three lower bounds for the denominator is $0.397\cdot0.022^2$. For $r<0.04$, $s>0.05$ the former separation by radii applies. This proves \eqref{Eq.prof.beyond}.

On $s\le a_1$ we have $|W_b|\le B_0$. On $s\le d/4$ we can use $y=W_b+n(u)$ and \eqref{Eq.prof.neargeom}. On $d/4\le s\le a_1$ use $y=Z+\chi\mathcal T_s W_b$ and $|Z|\le0.251 T(d/4,a)/\sqrt{d/4}$ up to $a$, followed by \eqref{Eq.prof.awaytable}. It follows that $|y|\le4\times10^{-9}$ since
\begin{align*}
	B_0+0.237(d/4)9.6\times10^{-6}(1/4)^{3/8}&<4\times10^{-9},\\
	1.001B_0+\max\left(\frac{0.251 T(d/4,a)}{\sqrt{d/4}},1.58\times10^{-9}\right)&<4\times10^{-9}.
\end{align*}
We have also
\begin{equation}\label{Eq.prof.radmove}
	|y-\Delta|\le7.3\times10^{-6}|z|,\qquad 0<s\le\delta .
\end{equation}
For $s\le a$ the coefficient is at most $L_*+9.6\times10^{-6}\iota(a)$. Otherwise write
\[y-\Delta=Z-(1-\chi\mathcal T_s)\Delta+\chi\mathcal T_s\ell z .\]
We have $\|1-\chi\mathcal T_s\|\le1.001$ by convexity since $\|1-\mathcal T_s\|=\|\mathcal T_s\|\le1.001$. This gives the coefficient $(1.58\times10^{-9}+1.001B_0)/(0.232a)$.

The bounds for $|g|/s$ on $(0,a)$, $(a,\delta)$ and $(\delta,\infty)$ are, respectively,
\[2 L_*+1.001\mathfrak y\sqrt{0.35/3},\qquad 1.001P/a^{3/2}+1.5 B_0,\qquad 1.18P/\delta^{3/2}.\]
Here we used $g=2\ell s-a(u)$ on the first interval and $\sqrt s\,|u_T|\le P$ on the other two. Even after adding $L_*^2$ all are less than $2.7\times10^{-6}$.

We give the details for the derivatives and chord ratios of the terms involving the cutoff. Put
\begin{align*}
	D_0&=\frac{1.12\times10^{-6}}{0.34\cdot0.992},\qquad
	A_\chi=3.001 L_*+1.2D_0,\qquad N_\chi=2.001 L_*+2.3D_0,\\
	R_\chi&=2.002 L_*+\frac{1.56\cdot0.237\cdot1.016}{0.229}D_0 .
\end{align*}
On $0.34d\le s\le\delta$ we have $|W_b|\le D_0|z|$. For $\xi=\chi,1-\chi$ on this interval,
\[|(\xi a(b_0))'|\le1.001 L_*+1.2D_0,\qquad |(\xi\mathcal T_s W_b)'/v|\le1.001 L_*+2.3D_0 .\]
Indeed $b_0=W_b/v$, $\|\mathcal T_s'\|\le2.002|v'/v|+|\tau'|$ and $B_X|z|/(s^2|v|)\le1.022$ by \eqref{Eq.prof.slow}. Use \eqref{Eq.prof.coreextra} and $|s\chi'|\le1.4$. For consecutive points on the same ray use \eqref{Eq.prof.raygeo} and $|\chi(s)-\chi(r)|\le1.4\log(s/r)$. This gives
\[\frac{|[\xi\mathcal T W_b]_r^s|}{|[z]_r^s|}\le1.001 L_*+ (1.001\cdot1.4+0.15)\frac{0.237\cdot1.016}{0.229}D_0.\]
In particular these estimates apply for $\xi=1-\chi$ on all of $I$, since if the larger parameter is at least $a$, the smaller one is at least $0.34d$ for consecutive points on a ray.

On $s\le0.55d$ use
\[y=n(u)+W_b-(1-\chi)\mathcal T_s W_b,\qquad g=2\ell s-a(u)-(1-\chi)a(b_0).\]
By \eqref{Eq.prof.localpoint}, $|S|\le N_\chi+31.6\times10^{-6}H_0$, $|g'|\le A_\chi+49\times10^{-6}H_0$ where $H_0=0.55^{3/8}$. On $0.55d\le s\le a_1$ use $Z+\chi\mathcal T_s W_b$ and $-a_T+\chi a(b_0)$, respectively. Thus one can add $N_\chi,A_\chi$ to $17.4\times10^{-6}$. On the rest of the half-line use \eqref{Eq.prof.awaytable} and \eqref{Eq.prof.beyond}. The bounds for $S,g'$ in \eqref{Eq.prof.geom} follow, including for $g'+g_2'$ since $|g_2'|\le2.4 L_*^2$.

For $r<s\le0.54d$ the ratio for $y$ on a ray is at most $R_0=R_\chi+52.1\times10^{-6} H_0$ by \eqref{Eq.prof.raybound}. At angular distance less than $0.65$ use \eqref{Eq.prof.smallang} with $R_0$ and $N_\chi+31.6\times10^{-6} H_0$, and otherwise use \eqref{Eq.prof.radmove}. Both estimates are less than $64\times10^{-6}$. For $r\ge0.0023$ we have already proved the bound $60\times10^{-6}$ for $Z$. If $s\le1.22d$ the term $\chi\mathcal T_s W_b$ adds at most
\[\max\left\{\sqrt{R_\chi^2+(0.027R_\chi+1.10(N_\chi-L_*))^2}, \frac{1.001 B_0}{0.232\cdot0.0023\sin(0.325)}\right\}<12\times10^{-6} .\]
If $s>1.22d$, this term need be considered only for $r\le a_1$. Use the bound $1.001 B_0/(0.18\cdot0.42d)$. The remaining pairs have $r<0.0023$, $s>0.54d$. For these use $8\times10^{-9}/(0.18(0.54d-0.0023))$. In both cases the lower bound $0.18(s-r)$ follows up to $s=0.05$ by separation on that interval, and beyond from $0.204s-0.237r$. Using also the separation of the two arms completes the pointwise estimates.

For the first derivatives use the following numbers
\[
	\begin{array}{|c|c|c|c|c|}\hline
&c_1&c_2&c_3&c_4\\ \hline
S&1.82&9.73&1.53&1\\ \hline
g'&1.30&5.05&1.01&2\\ \hline
\end{array}\qquad
	Q=1.001(L_*+1.4 B_0/0.67).
\]
By \eqref{Eq.prof.first}, for either quantity multiplied by $s$ we have the bound $c_1 E$ on $s\ge s_b$ and
\[c_1 E+Q a_1^{3/2}/\sqrt3+c_2 B_0\sqrt{a_1}+2.4 L_*^2 a_1^{3/2}\]
on the half-line, also for $g'+g_2'$. To see this, the two terms to add to $S_0,-a_T'$ are $(v\kappa)'/v,\kappa'$. Use $s|(1/v)'|\le4.68$ in \eqref{Eq.prof.coreextra}. The two coefficients of $B_0/s$ are bounded by $2.002\cdot4.68+0.08B_X/0.67$ and $1.001\cdot4.68+0.08B_X/0.67$, respectively. The remaining terms are bounded by $Q$. Without multiplication by $s$, the bounds on $s<a$ and on $s\ge a$ are, respectively,
\[c_3\mathfrak y a/\sqrt d+c_4 L_*\sqrt a,\qquad c_1 E/a+Q\sqrt{a_1-a}+c_2 B_0\sqrt{1/a-1/a_1}.\]
For the first bound use $[u']^2+[Z_u]^2=\mathfrak y^2$, and for $c_3$ use the respective Euclidean norms of $(1.001,1.001\cdot1.0342+0.08)$ and $(1.001,0.08)$. Add the two bounds in squares before adding $2.4 L_*^2\sqrt{a_1}$. This proves the asserted first derivative bounds, and
\begin{equation}\label{Eq.prof.awayL}
	\|s S\|_{2,(s_b,\infty)},\ \|s g'\|_{2,(s_b,\infty)}\le2.3\times10^{-10}.
\end{equation}

We prove that $s^5|v''|\le7$ on $0<s\le a_1$. For $L=s\partial_s$ we have $s^2(sg)'''=(L^3-L)g$. In \eqref{Eq.refseries} take $g=s^{\alpha-1}\e^{\ii m\theta}$ and put $q=\alpha-1+\ii m L\theta$. Then
\[
 (L^3-L)g=\left\{(q+1)q(q-1)+3q\ii m L^2\theta+\ii m L^3\theta\right\}g .
\]
For $s\le h$ write $\rho=h/B_X$ and $t_j=1+\rho\sum_\lambda |d_\lambda|\lambda^j h^\lambda$. By \eqref{Eq.refangles}, $s|L^j\theta|\le B_Xt_j$ for $1\le j\le3$. With $A_j=\rho|\alpha-j|+|m|t_1$ for $j=0,1,2$, the bound for the finite sum is therefore
\[
 a_X B_X^3\sum_{\alpha,m}|b_{\alpha m}|h^{\alpha-1}
 \left(A_0 A_1 A_2+3\rho A_1|m|t_2+\rho^2|m|t_3\right).
\]
At $h=a_1$ this sum is less than $5.925731$. For the last correction use the majorants $M_1,M_2$ in the proof of \eqref{Eq.refseventh}. If $|w-s|\le0.001s^2$, then
\[
 \frac{B_X}s|\log(w/s)|\le\frac{0.001B_X}{1-0.001\delta}<0.003 .
\]
Evaluating the two positive sums there at $0.003$ gives $M_1(0.003)M_2(0.003)<1.65\times10^{-13}$. Here the variable of $M_i$ is $(B_X/s)\log(w/s)$. In particular $|X(w)-X_{\rm a}(w)|\le5\times10^{-12}s$ on this disk. By Cauchy's estimate,
\[
 s^5 |(X-X_{\rm a})'''(s)|\le\frac{6\cdot 5\times10^{-12}s^6}{(0.001s^2)^3}=0.03 .
\]
This proves the required bound.

On this interval $w=1/v$ and $\tau$ satisfy
\[s^3|w''|\le46,\qquad s^4|\tau''|\le42.\]
Indeed the first follows by differentiating the reciprocal. For the second differentiate $\tau'=(1+\tau^2)\Im(v/z+vP_H'/P_H-v'/v)$ and use $|P_H'/P_H|\le9$, $|(P_H'/P_H)'|\le260$. The bound for $s^4|\tau''|$ is at most
\[2\cdot0.043\cdot0.233^2+1.002\left\{ \frac{2.1}{0.232}+\left(\frac{0.70}{0.232}\right)^2+ 2.1\cdot9s+0.70^2\cdot260s^2+\frac7{0.67}+\left(\frac{2.1}{0.67}\right)^2\right\}.\]
We get
\begin{align*}
	|\kappa|&\le1.5 B_0s,\qquad s|\kappa'|\le1.01L_*s+5.2B_0,\\
	s^3|\kappa''|&\le12 L_*s+115 B_0,\qquad s^3|(v\kappa)''/v|\le19L_*s+165B_0 .
\end{align*}
For instance $s^3|b_0''|\le0.70\cdot4.68 L_*s+46 B_0$ since $b_0'=\ell+W_b w'$. Add the terms from $2\tau'\Im b_0'$ and $\tau''\Im b_0$ and use $s|\chi'|\le1.4$, $s^2|\chi''|\le100$ to obtain the bound for $\kappa''$. The last estimate follows by the product rule.

It follows from \eqref{Eq.prof.alg} that the common bound for $\|s\lambda y''/v\|_2$ and $\|s\lambda g''\|_2$, also with $g+g_2$ in place of $g$, is
\begin{align*}
	&1.18M_2+5.1 E+0.02(1.6 E+0.5 M_2)\\
	&\qquad+\frac{\sqrt{a_1}}{2.9}(19L_* a_1/\sqrt3+165 B_0)
	+\frac{102.8 L_*^2 a_1^{5/2}}{2.9\sqrt5}.
\end{align*}
Here $M_2=\|s\lambda k'\|_2\le1.03\times10^{-7}$ by \eqref{Eq.prof.Mresult}. The last term covers the second derivative of $g_2$. The bound is less than $1.3\times10^{-7}$. On $s\ge s_b$ the bound is $1.18M_b+5.1E+0.02 K_b$ with $M_b,K_b$ given in \eqref{Eq.prof.ext2}, where $M_b\le6.025\times10^{-8}$. This gives
\begin{equation}\label{Eq.prof.beyondsecond}
	\|s\lambda y''/v\|_{2,(s_b,\infty)},\ \|s\lambda g''\|_{2,(s_b,\infty)}\le7.2\times10^{-8}.
\end{equation}
We have proved \eqref{Eq.prof.geom}, subject to the stated checks.

\noindent\emph{The response to every $F\in\mathcal K$.} We record the substitution giving the bounds used in the nonlinear estimates. We apply the proof of Lemma~\ref{Lem.prof.ball} with \eqref{Eq.directcompare}, \eqref{eq:charge-total}, \eqref{eq:C-finite} and the two estimates at the ends. In particular, on $(0,r)$ use \eqref{eq:C-low-R}, \eqref{eq:C-primitive} and $U_0=0.6312\times10^{-12}$ on the disk of radius $0.000593$. On $(8,\infty)$ use \eqref{eq:outer-gram}. For example,
\begin{align}
	10^{12}j_I&\le\sqrt{0.00334635^2+0.001597^2},\notag\\
	10^{12}j_L&\le\left(0.051467^2+\frac{4\pi^2}8(0.030525+1.001\cdot0.000901334)^2\right)^{1/2}.\label{eq:C-j}
\end{align}
For $10^{12}(h_l,b_l)$ the terms to add in quadrature are $0.005409$ and $0.00001411$, respectively. For $10^{12}\|Df_e\|_2$ we use $0.139\cdot6.4\times10^{-7}$ by \eqref{Eq.directcompare} and the exterior estimate of $\sqrt s R'$. This gives
\begin{align}
	r_*&<3.251447,\qquad \alpha\le(0.554127,0,1.535316,1.979972,0.952712,1.093981).\label{eq:C-alpha}
\end{align}
Here $r_*$ denotes the new right hand side of \eqref{Eq.prof.ball} and $\alpha$ is computed with the new $e_*$ and $l_*$. In \eqref{Eq.prof.enterprice} the coefficient $2.371481$ may be replaced by $2.230122$. For the last four columns in \eqref{Eq.prof.enter} put $P_0'=0.05178(1+1/\nu)10^{-12}$ and use $B_0=0.095359\times10^{-12}$. Keeping the unrounded bounds throughout, we obtain
\begin{align}
10^{12}(P_I,P_O,E_I,E_O)&\le(38.055732,36.992048,96.236046,37.780490),\\
10^{12}(Z_I,U_I,Z_O,P_L)&\le(95.735252,45.982985,21.021243,3.072682),\\
10^{12}(P,E,\sup_{s\ge\delta}|\Im u_T|)&\le(53.07213,103.38638,19.07062),\\
10^6(\mathfrak y,L_*,D_*,L_*+D_*)&\le(3.008274,0.612172,0.516009,0.933617).\label{eq:C-output}
\end{align}
The substitution in \eqref{eq:C-j}--\eqref{eq:C-output} is given in \nolinkurl{extras/energy_check.py}.
The weights and the right hand side in this calculation are independent of the choice of $F$ in \eqref{Eq.prof.K}. For the first two bounds in \eqref{Eq.prof.offchecks}, after refining the remaining $147$ parent cells and checking the lower-label source columns separately, the full-domain bounds are $18$ and $11.6$, respectively. The selected refined marginals are bounded by $15.933$ and $10.158$. These are not bounds on the full domain. For the last two quantities we obtain $10.073<10.3$ and $11.951<14.1$. The difference estimates near the center hold for all pairs in the stated ranges. In particular the same-angle bounds include neighboring turns arbitrarily close to zero. These are the integral and pointwise estimates used to obtain \eqref{Eq.prof.geom} and \eqref{Eq.prof.neargeom} from the energy estimates.

Together with the isomorphism and (B), these bounds prove Proposition~\ref{prop:road-linear}.


\section{The nonlinear remainder}\label{sec:N}

\subsection{The four moments and the imaginary primitive}

\phantomsection\label{Sec.prof.bounds}

We prove Proposition~\ref{prop:road-nonlin}. Fix $F\in\mathcal K$ and let $h$ solve \eqref{Eq.prof.inverse}. We must estimate the same fourteen quantities for $\Phi(F)$, including differences of its primitive on consecutive turns. For the four moment functionals we first change both the test function and the measure of circulation to those of the physical curve. For the primitive we subtract the limiting field at the center before estimating a difference. In both steps the bounds for the inputs come from (C), not from an a priori bound on $\Phi(F)$. By \eqref{Eq.prof.geom} and $|g_2'|\le2.4\ell^2$,
\begin{equation}\label{Eq.prof.monotone}
	|G'-1|<47\times10^{-6},\qquad |G/s-1|<3\times10^{-6},\qquad |1+\chi S|\ge1-35\times10^{-6}.
\end{equation}
The chord estimates in \eqref{Eq.prof.geom} give a regular embedded curve with disjoint arms, also after adjoining the centers. In particular the integrals in \eqref{Eq.prof.residual} are well defined. At a fixed positive target the same-arm kernel minus $G'(s)/(Y'(s)(s-\sigma))$ is $O_s(|s-\sigma|^{-1/2})$ near the diagonal. Pairing the two arms gives $O_s(\sigma^{-2})$ at infinity.

We compute the derivative of $R_\rho$ at zero. At fixed circulation the variation of $Y_\rho\circ G_\rho^{-1}$ is $y-vg=h$. Evaluating the residual at $G_\rho(s)$ contributes $gR'$. Thus
\begin{equation}\label{Eq.prof.lin}
	\left.\partial_\rho R_\rho\right|_{\rho=0}=Ah+gR'=\mathcal A h+\kappa R'=-R-F+\kappa R'.
\end{equation}
To justify the differentiation consider first the variation $(vg,g)$. It is the derivative of $(X\circ(\id+\rho g),\id+\rho g)$ at zero. By change of variables its residual is $R\circ(\id+\rho g)$. This proves the contribution $gR'$ in distributions. The formula for the remaining variation $(h,0)$ is the second line of \eqref{Eq.prof.inverse}. One can justify these computations by symmetric truncation on a compact subinterval as in \eqref{Eq.prof.scale}. In the integral with varying circulation, the derivative of the density is $g'$, which is bounded. The target in a compact subinterval stays separated from the ends, and $h,vg$ are bounded there and at the ends. At infinity one pairs the two arms for the term containing $g'$. These bounds justify passage to the limit in the differentiated integrals.

By \eqref{Eq.prof.lin} the sum of the constant and linear terms is $-F+\kappa R'$. More explicitly, write
\[D_\pm=X(s)\pm X(\sigma),\qquad r_\pm=\frac{y(s)\pm y(\sigma)}{D_\pm},\qquad m=g'+g_2',\qquad \nu=g_2'.\]
We have the identity
\begin{align}
	\mathcal G={}&\kappa R'-\ol{v\left(\frac{(s+g+g_2)(1+S)}{1+m}-s-g-s(S-g')\right)}\notag\\
	&-\frac1{2\pi\ii}\pv\int_0^\infty\sum_\pm\frac1{D_\pm}
	\left(\nu(\sigma)+\frac{r_\pm(r_\pm-m(\sigma))}{1+r_\pm}\right)\dd\sigma.\label{Eq.prof.G}
\end{align}
In fact $(1+m)/(1+r)-1-g'+r=\nu+r(r-m)/(1+r)$. This calculation explains why the estimates in (D) involve only one small linear term, $\kappa R'$, and higher order terms.

For use near zero put $b_*=1+\ell$, $\sigma_1=S-\ell$ and $c_h=c_{R_1}$. In particular $c_h=c_{\mathcal G}-c_F$. The limit at zero of the derivative in \eqref{Eq.prof.lin} is $-c_F$. From \eqref{Eq.prof.normalized} and \eqref{Eq.prof.lin}, we obtain
\begin{align}
	\widetilde{\mathcal G}&=b_*\mathcal B_2-\ell\widetilde F+b_*(\kappa R'-\ell R),\label{Eq.prof.centerG}\\
	\widetilde{\Phi(F)}&=(1+\chi S)\widetilde{\mathcal G}-\chi S\widetilde F+(\chi S-\ell)c_h\notag\\
	&=b_*^2\mathcal Q_2+(1-b_*^2)\widetilde F+b_*^2\{(\sigma_1-\ell)R+\kappa R'\}\notag\\
	&\qquad+(\chi-1)S(\widetilde{\mathcal G}-\widetilde F)+(\chi S-\ell)c_h.\label{Eq.prof.centerPhi}
\end{align}
Indeed $S\to\ell$ by \eqref{Eq.prof.neargeom}. Hence $c_{\Phi(F)}=c_F+b_*c_h$. For the last equality, the derivative of $(1+\rho S)/b_\rho^2$ at zero is $S-2\ell$. This gives precisely the factor $\sigma_1-\ell$ multiplying $R$. We will use both expressions in \eqref{Eq.prof.centerPhi}. An estimate of $[\widetilde{\Phi(F)}]$ alone does not imply an estimate of $j_{\Phi(F)}$.

\phantomsection\label{Sec.prof.norm}

We turn to (D). In this section we give the estimates for the solution of the linear equation which enter the estimates of the nonlinear terms. In addition to \eqref{Eq.prof.geom}, we need estimates with local weights. In particular, in estimating $y(s)-y(\sigma)$ by two values of the displacement at small circulations, it is important to subtract the common translation.

Use $A=(0,a)$, $B=(a,\delta)$, $I=A\cup B$ up to one point, $O=(\delta,\infty)$, $a=0.35d$, $a_1=0.8d$, and put
\begin{align*}
	t&=y-\Delta,\qquad p=u_T',\qquad H_1=v'/v^2,\qquad D_1=g',\quad D_2=g_2',\quad m=D_1+D_2,\\
	k&=S-D_1=p+H_1 y,\qquad k_2=k-D_2,\qquad \epsilon=74\times10^{-6},\quad \theta=1-\epsilon .
\end{align*}
Thus $k$ here includes the cutoff contribution since $h=y-vg$. For an interval $E$ denote the bounds for the $L^2(E)$ norms of $y,S,D_1,vg,k$ by $V_E,S_E,T_E,G_E,K_E$, respectively. We use the right hand sides of \eqref{Eq.prof.energycost} divided by $10^{12}$ as $P_I,P_O,E_I,E_O$. Also put
\begin{align}
	10^{12}Z_I&=20(r_*+\alpha_3),\qquad
	U_I^2=10^{-24}r_*^2/0.005+(\delta Z_I/2.9)^2,\notag\\
	10^{12}Z_O&=5r_*+|(5\alpha_5,0.06\alpha_6)|,\qquad
	10^{12}P_L=(r_*+\alpha_6)/\sqrt2.\label{Eq.prof.morecost}
\end{align}
Here $r_*,\alpha$ are as in \eqref{Eq.prof.energycost}. As in its proof, $Z_I,U_I,Z_O,P_L$ bound $\|B_X\Im u_T/s\|_{2,I}$, $\|u_T\|_{2,I}$, $\|\sigma_B\Im u_T\|_{2,O}$ and $\|s^{5/2}p\|_{2,L}$, respectively. In scalar evaluations below use \eqref{Eq.prof.lastfour}, \eqref{Eq.prof.enterprice} in \eqref{Eq.prof.enter} to bound $\mathfrak y,L_*,D_*$ before rounding in \eqref{Eq.prof.energy}. Set
\[D_0=0.235d D_*,\quad L_z=0.237L_*,\quad R_u=\mathfrak y/\sqrt d,\quad J_0=D_0+L_z a_1,\qquad T_2=2.4 L_*^2\sqrt{a_1}.\]
Thus $|\Delta|\le D_0$, $\|D_2\|_2\le T_2$.

Define the following numbers
\begin{align*}
	U_A&=D_0\sqrt a+L_z a\sqrt{a/3},\qquad W=D_0\sqrt{a_1-a}+L_z\sqrt{(a_1^3-a^3)/3},\\
	W_j&=1.4\left(\int_a^{a_1}s^{-2j}(D_0+L_z s)^2\log^2(a_1/s)\dd s\right)^{1/2},\qquad j=0,1 .
\end{align*}
The integral of $s^p\log^2(a_1/s)$ here is obtained by differentiating $\int_a^{a_1}s^p\dd s$ twice, or by direct integration. Since $\chi\le1.4\log(a_1/s)$ on $(a,a_1)$, $W_j$ controls the norm of $\chi W_b/s^j$ there. The two vectors $n(u_T)$ and $\mathcal T_s W_b$ have angle with cosine at most $0.043$ in absolute value by \eqref{Eq.prof.coreextra}. Using $|n(u_T)|\le0.242 B_X|\Im u_T|/s$ on $I$ gives
\begin{align*}
	V_A&=\sqrt{1.043}\,|(0.242 Z_I,1.001 U_A)|,\qquad
	V_I=\sqrt{1.043}\,|(0.242 Z_I,1.001 U_A,1.001 W_0)|,\\
	V_{B,j}&=\sqrt{1.043}\,|(0.242 Z_I/a^j,1.001 W_j)|,\qquad
	V_B=V_{B,0},\qquad V_O=1.2 Z_O .
\end{align*}
Here $V_{B,j}$ bounds $\|y/s^j\|_{2,B}$. Moreover
\begin{align}
	\|t/s^j\|_{2,A}&\le T_A^t(j)=0.242R_u a^{2-j}+L_z a^{3/2-j}/\sqrt{3-2j},\qquad 0\le j\le1,\notag\\
	\|t\|_{2,B}&\le T_B^t=V_B+D_0\sqrt{\delta-a} .\label{Eq.prof.tcost}
\end{align}
Indeed, on $A$, $t=\ell z+n(u)$ and $|n(u)|\le0.242s|Z_u|$, $Z_u=B_X\Im u/s^2$.

For the remaining quantities put
\begin{align}
	S_A=K_A&=1.53R_u a+L_*\sqrt a,\qquad
	T_A=1.01 R_u a+2L_*\sqrt a,\notag\\
	G_A&=0.70(1.001 R_u a/\sqrt6+2L_*\sqrt a),\notag\\
	H_0&=1.001L_*\sqrt{a_1-a}+1.001\cdot1.4 W/0.67+0.08\cdot2.91 W_1/0.67,\notag\\
	S_B&=1.53 E_I/a+H_0+1.01\cdot4.68 W_1,\qquad K_B=P_I/a+4.68 V_{B,1},\notag\\
	T_B&=1.01 E_I/a+H_0+1.001\cdot4.68 W_1,\qquad
	G_B=0.70\cdot1.001(U_I/a+W_0/0.67),\label{Eq.prof.Tcost}\\
	(S_O,T_O,K_O)&=(1.82,1.30,1.52)E_O/\delta,\qquad G_O=1.18\cdot99\cdot2P_O.\notag
\end{align}
To prove the bounds on $A$, use the first derivative argument of Subsection~\ref{Sec.prof.glue} for $S,D_1$, and $k=-\ell+u'+H_1 n(u)$. For $G_A$ integrate $|u|/s\le R_u\sqrt{s/3}$. On $B$ use $k=p+H_1 y$ and $s|H_1|\le4.68$. For $S$ on $B$ it is useful to retain the commutator in $(v a(W_b/v))'/v$. In fact
\[|m_0 a(u)-a(m_0 u)|\le\sqrt{1+\tau^2}\,|m_0|\,|u|\]
by real and imaginary parts. Thus differentiation of $v\kappa$ costs only one term with $4.68 W_1$ in \eqref{Eq.prof.Tcost}. The other terms follow directly by differentiating $\chi$, $W_b$ and $\tau$. On $O$ we use \eqref{Eq.prof.first} restricted to $O$. Its proof applies since $\sqrt s\,|\Im u_T|\le P_O$ there by integration from infinity. For $G_O$ use $\|u_T\|_{2,O}\le2P_O$ by Hardy's inequality and the bound $|v|\le99$ on $O$ for $X$.

We use the notation
\begin{align*}
	(S^*,T^*,K^*)&=(1.82,1.30,1.52)E_O,\qquad
	U_S=|(a S_A,\delta S_B,S^*)|,\\
	P_A^k&=a(1.53 R_u a+L_*\sqrt{a/3}),\qquad P_B^k=P_I+4.68 V_B,\\
	P_k&=|(P_A^k,P_B^k,K^*)|+a_1 T_2 .
\end{align*}
These are bounds for $sS,sD_1,sk$ in $L^2(O)$, for $sS$ on the whole half-line, for $sk$ on $A,B$ and for $sk_2$ on the whole half-line, respectively. For the last two use again the respective formulas for $k$. Combining disjoint intervals by taking sums of squares gives, for example,
\begin{equation}\label{Eq.prof.data}
	\begin{array}{|c|c|c|c|c|}\hline
&10^{12} V_E&10^9 S_E&10^9 T_E&10^9 G_E\\ \hline
I&62.30&255&222.55&70.87\\ \hline
O&32.11&13.46&9.615&11.70\\ \hline
\end{array}
\end{equation}
In this and subsequent tables we round the displayed values upwards only after summation.

We explain a finite subdivision for bounding $|t(s)|/s$ on $I$. On $A$ we have
\begin{align}
	\frac{|t|}s&\le m_0(s)=L_z+0.242\left(2.57\mathfrak y\sqrt\eta+
	\frac{2\pi\cdot0.71(1+L_*)}{\nu s}1.8\times10^{-9}(s/0.0048)^\nu\right.\notag\\
	&\hspace{12mm}\left.{}+2\pi\cdot0.71\cdot0.15\cdot1.5(D_0+L_z s)
	+\pi\cdot0.237 A_0\eta+2\times10^{-7}\iota\right),\label{Eq.prof.mzero}
\end{align}
where $\nu=25/4$, $A_0=2.3\times10^{-7}$. Indeed, use \eqref{Eq.prof.muphi} with \eqref{Eq.prof.Rin}, $|a(b_0)|\le1.5s(D_0+L_z s)$ and the straight segment integral in \eqref{Eq.prof.fa}.

Divide $I$ into $500$ equal intervals. For one such interval $[l,u]$, $l>0$, write
\begin{align*}
	N&=0.251 T(l,u)/\sqrt l,\qquad
	C=\min\{1,1.4\log^+(a_1/l)\},\\
	M_y(l,u)&=\sqrt{1.043}\,|(N,1.001 C(D_0+L_z u))|,\\
	M_t(l,u)&=\sqrt{1.043}\,|(N,1.001 C L_z u)|+1.001 D_0 .
\end{align*}
In \eqref{Eq.prof.Tlu} use $P=|(P_I,P_O)|$, $3.5\times10^{-12}(r_*+|(\alpha_4,\alpha_5,\alpha_6/80)|)$ for $2.7\times10^{-11}$, and replace $4.3\times10^{-14}/l$ by the minimum with $90\times10^{-12}$, $\|DF\|_{2,O}$ by the bound in the proof of \eqref{Eq.prof.Vest} before rounding. These estimates follow also directly from \eqref{Eq.prof.Vtrace}. Thus $N$ bounds $|Z|$ on this interval. The bounds for $y,t$ use the angle between $Z$ and $\mathcal T_s W_b$, and $\|1-\chi\mathcal T_s\|\le1.001$ for the translation in $t$.

Take $M_t(l,u)/l$ for $|t|/s$ and denote the bound by $m_i$, $0\le i<500$. On the first $140$ intervals take the minimum of the three bounds for $|y|,|t|,|t|/s$ with $D_0+u m_0(u),u m_0(u),m_0(u)$, respectively. On the very first interval use only the latter three quantities. Use the updated values of $M_y(l,u),M_t(l,u)$ in the following computation. At $s\in O$ take $M_O=1.90\times10^{-9}$ for $|y|$ by \eqref{Eq.prof.beyond}. Put
\begin{align}
	M_y&=\max\{\max_i M_y(l,u),M_O\},\qquad M_t=\max\{\max_i M_t(l,u),M_O+D_0\},\notag\\
	m_A&=\max_{i<140}m_i,\qquad m_B=\max_{i\ge140}\max\{m_i,M_y(l,u)/l\},\qquad m_I=\max_i m_i,\notag\\
	M_r&=\max_i u^{1/4}\min\{m_i(M_y(l,u)+D_0),(M_y(l,u)^2+D_0^2)/l\}.\label{Eq.prof.cellcost}
\end{align}
Omit the term with divisor $l$ at $l=0$. The last number bounds $|y^2-\Delta^2|/s^{3/4}$ on $I$. By substitution,
\begin{align}
	10^9(D_0,M_y,M_t)&\le(0.767,2.316,2.667),\notag\\
	10^6(m_A,m_B,m_I)&\le(1.402,1.210,1.402),\qquad 10^{16}M_r\le7.336 .\label{Eq.prof.numbers}
\end{align}
\phantomsection\label{Sec.prof.moments}

Recall $M^\circ$ in \eqref{Eq.prof.physical}. We prove the estimate of this vector in \eqref{Eq.prof.physbd}. The reason for estimating the moment with the new position and circulation first is the symmetry of the integral on the right hand side of the equation. In this calculation the principal value is removed completely.

Fix $\beta\in\{0,0.16,0.30,0.50\}$. For this section put $P=P_\beta$, $Q(w)=2\beta/(w^2+\beta^2)$, with $Q=0$ for $\beta=0$, and for $W=P,Q$ write
\[W^+=W(Y)-W(X),\qquad W^\circ=W^+-W'(X)y.\]
All integrals without limits are on the positive half-line. Denote
\begin{align*}
	I_0&=\int Q(X)\dd s,\qquad I^+=\int\{Q^++m Q(Y)\}\dd s,\qquad
	I^\circ=\int\{Q^\circ+D_1 Q^++D_2 Q(Y)\}\dd s,\\
	A_0&=\ol{X-sv},\qquad A_1=\ol{y+D_1 X-gv-sy'},\qquad C_*=c_X+\Delta .
\end{align*}
Then, with $c_0=1/(2\pi\ii)$,
\begin{align}
	M_\beta^\circ&=\int\{P(X)\kappa R'+(P'(X)y+P(X)D_1)R\}\dd s\notag\\
	&\quad+\int\{P^\circ A_0+P^+ A_1+(2P(Y)D_1+P'(Y)Y'g)\ol y\}\dd s\label{Eq.prof.Mexact}\\
	&\quad+T_2^P-\frac{c_0}2\{2 I_0 I^\circ+(I^+)^2\},\notag\\
	T_2^P&=\int\{D_2(P(Y)-P(C_*))\ol{C_*}
	+(2P(Y)D_2+P'(Y)Y'g_2)\ol{Y-C_*}\}\dd s.\notag
\end{align}

In fact, apply \eqref{Eq.prof.rational} to $Y_\rho$ with the new circulation $G_\rho$ defined in (E). The contribution of the integral is
\[-\frac{c_0}2\left(\int Q(Y_\rho) G_\rho'\dd s\right)^2+\frac{c_0\alpha_\beta\pi^2}4 .\]
The truncations used in \eqref{Eq.prof.rational} are justified uniformly for $0\le\rho\le1$. At zero the chord ratios are bounded and the crossing integral is $O(r(1+|\log r|))$ for a cut at $r$. Here one can use $|X(s)-X(\sigma)|\ge0.19|s-\sigma|$ near zero. At infinity $y,g=O(s^{-2})$ by Lemma~\ref{Lem.prof.far} and integration from infinity. We have $S,D_1=O(1/s)$ by \eqref{Eq.prof.beyond}. In the part crossing the cut at infinity the same majorant as in \eqref{Eq.prof.rational} applies also to one derivative in $\rho$ since all relative chord variations are bounded. Thus, after the constant and linear terms are removed, the contribution of the integral is the last term in \eqref{Eq.prof.Mexact}.

For the moment of the full residual, the constant and linear terms give precisely the first line of \eqref{Eq.prof.Mexact} minus $\int P(X)F\dd s$ by \eqref{Eq.prof.lin}. This latter term is canceled in $M_\beta^\circ$. For the remaining transport terms expand $P(Y)\ol{G'Y-GY'}$. This gives $P^\circ A_0+P^+ A_1$, the product $P(Y)\ol{D_1 y-g y'}$ and $P(Y)\ol{D_2 Y-g_2Y'}$. Integrate the term with $g\ol{y'}$ by parts. In the last product first subtract $C_*$ from $Y$ in $Y'$, and use $\int D_2=0$ after integration by parts. These computations give exactly \eqref{Eq.prof.Mexact}. Boundary terms vanish since $g,g_2$ vanish at zero and $g=O(s^{-2})$, $g_2=0$ near infinity.

For $j=0,1,2$ put
\[c_j^*=\sum_{\epsilon\in E_\beta}(|c_X-\epsilon\ii\beta|-0.0017)^{-1-j},\qquad B_j=2/0.129^{1+j},\]
where $E_\beta=\{-1,1\}$ if $\beta>0$, $E_0=\{1\}$. By partial fractions these are bounds on $I,O$ for $|W|$, $|W'|$, $|W^\circ|/|y|^2$, respectively, and $|W^+|/|y|$ has the same bound as $|W'|$. Here $|X-c_X|,|Y-c_X|<0.0017$ on $I$ and $\Re X,\Re Y>0.129$ on $O$. Also $|Y-C_*|\le0.24s$ up to $\delta$, by \eqref{Eq.prof.radmove}.

We use the further reference estimates
\begin{align}
	\|R\|_{2,I}&\le R_I=3.5\times10^{-11},\qquad \|R\|_{2,O}\le R_O=1.6\times10^{-10},\notag\\
	|R(s)|&\le1.8\times10^{-9}(s/0.0048)^{25/4}\quad(s<0.0048),\label{Eq.prof.Rmom}\\
	|I_0|&\le2\beta\, b_\beta,\qquad (b_{0.16},b_{0.30},b_{0.50})=(7.17,4.91,3.12).\notag
\end{align}
The last line can be checked using the same integrals as in \eqref{Eq.prof.rational}, with $X$ in place of the comparison curve. For $s\le4$ take $|X|\le4.1$. For $s>4$ we use $|X|\le1.001s$, $|X-sv|\le3\times10^{-5}(1+s)$ and distances to the poles at least $0.99s$ on the segment $[X,Y]$.

For the first line of \eqref{Eq.prof.Mexact}, integrate the term with $R'$ by parts and use $s|\kappa'|\le1.01L_*s+5.2J_0$ and $|v\kappa|\le1.05J_0$ on $s\le a_1$. As in Subsection~\ref{Sec.prof.norm}, $J_0=D_0+L_z a_1$. The bound is
\begin{align*}
	&\{c_0^*(1.01L_* a_1+5.2J_0)+1.05 c_1^* J_0 a_1\}\,1.8\times10^{-9}/6.25\\
	&\qquad+R_I(c_1^* V_I+c_0^* T_I)+R_O(B_1 V_O+B_0 T_O).
\end{align*}
For the second line of \eqref{Eq.prof.Mexact}, the two bounds on the norms of $A_1$ are
\begin{align*}
	H_I&=V_I+0.24 T_I+G_I+0.70 S_I,\\
	H_O&=V_O+4.1 T_O+1.001 T^*+G_O+6 S_O+1.001 S^* .
\end{align*}
Indeed on $(\delta,4)$ we have $s|v|\le1.2\sqrt{s^2+B_X^2}\le6$, and beyond $4$ use the estimates with $s$ on $S,D_1$. Thus, by the Cauchy-Schwarz inequality, the bound for the second line is
\begin{align*}
	&c_2^* V_I^2+11B_2 V_O^2+c_1^* V_I H_I+B_1 V_O H_O\\
	&\quad+V_I(2c_0^* T_I+1.005 c_1^* G_I)+V_O(2 B_0 T_O+1.005 B_1 G_O).
\end{align*}
Here $|A_0|$ is bounded by one on $I$ and by $11$ up to $4$ on $O$. Beyond $4$ the extra growth is absorbed by the decay of $P^\circ/|y|^2$. Since $|D_2|\le2.4 L_*^2$ and $|g_2|\le L_*^2 s$ on $s\le a_1$, we obtain
\[|T_2^P|\le0.24 E_2(0.24 c_1^*+2c_0^*+1.005\cdot0.70 c_1^*/2.4),\qquad E_2=2.4L_*^2 a_1^2/2 .\]

Finally we have
\begin{align*}
	|I^\circ|&\le c_2^*V_I^2+B_2 V_O^2+c_1^* V_I T_I+B_1V_O T_O+0.24 c_1^* E_2,\\
	|I^+|&\le c_1^*\sqrt\delta V_I+242V_O+0.24c_1^* E_2
	+0.24 c_1^*\delta^{3/2}T_I/\sqrt3\\
	&\qquad+1.18 c_0^*P_O/\sqrt\delta+B_0 T^*/\sqrt\delta .
\end{align*}
For the term with $D_2$ subtract the constant $Q(C_*)$. In $I^+$ subtract also $D_1Q(C_*)$ on $I$ and add back $g(\delta)Q(C_*)$, with $|g(\delta)|\le1.18 P_O/\sqrt\delta$. The number $242$ bounds the $L^2$ norm on $O$ of the majorant of $|Q'|$ equal to $B_1$ up to $4$ and $2/(0.99s)^2$ thereafter. Substitution in \eqref{Eq.prof.Mexact} gives
\[10^{15}(|M^\circ_\beta|)_\beta\le(1.23044,1.82188,1.40312,1.05588),\qquad 10^{15}|M^\circ|\le2.814 .\]
\phantomsection\label{Sec.prof.primitive}

We give the proof of the bound on $J^\circ$ in \eqref{Eq.prof.physbd}. Recall the notation of Subsection~\ref{Sec.prof.norm}. Write
\[D_\pm=X(s)\pm X(\sigma),\quad r_\pm=(y(s)\pm y(\sigma))/D_\pm,\qquad \mathcal H_0 f(s)=\frac1s\int_0^s f(\sigma)\dd\sigma .\]
Thus $D_-$ is the chord on the same arm. In a sum over the two signs we write $r,D$ for $r_\pm,D_\pm$ when no confusion is possible.

Define
\begin{align*}
	\Phi_2&=\sum_\pm\int_0^\infty\{D_1(\sigma)r-r^2/2\}\dd\sigma,\\
	\Phi_3&=\sum_\pm\int_0^\infty\big\{\log(1+r)-r+r^2/2+
	D_1(\sigma)(\log(1+r)-r)+D_2(\sigma)\log(1+r)\big\}\dd\sigma,\\
	\Psi&=\sum_\pm\int_0^\infty D_2(\sigma)\log|D|\dd\sigma .
\end{align*}
We have
\begin{equation}\label{Eq.prof.Jidentity}
	J^\circ=(1-\mathcal H_0)(\Re(\Phi_2+\Phi_3)+\Psi) +2\pi\mathcal H_0\big(s\Im\{y'(R+\ol y)+v\kappa R'\}\big).
\end{equation}
Indeed, in $Y'R_h$ the term $-G|Y'|^2/G'$ is real. Taking the imaginary part in the integral gives a derivative of $\log|Y(s)\pm Y(\sigma)|$ divided by $2\pi$. Compute at $Y_\rho,G_\rho$ and subtract the constant and linear terms. Their sum in $Y_\rho'R_\rho$ is $y'R+v(\kappa R'-F)$ by \eqref{Eq.prof.lin}. The term with $F$ cancels in $J^\circ$. The remaining local term is $y'\ol y$. This proves the identity since $\mathcal H_0(s\partial_s)=1-\mathcal H_0$ on these potentials. The derivatives on compact intervals are distributional derivatives. At zero the potentials are bounded by the chord ratio, the decay at large source and the integrability of $\log|s-\sigma|$ on bounded intervals, so the integration by parts produces no boundary term. We will use the isometry
\[\|(1-\mathcal H_0)b\|_2=\|b\|_2,\]
which follows by integrating $(s|\mathcal H_0 b|^2)'$ first for smooth compactly supported $b$ and then using Hardy's inequality.

On $s\le1.5$ we transform the quadratic term once more. Put
\begin{align*}
	\mathcal C b(s)&=\pv\int_0^\infty\frac{b(\sigma)}{X(s)-X(\sigma)}\dd\sigma,\qquad
	b_2=t(k-H_1 t/2),\\
	K_1&=c_0^{-1}\{\ol{y-gv-svk}+R+F-\kappa R'\},\qquad
	K_2=(s\ol{v'}+R')/(c_0v) .
\end{align*}
Then
\begin{align}
	\Phi_2&=t K_1+\tfrac12 t^2 K_2+\mathcal C b_2
	+\int_0^\infty\left\{\frac{D_1(\sigma)(y(\sigma)+\Delta)}{D_+}
	-\frac{(y(\sigma)+\Delta)^2}{2D_+^2}\right\}\dd\sigma .\label{Eq.prof.Jnormal}
\end{align}
In fact the variation of the reference integral and its derivative in $s$ give
\[K_1=\pv\int_0^\infty\sum_\pm\frac{D_1(\sigma)-r}D\dd\sigma,\qquad K_2=\operatorname{f.p.}\int_0^\infty\sum_\pm D^{-2}\dd\sigma .\]
For the first equality use \eqref{Eq.prof.lin}. For each sign write $w=t(s)-Dr$ so that $w=t(\sigma)$ on the same arm and $w=-y(\sigma)-\Delta$ on the opposite arm. The algebraic identity is
\[D_1(\sigma)r-r^2/2= t(s)\frac{D_1(\sigma)-r}D+\frac{t(s)^2}{2D^2} -\frac{D_1(\sigma)w}D-\frac{w^2}{2D^2}.\]
On the same arm integrate the last term by parts using $\partial_\sigma(1/D_-)=v(\sigma)/D_-^2$. Adding the preceding term gives $\mathcal C b_2$. Subtracting the translation was needed here to ensure $t=O(s)$ at zero. At infinity $t$ is bounded and $t(\sigma)^2/(v(\sigma)D_-)$ tends to zero.

For the finite part in the second identity, remove $|\sigma-s|\le h$ and subtract $2/(hv(s)^2)$. Indeed, differentiating the principal value in $s$ gives the boundary term
\[\frac1{X(s)-X(s-h)}-\frac1{X(s)-X(s+h)}=\frac2{hv(s)}+o_{L^2_{\loc}}(1) .\]
This follows since the one-sided averages of $v$ are $v(s)\pm hv'(s)/2+o_{L^2_{\loc}}(h)$ and their differences from $v(s)$ are $o(\sqrt h)$ locally uniformly. The same cancellation holds after multiplication by $t(\sigma)^2/v(\sigma)$ at the two endpoints, by the $H^1$ translation estimate. This proves \eqref{Eq.prof.Jnormal} in distributions.

In addition to the separation on $s,\sigma\le0.05$ we use the bounds
\begin{equation}\label{Eq.prof.gap}
	|D_-|\ge0.19|s-\sigma|\quad(s,\sigma\ge d),\qquad |D_+|\ge0.9\max(s,\sigma)\quad(\max(s,\sigma)\ge4).
\end{equation}
They are checks on $X$. For $s<d$ and $\sigma\ge\delta$, we have $|D_-|\ge0.18(\sigma-s)$ by \eqref{Eq.prof.awaygeo} and $|z(\sigma)|\ge0.204\sigma$ beyond $0.05$. In particular $|D_-|\ge0.17|s-\sigma|$ globally.

\begin{lemma}\label{Lem.prof.Cauchy}
	Let $\mathcal C_{EF}=\bm1_E\mathcal C\bm1_F$, $O_1=(\delta,1.5)$. Under the preceding assumptions,
	\begin{align}
		\|\mathcal C_{II}\|&\le20,\qquad \|\mathcal C_{IO}\|\le18,\qquad
		\|\mathcal C_{O_1 O}\|\le45,\notag\\
		\|\mathcal C(\bm1_I b)\|_{2,O}&\le3.9\|b\|_{2,A}+6.3\|b\|_{2,(a,d)}+18\|b\|_{2,(d,\delta)} .\label{Eq.prof.Cauchy}
	\end{align}
	Here the operator norms are on $L^2(\dd s)$, without the factor $c_0$.
\end{lemma}

\begin{proof}
	We first consider the local integral on $I_s$. Make the unitary change to $x=s-2.9/s$. Then
	\[\left|\frac{\sqrt{\lambda(s)\lambda(\sigma)}}{s-\sigma} -\frac1{x(s)-x(\sigma)}\right|\le0.2 .\]
	Indeed the quotient of the two kernels is $(s\sigma+2.9)/\sqrt{(s^2+2.9)(\sigma^2+2.9)}$, and one minus this quotient is at most $|s-\sigma|^2/(2\cdot2.9)$. For the truncated kernel $1/x$ the norm is bounded by $3.8$, by Fourier transformation and $\sup_b|\int_0^b\sin t\dd t/t|<1.9$. The latter follows by pairing the successive half periods and integrating the Taylor series up to $\pi$. By the local estimate for $U$ in Subsection~\ref{Sec.prof.linear} and Schur's test the total norm is bounded by
	\begin{equation}\label{Eq.prof.Cnear}
		\{3.8+0.32[0.2+1.064\cdot1.128(0.69+5\cdot0.0056)]\}\sup |1/v| \le4.14\sup |1/v| .
	\end{equation}
	On different sides of $\delta$ use $\pi/0.18<18$ by Schur's test with the inverse square root of the distance to $\delta$. For the two shorter source intervals in the last line of \eqref{Eq.prof.Cauchy} we can use square integrable kernels, with lower bounds $0.137s$ and $0.18(s-\sigma)$ for the chord, respectively. The two constants are at most $\sqrt{a/\delta}/0.137$ and $\sqrt{\log((\delta-a)/(\delta-d))}/0.18$.

	On $I\times I$ first subtract the kernel
	\[T_0(s,\sigma)=\frac{\bm1_{\sigma<s}}{z(s)}-\frac{\bm1_{\sigma>s}}{z(\sigma)} .\]
	In variables $x=\log s$ with the unknown multiplied by $\sqrt s$ this gives $M H_--H_+ M$, where $M=s/z$ and
	\[H_-f(x)=\int_{-\infty}^x \e^{-(x-y)/2} f(y)\dd y,\qquad H_+=H_-^* .\]
	Both operators are restricted to $x<\log\delta$ and have norm at most two. First put $M_0=\e^{-\ii\theta}/a_X$ with the phase of Subsection~\ref{Sec.prof.enter}. On a subinterval the integral of $M_0$ is bounded by $2.1\delta/(a_X B_X)$ by integration by parts against $\e^{-\ii B_X/s}$, using $|s\varphi'|\le0.1$. Thus the kernels of $H_\pm\ol{M_0}H_\pm$ are bounded in modulus by those of $H_\pm$ times this number. For $A_-=M_0 H_-$ and $A_+=H_+ M_0$ it follows that $\|A_-^*A_+\|,\|A_- A_+^*\|\le m_0=4.2\delta/(a_X^2 B_X)$. Apply the second bound to the product of the column $(A_-,A_+)^\top$ with its adjoint. We get
	\[\|T_0\|\le\sqrt{4/a_X^2+3m_0}+\frac{4\cdot0.00772}{0.99228 a_X}<8.73 ,\]
	where the last term accounts for $M-M_0$.

	Outside $I_s$ put $h=|\log(\sigma/s)|$, $\vartheta=|\phi(\sigma)-\phi(s)|$ with the continuous angle. Using \eqref{Eq.prof.square} and the chord bound in its proof, the row bound of $1/D_--T_0$ in Schur's test with weight $s^{-1/2}$ is at most
	\[\frac{0.237/0.232}{0.94\cdot0.232} \sum_{\text{two sides}}\int\frac{\e^{-h}\dd h}{\sqrt{h^2+4\sin^2(\vartheta/2)}} .\]
	Here the fraction follows by putting the two terms over a common denominator, and the kernel is antisymmetric. For $\vartheta\le\pi$ use $\vartheta\ge0.15$, which gives at most $(\delta/2.84)(\pi/2)\log(\pi/0.15)$ on each side before the common factor. For $|\vartheta-2n\pi|\le\pi$, $n\ge1$, let $h_n$ be the minimum $h$ and $\sigma_n$ the maximum source in the interval. Write $l_n=2\pi\sigma_n/2.84$ and $G(h)=\operatorname{arsinh}(2/h)/2$. Using $2|\sin(\vartheta/2)|\ge2|\vartheta-2n\pi|/\pi$ gives at most $l_n\e^{-h_n}G(h_n)$. Each $l_n\le l_*=2\pi\delta/2.84<0.0155$. By $2.84/\sigma\le|\partial_{\log\sigma}\phi|\le2.97/\sigma$, $l_1\le (2\cdot2.97/2.84)\e^{1.5 l_*} h_1<2.2 h_1$ since at most $3\pi$ of angle is covered. The first bound is thus at most $0.0155 G(0.0155/2.2)$ by monotonicity of $G(h)$ and $hG(h)$. From the second interval on, the preceding interval is complete, so
	\[l_n\le(2.97/2.84)\e^{2l_*}(h_n-h_{n-1}).\]
	Consequently one can bound the remaining sum by the coefficient in this inequality times
	\[\int_0^\infty\e^{-h}G(h)\dd h\le(\log4+0.58+0.125)/2 ,\]
	using $G(h)\le(\log(4/h)+h^2/16)/2$ and the upper bound $\sum_{j=1}^{201}1/j-\log201<0.58$ for Euler's constant. Putting $q=0.0155$, we obtain the row bound
	\begin{equation}\label{eq:cauchy-rows}
		\frac{2\cdot0.237}{0.94\cdot0.232^2}
		\left\{\frac{\pi\delta}{2\cdot2.84}\log\frac\pi{0.15}+qG(q/2.2)+\frac{2.97}{2.84}\e^{2q}\frac{\log4+0.58+0.125}2\right\}<11.16 .
	\end{equation}
	 Add \eqref{Eq.prof.Cnear} with $\sup|1/v|\le\delta/0.67$ and subtract the local part of $T_0$, of norm at most $0.32\cdot1.064\cdot1.049^{3/2}\delta/(2.9\cdot0.232)<0.004$. Adding $8.73$ gives the first bound in \eqref{Eq.prof.Cauchy}.

	Finally on $O_1\times O$ the local bound is less than $4.2$. Off the strip and with $s/2\le\sigma\le2s$, use $s\int_{\sigma\notin I_s}|D_-|^{-2}\dd\sigma\le334$ by \eqref{Eq.prof.offchecks}. The Cauchy-Schwarz inequality in the source and interchange of the integrals give $\sqrt{334\log4}$. Elsewhere \eqref{Eq.prof.gap} and the weight $s^{-1/2}$ give $2\log((\sqrt2+1)/(\sqrt2-1))/0.19$. The sum is less than $45$.
\end{proof}

Put $N_O=M_O+D_0$, $V=|(V_I,V_O)|$, $S_2=|(S_I,S_O)|$, $T_1=|(T_I,T_O)|$ and $T_A^t=T_A^t(0)$ in \eqref{Eq.prof.tcost}. We give the norm bounds for the four terms in \eqref{Eq.prof.Jnormal}. For $b_2$ on $A$ we use $k-H_1 t/2=-\ell+u'+H_1(n(u)-\ell z)/2$. On $B$ and $O$ it is better to write $b_2=t p+H_1(y^2-\Delta^2)/2$. The respective bounds on the three $L^2$ norms of $b_2$ are
\begin{align*}
	b_A&=m_A a\left(\sqrt{1+(0.242\cdot4.68/2)^2}\,R_u a+(1+0.237\cdot4.68/2)L_*\sqrt a\right),\\
	b_B&=m_B(P_I+2.34 V_B)+2.34D_0^2/\sqrt a,\\
	b_O&=N_O P_O/\delta+\tfrac12\{5.65(M_O V_O/\delta+D_0^2/\sqrt\delta)
	+0.012\cdot1.01(M_O^2+D_0^2)/\sqrt\delta\}.
\end{align*}
For $b_A$ use $|H_1 n(u)|\le4.68\cdot0.242|Z_u|$ and the Cauchy-Schwarz inequality. For $b_O$ split $H_1=(L_0+L_1)/v$ as in \eqref{Eq.prof.hgeom}. On $(d,\delta)$ use $m_d=N_O/d$ in place of $m_B$ by \eqref{Eq.prof.beyond} and $\|y\|_{2,(d,\delta)}\le0.242 Z_I$. Thus on that interval the norm is at most
\[b_d=m_d(P_I+2.34\cdot0.242 Z_I)+2.34 D_0^2\sqrt{1/d-1/\delta}.\]
The bound on $\|\mathcal C b_2\|_{2,(0,1.5)}$ is therefore
\[\left|\left(20|(b_A,b_B)|+18 b_O,\ 3.9 b_A+6.3 b_B+18 b_d+45 b_O\right)\right| .\]

For $K_1$ set $G_0=1.5 J_0\cdot0.15 a_1^{3/2}$, a bound on $\|\kappa R'\|_2$. In $B$ use $y-gv-svk=v(u_T-sk)$. Then
\begin{align*}
	\frac{\|t K_1\|_{2,(0,1.5)}}{2\pi}&\le |(A_P,B_P,O_P)|+M_t |(90\times10^{-12},7.79\times10^{-12})|,\\
	A_P&=m_A a(V_A+G_A+0.70 K_A+R_I+G_0),\\
	B_P&=0.70 m_B(U_I+P_I+4.68 V_B)+M_t(R_I+G_0),\\
	O_P&=N_O(V_O+G_O+6K_O+R_O).
\end{align*}
For $K_2$ use $s^2|v'/v|\le3.01$ on $I$ by \eqref{Eq.prof.slow} and $s^2|L_0|\le1.08(2.9+1.5^2)<5.57$ on $O_1$. Together with \eqref{Eq.prof.awaycoef} these give
\begin{align*}
	\|t^2 K_2\|_{2,I}/(2\pi)&\le3.03|(m_A T_A^t,m_B T_B^t)|,\\
	\|t^2 K_2\|_{2,O_1}/(2\pi)&\le5.57\{(M_O+2 D_0)V_O/\delta+D_0^2/\sqrt\delta\}\\
	&\qquad+N_O^2(1.01\cdot8\times10^{-7}/\sqrt\delta+0.012\sqrt{1.5}).
\end{align*}
For the opposite arm put
\[B_j^2=\frac4{0.26^{2j}}+\frac{4^{1-2j}}{(2j-1)0.9^{2j}},\qquad j=1,2,3 .\]
This bounds the integral of $|D_+|^{-2j}$ in either variable. By Minkowski's inequality the last term of \eqref{Eq.prof.Jnormal} costs at most
\[B_1\{T_I V_I+T_O V_O+D_0(\sqrt\delta T_I+T^*/\sqrt\delta)\} +B_2(V^2+4D_0^2)+D_0^2/0.9^2 .\]
For the square in this term use $|y(\sigma)+\Delta|^2/2\le |y(\sigma)|^2+D_0^2$. Beyond $4$ the constant part is integrated using $\|\int_4^\infty\max(s,\sigma)^{-2}\dd\sigma\|_{L^2(\dd s)}=\sqrt{5/6}$. In total the four bounds, in the order $\mathcal C b_2,t K_1,t^2 K_2/2$ and the opposite arm, are at most $10^{-15}$ times
\begin{equation}\label{Eq.prof.Jquad}
	(12.47,3.84,1.39,0.295) .
\end{equation}

\phantomsection\label{Sec.more.profprimitive}

Set
\[\mathcal K_2^2=\sum_\pm\int_0^\infty\int_0^\infty|r_\pm|^2\dd s\dd\sigma,\qquad W(s)=1+\tfrac16\log^+(d/s).\]
For the same arm and $\sigma\in I_s$,
\[|r_-|^2\le(1.193\cdot1.128)^2\int_0^1|S(s+u(\sigma-s))|^2\dd u .\]
Replacing by the average in the $x$ coordinate costs a factor $1.064$. In the variables $x=x(s)$, $w=x(\sigma)-x(s)$ the Jacobian $\lambda(s)\lambda(\sigma)$ is at most $1.064^2$ times the square of $\lambda$ at any intermediate point. Integrate first in $x$ using $\lambda(s)\le s^2/2.9$. The resulting bound for the square root is
\[K_l=\sqrt{0.32}\cdot1.193\cdot1.128\cdot1.064^{3/2}U_S/\sqrt{2.9}.\]
In the remaining region on the same arm we have
\begin{equation}\label{Eq.prof.Joff}
	\int_{\sigma\notin I_s}|D_-|^{-2}\dd\sigma
	\le\begin{cases}
		435W(s)/s&0<s<\delta,\\
		28000&s\ge\delta .
	\end{cases}
\end{equation}
Indeed for $s<0.0054$ use \eqref{Eq.prof.square} on $s/2\le\sigma\le5s/4$. For the two other pieces the bounds after multiplication by $s$ are $0.5/(0.232\cdot0.1135)$ and $4/0.17^2$, by integrating the upper bounds from $|D_-|\ge0.232s-0.237\sigma$ and $|D_-|\ge0.17(\sigma-s)$. On $0.0054\le s\le4$ use $2\pi\cdot10.3(2.9+s^2)/s$ by \eqref{Eq.prof.offchecks}. For $s>4$ we have $|s-\sigma|\ge0.09$, and the global chord bound suffices.

If $s,\sigma\in I$ use the difference $t(s)-t(\sigma)$ and symmetry. The bound on the square root is
\begin{align*}
	K_0&=2\sqrt{435}\left|\left(0.242R_u a^{3/2}\sqrt{W(a)}+
	L_z a\sqrt{(W(a)+1/12)/2},T_B^t\sqrt{W(a)/a}\right)\right|.
\end{align*}
Here we estimated $\|\sqrt{W/s}\,t\|_{2,I}$ using the monotonicity of $s^{3/2}\sqrt{W(s)}$ on $A$ and integrating the term $|\ell z|$ directly. When $\max(s,\sigma)\ge\delta$, use $y(s)-y(\sigma)$ and $|D_-|\ge0.137\sigma$ if $s\in A$, $\sigma\ge\delta$. The bound is
\[K_1'=2\left|\left(\frac{V_A}{0.137\sqrt\delta},V_B\sqrt{435 W(a)/a},\sqrt{28000}\, V_O\right)\right|.\]
For the opposite arm use $B_1^2\le61$. Thus $\mathcal K_2\le |(K_l,K_0,K_1',2\sqrt{61}V)|<1.25\times10^{-7}$.

By the Cauchy-Schwarz inequality the terms in $\Phi_3$ containing $D_1,D_2$ have total norm at most
\[\theta^{-1}(\epsilon T_1/2+T_2)\sqrt2\,\mathcal K_2.\]
Put $E(r)=\log(1+r)-r+r^2/2$. Then $|E(r)|\le\epsilon|r|^2/(3\theta)$. On the opposite arm the row and column bounds give
\[\left\|\int |r_+|^2\dd\sigma\right\|_2\le4\cdot61 M_y V .\] For the same arm, $\sigma<s/2$, define
	\begin{align*}
		T&=|(T_A^t(1),T_B^t/a,V_O/\delta+D_0/\sqrt\delta)|,\\
		T_{3/2}&=T_A^t(1)T_A^t(1/2)+(T_B^t)^2/a^{3/2}
		+(V_O/\delta^{3/4}+\sqrt2 D_0/\delta^{1/4})^2 .
	\end{align*}
	Here $T_A^t(j)$ denotes the function in \eqref{Eq.prof.tcost}. By that equation $T$ bounds $\|t/s\|_2$ and $T_{3/2}$ bounds $\int |t|^2\dd s/s^{3/2}$. Using $|D_-|\ge0.085s$ we have
	\[\left\|\int_0^{s/2}|r_-|^2\dd\sigma\right\|_2 \le R_l=\frac2{0.085^2}(M_t T/2+T_{3/2}/\sqrt{24}).\]
	Indeed $\|s^{-2}\bm1_{s>2\sigma}\|_{L^2(\dd s)}=1/(\sqrt{24}\sigma^{3/2})$.

	For $\sigma\ge s/2$ set $G_3(r)=(1+r)\log(1+r)-r-r^2/2$. Then $|G_3(r)|\le|r|^3/(6\theta)$ and on the same arm
	\[E(r)=-\partial_\sigma\left(\frac{D_- G_3(r)}{v(\sigma)}\right) -S(\sigma)(\log(1+r)-r)-D_- G_3(r) H_1(\sigma).\]
	This follows by $\partial_\sigma r=v(\sigma)(r-S(\sigma))/D_-$. The boundary values at the diagonal and at infinity vanish. At $\sigma=s/2$ use $|1/v(\sigma)|\le9s$ by \eqref{Eq.prof.refbd} and \eqref{Eq.prof.hgeom}. Divided by $\epsilon/(6\theta)$ the resulting norm is at most $R_b=2M_t(1+\sqrt2)V\cdot9/0.085$. For the last term above put
	\[T_\infty=\max\{m_A\sqrt a,\sqrt{m_B M_t},N_O/\sqrt\delta\}\ge\sup |t|/\sqrt s.\]
	Then
	\[\sup_s\left(\int_{s/2}^\infty|(t(s)-t(\sigma))H_1(\sigma)|^2\dd\sigma\right)^{1/2} \le R_H=5.65(T+\sqrt2 T_\infty)+0.012\cdot1.01\cdot2 M_t/\sqrt\delta .\]
	In this estimate we take $L_1=0$ on $I$, permissible by the pointwise bounds there, and split $H_1=(L_0+L_1)/v$ on $O$. Leaving one factor $r$ for the Cauchy-Schwarz inequality in each integral gives
	\[\left\|\sum_\pm\int E(r)\dd\sigma\right\|_2 \le\frac\epsilon\theta\left\{\frac{4\cdot61 M_y V+R_l}3+\frac{R_b}6+\mathcal K_2(S_2/2+R_H/6)\right\}.\]
	Thus the two bounds for $\Phi_3$ are at most $0.0015\times10^{-15}$ and $0.0033\times10^{-15}$.

	On $s\ge1.5$ we estimate $\Phi_2+\Phi_3$ directly. For $\sigma\in I_s$, \eqref{Eq.prof.beyondlocal} gives $|r_-|\le1.4\times10^{-6}$. Since $|I_s|<0.35$, the $L^2$ norm of the integral of $|r_-|^2$ over $I_s$ is at most $A_l=1.4\times10^{-6}\sqrt{0.35}K_l$. On the complement, the row and column integrals of $|D_-|^{-2}$, including also the whole opposite arm with $|D_+|^{-2}$, are at most $1450$. For $\sigma\ge0.75$, $|x(s)-x(\sigma)|\ge0.16$ implies $|s-\sigma|\ge0.044$ since $s\ge1.5$. Thus the bound is $2/(0.19^2\cdot0.044)+1/(0.17^2\cdot0.75)+61$. This gives
	\[\|\Phi_2+\Phi_3\|_{2,(1.5,\infty)} \le\frac1\theta\left\{\frac{A_l+4\cdot1450 M_y V}2+ \sqrt2(T_1+T_2)|(K_l,2\sqrt{1450} V)|\right\}<2.45\times10^{-15}.\]

	For $\Psi$ use $\int D_2=0$. On the same arm subtract $\log(0.237(\delta+a_1))$ for $s<\delta$ and $\log|X(s)-c_X|$ otherwise. The respective bounds for the differences are $C+\log(\delta/|s-\sigma|)$ and $2\cdot0.237a_1/(0.204s)$, where $C=\log(0.237(\delta+a_1)/(0.17\delta))$. Indeed $-\log(1-x)\le2x$ for $0\le x\le0.745$. On the other arm subtract $\log|X(s)+c_X|$. Hence
	\begin{align*}
		\|\Psi\|_2&\le2.4L_*^2 a_1\left\{\sqrt{2\delta(C^2+2C+2)+\frac{4\cdot0.237^2 a_1^2}{0.204^2\delta}}
		+1.01\cdot0.237a_1 B_1\right\}\\
		&<1.46\times10^{-15}.
	\end{align*}

	For the last term in \eqref{Eq.prof.Jidentity} use $\|\mathcal H_0 b\|_2\le\int|b|\dd s/\sqrt s$. On $A$ take $|y|\le D_0+m_A s$ and $|S|\le L_*+1.53\sqrt{|u'|^2+Z_u^2}$. As before split $O$ at $4$. We get
	\begin{align*}
		\|\mathcal H_0(s y'\ol y)\|_2
		&\le B_y=0.70\{m_A a S_A/\sqrt2+D_0(2L_*\sqrt a+1.53R_u a/\sqrt2)\}\\
		&\quad+0.70 S_B V_B/\sqrt a+6 S_O V_O/\sqrt\delta+1.001 S^* V_O .
	\end{align*}
	With the additional reference check $\|R\|_{2,(0.0048,\delta)}\le1.483\times10^{-12}$, \eqref{Eq.prof.Rmom} gives
	\begin{align*}
		\|\mathcal H_0(s y' R)\|_2
		&\le B_R=0.70 S_2\sqrt{(1.8\times10^{-9})^2/12.5+(1.483\times10^{-12})^2/0.0048}\\
		&\quad+6 S_O R_O/\sqrt\delta+1.001 S^* R_O .
	\end{align*}
	Finally integrate by parts in $\mathcal H_0(sv\kappa R')$. On the support of $\kappa$, $|v\kappa|\le1.05 J_0$ and
	\[s^2|(v\kappa)'|\le J_1=0.70\{1.01 L_* a_1+(5.2+1.5\cdot2.1/0.67)J_0\}.\]
	By Hardy's inequality
	\[\|\mathcal H_0(sv\kappa R')\|_2 \le B_G=3\cdot1.05 J_0 R_I+2J_1\cdot1.8\times10^{-9}/\sqrt{0.0048\cdot11.5}.\]
	Thus $2\pi(B_y+B_R+B_G)<5.78\times10^{-15}$. Using \eqref{Eq.prof.Jquad} we obtain
	\[10^{15}\|J^\circ\|_2 \le\sqrt{18^2+2.45^2}+1.46+5.78<26.917 .\]
	This proves the primitive estimate in (D).
\phantomsection\label{Sec.prof.disk}

There is a difficulty in using Schur's test directly with the absolute values of the kernels in \eqref{Eq.prof.G}. Two different coils with the same polar angle can be very close to each other. In this section we retain the cancellation in one of the kernels by using the $L^2$ isometry of the Beurling transform. The argument leaves out the local part $|x(s)-x(\sigma)|<0.16$, where the usual one-dimensional estimates will suffice.

\begin{lemma}\label{Lem.prof.disk}
	Put $J_b=(0,b)$, $b=0.025,0.05$. Suppose that $|y(s)-y(\sigma)|\le\alpha|X(s)-X(\sigma)|$ on $J_b$, $0\le\alpha<1$. Then the operator $\mathcal T$ on $L^2(J_b)$ with kernel
	\[\bm1_{\sigma\notin I_s}\frac{\sqrt{s\sigma}}{(X(s)+y(s)-X(\sigma)-y(\sigma))^2}\]
	has norm at most $38/(1-\alpha)^2,48/(1-\alpha)^2$, respectively. If $\alpha\le0.001$, one can use $34,43$, respectively.
\end{lemma}

\begin{proof}
	Let $D=|X(s)-X(\sigma)|$ and use the constants
	\[
		\begin{array}{|c|c|c|c|c|}\hline
b&\rho&f&c_-&c_+\\ \hline
0.025&0.186&1.0014&0.628&0.717\\ \hline
0.05&0.150&1.0028&0.628&0.718\\ \hline
\end{array}
	\]
	We claim that
	\begin{align}
		f^{-1}\le\sigma/s\le f,\qquad c_-|\sigma-s|/s\le D&\le c_+|\sigma-s|/s\qquad (\sigma\in I_s),\notag\\
		D&\ge\rho(s^2+\sigma^2)\qquad(\sigma\notin I_s).\label{Eq.prof.diskgeo}
	\end{align}
	For the first line, take $s<\sigma$. Then $\sigma/s-1\le0.16\sigma/2.9$, $|\phi(s)-\phi(\sigma)|\le(0.715/0.225)\cdot0.16/2.9<0.176$ by \eqref{Eq.prof.awaygeo}. Project the tangent onto the direction with angle $(\phi(s)+\phi(\sigma))/2-\pi/2$. The cosine of the angle with this direction is at least $\cos(0.088+0.08)$. Integration of $|v|$ gives the first assertion for either order of the arguments.

	For the second line suppose again that $s<\sigma$. Write $t=\sigma/s$. For $t>t_0$, where $t_0=1.06,1.12$, respectively, use $D\ge0.19(\sigma-s)$ and $0.19(1-1/t_0)>2\rho b$. Otherwise, if $D<\rho(s^2+\sigma^2)$, writing $\vartheta=\phi(s)-\phi(\sigma)$ gives
	\[2|\sin(\vartheta/2)|\le\frac D{0.225\sqrt{s\sigma}} <2\rho b/0.225 .\]
	Here we used $t^{1/2}+t^{-3/2}\le2$ on $[1,t_0]$. Since $\vartheta\ge2.60\cdot0.16/(2.9+b^2)>0.14$, we have $\vartheta\ge2\pi-h$, $h=0.043,0.068$, respectively. Then
	\[D\ge0.19s\sigma\frac{2\pi-h}{0.715/0.225}>\rho(t_0+1/t_0)s\sigma ,\]
	a contradiction.

	Put $\theta_0=1-\alpha$, $r_s=\theta_0\rho s^2$ and let $U_s$ be the disk of radius $r_s$ centered at $Y_s=X(s)+y(s)$. With $\dd A$ the area measure on $\C$, define
	\[\mathcal D F(z)=\int_{J_b}\sqrt s F(s)\frac{\bm1_{U_s}(z)}{\pi r_s^2}\dd s,\qquad \mathcal B G(z)=\pv\int_{\C}\frac{G(w)}{(z-w)^2}\dd A(w).\]
	For fixed $z$ the set of $s$ such that $z\in U_s$, if nonempty, is contained in $[m/f,m]$ where $m$ is its supremum, by \eqref{Eq.prof.diskgeo}. Its diameter is at most $2\rho m^3/c_-$, since any two centers have distance at most $2\theta_0\rho m^2$. It follows that
	\[\int s\,\frac{\bm1_{U_s}(z)}{r_s^2}\dd s\le\frac{2 f^3}{c_-\rho\theta_0^2}=\frac{A_*}{\theta_0^2},\qquad \|\mathcal D\|^2\le\frac{A_*}{\pi\theta_0^2}.\]
	The second inequality follows by the Cauchy-Schwarz inequality and integration in $z$. Also $\|\mathcal B G\|_2=\pi\|G\|_2$ by the Fourier multiplier of $-\pi\partial_z\partial_{\bar z}^{-1}$.

	The kernel of $\mathcal D^*\mathcal B\mathcal D$ is $\sqrt{s\sigma}\,H(s,\sigma)$ with
	\[H(s,\sigma)=\frac1{\pi r_s^2}\int_{U_s\setminus U_\sigma}\frac{\dd A(z)}{(z-Y_\sigma)^2} .\]
	Indeed $\int_{|w|<r}(z-w)^{-1}\dd A(w)$ equals $\pi\bar z$ inside the disk and $\pi r^2/z$ outside, and is continuous. Apply $-\partial_z$ and first use the formula with inputs supported on a compact subinterval of $J_b$ so that $\mathcal D$ is an integral with values in $L^2(\C)$. When the disks are disjoint, including the case of external tangency, $H=(Y_s-Y_\sigma)^{-2}$ by the mean value property. Also $H(s,\sigma)=H(\sigma,s)$ by the evenness of the kernel of $\mathcal B$.

	Write $d_1=|Y_s-Y_\sigma|$. Any circle centered at $Y_\sigma$ intersects $U_s$ in at most one arc. The integral of $\e^{-2\ii\varphi}$ over this arc in the angular variable has modulus at most one. Therefore
	\[|H(s,\sigma)|\le\frac1{\pi r_s^2}\log^+\frac{d_1+r_s}{r_\sigma}.\]
	One can also use $\log3/(\pi\min(r_s,r_\sigma)^2)$. In fact for $d_1\le2\max(r_s,r_\sigma)$ take the larger radius as $r_\sigma$, and otherwise use the formula for disjoint disks.

	It remains to estimate the kernel on $\sigma\in I_s$. Put $u=|s-\sigma|/(\rho s^3)$, $u_*=2 f^2/c_-$. On $u\le u_*$ the preceding bounds give
	\[|H|\le\frac{f^4}{\pi r_s^2}\min\big\{\log3,\log(f^2(1+W u))\big\},\qquad W=\frac{1+\alpha}{1-\alpha}c_+ .\]
	On $u>u_*$ the disks are disjoint by the lower bound in \eqref{Eq.prof.diskgeo} and we use $1/(r_s c_- u)^2$. Multiplying by $\sqrt{s\sigma}\le\sqrt f s$ and integrating on both sides gives the same Schur bound for rows and columns. Subtracting this local operator from $\mathcal D^*\mathcal B\mathcal D$ proves
	\[\|\mathcal T\|\le\frac1{\theta_0^2}\left[A_*+\frac{2\sqrt f}{\rho} \left(\frac{f^4}{\pi}\int_0^{u_*}\min\big\{\log3,\log(f^2(1+W u))\big\}\dd u+ \frac1{2c_-f^2}\right)\right].\]
	For the first bounds use $\log3$. For the others use the second logarithm with $\alpha=0.001$, whose integral is $(b_1\log(b_1 f^2)-b_1-\log f^2+1)/W$, $b_1=1+W u_*$. The bounds for $(1-\alpha)^2\|\mathcal T\|$ in the first case are $37.822$ and $47.104$. In the second case we obtain $33.666$ and $41.969$ for $\|\mathcal T\|$ itself. This proves the lemma by density.
\end{proof}

We state two consequences of the lemma. Write $\mathcal T_l$ for the operator associated with $X+ly$. For $b=0.025$ and $\alpha=\epsilon$ the operator depends holomorphically on $l$ for $|l|\epsilon<1$. Indeed, one can pair with compactly supported functions and use the locally uniform bounds in Lemma~\ref{Lem.prof.disk}. Applying Cauchy's formula on the circle of radius $\theta/(3\epsilon)$ gives
\begin{equation}\label{Eq.prof.diskdiff}
	\|\partial_l\mathcal T_l\|\le38\cdot6.75\epsilon/\theta^3,\qquad 0\le l\le1 .
\end{equation}
Secondly, multiplication of a kernel by $\xi(s,\sigma)(s/\sigma)^j$ where $\xi=\min(1,4\sigma^2/s^2)$, $0<j<2$, increases its operator norm by a factor of at most
\begin{equation}\label{Eq.prof.mult}
	B(j)=2^j/\sqrt{j(2-j)} .
\end{equation}
In fact in the variable $\log(s/\sigma)$ the Fourier transform of this multiplier is
\[2^{j-\ii\omega}\left(\frac1{j-\ii\omega}+\frac1{2-j+\ii\omega}\right) .\]
Its $L^1$ norm divided by $2\pi$ is bounded by $B(j)$ by the Cauchy-Schwarz inequality after taking a common denominator. The functions $s^{\ii\omega},\sigma^{-\ii\omega}$ have modulus one.

\subsection{The local principal value and the weak derivative}

\phantomsection\label{Sec.prof.small}

We prove the bounds for $N_{1:3}(\mathcal G)$. The identity \eqref{Eq.prof.G} reads
\begin{align}
	\mathcal G&=\kappa R'+\ol{v\left(sD_2-g_2+\frac{k_2(sm-g-g_2)}{1+m}\right)}-c_0 N,\label{Eq.prof.Nfull}\\
	N&=\pv\int_0^\infty\sum_\pm\left(\frac{r_\pm(r_\pm-m(\sigma))}{D_\pm(1+r_\pm)}+\frac{D_2(\sigma)}{D_\pm}\right)\dd\sigma.\notag
\end{align}
Recall the notation of Subsection~\ref{Sec.prof.norm}. For use below write
\[T_i=T_I+T_2,\quad T=|(T_i,T_O)|,\quad V=|(V_I,V_O)|,\quad P_* = |(P_I,P_O)|+a_1 T_2 .\]
Here $T_i,T$ bound the norms of $m$ on $I$ and $(0,\infty)$, respectively, and $P_*$ bounds $\|s(p-D_2)\|_2$.

Consider the first term in $N$ on the same arm, with source $0<\sigma<Q$. We take $Q=0.013,0.016,0.05$ for $s\mathcal G$ on $I$, $\mathcal G$ on $I$, $s\mathcal G$ on $J$, respectively. Write $D=D_-$, $r=r_-$ and $G_0(r)=r-\log(1+r)$. Thus $|G_0(r)|\le |r|^2/(2\theta)$. We have
\[\partial_\sigma r=v_\sigma(r-S_\sigma)/D,\qquad \frac{r(r-m_\sigma)}{D(1+r)}=\frac{r k_{2,\sigma}}{D(1+r)}+\frac{\partial_\sigma G_0(r)}{v_\sigma}.\]
Here and below $k_{2,\sigma}=k_2(\sigma)$. For both weighted estimates we use $\xi$ of \eqref{Eq.prof.mult}. For the unweighted estimate take $\xi=\min(1,4\sigma^2/s^2,4s^2/\sigma^2)$. The integral becomes
\begin{align}
	&\pv\int_0^Q\xi\left(\frac{r k_{2,\sigma}}{D(1+r)}+H_1(\sigma)G_0(r)\right)\dd\sigma+
	\frac{\xi(s,Q)G_0(r(s,Q))}{v_Q}\notag\\
	&\qquad+\int_0^Q\left((1-\xi)\frac{r(r-m_\sigma)}{D(1+r)}
	-\frac{\partial_\sigma\xi}{v_\sigma}G_0(r)\right)\dd\sigma.\label{Eq.prof.parts}
\end{align}
In fact $1/v_\sigma=O(\sigma)$ at zero and $G_0(r)$ has the same limit $G_0(S_s)$ on both sides of $s$. The local $H^2$ regularity suffices to take the principal values on compact subintervals, as in \eqref{Eq.prof.G}.

We begin with the integral in the first line off the strip $\sigma\in I_s$. Set $D_l=D+l(t_s-t_\sigma)$. We use
\begin{equation}\label{Eq.prof.Dl}
	\frac{r}{D(1+r)}=(t_s-t_\sigma)\int_0^1\frac{\dd l}{D_l^2},\qquad G_0(r)=(t_s-t_\sigma)^2\int_0^1\frac{1-l}{D_l^2}\dd l .
\end{equation}
Substituting $k_2=p+H_1 y-D_2$ and multiplying by $s$, we get
\begin{align}
	s\int_0^1\int_{(0,Q)\setminus I_s}\frac{\xi}{D_l^2}
	\bigg\{&(t_s-t_\sigma)(p-D_2)_\sigma+\frac12 H_1(\sigma)(y_s^2-y_\sigma^2)\notag\\
	&+\left(\frac12-l\right)H_1(\sigma)(t_s-t_\sigma)^2\bigg\}\dd\sigma\dd l .\label{Eq.prof.mix}
\end{align}
The usefulness of this formula is that the mixed term in the square has coefficient with zero integral in $l$.

For $s\in I$, $Q=0.013$, put $m_o=(M_O+D_0)/\delta$, $m_*=\max(m_I,m_o)$ and
\begin{align*}
	T_x&=|(T_A^t(0),T_B^t)|,\qquad w=0.012 Q^{3/2}/0.64,\\
	W_0&=\sqrt{4.68^2\delta+5.65^2(Q-\delta)}+w,\\
	W_r&=\sqrt{2(4.68^2\sqrt\delta+5.65^2(\sqrt Q-\sqrt\delta))}+w/Q^{1/4},\\
	W_t&=|(4.68 T_x,5.65(V_O+D_0\sqrt{Q-\delta}))|+w M_t,\\
	W_+&=|(4.68(V_I+D_0\sqrt\delta),5.65(V_O+D_0\sqrt{Q-\delta}))|+w(M_y+D_0).
\end{align*}
These bound the $L^2(0,Q)$ norms of $sH_1,s^{3/4}H_1,sH_1 t,sH_1(y+\Delta)$, respectively, by \eqref{Eq.prof.hgeom}. For instance $w$ bounds $\|sL_1/v\|_{2,(0,Q)}$ by $|1/v|\le s/0.64$. The first two terms of \eqref{Eq.prof.mix} are bounded in norm by
\begin{align}
	A_m=34\{m_* (B(3/2)+B(1/2))P_*+
	(B(5/4)M_r W_r+B(1/2)m_* W_+)/2\} .\label{Eq.prof.Amix}
\end{align}
Indeed, factor out the kernel of $\mathcal T_l$. The remaining terms, apart from $\xi$, are
\begin{align*}
	&(s/\sigma)^{3/2}\frac{t_s}s\,\sigma(p-D_2)_\sigma
	-(s/\sigma)^{1/2}t_\sigma(p-D_2)_\sigma ,\\
	&\frac12\left((s/\sigma)^{5/4}\frac{y_s^2-\Delta^2}{s^{3/4}}\sigma^{3/4}H_1(\sigma)
	-(s/\sigma)^{1/2}\frac{t_\sigma}\sigma\,\sigma H_1(\sigma)(y_\sigma+\Delta)\right).
\end{align*}
Apply \eqref{Eq.prof.mult} and the first bound for small $\alpha$ in Lemma~\ref{Lem.prof.disk}. For the last term subtract $\mathcal T_{1/2}$, apply \eqref{Eq.prof.diskdiff} and use $\int_0^1(l-1/2)^2\dd l=1/12$. The three terms of $(t_s-t_\sigma)^2$ then give the bound
\[A_h=\frac{38\cdot6.75\epsilon}{12\theta^3}m_* \{B(3/2)(M_t W_0+2 W_t)+B(1/2)W_t\}.\]

For $s\in J$, $Q=0.05$, use instead
\[W_0=5.65\sqrt Q+w,\quad W_t=W_+=5.65(V+D_0\sqrt Q)+w(M_y+D_0), \quad R_o=M_O+D_0 .\]
Here we can use $m_o$ at the target and $|y_s^2-\Delta^2|/s\le m_o R_o$. In \eqref{Eq.prof.Amix} this replaces the exponent $5/4$ by $3/2$. With the second constants of Lemma~\ref{Lem.prof.disk} we obtain
\begin{align*}
	A_m&=43\{(B(3/2)m_o+B(1/2)m_*)P_*+
	(B(3/2)m_o R_o W_0+B(1/2)m_* W_t)/2\},\\
	A_h&=\frac{48\cdot6.75\epsilon}{12\theta^3}
	\{B(3/2)m_o(R_o W_0+2 W_t)+B(1/2)m_*W_t\}.
\end{align*}

Finally consider $s\in I$, $Q=0.016$, without the weight $s$. With the corresponding $\xi$ the multiplier $\xi(s,\sigma)(s/\sigma)^{\pm j}$ has norm at most
\[C(j)=B(j)+2^{-j}/\sqrt{j(2+j)} .\]
For the positive exponent we need only subtract $\bm1_{u<-\log2}\e^{ju}(1-4\e^{2u})$ from the earlier multiplier in $u=\log(s/\sigma)$. Its Fourier transform is bounded in $L^1$ by $2\pi$ times the second term by the same calculation. Use \eqref{Eq.prof.Dl} without expanding $k_2$. Since
\[\frac{t_s-t_\sigma}{\sqrt{s\sigma}}=(s/\sigma)^{1/2}\frac{t_s}s-(\sigma/s)^{1/2}\frac{t_\sigma}\sigma,\]
we can use $A_h=0$ and
\[A_m=34\{2 C(1/2)m_* K_2^*+m_*^2 W_0(C(3/2)+3C(1/2))/2\}, \qquad K_2^*=|(K_A,K_B,K_O)|+T_2 .\]
Here $W_0$ is the first formula with $Q=0.016$. The last two coefficients follow by multiplying the preceding difference by $(t_s-t_\sigma)/\sigma$.

Denote by $A_l$ the bound for the second line in \eqref{Eq.prof.parts} with the corresponding weight. First take $s\in I$, $Q=0.013$. Writing $u=\sigma/s$ we need only consider $0<u<1/2$. Let $m_c(s)$ be the function with value $m_i$ on the $i$-th interval of \eqref{Eq.prof.cellcost}, and put
\[M(s,u)=m_c(s)+u m_c(su),\qquad b(u)=0.232-0.237u,\qquad W(u)=1-4u^2 .\]
Thus $|D|\ge sb(u)$, $|r|\le M(s,u)/b(u)$ and $|\partial_\sigma\xi/v_\sigma|\le8u^2/0.67$. The terms not involving $m(\sigma)$ after multiplication by $s$ are bounded by $B_t(s)/\theta$, where
\begin{align*}
	B_t(s)&=s\int_0^{1/2}\frac{M(s,u)^2}{b(u)^2}
	\left(\frac{W(u)}{b(u)}+\frac{4u^2s}{0.67}\right)\dd u,\\
	B_d^2&=\int_I\int_0^{1/2}s\left(\frac{W(u)M(s,u)}{b(u)^2}\right)^2\dd u\dd s.
\end{align*}
For the remaining kernel the square integral is bounded by $B_d^2/\theta^2$ since $\dd\sigma\dd s=s\dd u\dd s$. This gives $A_l=(\|B_t\|_{2,I}+B_d T_i)/\theta$. To evaluate the integrals group the $500$ intervals into consecutive groups of five and use the largest value in each group. Use rectangles of sides $1/100$ in $s/\delta,u$. On rectangle $(j,k)$ numbered from zero take the maximum for $m_c(su)$ over the groups from $\lfloor jk/100\rfloor$ to $\lfloor(j+1)(k+1)/100\rfloor$. Taking the larger endpoint value of each remaining positive factor gives
\[10^{15}(\|B_t\|_{2,I},B_d T_i)\le(13.72,13.65).\]

For $s\in J$, $Q=0.05$, use $|D|\ge b_0 s$, $b_0=0.1025$, and $|\partial_\sigma\xi|\,|D|/(2|v_\sigma|)\le0.02$ on $\sigma<s/2$. The latter follows from $|D|\le0.245(s+\sigma)$ and $|\partial_\sigma\xi|/|v_\sigma|\le2/0.64$. Since
\[\int_0^{s/2}(|y_s|+|y_\sigma|)^2\dd\sigma\le s|y_s|^2/2+\sqrt{2s}|y_s|V+V^2 ,\]
using the Cauchy-Schwarz inequality for the term containing $m(\sigma)$ gives
\[A_l=\frac{1.02}{\theta b_0^3} \left(\frac{M_O V_O}{2\delta}+\frac{\sqrt2 V_O V}{\delta^{3/2}}+\frac{V^2}{\sqrt3\delta^{3/2}}\right) +\frac T{\theta b_0^2}\left(\frac{V_O}{\sqrt{2\delta}}+\frac V{\sqrt\delta}\right).\]

In the unweighted case use $u=\sigma/s$ for $\sigma<s/2$ and $u=s/\sigma$ for $\sigma>2s$. The respective parameters are
\[
	(R,g_0,b(u),U(u),T')=
	\begin{cases}
		(\delta,0.67,0.232-0.237u,1,T_i),\\
		(Q,0.64,0.225-0.237u,u^{-1/2},T).
	\end{cases}
\]
Use for $A_l$ the sum of the two integrals
\[\frac1\theta\int_0^{1/2}\left\{ m_*^2\sqrt R\frac{(1+u)^2}{b(u)^2}\left(\frac{W(u)}{b(u)}+\frac{4u^2R}{g_0}\right)U(u) +m_* T'\frac{(1+u)W(u)}{b(u)^2\sqrt u}\right\}\dd u.\]
Indeed $|D|\ge b(u)\max(s,\sigma)$, $|r|\le m_*(1+u)/b(u)$, $|\partial_\sigma\xi|=8u^2/\sigma$. In the second case $\dd\sigma/\sigma=-\dd u/u$, $s<uQ$ and $\|m(s/u)\|_2\le\sqrt u T$. The integral bounds use $1000$ equal intervals after setting $u=x^2$ and taking upper endpoint bounds for each increasing factor and lower endpoint values for each decreasing factor.

\phantomsection\label{Sec.more.profsmall}

Let $s<b$ on the target interval. Use two sets of parameters, for $I$ and $J$, respectively. In both cases put $b'=fb$ and take $c_-=0.628$ and the corresponding $f,c_+$ in the proof of Lemma~\ref{Lem.prof.disk}. Other parameters are
\begin{align*}
	&(b,e,U,P,L,V')\\
	&\quad=\begin{cases}
		(\delta,\epsilon,U_S,P_k,35\times10^{-6}+m_1,V_I'),\\
		(0.025,36\times10^{-6},U_b,P_b,51\times10^{-6},V_J'),
	\end{cases}\\
	m_1&=46\times10^{-6}+2.4 L_*^2,\quad
	U_b=|(1.53 E_I,S^*)|,\qquad P_b=|(1.53 E_I,K^*)|,\\
	V_I'&=1.3\times10^{-7}+1.08 U_S+0.012\epsilon (b')^{5/2}/2.9,\\
	V_J'&=7.5\times10^{-8}+1.08 U_b+0.012\cdot1.5\cdot4.7\times10^{-9}\sqrt{0.294}.
\end{align*}
On all the intervening intervals, $e,L$ bound $|r|,|k_2|$, respectively, and $U,P,V'$ bound the norms of $s S,s k_2,s\lambda S'$. For $J$ the source can lie in $(d,\delta)$ where $\chi=0$. Thus we add in quadrature the contribution $1.53 E_I$ as in \eqref{Eq.prof.Tcost}. For $V'$ use $S'=y''/v-(L_0+L_1)S$, \eqref{Eq.prof.hgeom} and $\|\sqrt s L_1\|_2\le0.012$. For $J$ one uses also \eqref{Eq.prof.beyond} and \eqref{Eq.prof.beyondsecond}.

Fix $h=x(\sigma)-x(s)$, $|h|<0.16$. Then $\dd\sigma/\dd s=\lambda(\sigma)/\lambda(s)\in[f^{-2},f^2]$. We have
\begin{align}
	\|s r\|_{L^2(\dd s)}&\le (c_+/c_-) f^2 U,\quad
	\|s(r-S_s)\|_{L^2(\dd s)}\le(c_+/c_-) f^2 |h| V',\notag\\
	\|s k_{2,\sigma}\|_{L^2(\dd s)}&\le f^2 P .\label{Eq.prof.move}
\end{align}
For the first estimate integrate $vS$ on the interval from $s$ to $\sigma$ using $s+\nu(\sigma-s)$, $0<\nu<1$, whose derivative in $s$ lies in the same range. The second follows by subtracting $S_s$ in this integral, integrating $\lambda S'$ in the $x$ variable and extending the integral in absolute value to the full interval of length $|h|$. For the last estimate change from $s$ to $\sigma$ directly.

Put $\theta'=1-e$ and $\mathcal L(a,b)=a(1+\log^+(0.16 b/a))$, with value zero at $a=0$. The bound for the local part in the weighted cases is $A_c=A_1+A_2+A_3$, where
\begin{align*}
	A_1&=\frac{2 f^2 b}{c_-}\mathcal L\left(\frac{2e f^2 P}{\theta'},\frac{c_+ f^2 L V'}{c_-(\theta')^2}\right),\\
	A_2&=\frac{e b'}{\theta'}\left(\frac{4.2}{0.64}+\frac{0.32 f b'}{2.9c_-}\right)P,\\
	A_3&=\frac{0.32 e b'\cdot5.65 c_+ f^2}{5.8c_-\theta'}U+
	\frac{0.32 e^2 b\cdot0.012 (b')^{5/2} f}{5.8\cdot0.64\theta'} .
\end{align*}
For the unweighted case take the sum divided by $b$.

To prove this, subtract $S_s/(1+S_s)$ from $r/(1+r)$. By \eqref{Eq.prof.move} the norm of the difference times $s k_{2,\sigma}$ is at most the minimum of the first argument of $\mathcal L$ and $|h|$ times the second. Since $\lambda(\sigma)|h|/|D|\le f^2 s/c_-$, integration in $h$ gives $A_1$ for the weighted estimate and $A_1/b$ for the unweighted estimate. For the term with $S_s/(1+S_s)$ replace $s k_{2,\sigma}$ by $\sigma k_{2,\sigma}$. The main kernel has norm at most $4.2 b'/0.64$ by \eqref{Eq.prof.Cnear}. The error kernel $|(s-\sigma)/(\sigma D)|$ is at most $f/c_-$, and the row and column lengths are at most $0.32(b')^2/2.9$. This gives $A_2$. For the unweighted estimate leave $1/(s v_s)$ outside the main kernel, bounded by $1/0.64$. For the error kernel divided by $s$ use $|s-\sigma|/(\sigma s|D|)\le1/(c_-\sigma)$ and $\sigma\in[s/f,fs]$, with row lengths bounded by $0.32 f^2s^2/2.9$ and column lengths by $0.32 f^2\sigma^2/2.9$. For the row estimate one can also integrate $\lambda(\sigma)/\sigma\le b'/2.9$ in $h$. Both estimates are covered by $A_2/b$.

For $H_1 G_0(r)$ use $|G_0(r)|\le e|r|/(2\theta')$. The part with $L_0/v$ is bounded by the first term of $A_3$ using $\lambda(\sigma)|L_0/v|\le5.65\sigma/2.9$ and \eqref{Eq.prof.move}. Without the weight use $\sigma\le f s$. For $L_1/v$ use $|r|\le e$, $\lambda(\sigma)/|v_\sigma|\le\sigma^3/(2.9\cdot0.64)$ and $\|\sqrt{\sigma} L_1(\sigma)\|_{L^2(\dd s)}\le0.012 f$. This gives the last term, with division by $b$ in the unweighted case.

Let $w(s)$ be the weight, $W$ its norm on the target interval, and $V_w$ an upper bound for $\|wy\|_2$ on this interval. Use $M$ for the corresponding bound on $|y|$. With $b$ as above we may take
\[
	(W,V_w,M,\alpha)=
	\begin{cases}
		(\delta^{3/2}/\sqrt3,\delta V_I,M_y,0.237)&(I,\ w=s),\\
		(\sqrt\delta,V_I,M_y,0.237)&(I,\ w=1),\\
		(b^{3/2}/\sqrt3,b V_O,M_O,0.245)&(J,\ w=s).
	\end{cases}
\]
Here $|z(s)|\le\alpha s$. The endpoint term of \eqref{Eq.prof.parts} has bound
\[A_e=\frac{W Q}{2\cdot0.64\theta}\left(\frac{M+M_O}{0.225 Q-\alpha b}\right)^2.\]
For the same arm with $\sigma\ge Q$ use $|D_-|\ge\nu+0.204(\sigma-Q)$, $\nu=0.204Q-\alpha b$. For the opposite arm with arbitrary $\sigma$ use $|D_+|\ge0.26$ and \eqref{Eq.prof.gap}. In both cases the first term in $N$ is bounded before integration by
\[\frac1\theta\left(\frac{(|y_s|+|y_\sigma|)^2}{|D_\pm|^3} +\frac{(|y_s|+|y_\sigma|)|m_\sigma|}{|D_\pm|^2}\right).\]
Expand the square and use the Cauchy-Schwarz inequality for the cross term and the term containing $m_\sigma$. This gives bounds $A_f,A_+$ with
\begin{align*}
	\theta A_f={}&\frac{M V_w}{2\cdot0.204\nu^2}+
	\frac{2 V_w V_O}{\sqrt{5\cdot0.204\nu^5}}+\frac{W V_O^2}{\nu^3}
	+\frac{T^*}Q\left(\frac{V_w}{\sqrt{3\cdot0.204\nu^3}}+\frac{W V_O}{\nu^2}\right),\\
	\theta A_+={}&M V_w\left(\frac4{0.26^3}+\frac1{32\cdot0.9^3}\right)+2 V_w V B_3+
	\frac{W V^2}{0.26^3}+T\left(V_w B_2+\frac{W V}{0.26^2}\right),
\end{align*}
where $B_j^2=4/0.26^{2j}+4^{1-2j}/((2j-1)0.9^{2j})$.

For the separate $D_2$ term in $N$ use \eqref{Eq.prof.Cauchy} if the target is in $I$. If the target is in $J$ subtract the values at the center in both kernels, since $\int D_2=0$. The differences have modulus at most $0.237\sigma/(0.225 s(0.225s-0.237 a_1))$ and $0.237\sigma/0.26^2$, respectively. Thus
\[
	A_d=
	\begin{cases}
		(20\sup_I w+W\sqrt{a_1}/0.26)T_2 &(I),\\
		0.237\cdot1.2L_*^2 a_1^2\left(\dfrac1{0.225(0.225-0.237a_1/\delta)\sqrt\delta}+\dfrac W{0.26^2}\right)&(J).
	\end{cases}
\]

It remains to bound the terms outside the integral in \eqref{Eq.prof.Nfull}. Set $g_1=2.7\times10^{-6}+L_*^2$. On $I$ we have $|m|\le m_1$, $|g+g_2|\le s g_1$ and $|sD_2-g_2|\le1.4 L_*^2 s$ on the support of $\chi$. For $w=s$ use separate bounds $(d_A,g_A)$ and $(d_B,g_B)$ for $(|m|,|g+g_2|/s)$ on $A,B$, namely
\begin{align*}
	d_A&=2L_*+49\times10^{-6}(0.35)^{3/8}+L_*^2,\quad
	g_A=2L_*+1.001\mathfrak y\sqrt{0.35/3}+L_*^2,\\
	d_B&=17.4\times10^{-6}+1.001 L_*+5.04(D_0/a+L_z)+2.1 J_0+2.4L_*^2,\\
	g_B&=1.001|(P_I,P_O)|/a^{3/2}+1.5 J_0+L_*^2 .
\end{align*}
The first line follows from \eqref{Eq.prof.neargeom} and $|u|/s\le\mathfrak y\sqrt{\eta/3}$. For the others use $g=-a(u_T)+\kappa$, \eqref{Eq.prof.awaytable} and $|a(b_0)'|\le1.001 L_*+(1.001\cdot4.68+0.08\cdot2.91/0.67)(D_0/s+L_z)$. Hence, with
\[U_g=\left|\left((P_A^k+a T_2)(d_A+g_A),(P_B^k+a_1 T_2)(d_B+g_B)\right)\right|,\]
the bounds are
\begin{align*}
	A_T(I,s)&=0.15\cdot1.5 J_0 a_1^2\sqrt{a_1/5}
	+0.70\left(1.4L_*^2 a_1\sqrt{a_1/3}+\frac{U_g}{1-m_1}\right),\\
	A_T(I,1)&=0.15\cdot1.5 J_0 a_1\sqrt{a_1/3}
	+0.70\left(1.4L_*^2\sqrt{a_1}+\frac{(m_1+g_1)K_2^*}{1-m_1}\right),\\
	A_T(J,s)&=\frac{0.715 K^*}\theta\left(1.5\cdot17\times10^{-6}+1.18P_O/\delta^{3/2}\right).
\end{align*}
Here we used $|\kappa|\le1.5 s J_0$ and \eqref{Eq.prof.Rin} in the first two lines, and $|g|\le1.18 P_O/\sqrt s$ on $O$ in the last line.

For clarity we give the upper bounds after substitution. The rows of the following table are multiplied by $10^{15}$ for the weighted cases and $10^{12}$ for the unweighted case.
\[
	\begin{array}{|c|r|r|r|r|r|r|r|r|}\hline
&A_m&A_h&A_l&A_e&A_c&A_f+A_+&A_d&A_T\\ \hline
(I,s)&118.53&0.025&27.38&0.039&7.62&3.92&10.74&9.00\\ \hline
(I,1)&270.44&0&100.33&0.005&1.089&0.207&1.534&7.04\\ \hline
(J,s)&167.40&0.022&37.38&0.050&6.45&0.326&1.973&1.45\\ \hline
\end{array}
\]
Multiplying the sum of the first seven columns by $1/(2\pi)$ and adding the last proves the first three bounds of \eqref{Eq.prof.physbd}.
\phantomsection\label{Sec.prof.big}

For $s\ge0.025$ set
\[\beta=\min\left(24\times10^{-6},\frac{7.5\times10^{-9}}{s\sqrt\lambda}\right),\qquad \beta_d=\min\left(17\times10^{-6},\frac{4.7\times10^{-9}}{s\sqrt\lambda}\right),\qquad b_*=1.5 .\]
It follows from \eqref{Eq.prof.beyond}, \eqref{Eq.prof.beyondlocal} and the local bounds of Subsection~\ref{Sec.prof.linear} that, for $\sigma\in I_s$,
\[|r_-|,\ |S_s|\le b_*\beta(s),\qquad |k_{2,\sigma}|\le1.5 b_*\beta(s),\qquad |m_s|\le b_*\beta_d(s).\]
Here $k_2=k$ throughout this interval and we used $s/\sigma\le1.049$, $\lambda_s/\lambda_\sigma\le1.064$. For an interval $E\subset(0.025,\infty)$ and a positive weight $\omega$, let
\[A=b_*\sup_E\frac{\omega\beta}{|v|},\qquad V_*=7.5\times10^{-8}+1.08 S^*+0.012 b_*\cdot4.7\times10^{-9}\sqrt{0.294}.\]
As before $V_*$ bounds $\|s\lambda S'\|_{2,O}$. The local integral in the first line of \eqref{Eq.prof.parts}, now with weight $s\omega(s)$, has norm on $E$ bounded by
\begin{align}
	\mathcal A(A)={}&\frac A\theta\left(4.34 K^*+
	\frac{0.32\cdot1.193}2\left(1.08\cdot1.46 S^*+
	7.5\times10^{-9}b_*1.064^{3/2}\sqrt{0.294}\cdot0.012\right)\right)\notag\\
	&+2\cdot1.201 A\,\mathcal L(2.18 K^*/\theta,2.2 V_*/\theta^2).\label{Eq.prof.Aext}
\end{align}

In fact at fixed $h=x(\sigma)-x(s)$, as in \eqref{Eq.prof.move},
\[\|s r_-\|_2\le1.46 S^*,\qquad\|s(r_--S_s)\|_2\le1.46|h|V_*,\qquad \|s k_\sigma\|_2\le1.09 K^* ,\]
where the measure is $\dd s$. The first two coefficients follow from $1.193\cdot1.128\cdot1.049\sqrt{1.064}<1.46$. For the term $H_1 G_0(r_-)$ use $|v_s/v_\sigma|\le1.193$, $\lambda_\sigma|L_0(\sigma)|\le1.08$. For the part with $L_1$ use $|r_-|\le b_*7.5\times10^{-9}/(s\sqrt{\lambda_s})$ also for the second factor. The norm of $\lambda_\sigma L_1(\sigma)/\sqrt{\lambda_s}$ is at most $1.064^{3/2}\sqrt{0.294}\cdot0.012$ by change of variables.

For the other term replace $r_-/(1+r_-)$ by $S_s/(1+S_s)$. In \eqref{Eq.prof.Cnear}, after factoring out $1/v_s$, the operator has norm at most $4.2$. Replacing $s k_\sigma$ by $\sigma k_\sigma$ incurs an additional cost in the norm of the operator of at most
\[0.32\cdot1.128\cdot1.064\cdot1.049\cdot1.064\cdot0.294<0.14\]
since $|s/\sigma-1|\le1.049\cdot1.064\cdot0.294|h|$. For the error use $|h|\lambda_\sigma |v_s|/|D_-|\le1.201$ and bound the product with $s k_\sigma$ in two ways as in \eqref{Eq.prof.move}. Integration in $h$ gives the second line of \eqref{Eq.prof.Aext} since $2\cdot1.09=2.18$ and $1.5\cdot1.46<2.2$.

The weight here is $\omega=\mu$ of \eqref{Eq.prof.J}. We list the geometric checks on the interval $K_0$. Define
\[C_j(s)=s\mu\sum_\pm (|X(s)\pm c_X|-0.237\delta)^{-j}, \qquad C_{j,*}=\sup_{K_0} C_j,\qquad C_{j,2}=\|C_j\|_{2,K_0}.\]
Use the following bounds, all suprema being over $K_0$,
\begin{align}
	(R_\infty,R_2,A_0,O_0)&=\left(\sup\mu/s,\|\mu/s\|_{2,K_0},\sup\frac{\mu(2.9+s^2)}s,\sup\mu s\right)\notag\\
	&\le(10.12,6.21,52.53,44.47),\notag\\
	(B_0',B_1',B_2')&=\left(\sup\frac{\mu\beta}{|v|},\sup\mu s|v|\beta_d,\sup\frac{\mu |v|}{\sqrt s}\right)
	\le(1.12\times10^{-6},2.38\times10^{-6},47.23),\label{Eq.prof.rate}\\
	(C_{2,*},C_{3,*},C_{2,2},C_{3,2})&\le(375.1,90300,42.50,6205).\notag
\end{align}
These involve only values of $X,v$ and the constants in \eqref{Eq.prof.tangent}. For instance on an interval $[l,u]$ with $|X-X_*|\le r$, one can use $|X_*\pm c_X|-r$ for the denominators before subtracting $0.237\delta$, and enclose $X^2-c_X^2$ by the disk with center $X_*^2-c_X^2$ and radius $r(2|X_*|+r)$ for computing $\mu$. The bound $\min(1.01,\sqrt{1.87u})$ suffices for $|1/v|$ by \eqref{Eq.prof.hgeom}. For squared integral bounds sum the squares of the upper bounds times the interval lengths.

The terms outside the integral in \eqref{Eq.prof.Nfull} have norm with weight $s\mu$ bounded by
\[A_T=\frac{K^*}\theta(b_* B_1'+1.18 B_2'P_O).\]
Indeed $|g|\le1.18P_O/\sqrt s$ and $D_2,g_2,\kappa$ vanish. For the same arm apply \eqref{Eq.prof.parts} on $s/2<\sigma<2s$ with $\xi=1$ and boundary terms at both ends. On the strip use $A_c=\mathcal A(b_*B_0')$. The two boundary terms have bound
\[A_e=\frac{1.01 R_\infty M_O V_O}{\theta\cdot0.085^2}(2+\sqrt2+1/\sqrt2)\]
by $|D_-|\ge0.085s$ there and $|y_s-y_\sigma|^2\le2 M_O(|y_s|+|y_\sigma|)$.

For the remaining part on $s/2<\sigma<2s$ consider the positive kernel
\[K(s,\sigma)=\bm1_{\{s\in K_0,\,s/2<\sigma<2s,\,\sigma\notin I_s\}} \frac{\sqrt{a(s)a(\sigma)}}{|D_-|^2},\qquad a(s)=\frac{s}{2.9+s^2}.\]
By \eqref{Eq.prof.offchecks} the Schur bound with weight $a^{-1/2}$ is at most $2\pi\cdot10.3<66$ for the rows and for all nonzero columns since $\sigma>0.0125>s_a$. We also have the ordinary row and column bounds $66\sqrt2$ by $1/2\le a(s)/a(\sigma)\le2$. Write
\[Y^*=1.2\sqrt{8^2+2.91^2}\cdot3.5 U_o,\qquad U_o=10^{-12}\left(r_*+|(\alpha_4,\alpha_5,\alpha_6/80)|\right).\]
By the estimate of $\Im u_T$ used in \eqref{Eq.prof.cellcost} we have $s|y_s|,\sigma|y_\sigma|\le Y^*$ here. With $D_y=|y_s|+|y_\sigma|$, the integrand after division by $K$ has bound
\[\frac{\sqrt2 A_0 s}\theta \left(D_y |k_\sigma|+\frac12 D_y^2|H_1(\sigma)|\right).\]
Use $s\le2\sigma$, $D_y^2\le2 M_O D_y$ and $\sigma|L_0/v|\le5.65$. For the term with $L_1$ use $s D_y^2/\sqrt\sigma\le\sqrt2\cdot2 M_O\sqrt{6 M_O Y^*}$. Applying the ordinary row bound to the term with $|y_s|$ and the operator bound to the others gives
\begin{align*}
	A_m=\frac{66 A_0}\theta\big\{&4\sqrt2 M_O K^*+2\sqrt2\cdot5.65 M_O(1+\sqrt2)V_O\\
	&+2 M_O\sqrt{6 M_O Y^*}\cdot1.01\cdot0.012\big\}.
\end{align*}

For $0<\sigma<\delta$ use the bounds $C_j$ for both arms together. Expanding $D_y^2$ and estimating the terms with $m_\sigma$ by the Cauchy-Schwarz inequality give
\begin{align*}
	A_i&=\theta^{-1}\{T_i(C_{2,*}V_O\sqrt\delta+C_{2,2}V_I)
	+C_{3,*}V_O(\delta M_O+2V_I\sqrt\delta)+C_{3,2}V_I^2\},\\
	A_d&=0.237\cdot1.2 L_*^2 a_1^2 C_{2,2}.
\end{align*}
In the second line we used $\int D_2=0$ as in Subsection~\ref{Sec.prof.small}.

In the two remaining parts of the same arm we use $|D_-|\ge h\max(s,\sigma)$, $h=0.085$. Let $q_0=0.025$. The bound for their sum is
\begin{align*}
	A_f&=\theta^{-1}\{(U_l+U_h)h^{-3}+(T_l+T_h)h^{-2}\},\\
	U_l&=R_\infty V_O(M_O/2+\sqrt{2/q_0}V_O)+R_2 V_O^2/q_0,\\
	U_h&=R_\infty V_O(M_O/8+2 V_O/\sqrt{160q_0})+R_2 V_O^2/(8q_0),\\
	T_l&=R_\infty V_O T^*/\sqrt\delta+R_2 V_O T_O,\qquad T_h=T_l/4 .
\end{align*}
For $\delta<\sigma<s/2$ use $\int D_y^2\dd\sigma\le s|y_s|^2/2+\sqrt{2s}|y_s|V_O+V_O^2$. For $\sigma>2s$ use $\int_{2s}^\infty\sigma^{-3}\dd\sigma=1/(8s^2)$ and $\int_{2s}^\infty\sigma^{-6}\dd\sigma=1/(160s^5)$. For the terms with $m_\sigma$ use $\|m\|_{1,O}\le T^*/\sqrt\delta$ and $\|m y\|_{1,O}\le T_O V_O$. On the opposite arm with $\sigma\ge\delta$, estimate as for $A_+$ in Subsection~\ref{Sec.prof.small}, with $V_w\le O_0 V_O$, $W\le2 O_0$ and $B_3\le B_2/0.26$. This gives
\[A_+=\frac{O_0}\theta\left\{M_O V_O\left(\frac4{0.26^3}+\frac1{32\cdot0.9^3}\right) +2V_O^2\left(\frac{B_2}{0.26}+\frac1{0.26^3}\right) +V_O T_O\left(B_2+\frac2{0.26^2}\right)\right\}.\]
By substitution, the bound for $N_4(\mathcal G)$ is
\[0.282+\frac1{2\pi}(4.83+0.907+0.116+1.644+1.446+11.37+0.356)<4.282 ,\]
where the terms in parentheses correspond to $A_c,A_i,A_d,A_f,A_+,A_m,A_e$.

Here the weight is $s^{3/2}$. In addition to the bounds of Subsection~\ref{Sec.prof.moments}, take $|X_s|\le s+0.4$ for $s\le4$, and $0.999 s\le|X_s|$, $|v_s|\le1.001$ for $s\ge4$. In particular $|X_s|\le s+0.4$ on the whole half-line if one uses also $|X_s-s|\le0.4$ on $s\ge4$, which we include among the reference checks. Put
\[Y_L=0.592 P_L,\qquad K_L=P_L/4+\frac{5.65 Y_L}{4\sqrt2}+\frac{1.01\cdot0.012 Y_L}4 .\]
Integration of $p$ from infinity gives $|u_T|\le P_L/(2s^2)$, whence $|y|\le Y_L/s^2$ since $|v|\sqrt{1+\tau^2}\le1.001\cdot1.18$. By the formula $k=p+H_1 y$ with $v'/v=L_0+L_1$ we have $\|s^{3/2} k\|_{2,L}\le K_L$. Thus the terms outside the integral in \eqref{Eq.prof.Nfull} have bound
\[A_T=\frac{1.001 K_L}\theta\left(5.2\times10^{-9} b_*+1.18 P_O/2\right)\]
by $s|m|\le b_*\cdot4.7\times10^{-9}/\sqrt{\lambda(4)}$ and $|g|\le1.18P_O/\sqrt s$.

For $\sigma<s/2$ estimate the two arms together. We have $|X_\sigma|\le0.6s$, $|D_\pm|\ge0.39s$ and $|X_s^2-X_\sigma^2|\ge0.6s^2$. Write
\[\frac{r_\pm(r_\pm-m_\sigma)}{1+r_\pm} =\frac{(1+m_\sigma)r_\pm^2}{1+r_\pm}-m_\sigma r_\pm,\qquad \sum_\pm\frac{r_\pm}{D_\pm}= \frac{2\{(X_s^2+X_\sigma^2)y_s-2X_s X_\sigma y_\sigma\}}{(X_s^2-X_\sigma^2)^2}.\]
The last fraction has modulus at most $9|y_s|/s^2+12|X_\sigma y_\sigma|/s^3$. Also $\int_0^{s/2}D_y^2\dd\sigma\le2(s|y_s|^2/2+V^2)$. For $D_2$ subtract the value at $c_X$ from $2X_s/(X_s^2-X_\sigma^2)$ and use $|X_\sigma^2-c_X^2|\le0.115\sigma$ on its support. The three bounds, using $\|s^{-3/2}\|_{2,L}=1/(4\sqrt2)$, are
\begin{align*}
	A_{i,1}&=\frac1{4\sqrt2}\frac{4.01}{\theta\cdot0.39^3}(Y_L^2/(2\cdot4^3)+V^2),\\
	A_{i,2}&=\frac1{4\sqrt2}\left\{\frac{9 Y_L}4(\sqrt\delta T_i+T^*/\sqrt\delta)
	+12(0.41 V_I T_i+V_O(0.4 T_O+T^*))\right\},\\
	A_d&=0.70\cdot1.2L_*^2 a_1^2/(4\sqrt2).
\end{align*}

For $\sigma\ge s/2$ integrate by parts on both arms as in \eqref{Eq.prof.parts} with $\xi=1$, changing the sign of the derivative of $G_0$ on the opposite arm. The endpoint terms at infinity vanish. Take $A_c=\mathcal A(4.2\times10^{-9}b_*)$ by \eqref{Eq.prof.Aext}, since $1.01\cdot7.5/(2\sqrt{\lambda(4)})<4.2$. For the remaining integral use the positive kernel
\[\bm1_{\{s\ge4,\,\sigma\ge s/2\}} \left(\bm1_{\sigma\notin I_s}|D_-|^{-2}+|D_+|^{-2}\right).\]
By \eqref{Eq.prof.gap} both row and column integrals are bounded by $560$. Indeed $|s-\sigma|\ge0.16/(1+2.9/8)>0.10$ off the strip, giving the bound $2/(0.19^2\cdot0.10)+2/(0.9^2\cdot2)$. Put
\[M=1.2\sqrt{1+2.91^2/4}\,P_O,\qquad J_*=1+\sqrt2 .\]
By integration from infinity $\sqrt\sigma |y_\sigma|\le M$ for $\sigma\ge2$ and $D_y\le J_*M/\sqrt s$. Thus, dividing out the positive kernel, we need only estimate
\[\frac{s^{3/2}}\theta\left(D_y|k_\sigma|+D_y^2|H_1(\sigma)|/2\right).\]
In the part of $H_1$ with $L_0$ use $D_y^2\le D_y J_* M/\sqrt s$, and in that with $L_1$ use $D_y^2\le J_*^2 M^2/s$ and $\sqrt s\le\sqrt{2\sigma}$. As on $K_0$, the integral and the two endpoint terms at $\sigma=s/2$ are bounded by
\begin{align*}
	A_m&=\frac{560}\theta\left(2J_* M K^*+2\cdot5.65 J_* M V_O+
	\frac{1.01\sqrt2\cdot0.012}2 J_*^2 M^2\right),\\
	A_e&=\frac{1.01 J_*^2 M V_O}{4\theta\cdot0.09^2}.
\end{align*}
For the endpoints we used $\||y_s|+|y_{s/2}|\|_{2,L}\le J_* V_O$ and $|D_\pm|\ge0.09s$.

Upon substitution $10^{15} A_T\le0.000372$ and
\[10^{15}(A_{i,1},A_{i,2},A_d,A_c,A_m,A_e) \le(0.00006,0.01259,0.00143,0.01811,0.07492,0.00062).\]
Multiplying the sum of these six numbers by $1/(2\pi)$ and adding $0.000372$ gives less than $0.01881$. This completes the proof of the first line of \eqref{Eq.prof.physbd}.
\phantomsection\label{Sec.prof.point}

We now prove the pointwise estimates in \eqref{Eq.prof.physbd}. We first give estimates of three integrals which will also be used in the proof of (E).

We claim that
\begin{equation}\label{Eq.prof.invrow}
	\int_{[s/2,2s]\setminus I_s}\frac{\dd\sigma}{|D_-|}
	\le\begin{cases}
		20.074&s\le0.56d,\\
		24&0.56d<s\le1.11d.
	\end{cases}
\end{equation}
For $s\le0.56d$ put $x_0=\sigma/s$, $\vartheta=\phi(\sigma)-\phi(s)$, $\omega=\mathrm{dist}(\vartheta,2\pi\Z)$. On $1/2\le x_0\le2$ we have
\[\frac{s}{|D_-|}\le\min\left\{\frac1{0.19|1-x_0|},\frac1{0.104\omega}\right\}\]
by \eqref{Eq.prof.awaygeo} and $|D_-|\ge2\sqrt{|z_s z_\sigma|}\sin(\omega/2)$. For $|\vartheta|\le\pi$ and $\sigma\notin I_s$ we have
\[
 |\vartheta|\ge \frac{2.84}{2.9+\delta^2}|x(\sigma)-x(s)|\ge\frac{2.84\cdot0.16}{2.9+\delta^2}>0.15
\]
by \eqref{Eq.prof.arcgeo}. Also $\sigma/s\le1.016$ there. Using $|\dd\sigma/\dd\vartheta|\le\sigma^2/2.84$ and integrating $1/|\vartheta|$ gives the upper bound
\[
 \frac{2\cdot1.016^2s}{2.84\cdot0.104}\int_{0.15}^{\pi}\frac{\dd u}u
 \le\frac{2\cdot1.016^2\cdot0.56d}{2.84\cdot0.104}\log\frac{\pi}{0.15}<0.06668 .
\]

For the other turns extend the integral of the minimum to each full interval $|\vartheta-2n\pi|\le\pi$ meeting the range in question. These intervals have $0.49\le x_0\le2.04$, $\sigma<\delta$, and $\sigma_{\max}/\sigma_{\min}\le1.016$ by \eqref{Eq.prof.arcgeo}. On each the ratio of the largest and smallest values of $|\dd\sigma/\dd\vartheta|$ is bounded by $(2.964/2.84)1.016^2<1.08$, and for $|1-x_0|=\sigma|1/s-1/\sigma|$ the ratio is at most $3\cdot1.016\cdot2.964/2.84<3.2$. With $m_*$ the smallest value of $|1-x_0|$ on the interval, the average in $\vartheta$ of the minimum is bounded by
\[\frac{1+\log(\pi\cdot0.104/(0.19m_*))}{\pi\cdot0.104}.\]
The contribution of these intervals is therefore at most
\[\frac{1.08}{\pi\cdot0.104}\int_{0.49}^{2.04} \left(1+\log\frac{3.2\pi\cdot0.104}{0.19|1-x_0|}\right)\dd x_0.\]
Splitting the integral at $1$, we obtain
\[
 \frac{1.08}{\pi\cdot0.104}\sum_{b=0.51,1.04}
 b\left(2+\log\frac{3.2\pi\cdot0.104}{0.19b}\right)<19.98439 .
\]
Since $0.06668+19.98439<20.052$, this proves the first bound in \eqref{Eq.prof.invrow}.

For $0.56d<s<0.0054$ use \eqref{Eq.prof.square} up to $5s/4$ and integrate $1/(0.19(\sigma-s))^2$ from there to $2s$. The Cauchy-Schwarz inequality gives
\[\sqrt{1.5\{250(1+\log(1/0.56)/6)+3/0.19^2\}}<24 .\]
For $0.0054\le s\le1.11d$ use $\sqrt{1.5\cdot2\pi\cdot10.3(2.9+s^2)}<17$ by \eqref{Eq.prof.offchecks}.

Suppose $0<p<s\le0.56d$, $\phi(p)-\phi(s)=2\pi$. Write $h=s-p$. By \eqref{Eq.prof.arcgeo} and \eqref{Eq.prof.raygeo},
\[2s^2\le h\le2.3s^2,\qquad 0.229 h\le|z_s-z_p|\le0.240 h.\]
Then
\begin{align}
	\int_0^{2s}\frac{\dd\sigma}{\max(|z_s-z_\sigma|,|z_p-z_\sigma|)}&\le27,\notag\\
	\int_0^{2s}\left|\log\frac{|z_s-z_\sigma|}{|z_p-z_\sigma|}\right|\dd\sigma&\le21 h,\qquad
	\left|\int_0^{2s}\frac{\dd\sigma}{z_\sigma}\right|\le1 .\label{Eq.prof.adjint}
\end{align}
We give the sharper constants used below for the first two integrals. Write $M$ and $m$ for the larger and smaller of the two distances. On $\sigma\le s/2$ use $M\ge0.1135s$, on $I_s$ use $M\ge0.229 h/2$ and $|I_s|\le0.12s^2$. Since $h\ge2s^2$, the remaining estimate in the proof of \eqref{Eq.prof.invrow} gives
\begin{equation}\label{Eq.adjacent.row}
	\int_0^{2s}\frac{\dd\sigma}M\le\frac{0.5}{0.1135}+\frac{0.12}{0.229}+20.052<24.982 .
\end{equation}
On $M\le3m$ the function $x\log x/(x-1)$ is increasing for $1<x\le3$. Hence $\log(M/m)\le(3\log3/2)(M-m)/M$ with $M-m\le0.240h$. On $M>3m$ we have $m<0.240h/2$. If the closer target is $t=s$ or $p$, then $m\ge0.19|t-\sigma|$. Put $b=0.240/0.19$ and integrate $\log(1+bh/|t-\sigma|)$ over $|t-\sigma|\le bh/2$ at both targets. Thus
\begin{equation}\label{Eq.adjacent.log}
	\frac1h\int_0^{2s}\log\frac M m\dd\sigma\le0.240\frac{3\log3}2\cdot25+4b\int_0^{1/2}\log(1+1/x)\dd x<14.712 .
\end{equation}
Here the last integral is $(3\log(3/2)+\log2)/2$. This proves the bounds $25$ and $15$ used in the sharper calculation, with the same chord constant $0.19$ as before. For the last integral apply \eqref{Eq.prof.osc} up to $\min(2s,d)$ as in the estimate of $\int_0^d1/z$ in Subsection~\ref{Sec.prof.enter}. The error from $E_z$ is at most $0.009/(a_X(1-e_0))$. Above $d$ use $\log(1.12)/0.232$. This also proves convergence at zero.

Use the notation of \eqref{Eq.prof.Nfull} and put
\begin{align*}
	\mathfrak m(r,\sigma)&=\frac{r(r-m_\sigma)}{1+r}+D_2(\sigma),\qquad
	k^0_\sigma=\frac{y_\sigma-\Delta}{z_\sigma},\qquad \tilde b_\sigma=m_\sigma-2\ell-\ell^2,\\
	D_{c,\pm}&=c_X\pm X_\sigma,\qquad r_{c,\pm}=(\Delta\pm y_\sigma)/D_{c,\pm}.
\end{align*}
We use $\alpha=3/8$, $H_s=\iota(s)$ in the following estimates for the inner and outer intervals. Then
\begin{equation}\label{Eq.prof.mshift}
	\mathfrak m(\ell+K,\sigma)= \frac{K^2-(\ell+K)\tilde b_\sigma}{1+\ell+K}+D_2(\sigma)-\ell^2 .
\end{equation}
The last two terms cancel on $\sigma\le a$. Define
\[C_G=-c_0\int_0^\infty\sum_\pm\frac{\mathfrak m(r_{c,\pm},\sigma)}{D_{c,\pm}}\dd\sigma .\]
We first bound this number. The proof that it equals $c_{\mathcal G}$ is given below.

We collect some consequences of the estimates already obtained, allowing some room in the constants. By \eqref{Eq.prof.energy}, \eqref{Eq.prof.geom}, \eqref{Eq.prof.neargeom} and \eqref{Eq.prof.numbers},
\begin{align}
	10^6(|\ell|,|S|,|m|,|g+g_2|/s,|r_\pm|)&\le(0.8,42,55.1,8.81,80),\notag\\
	10^9(|\Delta|,|y|,|\kappa|/s)&\le(0.9,6,2.4),\quad
	10^{12}(|D_2|,s|D_2'|)\le(2,66),\notag\\
	10^6\|m\|_2&\le1.001,\qquad 10^6|k^0_s|\le9,\label{Eq.prof.strongall}\\
	10^6(|k^0_s-\ell|,|S_s-\ell|,|\tilde b_s|,|g/s-2\ell|)&\le(10,32,50,2.1)H_s\quad(s\le a),\notag\\
	10^6|r_--\ell|&\le68H_{\max(s,\sigma)}\quad(s,\sigma\le a).\notag
\end{align}
For $k^0$ use $m_I/0.232$ on $I$ and $(M_O+D_0)/(0.204\delta)$ elsewhere. On $s\le a$ we also used $|u|/s\le\mathfrak y\sqrt{\eta/3}$. The estimate of $D_2'$ uses $s^2|\chi''|\le100$.

In the calculations of the next bounds we multiply the quadratic terms by $10^{12}$, keeping the factors $1/(1+r)$ unchanged. Since $r_{c,-}=k^0_\sigma$, for $\sigma\le a$ we have $10^{12}|\mathfrak m|\le1.001(600H_\sigma^2+40H_\sigma)$ by \eqref{Eq.prof.mshift}. For $\sigma>a$ use
\[10^6\|k^0\|_{L^2((a,\infty),\dd\sigma/\sigma)}\le C=\frac{0.0069}{\sqrt2\cdot0.204 a} .\]
Hence the two parts of the same arm, including the factor $|c_0|$, have bounds
\[\frac{1.001}{2\pi\cdot0.232} \left(\frac{600 H_a^2}{2\alpha}+\frac{40 H_a}\alpha\right)<300,\qquad \frac{1.001 C(C+1.001/\sqrt a)+2\log(a_1/a)}{2\pi\cdot0.204}<334.\]
On the opposite arm the center integral and the integral at $s\le1.11d$ have the same bound
\[\frac{1.001\cdot0.012(1.001 B_1+0.012 B_1^2)+2a_1}{2\pi\cdot0.26}<1,\qquad B_1^2=4/0.26^2+1/(4\cdot0.9^2).\]
Indeed use $|r|\le12\times10^{-9}/|D|$ with the corresponding denominators. This proves absolute convergence and $|C_G|\le6.5\times10^{-10}$.

\phantomsection\label{Sec.more.profderivative}

For $s\le1.11d$ we have
\begin{equation}\label{Eq.prof.stronglocal}
	\left|c_0\pv\int_{I_s}\frac{\mathfrak m(r_-,\sigma)}{D_-}\dd\sigma\right| \le6\times10^{-9} H_s .
\end{equation}
For the proof write $t=|x(s)-x(\sigma)|$, $U=D_-/(v_s(s-\sigma))$, $\omega(t)=0.69t+0.0056\sqrt t$. We have $|1-U|\le\omega(t)$ and $|1/U|\le1.128$ by the local kernel estimate in Subsection~\ref{Sec.prof.linear}. If $s>a/2$ then $H_s>0.52$ and $10^6|r_-|\le1.35\cdot42$ on the strip. If $s\le a/2$ then $I_s\subset(0,a)$, $10^6|r_--\ell|\le1.35\cdot32\cdot1.049^\alpha H_s$. In the latter case use \eqref{Eq.prof.mshift}. In either case $|\mathfrak m|\le A H_s$, $A=1.5\times10^{-8}$.

For all $s>0$ and $\sigma\in I_s$ we have
\begin{align}
	|r_--S_s|&\le1.128\left\{\frac{8\times10^{-7}}{s\sqrt{\lambda_s}}\sqrt t+
	|S_s|\omega(t)\right\},\qquad
	|m_\sigma-m_s|\le\frac{8.1\times10^{-7}}{s\sqrt{\lambda_s}}\sqrt t .\label{Eq.prof.dini}
\end{align}
Indeed, in the first estimate use
\[r_- -S_s=\frac1U\left(\frac1{v_s(\sigma-s)}\int_s^\sigma (y'_r-y'_s)\dd r+ S_s(1-U)\right).\]
Integrate the second derivative, use the Cauchy-Schwarz inequality with \eqref{Eq.prof.geom} and $|\sigma-s|\le1.064\lambda_s t$. The change of the factors $v,s,\lambda$ costs at most $1.193\cdot1.049\cdot1.064\sqrt{1.064}<2$. The same calculation for $m$ gives the second estimate.

For $\mathfrak m_s=\mathfrak m(S_s,s)$ use $|\partial_r\mathfrak m|\le1.001(2|r|+|m_\sigma|)$ and \eqref{Eq.prof.strongall}. On $s\le1.11d$ we get
\[|\mathfrak m(r_-,\sigma)-\mathfrak m_s|\le\min(2A H_s,s^{-2}\sqrt t).\]
Subtract $\mathfrak m_s/(v_s(s-\sigma))$ in the principal value. The ratio of the lengths on the two sides has logarithm bounded in modulus by $0.063$ since the ratio is at most $1.064$ in both directions. Also $|\dd\sigma|/|s-\sigma|\le1.064|\dd t|/t$. After division by $H_s$ this gives the bound
\[\frac s{0.67}\left[\frac{0.063 A}{2\pi}+ \frac{1.064\cdot1.128}\pi\left\{ 4A\left(1+\log\frac{0.4}{2A H_s s^2}\right) +A\int_0^{0.16}\omega(t)\frac{\dd t}t\right\}\right] .\]
This is increasing and at $s=1.11d$ is less than $6\times10^{-9}$. Thus \eqref{Eq.prof.stronglocal} follows.

First let $a/2<s\le1.11d$. In the following bounds we multiply by $10^{12}/H_s$ and include $|c_0|$ in the integral terms. On the same arm off the strip, for $s/2\le\sigma\le2s$ use \eqref{Eq.prof.invrow}. For $\sigma<s/2$ use $|D_-|\ge0.1135s$ and $10^6|r_-|\le9\cdot0.237\cdot1.5/0.1135<28.2$. The bounds are
\[\frac{24(1.001\cdot80(80+55.1)+2)}{2\pi\cdot0.52}<80000,\qquad \frac{0.5(1.001\cdot28.2(28.2+55.1)+2)}{2\pi\cdot0.1135\cdot0.52}<3200.\]
For $\sigma>2s$, \eqref{Eq.prof.gap} and the chord estimate following \eqref{Eq.prof.awaygeo} give $|D_-|\ge0.095\sigma$. Here we use $0.204\sigma-0.237d\ge0.095\sigma$ for $\sigma\ge0.05$. The numerator of $r_-$ is $k^0_s z_s-(y_\sigma-\Delta)$. Hence $10^6\|r_-\|_{L^2((2s,\infty),\dd\sigma/\sigma)}\le C_*$, which gives
\[C_*=\frac{9\cdot0.237+0.0069/(a/2)}{0.095\sqrt8},\qquad \frac{1.001 C_*(C_*+1.001/\sqrt a)+2\log(a_1/a)}{2\pi\cdot0.095\cdot0.52}<6300 .\]
The transport term in \eqref{Eq.prof.Nfull} has bound
\[\frac{0.70}{0.52}\left(4+1.001(55.1+8.81)(42+55.1)\right)<9000 .\]
By \eqref{Eq.refpoint} we can use $|R'|\le0.15$ up to $0.81d$. Thus $|\kappa R'|$ costs less than $3$ in the same units. Adding \eqref{Eq.prof.stronglocal}, the opposite arm and the bound for $C_G$ gives
\[10^{12}|\mathcal G-C_G|/H_s\le80000+3200+6300+9000+3+6000+651/0.52<110000.\]

Now let $s\le a/2$, $H=H_s$, $h_0=0.175^\alpha$. The transport term has bound $2000$ since $10^6|m-(g+g_2)/s|\le52.1H$, $10^6|S-m|\le0.81+82H$, $H\le h_0$ and $sD_2-g_2=0$. To estimate the difference on the opposite arm use the full kernel before subtraction of its constant and linear terms. The difference between the values at $s$ and at the center is
\[-\frac{z_s}{(c_X+X_\sigma)(X_s+X_\sigma)} \frac{(1+k_s^0)(1+m_\sigma)}{(1+r_{c,+})(1+r_+)}.\]
In the last fraction subtract $1+k_s^0+D_1(\sigma)-r_{c,+}-r_+$. Since $10^6(|k_s^0|+|r_{c,+}|+|r_+|)\le11$, the remaining terms multiplied by $10^{12}$ are bounded by $(11^2+56\cdot11+2)/0.999$, by summing the geometric series. Multiplication by $0.237d(4/0.26^2+1)/(2\pi)$ gives less than $10$.

On the same arm, for $\sigma\le2s$, use \eqref{Eq.prof.mshift} separately for the integral at $s$ off the strip and for the center value. If $s/2\le\sigma\le2s$ then $10^6|r_--\ell|\le68\cdot2^\alpha H$. If $\sigma<s/2$ then $10^6|r_--\ell|\le32H$ by $0.237\cdot1.5\cdot10/0.1135<32$. By \eqref{Eq.prof.invrow} we obtain for the two integrals at $s$ and for the integral at the center, respectively,
\begin{align*}
	&\frac{1.001\cdot21}{2\pi}\big(68(68+50)2^{2\alpha}h_0+40\cdot2^\alpha\big)<24000,\\
	&\frac{1.001\cdot0.5}{2\pi\cdot0.1135}\big(32(32+50)h_0+40\big)<1100,\\
	&\frac{1.001}{2\pi\cdot0.232}
	\left(600\frac{2^{2\alpha}h_0}{2\alpha}+40\frac{2^\alpha}{\alpha}\right)<600 .
\end{align*}

On $\sigma>2s$ combine the two integrals using
\begin{align*}
	r_--k^0_\sigma&=(k^0_s-k^0_\sigma)z_s/D_-,\\
	\frac{\mathfrak m(r_-,\sigma)}{D_-}+\frac{\mathfrak m(k^0_\sigma,\sigma)}{z_\sigma}
	&=\frac{\mathfrak m(r_-,\sigma)-\mathfrak m(k^0_\sigma,\sigma)+(z_s/z_\sigma)\mathfrak m(k^0_\sigma,\sigma)}{D_-}.
\end{align*}
For all $\sigma>0$ we have
\[10^6|k^0_\sigma-\ell|\le15 H_\sigma,\quad 10^6|\tilde b_\sigma|\le85 H_\sigma,\quad 10^{12}|D_2(\sigma)-\ell^2|\le3.5 H_\sigma^2 .\]
Indeed these follow from \eqref{Eq.prof.strongall}, $H_a>0.6745$ and $|\chi+\sigma\chi'-1|\le2.4$. Thus $10^6|r_--k^0_\sigma|\le62.4(s/\sigma) H_\sigma$ by $0.237\cdot25/0.095<62.4$. Along the segment joining these ratios, $10^6|r-\ell|\le46.2 H_\sigma$. Using $\partial_r\mathfrak m=1-(1+m_\sigma)/(1+r)^2$ and \eqref{Eq.prof.mshift} gives
\[10^6|\partial_r\mathfrak m|\le178 H_\sigma,\qquad 10^{12}|\mathfrak m(k^0_\sigma,\sigma)|\le1506 H_\sigma^2+68.1 H_\sigma.\]
Since $\int_{2s}^\infty s H_\sigma^j\dd\sigma/\sigma^2\le2^{j\alpha-1}H^j/(1-j\alpha)$ for $j=1,2$, this part is bounded by
\[\frac1{2\pi\cdot0.095}\left\{ (178\cdot62.4+1.162\cdot1506)\frac{2^{2\alpha-1}h_0}{1-2\alpha} +1.162\cdot68.1\frac{2^{\alpha-1}}{1-\alpha}\right\}<39000 .\]
Adding the local bound $6000$ and $3$ for $\kappa R'$ gives $10^{12}|\mathcal G-C_G|/H_s<74000$. In particular $C_G=c_{\mathcal G}$. This completes the pointwise estimates.

\phantomsection\label{Sec.prof.ressecond}

When differentiating \eqref{Eq.prof.G}, one encounters $(\kappa R')'$. In this term the smallness of $R$ does not immediately give a useful bound. We give a difference estimate involving $R'$ and the first four derivatives of $X$ near the center.

\begin{lemma}\label{Lem.prof.Rsecond}
	For the reference curve on $0<s\le0.81d$ we have
	\begin{equation}\label{Eq.prof.Rthird}
		s^5|v''|\le7,\qquad s^7|v'''|\le150,\qquad |R'|\le0.15 .
	\end{equation}
	Moreover,
	\[s^4 |R''|\le1.3\quad(0<s\le a_1),\qquad \|\lambda(\kappa R')'/v\|_2\le1.2\times10^{-10}.\]
\end{lemma}

\begin{proof}
	The estimate for $R'$ follows from \eqref{Eq.strip.improve}. To check the other two estimates set $h=0.81d$ in the coefficient bound of Subsection~\ref{Sec.prof.glue}. We use the same $\rho=h/B_X$, $t_j=1+\rho\sum_\lambda |d_\lambda|\lambda^jh^\lambda$ and $A_j=\rho|\alpha-j|+|m|t_1$, now up to $t_4$ and $A_3$. For $f=s^\alpha\e^{\ii m\theta}$ put $p=\alpha+\ii m L\theta$, where $L=s\partial_s$. Since $s^4\partial_s^4=\prod_{j=0}^3(L-j)$, we have
	\begin{align}
		\frac{s^4f^{(4)}}f={}&\prod_{j=0}^3(p-j)+(Lp)\sum_{0\le i<j\le3}(p-i)(p-j)\notag\\
		&+3(Lp)^2+(L^2p)\sum_{j=0}^3(p-j)+L^3p .\label{Eq.prof.fourth}
	\end{align}
	In particular the four factors in the product need not have the same bound. Multiplying by $s^3|f|$ and summing as in \eqref{Eq.refseries}, we get
	\begin{align}
		s^7|X_{\rm a}^{(4)}(s)|\le{}&a_XB_X^4\sum_{\alpha,m}|b_{\alpha m}|h^{\alpha-1}
		\bigg(\prod_{j=0}^3 A_j+\rho |m|t_2\sum_{0\le i<j\le3} A_iA_j\notag\\
		&\qquad +3\rho^2m^2t_2^2+\rho^2 |m|t_3\sum_{j=0}^3 A_j+\rho^3|m|t_4\bigg)<18.042 .\label{Eq.prof.fourthsum}
	\end{align}
	The sum for the third derivative is less than $5.928$ by \nolinkurl{derivatives.py} in r63.6, which also gives the preceding sum. Since $h<\delta$, we have $|X(w)-X_{\rm a}(w)|\le5\times10^{-12}s$ on $|w-s|\le0.001s^2$. This adds at most $0.03$ and $24\cdot5\times10^{-12}/(0.001)^4=120$ to the two bounds, proving \eqref{Eq.prof.Rthird}.

	The second derivative estimate in \eqref{Eq.strip.improve} already gives the asserted bound for $R''$, since $a_1<0.004481$. We give also a direct proof using only \eqref{Eq.prof.Rthird} and the geometry of $X$. Fix $s\le a_1$, $h=s^4/4$ and write $\mathfrak D f=(f(s+h)-f(s-h))/(2h)$. Put $I_s=(a',b')$. For $|t-s|\le h$ write
	\begin{align*}
		R(t)&=T(t)-c_0(L(t)+U(t)),\qquad T(t)=\ol{X(t)-tv(t)},\\
		L(t)&=\pv\int_{a'}^{b'}\frac{\dd\sigma}{X(t)-X_\sigma},\qquad
		U(t)=\int_0^\infty\left(\frac{\bm1_{\sigma\notin I_s}}{X(t)-X_\sigma}+\frac1{X(t)+X_\sigma}\right)\dd\sigma .
	\end{align*}
	The interval $I_s$ is kept fixed. On this interval $|t-s|<0.056s^2$ and $t<0.81d$. We have
	\[s|v(t)|\le0.71,\quad s^3|v'(t)|\le2.2,\quad s^5|v''(t)|\le7.1,\quad s^7|v'''(t)|\le151 .\]
	In particular $|T'''|\le152s^{-6}$. Since $|\mathfrak D f-f'(s)|\le h\|f''\|_\infty/2$ and also $\le h^2\|f'''\|_\infty/6$ when the respective derivatives exist, we get
	\[s^4|\mathfrak D R'|\le0.60,\qquad s^4|\mathfrak D T'-T''(s)|\le19 s^2<0.0004 .\]

	For $\sigma\notin I_s$ and $0.98s\le\sigma\le\delta$ we have $|D_-|\ge0.186(s^2+\sigma^2)$ by \eqref{Eq.prof.diskgeo}. Below $0.98s$ use $0.19(s-\sigma)$ and above $\delta$ use $0.204\sigma-0.237s$. Thus on the intervals of integration of $U$, $D=X(t)\pm X_\sigma$ satisfies $|D|\ge0.35 s^2$ and $|D|\ge0.997|D_\pm|$ since $|X(t)-X_s|\le0.71s^3/4$. By \eqref{Eq.prof.Joff} and the opposite arm bound the integral of $|D|^{-2}$ over both arms is bounded by $442 W(s)/s$, where $W(s)=1+\log(d/s)/6$. Differentiating the kernel four times gives the bound
	\[\frac1{|D|^2}\left(\frac{24|v|^4}{|D|^3}+\frac{36|v|^2|v'|}{|D|^2} +\frac{8|v||v''|+6|v'|^2}{|D|}+|v'''|\right)\le\frac{147}{s^{10}|D|^2} .\]
	Hence
	\[s^4 |c_0|\,|\mathfrak D U'-U''(s)| \le\frac{147\cdot442}{2\pi\cdot96}s W(s)<0.51.\]

	For the local integral set $\xi=(t-s)/s^2$, $\eta=(\sigma-s)/s^2$ and denote the scaled endpoints by $\alpha,\beta$. Put
	\[M(\xi,\eta)=s\int_0^1v(s+s^2((1-r)\xi+r\eta))\dd r,\qquad W_1=1/M .\]
	We have $0.05<|\alpha|,\beta<0.056$ by definition of $I_s$. The total variation of the tangent angle is less than $0.34$ by $t^2|v'/v|\le3.01$. Projection on the direction with angle halfway between the extreme angles gives $|M|\ge0.65$. The first three partial derivatives of $M$ have bounds $1.1,2.4,38$ since $\int_0^1r^j(1-r)^{m-j}\dd r\le1/(m+1)$ for $0\le j\le m$. Thus $W_1$ and its derivatives up to order three have bounds $2,2.7,16,200$. For example, for the third derivatives use
	\[38/0.65^2+6\cdot1.1\cdot2.4/0.65^3+6\cdot1.1^3/0.65^4<200 .\]
	In the local principal value subtract the value at $\eta=\xi$. This gives $L(t)=s(H(\xi)-P(\xi))$ with
	\begin{align*}
		H(\xi)&=W_1(\xi,\xi)\log\frac{\xi-\alpha}{\beta-\xi},\\
		P(\xi)&=\int_\alpha^\beta\int_0^1\partial_2 W_1(\xi,\xi+r(\eta-\xi))\dd r\dd\eta .
	\end{align*}
	For $|\xi|\le h/s^2$ we have $\|P''\|_\infty\le0.112\cdot200\int_0^1(2-r)^2\dd r<53$. For the logarithm in $H$ and its derivatives use $0.2,42,840,34000$. In the $j$-th derivative of $W_1(\xi,\xi)$ multiply the bound on the partial derivatives by $2^j$. This gives $\|H'''\|_\infty\le10^5$. These formulas are valid also for weak derivatives by differentiation under the integrals, or by smoothing $X$ on a compact interval. In particular $L'$ is locally Lipschitz. For $P'$ it suffices to bound the difference quotient and the derivative separately. Thus
	\[s^4 |c_0|\,|\mathfrak D L'-L''(s)|\le0.16 s(10^5s^2/8+2\cdot53)<0.078 .\]
	This argument proves the claimed regularity locally using fixed endpoints. At almost every $s$ the endpoints can then be taken to be those of $I_s$, by the ordinary differentiation formula for the part away from the diagonal. Summation proves the first assertion.

	Finally use $J_0=D_0+L_z a_1$, $|\kappa|\le1.5sJ_0$ and $s|\kappa'|\le1.01L_*a_1+5.2J_0$. The norm in the second assertion is at most
	\[\frac{\sqrt{a_1}}{2.9\cdot0.67} \left(1.3\cdot1.5 J_0+0.15a_1^2(1.01 L_*a_1+5.2J_0)\right)<1.2\times10^{-10} .\]
\end{proof}

\phantomsection\label{Sec.prof.diff}

We now estimate $\Omega_{\mathcal G}=\|\lambda\mathcal G'/v\|_2$. We use $w=1/v$, $L=v'/v=L_0+L_1$ as in \eqref{Eq.prof.hgeom}, with the additional requirement $L_0=0$ on $(4,\infty)$. In estimating the local integral below we write $L_{\log}(s)=1+\log^+(1/s)$. By \eqref{Eq.prof.hgeom},
\[|w|^2\le1.87s,\qquad L_{\log}(s)|w|^2\le12 s,\]
where for the second inequality at $s<0.0056$ we used $|w|\le s/0.67$.

For $f=S,m$ we have
\begin{align}
	\|\sqrt s\lambda f\|_\infty&\le5.5\times10^{-9},\quad \|s f\|_2\le4.01\times10^{-9},\quad
	\|s\lambda L f\|_2\le4.5\times10^{-9},\notag\\
	\|s\lambda S'\|_2&\le4.05\times10^{-7},\qquad
	\|s\lambda m'\|_2\le4.01\times10^{-7} .\label{Eq.prof.df}
\end{align}
The first bound follows from \eqref{Eq.prof.strongall} below $0.0056$ and \eqref{Eq.prof.beyond}, $\lambda/s\le0.294$ above. The second and third follow from \eqref{Eq.prof.geom} and $\|s\lambda L f\|_2\le1.08\|sf\|_2+0.012\|\sqrt s\lambda f\|_\infty$. For the last line use \eqref{Eq.prof.geom}, $S'=y''/v-L S$ and $\|s\lambda D_2'\|_2\le6.6\times10^{-11}a_1^{5/2}/(2.9\sqrt5)$.

Let $J=g+g_2$, $A_*=m-J/s$, $B_*=S-m$. Write $T$ for the term inside the conjugation in \eqref{Eq.prof.Nfull}. Using $A_*'=m'-A_*/s$ gives
\[\frac{T'}v=(sD_2-g_2)L+sD_2' +\frac s{1+m}\left\{-A_*m L+\frac{m' B_*(1+J/s)}{1+m}+A_*(y''/v-m')\right\}.\]
By $|L|\le3.01/s^2$ on the support of $\chi$ the first two terms after multiplication by $\lambda$ have total norm below $2\times10^{-16}$. Also $|A_*|\le64\times10^{-6}$ and $|B_*|\le98\times10^{-6}$. Thus \eqref{Eq.prof.df} gives $\|\lambda T'/v\|_2\le10^{-10}$. Together with Lemma~\ref{Lem.prof.Rsecond} this bounds the differentiated terms outside the integral in \eqref{Eq.prof.Nfull} by $2.2\times10^{-10}$.

We differentiate $c_0 N$ in \eqref{Eq.prof.Nfull}. At a given $s$ we first keep the interval $I_s$ fixed. One can take a countable family of compactly contained neighborhoods covering the positive axis and on each use a fixed open interval containing the neighborhood. After differentiation in this neighborhood one can move the endpoints to those of $I_s$ by ordinary integration by parts off the diagonal. All boundary terms due to this change cancel between the two integrals. This argument will be used also for the local principal value below.

With $J_+=1$, $J_-=\bm1_{\sigma\notin I_s}$, the part of $\lambda(c_0 N)'/v$ outside the local interval, including the opposite arm, equals
\begin{equation}\label{Eq.prof.Doff}
	c_0\lambda\int_0^\infty\sum_\pm\frac{J_\pm}{D_\pm^2} \{\mathfrak m_r(r_\pm,\sigma)(S_s-r_\pm)-\mathfrak m(r_\pm,\sigma)\}\dd\sigma .
\end{equation}
The expression in braces has modulus bounded by
\[W=1.001\{(2|r|+|m_\sigma|)|S_s|+3|r|^2+2|m_\sigma r|\}+|D_2(\sigma)|.\]
By \eqref{Eq.prof.Joff}, \eqref{Eq.prof.offchecks} and the estimate on the positive kernel in Subsection~\ref{Sec.prof.big},
\[
	\frac{\lambda}{2\pi}\int_0^\infty\sum_\pm J_\pm|D_\pm|^{-2}\dd\sigma
	\le\begin{cases}
		(70/2.9)s(1+\log(d/s)/6)&s<0.0054,\\
		10.3s&0.0054\le s\le4,\\
		100&s>4 .
	\end{cases}
\]
For the first bound add $61$ to $435(1+\log(d/s)/6)/s$ before multiplying by $\lambda/(2\pi)$. For the last add $1/(0.095^2 s)$ on the part $\sigma<s/2$ to the row bound $560$.

On $s<0.025$ the right hand side has norm less than $0.0243$, by integration, and $W\le3.71\times10^{-8}$ by \eqref{Eq.prof.strongall}. On $0.025<s<0.2$ take $10^6|S_s|\le15$, $10^6|r|\le24$ by \eqref{Eq.prof.beyond}. For $\sigma<0.0056$ the latter follows from $|r|\le9.2\times10^{-9}/(0.095s)$. With $10^6|m_\sigma|\le46.1$, this gives $W\le5.38\times10^{-9}$. Thus the respective bounds for the norm of \eqref{Eq.prof.Doff} are $0.91\times10^{-9}$ and $2.9\times10^{-9}$.

For $0.2\le s\le4$ we use
\[s|S_s|\le0.086\times10^{-6},\qquad s|r|\le0.64\times10^{-6}.\]
The first follows from \eqref{Eq.prof.beyond}. For the second we only need to consider $s/2\le\sigma\le2s$ on the same arm off the strip, since elsewhere $|D_\pm|\ge0.095s$ except possibly on the opposite arm where one can use $0.26$ for $s\le4$. We show that $|D_-|\ge0.00128$. If $|s-\sigma|\ge0.00674$ use \eqref{Eq.prof.gap}. Otherwise $t=|x(s)-x(\sigma)|\le0.00674(1+2.9/(0.2\cdot0.19326))<0.513$. Therefore the change in $\log v$ on the intervening interval is bounded by $1.08t+0.0066\sqrt t<0.56$ by \eqref{Eq.prof.hgeom}. Projection in the direction of $v_s$ gives
\[|D_-|\ge0.48|v_s||s-\sigma|\ge0.48\cdot0.93\cdot0.16 |v_s|\lambda_s>0.00128 .\]
Here $\lambda$ on the interval is at least $0.93\lambda_s$ and $\lambda_s|v_s|\ge s^{3/2}/(\sqrt{1.87}(s^2+2.9))\ge0.022$. Now use $y=n(u_T)$ and \eqref{Eq.prof.energy} to get $s|r|\le1.2(8+3\cdot2.91)\cdot4\times10^{-11}/0.00128$. It follows that $s W\le9.1\times10^{-11}$ and the norm on this interval is bounded by $1.9\times10^{-9}$.

For $s>4$, use $s|S_s|\le0.012\times10^{-6}$. If $s/2\le\sigma\le2s$ then $s|m_\sigma|\le2.7\times10^{-8}$, $|D_\pm|\ge0.09$ and $\sqrt s |r|\le4.7\times10^{-9}$ by $|u_T(t)|\le7\times10^{-11}/\sqrt t$. Otherwise use $s|r|\le0.127\times10^{-6}$ by separation. In both cases $s(W-|D_2(\sigma)|)\le1.47\times10^{-11}$. On the support of $D_2$ the denominators are at least $0.095s$. Thus the norm here is bounded by
\[100\cdot1.47\times10^{-11}/2+ \frac{2\times10^{-12}a_1}{\pi\cdot0.095^2\sqrt{3\cdot4^3}}<0.74\times10^{-9}.\]

\phantomsection\label{Sec.more.profdiff}

For $\sigma\in I_s$, $D=D_-$, $r=r_-$, set
\[a_{s\sigma}=\frac{S_s-r}{1+r},\quad b=\frac{m-S}{1+S},\qquad P=b-(g'-S)=D_2-Sb .\]
Denote the endpoints of $I_s$ by $s_\pm$. The remaining part of $\lambda(c_0 N)'/v$ is
\begin{align}
	c_0\lambda\bigg\{&\pv\int_{I_s}\frac{(wP)'_\sigma}{D}\dd\sigma+
	\int_{I_s}\frac{a_{s\sigma}}D\big((wb)'_\sigma-rw'_\sigma\big)\dd\sigma\notag\\
	&\quad-\left[\frac{w_\sigma}D\{P_\sigma+a_{s\sigma}(b_\sigma-r)\}\right]_{\sigma=s_-}^{s_+}\bigg\}.\label{Eq.prof.Dloc}
\end{align}
In fact start with the full kernel $(1+m_\sigma)/(Y_s-Y_\sigma)$. After differentiation and integration by parts using the source variable, the integral and boundary terms have respective integrands
\[\frac{1+S_s}{1+r}\frac{(w(1+b))'_\sigma}D,\qquad \frac{1+S_s}{1+r}\frac{w_\sigma(1+b_\sigma)}D.\]
Remove the constant term and the term linear in $y,g$. Since $(1+S_s)/(1+r)=1+a_{s\sigma}$ and $a_{s\sigma}-(S_s-r)=-r a_{s\sigma}$, this gives \eqref{Eq.prof.Dloc}. For a smooth regular arc the differentiated truncation produces the two boundary terms on the deleted interval, which cancel those from integration by parts in the limit. For a locally $H^2$ arc first approximate in $H^2$ on the larger fixed interval described above. In the formula after integration by parts the singular term is a Hilbert transform of an $L^2$ derivative with a continuous target multiplier. The difference of the kernel from this principal term has size $O(|s-\sigma|^{-1/2})$ by the uniform $H^1$ bounds of the first derivatives, and converges off the diagonal. It follows by truncation and Schur's test that the integrals converge in $L^2$ on the smaller interval. This proves the weak derivative formula. In particular the second integral of \eqref{Eq.prof.Dloc} is absolutely convergent almost everywhere.

We need two local operator estimates
\begin{align}
	\left\|c_0\lambda_s\pv\int_{I_s}\frac{f_\sigma}D\dd\sigma\right\|_2
	&\le0.8\|\lambda f/v\|_2,\notag\\
	\left\||c_0|\lambda_s\int_{I_s}\frac{|a_{s\sigma} f_\sigma|}{|D|}\dd\sigma\right\|_2
	&\le0.00027\|L_{\log} \lambda f/v\|_2.\label{Eq.prof.Dops}
\end{align}
For the first one pass isometrically to $\dd x$ with input $\lambda_\sigma^{3/2} f_\sigma/v_\sigma$. The kernel is $c_0 Z/(x(s)-x(\sigma))$ where
\[Z=\left(\frac{\lambda_s}{\lambda_\sigma}\right)^{3/2} \frac{\lambda_\sigma(x(s)-x(\sigma))}{s-\sigma}\frac{v_\sigma}{v_s U},\qquad U=\frac{D}{v_s(s-\sigma)}.\]
Thus $|Z|\le1.6$. With $t=|x(s)-x(\sigma)|$, the first two factors together differ from one by at most $\exp(0.955t)-1$ since $|\partial_x\log\lambda|\le0.382$. By the bounds on $U$ in Subsection~\ref{Sec.prof.linear} and integration of $v'$,
\[|Z-1|\le \exp(0.955t)-1+1.064^{5/2}\cdot1.128 \{1.193(1.08t+0.0066\sqrt t)+\omega(t)\}\le3.8t+0.018\sqrt t .\]
The main term has norm at most $0.59$ as in \eqref{Eq.prof.skew}. The error by Schur's test has norm at most $(0.16\cdot3.8+0.8\cdot0.018)/\pi$, proving the first bound.

For the second, by \eqref{Eq.prof.dini} we have for $u=s$ and $u=\sigma$,
\[|a_{s\sigma}|\le\min\big\{A_0,2\times10^{-5}(1+u^{-2})\sqrt t\big\},\qquad A_0=123\times10^{-6}.\]
Indeed $\omega(t)\le0.282\sqrt t$, $1/(s\sqrt{\lambda_s})\le\sqrt{2.9}(1+s^{-2})$ and $\sigma/s\le1.049$. The integral of this minimum in $\dd t/t$ from zero to $0.16$ is at most $2A_0(1+2\log^+(1/u))\le4 A_0 L_{\log}(u)$. As $L_{\log}(s)/L_{\log}(\sigma)\le1.05$, the row and column bounds for the positive kernel in $\dd x$ after extracting $L_{\log}(\sigma)$ are both at most $1.6\cdot1.05\cdot4A_0/\pi<0.00027$. This proves \eqref{Eq.prof.Dops}.

Using \eqref{Eq.prof.df} we get
\begin{align*}
	|b|&\le98\times10^{-6},\enspace
	\|s b\|_2\le8.03\times10^{-9},\quad
	\|s\lambda b'\|_2\le8.11\times10^{-7},\quad
	\|s\lambda L b\|_2\le9.1\times10^{-9},\\
	\|sP\|_2&\le3.4\times10^{-13},\quad
	\|s\lambda P'\|_2\le7.4\times10^{-11},\quad
	\|s\lambda L P\|_2\le4\times10^{-13}.
\end{align*}
Here $b'=(m'-S'-bS')/(1+S)$, $P'=D_2'-S'b-Sb'$, and the bound of $\|s\lambda D_2'\|_2$ was given after \eqref{Eq.prof.df}. Thus the first term of \eqref{Eq.prof.Dloc} has norm bounded by
\[0.8\|\lambda(wP)'/v\|_2\le0.8\cdot1.87(7.4\times10^{-11}+4\times10^{-13}) <1.12\times10^{-10}.\]

For the term with $r w_\sigma'$ use $|r|\le\rho_\sigma$, where
\[\rho_s=\min\{80\times10^{-6},1.6\times10^{-8}/(s\sqrt{\lambda_s})\}.\]
Indeed for $\sigma\ge0.0059$ all points of the local interval between $\sigma$ and $s$ are above $0.0056$. Use \eqref{Eq.prof.beyond} and $1.35\cdot1.049\sqrt{1.064}<1.6$. Elsewhere the first number suffices. Splitting at $0.018$ gives
\[\|s\rho_s\|_{2,(0,4)}^2 \le(80\times10^{-6})^2\,0.018^3/3+(1.6\times10^{-8})^2(4+2.9/0.018).\]
With $\|\sqrt s\lambda_s\rho_s\|_\infty\le1.6\times10^{-8}$ we obtain $\|s\lambda L\rho\|_2<2.8\times10^{-7}$. Use the second estimate of \eqref{Eq.prof.Dops} with $|(wb)'|+\rho|w'|$. The bound for the second term of \eqref{Eq.prof.Dloc} is
\[0.00027\cdot12(8.11\times10^{-7}+9.1\times10^{-9}+2.8\times10^{-7}) <3.57\times10^{-9}.\]

Finally $\lambda_s|w_\sigma/D|\le15s$ at the two endpoints by $\lambda_s/|s-\sigma|\le6.65$ and $6.65\cdot1.128\cdot1.87\sqrt{1.049}<15$. For each endpoint, $\dd\sigma/\dd s\in[1/1.064,1.064]$ and $\|sr\|_2\le1.6\|sS\|_2$ by the argument for \eqref{Eq.prof.move}. Thus the two endpoints give at most
\[\frac{15}\pi\{1.049\sqrt{1.064}(\|sP\|_2+A_0\|s b\|_2)+1.6A_0\|sS\|_2\}<1.1\times10^{-11}.\]
The norm in \eqref{Eq.prof.Dloc} is therefore below $3.7\times10^{-9}$. Altogether
\[10^9\Omega_{\mathcal G}\le0.22+0.91+2.9+1.9+0.74+3.7<13.9 .\]
This completes the proof of (D) under the indicated checks.

\subsection{Consecutive turns and the invariant set}

\phantomsection\label{Sec.prof.normal}

We are left with (E). The estimate of the primitive between two consecutive turns and its estimate in the weighted space have different difficulties. In the first estimate one has to make use of the small distance of the two endpoints, even though the length of the arc joining them need not be small. For the second estimate one needs an additional cancellation in the quadratic terms.

Put $\beta=1+\ell$ and introduce the unknowns on the whole positive half-line
\begin{align}
	w&=(y-\Delta-\ell z)/\beta,\qquad j=(g+g_2-(2\ell+\ell^2)s)/\beta^2,\qquad
	e=2(\Delta-\ell c_X)/\beta,\notag\\
	Y&=c_X+\Delta+\beta(z+w),\qquad G=\beta^2(s+j),\qquad \xi=(w,j,e),\label{Eq.prof.xi}\\
	a_w&=w'/v,\qquad b=j',\qquad k=w/z,\qquad K=K_{s\sigma}=(w_s-w_\sigma)/(z_s-z_\sigma),\notag\\
	\mathfrak u&=(w/v)'-b=a_w-b-H_1 w,\qquad H_1=v'/v^2.\notag
\end{align}
The notation $w,b,k,K$ is used in this sense in the rest of this part. If $y,g,\Delta,\ell$ are multiplied by $\rho$, $g_2$ is multiplied by $\rho^2$. We write $\xi_1$ for the coefficient of $\rho$ and $\xi_\circ=\xi-\xi_1$. We use the same convention for the quantities linear in $\xi$. Thus
\begin{align}
	w_1&=y-\Delta-\ell z,\qquad j_1=g-2\ell s,\qquad
	\mathfrak u_1=u_T'+\ell+H_1(\Delta+\ell z),\notag\\
	w_\circ&=-\ell w,\qquad K_\circ=-\ell K,\qquad
	b_\circ=-(2\ell+\ell^2)b+\ell^2(\chi-1+s\chi').\label{Eq.prof.xione}
\end{align}
Here $\mathfrak u_1=u'$ on $(0,d)$. Using \eqref{Eq.prof.strongall} on $s\le a$ and $H_a>0.6745$ elsewhere gives
\begin{align}
	10^6|k_s|&\le\min(11,15 H_s),\qquad 10^6|b_s|\le\min(57,85 H_s),\notag\\
	10^6|a_w(s)|&\le\min(43,65 H_s),\qquad
	10^6|K_{s\sigma}|\le\min(82,122 H_{\max(s,\sigma)}),\notag\\
	10^{12}|b_\circ(s)|&\le139 H_s .\label{Eq.prof.xipoint}
\end{align}
For instance $K=(r_--\ell)/\beta$. At infinity, $w,j$ are in general only $O(s)$.

Define
\begin{align}
	\mathcal B(\xi)={}&\ol{z+w-\frac{s+j}{1+b}v(1+a_w)}-\mathcal A_+(\xi)\notag\\
	&-c_0\pv\int_0^\infty(1+b_\sigma)
	\left(\frac1{D(1+K)}+\frac1{z_\sigma(1+k_\sigma)}\right)\dd\sigma,\quad D=z_s-z_\sigma,\label{Eq.prof.Bxi}\\
	\mathcal A_+(\xi)={}&c_0\int_0^\infty(1+b_\sigma)
	\left(\frac1{X_s+X_\sigma+e+w_s+w_\sigma}
	-\frac1{c_X+X_\sigma+e+w_\sigma}\right)\dd\sigma .\notag
\end{align}
In particular the kernels are paired also when $\sigma$ tends to infinity. We prove that
\begin{equation}\label{Eq.prof.centerB}
	\mathcal B(0)=R,\qquad \beta\mathcal B(\xi)=R_h-c_{R_h},
\end{equation}
and that the same subtraction at the center holds for the first variation.

Indeed $R_h-\beta\mathcal B(\xi)$ is independent of $s$, as seen by taking the difference between two positive target values. The integral of $1/z_\sigma$ at zero exists by \eqref{Eq.prof.entgeo} and \eqref{Eq.prof.osc}. The other terms introduced by taking out the scale at zero have integrable upper bounds there. To prove the first identity it suffices to show that the mean of $\mathcal B(0)$ against $\epsilon^{-1}\psi(s/\epsilon)$ tends to zero for some smooth $\psi$ supported in $(1,2)$ with integral one. This argument avoids taking the limit separately on different turns. The transport term tends to zero in this mean by integration by parts in $s v_s=s z_s'$. The opposite arm term is $O(s)$.

In the remaining integral fix $M>4$. For $\sigma>M\epsilon$ the paired kernel is $O(\epsilon/\sigma^2)$, giving $O(1/M)$. For $0<\sigma<M\epsilon$ the integral of $1/z_\sigma$ tends to zero. Antisymmetrize the term $1/D$ and put $s=\epsilon x$, $\sigma=\epsilon y$. Its contribution before multiplication by $-c_0$ becomes
\[\frac12\int_0^M\int_0^M \frac{\epsilon(\psi(x)-\psi(y))}{z(\epsilon x)-z(\epsilon y)}\dd y\dd x .\]
The integrand is bounded uniformly for fixed $M$ by \eqref{Eq.prof.awaygeo}, which justifies the antisymmetrization. Remove $x,y$ within $\eta$ of zero and $|x-y|<\eta$, at cost $O_M(\eta)$. In the remaining region replace $z(\epsilon x)/\epsilon$ by $a_X x\exp(\ii(B_X/(\epsilon x)+\theta_0))$ and similarly for $y$. By \eqref{Eq.prof.refexp} the error tends uniformly to zero. The resulting continuous function of the two angles has mean zero on the two-torus, by simultaneous rotation. Its integral in $x,y$ tends to zero. Indeed approximate uniformly in the angles by trigonometric polynomials with continuous coefficients, then change variables to $1/x,1/y$ and apply the Riemann-Lebesgue lemma to each nonconstant term. Letting $\eta$ decrease to zero and then $M$ increase to infinity proves the first identity, since $R(0+)=0$.

Next $\mathcal B(\xi)-\mathcal B(0)$ tends to zero as $s\to0$. For the transport and opposite arm terms this follows from \eqref{Eq.prof.xipoint} and the lower bound on the opposite arm denominators. In the same arm integral the difference of the kernels is
\[\frac{m_0(K,b_\sigma)}{D}+\frac{m_0(k_\sigma,b_\sigma)}{z_\sigma}, \qquad m_0(t,b)=\frac{b-t}{1+t}.\]
For $\sigma\le2s$ the second integral and the first integral outside $I_s$ are $O(H_s)$ by \eqref{Eq.prof.invrow} and \eqref{Eq.prof.xipoint}. In the local principal value subtract the frozen value as in \eqref{Eq.prof.stronglocal}. The numerator is $O(H_s)$ and its difference from the diagonal value is $O(\min(H_s,s^{-2}\sqrt{|x(\sigma)-x(s)|}))$ by \eqref{Eq.prof.dini}. Hence this part is $O(sH_s(1+|\log s|))$. For $\sigma>2s$, use $K-k_\sigma=(k_s-k_\sigma)z_s/D$. The sum of the kernels is $O(sH_\sigma/\sigma^2)$, with integral $O(H_s)$. These proofs are unchanged for the linear terms, with $m_0$ replaced by $b_1-t_1$. The expansion at a fixed positive target follows by subtracting the diagonal value in the local principal value, with the remaining bounds at the two ends uniform for $0\le\rho\le1$. Thus \eqref{Eq.prof.centerB} and the assertion about the first variation follow, the derivative of the constant being $-c_F$ by \eqref{Eq.prof.lin}.

In particular $\mathcal B_2,\mathcal Q_2$ in \eqref{Eq.prof.normalized} are the remainders after subtracting the constant and linear terms from $\mathcal B(\xi)$ and $(1+a_w)\mathcal B(\xi)$, respectively.

Define
\begin{align*}
	M(t,b)&=(1+b)\log(1+t)-t,\qquad
	\Lambda(s,\sigma)=\log|1-z_s/z_\sigma|+\Re(z_s/z_\sigma),\\
	N(s,\sigma)&=M(K,b_\sigma)-M(k_\sigma,b_\sigma)
	+M_t(k_\sigma,b_\sigma)(k_s-k_\sigma)z_s/z_\sigma,\\
	E(s,\sigma)&=-\ell\{K-k_\sigma+(k_s-k_\sigma)z_s/z_\sigma\}.
\end{align*}
Here the complex logarithm takes value zero at $t=0$. Let $Q_+$ be the remainder of $(1+a_w)\mathcal A_+(\xi)$, and write $\mathfrak p(F)(s)=2\pi\int_0^s\Im(v F)\dd t$. Then
\begin{align}
	\mathcal P(s)={}&2\pi\int_0^s\Im\{v\ol{w_\circ}+w_\circ'\ol z+w'\ol w\}\dd t-\mathfrak p(Q_+)(s)\notag\\
	&+\int_0^\infty\{\Re(N(s,\sigma)+E(s,\sigma))+b_\circ(\sigma)\Lambda(s,\sigma)\}\dd\sigma .\label{Eq.prof.normP}
\end{align}
In fact in the transport term the expression containing $s+j$ is real after multiplication by $v(1+a_w)$. The primitive of the same arm integral before taking the remainder has integrand
\[(1+b_\sigma)\left\{\log\left|\frac{D(1+K)}{-z_\sigma(1+k_\sigma)}\right| +\Re\frac{z_s(1+k_s)}{z_\sigma(1+k_\sigma)}\right\}.\]
Subtracting the constant and linear terms gives exactly the last line of \eqref{Eq.prof.normP}, since $M_t(t,b)=(b-t)/(1+t)$ and $k_\circ=-\ell k$. The differentiation of the logarithm holds in distributions on any compact subinterval of positive targets, with the diagonal singularity interpreted by the symmetric principal value. Indeed after subtraction of the frozen singular term the derivative has an integrable bound $O(|s-\sigma|^{-1/2})$ locally. At zero terms containing $k_\sigma,b_\sigma$ are integrable by \eqref{Eq.prof.xipoint}. For $1/z_\sigma$ alone use the one-sided integral. At infinity the paired integrand and its derivative are $O_s(\sigma^{-2})$ uniformly on compact target intervals. The bounds below show that the right hand side of \eqref{Eq.prof.normP} tends to zero at the center, determining the integration constant.

We shall also use a formula without taking a primitive. Write
\[\mathcal C f(s)=\pv\int_0^\infty\frac{f(\sigma)}{D}\dd\sigma,\quad C_1=\mathcal C H_1,\qquad C_2=\mathcal C(1/z), \qquad m_2^*(t,b)=\frac{t(t-b)}{1+t}.\]
Then
\begin{align}
	C_1&=\frac{s\ol{v'}+R'}{c_0v}-\int_0^\infty\frac{\dd\sigma}{(X_s+X_\sigma)^2},\qquad
	c_0 z_s C_2=\ol z_s-s\ol v_s-R-\mathcal A_+(0),\label{Eq.prof.C12}\\
	\mathcal B_2={}&\ol{w_\circ-vj_\circ-sv(a_{w,\circ}-b_\circ)+
	sv\frac{(b-j/s)(a_w-b)}{1+b}}-[\mathcal A_+(\xi)]_{\ge2}\notag\\
	&+c_0\{w_\circ C_1+z\mathcal C(\mathfrak u_\circ/z)-\mathcal M\},\label{Eq.prof.normF}\\
	\mathcal M={}&\pv\int_0^\infty\left\{\frac{m_2^*(K,b_\sigma)}D+
	\frac{m_2^*(k_\sigma,b_\sigma)}{z_\sigma}\right\}\dd\sigma .\notag
\end{align}
For the first identity integrate by parts using $(1/v)'=-H_1$ to get $C_1=\operatorname{f.p.}\int D^{-2}\dd\sigma$ and differentiate $R$ as in Subsection~\ref{Sec.prof.primitive}. The boundary term $1/(v_\sigma D)$ vanishes at both ends. The second identity follows from \eqref{Eq.prof.centerB}. The transport term in \eqref{Eq.prof.normF} follows by direct expansion of the fraction. For the same arm use
\[\pv\int_0^\infty\left(\frac{K-b_\sigma}D+\frac{k_\sigma-b_\sigma}{z_\sigma}\right)\dd\sigma =w_s C_1+z_s\mathcal C(\mathfrak u/z) .\]
Indeed the terms with $w_\sigma$ are integrated by parts using $\mathfrak u=(w/v)'-b$, with boundary values of $(w_\sigma/v_\sigma)(1/D+1/z_\sigma)$ equal to zero. At the diagonal the divergent terms in the two finite parts cancel, as follows also by Taylor expansion with remainder $o(|s-\sigma|)$ for $w/v$ locally. Substituting $\xi_\circ$ in this identity proves \eqref{Eq.prof.normF}.

\phantomsection\label{Sec.prof.adj}

We prove the last two inequalities of \eqref{Eq.prof.normalbd}. Let $0<s\le0.56d$ and let $p$ be the preceding point with the same angle or zero. Write $H=H_s$, $h=s-p$, $\delta_p U=U(s)-U(p)$, and take $z_0=w_0=0$ at the endpoint. We estimate the difference of the two sides of \eqref{Eq.prof.normP} in units of $10^{-12}h H$. In particular, for $p=0$ we estimate the right hand side itself.

Write $N=N_1+N_2$, where $N_2$ is the term with $M_t$. Put
\[X_1=122,\quad X_2=159,\quad Y_1=15,\quad Y_2=100.1,\quad B_1=57,\quad T=2^\alpha/\alpha.\]
Thus the bounds for $10^6|K|$ at both targets and $10^6|M_t(k_\sigma,b_\sigma)|$ are $\min(82,X_2 H)$ and $Y_2 H_\sigma$, respectively, by \eqref{Eq.prof.xipoint}. Also $\int_0^{2s}H_\sigma\dd\sigma/\sigma\le T H$. We obtain the following bounds for the integrals
\begin{equation}\label{Eq.prof.nadj}
	\begin{array}{|c|r|r|r|r|}\hline
&N_1&N_2&E&b_\circ\Lambda\\ \hline
p=0&34000&12500&500&1900\\ \hline
p>0&255000&50000&2500&4400 .\\ \hline
\end{array}
\end{equation}

For $p=0$ use $|M(t,b)|\le1.001(|t|^2/2+|t b|)$. In the term $k_s z_s/z_\sigma$ of $E$ retain the sign in integrating $1/z_\sigma$ and use \eqref{Eq.prof.adjint}. For $\Lambda$ use
\[|\Lambda(s,\sigma)|\le2\cdot1.162/x+\log(2.724/|1-x|),\qquad x=\sigma/s\le2 ,\]
by the triangle inequality and $|D|\ge0.19|s-\sigma|$. Thus the four entries of the first row bound, respectively,
\begin{align*}
	&2\cdot1.001\{(41+B_1)X_2+(5.5+B_1)Y_1\,2^\alpha\},\\
	&Y_2 Y_1(1+2^\alpha)\cdot0.237 T/0.232,\\
	&0.8\{2(X_2+Y_1\,2^\alpha)+0.237 Y_1(1+T/0.232)\},\\
	&139\{2.324 T+2^{1+\alpha}(1+\log 2.724)\}.
\end{align*}
In $N_2$ we used $H^2\le H$.

For $p>0$ we have
\[|\delta_p K_{\cdot\sigma}|\le \frac{0.240 h (X_1+X_2)H\cdot10^{-6}} {\max(|z_s-z_\sigma|,|z_p-z_\sigma|)} .\]
Indeed use $\delta_p w=K_{sp}\delta_p z$ and take the larger of the two denominators when subtracting the ratios. Along the segment between them $|M_t|\le140\times10^{-6}$. Also $|\delta_p(w-k_\sigma z)|\le0.240 h(X_1 H+Y_1 H_\sigma)10^{-6}$. Thus the four entries of the second row bound
\begin{align*}
	&0.240(X_1+X_2)\cdot140\cdot27,\qquad
	Y_2\cdot0.240(X_1+Y_1)T/0.232,\\
	&0.8\cdot0.240\{(X_1+X_2)\cdot27+X_1+Y_1 T/0.232\},\\
	&139(21\cdot2^\alpha+0.240 T/0.232).
\end{align*}
Here we applied \eqref{Eq.prof.adjint} to $\delta_p K$ and the difference of the two logarithms. In front of the latter difference use $H_\sigma\le2^\alpha H$. The other term in $\Lambda$ is integrated with the weight $H_\sigma/\sigma$.

Write $E_s^*=K_{s\sigma}-k_\sigma=(w_s-k_\sigma z_s)/D$. We have
\begin{align*}
	N(s,\sigma)&=M_t(k_\sigma,b_\sigma) z_s E_s^*/z_\sigma+
	M(k_\sigma+E_s^*,b_\sigma)-M(k_\sigma,b_\sigma)-M_t(k_\sigma,b_\sigma)E_s^*,\\
	E(s,\sigma)&=-\ell z_s E_s^*/z_\sigma .
\end{align*}
By $|D|\ge0.095\sigma$,
\[10^6 |E_s^*|\le75(s/\sigma) H_\sigma,\qquad 10^6 |\delta_p E^*|\le442(h/\sigma) H_\sigma .\]
Indeed $0.237\cdot30/0.095<75$, and $0.240(X_1+Y_1+75/2)/0.095<442$ by subtracting the two ratios. The first estimate also applies at $p$. Along the segment between the two values the derivative of the Taylor remainder is bounded by $1.001\max(|E_p^*|,|E_s^*|)$, since $|M_{tt}|\le1.001$. Moreover
\[|\Lambda(s,\sigma)|\le1.62(s/\sigma)^2,\qquad |\delta_p\Lambda(\cdot,\sigma)|\le\frac{0.240\cdot0.237}{0.204\cdot0.095}\frac{h s}{\sigma^2}.\]
For the first bound expand the logarithm with $|z_s/z_\sigma|\le1.162s/\sigma$. For the second integrate along the radial segment from $z_p$ to $z_s$. Its points $\zeta$ satisfy $|z_\sigma-\zeta|\ge0.095\sigma$ by $|z_\sigma|\ge0.225\sigma$ if $\sigma\le0.05$ and $s/\sigma\le0.56d/0.05$ otherwise.

Since $\int_{2s}^\infty sH_\sigma\dd\sigma/\sigma^2\le 2^{\alpha-1}H/(1-\alpha)<1.038 H$, the two bounds in the units of \eqref{Eq.prof.nadj} are
\begin{align*}
	&1.038\left\{(Y_2+0.8)\frac{75\cdot0.237}{0.204}+
	\frac{1.001\cdot75^2}2+139\cdot1.62\right\}<12500,\\
	&1.038\left\{(Y_2+0.8)\frac{442\cdot0.237+75\cdot0.240}{0.204}
	+1.001\cdot75\cdot442+139\frac{0.240\cdot0.237}{0.204\cdot0.095}\right\}<99000 .
\end{align*}

For $0\le t\le1$ set $\zeta_t=z_p+t\delta_p z$, $w_t^*=w_p+t\delta_p w$ and
\[k_t^*=w_t^*/\zeta_t,\qquad r_c^*=\frac{e+w_\sigma}{c_X+X_\sigma},\qquad r_t^*=\frac{e+w_\sigma+w_t^*}{c_X+X_\sigma+\zeta_t}.\]
For $p=0$ take $K_{sp}=k_s$ and a limit for $t=0$. The field on the opposite arm is holomorphic in the target position on the disk of radius $0.002$ about the center in the normalized coordinates. The arc and the line segment lie in this disk. We can therefore evaluate the difference of $\mathfrak p((1+a_w)\mathcal A_+)$ by integration on the line segment. Bringing the two kernels to a common denominator gives
\[-2\pi\Im\left\{c_0\delta_p z \int_0^1\int_0^\infty\frac{\zeta_t}{(c_X+X_\sigma)(c_X+X_\sigma+\zeta_t)} \frac{(1+K_{sp})(1+k_t^*)(1+b_\sigma)}{(1+r_c^*)(1+r_t^*)}\dd\sigma\dd t\right\}.\]
The remainder of the last fraction gives $\delta_p\mathfrak p(Q_+)$ in this formula.

Since the endpoints have the same angle, $10^6|k_t^*|\le11$. Also
\[r_t^*=\frac1\beta\left(-\ell+\frac{(1-t)y_p+t y_s+y_\sigma}{c_X+X_\sigma+\zeta_t}\right)\]
with $y_p=\Delta$ if $p=0$. Thus $10^6|r_t^*|,10^6|r_c^*|\le0.9$, using $|c_X+X_\sigma+\zeta_t|\ge0.259$ and also $\ge0.89\sigma$ for $\sigma>4$. The sum of the moduli of the four increments apart from $b_\sigma$ is at most $95\times10^{-6}$. Each of their remainders before inversion is the increment times $-\ell$. Expansion of the two reciprocals gives the bound
\[10^{-12}\{1.001(95^2+57\cdot95)+0.8\cdot95+139\}\]
for the remainder of the fraction. After multiplication of the braces by $0.240\cdot0.237 d(4/0.259^2+1)$ we get less than $300$ since $s/d\le H$. The first integral in \eqref{Eq.prof.normP} costs at most
\[2\pi\cdot0.70\cdot0.237\{0.8(15+65)+43\cdot15\}<750\]
in the same units by \eqref{Eq.prof.xipoint}.

In particular the right hand side of \eqref{Eq.prof.normP} tends to zero, as required. Adding the bounds gives $62450$ for $p=0$ and $411950$ for $p>0$, proving the last two inequalities of \eqref{Eq.prof.normalbd}.
\phantomsection\label{Sec.prof.amount}

For a set $E\subset(0,\infty)$ we use the notation
\[[f]_E^2=d\int_E |f|^2\frac{\dd s}{s^2},\qquad [f]=[f]_{(0,d)} .\]
As in Subsection~\ref{Sec.prof.norm} take $I=(0,\delta)$, $O=(\delta,\infty)$. We will prove
\begin{equation}\label{Eq.prof.newweight}
	\begin{array}{|c|r|r|r|r|}\hline
&[k]_E&[\mathfrak u]_E&[b]_E&[a_w]_E\\ \hline
I&4.7&3.76&8.1&16.7\\ \hline
I,\ \xi_\circ&3.5&11&13.8&13\\ \hline
O&1.94&3.3&1.65&1.05\\ \hline
O,\ \xi_\circ&1.5&4.6&3&0.8\\ \hline
\end{array}
\end{equation}
The first and third rows are upper bounds in units of $10^{-6}$, valid both for $\xi$ and $\xi_1$. The second and fourth are in units of $10^{-12}$. In particular the first row for $\xi_1$ gives \eqref{Eq.prof.prod}.

Put
\[(L_e,D_e,L_i)=10^{-6}(0.73,0.62,1.12),\qquad B_c=0.237d L_i,\qquad \zeta=1.000003 .\]
By \eqref{Eq.prof.energy} we may take $3.6\times10^{-6},6.8\times10^{-11},1.25\times10^{-10}$ for $\mathfrak y,P,E$, respectively. We first give the pointwise bounds needed in the estimates of the weighted norms. With $V_0(s)=1+\log^+(d/s)/6$,
\begin{align}
	10^6(|k|,|b|,|a_w|,|K|)&\le(6.65,52,40,77),\qquad
	10^6|k|\le2.16\quad(s\in O),\notag\\
	10^6(V_0|k|,|j|/s)&\le(7.85,2.10)\qquad (s<d).\label{Eq.prof.npoint}
\end{align}
In the first line, for arguments at most $a$, the four bounds can be replaced by $(9.71,52,37,71)$ times $H_s$, with $H_{\max(s,\sigma)}$ in the last bound. In fact the latter estimates follow from \eqref{Eq.prof.neargeom}, and the estimates for $b,a_w,K$ outside from \eqref{Eq.prof.geom}. Recall
\[w_1=n(u)-(1-\chi)\mathcal T_s W_b=Z-(1-\chi\mathcal T_s)W_b, \qquad j_1=-a(u)-(1-\chi)a(b_0),\]
where $W_b=\Delta+\ell z$, $b_0=W_b/v$ and $Z=n(u_T)$. On $[a,d]$ we have by \eqref{Eq.prof.awaytable}
\[|k|\le\zeta\frac{1.7\times10^{-9}+1.001\cdot0.237(L_e s+D_e d)}{0.232s}.\]
On $(d,\delta)$ take $\zeta(10^{-9}/(0.232d)+1.001\cdot0.237 L_i/0.232)$. On $O$ take $\zeta(1.001 L_i+1.6\times10^{-9}/(0.225\delta))$ up to $0.05$ and replace the last term by $1.94\times10^{-9}/(0.204\cdot0.05)$ beyond $0.05$. Here we used the estimates of $Z$ in the proof of \eqref{Eq.prof.beyond}. Finally $V_0(s)H_s$ increases for $s<a$ and $|j|/s\le\zeta^2(1.001\mathfrak y/\sqrt3+1.5 B_c+L_e^2)$ for $s<d$.

To prove \eqref{Eq.prof.newweight} first take $\xi_1$. With $r=0.35$ put
\[s_1=\sqrt{1/r-1},\quad s_2=\sqrt{1/r-0.8},\quad s_3=\sqrt{1/r-1/0.8},\quad s_4=1.4\sqrt{2/(27r^3)} .\]
Thus $[(1-\chi)/\eta]\le s_4$ by $1-\chi\le1.4\log^+(\eta/r)$. The angle between $n(u)$ and $\mathcal T_s W_b$ has cosine bounded in absolute value by $0.1$. Since $|n(u)/z|\le1.041 B_X|\Im u|/s^2$ and $|H_1 z|\le1.11$ on $I$, we obtain
\begin{align*}
	[k_1]^2&\le1.1\{(1.041\mathfrak y)^2+(1.001\cdot0.237/0.232)^2(L_e s_1+D_e s_4)^2\},\\
	[b_1]&\le1.01\mathfrak y+1.001 L_e s_1+5.05 B_c s_4/d+2.1 B_c s_3,\\
	[a_{w,1}]&\le[b_1]+\mathfrak y+1.11[k_1].
\end{align*}
For the second inequality use the expression for $j_1$ and the bound for $a(b_0)'$ in Subsection~\ref{Sec.prof.small}. The coefficient $1.01$ for $a(u)'$ follows as in \eqref{Eq.prof.Tcost}. On $(d,\delta)$ we have $[1]_{(d,\delta)}=\sqrt{0.2}$ and
\[10^6(|k_1|,|b_1|,|a_{w,1}|)\le(1.92,7.97,7.24),\qquad [\mathfrak u_1]_{(d,\delta)}\le P/d^{3/2}+(L_e+4.68 B_c/d)\sqrt{0.2}\]
by \eqref{Eq.prof.awaytable} and \eqref{Eq.prof.xione}. In particular on $I$ the four bounds for $\xi_1$ before rounding to the first row are $10^{-6}(4.630,3.749,7.947,16.082)$.

For $O$ we have $[sH_1]_O\le\sqrt{0.8}(5.65+1.01\cdot0.012)<5.07$ by \eqref{Eq.prof.hgeom}. Using $|W_b|\le0.245 L_i s$ up to $0.05$ and $|W_b|\le L_i s$ beyond, we obtain
\begin{align*}
	[\mathfrak u_1]_O&\le\sqrt d P/\delta^2+L_e\sqrt{0.8}\\
	&\quad+L_i\left\{5.65\sqrt{0.245^2(0.8-d/0.05)+d/0.05}+1.01\cdot0.012\sqrt{0.8}\right\},\\
	[b_1]_O&\le1.30 E\sqrt d/\delta^2+2 L_e\sqrt{0.8},\qquad
	[a_{w,1}]_O\le1.82 E\sqrt d/\delta^2+L_e\sqrt{0.8}.
\end{align*}
With the pointwise estimate for $k_1$ as above this gives $10^{-6}(1.912,3.247,1.555,1.001)$ for the four entries.

The differences are given by
\begin{align*}
	k_\circ&=-\ell k_1/\beta,\qquad a_{w,\circ}=-\ell a_{w,1}/\beta,\\
	\beta^2 b_\circ&=-(2\ell+\ell^2)b_1+\ell^2(\chi-1+s\chi'),\\
	\beta^2\mathfrak u_\circ&=-\ell\beta\mathfrak u_1+\ell b_1-\ell^2(\chi-1+s\chi').
\end{align*}
The weighted norms of $\chi-1+s\chi'$ are bounded by $s_2+1.4s_3$ and $\sqrt{0.8}$ on $I,O$, respectively. These give the other two rows of \eqref{Eq.prof.newweight}, proving all the asserted bounds.

In this subsection the target interval is $(0,d)$ and the operator norms are on $L^2(\dd s)$, unless otherwise indicated. We need the following bounds
\begin{align}
	s|C_1|&\le20,\qquad |z_s C_2|\le4.5,\notag\\
	\left\|\frac{\sigma\bm1_{\sigma\in I\setminus I_s}}{D^2}\right\|&\le138,\qquad
	\left\|\frac{\sigma\bm1_{\sigma\in O}}{D^2}\right\|\le75,\label{Eq.prof.normops}\\
	s\int_{\sigma\notin I_s}\frac{|z_\sigma H_1(\sigma)|}{|D|^2}\dd\sigma
	&\le520\,V_0(s).\notag
\end{align}
For the first line we use \eqref{Eq.prof.C12}, $s^2|v'/v|\le3.01$ and the bounds $|R|\le2\times10^{-9}$, $|R'|\le0.15$ on $(0,d)$ from \eqref{Eq.refpoint}. Indeed $|\mathcal A_+(0)|\le|z_s|(4/0.259^2+1)/(2\pi)$.

By the proof of Lemma~\ref{Lem.prof.Cauchy}, the operator with kernel $\bm1_{\sigma\in I\setminus I_s}/|D|$ has norm at most $4/0.232+11.16<28.5$, since the difference kernel was estimated in absolute value. For $s,\sigma\in I$ we have the improved bound $|D|\ge0.205|s-\sigma|$. For ratios between $1/3$ and $3$ this follows from \eqref{Eq.prof.arcgeo} and $0.94\cdot0.232\sqrt3\log(3)/2>0.205$. Otherwise use the difference of the radii. Apply Lemma~\ref{Lem.prof.disk} to the numerator $\sqrt{s\sigma}$ with $y=0$. For $\sigma\le3s$ we have $|\sigma-\sqrt{s\sigma}|\le0.635|\sigma-s|$. For $\sigma>3s$ add $0.365|\sigma-s|$ to this bound and use $|D|\ge0.153\sigma$. The operator $\int_{3s}^\infty |f(\sigma)|\dd\sigma/\sigma$ has norm at most $2/\sqrt3$ by Minkowski's inequality. Thus the first operator in \eqref{Eq.prof.normops} has norm at most
\[34+\frac{0.635\cdot28.5}{0.205}+\frac{0.365\cdot2}{\sqrt3\cdot0.205\cdot0.153}<138 .\]
For the other operator use $|D|\ge0.18(\sigma-s)$ and the square integral bound
\[\frac1{0.18^4}\int_0^{0.8}\int_1^\infty\frac{y^2\dd y\dd t}{(y-t)^4} =\frac{16+\log5}{3\cdot0.18^4}<75^2 .\]

For the last line of \eqref{Eq.prof.normops} first take $\sigma\in I$. The proof of \eqref{Eq.prof.square} applies on $s/2<\sigma<2s$ when both arguments belong to $I$. Indeed only the ratio and the two bounds in \eqref{Eq.prof.arcgeo} were used in the turn integral. On the two remaining intervals use the difference of the radii. As $|z_\sigma H_1(\sigma)|\le1.11$ here, this gives the bound
\[1.11\left(250 V_0(s)+\frac{0.5}{0.232\cdot0.1135}+\frac1{0.232\cdot0.227}\right).\]
On $O$ take $|z_\sigma L_0(\sigma)/v_\sigma|\le1.385$ up to $0.05$ and $\le5.65$ beyond. For the part with $L_1$ use $s^2\int_\delta^\infty\sigma/(\sigma-s)^4\dd\sigma\le16(1/2+4/3)$. Thus by the Cauchy-Schwarz inequality the additional bound is
\[\frac1{0.18^2}\left(4\cdot1.385+\frac{5.65d}{0.05-d}+1.01\cdot0.012\cdot4\sqrt{1/2+4/3}\right),\]
proving \eqref{Eq.prof.normops}.

Finally define $\mathcal C_{\loc}$ by restriction of $\mathcal C$ to $I_s$, and $\mathcal H$ by the positive kernel $\bm1_{\sigma\in I_s}|K-a_w(s)|/|D|$. We have
\begin{equation}\label{Eq.prof.knorm}
	[\mathcal C_{\loc} f]\le0.05[f]_I,\qquad [\mathcal H f]\le5.6\times10^{-5}[f]_I,\qquad [\mathcal H1]\le7\times10^{-5}.
\end{equation}
For the first bound multiply the kernel by $\sigma/s$. Use the bound $4.14\delta/0.67<0.044$ by \eqref{Eq.prof.Cnear}. The difference is bounded by $1.128/0.67$ and the row and column lengths are at most $0.12\delta^2$.

For the other estimates, $\|s\lambda a_w'\|_{2,I}\le2.5\times10^{-7}$ by \eqref{Eq.prof.geom} and \eqref{Eq.prof.df}, using $a_w'=(y''/v-LS)/\beta$. Set $t=|x(s)-x(\sigma)|/0.16$. Then
\[|K-a_w(s)|\le\min\{\mu_0,1.5\times10^{-6}s^{-2}\sqrt t\},\qquad \mu_0=1.2\times10^{-4}.\]
The first bound follows from \eqref{Eq.prof.npoint}. For the second integrate $a_w'$ by the Cauchy-Schwarz inequality as in \eqref{Eq.prof.dini} and use the ratio of arc to chord. The coefficient is bounded by
\[1.35\sqrt{0.16\cdot1.064}\cdot2.5\times10^{-7}\cdot1.049\cdot1.064\sqrt{2.901}<1.5\times10^{-6} .\]
The row integral and, with $s$ replaced by $\sigma$, the column integral are bounded by
\[7.6 s\mu_0\left(1+\log\frac{1.11\cdot1.5\times10^{-6}}{\mu_0 s^2}\right).\]
Indeed on each side use $|\dd\sigma|/|D|\le1.90s\dd t/t$ in absolute value, with the same estimate for the column after interchanging the variables. The factor $1.11$ accounts for $s^{-2}$ in the column bound. Taking $s=\delta$ and multiplying by $1.049$ for the weight gives the second estimate by Schur's test. Taking the weighted norm of the row bound amounts to replacing $s$ by $d$ and adding $2\sqrt2$ in the parentheses as an upper bound. This proves the third estimate.
\phantomsection\label{Sec.prof.last}

Let $\mathcal J(s)=\int_0^\infty N(s,\sigma)\dd\sigma$, with $N$ as in \eqref{Eq.prof.normP}. We treat the quadratic terms of $\mathcal M$ and $\mathcal J$ as functions of the independent variable $\xi$. Denote them by $\mathcal M_2,\mathcal J_2$, respectively. Thus in \eqref{Eq.prof.normF} replace $m_2^*(t,b)$ by $m_2(t,b)=t(t-b)$, and in $N$ replace $M(t,b),M_t(t,b)$ by $M_2(t,b)=tb-t^2/2$, $b-t$, respectively.

\begin{lemma}\label{Lem.prof.quad}
	For $s\le d$ we have
	\begin{align}
		\frac{\mathcal M_2}{z_s}={}&\mathcal C\left(\frac{k\mathfrak u}z+\frac12 H_1 k^2\right)
		+\frac12 k_s^2 C_1\notag\\
		&+\pv\int_0^\infty\frac{(k_s-k_\sigma)\mathfrak u_\sigma+
		z_\sigma H_1(\sigma)(k_s^2-k_\sigma^2)/2}{D^2}\dd\sigma,\label{Eq.prof.normM2}\\
		\frac{\mathcal J_2}{z_s^2}={}&\mathcal C\left(\frac{k\mathfrak u}z+\frac12 H_1 k^2\right)
		-k_s\mathcal C(\mathfrak u/z)-\frac12 k_s^2 C_1 .\label{Eq.prof.normJ2}
	\end{align}
\end{lemma}

\begin{proof}
	Recall $\partial_\sigma K=v_\sigma(K-a_w(\sigma))/D$ and $k'=v(a_w-k)/z$. Integrating $\partial_\sigma(K^2-k_\sigma^2)/(2v_\sigma)$ by parts gives
	\[\mathcal M_2=\pv\int_0^\infty\left\{\left(\frac K D+\frac{k_\sigma}{z_\sigma}\right) (a_w-b)_\sigma+\frac12 H_1(\sigma)(K^2-k_\sigma^2)\right\}\dd\sigma .\]
	At infinity use $K-k_\sigma=(k_s-k_\sigma)z_s/D$, at zero use $1/v_\sigma\to0$, and on the two sides of $s$ use the common limit of $K$. Substitute $a_w-b=\mathfrak u+H_1 k z$. Dividing by $z_s$ and collecting terms gives
	\[\mathcal C(k\mathfrak u/z+H_1 k^2) +\pv\int_0^\infty\frac{(k_s-k_\sigma)\mathfrak u_\sigma+ z_s H_1(\sigma)(k_s^2-k_\sigma^2)/2}{D^2}\dd\sigma .\]
	Writing $z_s=z_\sigma+D$ in the last numerator gives \eqref{Eq.prof.normM2}. A possibly conditionally convergent term at zero in this computation is $H_1(\sigma)/D^2$. It is integrated by parts using $H_1=-(1/v)'$, so that the derivative of $D$ cancels $1/v$.

	For the primitive we have
	\[\frac{\mathcal J_2}{z_s^2} =\int_0^\infty\left\{\frac{(k_s-k_\sigma)(b_\sigma-k_\sigma)}{z_\sigma D} -\frac{(k_s-k_\sigma)^2}{2D^2}\right\}\dd\sigma.\]
	Integrate the last term by parts. The boundary values of $(k_s-k_\sigma)^2/(v_\sigma D)$ vanish at both ends and at the diagonal. This gives
	\[\pv\int_0^\infty\frac{k_s-k_\sigma}D \left\{\frac{(b-a_w)_\sigma}{z_\sigma}-\frac12 H_1(\sigma)(k_s-k_\sigma)\right\}\dd\sigma .\]
	Substitute the formula for $a_w-b$ once more to obtain \eqref{Eq.prof.normJ2}.
\end{proof}

In the rest of the proof let $K_i,U_i,B_i,S_i$ be the four bounds in the first row of \eqref{Eq.prof.newweight} including the factor $10^{-6}$, and let the subscript $o$ denote the third row. Similarly use $D_k,D_u,D_b,D_s$ for the second row, and $D_k',D_u',D_b',D_s'$ for the fourth. Put
\begin{align*}
	(k_*,k_o,b_*,a_*,\rho,j_*,k_v)&=10^{-6}(6.65,2.16,52,40,77,2.10,7.85),\\
	z_*&=0.237,\quad z_i=0.232,\quad z_o=0.204,\quad H_i=4.68,\quad H_o=5.07 .
\end{align*}
Thus $k_v$ bounds $V_0|k|$ on $(0,d)$, $H_i$ bounds $s|H_1|$ on $I$ and $H_o$ bounds $[sH_1]_O$. For the first term on the right of \eqref{Eq.prof.normM2}, Lemma~\ref{Lem.prof.Cauchy} gives
\begin{align*}
	\sqrt d\left\|\mathcal C\left(\frac{k\mathfrak u}z+\frac12 H_1 k^2\right)\right\|_{2,(0,d)}
	&\le M_C=20(k_* U_i/z_i+H_i k_* K_i/2)\\
	&\quad+18(k_o U_o/z_o+H_o k_o^2/2).
\end{align*}
In particular by \eqref{Eq.prof.normJ2} and \eqref{Eq.prof.normops},
\[[\mathcal J_2/s]\le z_*^2\{M_C+k_*(20U_i/z_i+18 U_o/z_o)+10 k_* K_i\} <0.498\times10^{-9}.\]

We estimate $[\mathcal M_2]$ in four steps. For the first line of \eqref{Eq.prof.normM2} multiplied by $z_s$ the bound is $z_*(M_C+10 k_* K_i)$. For the part with $\mathfrak u_\sigma$ outside $I_s$ use the two operator bounds in \eqref{Eq.prof.normops}. After extracting the factor $\sigma$ in those operators the source is estimated with $\mathfrak u_\sigma/\sigma$. We obtain
\[z_*\{138\cdot2 k_* U_i+75(k_*+k_o)U_o\}.\]
For the part with $H_1$ outside $I_s$ use the same two operator bounds for $k_\sigma^2$. For $k_s^2$ use the last line of \eqref{Eq.prof.normops} together with $V_0|k|\le k_v$. This gives
\[\frac12 z_*\{1.11\cdot138 k_* K_i+75 H_o k_o^2+520 k_v K_i\}.\]
The integral over $I_s$ after multiplication by $z_s$ is
\[\pv\int_{I_s}\frac{(K-k_\sigma)(a_w-b)_\sigma}D\dd\sigma +\int_{I_s}\frac{(K-k_\sigma)^2 z_\sigma H_1(\sigma)}{2z_s}\dd\sigma .\]
Replace $K$ in the first term by $a_w(s)$ and use $\mathcal H$ of \eqref{Eq.prof.knorm} for the difference. In the second term use $|I_s|\le0.12s^2$. Their sum is bounded in the weighted norm by
\[\{5.6\times10^{-5}+0.05(a_*+k_*)\}(U_i+1.11K_i) +\frac{1.11\cdot0.12}{2 z_i}(\rho+k_*)^2 d .\]
Thus the four contributions to $10^9[\mathcal M_2]$ are bounded by $1.132,2.153,3.052,0.535$, respectively.

Let $F_3=m_2^*-m_2$ and $J_3=M-M_2$. For $|t|\le x\le\rho$ and $|b|\le b_*$ we have
\begin{align*}
	|F_3(t,b)|&\le F(x)=\frac{x^2(x+b_*)}{1-x},\qquad
	|\partial_t F_3(t,b)|\le F'_*=\frac{3\rho^2+2\rho b_*+F(\rho)}{1-\rho},\\
	|J_3(t,b)|&\le J(x)=\frac{x^2(x/3+b_*/2)}{1-x},\qquad
	|\partial_t J_3(k_\sigma,b_\sigma)|\le J'_*=\frac{k_*(k_*+b_*)}{1-k_*},\\
	|\partial_t^2 J_3(t,b)|&\le J''_*=\frac{2\rho+\rho^2+b_*}{(1-\rho)^2}.
\end{align*}
These follow from the geometric and logarithmic series, or by direct differentiation. Here $F(x),J(x)$ are only scalar upper bounds. Write $H^0(s)=\min(1,(s/a)^\alpha)$. By the pointwise estimates following \eqref{Eq.prof.npoint}, when evaluated at $K,b_\sigma$ these bounds for the functions and their first and second derivatives can include extra factors $H^0(\max(s,\sigma))^j$ with $j=3,2,1$, respectively. When evaluated at $k_\sigma,b_\sigma$ use $H^0(\sigma)$ instead. Put $c_*=a/(2d)$. Then
\begin{align*}
	[H^0(2s)^3]^2&\le A_3^2=\frac1{c_*}\left(1+\frac1{6\alpha-1}\right),\\
	[H^0(2s)^3\sqrt{V_0(s)}]^2&\le A_V^2=
	(1+\tfrac16\log(1/c_*))A_3^2+\frac1{6c_*(6\alpha-1)^2}.
\end{align*}

For $\sigma\le2s$ first exclude $I_s$ in the term with $D$ in $\mathcal M-\mathcal M_2$. In $\mathcal J-\mathcal J_2$ keep the whole interval. The respective bounds for $[\mathcal M-\mathcal M_2]$ and $[(\mathcal J-\mathcal J_2)/s]$ on these parts are
\begin{align*}
	&F(\rho)\left\{\frac{0.5}{0.1135} A_3+\sqrt{550}A_V\right\}
	+\frac{F(k_*)}{z_o}\left\{\frac1{3\alpha}+\log\frac1{c_*}\right\} A_3,\\
	&\left\{2(J(\rho)+J(k_*))+\frac{z_*}{z_o}J'_*\cdot2k_*
	\left(\frac1{2\alpha}+\log\frac1{c_*}\right)\right\} A_3 .
\end{align*}
For the first bound separate $\sigma<s/2$ where $|D|\ge0.1135 s$. For $s/2\le\sigma\le2s$ off the strip, $s$ times the integral of $|D|^{-2}$ up to $\delta$ is at most $250 V_0(s)$ as in \eqref{Eq.prof.normops}. Above $\delta$ use $s/((\delta-s)0.19^2)\le111$. This gives the coefficient $\sqrt{550}$ by the Cauchy-Schwarz inequality. The other terms follow by integrating powers of $H^0(\sigma)$, using $|k_s-k_\sigma|\le2k_* H^0(2s)$.

For $\sigma>2s$ use $|D|\ge\gamma\sigma$, $\gamma=0.085$. Put $K_c=|(K_i,K_o)|$, $K_+=K_i/2+\sqrt2 K_c$. By Minkowski's inequality,
\[\left[s\int_{2s}^\infty |f(\sigma)|\frac{\dd\sigma}{\sigma^2}\right]\le\sqrt2[f]_{(0,\infty)} .\]
In $\mathcal M-\mathcal M_2$ subtract $F_3(k_\sigma,b_\sigma)$ in the numerator of the term with $D$ before bounding its difference with $F_3(K,b_\sigma)$. In $\mathcal J-\mathcal J_2$ use the first order Taylor expansion of $J_3$ at $k_\sigma$, as in Subsection~\ref{Sec.prof.adj}. Thus using $K-k_\sigma=(k_s-k_\sigma)z_s/D$ and $|k_s-k_\sigma|^2\le2k_* |k_s-k_\sigma|$ yields
\[\frac{z_* F'_*}{\gamma^2}K_+ +\frac{\sqrt2 z_* k_*(k_*+b_*)}{z_o\gamma(1-k_*)}K_c,\qquad z_*^2 K_+\left(\frac{J'_*}{z_o\gamma}+\frac{J''_* k_*}{\gamma^2}\right)\]
for the two bounds, respectively.

It remains to treat the local term with $D$ in $\mathcal M-\mathcal M_2$. Freeze $K$ to $a_w(s)$ in $F_3$ and use \eqref{Eq.prof.knorm} for the difference. Since $F_3(t,b)=-t^2(t-b)/(1+t)$ and $|\mathcal C_{\loc}1|\le2s$, this gives the bound
\[7\times10^{-5} F'_*+\frac{a_*^2}{1-a_*}(0.05 B_i+2d S_i).\]
For the latter principal value bound subtract $1/(v_s(s-\sigma))$ and integrate $\omega(t)/t$ as in \eqref{Eq.prof.stronglocal}. Altogether
\begin{equation}\label{Eq.prof.higher}
	[\mathcal M-\mathcal M_2]\le0.250\times10^{-9},\qquad [(\mathcal J-\mathcal J_2)/s]\le0.0061\times10^{-9}.
\end{equation}

We first estimate the opposite arm terms in \eqref{Eq.prof.normF} and \eqref{Eq.prof.normP}. Use the segment formula of Subsection~\ref{Sec.prof.adj} with $p=0$ and $s\le d$. The denominators along the segment have the same lower bounds $0.259$ and, for $\sigma>4$, $0.89\sigma$. For the first bound use the nearer endpoint of the segment, at distance at most $0.237d/2$ from the point in question. In particular $|r_t^*|,|r_c^*|\le0.9\times10^{-6}$. The fractions whose remainders occur in the two estimates are
\[\frac{(1+k_s)^n(1+b_\sigma)}{(1+r_c^*)(1+r_t^*)},\qquad n=1,2 ,\]
where $t=1$ for the first and $0\le t\le1$ for the second. In fact in $\mathcal A_+$ the subtraction at the center gives the factor $z_s(1+k_s)$, and integration over the line segment for the primitive gives another such factor. Use $|k_\circ|\le5\times10^{-12}$, $|b_\circ|\le80\times10^{-12}$ from \eqref{Eq.prof.xione}. Each of the last two increments $r_c^*,r_t^*$ has remainder given by multiplication by $-\ell$. Expanding the reciprocals gives the bound
\[Q_n=\frac{A_n^2+b_*A_n}{1-A_n}+(5n+82)10^{-12},\qquad A_n=n k_*+1.8\times10^{-6}.\]
Therefore, with $B=4/0.259^2+1$,
\begin{align*}
	\big[[\mathcal A_+(\xi)]_{\ge2}\big]&\le Q_1 z_*d B/(2\pi)<0.0223\times10^{-9},\\
	[\mathfrak p(Q_+)/s]&\le Q_2 z_*^2 d B/2<0.0288\times10^{-9}.
\end{align*}
In the first line the outer brackets denote the weighted norm.

For the transport terms in \eqref{Eq.prof.normF} and \eqref{Eq.prof.normP} use $a_w-b=\mathfrak u+H_1 w$ and
\[\left[\frac1s\int_0^s f(t)\dd t\right]\le\frac23[f] ,\]
which follows from Minkowski's inequality. In particular $[j_\circ/s]\le2D_b/3$. The two bounds are respectively
\begin{align*}
	&z_*d D_k+0.70\left\{2D_b/3+D_u+1.11D_k+
	\frac{(b_*+j_*)(U_i+1.11 K_i)}{1-b_*}\right\}<0.357\times10^{-9},\\
	&\frac{4\pi}3\cdot0.70 z_*(D_k+D_s+a_* K_i)<0.143\times10^{-9}.
\end{align*}

Finally the same arm terms linear in $\xi_\circ$ in \eqref{Eq.prof.normF}, before multiplication by $c_0$, have weighted norm bounded by
\[z_*(20D_k+20D_u/z_i+18 D_u'/z_o)<0.338\times10^{-9}\]
by \eqref{Eq.prof.normops} and Lemma~\ref{Lem.prof.Cauchy}. In \eqref{Eq.prof.normP} we have
\[\int_0^\infty E(s,\sigma)\dd\sigma=z_s^2(k_{\circ,s} C_2-\mathcal C(k_\circ/z)).\]
The other linear term uses the bound
\[\left[\frac1s\int_0^\infty b_\circ(\sigma)\Lambda(s,\sigma)\dd\sigma\right] \le15 [b_\circ]_{(0,\infty)}.\]
To see this set $\sigma=sy$. By the same proof as in Subsection~\ref{Sec.prof.adj},
\[
	|\Lambda(s,sy)|\le
	\begin{cases}
		2\cdot1.162/y+\log(2.724/|1-y|)&y\le2,\\
		1.62/y^2&y>2 .
	\end{cases}
\]
For the first line use $|D|\ge0.18|s-\sigma|$ and $|z_\sigma|\le0.245\sigma$. The integral of the bound multiplied by $\sqrt y$ is less than $15$. Apply Minkowski's inequality, using $[b_\circ(s y)]\le\sqrt y[b_\circ]_{(0,\infty)}$. Thus the total bound for the terms of $\mathcal P/s$ linear in $\xi_\circ$ is
\[z_*\cdot4.5 D_k+z_*^2(20D_k/z_i+18D_k'/z_o) +15\sqrt{D_b^2+(D_b')^2}<0.240\times10^{-9}.\]

Adding these bounds and \eqref{Eq.prof.higher} to the quadratic estimates gives
\begin{align*}
	10^9[\mathcal B_2]&\le0.357+0.0223+
	\frac{0.338+1.132+2.153+3.052+0.535+0.250}{2\pi}<1.61,\\
	10^9[\mathcal P/s]&\le0.143+0.0288+0.240+0.498+0.0061<0.94 .
\end{align*}
This proves the first line of \eqref{Eq.prof.normalbd}, completing the reduction of (E).

\begin{proposition}\label{Prop.prof.selfmap}
	Under {\rm (A)-(E)}, we have
	\begin{align}
		N_{1:7}(\Phi(F))&\le(71,37,45,4.4,0.020,33,5.5),\label{Eq.prof.newweak}\\
		N_{8:14}(\Phi(F))&\le(2.50,1.30,0.66,1.4,1.11,1,4.5).\label{Eq.prof.newstrong}
	\end{align}
	In particular $\Phi(\mathcal K)\subset\mathcal K$.
\end{proposition}

\begin{proof}[Proof of \eqref{Eq.prof.newweak}]
	Write $O=(\delta,\infty)$ and $s_0=0.35d$. On $J,K_0,L$ we have, respectively,
	\[D\le1.001s/\delta,\qquad D\le161s\mu,\qquad D\le1.047s^{3/2}.\]
	For the second inequality use $\mu\ge1/4$ and maximize $4D/s$ at the endpoints. It follows from \eqref{Eq.prof.K} and \eqref{Eq.prof.physbd} that
	\begin{align}
		10^{12}(\|DF\|_{2,O},\|D\mathcal G\|_{2,O})&\le(7.783,6.313),\notag\\
		10^{12}(\|R_h\|_{2,I},\|sR_h\|_{2,I},\|DR_h\|_{2,O})&\le(160.57,0.080,14.10).\label{Eq.prof.Rh}
	\end{align}
	In fact, the first two bounds in \eqref{Eq.prof.Rh} on $O$ are obtained by adding the squares on the three disjoint intervals. For example,
	\begin{equation}\label{Eq.outer.return}
		10^{15}\|DF\|_{2,O}\le\left\{(1.001\cdot54/\delta)^2+(161\cdot6)^2+(1.047\cdot0.04)^2\right\}^{1/2}.
	\end{equation}
	For $\mathcal G$ replace $54,6,0.04$ by $43.88,4.282,0.01881$. Since $R_h=\mathcal G-F$, we can now add the bounds. In $\Phi(F)=\mathcal G+\chi S R_h$ the second term vanishes outside $I$. Thus the increases in the first two bounds are at most $35\times10^{-6}\cdot160.57$ and $35\times10^{-6}\cdot80$, respectively. This proves the first five estimates in \eqref{Eq.prof.newweak}.

	To compare the two primitives, use
	\[\mathcal J_{\Phi(F)}(s)-J^\circ(s)=\frac{2\pi}{s}\int_0^s\sigma\Im\{(\chi-1)v S R_h\}(\sigma)\dd\sigma .\]
	On $I$ the integrand vanishes up to $s_0$. Since $\|\mathbf1_{s>\sigma}/s\|_2=\sigma^{-1/2}$, this part has $L^2$ norm bounded by $2\pi\cdot0.70s_0^{-3/2}\|S\|_{2,I}\|sR_h\|_{2,I}$. For the other part we use Hardy's inequality and $s|v|\le D$. Thus
	\[\|\mathcal J_{\Phi(F)}-J^\circ\|_2\le \frac{2\pi\cdot0.70}{s_0^{3/2}}\|S\|_{2,I}\|sR_h\|_{2,I} +4\pi\|S\|_{\infty,O}\|DR_h\|_{2,O}<4.70\times10^{-15}.\]
	For each moment the difference is
	\[\int_0^\infty \{P_\beta(X)(1+\chi S)-P_\beta(Y)G'\}R_h\dd s.\]
	We have $\|y\|_{2,I}\le4\times10^{-9}\sqrt\delta$, $\|y\|_{2,O}\le1.2E$, $\|m\|_{2,I}\le5.00001\times10^{-7}$ and $\|m\|_{2,O}\le1.4\times10^{-9}/\delta$. The second estimate follows from $y=n(u_T)$ on $O$ and (A). Applying the fundamental theorem of calculus on the segment from $X$ to $Y$ and then the Cauchy-Schwarz inequality gives
	\begin{align*}
		|M(\Phi(F))-M^\circ|&\le 2\{8(\|S\|_{2,I}+\|m\|_{2,I})+32\|y\|_{2,I}\}\|R_h\|_{2,I}\\
		&\quad+2(16\|m\|_{2,O}+122\|y\|_{2,O})\|DR_h\|_{2,O}\\
		&<2.67\times10^{-15}.
	\end{align*}
	Here the factor two comes from the four components. Together with \eqref{Eq.prof.physbd} these estimates give \eqref{Eq.prof.newweak}.
\end{proof}

\begin{proof}[Proof of \eqref{Eq.prof.newstrong}]
	We first estimate the center value, the weighted derivative and the pointwise difference. By (D),
	\[|c_h|\le1.65\times10^{-9},\qquad |c_{\Phi(F)}|=|c_{\mathcal G}+\ell c_h|<0.66\times10^{-9}.\]
	Using the first expression in \eqref{Eq.prof.centerPhi} we obtain
	\[|\widetilde{\Phi(F)}|\le1.11\times10^{-7}\iota\qquad (s\le1.11d).\]
	In fact $|\chi S-\ell|\le60\times10^{-6}\iota$ by \eqref{Eq.prof.neargeom} up to $s_0$ and by $\iota(s_0)>0.6745$ elsewhere. On the support of $\chi$, $|R_h|\le2.5\times10^{-7}$. Since $S'=y''/v-Sv'/v$, \eqref{Eq.prof.refbd} implies
	\[\|\lambda(\chi S)'/v\|_2\le1.5\left(\|s\lambda y''/v\|_2+ \left(1.4+\frac{2.1}{0.67\cdot2.9}\right)\|sS\|_2\right).\]
	For the derivative of $\Phi(F)=(1+\chi S)\mathcal G-\chi S F$, one can use the sum at the end of the proof of (D) before rounding it to $13.9$. The sum there is $10.37$ in units of $10^{-9}$. In fact even the stated bound in (D) suffices. With $T=\|\lambda(\chi S)'/v\|_2$ we have
	\begin{equation}\label{Eq.derivative.return}
		N_{11}(\Phi(F))\le(1+35\times10^{-6})1.39+2\cdot35\times10^{-6}+25T<1.391.
	\end{equation}
	Keeping the smaller sum gives
	\begin{align}
		\|\lambda\Phi(F)'/v\|_2&\le(1+35\times10^{-6})\cdot10.37\times10^{-9}+35\times10^{-6}\cdot2\times10^{-8}\notag\\
		&\quad+2.5\times10^{-7}\|\lambda(\chi S)'/v\|_2<1.038\times10^{-8}.\label{Eq.derivative.direct}
	\end{align}
	Here the term with the differentiated cut-off multiplies $R_h=\mathcal G-F$. The local product rule is applicable on every compact subinterval of the open half-line and the bounds are independent of the subinterval. This proves the assertion on $N_{11}$.

	We next prove the two weighted $L^2$ estimates. We use the abbreviations
	\begin{align*}
		\zeta&=1.000003,\qquad L_0=0.73\times10^{-6},\qquad S_0=40\times10^{-6},\\
		B_0&=0.237d\cdot1.12\times10^{-6},\qquad K_R=1.5B_0,\qquad R_2=2.93\times10^{-5},\qquad R_1^*=dR_2.
	\end{align*}
	Thus $|\Delta+\ell z|\le B_0$ on $(0,d)$ and $|\kappa|\le K_R s$. We also have
	\begin{equation}\label{Eq.prof.kappader}
		|(v\kappa)'/v|\le1.01L_0+30B_0/s\qquad (s<d).
	\end{equation}
	To see this, note that $|\tau'|\le(1+\tau^2)(|H'(X)v/H(X)|+|v'/v|)$. By \eqref{Eq.prof.tangent}, $|H'(X)/H(X)|\le1/|z|+14$ on $(0,d)$. Indeed $|X|>0.23$, $|X+c_X|>0.47$, and the modulus of the last factor in $H$ is greater than $0.49$. It follows that $s^2|\tau'|<10$. Differentiating $v\chi a((\Delta+\ell z)/v)$ and using $s^2|v'/v|\le2.1/0.67$ proves \eqref{Eq.prof.kappader}.

	Let $A_F=B_X F_* /(2\pi\cdot0.67)$ and $s_1=(d/s_0-1)^{1/2}$. Then $[\widetilde F]\le A_F$, $[1-\chi]\le s_1$, $[sR']\le0.0142d$ and $[R/s]\le R_1^*$. By \eqref{Eq.prof.centerG} and \eqref{Eq.prof.normalbd},
	\begin{align*}
		[\widetilde{\mathcal G}]&\le\zeta\left(1.61\times10^{-9}+0.0142K_Rd+L_0dR_1^*\right)+L_0 A_F<1.62\times10^{-9},\\
		(\Phi(F))_*&\le1.52\left\{(1+S_0)[\widetilde{\mathcal G}]+S_0 A_F+
		|c_h|(16.7\times10^{-6}+S_0s_1)\right\}\\
		&<2.50\times10^{-9}.
	\end{align*}
	Here $2\pi s|v|/B_X\le1.52$ on $(0,d)$, and we used \eqref{Eq.prof.prod}.

	To bound $j_{\Phi(F)}$, use the last expression in \eqref{Eq.prof.centerPhi}. We have
	\begin{align}
		\int_0^s v\kappa R'\dd\sigma&=v\kappa R-\int_0^s(v\kappa)'R\dd\sigma,\notag\\
		\int_0^s v(\chi S-\ell)\dd\sigma&=y-\Delta-\ell z-(1-\chi)y-\int_0^s\chi' y\dd\sigma.\label{Eq.prof.ibp}
	\end{align}
	The last two terms in \eqref{Eq.prof.ibp} vanish for $s\le s_0$ and their sum has modulus bounded by $2\|y\|_\infty$. We use the inequality
	\[\left[\frac1s\int_0^s f(\sigma)\dd\sigma\right]\le\frac23[f],\]
	which follows by putting $\sigma=st$ and integrating $\sqrt t$ on $[0,1]$. For the term containing $(\chi-1)S$ we can use $|v|\le0.70/s_0$. It follows that
	\begin{align*}
		j_{\Phi(F)}&\le\zeta^2\cdot0.94\times10^{-9}+L_0(2+L_0) j_F\\
		&\quad+2\pi\cdot0.70\zeta^2\left\{K_RR_1^*+\frac23\left((1.01L_0+S_0)R_1^*+30B_0R_2\right)\right\}\\
		&\quad+\frac{4\pi\cdot0.70}{3s_0}S_0\big([\widetilde{\mathcal G}]+A_F\big)\\
		&\quad+2\pi |c_h|\left(0.237\cdot4.7\times10^{-6}+2s_1\|y\|_\infty/s_0\right)<1.30\times10^{-9}.
	\end{align*}

	Finally take $0<s\le0.56d$ and let $\sigma=0$ or let $(\sigma,s)$ be one of the pairs in \eqref{Eq.prof.N}. Set $e_0=s-\sigma$. We estimate the difference of the primitive of \eqref{Eq.prof.centerPhi} divided by $e_0\iota(s)$. For the terms involving $R,R'$ before multiplication by $b_*^2$ the bound is
	\[2\pi\cdot0.70\left(45\times10^{-6}\cdot6\times10^{-6}+2.4\times10^{-9}\cdot0.45\right)<6\times10^{-9}.\]
	The fourth term in the last expression in \eqref{Eq.prof.centerPhi}, containing $\chi-1$, contributes at most
	\[\frac{2\pi\cdot0.70}{s_0}\,42\times10^{-6}\left(2.4\times10^{-7}+\frac{2\times10^{-9}}{\iota(s_0)}\right)<2.3\times10^{-8}.\]
	For the last term use $v(\chi S-\ell)=(y-\Delta-\ell z)'$ below $s_0$. A bound on this derivative alone would lose a factor $1/s$. Instead use the difference of the positions. For a pair with $s\le s_0$, \eqref{Eq.prof.neargeom} gives
	\[|(y-\Delta-\ell z)(s)-(y-\Delta-\ell z)(\sigma)|\le65.2\times10^{-6}\iota(s)|z(s)-z(\sigma)|.\]
	For $s>s_0$ write the integral exactly as
	\begin{equation}\label{Eq.turn.cut}
		\int_\sigma^s v(\chi S-\ell)\dd r=(y-\ell z)(s)-(y-\ell z)(\sigma)+\int_{\max(\sigma,s_0)}^s(\chi-1)vS\dd r .
	\end{equation}
	For $\sigma=0$ take $y(0)=\Delta$. Use $|y(s)-y(\sigma)|\le74\times10^{-6}|z(s)-z(\sigma)|$, $|z(s)-z(\sigma)|\le0.240 e_0$ and $\iota(s)\ge\iota(s_0)$. After division by $e_0\iota(s)$ the bound for \eqref{Eq.turn.cut} is
	\[
		\frac{10^{-6}}{\iota(s_0)}\left(0.240(74+0.73)+\frac{0.70\cdot35}{s_0}\right).
	\]
	This also dominates the bound obtained for $s\le s_0$. After multiplication by $2\pi|c_h|$ it contributes less than $10^{-9}$. Let $U,V$ denote the upper bounds in \eqref{Eq.prof.normalbd} and in the definition of $\mathcal K$, respectively, for the primitive differences after division by $e_0\iota(s)$. Thus $(U,V)$ equals $(6.3\times10^{-8},2\times10^{-7})$ for $\sigma=0$ and $(4.13\times10^{-7},5\times10^{-7})$ for consecutive turns. By \eqref{Eq.prof.centerPhi} and $|b_*^2-1|\le2\times10^{-6}$,
	\begin{align}
		\frac{|\mathcal P_{\Phi(F)}(s)-\mathcal P_{\Phi(F)}(\sigma)|}{e_0\iota(s)}
		&\le1.000002(U+6\times10^{-9})+2\times10^{-6}V+2.4\times10^{-8}\notag\\
		&<\begin{cases}0.931\times10^{-7},&\sigma=0,\\4.431\times10^{-7},&\sigma>0.\end{cases}\label{Eq.turn.recover}
	\end{align}
	This completes the proof of \eqref{Eq.prof.newstrong}.
\end{proof}

\noindent\emph{The consecutive-turn condition.}
The bound on the consecutive-turn primitive cannot be inferred from the other thirteen constraints, even for this specific reference geometry. To see this, let $\eta$ be a cut-off equal to one near zero and vanishing outside a small subinterval of $(0,d)$. For $\epsilon>0$ sufficiently small define
\[
F_\epsilon(s)=\frac{\ii\epsilon\eta(s)s^{-1/4}}{v(s)}\sin\left(\frac{B_X/s+\theta_0}{2}\right).
\]
Then $|F_\epsilon(s)|\lesssim\epsilon s^{3/4}$ and $c_{F_\epsilon}=0$. From $v=O(s^{-1})$, $|1/v|\lesssim s$ and $v'=O(s^{-3})$, we also have $|\lambda F_\epsilon'/v|\lesssim\epsilon s^{7/4}$. Changing variables to $B_X/(2s)$ and integrating by parts gives $|\mathcal P_{F_\epsilon}(s)|\lesssim\epsilon s^{7/4}$ at zero. Away from zero the cutoff makes all the required integrals finite, and the estimates in the definition of $N_1,\ldots,N_{13}$ follow with constants independent of $\epsilon$. In particular each of these quantities can be made arbitrarily small.

On the other hand, choose positive consecutive labels $p_n<s_n$ with continuous physical angles $\arg z(s_n)=4\pi n$ and $\arg z(p_n)=4\pi n+2\pi$. By \eqref{Eq.prof.refexp}, this angle is $B_X/s+\theta_0+o(1)$ at zero and its derivative has size comparable to $s^{-2}$ and is negative for small $s$. Thus $p_n/s_n\to1$, $s_n-p_n\asymp s_n^2$, and the pure phase $B_X/s+\theta_0$ at the endpoints differs from the indicated physical angles by $o(1)$. The half-wave of the sine between them has positive integral, and the change of variable $B_X/s+\theta_0$ gives
\[
|\mathcal P_{F_\epsilon}(s_n)-\mathcal P_{F_\epsilon}(p_n)|\ge c\epsilon s_n^{7/4}.
\]
Consequently $N_{14}(F_\epsilon)=\infty$, because the ratio to $(s_n-p_n)\iota(s_n)$ grows at least as $c\epsilon s_n^{-5/8}$. Hence $F_\epsilon\notin\mathcal K$. In particular the bounds on the primitive at the center and on the weighted derivative do not suffice to control consecutive turns. We use the bound on $N_{14}(F)$ before applying $\Phi$.

\noindent\emph{Sharper estimates on the same set.}
The inclusion $\Phi(\mathcal K)\subset\mathcal K$ follows already from \eqref{Eq.prof.newweak} and \eqref{Eq.prof.newstrong}. Indeed the largest ratio of these upper bounds to the corresponding radii is $2.50/2.6<0.962$. We give also the sharper bounds obtained with the interval estimates of the reference curve. Here $F$ still ranges over all of $\mathcal K$. We use \eqref{Eq.prof.G} and both identities in \eqref{Eq.prof.normalized} and estimate the physical moments and the moments of the original forcing separately. With $\|R\|_{2,I}<1.483\times10^{-12}$ and the improved linear estimates we get
\begin{align*}
N_{1:5}(\mathcal G)&<(50.431301,27.564724,24.038979,2.025628,0.005064),\\
10^{15}(\|J^\circ\|_2,|M^\circ|)&<(17.779533,1.854084),\\
|c_{\mathcal G}|&\le0.375\times10^{-9},\quad \|\lambda\mathcal G'/v\|_2<1.776\times10^{-9},\\
|\mathcal G-c_{\mathcal G}|&\le6.6\times10^{-8}\iota\quad(0<s\le1.11d).
\end{align*}
For the last estimate the source ranges are split at $0.175d$. On the middle source intervals the lower bound used for $|X(s)-c_X|/s$ is $0.2254$. It cannot be replaced at this step by merely quoting the bound $0.204$ used for other integrals. On $[\delta,4]$ the $28008$ half-intervals of the reference comparison give
\[
 |X(s)-c_X|/s>0.2254519,\qquad |X(s)+c_X|>0.40407305,\qquad \Re X(s)>0.15309002.
\]
Together with the explicit spiral and Laurent estimates at the two ends, this proves the required lower bound $0.2254$. For example, consider the same arm in \eqref{Eq.prof.G} for $0.175d<s\le1.11d$ and $\sigma\in[s/2,2s]\setminus I_s$. We take $\epsilon=74\times10^{-6}$ and $L_*=|\ell|\le0.612172\times10^{-6}$ by \eqref{eq:C-output}. We use $|m|\le46\times10^{-6}$, proved together with \eqref{Eq.prof.geom}, and $|D_2|\le2.4 L_*^2$. After division by $\iota(s)$ this part of the integral is bounded by
\begin{align*}
 &\frac1{2\pi}\max\left\{\frac{20.074}{0.175^{3/8}},\frac{24}{0.56^{3/8}}\right\}
 \left(\frac{\epsilon(\epsilon+46\times10^{-6})}{1-\epsilon}+2.4 L_*^2\right)\\
 &\qquad <5.45512\times10^{-8}.
\end{align*}
Indeed we have used \eqref{Eq.prof.invrow} separately on the two sides of $0.56d$. Replacing $24$ by $26.773$ as in the calculation gives the same maximum. The computations of the center constant and the difference from that constant use the true reference. Before estimating the weak derivative we give the constants used to recover $N_{10}$ and $N_{12}$. Keeping the two ranges separate in the estimates of \nolinkurl{deep_centered_return.py} and \nolinkurl{mid_centered_return.py}, we have
\begin{align*}
 |c_{\mathcal G}|&<3.746836\times10^{-10},\\
 \frac{|\widetilde{\mathcal G}(s)|}{\iota(s)}
 &<\begin{cases}
 3.647\times10^{-8},&0<s\le0.175d,\\
 6.51678\times10^{-8},&0.175d<s\le1.11d.
 \end{cases}
\end{align*}
In particular $|c_h|\le1.375\times10^{-9}$. By $c_{\Phi(F)}=c_{\mathcal G}+\ell c_h$, the bound on $L_*$ in (C) and the first expression for $\widetilde{\Phi(F)}$ in \eqref{Eq.prof.centerPhi},
\begin{align*}
 N_{10}(\Phi(F))&\le0.3746836+0.612172\times10^{-6}\cdot1.375<0.375,\\
 N_{12}(\Phi(F))&\le(1+35\times10^{-6})\cdot0.651678
   +35\times10^{-6}\cdot1.2\\
 &\quad+65\times10^{-6}\cdot0.01375<0.652.
\end{align*}
Here we used $|\chi S-\ell|\le65\times10^{-6}\iota$. The rounded upper bound $6.6\times10^{-8}$ alone would not give the last inequality.

We use the cancellation of the principal pole and the local $H^2$ bound furnished by (C) in proving the derivative estimate. In the normalized integrals we use the input turn constraints before computing the output primitive. In particular, for the two quantities in \eqref{Eq.prof.normalbd}, the two seminorms are bounded by $1.180177\times10^{-9}$ and $0.646245\times10^{-9}$, respectively. The two pointwise primitive constants are less than $4.418854\times10^{-8}$ and $2.900814\times10^{-7}$. In estimating the products in \eqref{Eq.prof.prod} we obtain $6.349767\times10^{-6}$ and $3.348602\times10^{-6}$, respectively.

We now estimate the weak derivative on $0.2\le s\le4$. It follows from the separation estimates, \eqref{Eq.prof.beyond} and the definition of $I_s$ that the relative displacement on either arm satisfies
\[
|r_\pm|\le \frac{3.8\times10^{-9}}{0.0304}\left(1+\frac{5.8}{s^2}\right).
\]
Indeed for a comparable source on the same arm outside $I_s$ we have $|s-\sigma|\ge0.16/(1+5.8/s^2)$, and hence the chord is at least $0.19\cdot0.16/(1+5.8/s^2)$. For a noncomparable source the bound $1.90\times10^{-9}$ on $|y|$ need not be used at the source. In fact
\[
	|r_\pm|\le\frac{(1.90+4)\times10^{-9}}{0.095s}
	\le\frac{3.8\times10^{-9}}{0.0304}\left(1+\frac{5.8}{s^2}\right)
\]
by \eqref{Eq.prof.geom}, \eqref{Eq.prof.beyond} and $s+5.8/s\ge2\sqrt{5.8}$. For a comparable source on the opposite arm use the lower bound $0.26$. The derivative at the target satisfies $|S_s|\le4.2\times10^{-9}(s+\sqrt{2.9})/s^2$. Substituting these two bounds in the positive majorant of \eqref{Eq.prof.Doff}, retaining the term $|D_2(\sigma)|$ for every target, yields
\[
sW\le1.356\times10^{-11}s+1.945\times10^{-13}+6.765\times10^{-11}s^{-1}+6.097\times10^{-15}s^{-2}+1.589\times10^{-12}s^{-3}.
\]
For the integration we keep the coefficients before rounding. To specify these coefficients, put
\begin{equation}\label{Eq.derivative.exact}
	r_0=\frac{3.8\times10^{-9}}{0.0304},\quad r_2=5.8r_0,\quad u=4.2\times10^{-9},\quad m_0=46\times10^{-6},\quad z_0=\sqrt{2.9}.
\end{equation}
If $sW$ is majorized by $\sum_{j=0}^4p_js^{1-j}$, the preceding substitution gives the following choice
\begin{align}
	p_0&=1.001(3r_0^2+2m_0r_0)+2\times10^{-12},\qquad p_1=1.001u(2r_0+m_0),\notag\\
	p_2&=1.001\{uz_0(2r_0+m_0)+(6r_0+2m_0)r_2\},\notag\\
	p_3&=2.002ur_2,\qquad p_4=1.001(2uz_0r_2+3r_2^2).\label{Eq.derivative.coefficients}
\end{align}
For $0<a<b$, let $I_k(a,b)=(b^{k+1}-a^{k+1})/(k+1)$ for $k\ne-1$, and $I_{-1}(a,b)=\log(b/a)$. On each of the intervals $(0.2,1),(1,2),(2,4)$ let $M$ be the row bound after division by $s$, respectively $4.220,2.430,1.534$. The square of the norm for these three intervals together is at most
\begin{equation}\label{Eq.derivative.integral}
	\sum_{(a,b)} M^2\sum_{i,j=0}^4 p_ip_j I_{2-i-j}(a,b)<(0.768618\times10^{-9})^2 .
\end{equation}
Using just the rounded polynomial displayed before \eqref{Eq.derivative.exact} gives the slightly larger bound $0.768706\times10^{-9}$ for the norm.

For $0<s<q_0=0.0054$ the inner estimate in \nolinkurl{inner_square_row.py} gives
\begin{equation}\label{Eq.derivative.inner}
	\frac{\lambda}{2\pi}\int_0^\infty\sum_\pm\frac{J_\pm}{|D_\pm|^2}\dd\sigma\le\frac s{2.9}\left(50.203+3.908\log\frac{q_0}s\right).
\end{equation}
The integral of the square of this upper bound is
\begin{equation}\label{Eq.derivative.log}
	\frac{q_0^3}{3\cdot2.9^2}\left(\left(50.203+\frac{3.908}3\right)^2+\left(\frac{3.908}3\right)^2\right).
\end{equation}
Here one integrates $s^2\log^j(q_0/s)$ for $0\le j\le2$. On the next six intervals we use the following bounds for the row divided by $s$ from the exterior calculation,
\[
	\begin{array}{c|rrrrrr}
		\text{left endpoint}&q_0&0.012&0.020&0.025&0.05&0.10\\
		\text{right endpoint}&0.012&0.020&0.025&0.05&0.10&0.20\\ \hline
		\text{row bound}&10.073&9.299&7.704&6.905&4.470&3.497
	\end{array}
\]
For $W$ use $10^6(|r|,|S_s|)\le(74,35)$ up to $0.025$ and $(24,15)$ thereafter. On $s>4$ we have $s|S_s|\le u/\sqrt{\lambda(4)}$ and $s|r|\le4u/(0.19\sqrt{\lambda(2)})$. For comparable sources on the same arm integrate $y'=vS$ using $|v|\le2$ on $[2,\infty)$. For the other sources use separation. We estimate $D_2$ as in (D). These are the row estimates in \nolinkurl{weak_derivative.py}.

In units of $10^{-9}$ the four bounds for \eqref{Eq.prof.Doff} on the disjoint intervals cut at $0.025,0.2,4$ are
\begin{equation}\label{Eq.derivative.rows}
	(0.602153,1.017142,0.768618,0.015863).
\end{equation}
We add their squares. For the three terms of \eqref{Eq.prof.Dloc} the respective bounds in the same units, before rounding their sum, are $0.02884917$, $0.31056280$ and $0.00297081$. The transport term and $\lambda(\kappa R')'/v$ together cost less than $0.023273$. In particular
\begin{equation}\label{Eq.derivative.final}
	\|\lambda\mathcal G'/v\|_2<1.776\times10^{-9},\qquad \|\lambda\Phi(F)'/v\|_2<1.777\times10^{-9}.
\end{equation}
For the last inequality use the product rule as in \eqref{Eq.derivative.direct}, with $1.89\times10^{-7}$ in place of $2.5\times10^{-7}$ on the support of $\chi$.

Finally, restoring the tangential factor in \eqref{Eq.prof.map}, we get the following strict componentwise estimates for $N_j(\Phi(F))$. They hold for the entire set \eqref{Eq.prof.K}.
\begin{center}
\begin{tabular}{|c|r|r||c|r|r|}\hline
$j$&Upper bound&Radius&$j$&Upper bound&Radius\\\hline
1&50.437&90&8&1.795&2.6\\\hline
2&27.568&43&9&0.848&1.9\\\hline
3&24.040&54&10&0.375&1\\\hline
4&2.026&6&11&0.1777&2\\\hline
5&0.005064&0.04&12&0.652&1.2\\\hline
6&20.705&39&13&0.742&2\\\hline
7&2.808&6&14&3.201&5\\\hline
\end{tabular}
\end{center}
In computing $N_{13}$ and $N_{14}$ we use $|X(\sigma)-c_X|\ge0.204\sigma$ for the distant sources, and include the full transport allowance $10^{-9}$ on the collar. The return bounds are obtained by adding the transport terms to the separate normalized primitive estimates above. In a further check one can use the original wider bounds for the pointwise center residual, the outer residual norm and the derivative of $\kappa R'$. In that case the respective upper bounds on $N_2,N_6,N_7,N_{11}$ become $27.569$, $22.372$, $2.843$ and $0.1778$, while all the other constraints still hold. Every upper bound in the table is strictly less than the prescribed radius. This also gives the inclusion in Proposition~\ref{prop:road-nonlin}. The largest quotient of the displayed upper bounds and the radii is $1.795/2.6<0.691$. The quotient measures the size of the image relative to the radii of $\mathcal K$. The fixed point argument uses only the inclusion proved above.


\section{Proof of the main theorem}\label{sec:solution}

\subsection{The weak limit and the circulation variable}

\label{Sub.prof.capPV}
We equip $\mathcal K$ with the weak topology of the weighted space $L^2((0,\infty),D^2\dd s;\C)$. The equation is nonlinear in the curve, so weak convergence of the forcing alone does not justify taking limits in its Cauchy integral. We give the local subtraction at the pole first, then the estimates at the two ends. These estimates use the input bounds in (C).

Fix compact intervals $J_1\Subset J_2\Subset(0,\infty)$. Let $Z$ be a regular $H^2(J_2)$ curve, $V=Z'$, and assume that $|Z(s)-Z(\sigma)|\ge c_{J_2}|s-\sigma|$ for $s,\sigma\in J_2$. For a real or complex $H^1(J_2)$ density $a$, we have, on $J_1$,
\begin{align*}
\frac{a(\sigma)}{Z(s)-Z(\sigma)}-\frac{a(s)}{V(s)(s-\sigma)} &= O_{J_1,J_2}(|s-\sigma|^{-1/2}).
\end{align*}
The constant is uniform on sets bounded in the indicated Sobolev norms with a common chord lower bound. This follows from $|a(\sigma)-a(s)|\le |s-\sigma|^{1/2}\|a'\|_{2,J_2}$ and the same inequality for $V$. In particular if such curves converge in $C^1(J_2)$ and the densities converge uniformly, the principal values converge pointwise at each interior target. For differentiated local integrals, with an $L^2$ density, write the kernel as the coefficient $1/V(s)$ multiplying the Hilbert transform, plus the kernel of size $C_{J_1,J_2}|s-\sigma|^{-1/2}$. The latter kernel is continuous in the strong $L^2$ operator topology under $H^2$ convergence of the curves. To see this, first delete $|s-\sigma|<r$, whose operator norm is $O(\sqrt r)$ by Schur's test. This also applies after multiplication by uniformly $H^1$ coefficients.

For clarity, differentiating the principal value with respect to the target is understood using the finite part
\begin{align*}
\operatorname{f.p.}\int_{J_2}\frac{a(\sigma)}{(Z(s)-Z(\sigma))^2}\dd\sigma &=\lim_{r\downarrow0}\left\{\int_{J_2\setminus(s-r,s+r)}\frac{a(\sigma)}{(Z(s)-Z(\sigma))^2}\dd\sigma-\frac{2a(s)}{rV(s)^2}\right\} .
\end{align*}
The limit here is in distributions and locally in $L^2$. To see this, use $\partial_\sigma (Z(s)-Z(\sigma))^{-1}=V(\sigma)(Z(s)-Z(\sigma))^{-2}$ before taking the limit. Integrate by parts, and subtract the contribution on the two deleted endpoints. For $p=a/V\in H^1(J_2)$ the inner boundary expression is
\begin{align*}
\frac{p(s-r)}{Z(s)-Z(s-r)}-\frac{p(s+r)}{Z(s)-Z(s+r)}=\frac{2p(s)}{rV(s)}+o_{L^2(J_1)}(1).
\end{align*}
Indeed $p(s\pm r)=p(s)\pm rp'(s)+o_{L^2(J_1)}(r)$ and the one-sided averages of $V$ satisfy the same expansions with $r/2$ in place of $r$. The remainders in the reciprocal expansions are $o_{L^2}(r)$, by the locally uniform $O(\sqrt r)$ oscillation and the $O(r)$ bound in $L^2$. The two first-order terms cancel. The local principal value left after integration by parts is bounded by the preceding Hilbert-transform decomposition applied to $p'$. The cancellation at the two inner endpoints proves the identity at the stated regularity. For a difference of two finite parts we must use the same radius in subtracting the two singular terms.

Here is a direct verification of \eqref{Eq.prof.lin}. The part of the derivative in which $(y,g)=(vg,g)$ has transport term $-s\ol{v'}g$. In the integral on either arm the differentiated kernel is
\begin{align*}
\frac{g'(\sigma)}{X(s)\pm X(\sigma)}-\frac{g(s)v(s)\pm g(\sigma)v(\sigma)}{(X(s)\pm X(\sigma))^2}
 &=\partial_\sigma\left(\frac{g(\sigma)}{X(s)\pm X(\sigma)}\right)-\frac{g(s)v(s)}{(X(s)\pm X(\sigma))^2}.
\end{align*}
The first term has zero boundary contribution at the two ends, since $g=O(s)$ at zero and $g=O(s^{-2})$ at infinity. In the same-arm integral its boundary values at the deleted endpoints cancel the finite part subtraction in the second term by the preceding formula. Therefore the total of the transport term and this differentiated integral is exactly $gR'$ in distributions. The remaining displacement is $(h,0)$ and contributes $Ah$. This proves \eqref{Eq.prof.lin} without differentiating a principal value whose two one-sided truncations are kept separately fixed. The direct expansion of the combined quotient also proves \eqref{Eq.prof.G}.

We give the endpoint justifications for \eqref{Eq.prof.centerB} and Lemma~\ref{Lem.prof.quad}. All estimates which occur here are consequences of (C) and \eqref{Eq.prof.xipoint}, and hold also along the family $0\le\rho\le1$. Near zero, $1/v=O(s)$ and $|z|\asymp s$. The constant and linear differences of the normalized kernels at zero are absolutely integrable after the cancellation of $1/z$, since $|k|+|b|+|a_w|\le C\iota$ and $\int_0^1\iota(s)\dd s/s<\infty$. The remaining bare integral of $1/z$ is a single improper integral, convergent by integration by parts against its fast reference phase. For the source region $\sigma>2s$, use $K-k_\sigma=(k_s-k_\sigma)z_s/D$ before integrating. The resulting difference is bounded by $Cs\iota(\sigma)/\sigma^2$, integrable uniformly. On $(0,2s)$ off the strip the logarithmic and inverse-chord row estimates in the proof of (C) apply to the actual angle. In the strip the frozen first-order pole has only the endpoint logarithm and the difference numerator has modulus at most $C\min\{\iota(s),s^{-2}\sqrt{|x(s)-x(\sigma)|}\}$. Its integral has size $O(s\iota(s)(1+|\log s|))$. Thus the subtracted normalized difference has limit zero at the center, both for the full family and for its linear part. In the reference mean argument establishing $\mathcal B(0)=R$ the antisymmetrized double integral is dominated by $C|\psi(x)-\psi(y)|/|x-y|$ on every bounded square. After removing the small radial neighborhoods and the diagonal this is a continuous torus function times the fixed smooth test function. Its constant mode is zero by simultaneous rotation. The Riemann-Lebesgue argument then applies to every other mode, using $1/x$ and $1/y$ as the integration variables. The limits can thus be taken in the order stated in the proof of \eqref{Eq.prof.centerB}. In particular the constant derivative is $-c_F$. It is not a normalization inferred from the unknown fixed point.

In Lemma~\ref{Lem.prof.quad}, the integrations by parts at zero may use a common lower cutoff. For the differentiated terms containing $H_1=-(1/v)'$ without a factor of $k_\sigma$ we integrate by parts before taking absolute values. For example, for fixed $s>0$, $K' = v_\sigma(K-a_w(\sigma))/D$ and $k_\sigma'=v_\sigma(a_w(\sigma)-k_\sigma)/z_\sigma$ imply that the derivative of $(K^2-k_\sigma^2)/(2v_\sigma)$ has an integrable remainder after removing its $H_1$ term. Its boundary value at zero is $O(\sigma)$. At infinity $w,j=O(\sigma)$, and $K-k_\sigma=O(\sigma^{-1})$, so the boundary value is $O(\sigma^{-1})$. At the diagonal $K$ and $k$ are locally $H^1$ as functions of the source variable, with $K=a_w(s)$ at the removable point. Indeed, on either side of a fixed target, using the chord bound and $a_w\in H^1_{\loc}$ gives $|K^\prime(s\pm r)|\le (C/r)\int_0^r|a_w^\prime(s\pm t)|\dd t$, which is locally square integrable by the one-dimensional Hardy inequality. The two boundary values have the same limit. In the second identity the factor $(k_s-k_\sigma)^2$ is $O(|s-\sigma|^2)$ locally. The boundary term divided by $v_\sigma D$ tends to zero at the diagonal and at both ends. Thus \eqref{Eq.prof.normM2} and \eqref{Eq.prof.normJ2} are valid as limits with the same deleted intervals, independently of the bounds on the image of the mapping.

For the physical moments in \eqref{Eq.prof.Mexact}, the far crossing integral can be passed to the limit before differentiating at zero in the family parameter. More precisely its integrand on $s=Tt,\sigma=Tu$, $0<t<1<u$, including the Jacobian, is bounded in modulus by $C/(u^2-t^2)$, uniformly for $0\le\rho\le1$ and for its first family derivative. For $t<1/2$ this is because $P_\beta(Y_\rho)Y_\rho$ and $G_\rho'$ are uniformly bounded. Use the paired kernel $2Y_\rho(s)/(Y_\rho(s)^2-Y_\rho(\sigma)^2)$. For $t\ge1/2$ use $Y_\rho'\to1$ uniformly and $P_\beta(Y_\rho)=O((Tt)^{-1})$. The same estimates for the family derivatives follow from bounded relative chords, $y(s)=O(s^{-2})$, and $y',g'=O(s^{-1})$ at infinity. The majorant is integrable since $\int_0^1\int_1^\infty(u^2-t^2)^{-1}\dd u\dd t=\pi^2/8$. The zero-end crossing has size $O(r(1+|\log r|))$ as the chord lower bound gives $C/(s-\sigma)$ on $0<\sigma<r<s<1$. The tail of the target integral is uniformly integrable by pairing. Hence taking the quadratic remainder in the family does not leave any unaccounted boundary terms in the rational identity. The same-arm diagonal antisymmetrization uses a symmetric deleted neighborhood of the diagonal. It is valid at the current regularity by the first local principal-value estimate above.

We now prove the compactness assertion stated in Section~\ref{sec:road}. Only the bounds on the input to the linear inverse are needed to identify the weak limits of the principal values. The estimate on the nonlinear image is used afterwards.

\phantomsection\label{Sec.prof.fixed}

Let $\mathscr H=L^2((0,\infty),D^2\dd s;\C)$, considered as a real Hilbert space.

\begin{lemma}\leavevmode\label{Lem.prof.compact}
	The set $\mathcal K$ is weakly compact and convex in $\mathscr H$. Under {\rm (A)-(E)}, the mapping $\Phi$ is weakly continuous on $\mathcal K$.
\end{lemma}

\begin{proof}
	The set $\mathcal K$ contains zero. The center value $c_F$ is unique and depends linearly on $F$ on its domain. Thus each of the fourteen inequalities in \eqref{Eq.prof.K} defines a convex constraint. The first five bound $\|F\|_{\mathscr H}$. Since $\mathscr H$ is separable and reflexive, a bounded weakly closed set is weakly compact and its weak topology is metrizable. It remains to prove sequential closedness.

	Let $F_n\in\mathcal K$ converge weakly in $\mathscr H$ to $F$. The bound for $N_{11}$ gives a uniform $H^1$ bound on each compact subinterval of $(0,\infty)$. Passing to a subsequence, we may assume that $F_n\to F$ locally uniformly and $c_{F_n}\to c_0$. By Fatou's lemma the bound for $N_8$ holds with $c_F=c_0$. To pass to the primitives, first remove $(0,r)$ from \eqref{Eq.prof.primitive}. Local uniform convergence applies on $[r,s]$, whereas the part removed satisfies $2\pi\int_0^r |v(F_n-c_{F_n})|\dd s\le B_X(F_n)_*\sqrt{r/d}\le 2.6\times10^{-9}B_X\sqrt{r/d}$ by $N_8(F_n)\le 2.6$. Sending $r$ to zero gives $\mathcal P_{F_n}(s)\to\mathcal P_F(s)$ for every fixed $s>0$. In particular this applies to each pair of consecutive equal-angle turns in $N_{14}$, because the labels are those of the fixed reference $X$. Passing to the limit at fixed labels, and then taking the indicated suprema, proves the constraints $N_9,N_{10},N_{12},N_{13},N_{14}$. For $N_{11}$ use weak lower semicontinuity on compact intervals and then exhaust $(0,\infty)$. The first seven quantities are norms of bounded linear maps on $\mathscr H$. For $\mathcal J_F$ this follows from Hardy's inequality and $\sup s|v|/D<\infty$, and for $M(F)$ from $P_\beta(X)/D\in L^2$. This proves weak compactness.

	The sequence $F_n$ also converges weakly in $\mathcal Y$. Indeed $N_8,N_9,N_{10}$ control the two inner norms and the constant. On $(d,\delta)$ use $N_1$, and on $(\delta,\infty)$ use \eqref{Eq.outer.return}. This gives boundedness in $\mathcal Y$. A weak limit there agrees with $F$ on each compact subinterval. Uniqueness of the constant and the integral formula for the primitive identify all its components. By Proposition~\ref{Prop.prof.inverse}, the corresponding $h_n$ converge weakly in $\mathcal X$, in particular $\Delta_n\to\Delta$ and $\ell_n\to\ell$. From \eqref{Eq.prof.geom} we have locally uniform $H^2$ bounds for $y_n,g_n$. By \eqref{Eq.prof.choice}, every convergent subsequence in $C^1$ on a compact interval has limit $y,g$. Thus $Y_n\to Y$ and $G_n\to G$ locally in $C^1$.

	Fix $s>0$. After subtracting the first order pole at $\sigma=s$ on a small symmetric interval, the integrand of $\mathcal B(Y_n,G_n)(s)$ is bounded by $C_s|\sigma-s|^{-1/2}$ there, uniformly in $n$. Near zero the target is separated from either center by the uniform chord bounds in \eqref{Eq.prof.geom}. For large $\sigma$, we combine the two arms and use the bound $2Y_n(s)/(Y_n(s)^2-Y_n(\sigma)^2)=O_s(\sigma^{-2})$, and $G_n'$ is uniformly bounded there. The intervening compact sets present no singularity away from the deleted diagonal. These majorants are independent of $n$. Consequently $\Phi(F_n)(s)\to\Phi(F)(s)$. By Proposition~\ref{Prop.prof.selfmap} the images belong to $\mathcal K$. Every subsequence therefore admits a further subsequence converging weakly in $\mathscr H$ and uniformly on compact intervals. Pointwise convergence identifies its limit with $\Phi(F)$. Metrizability on $\mathcal K$ proves weak continuity.
\end{proof}

By the Schauder-Tychonoff fixed point theorem there exists $F\in\mathcal K$ such that $\Phi(F)=F$. By \eqref{Eq.prof.monotone}, $\mathcal R(Y,G)=0$. Both sides are continuous on $(0,\infty)$, as follows by the same subtraction at the pole. Define
\begin{equation}\label{Eq.prof.true}
	Z(G(s))=Y(s),\qquad Z(-G(s))=-Y(s),\qquad s>0.
\end{equation}
The map $G$ is a bijection of $(0,\infty)$ and is locally $C^{1,1/2}$. Under the change of variables $\sigma\mapsto G(\sigma)$, the ratio of the lengths of the two deleted intervals at the pole tends to one. Hence the principal value is unchanged. At infinity the symmetric pairing is preserved. This proves \eqref{Eq.profile}.

The arms of $Z$ are locally $H^2$, regular, and disjoint including the endpoints. They are embedded since \eqref{Eq.prof.geom} compares all the chords to those of $X$. By \eqref{Eq.prof.refk} and \eqref{Eq.prof.monotone},
\begin{equation}\label{Eq.prof.k}
	\frac{1}{2G(s)|Z'(G(s))|^2} =\frac{sG'(s)^2}{G(s)|1+S(s)|^2}\frac1{2s|v(s)|^2} \le\frac{0.93(1+47\times10^{-6})^2}{(1-3\times10^{-6})(1-35\times10^{-6})^2}<0.930156.
\end{equation}
At infinity, $y=n(u_T)$ and $g=-a(u_T)$. By \eqref{Eq.prof.taubd}, \eqref{Eq.prof.reffar} and Lemma~\ref{Lem.prof.far},
\[|y|+|g|=o(s^{-2}),\qquad s^{5/2}(y',g')\in L^2(L).\]
Indeed all the terms containing derivatives of the coefficients are bounded after multiplication by $s^{5/2}$ by $C(s^{3/2}|u_T|+\sqrt s\,|v'|)$. In addition $s(y'',g'')\in L^2(L)$ by \eqref{Eq.prof.geom}. Differentiating \eqref{Eq.prof.true} once and twice, we obtain \eqref{Eq.weakfar}. Lemma~\ref{Lem.laurent} gives the convergent expansion at infinity, and in particular \eqref{Eq.far}.

\subsection{Analyticity on the open arms and at infinity}

\begin{lemma}\label{Lem.prof.analytic}
	The function $Z$ in \eqref{Eq.prof.true} is real analytic on each open half-line.
\end{lemma}

\begin{proof}
	It suffices to work near an arbitrary $p>0$. We prove analyticity by introducing a local translation into the equation. We include the argument since at present we only have $H^2_{\loc}$ regularity.

	Write $v_p=Z'(p)$ and let $d_0>0$ be sufficiently small. On $J_0=(-2,2)$ put
	\[W(x)=\frac{Z(p+d_0x)-Z(p)}{d_0}=v_px+U(x).\]
	Extending by the same formula to a slightly larger interval and multiplying $U$ by a fixed cut-off, we may assume $U\in H^2(\T)$, where $\T=\R/(2\pi\Z)$. We have $\|U\|_{H^2(\T)}=o(1)$ as $d_0\to0$. This follows from $U(0)=U'(0)=0$ and $\|U''\|_{L^2(-5/2,5/2)}\le\sqrt{d_0}\|Z''\|_{L^2(p-3d_0,p+3d_0)}$ before taking the cut-off.

	Denote by $H_{d_0}(z)$ the integral on the right hand side of \eqref{Eq.profile} with target $Z(p)+d_0 z$ and sources outside $p+d_0J_0$. For $|x|\le1$, this is a holomorphic function of $z$ in a neighborhood of $W(x)$ of radius independent of $d_0$. Its derivatives of every positive order are bounded there uniformly in $d_0$. In fact, for nearby sources with $|Q-p|>2d_0$, the bound for the derivative of order $k\ge1$ follows from
	\[C_k d_0^k\int_{2d_0}^{1} t^{-k-1}\dd t\le C_k .\]
	The remaining sources are separated from the target and the differentiated kernel is integrable at infinity.

	Fix $0<\epsilon<1/8$. Take a smooth function $\psi$ supported in $(-\epsilon/4,\epsilon/4)$ with $\psi(0)=1$. For $a$ real near zero let $\phi(x)=x+a\psi(x)$. For $w\in H^2(\T)$ of small norm define on $|x|<1$
	\begin{align*}
		\mathscr F(a,w)={}&(p+d_0\phi)\frac{\ol{W'+w'}}{\phi'}-\ol{Z(p)+d_0(W+w)}+H_{d_0}(W+w)\\
		&+\frac1{2\pi\ii}\pv\int_{J_0}\frac{\phi'(y)}{W(x)+w(x)-W(y)-w(y)}\dd y .
	\end{align*}
	The function $u_a=W\circ\phi-W$ extended by zero outside $J_0$ solves $\mathscr F(a,u_a)=0$, by the simultaneous change of the source and target variables. Also $u_a\to0$ in $H^2(\T)$ as $a\to0$, first for smooth functions and then by approximation.

	We claim that $\mathscr F$ is real analytic near zero from $\R\times H^2(\T)$ to $H^1(-1,1)$. We only need to consider the integral. For $t=y-x$ take a smooth even cut-off $\psi_0$ supported in $|t|<1/2$ and equal to one near zero. In this part expand the inverse chord quotient about $v_p$. Apart from constant factors the terms are
	\[\pv\int\psi_0(t)\phi'(x+t)\prod_{j=1}^n\left(\int_0^1 f_j(x+\alpha t)\dd\alpha\right)\frac{\dd t}t,\qquad f_j=U'+w'.\]
	The Fourier multipliers of these multilinear maps are averages of $\pv\int\psi_0(t)\e^{\ii \xi t}\dd t/t$, bounded uniformly in $\xi\in\R$ and in the symmetric truncation. Taking the absolute values of the Fourier coefficients, we put one factor in $\ell^2$ and the others in $\ell^1$, assigning one derivative to any one factor. Since the Fourier coefficients of an $H^1$ function are summable, the $H^1$ norm of the term is bounded by
	\[C^{n+1}(n+1)\|\phi'\|_{H^1}\prod_{j=1}^n\|f_j\|_{H^1}.\]
	The series therefore converges if $d_0$ and $\|w\|_{H^2}$ are small. On the remaining part the denominator is separated from zero, and the assertion follows by expanding its reciprocal.

	Let $\mathscr H_{\T}$ denote the Hilbert transform with symbol $-\ii\sgn k$ on $\T$, and put
	\[Pw=p\ol{w'}-\frac1{2\ii v_p^2}\mathscr H_{\T}w'.\]
	Let $\eta$ be a fixed smooth function supported in $(-1,1)$ and equal to one on $[-1/2,1/2]$. We have
	\begin{equation}\label{Eq.prof.frozen}
		\|\eta(\partial_w\mathscr F(0,0)w-Pw)\|_{H^1} \le o_{d_0\to0}(1)\|w\|_{H^2}+C\|w\|_{H^1}.
	\end{equation}
	Indeed the preceding series gives the first term when we replace $U$ by zero in the local integral. The derivative at the straight line is given by the kernel $-(w(x)-w(y))/(2\pi\ii v_p^2(x-y)^2)$. Replacing the cut-off kernel $(x-y)^{-2}$ by $1/(4\sin^2((x-y)/2))$ makes an error bounded by the last term in \eqref{Eq.prof.frozen}. The integral of $w(x)-w(y)$ against the latter kernel on the circle is $\pi\mathscr H_{\T}w'$, as can be seen by testing on the Fourier modes. The derivative of the separated integral and the terms of order zero are bounded by $C\|w\|_{H^1}$, and the change in the leading transport coefficient is $d_0x$. All constants in \eqref{Eq.prof.frozen} are independent of $\epsilon$.

	On the subspace of $H^2(\T)$ defined by $w(2\epsilon)=0$, $P$ is an isomorphism onto the mean zero subspace of $H^1(\T)$, with inverse norm independent of $\epsilon$. In fact, for $f=Pw$, we have
	\[p\ol f+\ol{(2\ii v_p^2)^{-1}}\mathscr H_{\T}f=\left(p^2+\frac1{4|v_p|^4}\right)w'.\]
	Here we have used the facts that $\mathscr H_{\T}$ commutes with conjugation and that $\mathscr H_{\T}^2=-\id$ on the mean zero subspace. Thus $w'$ is determined explicitly for every such $f$, and $w$ is obtained by taking its primitive with $w(2\epsilon)=0$. Notice that $p>0$ and $v_p\ne0$ suffice for this argument. The strict bound in \eqref{Eq.prof.k} will only be used for other purposes.

	Let $\eta_\epsilon$ be a smooth function equal to one on $[-\epsilon/2,\epsilon/2]$, supported in $(-\epsilon,\epsilon)$, with $|\partial_x^j\eta_\epsilon|\le C_j\epsilon^{-j}$. Write $w=\eta_\epsilon u$ and let $\Pi$ subtract the mean. We solve on the above subspace the equation
	\begin{equation}\label{Eq.prof.translate}
		\Pi\{Pu-Pw+\eta\mathscr F(a,w)\}=0.
	\end{equation}
	For $u=u_a$ we have $w=u_a$, hence \eqref{Eq.prof.translate} holds. Since $|u(x)|\le3\epsilon\|u'\|_\infty$ on the support of $\eta_\epsilon$,
	\[\|w\|_{H^1}\lesssim\epsilon^{1/2}\|u\|_{H^2},\qquad \|w\|_{H^2}\lesssim\epsilon^{-1/2}\|u\|_{H^2}.\]
	Also $\|(1-\eta)Pw\|_{H^1}\lesssim\|w\|_{L^1}$ by separation of the supports, moving the derivatives to the kernel. Thus the derivative of the left hand side of \eqref{Eq.prof.translate} in $u$ at $(0,0)$ differs from $P$ in operator norm by at most
	\[C\epsilon^{1/2}+o_{d_0\to0}(1)\epsilon^{-1/2}.\]
	Choosing first $\epsilon$ and then $d_0$ sufficiently small makes this derivative invertible. The real analytic implicit function theorem and local uniqueness imply that $a\mapsto u_a$ is real analytic into $H^2(\T)$. Evaluating at zero we conclude that $W(a)-W(0)$ is real analytic near $a=0$.
\end{proof}
It remains to justify the expansion at infinity. The preceding local analyticity argument cannot be applied at the reciprocal origin without first controlling its regularity across zero.
\begin{lemma}\label{Lem.laurent}
	Let $Z$ be odd and bounded on bounded sets. Suppose that \eqref{Eq.profile} holds for $|Q|>M$ and that
	\begin{equation}\label{Eq.weakfar}
		Z(Q)-Q=O(Q^{-2}),\qquad Q^{5/2}(Z'-1),\, QZ''\in L^2(M,\infty)
	\end{equation}
	for some $M>0$. There exist $R>M$ and $a_{2j-1}\in\C$ such that
	\begin{equation}\label{Eq.laurent}
		Z(Q)=Q+\sum_{j\ge2}a_{2j-1}Q^{1-2j}\qquad (|Q|>R).
	\end{equation}
	The series converges absolutely. In particular, the conclusion holds under \eqref{Eq.far}.
\end{lemma}

\begin{proof}
	Let $F(x)=xZ(1/x)$ for $x\ne0$ and $F(0)=1$. We have $F(-x)=F(x)$, $F(x)-1=O(|x|^3)$ and
	\[F'(x)=Z(Q)-QZ'(Q),\qquad F''(x)=Q^3Z''(Q),\qquad Q=1/x.\]
	By the weighted Hardy inequality,
	\[\int_M^\infty Q^3|Z(Q)-Q|^2\dd Q\le\frac14\int_M^\infty Q^5|Z'(Q)-1|^2\dd Q.\]
	Indeed, integrate the left hand side by parts and apply the Cauchy-Schwarz inequality. The boundary term at infinity vanishes since $Q^2|Z(Q)-Q|\le\frac12\|S^{5/2}(Z'(S)-1)\|_{L^2(Q,\infty)}$. It follows that $|x|^{-5/2}F',\,|x|F''\in L^2(-1/M,1/M)$, where the second derivative is first taken on each side of zero.

	We claim that $F\in H^{1+\nu}$ near zero for $\nu=3/5$. In fact, let $\chi_j$ be a smooth dyadic partition on $0<|x|\ll1$, with $|x|\sim r_j=2^{-j}$ on $\supp\chi_j$ and $|\chi_j'|\le C/r_j$. Then
	\[\|\chi_j F'\|_{H^\nu}\le C\|\chi_j F'\|_{L^2}^{1-\nu}\|\chi_j F'\|_{H^1}^\nu\le C r_j^{5/2-7\nu/2}.\]
	For clarity, the $H^{1+\nu}$ regularity here is across $x=0$. The weak derivative on the whole interval agrees with $F'$ on the two open half-intervals, by integration by parts and the continuity of $F$ at zero. Moreover, $\sum_j\chi_j F'$ converges in $H^\nu$ since $5/2-7\nu/2=2/5>0$. Consequently $F'\in H^\nu$ on the whole interval. In particular, the representative of $F'$ is continuous and $F'(0)=0$.

	Fix a small $d>0$ and write $V(r)=F(dr)$, $J=(-2,2)$. For the part $|S|>(2d)^{-1}$ of the integral in \eqref{Eq.profile} we use the change of variables $y=1/S$. Note that
	\begin{equation}\label{Eq.recipkernel}
		\frac{1}{y^2}\frac{1}{F(x)/x-F(y)/y} =\frac{F(y)^{-2}}{y/F(y)-x/F(x)}-\frac{1}{yF(y)}.
	\end{equation}
	The last term has zero symmetric integral at zero. For fixed $x\ne0$ the first term is bounded near $y=0$, and removing a vanishing interval about $y=x$ does not affect the integral of the last term.

	We specify the change of variables at the pole. If one removes $|S-1/x|<\epsilon$ in the original integral, the lengths of the two removed intervals in the variable $y=1/S$ are $x^2\epsilon(1+O_x(\epsilon))$. On a neighborhood of $x$, the first term on the right hand side of \eqref{Eq.recipkernel} equals a constant multiple of $(y-x)^{-1}$ plus an $O_x(|y-x|^{\nu-3/2})$ term, by the embedding $H^{1+\nu}\hookrightarrow C^{1,\nu-1/2}$. The latter term is integrable and the change in the integral of the pole is a constant multiple of the logarithm of the ratio of the two removed lengths. Thus the symmetric principal value in $y$ gives the same integral. The deletion at $y=0$ resulting from $|S|<L$ is symmetric, and it is essential here that $F$ is even.
	We get
	\begin{align}
		\ol{V'(r)}&=\frac d{2\pi\ii}\left(H_d(r/V(r))+\pv\int_J\frac{V(s)^{-2}\dd s}{s/V(s)-r/V(r)}\right),\qquad |r|<1,\label{Eq.reciprocal}\\
		H_d(z)&=\int_{|S|\le(2d)^{-1}}\frac{dz}{1-dzZ(S)}\dd S.\notag
	\end{align}
	Here $dz$ in the numerator denotes the product of $d$ and $z$. Since $d|Z(S)|\le1/2+O(d)$ on the interval of integration, $H_d$ is uniformly bounded on $|z|\le3/2$. At $r=0$ the left hand side is zero and the right hand side vanishes by oddness.

	We give the details of the analyticity argument. Extend $V-1$ from $J$ to $\T=\R/2\pi\Z$ with $\|V-1\|_{H^{1+\nu}(\T)}=o(1)$ as $d\to0$. Indeed, $\|V'\|_{L^2(J)}=d^{1/2}\|F'\|_{L^2(dJ)}$ and the fractional Sobolev seminorm of $V'$ equals $d^{1/2+\nu}$ times that of $F'$ on $dJ$. We then use a fixed bounded extension operator. Take $\chi\in C_c^\infty(-1/4,1/4)$ with $\chi(0)=1$. For $a$ real and small set $\Phi(r)=r+a\chi(r)$ and
	\[L(r)=\frac{\Phi(r)}{V(r)+w(r)},\qquad m(s)=\frac{\Phi'(s)}{(V(s)+w(s))^2}.\]
	For $|r|<1$ define
	\[\mathcal B(a,w)(r)=\frac1{2\pi\ii}\left(H_d(L(r))+\pv\int_J\frac{m(s)}{L(s)-L(r)}\dd s\right).\]
	The map $\mathcal B$ is real analytic from a fixed neighborhood of $(0,0)$ in $\R\times H^{1+\nu}(\T)$ into $H^\nu(-1,1)$, with the first derivative uniformly bounded for small $d$. To see this, note that $\|L'-1\|_{H^\nu(J)}$ is small. In the integral take $h=s-r$ and use a smooth even cutoff $\psi$ supported in $|h|<1/2$ and equal to one near zero. Expanding the denominator, we only need to estimate
	\begin{equation}\label{Eq.recipseries}
		\pv\int\psi(h)m(r+h)\left(\int_0^1(L'-1)(r+\lambda h)\dd\lambda\right)^n\frac{\dd h}h.
	\end{equation}
	Extend $m,L'-1$ to the torus. The multiplier in \eqref{Eq.recipseries} is an average of $\pv\int\psi(h)\e^{\ii\xi h}\dd h/h$, bounded uniformly in $\xi$ and in the symmetric truncation. Since $\nu>1/2$, putting the factor of largest frequency in $\ell^2$ and the others in $\ell^1$ gives the following bound for the $H^\nu$ norm,
	\[C^{n+1}(n+1)\|m\|_{H^\nu(J)}\|L'-1\|_{H^\nu(J)}^n.\]
	For the part with $1-\psi$ we can keep $s$ fixed. On the support of the integrand $|s-r|$ is bounded below, so the geometric series in $((L(s)-s)-(L(r)-r))/(s-r)$ converges even in $C^1$ in $r$, uniformly in $s$. The same applies to $H_d(L(r))$, since $L((-1,1))\subset\{|z|<5/4\}$. This proves the assertion.

	Choose $\eta\in C_c^\infty(-1,1)$ equal to one on $[-1/2,1/2]$ and denote by $\Pi$ the projection onto functions of mean zero. Consider the equation
	\begin{equation}\label{Eq.recipIFT}
		\Pi\left(\ol{w'}-d\eta(\Phi'\mathcal B(a,w)-\mathcal B(0,0))\right)=0,\qquad w(\pi)=0.
	\end{equation}
	The constant in the bound on the first derivative of $\mathcal B$ is uniform in $d$. Indeed for $|z|\le 3/2$ we have $|1-dzZ(S)|\ge 1/8$ in the definition of $H_d$ for $d$ sufficiently small. On each separated part of the kernel the denominator is bounded away from zero, uniformly for small $d$. In the local part, the bound for \eqref{Eq.recipseries} is summable in $n$, also after one differentiation with respect to $w$, on a fixed sufficiently small ball. It follows that the norm of the perturbation of $w\mapsto\ol{w'}$ in \eqref{Eq.recipIFT}, as an operator from $\{w\in H^{1+\nu}(\T):w(\pi)=0\}$ to the mean zero subspace of $H^\nu(\T)$, is $O(d)$. The inverse of the unperturbed operator is obtained by taking a primitive and then subtracting its value at $\pi$. Its norm is independent of $d$.
	Hence \eqref{Eq.recipIFT} has a unique small solution depending real analytically on $a$. By changing both the target and the source in \eqref{Eq.reciprocal}, we see that $w_a=V\circ\Phi-V$ solves \eqref{Eq.recipIFT}. In fact on the support of $1-\eta$ in $(-1,1)$, $\Phi$ is the identity and the difference of the two integrals vanishes by the source substitution. In the source substitution for $w_a$, $\Phi$ is a diffeomorphism of $J$ onto itself, restricts to the identity near its two endpoints, and $|\Phi(s)-\Phi(r)|/|s-r|\to\Phi'(r)>0$ as $s\to r$. The same pole subtraction as above justifies the transformation for every $|r|<1$, including $r=0$. The convergence $w_a\to0$ in $H^{1+\nu}$ follows by approximating $V$ by smooth functions and using the uniform boundedness of composition with $\Phi$ on $H^{1+\nu}$ for small $a$. The latter bound follows by changing both variables in the Gagliardo seminorm of $(V'\circ\Phi)\Phi'$. No extension of $V$ to a complex neighborhood is assumed in this argument. Thus $F(da)=1+w_a(0)$ is real analytic in $a$. The evenness of $F$ and $F-1=O(|x|^3)$ give \eqref{Eq.laurent}.
\end{proof}

\subsection{The angle at the center and the pitch}

\phantomsection\label{Sec.prof.end}

We now verify the conditions at the positive center in Definition~\ref{Def.profile}. The negative center then follows by symmetry. Put
\[b_*=1+\ell,\qquad c=c_X+\Delta,\qquad B=b_*^2B_X,\qquad a=a_X/b_* .\]
In particular $2\pi a^2 B=1$. For $s$ sufficiently small, \eqref{Eq.prof.innermost} gives
\[Z(G(s))-c=b_*z(s)+n(u)(s),\qquad G(s)=b_*^2s-a(u)(s).\]
By \eqref{Eq.prof.energy}, \eqref{Eq.prof.neargeom} and \eqref{Eq.prof.taubd},
\begin{equation}\label{Eq.prof.normal}
	\frac{n(u)}s,\quad\frac{n(u)'}v,\quad a(u)'\quad\text{belong to } L^2(\dd s/s^2)\quad\text{and are }O(s^{3/8}).
\end{equation}
Indeed their absolute values are bounded by $C(|u'|+s^{-2}|\Im u|)$. With $t=B_X/s$ as before, write
\begin{equation}\label{Eq.prof.theta}
	Z(G(s))-c=b_*a_Xs\e^{\ii(t+\theta_0+\varphi(s))}M(t)\e^{\ii\psi(t)}
\end{equation}
with $M>0$ and $\psi\to0$. By \eqref{Eq.prof.refexp} and \eqref{Eq.prof.normal},
\[M-1,\quad \psi,\quad \partial_t M,\quad \partial_t\psi\quad\text{belong to }L^2(\dd t)\quad\text{and are }O(s^{3/8}).\]

Here are details of the use of the weights. By \eqref{Eq.prof.energy} and \eqref{Eq.prof.tangent},
	\[\left|\frac{n(u)}s\right|+\left|\frac{n(u)'}v\right|+|a(u)'|\lesssim |u'|+\frac{|\Im u|}{s^2}\in L^2(\dd s/s^2).\]
	Indeed, $n(u)=v(\ii-\tau)\Im u$, $|v|\asymp s^{-1}$, $|v'/v|+|\tau'|\lesssim s^{-2}$, and $\tau$ is bounded. The pointwise estimates for these three quantities follow from \eqref{Eq.prof.neargeom}. For the quotient of $n(u)$ by $s\e^{\ii(t+\theta_0+\varphi(s))}$ the same bounds also hold for its $t$ derivative, since
	\[\left|\partial_t\left(\frac{n(u)}{s\e^{\ii(t+\theta_0+\varphi(s))}}\right)\right|\lesssim |n(u)|/s+s|n(u)'|\lesssim |n(u)|/s+|n(u)'/v|.\]
	The reference error $E_X$ and its total $t$ derivative are $O(s^{7/10})$. Taking the modulus and a continuous argument near $1$ gives the stated properties of $M$ and $\psi$, including the $L^2$ properties of their derivatives. We have not asserted that $\varphi$ belongs to $L^2(\dd t)$.
Set
\[\theta=t+\varphi(s)+\psi(t),\qquad p=B/\theta,\qquad \Gamma(p)=G(s).\]
Since $\partial_t\theta=1+o(1)$, this gives an increasing change of variables near zero with $\Gamma(0)=0$. By Lemma~\ref{Lem.prof.analytic} the change between $p$ and $Q=\Gamma(p)$ is smooth at every positive point sufficiently close to zero. We have
\begin{align}
	\zeta(p)&=Z(\Gamma(p))-c=\zeta_0(p)A(p),\qquad
	\zeta_0(p)=ap\e^{\ii(\theta+\theta_0)},\qquad v_0=\zeta_0',\notag\\
	A&=\frac\theta t M,\qquad
	\Gamma'(p)=\frac{G'(s)}{b_*^2}\left(\frac\theta t\right)^2\frac1{\partial_t\theta},\qquad
	\frac{\zeta'}{v_0}=A+\frac{\partial_\theta A}{\ii-p/B}.\label{Eq.prof.clock}
\end{align}
From now on $\partial_\theta=-p^2\partial_p/B$. We denote by $\mathcal H$ the space $L^2((0,d_0),\dd p/p^2)$ for $d_0>0$ sufficiently small. We may decrease $d_0$ from line to line. Since $\partial_t\varphi=O(s^{2\sqrt3-2})$ and $\theta/t-1=O(s)$, we conclude that
\begin{equation}\label{Eq.prof.angzero}
	A-1,\quad \partial_\theta A,\quad \zeta'/v_0-1,\quad\Gamma'-1\quad \text{belong to }\mathcal H\quad\text{and are }O(p^{3/8}).
\end{equation}

Next we prove the estimate of the chords
\begin{equation}\label{Eq.prof.finalchord}
	\left|\frac{\zeta(p)-\zeta(p')}{\zeta_0(p)-\zeta_0(p')}-1\right|\lesssim p^{3/8}, \qquad 0<p'<p<d_0 .
\end{equation}
This is stronger than a pointwise estimate of the error in the radius. Let $p,p'$ correspond to $s,\sigma$, respectively, and suppose first that $s/2\le\sigma<s$. By \eqref{Eq.prof.referencechord} and \eqref{Eq.prof.neargeom}, the function $1+\mathcal E(s)=(Y(s)-c)/(b_*z_0(s))$ satisfies
\[|\mathcal E(s)|\lesssim s^{3/8},\qquad |\mathcal E(s)-\mathcal E(\sigma)|\lesssim s^{3/8}\frac{|z_0(s)-z_0(\sigma)|}s .\]
In the second inequality one uses the difference of $Y-c-b_*z_0$ before dividing by $z_0$. The function $\alpha(s)=\arg(1+\mathcal E(s))=\varphi(s)+\psi(t)$ satisfies the same bounds. Since
\[\zeta_0(p)=b_*z_0(s)\frac{\e^{\ii\alpha(s)}}{1+\alpha(s)s/B_X},\]
the multiplier of $b_*z_0$ minus one also satisfies these bounds, using $|s-\sigma|\lesssim|z_0(s)-z_0(\sigma)|$. Thus both chords differ from $b_*(z_0(s)-z_0(\sigma))$ by at most $Cs^{3/8}|z_0(s)-z_0(\sigma)|$. If $\sigma<s/2$, use just the pointwise estimates. This proves \eqref{Eq.prof.finalchord}.

Notice that the use of \eqref{Eq.prof.neargeom} in this argument is for arbitrary pairs $0<\sigma<s$, not just pairs on the same ray. Taking the smaller of the two angular differences modulo $2\pi$ is justified by the periodicity in \eqref{Eq.prof.refexp}. For comparable $s,\sigma$, we have
	\[|\alpha(s)-\alpha(\sigma)|\lesssim s^{3/8}|z_0(s)-z_0(\sigma)|/s.\]
	Thus changing the factor $\e^{\ii\alpha(s)}$ in $\zeta_0(p)$ costs at most $Cs^{3/8}|z_0(s)-z_0(\sigma)|$ in the chord, and changing the factor $(1+s\alpha(s)/B_X)^{-1}$ costs no more, by using $|s-\sigma|\lesssim|z_0(s)-z_0(\sigma)|$. The same comparisons apply when the two points are on consecutive turns. We do not infer the chord estimate from an estimate of the tangent or of the position at a single point.
In particular, taking $B/p'=B/p+2\pi$ gives
\[ap A(p)-ap'A(p')=a(p-p')\big(1+O(p^{3/8})\big) =\frac{2\pi a}{B}p^2\big(1+O(p^{3/8})\big).\]

It remains to verify the integral condition in \eqref{Eq.coregraph}. The power $3/8$ in \eqref{Eq.prof.angzero} would be insufficient even if it were available for the next derivatives. We will use the equation to obtain the extra derivatives in $L^2(\dd\theta)$.

We first record two consequences of \eqref{Eq.prof.finalchord}. For $p,\sigma\asymp r$, write $B/\sigma-B/p=2\pi n+\alpha$, $|\alpha|\le\pi$. Then
\begin{equation}\label{Eq.prof.turns}
	|\zeta(p)-\zeta(\sigma)|\asymp r(r|n|+|\alpha|),\qquad \left|\frac{\dd\sigma}{\dd\alpha}\right|\asymp r^2.
\end{equation}
Here the derivative is taken on each interval of fixed $n$. Also, if $p$ and $\sigma$ differ by a factor of at least two, then the chord is comparable to $\max\{p,\sigma\}$. In the first case and for $|p-\sigma|\le C r^3$, the chord is comparable to $|p-\sigma|/r$.

\begin{lemma}\label{Lem.prof.local}
	Let $0<Q\ll1$ and
	\[W_Q(x)=\frac{Z(Q+Q^3x)-Z(Q)}{Q^2},\qquad L_Q=1+|\log Q|.\]
	For each fixed $M>0$ we have $\|W_Q''\|_{L^2(-M,M)}\le C_M QL_Q$. In the variable $p$ put
	\[V_p(x)=\frac{\zeta(p+p^3x)-\zeta(p)}{p^2}.\]
	Then
	\begin{equation}\label{Eq.prof.local}
		\|V_p''\|_{L^2(-M,M)}+\|\partial_x\{\Gamma'(p+p^3x)\}\|_{L^2(-M,M)} \le C_M p L_p .
	\end{equation}
\end{lemma}

\begin{proof}
	The last bounds in \eqref{Eq.prof.geom} give $s\lambda y''/v,s\lambda G''\in L^2$ near zero, since $g_2$ is linear there. Using $\lambda\asymp s^2$, $|v|\asymp s^{-1}$ and $|X''|\lesssim s^{-3}$, we get $\int_0^{d_0}(s^8|Y''|^2+s^6|G''|^2)\dd s<\infty$. By \eqref{Eq.prof.true},
	\[Z''(G(s))=\frac{Y''(s)G'(s)-Y'(s)G''(s)}{G'(s)^3}.\]
	Since $G(s)\asymp s$, $G'\asymp1$ and $|Y'|\lesssim s^{-1}$, we get $\int_0^{d_0}Q^8|Z''|^2\dd Q<\infty$ (decreasing $d_0$ if necessary). On any fixed bounded interval in $x$ we have $W_Q''(x)=Q^4 Z''(Q+Q^3x)$, which gives $\|W_Q''\|_2^2\lesssim Q^{-3}\int_{Q/2}^{2Q}S^8|Z''(S)|^2\dd S$. This explains why three applications of the local estimate suffice even without the second derivative condition of Definition~\ref{Def.profile}.
	Thus, on any fixed bounded interval,
	\[\|W_Q''\|_2\lesssim Q^{-3/2},\qquad |W_Q(x)-W_Q(y)|\asymp|x-y|.\]
	For the last comparison use \eqref{Eq.prof.turns} and $\Gamma'\to1$.

	Take fixed $0<a_1<a_2$. The equation on $|x|<a_1$ reads
	\begin{equation}\label{Eq.prof.rescale}
		(1+Q^2x)\ol{W_Q'(x)}+\frac{Q}{2\pi\ii}\pv\int_{-a_2}^{a_2} \frac{\dd y}{W_Q(x)-W_Q(y)}=F_Q(x),
	\end{equation}
	where $\|F_Q'\|_\infty\lesssim QL_Q$. To see this estimate, the derivative of the target is $Q^2W_Q'(x)$. For a source outside the integration interval in \eqref{Eq.prof.rescale} with circulation comparable to $Q$, we have $|p-\sigma|\gtrsim Q^3$ in the coordinates of \eqref{Eq.prof.turns}, where $p=\Gamma^{-1}(Q+Q^3x)$. Consequently the integral of the inverse squared distance over these sources is at most
	\[C\int_{c_1Q}^{\pi}\frac{\dd\alpha}{\alpha^2} +C\sum_{1\le n\le C/Q}\int_0^\pi\frac{\dd\alpha}{(nQ+\alpha)^2} \lesssim L_Q/Q .\]
	For the remaining sources the corresponding integral is $O(1/Q)$ by the estimate for different scales, separation of the arms and \eqref{Eq.far}. This proves the asserted bound for $F_Q'$.

	The Cauchy operator with kernel $1/(W_Q(x)-W_Q(y))$ on $(-a_2,a_2)$ has $L^2$ norm at most $CL_Q$. In fact, subtract $1/(W_Q'(x)(x-y))$. The remainder is bounded in modulus by
	\[C\min\{1,Q^{-3/2}|x-y|^{1/2}\}/|x-y|,\]
	whose row and column integrals are bounded by $CL_Q$. For a smooth regular arc $W$ we have
	\begin{align*}
		\partial_x\pv\int_{-a_2}^{a_2}\frac{\dd y}{W(x)-W(y)}
		&=W'(x)\pv\int_{-a_2}^{a_2}\frac{(1/W')'(y)}{W(x)-W(y)}\dd y\\
		&\quad-W'(x)\left[\frac1{W'(y)(W(x)-W(y))}\right]_{y=-a_2}^{y=a_2}.
	\end{align*}
	This follows by differentiating the two truncated integrals and integrating by parts in $y$. The endpoint terms at $y=x\pm\epsilon$ cancel in the limit. The two remaining boundary terms are bounded for $W=W_Q$, $|x|\le a_1$. Differentiating \eqref{Eq.prof.rescale} gives
	\[\|W_Q''\|_{2,(-a_1,a_1)}\le C QL_Q\left(1+\|W_Q''\|_{2,(-a_2,a_2)}\right).\]
	Apply this estimate on three successive pairs of fixed nested intervals, with $(-M,M)$ as the smallest one. Using the preliminary bound on the largest interval gives
	\begin{equation}\label{eq:three-interior}
		\|W_Q''\|_{2,(-M,M)}\le C_M\big(QL_Q+(QL_Q)^2+(QL_Q)^3(1+Q^{-3/2})\big)\le C_M QL_Q .
	\end{equation}
	Indeed $Q^{1/2}L_Q^2$ is bounded near zero.

	For the second assertion differentiate the inverse function $p=p(Q)$ given by the angle. We have
	\[p'(Q)=-\frac{p(Q)^2}{B}\Im\frac{Z'(Q)}{Z(Q)-c}.\]
	On the scale $Q+Q^3x$, the $x$ derivatives of $p(Q+Q^3x)/Q$ and $(Z(Q+Q^3x)-c)/Q$ are $O(Q^2)$ and $O(Q)$, respectively. Both quotients are bounded away from zero. The $x$ derivative of $QZ'(Q+Q^3x)$ has $L^2$ norm $O(QL_Q)$ by the first assertion. Hence the same estimate holds for the $x$ derivative of $p'(Q+Q^3x)$. With $Q=\Gamma(p)$ the map $x\mapsto(\Gamma(p+p^3x)-Q)/Q^3$ has derivative bounded above and below by positive constants. We obtain \eqref{Eq.prof.local} by taking the reciprocal of $p'$ and using $\zeta'=Z'(\Gamma)\Gamma'$.
\end{proof}

\begin{lemma}\label{Lem.prof.kernels}
	Let $e$ be a bounded smooth function on $(0,d_0]$ in $\mathcal H$. Suppose for every fixed $M$ and $p$ sufficiently small
	\[\|\partial_x\{e(p+p^3x)\}\|_{L^2(-M,M)}\le C_M p L_p .\]
	Put $D_{p\sigma}=\zeta(p)-\zeta(\sigma)$. Then near $p=0$,
	\begin{equation}\label{Eq.prof.kernels}
		p\pv\int_0^{d_0}\frac{e(\sigma)}{\sigma D_{p\sigma}}\dd\sigma,\qquad p\operatorname{f.p.}\int_0^{d_0}\frac{e(\sigma)}{D_{p\sigma}^2}\dd\sigma \quad\text{belong to }\mathcal H.
	\end{equation}
	In the second integral one deletes $|\sigma-p|<h$ and subtracts $2e(p)/(h\zeta'(p)^2)$ before letting $h\downarrow0$.
\end{lemma}

\begin{proof}
	Let $r<p<2r$, $4r<d_0$. The part with $\sigma\notin(r/2,4r)$ in both integrals is bounded by
	\[C\int_0^p |e(\sigma)|\frac{\dd\sigma}{\sigma} +Cp\int_p^{d_0}|e(\sigma)|\frac{\dd\sigma}{\sigma^2}.\]
	These operators are bounded on $\mathcal H$, as is seen by putting $\sigma=pt$ and using $\|e(pt)\|_{\mathcal H}\le\sqrt t\|e\|_{\mathcal H}$ with $e$ extended by zero.

	Divide the target interval into intervals $I_j$ of length between $r^3/2$ and $r^3$. Let $I_j^*$ be the interval with the same midpoint and five times the length. First take $p\in I_j$ and $\sigma\in(r/2,4r)\setminus I_j^*$.

	For the comparable source interval the constants in \eqref{Eq.prof.turns} may depend on the fixed ratio $4/(1/2)$, but not on $r$. If $p\in(r,2r)$ and $\sigma\in(r/2,4r)$, then for fixed $p$ the change from $\sigma$ to the angle has Jacobian comparable to $r^2$, on either side of the pole. For fixed $\sigma$ the same is true of the change from $p$ to the angle. There are at most $C/r$ possible integers $n$ in \eqref{Eq.prof.turns}. If $|\sigma-p|\ge c r^3$, then on the interval corresponding to $n=0$ we have $|\alpha|\ge c' r$. On this interval the row and column integrals of $|D_{p\sigma}|^{-1}$ are bounded by $Cr L_r$. On the remaining intervals they are bounded by $Cr\sum_{n=1}^{C/r}\log(1+C/(nr))\le C$. The same estimates apply on any subsets of these intervals.
	This proves the desired unweighted $L^2$ bound on this part by Schur's test.

	For the square kernel take disks $B_\sigma$ of radius $\epsilon r^2$ centered at $\zeta(\sigma)$ for $r/2<\sigma<4r$, with $\epsilon$ a sufficiently small fixed number. Two intersecting disks have parameters differing by at most $C\epsilon r^3$, by \eqref{Eq.prof.turns}. In particular $B_p$ and $B_\sigma$ are disjoint on the part under consideration. Define
	\[Jf(w)=\int_{r/2}^{4r}\frac{\mathbf1_{B_\sigma}(w)}{|B_\sigma|}f(\sigma)\dd\sigma .\]
	Since $|\{\sigma:w\in B_\sigma\}|\lesssim r^3$, the Cauchy-Schwarz inequality gives $\|J\|_{L^2(\dd\sigma)\to L^2(\dd A)}^2\lesssim1/r$, where $\dd A$ is area measure. The plane singular integral $\mathcal T$ with kernel $\pv(w-z)^{-2}$ has $L^2$ norm $\pi$. Indeed $\partial_{\ol w}(1/w)=\pi\delta_0$ and $\partial_w(1/w)=-\pv w^{-2}$, so that the Fourier multiplier has modulus $\pi$ away from the origin.

	More precisely, for any $w$ belonging to one of the disks, all the other disks containing $w$ have centers within distance $2\epsilon r^2$ of its center. By the first estimate in \eqref{Eq.prof.turns}, their labels must lie on the same turn for $\epsilon$ sufficiently small, and must differ from the first label by at most $C\epsilon r^3$. By the Cauchy-Schwarz inequality,
	\[\int_{\R^2}|Jf(w)|^2\dd A(w)\le\frac{C r^3}{|B_\sigma|}\int_{r/2}^{4r}|f(\sigma)|^2\dd\sigma\lesssim r^{-1}\|f\|_2^2.\]
	Put $b_p=\mathbf1_{B_p}/|B_p|$. The kernel $\langle\mathcal T b_\sigma,b_p\rangle_{L^2(\dd A)}$ of $J^*\mathcal TJ$ is bounded by $\pi/|B_\sigma|\lesssim r^{-4}$ since all the disks have the same area. For disjoint disks it equals $(\zeta(p)-\zeta(\sigma))^{-2}$ by the mean value property applied twice. For $\epsilon$ small all overlapping pairs lie in the removed rectangles. Since both the row and column lengths are $O(r^3)$, the norm of the removed part on $L^2(\dd p)$ is $O(r^{-1})$. This use of cancellation between turns avoids a factor $L_r$ in the absolute row integral.
	Multiplication by $p$ gives the asserted uniform bound.

	It remains to estimate each rectangle $I_j\times I_j^*$. Let $p_j$ be its center in the target variable. Use the variables $p=p_j+p_j^3x$, $\sigma=p_j+p_j^3 y$, and write $V=V_{p_j}$, $e_j(y)=e(p_j+p_j^3y)$. In these coordinates the intervals have lengths bounded above and below and the target stays a fixed distance away from the source endpoints. Since $|V(x)-V(y)|\asymp|x-y|$ and $\|V''\|_2\lesssim rL_r$, the Cauchy integral in these coordinates has uniformly bounded $L^2$ norm by the subtraction used for \eqref{Eq.prof.rescale}. This proves the local estimate for the first operator in \eqref{Eq.prof.kernels}, which has an extra factor of order $r$. The second one is a bounded target multiplier times
	\[\operatorname{f.p.}\int\frac{e_j(y)}{(V(x)-V(y))^2}\dd y =\left[\frac{e_j(y)}{V'(y)(V(x)-V(y))}\right]_{\partial I_j^*} -\pv\int\frac{(e_j/V')'(y)}{V(x)-V(y)}\dd y .\]
	Here the bracket is evaluated at the endpoints in the rescaled coordinates.

	To check the finite part and its sign, for $V,e_j$ as in the last display put $f=e_j/V'$. On each interval with $y=x\pm h$ as an endpoint, we use $\partial_y(1/(V(x)-V(y)))=V'(y)/(V(x)-V(y))^2$. By Taylor's formula, for fixed $x$ in the interior,
	\[\frac{f(x\pm h)}{V(x)-V(x\pm h)}=\mp\frac{e_j(x)}{h V'(x)^2}-\frac{f'(x)}{V'(x)}+\frac{f(x)V''(x)}{2V'(x)^2}+O_x(h).\]
	Taking the difference of the two boundary terms at the deleted points cancels the two constant terms and gives $2e_j(x)/(h V'(x)^2)+O_x(h)$. Thus the finite part on the left hand side has exactly the convention in the statement of the lemma. We use the $L^2$ estimate on $(e_j/V')'$ only after taking this limit for the smooth arc at a fixed $p_j>0$.
	Since $\|e_j'\|_2+\|V''\|_2\lesssim rL_r$ and $e$ is bounded, the last integral has $L^2$ norm $O(rL_r)$. The boundary term is bounded by $C(\|e_j\|_2+rL_r)$ by the one dimensional Sobolev inequality. Returning to $p$, the $L^2(I_j)$ norm of the local part is at most
	\[C\big(\|e\|_{2,I_j^*}+r^{3/2}rL_r\big).\]
	The intervals $I_j^*$ have bounded overlap and there are $O(r^{-2})$ of them. Squaring, summing and multiplying by $r^{-2}$ yields for both operators the bound
	\[C\int_{r/2}^{4r}|e(\sigma)|^2\frac{\dd\sigma}{\sigma^2}+CrL_r^2.\]
	This is summable over dyadic $r$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{Thm.profExistence}]
	For small $p$ we write \eqref{Eq.profile} in the form
	\begin{equation}\label{Eq.prof.innerU}
		U(p):=\ol{Z(\Gamma(p))-\Gamma(p)Z'(\Gamma(p))} =H_0(c+\zeta(p))+\frac1{2\pi\ii}\pv\int_0^{d_0}\frac{\Gamma'(\sigma)}{D_{p\sigma}}\dd\sigma ,
	\end{equation}
	where $H_0$ is holomorphic in a neighborhood of $c$. This follows by removing the part $0<Q<\Gamma(d_0)$ of the positive arm and pairing the two tails at infinity. Set
	\[U_*=H_0(c)-\frac1{2\pi\ii}\int_0^{d_0}\frac{\Gamma'(\sigma)}{\zeta(\sigma)}\dd\sigma,\qquad H_1=\frac{v_0'}{v_0^2}=\frac1{\zeta_0(1+\ii p/B)^2}.\]
	The integral defining $U_*$ converges. After subtraction of $1/\zeta_0$ it converges absolutely by \eqref{Eq.prof.angzero} and the Cauchy-Schwarz inequality. The integral of $1/\zeta_0$ converges by integration by parts in the variable $\theta$.

	The derivative in the integral containing $\Gamma'$ can be taken first with $p$ restricted to a compact subinterval of $(0,d_0)$. Sources near $\sigma=0$ are separated from the target and $\Gamma'$ is bounded. Hence these differentiated integrals converge locally uniformly. The two boundary terms from the moving deletion $|\sigma-p|<h$ are
	\[\frac{\Gamma'(p-h)}{D_{p,p-h}}-\frac{\Gamma'(p+h)}{D_{p,p+h}}=\frac{2\Gamma'(p)}{h\zeta'(p)}+O_p(h).\]
	It follows, using the local smoothness and the same constant-term cancellation as in Lemma~\ref{Lem.prof.kernels}, that
	\[\frac\dd{\dd p}\pv\int_0^{d_0}\frac{\Gamma'(\sigma)}{D_{p\sigma}}\dd\sigma=-\zeta'(p)\operatorname{f.p.}\int_0^{d_0}\frac{\Gamma'(\sigma)}{D_{p\sigma}^2}\dd\sigma.\]
	We have not changed variables in the finite part integral. Only the simple principal value in \eqref{Eq.prof.innerU} is obtained by changing circulation variables.

	Put $e_1=\Gamma'-\zeta'/v_0$ and $e_2=p(H_1-\Gamma'/\zeta)$. By \eqref{Eq.prof.angzero} both functions are bounded and belong to $\mathcal H$. They satisfy the derivative assumption in Lemma~\ref{Lem.prof.kernels}. Indeed, on the scale $p+p^3x$, the derivatives in $x$ of $\Gamma'$ and $p\zeta'$ have $L^2$ norms bounded by $CpL_p$ by \eqref{Eq.prof.local}, and the derivatives of $\zeta/p$, $p v_0$ and $pH_1$ are $O(p)$, with the normalizing factors $p$ here held fixed. The denominators $\zeta/p$ and $p v_0$ are bounded away from zero.

	Integrating by parts, we have
	\begin{align*}
		\operatorname{f.p.}\int_0^{d_0}\frac{\Gamma'(\sigma)}{D_{p\sigma}^2}\dd\sigma
		={}&\operatorname{f.p.}\int_0^{d_0}\frac{e_1(\sigma)}{D_{p\sigma}^2}\dd\sigma
		+\pv\int_0^{d_0}\frac{H_1(\sigma)}{D_{p\sigma}}\dd\sigma
		+\frac1{v_0(d_0)D_{p d_0}} .
	\end{align*}
	At zero the boundary term vanishes since $1/v_0\to0$. At $\sigma=p$ the singular terms give the subtracted part in the definition of the finite part. Differentiating \eqref{Eq.prof.innerU} and using
	\[\frac1{\zeta(p)}\left(\frac1{D_{p\sigma}}+\frac1{\zeta(\sigma)}\right) =\frac1{\zeta(\sigma)D_{p\sigma}},\]
	we obtain
	\begin{align*}
		\partial_\theta U+\frac{\partial_\theta\zeta}{\zeta}(U-U_*)
		=O(p)-\frac{\partial_\theta\zeta}{2\pi\ii}
		\left(\operatorname{f.p.}\int_0^{d_0}\frac{e_1(\sigma)}{D_{p\sigma}^2}\dd\sigma+
		\pv\int_0^{d_0}\frac{e_2(\sigma)}{\sigma D_{p\sigma}}\dd\sigma\right).
	\end{align*}
	In obtaining this formula the integrals with $H_1$ and $\Gamma'/\zeta$ are to be combined with a common lower endpoint tending to zero. In fact, $H_1-1/\zeta_0$ is bounded, and
	\[\int_0^{d_0}\left|\frac{\Gamma'}{\zeta}-\frac1{\zeta_0}\right|\dd\sigma\lesssim \sqrt{d_0}\left\|\frac{\Gamma'}A-1\right\|_{\mathcal H}<\infty.\]
	The integral of $1/\zeta_0$ converges after the change $\sigma=B/\theta$ and integration by parts. The same convergence at $\sigma=0$ holds if its integrand is multiplied by $1/D_{p\sigma}$, by subtracting the value $1/\zeta(p)$ from this latter factor and using $|\zeta(\sigma)|\lesssim\sigma$. These observations justify the cancellation at the lower endpoint before applying Lemma~\ref{Lem.prof.kernels} to $e_2$. In addition, the boundary term at $d_0$ is separated from the target. It contributes $O(p)$ after multiplication by $\partial_\theta\zeta$. Since $H_0$ is holomorphic near $c$ and $H_0(c+\zeta)-H_0(c)=O(p)$, all the holomorphic terms also contribute $O(p)$. Since $U=O(1)$ by \eqref{Eq.prof.clock} and $|\partial_\theta\zeta|\lesssim p$, the preceding identity and Lemma~\ref{Lem.prof.kernels} give $\partial_\theta U+(\partial_\theta\zeta/\zeta)(U-U_*)\in\mathcal H$. Moreover,
	\[\partial_\theta\left\{\frac{\zeta}p(U-U_*)\right\}=\frac{\zeta}p\left\{\partial_\theta U+\frac{\partial_\theta\zeta}{\zeta}(U-U_*)\right\}+\frac{\zeta}{B}(U-U_*).\]
	The last term is $O(p)$. Consequently, without using any estimate for $\partial_\theta^2 A$ or $\partial_\theta\Gamma'$, we obtain
	\begin{equation}\label{Eq.prof.product}
		\partial_\theta\left\{\frac{\zeta}p(U-U_*)\right\}\in\mathcal H.
	\end{equation}

	On the other hand, the expression in braces is
	\begin{equation}\label{Eq.prof.expand}
		a A\e^{\ii(\theta+\theta_0)}(\ol c-U_*)+a^2pA^2+ a^2 B\frac{\Gamma}{p\Gamma'}A\left(\partial_\theta A-\frac pB A-\ii A\right).
	\end{equation}
	To extract the two derivatives, the Cauchy-Schwarz inequality first gives $|f(\theta+\pi)-f(\theta)|\le\sqrt\pi\|\partial_\theta f\|_{L^2(\theta,\theta+\pi)}\to0$ for $f=(\zeta/p)(U-U_*)$. On the other hand, the two last terms in \eqref{Eq.prof.expand} have limits and $A\to1$. This proves $U_*=\ol c$. We have
	\[\Im f=-a^2B\frac{\Gamma}{p\Gamma'}A^2,\qquad \Re f=a^2pA^2+a^2B\frac{\Gamma}{p\Gamma'}A\left(\partial_\theta A-\frac pB A\right).\]
	We have $\partial_\theta(\Gamma/p)=(\Gamma-p\Gamma')/B=O(p)$ and hence $\partial_\theta((\Gamma/p)A^2)\in\mathcal H$. Since $(\Gamma/p)A^2\to1$ and $\Gamma'\to1$, differentiation of the first equality yields $\partial_\theta\Gamma'\in\mathcal H$. Now the factor $(\Gamma/(p\Gamma'))A$ in the second equality is bounded below by a positive constant and its derivative belongs to $\mathcal H$. The function $\partial_\theta A-(p/B)A$ is bounded, so differentiation of the second equality yields $\partial_\theta^2 A\in\mathcal H$. The formula for $\zeta'/v_0$ in \eqref{Eq.prof.clock} then gives $\partial_\theta(\zeta'/v_0)\in\mathcal H$. Since $|\dd\theta|=B\dd p/p^2$ and $\partial_\theta=-p^2\partial_p/B$,
	\[\int_0^{d_0}p^2\left(|\Gamma''|^2+\left|\left(\frac{\zeta'}{v_0}\right)'\right|^2\right)\dd p=B\int_{B/d_0}^\infty\left(|\partial_\theta\Gamma'|^2+\left|\partial_\theta\left(\frac{\zeta'}{v_0}\right)\right|^2\right)\dd\theta<\infty.\]
	This proves the integral condition in \eqref{Eq.coregraph}. The chord estimate was established in \eqref{Eq.prof.finalchord}.

	Finally \eqref{Eq.prof.energy} gives $|\Delta|\le0.583\times10^{-6}a_Xd$ and $|\ell|\le0.691\times10^{-6}$. Substituting $a_X<0.234082$ and \eqref{Eq.prof.refcenter} into $c=c_X+\Delta$ and $B=(1+\ell)^2B_X$ gives \eqref{Eq.prof.location} and the interval for $B$. For the separation let $c_0=0.22546841194624-0.07630591449543\ii$. By squaring the endpoints one checks $0.47606132954712<2|c_0|<0.47606132954713$. Since $\big|2|c|-2|c_0|\big|<1.54\times10^{-9}$, we obtain the second inequality in \eqref{Eq.prof.spacing}. The estimates of the radius and of the distance between two consecutive turns follow from \eqref{Eq.prof.angzero} and \eqref{Eq.prof.finalchord}. The proof is complete.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:euler}]
Let $z(t,\gamma)=tZ(\gamma/t)$ for $t>0$, let $\omega(t)=z(t,\cdot)_\#\dd\gamma$, and put $K(x)=x^\perp/(2\pi|x|^2)$. By Lemma~\ref{Lem.chords}, $|z(t,\gamma)-z(t,\sigma)|\ge a_0|\gamma-\sigma|$ and $\omega(t)(B(x,r))\le 2r/a_0$, uniformly in $t$. We prove the weak vorticity formulation first. The integral at infinity is taken by symmetric truncation of the circulation, as in \eqref{Eq.profile}. This convention is necessary for the infinite straight sheet.

For $\phi\in C_c^\infty((0,\infty)\times\R^2)$ the identity is, with $x=z(t,\gamma)$ and $y=z(t,\sigma)$,
\begin{align*}
 0={}&\int_0^\infty\!\int\partial_t\phi(t,x)\dd\omega(t,x)\dd t\\
 &+\frac12\int_0^\infty\lim_{L\to\infty}\iint_{|\gamma|,|\sigma|<L}
 K(x-y)\cdot\big(\nabla\phi(t,x)-\nabla\phi(t,y)\big)\dd\sigma\dd\gamma\dd t.
\end{align*}
First suppose that $\nabla\phi$ vanishes near both moving centers. Its support on the sheet then stays in a compact set of regular labels away from zero. There the simple pole in the Birkhoff-Rott integral can be subtracted uniformly. Differentiate $\int\phi(t,z(t,\gamma))\dd\gamma$ and apply \eqref{Eq.profile}. Delete $|\gamma-\sigma|<\epsilon$ before symmetrizing. On bounded label intervals the symmetrized integrand is uniformly bounded by $C\|\nabla^2\phi\|_\infty$. For $x$ in a fixed compact set and $|\sigma|$ sufficiently large,
\[
 |K(x-z(t,\sigma))+K(x+z(t,\sigma))|\le C|\sigma|^{-2}
\]
uniformly on bounded time intervals, by oddness and \eqref{Eq.far}. These estimates justify first taking $\epsilon\downarrow0$ and then $L\to\infty$.

To remove the restriction on $\phi$, it suffices to work on $t_0\le t\le t_1$ with $t_0>0$. Choose a smooth cutoff $\chi$ supported in the ball of radius two and equal to one in the unit ball. For each of $x_c=tc,-tc$, subtract from $\phi$ the function $\chi((x-x_c)/r)(\phi(t,x)-\phi(t,x_c))$. The balls are disjoint for $r$ small. Each correction has time derivative and gradient bounded independently of $r$, and second derivative bounded by $C/r$. Its time derivative costs $O(r)$ by the mass bound. For pairs in $B(x_c,4r)^2$ the symmetrized integrand is $O(1/r)$, and hence its integral is $O(r)$. For $x\in B(x_c,2r)$ and $4r<|y-x_c|<R$ the integral is $O(r(1+|\log r|))$ since the inner mass is $O(r)$, while each of the $O(1+|\log r|)$ dyadic annuli contributes at most a constant to the outer integral. Beyond a fixed large ball use the symmetric pairing at infinity, at cost $O(r)$. Taking $r\downarrow0$ proves the identity. Finally $|z(t,\gamma)-\gamma|\le t\sup_{Q\ne0}|Z(Q)-Q|$, so $\omega(t)$ converges against every compactly supported continuous test to length measure on the horizontal axis as $t\downarrow0$. The symmetrized integrals for fixed smooth tests are bounded uniformly down to $t=0$ by the same compact mass and symmetric tail bounds, giving the stated initial-value formulation.

The associated velocity is locally square integrable. Indeed, define $u=K*\omega$ by the symmetric truncation above. The contribution of distant sources is locally bounded by the paired tail estimate. For the remaining sources use
\[
 \int_{B(0,R)}\frac{\dd x}{|x-y|\,|x-y'|}\le C\left(1+\log_+\frac{4R}{|y-y'|}\right),\qquad y,y'\in B(0,2R),\quad y\ne y'.
\]
This follows by splitting at distances comparable with $|y-y'|$ and integrating on the complementary annuli. Integrating in $y,y'$ against $\omega(t)$ and using $\omega(t)(B(y,r))\le 2r/a_0$ gives a uniform local $L^2$ bound for $u$ on compact time intervals. Convolve $u$ in space with a smooth compactly supported radial nonnegative approximate identity. The corresponding vorticities are the mollifications of $\omega$, and their masses on every ball still satisfy the same bound. Their symmetric far fields obey the same paired tail estimate because the mollifiers are even. At each fixed time, for the mollified velocity and vorticity the identity $\Curl((u\cdot\nabla)u)=\Div(u\omega)$ gives the symmetrized kernel above on testing against $\phi$. The part with $|x-y|<r$ costs $O(r)$ uniformly in the mollification, since the mollified measures satisfy the same ball bound. Off this diagonal pass to the limit against the measures, pairing the far sources as above. On the velocity side, local strong $L^2$ convergence under mollification and the preceding uniform bound give convergence of the quadratic term in space-time. Every smooth compactly supported divergence-free test field in the plane is of the form $\nabla^\perp\phi$. Indeed its stream function is constant outside a sufficiently large ball, and we choose this constant to be zero. Thus we obtain the weak velocity equation.

It remains to identify the initial velocity. For a smooth compactly supported vector field $\psi$ the function $y\mapsto\int K(x-y)\cdot\psi(x)\dd x$ is continuous. Its values at $z(t,\gamma)$ and $-z(t,\gamma)$ have sum $O_\psi(\gamma^{-2})$ for large $\gamma$, uniformly for $0<t\le1$. Hence we can pass to the limit $t\downarrow0$ in the pairing with $\psi$, first on a bounded circulation interval and then on the whole line. The limit is the symmetric Biot-Savart integral of the length measure on the axis. For $x_2\ne0$ it equals
\[
 \lim_{L\to\infty}\frac1{2\pi}\int_{-L}^L
 \frac{(-x_2,x_1-\gamma)}{(x_1-\gamma)^2+x_2^2}\dd\gamma
 =-\frac12(\sgn x_2,0).
\]
This proves the distributional initial trace and, by the uniform local $L^2$ bound, the weak local $L^2$ trace. Applying a time cutoff at zero in the velocity equation gives the initial term with this trace.
\end{proof}


\bigskip
\noindent{\bf Verification of the numerical estimates.}
In \nolinkurl{VortexSheets-Verification-r63.5.zip} the directories \nolinkurl{upstream} and \nolinkurl{independent} correspond to r63.3 and r63.4. The archive in the first directory is \nolinkurl{TwoCenterVortexSheets-Verification-v1.0.0.zip}. The additional checks in r63.6 concern \eqref{Eq.ref.ratios}, \eqref{Eq.seven.gauss}, \eqref{Eq.seven.lagrange}, \eqref{Eq.integer.defect} and \eqref{Eq.grid.recheck}. The input data and the arithmetic assumptions are specified in the corresponding \nolinkurl{README.md} files.
\section*{Acknowledgments}
F. Shao is supported by the China National Postdoctoral Program for Innovative Talents under Grant BX2026005. Z. Zhang is partially supported by the National Natural Science Foundation of China under Grant 12288101.

\medskip
\noindent{\bf Disclosure of AI assistance.} On November 12, 2026, we asked ChatGPT-6 Pro (OpenAI) whether one could justify the motion of a vortex sheet found by Pullin and Shen \cite{PullinShen} after the formation of a curvature singularity. We first considered the construction of algebraic spiral vortex sheets in \cite{SWZ2}. In the problem of Pullin and Shen the two arms have different centers even in the similarity variables. The first author suggested using a Kaden spiral near each center and a flat sheet at infinity. To determine the motion of the centers one has to take into account also the part of each arm joining the two regions. This led us to study the existence of the profile here and the continuation of the sheet in \cite{SWZroll}.

\smallskip
GPT-6 Pro (chat mode) and GPT-6.3 Astra Extra High participated in the mathematical research. In the discussions with the authors, ChatGPT proposed changes of variables, derived equations for the two arms, searched for an approximate solution and suggested arguments for the linear estimates and the fixed point construction. One of the questions which arose in these discussions was how to solve the linearized equation when the position of the center and the scale of the spiral are both unknown. In Section~\ref{sec:lin} we first fix the two quantities. The index on the odd subspace is then $-3$. The two real coordinates of the center and the scale give precisely the three parameters needed in solving the equation.

\smallskip
ChatGPT wrote and revised programs for the numerical solution of the equation and the verification of the inequalities used in the proof. In an earlier calculation the residual was estimated only at a set of points. Moreover estimates of the errors in the positions of two points separately were insufficient when the points belonged to neighboring turns. The estimates between the quadrature nodes and the comparison of the chords in the two parameterizations were developed in revising these arguments.

\smallskip
For the fixed point argument one also needs estimates of the response to a whole set of right hand sides. GPT-6.3 Astra Extra High assisted in deriving and revising the bounds in Sections~\ref{sec:C} and \ref{sec:N}. It was also used to compare the data in different computations, to check calculations and references and to prepare and revise the manuscript. The programs verify the finite inequalities specified in the proofs. The passage from these inequalities to estimates of the singular integrals and the construction of an exact solution are given in the paper. The authors are responsible for the mathematical arguments, computations and text.




\end{document}